\ifdefined\XeTeXversion\else\pdfoutput=1\fi
\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage{booktabs,longtable,array,enumitem,xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning}
\usepackage[hyphens]{url}
\usepackage[bookmarksdepth=3,bookmarksopen=true,bookmarksopenlevel=1,colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black]{hyperref}
\numberwithin{equation}{section}
\numberwithin{table}{section}
\newtheorem{theorem}[equation]{Theorem}
\newtheorem{proposition}[equation]{Proposition}
\newtheorem{lemma}[equation]{Lemma}
\newtheorem{corollary}[equation]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[equation]{Definition}
\newtheorem{hypotheses}[equation]{Hypotheses}
\theoremstyle{remark}
\newtheorem{remark}[equation]{Remark}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\N}{\mathbb N}
\newcommand{\Hq}{\mathbb H}           
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\Log}{\operatorname{Log}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\Cov}{\operatorname{Cov}}

\newcommand{\supp}{\operatorname{supp}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\Ad}{\operatorname{Ad}}
\newcommand{\Img}{\operatorname{Im}}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\norm}[1]{\lVert#1\rVert}
\newcommand{\abs}[1]{\lvert#1\rvert}
\newcommand{\ip}[2]{\langle#1,#2\rangle}
\newcommand{\Xipre}{\Xi_{\rm pre}}
\newcommand{\HS}{\mathsf H}
\newcommand{\thetastar}{\theta_\ast}
\newcommand{\Mref}{M_{\rm ref}}
\newcommand{\Sch}{\mathcal S}
\newcommand{\cO}{\mathcal O}
\newcommand{\cG}{\mathcal G}
\newcommand{\cB}{\mathcal B}
\newcommand{\cQ}{\mathcal Q}
\newcommand{\cT}{\mathcal T}
\newcommand{\one}{\mathbf 1}
\newcommand{\eps}{\varepsilon}
\newcommand{\Rcite}[1]{\cite[#1]{OpenAI_R}}
\newcommand{\Ccite}[1]{\cite[#1]{OpenAI_C3}}
\newcommand{\Ecite}[1]{\cite[#1]{OpenAI_E}}
\newcommand{\Pcite}[1]{\cite[#1]{OpenAI_P3}}

\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{doi:#1}}}
\allowdisplaybreaks[2]
\hypersetup{pdftitle={The massive continuum limit of the two-dimensional O(4) sigma model},pdfauthor={Anton Ragin}}
\begin{document}
\title{The massive continuum limit of the two-dimensional\\ $O(4)$ sigma model}
\author{Anton Ragin\\[0.3em]
\small Abdus Salam Centre for Theoretical Physics, Imperial College London,
London SW7 2AZ, UK\\
\small\href{mailto:anton.ragin23@imperial.ac.uk}{\texttt{anton.ragin23@imperial.ac.uk}}}
\date{December 2026 (version 8)}
\maketitle

\begin{abstract}
We give a conditional construction of the continuum limit of the
nearest-neighbor $O(4)$ spin model on the square lattice. The assumptions
include stated results and steps in the proofs of two unrefereed,
AI-generated manuscripts released by OpenAI on the $O(4)$ renormalization
group and the $O(3)$ continuum limit. In particular, we specify which
parts of the renormalization group construction must remain valid under
the modifications used here.

As the inverse temperature $\beta$ tends to infinity through all real
values, the spin field normalized by the susceptibility and the
second-moment correlation length converges to a non-Gaussian field
satisfying the Osterwalder--Schrader axioms. The correlation length
satisfies $\xi_\beta\sim A\beta^{-1/2}e^{\pi\beta}$ for some $A>0$.
The reconstructed theory in $1+1$ dimensions has a unique vacuum and a
positive mass gap $m$ equal to the spectral infimum on the one-field
subspace. Compactly smeared fields obey sub-Gaussian bounds. On the vacuum
complement the even spectrum starts at or above $2m$, and the Hamiltonian
satisfies $\mathsf H\ge m(|Q_1|+|Q_2|)$ for the two commuting internal charges.

Version 8 retains the main statements and hypotheses of version 7,
corrects several proofs and derives the even threshold from a fixed-time
covariance bound for cosines of smeared fields. AI systems generated the
mathematics and the text.
\end{abstract}



\noindent\textbf{Version 7:} \href{https://doi.org/10.5281/zenodo.23349319}{doi:10.5281/zenodo.23349319} (October 2026).

\clearpage
\tableofcontents
\section{Introduction}\label{sec:intro}

\subsection{The model and the problem}\label{subsec:problem}

Let $\omega$ be the normalized Haar measure on the unit sphere
$S^3\subset\R^4$. On a finite square torus $\Lambda=(\Z/n\Z)^2$ the
nearest-neighbor $O(4)$ model at inverse temperature $\beta>0$ is the
probability measure
\begin{equation}
 \dd\mu_{\beta,\Lambda}(q)=Z_{\beta,\Lambda}^{-1}
 \exp\Bigl\{\beta\sum_{\langle xy\rangle}q_x\cdot q_y\Bigr\}
 \prod_{x\in\Lambda}\omega(\dd q_x),
 \label{eq:lattice-model}
\end{equation}
where each unoriented nearest-neighbor bond is counted once. There is no
external field and no topological term. For every $\beta>0$ these measures
have a unique periodic local limit $\mu_\beta$ \Rcite{Cor.~1.2}. Its
first-component correlation, susceptibility and second-moment correlation
length are
\begin{equation}
 C_\beta(x)=\E_{\mu_\beta}q_0^1q_x^1,\qquad
 \chi_\beta=\sum_{x\in\Z^2}C_\beta(x),\qquad
 \xi_\beta^2=\frac{\sum_x\abs x^2C_\beta(x)}{4\chi_\beta}.
 \label{eq:canonical-numbers}
\end{equation}
They are finite and positive for every $\beta>0$
(Lemma~\ref{lem:finite-beta}). The canonically normalized field is
\begin{equation}
 \Psi_\beta(f)=\frac1{\xi_\beta\sqrt{\chi_\beta}}\sum_{x\in\Z^2}
 f(x/\xi_\beta)\cdot q_x,\qquad f\in\Sch(\R^2;\R^4).
 \label{eq:canonical-field}
\end{equation}
The factor $4$ in~\eqref{eq:canonical-numbers} is twice the dimension; it
makes the continuum Gaussian free field of mass one have second-moment
length one.

The two-dimensional $O(N)$ models with $N\ge3$ are the simplest
asymptotically free theories~\cite{Polyakov75,BZJ76,BZJLG76}. There is no spontaneous magnetization at any
temperature~\cite{MW66,Mermin67}. Renormalization-group improved perturbation
theory predicts that the coupling $1/\beta$ is marginally relevant; together
with the absence of a massless phase this suggests that the spin field is
massive at every temperature, with a correlation length that grows like $\beta^{-1/(N-2)}e^{2\pi\beta/(N-2)}$. For $N=4$ the target
$S^3$ is the group $SU(2)$, and the continuum theory is expected to be the
$SU(2)$ principal chiral model, whose symmetry group $SU(2)\times SU(2)$ acts
by left and right multiplication. The proposed factorized $S$-matrix~\cite{ZZ79,PW83}
has yet to be identified with the scattering operator of the field
constructed here. The integrable description gives a mass gap in units
of the $\overline{\rm MS}$ scale~\cite{HMN90,HN90}. A rigorous construction
of the continuum limit has been a long-standing problem of constructive
field theory. Rigorous work includes the hierarchical
model~\cite{GK86}, the large-$N$ limit~\cite{Kupiainen80,Kopper99}, and
Ba{\l}aban's program for the renormalization group of $N$-vector
models~\cite{Balaban95,Balaban96} with its recent continuation~\cite{DST24}.

Recently, OpenAI released a series of unrefereed manuscripts produced by an
AI model that address these questions for the nearest-neighbor model:
sharp two-sided bounds on the full transfer gap of the $O(4)$
model~\cite{OpenAI_R}; the canonical continuum limit of the $O(3)$
model~\cite{OpenAI_C3}; the exact asymptotics of the $O(4)$ lattice mass
gap~\cite{OpenAI_E}; an isolated particle pole for the $O(3)$
field~\cite{OpenAI_P3}; and exponential decay of correlations for all
$N\ge3$ at every positive temperature~\cite{OpenAI_decay}. We use R,
C3, E and P3 for the first four manuscripts, respectively. Ding, Huang
and Yang~\cite{DHY26} give an independent proof of exponential decay of
spin correlations at each fixed positive temperature. This qualitative
decay statement alone does not give the sharp low-temperature estimates
for the full transfer gap used here.

No construction of the $O(4)$ continuum limit is among them, although the
$O(4)$ lattice results R and E are.
Given R, the passage from $O(3)$ to $O(4)$ changes the obstacles rather
than adding to them (Section~\ref{subsec:new}): the tangent inversion used
for $O(3)$ is not available on $S^3$, but the preliminary mixing length of R
is sharp, so a weaker contraction suffices. We derive the construction,
conditionally on R and C3, using R for the lattice renormalization group of
the $O(4)$ model and the architecture that C3 developed for $O(3)$. The
construction and version~7 of the paper were produced with publicly
available models, GPT-6.1 Sol and Claude Opus 5.5, in a research loop
designed by the author (Section~\ref{sec:ai-loop}). The changes made in
this version~8 are listed in Section~\ref{subsec:changes}.

\subsection{Main results}\label{subsec:results}

Write $G_{n,\beta}^{\mathbf a}$ for the component Schwinger
functions of $\Psi_\beta$, i.e.\ the distributions on $(\R^2)^n$ defined by
$G_{n,\beta}^{\mathbf a}(f_1\otimes\dots\otimes f_n)=
\E_{\mu_\beta}\prod_i\Psi_\beta(f_ie_{a_i})$ for
$\mathbf a\in\{1,2,3,4\}^n$, where $e_a$ is the $a$-th
basis vector of $\R^4$. We write $\Psi^a(f)=\Psi(fe_a)$ for a scalar test
$f$, and $[F]$ for the vector of a positive-time observable $F$ in the
Osterwalder--Schrader space (Section~\ref{sec:os}). A hierarchy $G$ whose
two-point function has the form
$G^{11}_2(g)=\int\int g(y,y+z)\dd y\,\nu(\dd z)$ with a finite measure
$\nu$ of finite second moment has susceptibility $\chi_G=\nu(\R^2)$ and
second-moment length
$\ell_G=((4\chi_G)^{-1}\int\abs z^2\nu(\dd z))^{1/2}$
(Section~\ref{can:sub-rescaling}).

Throughout the paper we assume the hypotheses (H$_R$), (H$'_R$) and
(H$_{C3}$) of Section~\ref{subsec:hypotheses}: the results of R and C3
listed in Table~\ref{tab:inventory}, and the claims about passages of R's
proofs on which the appendices rely. Theorems~\ref{thm:A}--\ref{thm:C} are
proved under these hypotheses; every other step is proved here or is
classical.

\begin{theorem}[Continuum limit; under the hypotheses of Section~\ref{subsec:hypotheses}]\label{thm:A}
As $\beta\to\infty$, $\xi_\beta\to\infty$. Moreover, as $\beta\to\infty$
through all real values:
\begin{enumerate}[label=\textup{(\roman*)}]
\item for every finite family $f_1,\dots,f_n\in\Sch(\R^2;\R^4)$, the random
vector $(\Psi_\beta(f_1),\dots,\Psi_\beta(f_n))$ converges in law and in all
moments, and every $G^{\mathbf a}_{n,\beta}$ converges in the strong
topology of $\Sch'((\R^2)^n)$ to a distribution $G^{\mathbf a}_n$;
\item $G^{11}_2$ has a relative measure $\nu$ as above, and
$\chi_G=\ell_G=1$;
\item the limiting Schwinger functions are invariant under the Euclidean
group of $\R^2$ and under $O(4)$, are symmetric and real, are reflection
positive, cluster, and satisfy $\abs{G_n^{\mathbf a}(F)}\le
C^nn!\,\abs F_{4n}$, where
$\abs F_p=\max_{\abs\nu\le p}\sup_{x\in(\R^2)^n}(1+\abs x^2)^{p/2}
\abs{\partial^\nu F(x)}$;
\item they are the Euclidean Green's functions of a local relativistic
quantum field theory of four Hermitian scalar fields in $1+1$ dimensions,
with a unique vacuum $\Omega$ and a Hamiltonian $\HS$ satisfying
$\HS\ge m>0$ on $\Omega^\perp$;
\item the theory is interacting: there are real $f_1,\dots,f_4\in
C_c^\infty(\R^2)$ with pairwise disjoint time supports such that the
connected four-point function of the first component, smeared with
$f_1\otimes\dots\otimes f_4$, is not zero.
\end{enumerate}
\end{theorem}

\begin{theorem}[Correlation length; under the hypotheses of Section~\ref{subsec:hypotheses}]\label{thm:B}
There is $A\in(0,\infty)$ such that
$\xi_\beta\sqrt\beta\,e^{-\pi\beta}\to A$ as $\beta\to\infty$.
\end{theorem}

The power $\beta^{-1/2}$ is the two-loop prediction
$\beta^{-1/(N-2)}$ for $N=4$. Theorem~\ref{thm:B} concerns the
second-moment length. For the transfer gap of the lattice model, the
unrefereed manuscript~\cite{OpenAI_E} gives the exact asymptotics
$m_{\rm lat}(\beta)\sim32e^{\pi/4-1/2}\sqrt\beta\,e^{-\pi\beta}$.
Theorem~\ref{thm:B} does not use this amplitude; it enters only the
conditional statement at the end of Remark~\ref{can:gap-length}.

\begin{theorem}[Spectral structure; under the hypotheses of Section~\ref{subsec:hypotheses}]\label{thm:C}
In the setting of Theorem~\ref{thm:A}, let $\Psi$ be the limiting field, let
$(\mathcal H,\Omega,\HS)$ be its Osterwalder--Schrader reconstruction, and
let $U$ be the unitary representation of $O(4)$ on $\mathcal H$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The field extends by $L^2$-continuity to real $f\in C_c(\R^2)$, and
for every such $f$, every component $a$ and every $u\in\R$,
\[
 \E\,e^{u\Psi^a(f)}\le\exp\bigl\{\tfrac12u^2\,G^{11}_2(\abs f\otimes\abs f)\bigr\}.
\]
Consequently the joint moment generating function of finitely many
compactly smeared components is entire.
\item Let the \emph{one-field subspace} $\mathcal H_1$ be the closed span of
the vectors $[\Psi^a(g)]$ in $\mathcal H$, where $a\in\{1,2,3,4\}$ and $g\in C^\infty_c(\R^2)$
is real and supported in positive Euclidean time $\{x=(x^0,x^1):x^0>0\}$,
and let $m_1=\inf\operatorname{spec}(\HS|_{\mathcal H_1})$. Then
$0<m_1=\inf\operatorname{spec}(\HS|_{\Omega^\perp})$.
\item The restriction of $\HS$ to the subspace of $\Omega^\perp$ fixed by
$U(-1)$ has spectrum in $[2m_1,\infty)$.
\item Let $Q_1$ and $Q_2$ be the generators of $U$ restricted to the
rotations in the $(1,2)$- and $(3,4)$-planes of $\R^4$. Then
$\HS\ge m_1(\abs{Q_1}+\abs{Q_2})$ in the sense of quadratic forms.
\end{enumerate}
\end{theorem}

Items (ii)--(iv) agree with the spectral consequences of the expected
particle content: one $O(4)$ vector multiplet, of charges $(\pm1,0)$ and
$(0,\pm1)$, and no bound states. Theorem~\ref{thm:C} alone establishes
neither an isolated one-particle pole nor a complete classification of
the particles. For
$O(3)$ an isolated particle pole is the subject of~\cite{OpenAI_P3}.

\subsection{Relation to previous work and what is new}\label{subsec:new}

The proof follows the architecture of~\cite{OpenAI_C3}:
\begin{itemize}
\item an exact block-spin renormalization group, with sources of all
degrees carried through every step;
\item a comparison at one fixed physical scale that transfers a
finite-volume criterion from a reference cutoff to all finer cutoffs;
\item an inclined first blocking at the angle $\thetastar=\arccos(3/5)$,
which compares the regulator with its rotated copy and yields rotation
invariance and the identification of the limit at all couplings;
\item canonical normalization by the susceptibility and the second-moment
length.
\end{itemize}
The lattice input is the renormalization group of~\cite{OpenAI_R}. It is
specific to $O(4)$: it uses the quaternion chart of $S^3=SU(2)$, in which a
spin near a block mean is described by three tangent coordinates (the
colors); it tracks seven local polynomial interactions, the canonical slots,
of which those containing $\epsilon_{abc}$ are called chiral; and it
contracts by a factor of order $L^{-1}$ per step.

Four features distinguish $O(4)$ from $O(3)$.
\begin{enumerate}[label=(\alph*)]
\item \emph{Parity.} For $O(3)$, \cite{OpenAI_C3} uses the tangent inversion
$-I$ on $T_nS^2$. This is a rotation, so it is a symmetry of every
intermediate density. It kills the odd canonical slots and improves the
contraction to nearly $L^{-2}$. On $S^3$ the tangent inversion is improper
(Lemma~\ref{lem:proper-frame}). We therefore keep the chiral slots containing
$\epsilon_{abc}$ and the contraction $C/L$ of~\cite{OpenAI_R}.
\item \emph{The reference box.} \cite{OpenAI_C3} needs the improved
contraction because its preliminary mixing length $e^{(4\pi-\eta)\beta}$
overshoots the physical length $e^{2\pi\beta}$. For $O(4)$ the preliminary
length of \cite{OpenAI_R} has the sharp exponent,
$\Xipre(\beta)=e^{\pi\beta+o(\beta)}$ (Theorem~\ref{thm:R-prelim}). Then
$L^{-K}\Xipre(\beta_K)=e^{o(K)}$ for the bare coupling $\beta_K$ of depth $K$,
so any exponential comparison rate
furnishes a reference box (Theorem~\ref{thm:volume}).
\item \emph{Symmetry class.} An inclined first blocking leaves only
quarter-turn symmetry for the whole subsequent history, while R uses the
dihedral group. As C3 does for $O(3)$ \Ccite{\S5.1}, we replace the
dihedral group by the quarter turns, and we show that the step theorem of R
holds for the quarter-turn class (Theorem~\ref{thm:C4-step}). C3 proves the
inclined first step for $O(3)$ \Ccite{Thm.~5.1}; we prove its $O(4)$
analogue (Proposition~\ref{prop:inclined-step}). We also extend the step
to the rectangular and sheared periods required by the volume comparison
(Proposition~\ref{prop:rectangles}), and, as C3 does for $O(3)$
\Ccite{Thm.~5.1, eq.~(5.2)}, we derive from the construction of R a fine
coupling forcing needed for the normalization of sources
(Lemma~\ref{lem:fine-forcing}).
\item \emph{Sources and geometry.} Four-component sources are carried
through the quaternion step (Section~\ref{sec:sources}). The localized
comparison uses the $S^3$ cap measure and filling
(Section~\ref{sec:comparison} and Appendix~\ref{app:sphere}).
\end{enumerate}

Sections~\ref{sec:comparison}--\ref{sec:canonical} adapt
\Ccite{\S\S7--15}; each section states its changes at the start, and
Appendix~\ref{app:provenance} classifies every step. E contains $O(4)$
versions of the localized comparison \Ecite{Prop.~9.6} and of the step on
rectangles \Ecite{Thm.~7.5} for a different (flat-lift) class;
Section~\ref{sec:comparison} and Appendix~\ref{app:periods} adapt them to
the class used here. New relative to R, C3, E and P3 are the uniqueness of
retuning (Lemma~\ref{lem:near-identity} and
Corollary~\ref{cor:retuning}), Proposition~\ref{prop:length}
(Theorem~\ref{thm:B}), Theorems~\ref{thm:permanent},
\ref{thm:charge-energy} and~\ref{thm:even-threshold} with
Lemma~\ref{con:cosine}, and the
$O(4)$-specific extensions of R in
Appendices~\ref{app:C4}--\ref{app:sources}.

Beyond~\cite{OpenAI_C3}, we prove two further results.
\begin{itemize}
\item \emph{Theorem~\ref{thm:B}.} It follows from two exact descriptions of
the same lattice law, ordinary and inclined, together with the calibrated
second kick of \cite{OpenAI_R}. The proof identifies the inclined offset as
$d=-\log5/\pi$ (Proposition~\ref{prop:length}).
\item \emph{Theorem~\ref{thm:C}.} It rests on finite-volume correlation
inequalities for $O(4)$. The quadratic covariance bound for even
observables is due to~\cite[Prop.~2.2]{OpenAI_E} (adapting~\cite{OpenAI_P3}
and~\cite{OpenAI_R}). Related sign inequalities are
classical~\cite{KPV76,Dunlop76,MonroePearce79,DePolsi19}. The Gaussian bound
for single-component moments is of the type proved
in~\cite{Bricmont77}; we give a proof by Ward identities. The permanent
bound in the circular basis and the charge--energy inequality do not appear
in~\cite{OpenAI_R,OpenAI_C3,OpenAI_E,OpenAI_P3}, and we have not found them
elsewhere in the literature. The lattice analogue of the even
threshold is in~\cite{OpenAI_E,OpenAI_P3}; the continuum statement requires
control of the divergent field normalization. We obtain it at fixed time
from a covariance bound for cosines of smeared fields
(Lemma~\ref{con:cosine}), in which every field normalization enters
through a two-point function.
\end{itemize}

\subsection{Strategy of the proof}\label{subsec:strategy}

Fix the blocking factor $L$, a terminal coupling $H$ and the reference
trajectory $\vartheta_j=H_j+(2\pi)^{-1}\log(H_j/H)$ of
Definition~\ref{def:admitted}; every large $\beta$ is $\vartheta_N+s$ with a
bounded bare offset $s$. The proof has seven steps
(Figure~\ref{fig:dependencies}).
\begin{enumerate}[label=(\arabic*)]
\item \emph{Representation} (Sections~\ref{sec:rg}--\ref{sec:sources},
Appendices~\ref{app:C4}--\ref{app:sources}). $N$ exact block-spin steps of
R, extended to the quarter-turn class, to rectangular and sheared periods,
to one inclined first step and to sources of all degrees, write the lattice
measure on a torus as an endpoint density $e^X\Xi$ at physical scale one,
with the source factor carried exactly.
\item \emph{Localized comparison} (Section~\ref{sec:comparison}). Two
covering sums on the same labels differ, after integration against one
positive base density, by an amount controlled by their activities; only
the base must be positive and reflection positive.
\item \emph{Trajectories} (Section~\ref{sec:trajectories}). Runs with
bounded offsets stay admitted; two runs agree at every fixed layer when
their offsets, corrected by the transients of the canonical kicks, agree;
and the ordinary and inclined field normalizations are comparable.
\item \emph{Volume} (Section~\ref{sec:volume}). Because the preliminary
mixing length of R has the sharp exponent, one physical reference box serves
all depths: torus and plane expectations agree up to $2^{-2^k}$ on tori of
side $2^k\Mref$.
\item \emph{Hierarchy and reconstruction}
(Sections~\ref{sec:hierarchy}--\ref{sec:os}). Unit-box moment bounds give a
limiting hierarchy $F_s$ at each offset. Two inclined regulators rotated by
$2\thetastar$, with $\thetastar/\pi$ irrational, give rotation invariance.
The mass gap is inherited from the full lattice gap of R, and the fourth
cumulant of $S^3$ spins gives non-Gaussianity.
\item \emph{Canonical limit} (Section~\ref{sec:canonical}). The same lattice
law, described at offsets $s$, $s-\gamma$ (one more ordinary step) and
$s+d$ (an inclined first step), gives $G_{s-\gamma}=G_s$,
$G_{s+d}=(O^{-1}_\pm)_*G_s$, $\ell(s-\gamma)=\ell(s)/L$ and
$\ell(s+d)=\ell(s)/5$ for the canonical hierarchy $G_s$ and the length
function $\ell$. A relation $p\gamma=qd$ with integers $p,q$, not both zero,
would give $L^p=5^{-q}$, which is impossible; so $\gamma$ and $d$ generate a
dense subgroup of $\R$, and $G_s$ does not depend on $s$
(Theorem~\ref{thm:A}); then boundedness of $\log\ell(x)-\pi x$ forces
$d=-\log5/\pi$ and $\ell(s)=\ell(0)e^{\pi s}$ (Theorem~\ref{thm:B}).
\item \emph{Spectral structure} (Section~\ref{sec:spectral}).
Finite-graph inequalities for $O(4)$ pass to the continuum.
The even threshold uses a dense family of bounded observables
(Theorem~\ref{thm:C}).
\end{enumerate}
Two facts are used throughout. Reflection positivity is needed only for
laws with an ordinary history, which serve as the positive bases; laws with
an inclined first step need only positivity. The sources are controlled on
the polydisc of radius one in the normalized source variables, and all
later uses stay inside it.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[
  box/.style={draw,rounded corners,align=center,font=\small,
              minimum height=2.2em,inner sep=3pt},
  arr/.style={-{Stealth[length=2mm]}}]
\node[box] (s2) at (0,0) {\S\ref{sec:setting}\\ inputs from R, C3};
\node[box] (s3) at (3.6,0) {\S\S\ref{sec:rg}--\ref{sec:sources}\\ RG step
  (App.~\ref{app:C4}--\ref{app:sources})};
\node[box] (s5) at (0,-1.6) {\S\ref{sec:comparison}\\ localized comparison};
\node[box] (s6) at (3.6,-1.6) {\S\ref{sec:trajectories}\\ trajectories};
\node[box] (s7) at (7.2,-1.6) {\S\ref{sec:volume}\\ volume};
\node[box] (s8) at (7.2,-3.2) {\S\S\ref{sec:hierarchy}--\ref{sec:os}\\
  hierarchy, OS, gap};
\node[box] (s10) at (3.6,-3.2) {\S\ref{sec:canonical}\\ Theorems~\ref{thm:A}, \ref{thm:B}};
\node[box] (s11) at (0,-3.2) {\S\ref{sec:spectral}\\ Theorem~\ref{thm:C}};
\draw[arr] (s2)--(s3);
\draw[arr] (s3)--(s5);
\draw[arr] (s3)--(s6);
\draw[arr] (s5)--(s6);
\draw[arr] (s6)--(s7);
\draw[arr] (s5) to[bend right=12] (s7);
\draw[arr] (s7)--(s8);
\draw[arr] (s8)--(s10);
\draw[arr] (s10)--(s11);
\end{tikzpicture}
\caption{Logical dependence of the sections. Each arrow points from a
section to a section that uses it; Section~\ref{sec:spectral} also uses
Sections~\ref{sec:sources}, \ref{sec:trajectories}, \ref{sec:hierarchy}
and~\ref{sec:os} directly.}
\label{fig:dependencies}
\end{figure}

\paragraph{Where to find the main results.}
The following table locates the proof of each main theorem and its
principal inputs.
\begin{center}
\small
\begin{tabular}{@{}lll@{}}
\toprule
Result & Proof & Principal inputs\\
\midrule
Theorem~\ref{thm:A} & Section~\ref{subsec:proof-A} &
Theorems~\ref{thm:hierarchy}, \ref{thm:all-beta};
Propositions~\ref{prop:reconstruction}, \ref{prop:two-scales}\\
Theorem~\ref{thm:B} & Proposition~\ref{prop:length} &
Proposition~\ref{prop:two-scales}; Lemma~\ref{lem:dense-periods}\\
Theorem~\ref{thm:C} & Section~\ref{subsec:proof-C} &
Theorems~\ref{thm:permanent}, \ref{thm:charge-energy},
\ref{thm:even-threshold}; Lemma~\ref{con:cosine}\\
\bottomrule
\end{tabular}
\end{center}
The glossary of the renormalization group is Section~\ref{subsec:glossary},
the hypotheses on R and C3 are Section~\ref{subsec:hypotheses}, the order of
constants is Appendix~\ref{app:constants}, and the inventory of the inputs
from R and C3 is Appendix~\ref{app:inventory}. The comparison of the two
inclined regulators is Section~\ref{traj:subsec:regulators}, and the
fixed-time proof of the even threshold is Section~\ref{spec:even}.

\subsection{Organization and reading route}

Sections~\ref{sec:setting}--\ref{sec:spectral} follow the seven steps of
Section~\ref{subsec:strategy}. Sections~\ref{sec:rg} and~\ref{sec:sources}
state the new renormalization-group results; their proofs are in the
appendices, which can be read after the main text:
\begin{itemize}
\item Appendix~\ref{app:provenance}: provenance of every step, the order in
which the constants are chosen, and the inventory of the inputs from R and
C3;
\item Appendix~\ref{app:tools}: tools shared by the later appendices;
\item Appendices~\ref{app:C4}--\ref{app:sources}: the quarter-turn class,
rectangular and sheared periods, the inclined first step, the
initialization and the fine coupling forcing, and the source step;
\item Appendix~\ref{app:sphere}: the geometry of $S^3$ used in
Section~\ref{sec:comparison}.
\end{itemize}
A reader who accepts the statements of Sections~\ref{sec:rg}
and~\ref{sec:sources} can read Sections~\ref{sec:comparison}--\ref{sec:spectral}
directly after them. Section~\ref{sec:ai-loop} describes the AI research
loop that produced the paper.

\subsection{Changes from version 7}\label{subsec:changes}

Version~7 appeared on Zenodo in October 2026
(\href{https://doi.org/10.5281/zenodo.23349319}{doi:10.5281/zenodo.23349319});
``v7~X'' below is its number~X. \emph{The statements of
Theorems~\ref{thm:A}--\ref{thm:C} and the hypotheses \ref{hyp:R},
\ref{hyp:Rprime} and \ref{hyp:C3} of Section~\ref{subsec:hypotheses} are
exactly those of version~7.} Among the other numbered statements of
version~7 that remain, only Lemma~\ref{lem:layer-conversion} (one part
fewer), Lemma~\ref{tool:lem:transport} (weaker regularity and a new
part~(iv)) and Remark~\ref{appF:rem:radius} (v7~G.73, adapted text) changed.
Labels are kept. Numbers change only in Section~\ref{spec:even} and for
Remark~\ref{appF:rem:radius}. Note that 11.35--11.37 now denote
Lemma~\ref{con:cosine}, its bound and Theorem~\ref{thm:even-threshold}
(v7~11.47), whereas in version~7 they denoted the resolved covariance
bound, its display and the smeared bound; and G.72 now denotes the remark,
whereas v7~(G.72) was a removed display. Most changes come from a draft
written with GPT-6.3 Astra. AI agents built on Claude checked and re-derived
them and wrote three new arguments: the proof of
Theorem~\ref{thm:even-threshold} in an enlarged reflection space, the
derivation of the common strip of~(C4) from the bump, and
Lemma~\ref{tool:lem:transport}(iv) (Section~\ref{sec:ai-loop}).
The proof of the even threshold appears in Section~\ref{spec:even}.

\paragraph{Corrections.}
\begin{enumerate}[label=(C\arabic*)]
\item Proposition~\ref{prop:reconstruction}, Step~3 of the proof:
 version~7 claimed that the distinct strict ordering chambers are at
 distance at least $\varepsilon$, which is false; the pieces of the support
 of $f_\varepsilon$ in distinct chambers are.
\item Lemma~\ref{tool:lem:transport}: the bounds on the cut-off transport
 field and its flow hold only locally uniformly in the parameter; the
 protector is a product of single-angle protectors, and differentiation
 under the integral is justified. Version~7 also applied the lemma, in the
 transport score~\eqref{appE:eq:transport-score} and in the proof of
 Lemma~\ref{src:lem:fine-source}, to linear fields without cutoff, which
 lie outside its hypotheses; the new part~(iv) covers them by a linear
 change of variables. This second gap was found in a review of a draft of
 version~8.
\item Appendix~\ref{app:inclined}, paragraph ``Affine rows'': the cutoff of
 the frozen principal angles now equals one through radius $2K_Lt$, the
 bound of Lemma~\ref{appD:lem:mean}(iv), instead of $K_Lt$; item~(6) of
 Appendix~\ref{app:constants} lists the condition $4K_Lt<\pi/2$.
\item Theorem~\ref{thm:C3-scalar}: version~7 fixed the coefficient slot
 $32\sigma$ before $L$ without showing that the conditional covariance
 decays at a rate independent of $L$. The paragraph ``A common strip for
 the conditional covariance'' proves such a rate $b_C$ from the bump of
 Section~\ref{subsec:R-framework} and Theorem~\ref{thm:C3-scalar}, and
 item~(1) of Appendix~\ref{app:constants} requires $32(7/5)\sigma<b_C$.
\end{enumerate}

\paragraph{The even threshold.}
Version~7 proved Theorem~\ref{thm:even-threshold} along a matched
cutoff/time diagonal, with a resolved covariance bound (v7 Lemma~11.35),
exponential matching at a fixed layer (v7 Lemma~11.39), an analytic
comparison on a growing torus (v7 Lemma~11.41) and a plane approximation on
the diagonal (v7 Proposition~11.44). Version~8 proves it at fixed time with
the covariance bound for cosines of smeared fields,
Lemma~\ref{con:cosine}, in a reflection space that also contains the
products of fields with overlapping positive-time supports. These four v7
statements, v7~(11.36)--(11.38), (11.40), (11.42)--(11.43),
(11.45)--(11.46) and~(11.48), part~(iv) and the growing-torus half of
part~(v) of v7 Lemma~4.28 with v7~(G.72), and item~(9) of the order of
constants are removed; version~7 remains their reference.

\paragraph{Not pursued.}
A route to the qualitative gap of Theorem~\ref{thm:A}(iv) through the slab
decay~\eqref{vol:slab} of the volume comparison, avoiding
Theorem~\ref{thm:R-gap}, was considered. It would require restating
Lemma~\ref{os:lem:offset-gap}, Lemma~\ref{lem:clustering} and the gap part
of Proposition~\ref{prop:reconstruction}, and it is not pursued here;
version~8 neither uses nor proves it.

\paragraph{Wording.}
The introduction calls the $S$-matrix of~\cite{ZZ79,PW83} proposed and not
yet identified with the scattering operator of the constructed field, and
says that Theorem~\ref{thm:C} alone gives neither an isolated one-particle
pole nor a classification of the particles, and that Theorem~\ref{thm:B}
does not use the mass amplitude of~E. The abstract,
Section~\ref{sec:ai-loop}, Appendix~\ref{app:provenance} and the
declarations are updated.
\section{Setting, notation and inputs}\label{sec:setting}

This section fixes notation, summarizes the renormalization group of
\cite{OpenAI_R} together with a glossary of its vocabulary
(Section~\ref{subsec:glossary}), and restates the results of
\cite{OpenAI_R} and \cite{OpenAI_C3} that the proof uses, each with a
citation by its number in the cited manuscript. Where a restated result
contains an assertion that R makes only in running text, we say so. The
proofs of Sections~\ref{sec:rg}--\ref{sec:sources}, given in the
appendices, also use the construction inside R's proof of its step
theorem. Section~\ref{subsec:hypotheses} states exactly what is assumed:
hypotheses \ref{hyp:R}, \ref{hyp:Rprime} and \ref{hyp:C3} of
Hypotheses~\ref{rem:status}. Table~\ref{tab:inventory} lists every item of R
and C3 that the paper uses.

\subsection{Periodic states, reflection positivity and the full gap}
\label{subsec:model}

We identify $\R^4$ with the quaternions $\Hq$ and $S^3$ with the unit
quaternions. The lattice model is defined by~\eqref{eq:lattice-model} on a
periodic torus. For every $\beta>0$ the measures on periodic squares have a
unique local limit (Theorem~\ref{thm:R-prelim}); we call it the
\emph{periodic plane state} and denote it by $\mu_\beta$. It is invariant under lattice
translations, lattice rotations and reflections, and the full internal
group $O(4)$.

Write points of $\Z^2$ and of $\R^2$ as $x=(x^0,x^1)$, with time coordinate
$x^0$. We write $\N=\{1,2,\dots\}$ and $\N_0=\{0,1,2,\dots\}$. A \emph{unit box} is a half-open square $Q_z=z+[0,1)^2$,
$z\in\R^2$; the unit box centered at $w$ is $Q_{w-(1/2,1/2)}$. Let
$\theta$ denote either the site reflection $(x^0,x^1)\mapsto(-x^0,x^1)$,
through the line $x^0=0$, or the link reflection
$(x^0,x^1)\mapsto(1-x^0,x^1)$, through the line $x^0=1/2$. For a function
$F$ of the spins let $(\mathscr RF)(q)=F((q_{\theta x})_x)$ be its linear
pullback and $\Theta F=\overline{\mathscr RF}$ its antilinear reflection.
For bounded local functions $F,G$ supported in the half-space $x^0\ge0$,
respectively $x^0\ge1$ for the link reflection, reflection positivity of
$\mu_\beta$ gives the positive semidefinite form
$\ip{F}{G}_{\rm OS}=\E_{\mu_\beta}[(\Theta F)\,G]$.
The quotient by its null space, followed by completion, is the
Osterwalder--Schrader Hilbert space $\mathcal H_\beta$. The constant function
represents a unit vector $\Omega_\beta$, and translation by one time step
induces a positive self-adjoint contraction $T_\beta$ with
$T_\beta\Omega_\beta=\Omega_\beta$ (\Rcite{\S3.12.2}; for the transfer
matrix of a reflection-positive lattice model see~\cite{FILS78}
and~\cite{GlimmJaffe87}). The \emph{full gap} is
\begin{equation}
 m_{\rm lat}(\beta)=-\log\norm{T_\beta|_{\Omega_\beta^\perp}} .
 \label{eq:full-gap}
\end{equation}
Since $\mathcal H_\beta$ is generated by all local observables,
$m_{\rm lat}$ controls every sector, including the $O(4)$-invariant one.

\subsection{The block-spin renormalization group of \texorpdfstring{\cite{OpenAI_R}}{[R]}}
\label{subsec:R-framework}

We summarize the framework of \Rcite{\S\S4--5}, to which we refer for
details. Readers familiar with \cite{OpenAI_R} may skip to
Section~\ref{subsec:inputs-R}.

\paragraph{Blocking and observation.}
Fix a dyadic integer $L=2^{r_L}$, later large. An ordinary block is an
$L\times L$ square $\cB_Y$ of the fine lattice, indexed by a coarse site
$Y$. It carries nonnegative weights $w_Y(x)$, $\sum_xw_Y(x)=1$, obtained by
sampling and normalizing the product of a fixed even smooth
one-dimensional bump centered at the block center. We fix the bump $\chi$ of
\Ccite{\S\S3.1, 4.1}, with support radius $0.14L$ and positive on radius
$0.1L$; it satisfies the requirements of \Rcite{\S4}, and the inclined cells
use the same bump (Appendix~\ref{app:inclined}); we write $m_Y=(Qq)(Y)=\sum_{x\in\cB_Y}w_Y(x)q_x$. Put
$\widehat m_Y=m_Y/\abs{m_Y}$ if $\abs{m_Y}\ge1/2$. Otherwise an
independent tag $\tau_Y$ selects one constituent spin of the block with the
weights $w_Y$, and $\widehat m_Y$ is that spin. The observation precision of
R is $a=1$ \Rcite{\S4, eq.~(5.2)}. The \emph{observation kernel} is
\begin{equation}
 \mathcal K_b(\dd V\mid q)=\E_\tau\prod_Y
 \frac{e^{-b\abs{V_Y-\widehat m_Y(q,\tau_Y)}^2/2}}{z(b)}\,\omega(\dd V_Y),
 \qquad z(b)=\int_{S^3}e^{-b\abs{V-\mathbf 1}^2/2}\,\omega(\dd V).
 \label{eq:observation}
\end{equation}
The normalizer does not depend on the direction $\widehat m_Y$, so
\eqref{eq:observation} is a probability kernel. Integrating a fine
density against it produces the exact law of the block spins $V_Y$; this
is one renormalization step. An \emph{inclined} block (used once, at the
first step; see Section~\ref{subsec:inputs-C3}) is a rotated square cell
of side $5L$.

\paragraph{Layers and scales.}
A trajectory of depth $N$ (Definition~\ref{def:admitted}) uses layers
$j=N,N-1,\dots,0$; layer $N$ is the microscopic lattice and layer $0$ the
terminal one. The \emph{free
history} at layer $j$ is $h=N-j$. With $P_0$ and $H$ fixed later, put
\begin{equation}
 \gamma=\frac{\log L}{\pi},\quad H_j=H+\gamma j,\quad
 M_j=\lceil(\log H_j)^2\rceil,\quad p_j=(\log H_j)^{P_0},\quad
 t_j=H_j^{-1/2}p_j .
 \label{eq:layer-scales}
\end{equation}
The \emph{precise coupling} $b$ at layer $j$ is \emph{admitted} if
$b\in[H_j/2,2H_j]$; we write $g=b^{-1/2}$, so that $t_j\asymp gp_j$.
All geometric thresholds use the reference values $H_j,t_j,M_j$, not the
varying $b$.

\paragraph{Periods.}
\cite{OpenAI_R} works on the infinite lattice (``bulk'') and on the
\emph{admitted periods}: square tori of side $mL^j$ with $m$ dyadic and
$m\ge C_{\rm adm}M_0$. The constant $C_{\rm adm}$ is fixed large enough for
the finite neighborhoods of a step \Rcite{\S5.1}. We choose it once, after
$L$ (claim~\ref{hyp:Cadm}), and large enough also for the two requirements of
Appendix~\ref{app:periods} (Section~\ref{appC:sec:admission}); the same
$C_{\rm adm}$ is used throughout. We also need rectangular and sheared
periods. Proposition~\ref{prop:rectangles} extends the results below to
them.

\paragraph{The kinetic expression.}
The \emph{free precision} $K_h$ after $h$ steps is the precision of the
Gaussian free field observed $h$ times: $K_0$ is the nearest-neighbor
lattice Laplacian, and $K_{h+1}$ is the precision of $Qu$ plus independent
Gaussian noise of precision $a=1$ when $u$ has precision $K_h$
\Rcite{eq.~(4.1)}. It has a positive decomposition
$K_h=d^*\mathsf A_h^*\mathsf A_hd$, $\mathsf A_h=(\sqrt{c_0}\,I,\ell_h)^{T}$,
with a constant $c_0>0$ common to all $h$ and an exponentially localized
edge operator $\ell_h$ \Rcite{Lemma~4.2}; Theorem~\ref{thm:C3-scalar}(iii)
gives the same for histories with an inclined first step. Both
constructions take $c_0$ below a uniform lower bound of the lifted
precision (proofs of \Rcite{Lemma~4.2} and \Ccite{Prop.~4.4}), so one $c_0$
serves both geometries; we fix it. For an edge $e=\{x,y\}$ put
$r_e=\abs{q_x-q_y}$. Fix $0<d_0<c_0/16$ and $R_*$ large compared with the
localization length of $\ell_h$, and set
\begin{equation}
 S_t(r)=\begin{cases}c_0r^2/2,&r\le t,\\ d_0tr,&r>t,\end{cases}
 \qquad
 \mathcal E_{h,t}(q)=\sum_eS_t(r_e)+\frac12\sum_em_e(q)\abs{(\ell_hdq)_e}^2 .
 \label{eq:kinetic}
\end{equation}
Here $m_e(q)=\one\{r_f\le te^{\dist(e,f)/R_*}\text{ for all }f\}$ is the
\emph{kinetic mask} \Rcite{eq.~(5.3)}. Masks and $S_t$ are discontinuous;
they are never differentiated.

\begin{definition}[Records and loads]\label{def:records}
A \emph{label} is a term of the density together with: its \emph{complete
support} (every site read by its formula, its masks, eligibility tests,
absence tests and windows); a \emph{record}, i.e.\ a connected union of
cubes of radius $M_j$ covering the support, together with the joining
paths; and an integer \emph{load} $s\ge1$. The support has at most
$CM_j^2s$ sites and the record has length at most $CM_js$. On a torus the
record keeps the lifted displacements before folding. A record of load less
than $c_*mL^j/M_j$ is \emph{short}; $c_*$ is chosen so that every short
record has an injective lift, and its formula must coincide with that of the
corresponding bulk label. All other records are \emph{winding}. Projecting a
record to the next layer, followed by any of the fixed neighborhoods of a
step, gives a record of load $s'\le D_*(1+s/L)$, with a constant $D_*$
fixed before $L$. By convention, unused load is retained so that also
$s'\ge4s/L$ \Rcite{eq.~(5.4)}.
\end{definition}

\paragraph{Canonical slots.}
At an anchor $o$ use the relative tangent fields and the reference square
\[
 y_o(x)=\Img(q_xq_o^{-1})\in\Img\Hq\cong\R^3,\qquad
 S_o(q)=\frac14\sum_{\abs e=1}\abs{y_o(o+e)}^2 .
\]
A \emph{canonical polynomial} is a homogeneous polynomial in the $y_o(x)$
whose coefficients are $SO(3)$-invariant tensors in
$((\R^3)^{\otimes n})^{SO(3)}$, $2\le n\le6$; the basis includes the
alternating tensor $\epsilon_{abc}$. Each monomial has an anchored joining
path of length $u$, and coefficient lists are measured by
\begin{equation}
 \norm{A_n}_\sigma=\sup_o\sum_{\text{labels at }o}e^{\sigma u}(1+u)^2
 \abs{a_{\rm label}},
 \label{eq:canonical-norm}
\end{equation}
with a small path weight $\sigma>0$ fixed before $L$. The seven
\emph{canonical slots} are
\begin{equation}
 bP_4,\quad I_2,\quad bP_5,\quad I_3,\quad bP_6,\quad I_4,\quad b^{-1}J_2
 \label{eq:slots}
\end{equation}
\Rcite{eq.~(5.6)}. The subscript is the homogeneous field degree, and the
symbols $P$, $I$, $J$ record the displayed power of the coupling: $b$ for
$P$, none for $I$, $b^{-1}$ for $J$. Counting each $y_o(x)$ as of order $g=b^{-1/2}$,
the slots have total orders $2,2,3,3,4,4,4$ (\Rcite{eq.~(5.32)} and the
proof of \Rcite{Lemma~5.4}).
We write $\mathbf P=(P_4,I_2,P_5,I_3,P_6,I_4,J_2)=(\mathbf P_1,\dots,\mathbf
P_7)$ for the coefficient lists without their powers of $b$. Their norms
obey
\begin{equation}
 \norm{\mathbf P_i}_\sigma\le B_i,\qquad 1\le i\le7,
 \label{eq:canonical-caps}
\end{equation}
with fixed \emph{canonical caps} $B_1,\dots,B_7$, chosen after $L$ and
successively, in the order of~\eqref{eq:slots}, so that the canonical
orbit started from zero stays bounded \Rcite{\S5.1, Lemma~5.4, \S5.7}.
Quadratic labels are compensated by multiples of $S_o$ so that their
Hessian vanishes on affine tangent fields.

\paragraph{Regular errors.}
A \emph{regular error} $f_X$ is a $C^k$ function, $k=8$, on the graph
domain $\{r_e<4t_j:e\in X\}$ of a connected graph $X$. Its norm
$[f_X]_{k,j}$ is the sum of the suprema of its derivatives of order at most
$k$ in directions $q_x(\theta)=\exp(\sum_i\theta_iv_{i,x})q_x$ with
$\abs{v_x}\le t_j(1+\dist(x,o))^8$, where $o$ is the anchor of $f_X$. The
cap is
\begin{equation}
 \norm{f}_{k,j,A}=\sup_o\sum_{X\text{ at }o}e^{As_X}[f_X]_{k,j}
 \le\delta_j:=H_j^{-2.05},\qquad A=64 ,
 \label{eq:regular-cap}
\end{equation}
where the sum runs over the errors anchored at $o$ and $s_X$ is the load of
the label $f_X$. Every term of the density is assigned to anchors
equivariantly: a term with several permissible anchors is split equally
among them, and the copies keep its complete support
(\Rcite{\S5.1}; Section~\ref{subsec:glossary}). Bulk and short errors
have zero value and zero affine Hessian at the identity.

\paragraph{Mandatory covering sums.}
A \emph{covering label} $\lambda$ has a bounded measurable weight
$k_\lambda(q)$, a complete support $P_\lambda$, a load $s_\lambda$, and a
nonempty \emph{inventory} $D_\lambda$ of bonds in $P_\lambda$; the weight
vanishes unless $D_\lambda\subset D(q):=\{e:r_e>t_j\}$. The covering sum is
\begin{equation}
 \Xi(q)=\sum_{\substack{\Gamma:\ \text{disjoint supports}\\
 \bigsqcup_{\lambda\in\Gamma}D_\lambda=D(q)}}\
 \prod_{\lambda\in\Gamma}k_\lambda(q),
 \qquad
 \norm{k}_{j,A}=\sup_x\sum_{\lambda:x\in P_\lambda}e^{As_\lambda}
 \norm{k_\lambda}_\infty\le w_j:=e^{-p_j^{1/4}} .
 \label{eq:mandatory-cover}
\end{equation}
The inventories must cover every bad bond exactly once; in particular
$\Xi=1$ when $D(q)=\varnothing$. Individual weights need be neither positive
nor differentiable.

\paragraph{The class of densities.}
The class of \cite[eq.~(5.10)]{OpenAI_R} consists of the densities
\begin{equation}
 e^{v\abs{\Lambda_j}}\exp\Bigl\{-b\,\mathcal E_{h,t_j}
 -\sum_{\rm slots}1_XP_X-\sum_X1_Xf_X\Bigr\}\,\Xi,
 \qquad 1_X=\one\{r_e\le t_j\ \forall e\in X\},
 \label{eq:density}
\end{equation}
where $v$ is a bulk scalar, the same on every period. All lists are
translation covariant, and anchors are assigned equivariantly. In
\cite{OpenAI_R} the anchored coefficient and error lists are, moreover,
averaged over the dihedral group of the square, so that they are invariant
under it \Rcite{\S5.1}; we call this the \emph{dihedral class}.
Section~\ref{subsec:C4} replaces the dihedral group by the quarter turns.

\paragraph{Discrepancies.}
For two densities on common label lists at layer $j$, let
$\lambda_j=b_{2,j}-b_{1,j}$ (written $\lambda$ when the layer is clear; the
covering labels are also denoted $\lambda$, but only as an index). Let $u$ denote the \emph{shape discrepancy}: a
positively weighted sum of the seven coefficient discrepancies, the error
discrepancy $\delta_j^{-1}\norm{f_2-f_1}_{k-1,j,A}$ and the gas discrepancy
$w_j^{-1}\norm{k_2-k_1}_{j,A}$, with fixed weights that do not depend on
$j$ or on the period \Rcite{Thm.~5.1}. The \emph{history discrepancy} of two free
histories is $\eps_h=0$ if they are equal, and $\eps_h=L^{-m}$ otherwise,
where $m$ is the number of most recent ordinary observations that they
share. For two ordinary histories of lengths $h_1\ne h_2$ this is
$\eps_h=L^{-\min(h_1,h_2)}$, the convention of \cite{OpenAI_R}.

\begin{definition}[Trajectories]\label{def:admitted}
At layer $N$ the nearest-neighbor density
$e^{\beta\sum q_x\cdot q_y}$ is written in the
form~\eqref{eq:density} with all slots and errors zero; its covering gas
is the initial gas of Definition~\ref{init:def:cover}, a precise form of
the gas of \Rcite{\S7.1}. A
\emph{trajectory} of depth $N$ with bare coupling $\beta$ is the sequence of
densities obtained by $N$ renormalization steps; we also call it a
\emph{run}. Its precise couplings are $b_N=\beta,b_{N-1},\dots,b_0$, and
$b_0$ is the \emph{terminal coupling}.
The trajectory is \emph{admitted} if every $b_j$ is admitted, and
\emph{strictly admitted} if $b_j\in(H_j/2,2H_j)$ for every $j$. Put
$I_H=[0.9H,1.1H]$ and define the \emph{reference trajectory}
\begin{equation}
 \vartheta_j=H_j+\frac1{2\pi}\log\frac{H_j}{H}.
 \label{eq:reference-trajectory}
\end{equation}
For a bare coupling written as $\beta=\vartheta_N+s$, the number $s$ is
the \emph{bare offset}.
\end{definition}

\subsection{Glossary of the renormalization group}\label{subsec:glossary}

Sections~\ref{sec:rg}--\ref{sec:sources} and the appendices use the
vocabulary of R, which we define here once, with the place where R
introduces each term. Where R uses a term without a formal definition, we
give the meaning that its text assigns to it.

\begingroup
\small
\setlist[description]{style=unboxed,leftmargin=0pt,font=\normalfont\itshape,itemsep=1pt,parsep=0pt,topsep=2pt}

\paragraph{Steps and histories.}
\begin{description}
\item[Step; old, new.] A step integrates a density of the
class~\eqref{eq:density} on layer $j$ against the
kernel~\eqref{eq:observation} and represents the law of the block spins
exactly as a density of the same class on layer $j-1$ \Rcite{Thm.~5.1}.
Old objects belong to the input (spins $q$, scales $t,M$), new ones to the
output (spins $V$, scales $t',M'$); primes denote the next lattice.
\item[Free history.] The observations already made; it fixes the free data
$K_h,P_h,C_h,\ell_h,\mathcal M_h,\mathcal N_h$ and the kicks. In R it is
the number $h=N-j$ of ordinary steps \Rcite{\S5.1}. A history is ordinary
if all its blocks are $L\times L$ squares, and inclined if it is one
inclined observation followed by ordinary ones; these two terms come from
C3.
\item[Admitted.] Said of a precise coupling $b\in[H_j/2,2H_j]$ (R's
admitted band), of a trajectory whose couplings are all admitted
(strictly: in the open bands), of R's square periods of side $mL^j$, $m$
dyadic, $m\ge C_{\rm adm}M_0$ \Rcite{\S5.1}, and of an ordinary or inclined
history (Definition~\ref{def:C4-class}).
\item[Bulk scalar.] The scalar $v$ of~\eqref{eq:density}, which R also calls
the volume scalar: it collects the per-site constants of the steps, is
computed in the bulk ($\Z^2$) and is the same on every admitted period
\Rcite{\S\S5.1, 5.7}.
\end{description}

\paragraph{Labels and records.}
\begin{description}
\item[Label; anchor.] One entry of a canonical, error or covering list,
with its anchor, complete support, record and load
(Definition~\ref{def:records}). The anchor $o$ is the base point of the
chart $y_o$ and the index of the norms~\eqref{eq:canonical-norm},
\eqref{eq:regular-cap}; ``at $o$'' means anchored at $o$. A term with
several permissible anchors is split equally among them, each copy keeping
the complete support \Rcite{\S5.1}. A long record is a winding one.
\item[Complete support; read set.] The complete support adds to the
numerical arguments of a formula every site read by its masks, eligibility
tests, negative status queries and windows \Rcite{\S5.1}. The read set of a
prepared factor adds the windows of the spins and covariance entries it
uses, the $3M$ seed-status neighborhood and a halo \Rcite{\S C.4}; factors
with disjoint read sets factorize exactly \Rcite{Lemma~C.2}.
\item[Inventory; mandatory cover.] The inventory of a covering label is a
nonempty set of bonds of its support; the weight vanishes unless the
inventory consists of bad bonds ($r_e>t_j$). In~\eqref{eq:mandatory-cover}
a family counts only if its supports are disjoint (\emph{compatible}) and
its inventories partition the bad bonds; this sum is the covering gas
\Rcite{\S5.1, Def.~8.1}.
\item[Flag.] In R's step a flag is a new bad edge, as in ``no-flag
extension''; at the terminal layer a bond with $r_e>t/C_{\rm fl}$ is flagged
(Proposition~\ref{prop:R-endpoints}).
\end{description}

\paragraph{The sectors of a step.}
\begin{description}
\item[Profile; default; seed.] At every old edge R inserts
$1=G_e+(1-G_e)$, with $G_e$ smooth, equal to one for $r_e\le t/4$ and to
zero for $r_e\ge t/2$, and at every block the analogous decomposition for
$\abs{V_Y-\widehat m_Y}$ with thresholds $Wt,2Wt$ \Rcite{\S5.2, \S C.2}. A
selected complement $1-G$ is a primary seed, and every new bad edge is a
mandatory seed; an unselected factor $G$ is a default (edge, observation or
noise default).
\item[Component; core.] Seeds whose radius-$50M$ footprints meet form a
component; the spins within $3M$ of its seeds are frozen, the others form
the exterior. The core, or compulsory factor, $B_c$ \Rcite{eq.~(C.1)} of a
component contains its assigned rows minus the selected affine squares, the
stationary squares within $8M$, its tests and defaults within $14M$, and
normalization and determinant compensations. It obeys
$\abs{B_c}\le e^{-c_Lp^2s_c}$ \Rcite{eq.~(5.23)}, $s_c$ the number of
seeds, and is never expanded.
\item[Primary pattern; status query.] The primary pattern is the summation
index of the sector expansion: the selected edges and blocks and the new
seeds; it is fixed during the Gaussian integration \Rcite{\S C.1}. A status
query reads whether a seed or flag is present (positive) or absent
(negative, an absence test) at given sites; both answers are retained, and
a factor carries the answers it reads \Rcite{\S\S5.3, C.4}.
\item[Eligibility and compatibility tests.] An eligibility test is an
indicator inside a weight that decides whether the label may occur; a
compatibility test is a disjointness condition between labels. Both are
carried with the label \Rcite{\S5.1}.
\item[Ownership.] Frozen spins, numerical rows, stationary squares and
defaults are assigned to components within the distances $3M$, $5M$, $8M$,
$14M$; each object has at most one owner, and objects without one remain
separate factors \Rcite{\S C.1}.
\item[Principal chart; protector; alignment profile.] Exterior spins are
written $q_x=\exp(\xi_x)T_x$, $T_x=V_{[x]}$, $\abs{\xi_x}<\pi/4$
\Rcite{\S5.2}. A protector is a smooth cutoff in $\xi_x$, equal to one for
$\abs{\xi_x}\le\pi/2$ and vanishing from $\abs{\xi_x}=3\pi/4$, in particular
supported strictly inside $\abs{\xi_x}<\pi$; when a core or
another protected hard factor reads the coordinate, an alignment profile,
equal to one through $a_t$ and vanishing from $2a_t$, is attached as well.
Both remain attached \Rcite{\S5.2, \S C.2}.
\item[Masks; deleted and enabled rows.] The kinetic mask $m_e$
of~\eqref{eq:kinetic} enables ($m_e=1$) or deletes ($m_e=0$) the row
$(\ell_hdq)_e$; the graph mask $1_X$ restricts a term to
$\{r_e\le t_j:e\in X\}$.
\item[No-flag extension.] For a component with no new inventory, every
queried new status is set to ``no flag'', clipping becomes the identity and
every good new mask becomes one; the resulting analytic formula is extended
to graph gradients below $4t'$ and agrees with the true one on the new
regular mask \Rcite{\S5.2, Lemma~5.2}.
\item[Compensation tag.] It ties a compensating multiple of $S_o$ to its
quadratic packet, so that the cancellation is recorded before absolute
values are taken \Rcite{App.~B}.
\end{description}

\paragraph{Integration and estimates.}
\begin{description}
\item[Windows.] On the exterior $\xi=\mu+gZ$, with $Z$ centered Gaussian;
the covariance $C_s$ and the mean $\mu$ are built from inverses of the
exterior quadratic form on finite windows, the mean and inverse windows
\Rcite{eqs.~(5.18)--(5.19)}. The hole query is the $3M$ seed-status test
that decides which window sites are frozen.
\item[Energy ledger; rows.] The exact decomposition of the old kinetic and
observation energy minus the new kinetic energy into local rows
\Rcite{eq.~(5.15)}. A nonlinear row is a row minus its affine part, a
stationary row the square of the stationary residual, a kinetic tail a
kinetic row minus its truncation.
\item[Prepared factor; letter.] Every factor outside the cores, after the
pattern is fixed and $\xi=\mu+gZ$ is substituted; there are eight classes
\Rcite{\S5.3, \S D.1}, listed in Section~\ref{tool:sec:classes}. A prepared
factor is one plus a letter: $e^V-1$ for rows, ratio chains, the
Haar--Jacobian factor and tails, or the signed failure $G-1$ of an opened
default or chart profile.
\item[Envelope; score; failure test.] An envelope is a deterministic bound
on a prepared factor, such as $a_i$ or $(e_\alpha,I_\alpha)$ in
Lemma~\ref{lem:R-joint}. The score $S$ is the integration-by-parts weight
created by derivatives through hard factors \Rcite{eq.~(5.28)}; the score
bound is the bound $B$ on $\norm S_{L^4}$. A failure test is an opened
default or chart profile whose value is not one; $n$ failures have joint
probability at most $e^{-c_Lp^2n/M^{d_{\rm prim}}}$ \Rcite{eq.~(5.27)}.
\item[Reserve; mark.] A reserve is an exponentially small factor that pays
a power $g^{-d_k}$, of one of the four kinds of
Lemma~\ref{lem:R-reserve}(c); R also calls the energy bound of
\Rcite{Lemma~5.2} a reserve. In R's step the marked bits are the selected
old edges whose inventory is supplied by an old covering label
\Rcite{\S5.3}; a marked discrepancy is as in Lemma~\ref{lem:R-reserve}(d).
\item[Gaussian guard.] An even smooth cutoff $\abs{Z_x}\le c_Lp$ on the
read sites; its complement costs $e^{-c_Lp^2}$ (proof of
\Rcite{Lemma~5.5}).
\item[Hit sum; tree condition.] For majorants $a_\alpha$ with supports
$S_\alpha$, the hit sum at $x$ is
$\sum_{\alpha:x\in S_\alpha}a_\alpha e^{(B+2)s_\alpha}$; the tree condition
\Rcite{eq.~(5.29)} bounds its supremum by $\eta$, with
$\abs{S_\alpha}\le C_LM^2s_\alpha$ and $C_LM^2\eta\le\frac14$, and then
the rooted trees above a root of load $s$ sum to at most $e^s$
(Section~\ref{tool:sec:trees}). Section~\ref{sec:comparison} uses the
unweighted hit sum $\sup_x\sum_{\lambda\ni x}\norm{k_\lambda}_\infty$.
\item[Connected expansion.] The regrouping of R's step \Rcite{\S5.4}:
polymers without new inventory are resummed into the exponent, the others
into the new covering sum.
\end{description}

\paragraph{Terms with several senses.}
\begin{description}
\item[Color; component.] The three coordinates of the tangent chart
$y_o(x)\in\R^3$ are the tangent colors; the four Cartesian coordinates of
$q_x\in\R^4$, and of sources and fields, are components, indexed by $a$.
\item[Slot; row; seam.] A slot is one of the canonical slots~\eqref{eq:slots};
in Section~\ref{sec:spectral} only, a slot of a monomial is one of its
labeled factors (an insertion slot);
a row is a term of the energy ledger, a kinetic row $(\ell_hdq)_e$ or a row
of the initial gas; an axis seam is as in
Proposition~\ref{prop:R-endpoints}.
\end{description}
\endgroup

\emph{Example.} A label of the initial covering gas
(Definition~\ref{init:def:cover}) is a connected set $B$ of bad bonds. Its
weight reads the chords $r_f$, $f\in B$, and the kinetic rows near $B$,
whose masks query further bonds; the complete support $P_B$ contains the
endpoints of all of them. Its inventory is $B$, its record is the union of
the cubes of radius $M$ about the endpoints of $B$, joined along a spanning
tree, and its load is $C_0\abs B$.

\subsection{Results of \texorpdfstring{\cite{OpenAI_R}}{[R]} used in this paper}
\label{subsec:inputs-R}

\paragraph{Constants.}
Appendix~\ref{app:constants} fixes the order in which all constants are
chosen; it is the only complete list, and later sections refer to it. In
outline: the fixed data, among them the path weight $\sigma$ and the
derivative order $k=8$; then $L$; then $C_{\rm adm}$, the canonical caps
and the comparison weights; then the exponents; then $H$. A constant
written $C_L$ may depend on $L$, on the fixed data, on $C_{\rm adm}$, the
caps and the weights, and on the finitely many fixed exponents ($P_0$, $D$,
$\eta$) chosen before $H$. It does not depend on $H$, the layer, the depth,
the period or the coupling. Constants written $C_H$ may also depend on
$H$.

\begin{theorem}[{Preliminary mixing, \Rcite{Thm.~3.1}}]\label{thm:R-prelim}
There are constants $C,c,p>0$ such that, with
\begin{equation}
 \Xipre(\beta)=\exp\bigl[\pi\beta+C\sqrt{(1+\beta)\log(2+\beta)}\bigr],
 \label{eq:Xipre}
\end{equation}
the following holds for every $\beta\ge0$. On every unpinned rectangular
torus with sides at least $C\Xipre(\beta)$, and for all couplings
$0\le\beta_e\le\beta$, local observables $F,G$ supported on sets $A,A'$ at
distance $d$ satisfy
\[
 \abs{\Cov(F,G)}\le C(1+\beta+\abs A+\abs{A'}+d)^{20}\,L_FL_G\,
 e^{-cd/\Xipre(\beta)},
\]
where $L_F=\norm F_\infty+\max_x\mathrm{Lip}_x(F)$ uses the round
distance on $S^3$. The same bound holds on every unpinned free subgraph
(the bonds outside the subgraph are absent, and no spin is pinned), with
the ambient lattice distance. In the homogeneous model
($\beta_e=\beta$ for every bond) the periodic square measures have a
unique local limit. For the homogeneous square torus,
$0\le4\log Z_\beta(n,n)-\log Z_\beta(2n,2n)\le C(1+\beta)^pn^pe^{-cn/\Xipre(\beta)}$
for even $n\ge C\Xipre(\beta)$.
\end{theorem}

The exponent $\pi\beta$ in~\eqref{eq:Xipre} is sharp: it matches the
physical correlation length $\asymp\beta^{-1/2}e^{\pi\beta}$
(Theorem~\ref{thm:R-gap}). This is what allows the volume comparison of
Section~\ref{sec:volume} to work with the contraction $C/L$ of the
renormalization step.

\begin{theorem}[{Exact step and comparison, \Rcite{Thm.~5.1}}]
\label{thm:R-step}
For $\sigma,L,P_0,H$ chosen as above, consider densities of the
form~\eqref{eq:density} in the dihedral class of \Rcite{\S5.1}, with its
canonical caps, along ordinary histories. Integration against the
kernel~\eqref{eq:observation} maps such a density on layer $j$, with
admitted coupling $b$ and free history $h$, to a density of the same class
on layer $j-1$ with free history $h+1$, satisfying all the caps of
Section~\ref{subsec:R-framework}. Its coupling is
\begin{equation}
 b'=b+\alpha_h(\mathbf P)+\frac{\kappa_h(\mathbf P)}b+\Delta,
 \qquad\abs{\alpha_h}+\abs{\kappa_h}\le C_L,\qquad
 \abs\Delta\le C_LH_j^{-1.05}.
 \label{eq:coupling-step}
\end{equation}
The canonical map and the \emph{kicks} $\alpha_h,\kappa_h$ depend only on
$\mathbf P$ and $h$, not on $b$, the cutoffs, the errors, the covering gas
or the period. The output is a valid input for the next step if its
coupling $b'$ is admitted at layer $j-1$; R proves this for the
trajectories it uses \Rcite{\S7}, and Lemma~\ref{lem:admission} proves it
for ours. For two inputs on common label lists at the same layer,
\begin{align}
 u'&\le\varrho_R\,u+C_LH_j^{C_R}\eps_h+C_LH_j^{-b_*}\abs\lambda,
 \label{eq:R-shape}\\
 \abs{\lambda'-\lambda}&\le C_Lu+C_LH_j^{C_R}\eps_h+C_LH_j^{-b_*}\abs\lambda,
 \label{eq:R-coupling}
\end{align}
with a rate $\varrho_R\in(L^{-1},1)$, a fixed exponent $C_R$ and some
$b_*>0$ (these are \Rcite{eqs.~(5.12)--(5.13)}). The estimates hold in the
bulk and on all admitted periods.
\end{theorem}

The forcing $C_LH_j^{-b_*}\abs\lambda$ in~\eqref{eq:R-shape} is too weak
for our purposes; Lemma~\ref{lem:fine-forcing} replaces it by
$C_L(\log H_j)^D\abs\lambda/H_j$.

\begin{lemma}[{Joint Gaussian products, \Rcite{Lemma~D.1}}]\label{lem:R-joint}
Let $Z$ be a centered Gaussian vector with covariance
$0\le C\le c_{\rm cov}I$ (R writes $c_*$ for $c_{\rm cov}$),
indexed by scalar coordinates $x$ (vector coordinates are replaced by
their components).
Let $\abs{O_i}\le a_i$; let $R_\alpha=e^{Q_\alpha}-1$ with
$\abs{Q_\alpha(Z)}\le e_\alpha(1+\sum_{x\in I_\alpha}\abs{Z_x}^2)$,
$0<e_\alpha\le1$, satisfying
$\sup_x\sum_{\alpha:x\in I_\alpha}\sqrt{e_\alpha}\le(64c_{\rm cov})^{-1}$ and
$(2+4c_{\rm cov}\abs{I_\alpha})\sqrt{e_\alpha}\le\frac14\log(e_\alpha^{-1})$; let
$F_1,\dots,F_n$ be bounded factors with $\abs{\prod_jF_j}\le\one_E$ and
$\Prob(E)\le e^{-\tau n}$; and let $\norm S_{L^4}\le B$. Then
\[
 \E\Bigl|S\prod_iO_i\prod_\alpha R_\alpha\prod_{j=1}^nF_j\Bigr|
 \le B\prod_ia_i\prod_\alpha e_\alpha^{1/4}\,e^{-\tau n/2}.
\]
For $n=0$ the event $E$ is the whole space. The conclusion also holds for
ratio factors that satisfy, instead of the bound on $Q_\alpha$, the
\emph{direct envelope}
$\abs{R_\alpha}\le\sqrt{e_\alpha}\exp\{2\sqrt{e_\alpha}
(1+\sum_{x\in I_\alpha}\abs{Z_x}^2)\}$. The factors may be dependent.
\end{lemma}

In a step of R the integrand is split, before products are expanded,
into compulsory core factors and local \emph{prepared factors} of eight
classes \Rcite{\S5.3}, all functions of one Gaussian field; their
\emph{envelopes}, \emph{scores} and \emph{reserves} are defined in
Section~\ref{subsec:glossary}. Lemma~\ref{lem:R-joint} bounds their joint
products. The following lemma extends it to derivatives of fixed order and
to one marked discrepancy; it records how negative powers of $g$ are paid.

\begin{lemma}[{Fixed-order derivatives and reserves, \Rcite{Cor.~D.2}}]
\label{lem:R-reserve}
Let the factors of Lemma~\ref{lem:R-joint} carry integer loads $s\ge1$, with
total load $s_{\rm tot}$. Fix an integer $k$ and let $0<g<1$. Assume the
following.
\begin{enumerate}[label=\textup{(\alph*)}]
\item \emph{Expansion.} Each derivative of the product of order at most
$k$ is a sum of at most $C_k(1+s_{\rm tot})^{d_k}$ expressions to which
Lemma~\ref{lem:R-joint} applies. Each expression retains the original
factor indices, the envelopes $a_i,e_\alpha,I_\alpha$, the failure count
$n$ and the core loads; differentiated ratio factors may use the direct
envelope of Lemma~\ref{lem:R-joint}.
\item \emph{Score.} The score $S$ of every expression obeys
$\norm S_{L^4}\le B$ with $B\le C_kg^{-d_k}(1+s_{\rm tot})^{d_k}$, and an
expression containing none of the reserves in~\textup{(c)} obeys this bound
without the factor $g^{-d_k}$.
\item \emph{Reserves.} Every expression that needs the factor $g^{-d_k}$
contains at least one of the following four reserves:
\begin{enumerate}[label=\textup{(\arabic*)}]
\item a deterministic core factor bounded by $e^{-\kappa p^2s_c}$, with
$\kappa p^2/2\ge d_k\log(g^{-1})$;
\item a failure test, with $\tau/4\ge d_k\log(g^{-1})$;
\item a ratio factor, with $\log(e_\alpha^{-1})/8\ge d_k\log(g^{-1})$;
\item a deterministic exceptional factor with envelope $a_*\le e_*$, where
$0<e_*<1$ and $\log(e_*^{-1})/2\ge d_k\log(g^{-1})$.
\end{enumerate}
\end{enumerate}
Then every such derivative has a joint product majorant: the product of
the ordinary weights $a_i$, the core weights $e^{-\kappa p^2s_c/2}$, the
failure weights $e^{-\tau/4}$, the ratio weights $e_\alpha^{1/8}$ and the
exceptional weights $e_*^{1/2}$, times a fixed polynomial in
$1+s_{\rm tot}$. Moreover:
\begin{enumerate}[label=\textup{(\alph*)},start=4]
\item \emph{Marked discrepancy.} Mark one parameter or input discrepancy,
factor out its size, and give the remaining marked factor an envelope of
its own in place of its original one; this envelope need not be relative
to the original factor, which may vanish where the discrepancy does not.
If~\textup{(a)--(c)} hold after this replacement and all other envelopes
hold uniformly along the comparison or interpolation, then the same
conclusion holds with the size of the discrepancy as a factor.
\end{enumerate}
\end{lemma}

R verifies the hypotheses of Lemmas~\ref{lem:R-joint}
and~\ref{lem:R-reserve} for its eight classes of prepared factors in the
proof of its step theorem (\Rcite{\S5.3} and \Rcite{\S D.1}); this is
claim~\ref{hyp:conventions} of hypothesis~\ref{hyp:Rprime} below. Sections~\ref{sec:rg}
and~\ref{sec:sources} and their appendices verify them for the new factors
created by the inclined first step, the fine coupling forcing and the
sources.

\begin{theorem}[{Calibration, \Rcite{Thm.~6.1}}]\label{thm:R-calibration}
On the canonical orbit started from zero canonical interactions
(the nearest-neighbor initialization),
\[
 \alpha_h=-\gamma+O_L(\varrho_c^h),\qquad
 \kappa_h=-\frac{\gamma}{2\pi}+O_L(\varrho_c^h)
\]
for some rate $\varrho_c<1$, uniformly in the number of subsequent steps.
\end{theorem}

The limits $-\gamma=-(\log L)/\pi$ and $-\gamma/(2\pi)$ are the two-loop
coefficients of the $O(4)$ beta function for a change of scale by $L$.

\begin{proposition}[{Admission and shooting, \Rcite{Prop.~7.1, \S7.1}}]
\label{prop:R-shooting}
After increasing $H$ if necessary, every sufficiently large bare coupling
has a depth $N$ for which its nearest-neighbor trajectory is admitted and
ends in $I_H$. Conversely, for every $N\ge1$ and $h_0\in I_H$ there is a
bare coupling $\beta_N(h_0)$ whose admitted trajectory of depth $N$ ends
exactly at $h_0$. For these trajectories, uniformly in $N$ and the
terminal value,
\[
 N\log L=\pi\beta-\tfrac12\log\beta+O_{L,H}(1).
\]
For fixed $N$, the terminal coupling is a continuous function of the bare
coupling on every interval of bare couplings whose trajectories of depth
$N$ are strictly admitted; \cite{OpenAI_R} states this last assertion in
the text of \Rcite{\S7.1} (claim~\ref{hyp:continuity}).
\end{proposition}

\begin{theorem}[{Matched endpoints, \Rcite{Thm.~7.2}}]\label{thm:R-matching}
Let $N\ge K\ge1$ and consider two admitted nearest-neighbor trajectories
of depths $N$ and $K$ with the same terminal coupling $h_0\in I_H$. On a
common admitted terminal period $m$, write their endpoint densities as
$\rho_r=e^{v_rm^2}e^{X_r}\Xi_r$, $r=N,K$, on common label lists, with
$v_r$ independent of $m$. Then, with $C_H,d_H>0$ independent of
$N,K,h_0,m$,
\[
 \norm{X_N-X_K}_\infty\le C_Hm^2e^{-d_HK},\qquad
 \sup_x\sum_{\lambda:x\in P_\lambda}e^{As_\lambda}
 \norm{k_{N,\lambda}-k_{K,\lambda}}_\infty\le C_He^{-d_HK}.
\]
The endpoint class bounds hold uniformly. In the proof, the layer
discrepancies obey
$u_j+\abs{\lambda_j}\le C_{L,H}(1+K)^C\varrho_m^{K-j}$ for some rate
$\varrho_m<1$, where $C$ is the exponent of~\eqref{eq:R-shape}
(\Rcite{eq.~(7.6)}).
\end{theorem}

\begin{proposition}[{Endpoint laws, \Rcite{\S8}}]\label{prop:R-endpoints}
Let $\rho=e^{X}\Xi$ be the endpoint density (bulk scalar removed) of an
admitted ordinary trajectory on an admitted terminal period, at terminal
coupling in $I_H$, and let $\mu$ be the probability law it defines. Put
$t=t_0$ and $D(q)=\{e:r_e>t\}$, and let $v$ be the volume (the number of
sites) of the period. Then $\rho>0$ pointwise, and $\rho$ satisfies the
following data of \Rcite{\S8.1} (called (C1)--(C4) there; we rename them to
avoid a clash with the name C3), with constants uniform in the depth, the
period and the terminal coupling. For two such densities, the difference
bounds that complete (EP1) and (EP2), \Rcite{eqs.~(8.4), (8.7)}, follow from
Theorem~\ref{thm:R-matching}.
\begin{enumerate}
\item[(EP1)] Every covering support $P_\lambda$ lies in a connected graph
with at most $R_Hs_\lambda$ vertices, and the activities obey the
cap~\eqref{eq:mandatory-cover} at layer $0$, with $A=64$ (so the
requirement $A\ge16$ of \Rcite{\S8.1} holds).
\item[(EP2)] Changing $n$ spins changes $\log\rho$ and $X$ by at most
$B_Hn$.
\item[(EP3)] $X(q)\le\eps_Hv-c_*H\sum_e\min(r_e^2,t^2)$ with $c_*>0$
independent of $H$, and on the cap
$\{\abs{q_x-\mathbf 1}\le cH^{-1/2}\ \forall x\}$ one has
$D(q)=\varnothing$ and $X\ge-\eps'_Hv$; here $\eps_H,\eps'_H=o(Ht^2)$.
\item[(EP4)] $\mu$ is translation invariant and reflection positive at the
axis seams separating blocks, that is, for the reflections in the lattice
lines parallel to a coordinate axis whose reflection exchanges the two
halves of the block partition at every layer (\Rcite{\S\S8.1, 8.8}; these
are the seams used to reflect lattice tiles); moreover $t\to0$,
$t^{-1}\le\operatorname{poly}(H)$ and $Ht^2/(\log H)^2\to\infty$ as
$H\to\infty$.
\end{enumerate}
Here $R_H,B_H$ are polynomial in $H$. \cite{OpenAI_R} verifies these data
in the text of \Rcite{\S8.8} (claim~\ref{hyp:endpoint-data}). Moreover, let $C_{\rm fl}\ge1$ be the fixed
constant called $C_1$ in \Rcite{eq.~(8.14)}, and call the bonds of
$\widehat D(q)=\{e:r_e>t/C_{\rm fl}\}$ \emph{flagged}. Then
$\mu\{J\subset\widehat D\}\le e^{-cHt^2\abs J}$ for every set $J$ of bonds,
with $c>0$ fixed after $C_{\rm fl}$ (joint rarity, \Rcite{Lemma~8.3}), and
an $L_0$-Lipschitz map from the boundary of the unit square to $S^3$
extends measurably to the square with Lipschitz constant $C(1+L_0)^{3/2}$
(\Rcite{Lemma~8.4}).
\end{proposition}

\begin{theorem}[{The full gap, \Rcite{Thm.~1.1, Cor.~1.2, Thm.~9.2, Prop.~10.2}}]\label{thm:R-gap}
There are $\beta_0,c,C$ such that
\begin{equation}
 c\sqrt\beta\,e^{-\pi\beta}\le m_{\rm lat}(\beta)\le C\sqrt\beta\,e^{-\pi\beta},
 \qquad\beta\ge\beta_0 .
 \label{eq:R-gap}
\end{equation}
For every $\beta>0$, $m_{\rm lat}(\beta)\ge c\exp\{-\pi\beta-C\sqrt{(1+\beta)\log(2+\beta)}\}>0$.
Moreover, for $L$, $P_0$ and $H$ chosen as above, there are finite $N_0$
and $M_{\rm gap}$ such that, for every $N\ge N_0$ and $h_0\in I_H$, the bare
coupling $\beta_N(h_0)$ of Proposition~\ref{prop:R-shooting} satisfies
\begin{equation}
 \frac{\log2}{M_{\rm gap}L^N}\le m_{\rm lat}(\beta_N(h_0))\le\frac{\log8}{L^N}
 \label{eq:R-gap-depth}
\end{equation}
(\Rcite{Thm.~9.2, Prop.~10.2}; \Rcite{Thm.~1.1} states this for one
fixed choice of $L$ and $H$; see claim~\ref{hyp:uniformity}).
\end{theorem}

\subsection{Results of \texorpdfstring{\cite{OpenAI_C3}}{[C3]} used in this paper}
\label{subsec:inputs-C3}

Rotation invariance and the identification of the limit at all couplings
use one \emph{inclined} first blocking. Let
\[
 O_+=\frac15\begin{pmatrix}3&-4\\4&3\end{pmatrix},\qquad O_-=O_+^T,\qquad
 c=(\tfrac12,\tfrac12),
\]
so that $O_\pm$ are rotations by $\pm\thetastar$ with $\cos\thetastar=3/5$.
For $O\in\{O_+,O_-\}$ and $Y\in\Z^2$, the inclined cell of side $l=5L$ is
$\cB^O_Y=(c+lOY+O[-l/2,l/2)^2)\cap\Z^2$, with the weights obtained by
sampling the same product bump in the rotated coordinates. The results we
need are stated in \cite{OpenAI_C3} for both the ordinary and the inclined
geometry. Parts (ii) and (iii) below concern only real scalar fields, so
they apply componentwise: to the three tangent colors of the $S^3$ chart,
and to the four components of $\R^4$-valued fields. Part (i) is geometric,
except for the two mean-error bounds. \cite{OpenAI_C3} proves these for
spins on $S^2$; for spins on $S^3$ in the inclined cells they are
Lemma~\ref{appD:lem:mean}(ii)--(iii), with $C$ fixed before $L$.

\paragraph{Norms for the scalar interface.}
\phantomsection\label{scalar:norms}
The following conventions specify the norms in
Theorem~\ref{thm:C3-scalar} and in comparisons of its full scalar data.
For $\epsilon>0$ let
\[
 \Omega_\epsilon=\{p\in\C^2:
   |\operatorname{Re}p_\mu|<\pi+\epsilon,
   |\operatorname{Im}p_\mu|<\epsilon,\ \mu=1,2\}.
\]
These are overlapping charts of the complex momentum torus; symbols are
glued across their real faces by the appropriate alias relabeling.
Choose a common width $\epsilon_*>0$ for the free precisions, elliptic
lifts, prediction and kinetic completions before $L$. For the conditional covariance
allow a width $\epsilon_C(L)>0$ after $L$ is fixed, uniform in the history.
Put $\epsilon_L=\frac14\min\{\epsilon_*,\epsilon_C(L)\}$, so the full
data are analytic on a larger strip than the retained
$\Omega_{\epsilon_L}$. The widths are chosen once for the prescribed
finite inventory below, not reduced at each RG step. Define
\[
 \norm F_{\rm an}
   :=\sup_{p\in\Omega_{\epsilon_L}}\norm{\widehat F(p)}_{\rm op},\qquad
 \norm F_{\rm an}^{[4]}
   :=\max_{|\alpha|\le4}\sup_{p\in\Omega_{\epsilon_L/2}}
                     \norm{\partial_p^\alpha\widehat F(p)}_{\rm op}.
\]
For a scalar symbol the operator norm is absolute value. Cauchy estimates
give $\norm F_{\rm an}^{[4]}\le C_L\norm F_{\rm an}$. The uniform precision
and lift bounds hold on the wider, $L$-independent strip, so restricting
them to $\Omega_{\epsilon_L}$ does not introduce an $L$ dependence in their
stated constants. Bounds for the conditional covariance and for unscaled
phase-matrix norms may have prefactors $C_L$.

For a block-periodic operator use its Fourier--Bloch matrix with only the
current cell's $l^2$ fine-site phases, and the fixed edge/stack slots,
as internal indices. Use counting inner products in the phase basis.
Equivalently the inclined aliases are
$k_\alpha=O(p+2\pi\alpha)/l$,
$\alpha\in\Z^2/(lO^T\Z^2)$, with fine fiber norm
$l^2\sum_\alpha|u_\alpha|^2$ and coarse norm $|v|^2$; adjoints retain
these factors. In an orthonormal phase basis analytic adjoints mean
$\widehat F^*(p)=\overline{\widehat F(\bar p)}^T$.
Integer and centered origins differ by the prescribed translation phases.
The phase space is not enlarged to include all microscopic phases of a
history. Thus phase-norm conversion constants can depend on $L$, but not
on the history length.

For a spatial kernel define its exponential displacement moments by
\begin{align*}
 \mathcal R_{a,m}(F)&=\sup_x\sum_y
  e^{a d_F(x,y)}(1+d_F(x,y))^m\norm{F(x,y)}_{\rm op},\\
 \mathcal C_{a,m}(F)&=\sup_y\sum_x
  e^{a d_F(x,y)}(1+d_F(x,y))^m\norm{F(x,y)}_{\rm op}.
\end{align*}
and $\norm F_{a,m}^{\rm rc}=\max\{\mathcal R_{a,m}(F),
\mathcal C_{a,m}(F)\}$. For same-resolution convolution kernels
$d_F(x,y)=|x-y|_1$ in their current lattice frame. For $P$, the fine-output
stack and the conditional covariance, use physical positions in coarse
units: $d_P(x,Y)=|x-x_Y|_1/l$ and $d_C(x,y)=|x-y|_1/l$, with the same
convention for edge positions. Coarse stack slots use coarse lattice units.
Fix the exponential weights already reserved for these scalar kernel
estimates: write $a_F=a_{\rm fr}>0$ for the uniform free kernels and
$a_C=a_C(L)>0$ for the conditional covariance. The latter and its bounds
may depend on $L$. Polynomial moments are measured at the smaller weight
$a_F/2$, since
$(1+d)^{128}e^{-a_Fd/2}$ is bounded. The existing coefficient-weight
slot $2\sigma$ for prediction rows is retained separately; this reduction
does not replace the coefficient exponent $\sigma$.
For the connected canonical coefficient sums retain, for every positional
kernel, the reserved coefficient-weight slot
$a_{\rm can}=32\sigma$, with moment order zero. This is a sufficient
explicit choice in the existing requirement that $\sigma$ be small for
the finitely many free-kernel convolutions, fixed before $L$.
Indeed at most six external fields require at most six joining-tree
paths; the row-to-coefficient weight is $2\sigma$, and the inclined
coordinate distortion is at most $7/5$, so $12(7/5)\sigma<32\sigma$.
These coefficient slots are retained, not replaced by the possibly
smaller covariance moment weight $a_C(L)/2$. Their covariance bounds may
have prefactors $C_L$; no uniform-before-$L$ covariance size is asserted.
The paragraph ``A common strip for the conditional covariance'' after
Theorem~\ref{thm:C3-scalar} shows that the width $\epsilon_C(L)$ may be
taken independent of $L$, and that the conditional covariance and its
history differences decay at a rate $b_C$ independent of $L$; this is what
the slot $a_{\rm can}=32\sigma$ requires.
The remaining exponential margin also absorbs polynomial factors:
$(1+d)^{128}e^{12(7/5)\sigma d}\le C_{\sigma,128}e^{32\sigma d}$.

\begin{center}\small
\begin{tabular}{@{}p{.40\textwidth}ccc@{}}
\toprule
Scalar kernel & Fine differences & Momentum jets & Moments\\
\midrule
$K,K',B,B',B^{-1},(B')^{-1},\ell,\ell'$ & $0$ & $|\alpha|\le4$ & $0\le m\le128$\\
$P$ & $s=0,1,2$ & $|\alpha|\le4$ & $0\le m\le128$\\
Conditional $C$ & $0$ & $|\alpha|\le4$ & $0\le m\le128$\\
Fine-output $\mathcal M_f$ & $s=0,1,2$ & $|\alpha|\le4$ & $0\le m\le128$\\
Coarse slots $\mathcal M_c$, $\mathcal N$ & $0$ & $|\alpha|\le4$ & $0\le m\le128$\\
\bottomrule
\end{tabular}
\end{center}
Here each order $s$ includes every ordered choice of fine coordinate
directions. This is a sufficient finite inventory, not a claim of
minimality. The uniform row bounds are applied to
$l^s\nabla_f^sP$ and $l^{s+1}\nabla_f^s\mathcal M_f$; the corresponding
column normalizations are $l^{s-2}$ and $l^{s-1}$, respectively.
The column bounds follow by summing the $l^2$ fine phases. Momentum jets
are supplied by the fixed Cauchy reduction above; they are not field jets.
The eight normalized field directions contribute at most $64$
displacement powers. At most four Wick vertices, allowing degree seven
for a Taylor remainder, contribute at most $28$ field-slot path factors; affine
extraction and the polynomial coefficient weight contribute two each.
Thus $96<128$ is a conservative bound on the needed displacement degree
(\Rcite{eqs.~(5.7), (5.31)--(5.32)}).
Load and placement polynomials are still paid from support exponents.

For fixed observation geometry and the chosen auxiliary rules, let
\[
 \mathfrak D=(K,K',B,B',B^{-1},(B')^{-1},\ell,\ell',P,C,
                    \mathcal M,\mathcal N),
\]
and let $\mathscr U$ be this list with $\mathcal M$ split into its fine
and coarse output slots. For $\Delta F=F_2-F_1$ define one discrepancy
\[
\begin{split}
 \mathrm d_{{\rm sc},L}(\mathfrak D_1,\mathfrak D_2)
 &=\max_{F\in\mathscr U}
   \bigl\{\norm{\Delta F}_{\rm an}
          +\norm{\Delta F}_{a_F,0}^{\rm rc}
          +\norm{\Delta F}_{a_F/2,128}^{\rm rc}
          +\norm{\Delta F}_{a_{\rm can},0}^{\rm rc}\bigr\}\\
 &\quad+\max_{0\le s\le2}
   \bigl\{l^s\mathcal R_{a_{\rm fr}/2,128}(\nabla_f^s\Delta P)
       +l^{s+1}\mathcal R_{a_{\rm fr}/2,128}
                                  (\nabla_f^s\Delta\mathcal M_f)
       +l^s\mathcal R_{2\sigma,0}(\nabla_f^s\Delta P)\bigr\}.
\end{split}
\]
The maximum also includes the finitely many coordinate choices for each
$s$. Geometry, $Q$, the centers and the fiber identifications are common
in a common ordinary-step comparison. The derived window kernels are
controlled by Corollary~\ref{cor:window-difference}; they are not additional
Fourier symbols in $\mathfrak D$. Massless $K^{-1}$ is not in this bounded
analytic tuple. These conventions specify the existing analytic and
exponential hypotheses, rather than replacing them by real-momentum
moments. The extra moments use one fixed loss of exponential weight, and
the analytic jets one fixed loss of strip width.

The source definitions are \Ccite{Prop.~4.3, eq.~(4.3) and its proof}
and \Rcite{App.~A.1, Lemma~A.1}; the fine-difference and stack bounds are
\Rcite{eq.~(4.3), Lemma~4.2} and \Ccite{Props.~4.3--4.4}.

\begin{theorem}[{Inclined scalar family, \Ccite{Lemma~4.1, Cor.~4.2, Props.~4.3--4.4}}]
\label{thm:C3-scalar}
For every dyadic $L\ge L_0$ the following hold.
\begin{enumerate}[label=(\roman*)]
\item The inclined cells partition $\Z^2$, have exactly $l^2$ sites, are
connected, and have no fine sites on their boundaries; every site of a cell
is joined to its central region by a path in the cell of length at most
$Cl$. Quarter turns about cell centers preserve the blocking, and
reflection in a fine coordinate axis exchanges $O_+$ and $O_-$. For every
field of unit spins and every
tag, $\abs{m_Y-\widehat m_Y}\le(C/l)\sum_{e\subset\cB_Y}r_e$; if all chords
in the cell are at most $T_j=H_j^{-0.49}$ and $H\ge H_0(L)$, then
$\abs{m_Y-\widehat m_Y}\le C_LT_j^2$.
\item A history is ordinary, or consists of one inclined observation
followed by ordinary ones. For every history the free precision $K_h$ obeys
$c\widehat\Delta\le K_h\le C\widehat\Delta$, where
$\widehat\Delta(p)=4\sum_{\mu=1}^2\sin^2(p_\mu/2)$ is the symbol of the
lattice Laplacian, and $K_h-\widehat\Delta=O(\abs p^4)$; it has an analytic
edge lift $K_h=d^*B_hd$ with $cI\le B_h\le CI$. The prediction $P$ and
covariance $C_h$ of a step of side $l\in\{L,5L\}$ satisfy $KP=Q^*K'$,
$I-QP=K'$, and
$\sup_x\sum_Ye^{c\dist(x,Y)/l}\abs{\nabla_f^sP(x,Y)}\le C_sl^{-s}$; $P$
preserves constants and centered affine fields. If two histories share
their last $r$ ordinary observation steps, with the same ordinary $Q$ in
these steps and identified output coordinates, then, in the analytic norm
on $\Omega_{\epsilon_L}$ defined above,
$\norm{K_{h_1}-K_{h_2}}_{\rm an}\le C(A_0/L^2)^r$, and the differences of
the lifts and of their inverses obey the same bound. When the two histories
are followed by a common next ordinary observation, the differences of $P$
and $C_h$ obey the same bound with a prefactor $C_L$.
\item There are a common $c_0>0$ and analytic edge operators $\ell_h$ with
$\mathsf A_h=(\sqrt{c_0}I,\ell_h)^T$, $X_h=\mathsf A_hd$,
$X_h^*X_h=K_h$, and maps $\mathcal M,\mathcal N$ with
$\mathcal M^*\mathcal M+\mathcal N^*\mathcal N=I$, $\mathcal NX'=0$,
$\mathcal M^*(Xu,V-Qu)=X'V$ and $\mathcal MX'=(XP,I-QP)$. The fine-output
part of $\mathcal M$ has row bound $C/l$, column bound $Cl$, and first and
second fine-difference row bounds $C/l^2$ and $C/l^3$; all kernels have
exponential moments, and the coarse slots have bounded row and column
norms. At the empty history one may take $\ell=\sqrt{1-c_0}\,I$. For a common next
ordinary step, every history difference carries the factor $(A_0/L^2)^r$,
with a prefactor $C_L$. Ordinary histories have the full square symmetry;
an inclined history has $C_4$ covariance, and reflection transports it to
the mirror history.
\end{enumerate}
The constants $L_0,A_0,c,C,C_s$ do not depend on $L$; the prefactors
written $C_L$ may. The analytic jets and displacement moments in the
finite inventory above retain the same history factor. In particular,
for a common next ordinary step,
\[
 \mathrm d_{{\rm sc},L}(\mathfrak D_{h_1},\mathfrak D_{h_2})
       \le C_Lr_0^r,\qquad r_0=A_0/L^2<1.
\]
The fixed-$L$ phase and covariance norm bounds in this discrepancy do not
replace the explicitly uniform row and fine-difference bounds in
parts (ii)--(iii).
\end{theorem}

\paragraph{A common strip for the conditional covariance.}
\label{con:strip}
The coefficient slot $32\sigma$ above is fixed before $L$. We show that the
covariance admits that order of choices, using only the bump of
Section~\ref{subsec:R-framework} and the precision and history bounds of the
scalar input. Write $O=I$ or $O_\pm$, $k_\alpha=O(p+2\pi\alpha)/l$ for the
$l^2$ aliases $\alpha\in\Z^2/(lO^T\Z^2)$, and
$D_\alpha=\widehat\Delta(k_\alpha)$ at real $p$. Let $w=w_Y$ be the weights
of one cell, in coordinates $x$ with an integer origin near the cell, and
$q_\alpha(p)=\sum_xw(x)e^{-ik_\alpha\cdot x}$. In orthonormal fine
coordinates $l u_\alpha$ the observation is the row $l^{-1}q$, so the
conditional Gaussian has the precision
$\mathcal A(p)=\operatorname{diag}_\alpha K_h(k_\alpha)+l^{-2}q^\sharp(p)q(p)$,
$q^\sharp(p)=\overline{q(\bar p)}^T$.

By Section~\ref{subsec:R-framework}, $w\ge0$, $\sum_xw(x)=1$, and $w$ is
supported in the square of half-side $0.14\,l$ about the cell center $x_0$,
rotated by $O$; smooth sampling gives $w\le C_w/l^2$, as in the proof of
Lemma~\ref{appD:lem:mean}(ii). Two points of the support differ by less
than $0.4\,l$, hence never by a nonzero vector of $lO\Z^2$. As
$\alpha\mapsto e^{-2\pi i\alpha\cdot O^Tz/l}$ is a character of
$\Z^2/(lO^T\Z^2)$, trivial exactly when $z\in lO\Z^2$, summing over the
aliases gives, for real $p$ and $\eta$,
\[
 \sum_\alpha\bigl|q_\alpha(p+i\eta)\bigr|^2
 =l^2\sum_xw(x)^2e^{2(O\eta)\cdot x/l}\le C_we^{C|\eta|},
\]
since $|x|\le Cl$ on the support; the first derivatives in $p$, which
replace $w(x)$ by $w(x)\,O^Tx/l$, obey the same bound. At real $p$ in the
principal cube, $|k_0\cdot(x-x_0)|\le(\sqrt2\pi/l)(0.14\sqrt2\,l)=0.28\pi$ on
the support, so
$|q_0|\ge\sum_xw(x)\cos(k_0\cdot(x-x_0))\ge\cos(0.28\pi)>\frac12$.
For such $p$ every nonprincipal alias has $D_\alpha\ge cl^{-2}$, since
$\alpha-lO^Tn$ is a nonzero integer vector for every $n\in\Z^2$, so some
coordinate of $p+2\pi(\alpha-lO^Tn)$ has magnitude at least $\pi$. With the
bounds on $q$, $|y_0|^2\le C(|qy|^2+\sum_{\alpha\ne0}|y_\alpha|^2)$ for every
$y=(y_\alpha)$, whence $\mathcal A(p)\ge cE$ for
$E=\operatorname{diag}(D_\alpha+l^{-2})$.

The uniform analytic bounds of the free precisions on the strip of width
$\epsilon_*$ and $\nabla K_h(0)=0$ give
$|\nabla K_h(k)|\le C\sqrt{\widehat\Delta(k)}$ at real $k$. Taylor
expansion at $k_\alpha$ in direction $iO\eta/l$ bounds each diagonal change
by $C(|\eta|\sqrt{D_\alpha}/l+|\eta|^2/l^2)\le C|\eta|E_{\alpha\alpha}$ for
$|\eta|\le\min\{1,\epsilon_*\}$, and the change of the rank-one term by
$Cl^{-2}|\eta|$. Hence
$\|E^{-1/2}(\mathcal A(p+i\eta)-\mathcal A(p))E^{-1/2}\|\le C|\eta|$. Fix
$\eta_0\in(0,\min\{1,\epsilon_*\}]$ with $C\eta_0\le c/2$. A Neumann series
gives $\|\mathcal A(p+i\eta)^{-1}\|\le Cl^2$ for $|\eta|\le\eta_0$, uniformly
in the history. In the norm convention of the paragraph ``Norms for the
scalar interface'' only the width $\epsilon_C(L)$ of the conditional
covariance may depend on $L$; by what was just shown, $\epsilon_C(L)=\eta_0$
is admissible, and then $\epsilon_L=\epsilon_0:=\frac14\min\{\epsilon_*,\eta_0\}$
does not depend on $L$. For a common next ordinary step the observation is
unchanged. If $|\operatorname{Im}p_\mu|<\epsilon_0$, the points $k_\alpha$
have imaginary parts of size at most $\sqrt2\epsilon_0/l$, so they lie in
$\Omega_{\epsilon_0}$, where Theorem~\ref{thm:C3-scalar}(ii) bounds the
difference of the two free precisions by
$C(A_0/L^2)^r$.\footnote{This reads the norm convention as allowing the
history bound of Theorem~\ref{thm:C3-scalar}(ii) on $\Omega_{\epsilon_0}$.
If that bound is available only on an $L$-dependent strip, Hadamard's
three-lines theorem, applied in each fine momentum variable between the real
axis and the strip of width $\epsilon_*/2$ on which the free precisions are
uniformly bounded, still bounds their difference at the points $k_\alpha$,
whose imaginary parts are at most $\sqrt2\epsilon_0/l$, by $C(cA_0/L^2)^r$
with $c$ independent of $L$, since the loss in the exponent is $O(1/l)$ per
step. Only the constant $A_0$ of the history factor changes, and
$L\ge cA_0$ is needed; the rate $b_C$ is unchanged.} The resolvent
identity gives $\|\Delta\mathcal A^{-1}\|\le Cl^4(A_0/L^2)^r$ there.

The alias change of basis has entries $l^{-1}e^{i k_\alpha\cdot x}$ for cell
representatives $|x|\le Cl$; it is unitary on the real cube, tilting
multiplies its rows by $e^{-O\eta\cdot x/l}$, and in the integer phase basis
the matrix is periodic by alias relabeling. Shifting the contour to
$|\operatorname{Im}p_\mu|=b_C:=\epsilon_0/2$ gives entry decay
$C_Le^{-b_C|Y-Y'|_1}$ for the covariance, and with the factor
$(A_0/L^2)^r$ for its history difference; $b_C$ depends only on the data of
item~(1) of Appendix~\ref{app:constants}. Physical distance in coarse units
is at most $C+(7/5)|Y-Y'|_1$. Choose $32\sigma(7/5)<b_C$, as required there,
and sum over the $l^2$ phases. This proves the row and column estimates
and the same history difference bound, with an exponential margin for any
fixed displacement moment. Only the prefactors may depend on $L$.

\subsection{The Osterwalder--Schrader reconstruction}\label{subsec:OS}

We use the reconstruction theorem of \cite{OS75} for a finite multiplet of
Hermitian scalar fields (see also~\cite[Ch.~19]{GlimmJaffe87}). Let $\Sch_0((\R^2)^n)$ be the Schwartz functions
vanishing with all derivatives on every coincidence hyperplane
$\{x_i=x_j\}$, $i\ne j$.

\begin{theorem}[{\cite[\S IV.1]{OS75}}]\label{thm:OS}
Let $G=\{G^{\mathbf a}_n\}$, $\mathbf a\in\{1,2,3,4\}^n$, be
distributions on $\Sch_0((\R^2)^n)$ that are Euclidean covariant,
symmetric under permutations, real, reflection positive and clustering,
and satisfy the linear growth condition
$\abs{G_n^{\mathbf a}(F)}\le\alpha_0(n!)^{\beta_0}\gamma_0^n\abs F_{sn}$
for some $\alpha_0,\beta_0,\gamma_0,s$ and a Schwartz norm $\abs\cdot_r$.
Then $G$ is the Euclidean continuation of a unique local, Poincar\'e
covariant Wightman theory of four Hermitian scalar fields with positive
Hilbert space, spectrum condition and a unique vacuum.
\end{theorem}

\subsection{Hypotheses}\label{subsec:hypotheses}

\makeatletter
\newcommand{\sethyplabel}[2]{\protected@edef\@currentlabel{#1}\phantomsection\label{#2}}
\makeatother

R and C3 are unrefereed manuscripts generated by an AI model and released
by OpenAI as candidate results. The results of this paper are conditional
on Hypotheses~\ref{rem:status}; every other step of the
argument is proved here, or is a classical result such as
Theorem~\ref{thm:OS}. Table~\ref{tab:inventory} lists every item of R and
C3 that the paper cites, with the content used, its points of use and one
of the following types: \emph{S}, a numbered statement or a display inside
one; \emph{Def}, a definition or convention, which asserts nothing;
\emph{P}, a numbered display or a passage inside a proof (R's
Sections~5.2--5.7 are the proof of \Rcite{Thm.~5.1}); \emph{T}, an
assertion of the running text outside any proof; \emph{A}, a citation that
attributes an argument proved in this paper, which is not an input.

\begin{hypotheses}\label{rem:status}\mbox{}\par\nobreak
\begin{enumerate}[leftmargin=3.4em,labelwidth=3em,labelsep=0.4em,align=left]
\item[\textup{(H$_{\rm R}$)}]\sethyplabel{\textup{(H$_{\rm R}$)}}{hyp:R}
\emph{Stated results of R.} The items of R of type S in
Table~\ref{tab:inventory} hold as stated, with the definitions of the items
of type Def. They are the results restated in
Section~\ref{subsec:inputs-R} and further lemmas of R cited in
Sections~\ref{sec:rg}--\ref{sec:spectral} and the appendices; among the
latter, \Rcite{Lemmas~5.2--5.5} are stated inside the proof of R's step
theorem.
\item[\textup{(H$'_{\rm R}$)}]\sethyplabel{\textup{(H$'_{\rm R}$)}}{hyp:Rprime}
\emph{Proofs of R.} The items of R of types P and T in
Table~\ref{tab:inventory} hold as asserted in R, and so do the claims
\ref{hyp:construction}--\ref{hyp:minor} below. The appendices run the
construction in the proof of \Rcite{Thm.~5.1} again, for the quarter-turn
class, for rectangular and sheared periods, for one inclined first step,
for a marked coupling and for sources; each lists the passages of R that it
replaces, and claim~\ref{hyp:construction} covers the rest.
\item[\textup{(H$_{\rm C3}$)}]\sethyplabel{\textup{(H$_{\rm C3}$)}}{hyp:C3}
\emph{Inputs from C3.} The items of C3 of types S, Def and P in
Table~\ref{tab:inventory} hold as stated in C3: the geometric part of
\Ccite{Lemma~4.1} and \Ccite{Props.~4.3--4.4}, restated in
Theorem~\ref{thm:C3-scalar} and applied componentwise as C3 states
\Ccite{\S4}, and the facts from the proof of \Ccite{Prop.~4.4} listed in
the table. C3 proves the mean-error bounds of \Ccite{Lemma~4.1, Cor.~4.2}
for spins on $S^2$; we prove the bounds for $S^3$
(Lemma~\ref{appD:lem:mean}). All other citations of C3 are of type~A.
\end{enumerate}

The claims below concern passages of R that contain no numbered statement.
Each names the passage and the results of this paper that use the claim.
\begin{enumerate}[label=\textup{(R\arabic*)},ref=\textup{(R\arabic*)},leftmargin=*,itemsep=2pt]
\item\label{hyp:construction} \emph{The step construction.} The
construction in the proof of \Rcite{Thm.~5.1} is correct. Each of its stages
uses only the stated hypotheses of the results of R that it invokes, the
input class of \Rcite{\S5.1} and the free data of \Rcite{\S4, App.~A},
apart from the features named in \ref{hyp:dihedral}--\ref{hyp:fluctuation};
hence the stages that the appendices do not replace hold, with the same
displays, for the quarter-turn class, on the listed periods, after one
inclined first observation, with a marked coupling; for source-extended
densities, the stages of \Rcite{\S\S5.2--5.7} outside the passage table of
Appendix~\ref{app:sources} act on the source-free part only, as proved in
Lemma~\ref{appF:lem:source-free-stages}.
\emph{Passage:} \Rcite{\S\S5.2--5.7, Apps.~C, D.1}. \emph{Used in:}
Theorems~\ref{thm:C4-step}, \ref{thm:source-step};
Propositions~\ref{prop:rectangles}, \ref{prop:inclined-step};
Lemma~\ref{lem:fine-forcing}; Appendices~\ref{app:C4}--\ref{app:sources}.
\item\label{hyp:conventions} \emph{Conventions of the step.} The profiles,
principal coordinates, protectors, alignment profiles, ownership table and
cores of R, its eight classes of prepared factors, and its verification of
the hypotheses of Lemmas~\ref{lem:R-joint}--\ref{lem:R-reserve} for these
classes are as described in its running text. \emph{Passage:}
\Rcite{\S\S5.2--5.4, App.~C, \S D.1}. \emph{Used in:}
Section~\ref{tool:sec:classes}; Lemmas~\ref{appC4:lem:cores},
\ref{appD:lem:core}, \ref{appD:lem:joint};
Proposition~\ref{prop:source-envelopes}; \S\S\ref{appE:sec:covering},
\ref{appF:sec:geometry}.
\item\label{hyp:initialization} \emph{Initialization.} R's proofs use the
nearest-neighbor initialization only through the exact representation of
the nearest-neighbor density in the class~\eqref{eq:density}, the initial
covering cap, the continuity of the covering weights in the bare coupling,
and covariance under the lattice symmetries. \emph{Passage:} \Rcite{\S7.1}
(the first three) and \Rcite{\S5.1} (covariance); proofs of
\Rcite{\S\S5, 7, 8}. \emph{Used in:} Lemma~\ref{init:lem:cover}, and through
it every application of Theorems~\ref{thm:R-step}, \ref{thm:R-matching},
\ref{thm:R-gap} and Propositions~\ref{prop:R-shooting},
\ref{prop:R-endpoints} to runs started from
Definition~\ref{init:def:cover}.
\item\label{hyp:dihedral} \emph{Spatial symmetry in the step.} In
\Rcite{\S\S4--5, Apps.~A--C} the dihedral group enters only in the three
ways listed at the start of Appendix~\ref{app:C4} (the commutant argument
for affine Hessians, the two-$G$ cancellation in \Rcite{Lemma~B.1}, and
orbit averaging of lists and masks), and through the evenness and parity
cancellations treated in Section~\ref{appC4:sec:parity}. \emph{Passage:}
\Rcite{\S5.1}, proof of \Rcite{Lemma~5.4}, \Rcite{App.~B}. \emph{Used in:}
Theorem~\ref{thm:C4-step}; Lemmas~\ref{appC4:lem:commutant},
\ref{appC4:lem:fixed-norm}, \ref{appC4:lem:phases}, \ref{appC4:lem:masks},
\ref{appC4:lem:parity}; every ordinary step of an inclined run.
\item\label{hyp:free-data} \emph{Symmetry of the free data.} R's ordinary
free data (the kernels of \Rcite{Lemmas~4.1--4.2, A.1--A.2}) and the
auxiliary rules of its step are covariant under the whole square group
$D_4$; R and C3 choose $c_0$ below a uniform lower bound of the lifted
precision, so one $c_0$ serves both block geometries. \emph{Passage:}
proofs of \Rcite{Lemmas~4.1, 4.2, A.1} and \Ccite{Prop.~4.4};
\Rcite{\S5.1}. \emph{Used in:} \eqref{eq:kinetic};
Definitions~\ref{def:C4-class}, \ref{cmp:def-ordinary};
Theorem~\ref{thm:C4-step}; Lemma~\ref{appD:lem:rules}.
\item\label{hyp:order-count} \emph{The order count.} The order count in the
proof of \Rcite{Lemma~5.4} (which slots occur at total orders two to four,
and that no cubic of total order one occurs) uses neither an improper
internal symmetry nor a spatial reflection. \emph{Passage:} proof of
\Rcite{Lemma~5.4}. \emph{Used in:} Lemma~\ref{lem:chiral-slots};
Theorem~\ref{thm:C4-step}; Lemmas~\ref{appC4:lem:extraction},
\ref{appD:lem:canonical}.
\item\label{hyp:history} \emph{The free history.} In the proof of
\Rcite{Thm.~5.1} the free history enters the comparison only through the
differences of the free kernels $K,P,C$, the lifts, the stacks and the
windows; the comparison estimates hold with $\eps_h$ replaced by any bound
for these differences. \emph{Passage:} \Rcite{\S\S5.2--5.7}, with
\Rcite{Lemmas~5.3, 5.5} and \Rcite{eq.~(5.39)}. \emph{Used in:}
Theorems~\ref{thm:C4-step}, \ref{thm:source-step};
Corollaries~\ref{cor:inclined-interface},
\ref{cor:source-matching}; Lemmas~\ref{lem:fine-forcing},
\ref{src:lem:fine-source}; Propositions~\ref{prop:offset-matching},
\ref{prop:source-products}.
\item\label{hyp:periods} \emph{The square periods.} R's step, its period
argument at the end of \Rcite{\S5.7}, the proof of \Rcite{Thm.~7.2} and the
verification of \Rcite{\S8.8} use the square shape and the dyadic side of
the period only in the four places listed at the start of
Appendix~\ref{app:periods}. \emph{Passage:} \Rcite{\S\S5.1, 5.7, 8.8}, proof
of \Rcite{Thm.~7.2}. \emph{Used in:} Propositions~\ref{prop:rectangles},
\ref{prop:rect-endpoints}; Theorem~\ref{thm:volume};
Lemma~\ref{lem:tilted-periods}.
\item\label{hyp:Cadm} \emph{The constant $C_{\rm adm}$.} R needs $C_{\rm adm}$
large only for the finite neighborhoods of a step and for the records of
load at most $L^{1/4}$ in the proof of \Rcite{Lemma~5.5} to be short; it may
therefore be chosen after $L$. \emph{Passage:} \Rcite{\S5.1}, proof of
\Rcite{Lemma~5.5}. \emph{Used in:} Section~\ref{subsec:R-framework};
Lemmas~\ref{appC:lem:admission}, \ref{appC4:lem:extraction};
Section~\ref{app:constants}.
\item\label{hyp:axis-block} \emph{The axis-aligned block.} The proof of
\Rcite{Thm.~5.1} uses the shape of the $L\times L$ block only in the five
places listed at the start of Appendix~\ref{app:inclined} and, in addition,
in the block-centered coordinates of \Rcite{App.~B}, in the projection
bound~\Rcite{eq.~(5.4)}, in the locality of the neighborhoods of
\Rcite{\S C.1}, in the phases of anchors modulo the blocking lattice, and in
the threshold $L^{1/4}$ for loads. \emph{Passage:} \Rcite{\S\S4--5,
Apps.~A--C}. \emph{Used in:} Propositions~\ref{prop:inclined-step},
\ref{prop:inclined-canonical}; Corollary~\ref{cor:inclined-interface};
Lemmas~\ref{appC4:lem:inclined}, \ref{appD:lem:joint},
\ref{appD:lem:windows}, \ref{lem:fine-forcing};
Theorem~\ref{thm:source-step}.
\item\label{hyp:coupling} \emph{The coupling.} At fixed reference scales the
precise coupling enters a step only through explicit powers of $b$ and
through $g=b^{-1/2}$; in particular the exterior quadratic form, its window
inverses and the affine vector of \Rcite{eqs.~(5.18)--(5.19)} do not depend
on $b$. R's proof states, without a display, that the coupling dependence
costs $\operatorname{poly}(M_j,p_j)\abs{b_2-b_1}/H_j$, and weakens this to
the forcing in~\eqref{eq:R-shape}. \emph{Passage:} \Rcite{\S\S5.2--5.7},
end of \Rcite{\S5.7}. \emph{Used in:} Lemmas~\ref{lem:fine-forcing},
\ref{src:lem:fine-source}; \S\ref{appE:sec:marks}.
\item\label{hyp:fluctuation} \emph{Retained fluctuation.} The proof of
\Rcite{Lemma~5.5} uses the relative-angle map only through its
first-derivative bound with the Gaussian fluctuation retained, which
Lemma~\ref{appF:lem:relative-map} proves for vectors. \emph{Passage:} proof
of \Rcite{Lemma~5.5}. \emph{Used in:} Lemmas~\ref{appF:lem:relative-map},
\ref{lem:vector-transfer}; Theorem~\ref{thm:source-step}.
\item\label{hyp:P0} \emph{R's order of constants.} In R's order of choices
the exponent $P_0$ is subject only to lower bounds, and the constants
$E_*$, $D_*$ and $C_{\rm lead}$ are fixed before $L$; further lower bounds
on $P_0$ may therefore be imposed. \emph{Passage:} \Rcite{\S5.7}, before
\Rcite{eq.~(5.43)}. \emph{Used in:} Corollary~\ref{cor:edit-budget};
Theorems~\ref{thm:native-LC}, \ref{thm:C4-step};
Section~\ref{app:constants}.
\item\label{hyp:endpoint-data} \emph{Endpoint data.} R's verification in
\Rcite{\S8.8} of the data (EP1)--(EP4) for the endpoint densities of admitted
ordinary trajectories, including reflection positivity at the axis seams,
is correct, and the chessboard estimate in the proof of \Rcite{Lemma~8.3}
bisects a dyadic array of tiles. \emph{Passage:} \Rcite{\S8.8}, proof of
\Rcite{Lemma~8.3}. \emph{Used in:} Proposition~\ref{prop:R-endpoints};
Definition~\ref{cmp:def-ordinary}; Lemmas~\ref{lem:cheap-remainder},
\ref{lem:row-moments}, \ref{appC:lem:rp}; Theorem~\ref{thm:native-LC};
Proposition~\ref{prop:collected-inputs}.
\item\label{hyp:continuity} \emph{Continuity in the bare coupling.} For
fixed $N$, the terminal coupling is a continuous function of the bare
coupling on every interval on which the trajectories of depth $N$ are
strictly admitted. \emph{Passage:} \Rcite{\S7.1}. \emph{Used in:}
Proposition~\ref{prop:R-shooting}; Theorem~\ref{thm:R-gap}.
\item\label{hyp:uniformity} \emph{Uniformity in the parameters.} The
estimates of R behind its \Rcite{Thm.~7.2} hold for every choice of $L$,
$P_0$ and $H$ allowed by its order of constants, uniformly in the terminal
coupling $h_0\in I_H$; the same holds for \Rcite{Thm.~9.2} and
\Rcite{Prop.~10.2}, which enter only the remark after
Proposition~\ref{prop:reconstruction}. \emph{Passage:}
\Rcite{\S9}, proof of \Rcite{Thm.~7.2}. \emph{Used in:}
Theorem~\ref{thm:R-gap}; Propositions~\ref{prop:rectangles},
\ref{prop:rect-endpoints}.
\item\label{hyp:alignment} \emph{Terminal alignment.} The proof of
\Rcite{Lemma~10.1} uses only the joint rarity \Rcite{Lemma~8.3} of the base
law and its $O(4)$ invariance. \emph{Passage:} \Rcite{\S10}. \emph{Used in:}
item~\ref{hier:I-alignment} of Proposition~\ref{prop:collected-inputs}.
\item\label{hyp:minor} \emph{Facts of R's running text.} (a) The unmasked
new kinetic density has affine quadratic Hessian one and no part of odd
degree \Rcite{\S5.5}; (b) the stationary-square vertex begins in degree
four (proof of \Rcite{Lemma~5.4}); (c) $M_j/M_{j-1}\le2$ for large $H$
\Rcite{\S5.1}; (d) the kinetic error $\Delta$ is the sum, over the bulk lists, of
the unit-affine Hessians of the raw errors, whose values at the identity go
into the bulk scalar \Rcite{\S5.7}; (e) the full gap
of \Rcite{Thm.~1.1, Cor.~1.2} is~\eqref{eq:full-gap}, defined on the space
of \Rcite{\S3.12.2}. \emph{Used in:} Lemmas~\ref{appC4:lem:phases},
\ref{appC4:lem:parity} (a, b), \ref{appC:lem:admission} (c);
\S\ref{appE:sec:extraction} (d); Theorem~\ref{thm:R-gap} (e).
\end{enumerate}
\end{hypotheses}

\section{The renormalization step on the extended family}\label{sec:rg}

This section extends Theorem~\ref{thm:R-step} in four directions:
\begin{enumerate}
\item to the quarter-turn symmetry class
(Section~\ref{subsec:C4});
\item to rectangular and sheared periods (Section~\ref{subsec:periods});
\item to one inclined first step (Section~\ref{subsec:inclined});
\item to a finer bound on the dependence on the precise coupling
(Section~\ref{subsec:fine-forcing}).
\end{enumerate}
The section contains the statements that the later sections use; each is
followed by a short note on what changes relative to~\cite{OpenAI_R}. The
proofs are in Appendices~\ref{app:C4}--\ref{app:forcing}. The tools that
these appendices share are in Appendix~\ref{app:tools}, and the terms
of~\cite{OpenAI_R} that they use are defined in
Section~\ref{subsec:glossary}. We begin with two facts about the
quaternion chart that are used throughout.

\subsection{Quaternion frames and chiral slots}\label{subsec:quaternion}

\begin{lemma}[Proper quaternion covariance]\label{lem:proper-frame}
Identify $\R^4$ with $\Hq$. Every $A\in SO(4)$ has the form $Aq=aqb^{-1}$
with unit quaternions $a,b$. For unit reference spins $T_x$ with
$q_xT_x^{-1}$ in a ball about $\mathbf 1$ of radius less than $2$, put
$\xi_x=\Log(q_xT_x^{-1})\in\Img\Hq$. Applying $A$ simultaneously to all
spins and references maps $\xi_x\mapsto\Ad_a\xi_x=a\xi_xa^{-1}$, with the
same orthogonal matrix $\Ad_a\in SO(3)$ at every site. Consequently:
\begin{enumerate}[label=(\roman*)]
\item a Gaussian law on $(\xi_x)$ with covariance $C\otimes I_3$ and a
jointly transformed mean is $SO(4)$-covariant, even if $T_x$ depends on
$x$;
\item an $SO(4)$-equivariant map $F:S^3\to\R^4$ has the form $F(v)=cv$ for
a constant $c\in\R$.
\end{enumerate}
\end{lemma}

\begin{proof}
Let $a_0=A\mathbf 1$. Left multiplication by $a_0^{-1}$ is in $SO(4)$, so
$B=a_0^{-1}A$ fixes $\mathbf 1$ and acts on $\Img\Hq$ as an element of
$SO(3)$. A rotation of $\Img\Hq$ about the unit axis $u$ by the angle
$\theta$ is conjugation by $\cos(\theta/2)+u\sin(\theta/2)$. Hence
$Bq=bqb^{-1}$, and $Aq=aqb^{-1}$ with $a=a_0b$. Then
$(aq_xb^{-1})(aT_xb^{-1})^{-1}=a(q_xT_x^{-1})a^{-1}$. The logarithm on
a conjugation-invariant ball commutes with conjugation, and conjugation is
an orthogonal map of $\Img\Hq$. This proves the transformation rule.
For~(i), $(I\otimes\Ad_a)(C\otimes I_3)(I\otimes\Ad_a)^T=C\otimes I_3$.
For~(ii), the stabilizer of $v$ in $SO(4)$ acts on $v^\perp$ as $SO(3)$,
whose only fixed vector is $0$. So equivariance forces $F(v)\in\R v$, and
transitivity of $SO(4)$ on $S^3$ makes the factor constant.
\end{proof}

\emph{What changes relative to \cite{OpenAI_C3}.} The lemma is elementary.
It replaces the tangent inversion that~\cite{OpenAI_C3} uses for
$S^2$-valued spins.

\begin{remark}[Improper transformations]\label{rem:improper}
Quaternion conjugation $q\mapsto\bar q$ is an improper element of $O(4)$.
In the moving frame it acts as $\xi_x\mapsto-\Ad_{T_x^{-1}}\xi_x$, a
site-dependent improper orthogonal transformation of the tangent space. In
particular the tangent inversion
$\xi\mapsto-\xi$ at a point is not induced by a proper rotation, in
contrast with $S^2$, where it is the rotation by $\pi$ about the base
point. The microscopic model is invariant under all of $O(4)$, and this
invariance passes to the limiting hierarchy
(Corollary~\ref{cor:symmetries}). Intermediate densities are
analyzed using only the proper covariance of Lemma~\ref{lem:proper-frame}.
\end{remark}

The canonical slots of~\cite{OpenAI_R} use the full basis of
$SO(3)$-invariant tensors of degrees $2$ to $6$, including the alternating
tensor $\epsilon_{abc}$. The next lemma records why no further slot is
needed when only proper covariance and quarter-turn symmetry are available.

\begin{lemma}[Chiral slots]\label{lem:chiral-slots}
In the extraction of \Rcite{Lemma~5.4}, performed with the quaternion chart
and only proper $SO(4)$ covariance, every nonscalar term of total
fluctuation order at most four belongs to one of the seven slots. In
particular an invariant cubic of total order three belongs to $I_3$, a
degree-five term
$b\,\epsilon(y_{r_1},y_{r_2},y_{r_3})(y_{r_4}\cdot y_{r_5})$ belongs to $P_5$, and no
cubic of total order one survives.
\end{lemma}

\emph{What changes relative to \cite{OpenAI_R}.} The statement is the
order count of the proof of \Rcite{Lemma~5.4}. Its proof, in
Section~\ref{appC4:sec:slots}, writes the count out to check that it uses
neither an improper internal symmetry nor a spatial reflection, which the
quarter-turn class below does not have.

\subsection{The quarter-turn class}\label{subsec:C4}

An inclined first blocking breaks the reflection symmetry of the lattice.
The subsequent ordinary steps then act on densities whose coefficient lists
are only invariant under quarter turns. We therefore replace the dihedral
group of \Rcite{\S5.1} by the cyclic group $C_4=\{I,J,-I,-J\}$ of quarter
turns, where
$J=\left(\begin{smallmatrix}0&-1\\1&0\end{smallmatrix}\right)$.

\paragraph{Quadratic packets.}
For an anchor $o$, its relative field $y_r=y_o(o+r)$ and its reference
square $S_o$ (Section~\ref{subsec:R-framework}), and positions
$r,s\in\Z^2$, put
\begin{equation}
 M^{(4)}_{r,s}(y)=\frac14\sum_{\rho\in C_4}y_{\rho r}\cdot y_{\rho s},
 \qquad
 Q^{(4)}_{r,s}=M^{(4)}_{r,s}-(r\cdot s)S_o .
 \label{eq:quadratic-packet}
\end{equation}
Every $Q^{(4)}_{r,s}$ vanishes on affine fields $y_r=Ar$, and a symmetric
bilinear form on real $3\times2$ matrices that is invariant under $SO(3)$
and under the quarter turns is a multiple of $\Tr(A^TB)$
(Lemmas~\ref{appC4:lem:packets}(i) and~\ref{lem:c4-affine}(i)). In~\cite{OpenAI_R} these facts follow from the
dihedral symmetry; here the quarter turns suffice, so one stiffness
constant is extracted at each step.

\begin{remark}[Symmetrized arrays]\label{rem:symmetrize}
The unsymmetrized $C_4$ average of a coefficient array $r_is_j$ keeps an
antisymmetric part. It represents the zero polynomial, since the $y_r\cdot
y_s$ commute, but it has nonzero absolute coefficient norm. Quadratic
coefficient arrays are therefore symmetrized in their two position slots
before cancellations are used and before absolute norms are taken.
Symmetrization does not change the polynomial and does not increase the
norm~\eqref{eq:canonical-norm} (Lemma~\ref{appC4:lem:packets}(iii)).
\end{remark}

\begin{definition}[The quarter-turn class]\label{def:C4-class}
Spatial maps act on spins by pullback and on sites, blocks and plaquettes
by the induced permutations; on oriented edges they include the sign and
the shift that restore an orientation. They do not act on tangent colors.
A history is \emph{admitted} if it is ordinary, or if it consists of one
inclined observation of fixed sign (cells of side $l=5L$, orientation
$O\in\{O_+,O_-\}$ and center $c=(\frac12,\frac12)$;
Section~\ref{subsec:inputs-C3}) followed by ordinary observations in the
square frame of the current lattice. Since $JO_\pm=O_\pm J$ and
$x\mapsto c+J(x-c)$ preserves $\Z^2$, quarter turns about block centers
preserve every blocking of an admitted history.

The \emph{quarter-turn class} at a layer of an admitted history is the
class~\eqref{eq:density} of \Rcite{\S5.1, eqs.~(5.1)--(5.10)}, with the
scales, observation, kinetic expression, records and loads, short and
winding records, error norm, caps, seven slots (with the full basis of
invariant tensors, including the alternating ones) and mandatory covering
rule of~\cite{OpenAI_R}, changed as follows. The terms used are those of
Definition~\ref{def:records} and of the glossary in
Section~\ref{subsec:glossary}.
\begin{enumerate}[label=\textup{(\roman*)}]
\item \emph{Covariance.} Every bulk canonical, regular-error and covering
list is translation covariant and $C_4$-covariant in the square frame of its
lattice. Covariance of a list is a bijection of complete labels. It
transports together the anchor, the ordered positions, the tensor slots,
the path choices with their multiplicities, the mask graph, the eligibility
and compatibility tests, the positive and negative status queries, the
support, the compensation tag and the lifted record. It keeps the
coefficient and the load, and errors transform by pullback. Covering labels
satisfy $P_{\rho\lambda}=\rho P_\lambda$, $D_{\rho\lambda}=\rho D_\lambda$,
$s_{\rho\lambda}=s_\lambda$ and $k_{\rho\lambda}(\rho q)=k_\lambda(q)$ for
$\rho\in C_4$, with their inventories and internal tests attached. Tied path
and anchor choices are distributed equivariantly, with their complete
supports and provenance. An anchor assignment is
split only into copies with identical nonempty complete support whose
weights sum to the original weight.
\item \emph{Orbit packets.} The dihedral averaging of \Rcite{\S5.1} is
replaced by averaging over the four quarter turns about the anchor. A
regular error is an anchored orbit packet. Its mask graph is the union of
the four graphs of its orbit, and the off-mask remainder of this union is
kept in the covering sum; it is invariant under the quarter turns about
its anchor and under simultaneous proper $SO(4)$ rotations of the spins;
and its cap is measured on its complete orbit record. Bulk and short errors
have zero aligned value and zero affine Hessian; winding errors need not.
\item \emph{Quadratic packets.} A quadratic label is a tagged packet
$aQ^{(4)}_{r,s}$, with $Q^{(4)}_{r,s}$ as in~\eqref{eq:quadratic-packet}.
Let $W_\sigma(u)=e^{\sigma u}(1+u)^2$ be the path weight
of~\eqref{eq:canonical-norm}, with path parameter
$u(r_1,\dots,r_n)=1+\sum_i\abs{r_i}_1$ \Rcite{eq.~(B.1)}. The norm
contribution of the packet is
$\abs a\{W_\sigma(1+\abs r_1+\abs s_1)+\abs{r\cdot s}W_\sigma(3)\}$.
Every quadratic position array, including arrays produced by substitution,
Wick contraction or extraction, is symmetrized in its two positions
(Remark~\ref{rem:symmetrize}) before compensation by $S_o$ and before
absolute coefficient norms are taken. The exchanged positions keep their
common mask and record. The short coefficient path of a compensator does
not shorten its mask, support or record.
\item \emph{Phase summation.} When a step assigns fine anchors to a coarse
anchor, all fine-site phases of its block ($L^2$ of them, or $l^2$ for the
inclined observation) are summed before output quarter-turn symmetry is used
and before output orbits are compensated.
\item \emph{Scalar data.} The cells, the nonnegative normalized observation
weights, the tag laws, the normalized-mean and fallback rule and the
observation kernel are translation covariant on the blocking lattice and
covariant under the quarter turns about block centers. Every auxiliary rule
of the step intertwines these actions: the free operators $K,C,P$, the edge
lifts and intertwiners, the positive stacks $\ell,\mathcal M,\mathcal N$
with their numerical truncations and window inverses, the profiles and
protectors, the kinetic and graph masks, the seed and ownership rules, the
joining and projection of records, and the analytic no-flag extensions. A
primary pattern is transported together with its queried answers. The
scalar data satisfy the conclusions of \Rcite{Lemmas~4.1--4.2}; the
identities $KP=Q^*K'$, $I-QP=K'$, $C=(K+Q^*Q)^{-1}$ (the observation
precision is $a=1$) and \Rcite{eqs.~(4.6)--(4.11)}; and the affine identity
\Rcite{eq.~(B.6)}, which for the inclined observation reads
$\sum_zP(x,z)(c+lOz)=x$. Constants used to choose $L$ are independent of
$L$; constants of the conditional covariances and windows may depend on
$L$. For ordinary histories these properties are
\Rcite{Lemmas~4.1--4.2, A.1--A.2}, whose kernels are invariant under the
whole square group $D_4\supset C_4$. For inclined-first histories they are
Theorem~\ref{thm:C3-scalar} (\Ccite{Props.~4.3--4.4}), applied to each of
the three tangent colors; it asserts the $C_4$ covariance of an individual
inclined history.
\end{enumerate}
\end{definition}

\begin{theorem}[The step in the quarter-turn class]\label{thm:C4-step}
Choose the constants in the order of Section~\ref{app:constants}, with
$k=8$. Consider an ordinary step of an admitted history, from layer $j$ to
layer $j-1$. The following hold in the bulk and on every admitted period.
\begin{enumerate}[label=\textup{(\roman*)}]
\item \emph{Exact step.} The conclusions of Theorem~\ref{thm:R-step}
(\Rcite{Thm.~5.1}) hold in the quarter-turn class, with the same
exponents, derivative orders and structure of constants. Integration
against~\eqref{eq:observation} maps a density of the class at layer $j$
with admitted coupling to an exact density of the class at layer $j-1$ with
renewed caps. The coupling obeys~\eqref{eq:coupling-step}, with kicks that
depend only on the canonical vector $\mathbf P$ and the history.
\item \emph{Canonical map.} \Rcite{Lemma~5.4} holds. Every nonscalar
canonical term of total order at most four lies in one of the seven slots.
The map is triangular in the slot order; its same-slot responses are at
most $C/L$ with $C$ fixed before $L$, and its other responses are at most
$C_L$. The kick $\alpha$ is independent of the old $I_2$, and $\kappa$ of
the old $J_2$. The complete map contracts in fixed positive triangular
weights, with a rate $\varrho_{\rm can}<1$.
\item \emph{Coefficient norm.} \Rcite{Lemma~B.1} holds for symmetrized
$Q^{(4)}$-packets. The quadratic response is at most $C/L$ and the
degree-$n$ response at most $CL^{2-n}$, $3\le n\le6$, where $C$ depends
only on $\sigma$, the kernel constants of \Rcite{eq.~(B.5)} and the tensor
basis. After all phases are summed, the aggregate output compensator is
zero. The same holds for the substitution of the inclined observation, with
$l$ in place of $L$.
\item \emph{Regular errors.} \Rcite{Lemma~5.5} holds, with old-error
response $\varrho_1=C/L+o_H(1)$, and the raw-error bounds
\Rcite{eq.~(5.39)} hold.
\item \emph{Comparison.} Consider two inputs on common label lists at layer
$j$, along two admitted histories. The raw-error discrepancy bound of
\Rcite{eq.~(5.39)} and the estimates
\eqref{eq:R-shape}--\eqref{eq:R-coupling} hold, with some
$\varrho_{\rm sh}\in(L^{-1},1)$ in place of $\varrho_R$. Here $\eps_h=0$ if
the two histories are equal; otherwise $\eps_h=L^{-m}$, where $m$ is the
number of most recent ordinary steps that they share.
\item \emph{Canonical orbits.} Let two canonical orbits within the caps
follow admitted histories whose last $h$ steps are common ordinary steps,
and let $d_h$ be their discrepancy in the triangular weights after these
steps. Let $r_0=A_0/L^2$ (Theorem~\ref{thm:C3-scalar}). For every fixed
$\hat\varrho\in(\max(\varrho_{\rm can},r_0),1)$ there is $C_L$, depending
also on $\hat\varrho$, such that $d_h\le C_L\hat\varrho^{\,h}$ and the
kicks of the two orbits differ by at most $C_L\hat\varrho^{\,h}$.
\end{enumerate}
The inclined first step is Proposition~\ref{prop:inclined-step}.
\end{theorem}

\emph{What changes relative to \cite{OpenAI_R}.} The theorem is
\Rcite{Thm.~5.1, Lemmas~5.4, 5.5, B.1} for the quarter-turn class, and
part~(vi) is the orbit convergence in \Rcite{Lemma~5.4} for two admitted
histories. In the proof of \Rcite{Thm.~5.1} the dihedral group enters in
three places: the commutant argument that makes affine Hessians scalar, the
cancellation of the two-$G$ arrays of compensated quadratic packets
\Rcite{eqs.~(B.2)--(B.4)}, and the orbit averaging of lists and masks.
Appendix~\ref{app:C4} replaces each of them by an argument that uses only
quarter turns and symmetrized quadratic arrays; its opening table lists
the replaced passages. The free kernels need no replacement
(Definition~\ref{def:C4-class}(v)). The same replacement is made for the
$O(3)$ model in \Ccite{eqs.~(3.17)--(3.18) and \S5.1}.

\subsection{Periods}\label{subsec:periods}

Periodic formulas are obtained from bulk formulas by folding. The
elementary facts, which hold for every finite-index period lattice
$\Gamma\subset\Z^2$, are Lemmas~\ref{lem:folding} and~\ref{lem:short-lifts}
in Appendix~\ref{app:periods}: folded kernels keep the weighted row and
column bounds of the bulk kernels, and a local formula whose complete
support lies in a ball of radius less than a quarter of the shortest period
has an injective lift, on which it coincides with its bulk formula.

\begin{proposition}[Rectangular and sheared periods]\label{prop:rectangles}
Let $\mathbb W=\{2^r:r\ge0\}$, $\mathbb W_{25}=\mathbb W\cup25\,\mathbb W$
and $l=5L$. For $a=(W_1,W_2)\in\N^2$ and $j\ge0$ put
$\Gamma_j(a)=L^j(W_1\Z\times W_2\Z)$, $\Lambda_{L^ja}=\Z^2/\Gamma_j(a)$ and
$\abs a=W_1W_2$. For $W\in\N$ and $N\ge1$ put
$\Gamma_{\pm,N}(W)=5WL^NO_\pm\Z^2$. Given a power of two $W_*$, the
\emph{listed periods} are
\begin{equation}
\begin{aligned}
 \mathcal R_{\rm asp}&=\bigl\{r,\,25r:\ r\in\{\tfrac14,1,2\}\bigr\},\\
 \mathfrak P^{\rm ax}_j&=\bigl\{\Lambda_{L^ja}:\ W_1,W_2\in\mathbb W_{25},\
   W_1,W_2\ge W_*,\ W_2/W_1\in\mathcal R_{\rm asp}\bigr\},
   &&j\ge0,\\
 \mathfrak P^{\rm sh}_N&=\bigl\{\Z^2/\Gamma_{\pm,N}(W):\ W\in\mathbb W,\
   W\ge W_*\bigr\},&&N\ge1,\\
 (lO_\pm)^{-1}\Gamma_{\pm,N}(W)&=WL^{N-1}\Z^2,\qquad
   \Gamma^{\rm out}_{\pm,j}(W)=WL^j\Z^2,&&0\le j<N.
\end{aligned}
\label{eq:aspect-list}
\end{equation}
The aspect ratios in $\mathcal R_{\rm asp}$ are those of the volume
comparison of Section~\ref{sec:volume}. An axis member
$\Lambda_{L^ja}\in\mathfrak P^{\rm ax}_j$ carries ordinary
observations. A sheared member $\Z^2/\Gamma_{\pm,N}(W)$ carries one inclined
observation of sign $\pm$ (cells of side $l$, translation lattice
$lO_\pm\Z^2$), followed by ordinary observations; its period at layer $j<N$
is $\Gamma^{\rm out}_{\pm,j}(W)$.

Choose the constants in the order of Section~\ref{app:constants}; in
particular $P_0>29/2$ and $P_T\in(10,P_0-9/2)$, as
Theorem~\ref{thm:native-LC} requires. There is $H_*$ such
that for every $H\ge H_*$ there is a power of two $W_*=W_*(L,P_0,P_T,H)$ for
which the following hold. Here $A=64$ is the exponent
of~\eqref{eq:regular-cap} and~\eqref{eq:mandatory-cover}, and the constants
$C_H,d_H>0$ depend only on $L$, $P_0$ and $H$, not on the listed period, the
depths, the layer or the terminal coupling in $I_H$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item \emph{Steps.} Every listed period is admitted at every layer: the
observation of each step descends to the quotient, and the shortest nonzero
period at layer $j$ has length at least $C_{\rm adm}M_j$. For inputs in their
admitted bands, Theorems~\ref{thm:R-step} and~\ref{thm:C4-step} hold on the
axis members and on the ordinary layers of the sheared members, with the
caps and derivative orders of~\cite{OpenAI_R}, the coupling recursion
\Rcite{eq.~(5.11)} and the comparison estimates
\Rcite{eqs.~(5.12)--(5.13), (5.39)}; a record is short or winding according
to the shortest period of its layer. Proposition~\ref{prop:inclined-step}
holds on the sheared members; its output lies in the quarter-turn class, and
the later steps are those just stated. As in Theorem~\ref{thm:R-step},
iteration requires each output coupling to lie in the next admitted band.
The bulk couplings, and the admission and shooting conditions of
Proposition~\ref{prop:R-shooting}, are the same on every listed period.
\item \emph{Matched endpoints.} Let $N\ge K\ge1$, and consider two admitted
nearest-neighbor trajectories of depths $N$ and $K$ with the same terminal
coupling in $I_H$, on a common terminal torus $\Lambda_a$: either
$\Lambda_a\in\mathfrak P^{\rm ax}_0$ and both trajectories are ordinary, or
$a=(W,W)$ with $W\in\mathbb W$, $W\ge W_*$, and each trajectory is ordinary or
has one inclined first observation. Their endpoint densities have
representations $\rho_r=e^{v_r\abs a}e^{X_r}\Xi_r$, $r=N,K$, on common label
lists, with $v_r$ independent of $a$, and
\[
 \norm{X_N-X_K}_\infty\le C_H\abs a\,e^{-d_HK},\qquad
 \sup_x\sum_{\lambda:\,x\in P_\lambda}e^{As_\lambda}
 \norm{k_{N,\lambda}-k_{K,\lambda}}_\infty\le C_He^{-d_HK}.
\]
All endpoint conclusions of Theorem~\ref{thm:R-matching} hold, with $\abs a$
in place of $m^2$.
\item \emph{Endpoint laws.} The endpoint densities of~(ii), with the bulk
scalar removed, are strictly positive and translation invariant, and they
satisfy the data (EP1)--(EP3) of \Rcite{\S8.1}, \Rcite{eqs.~(8.3)--(8.9)},
with volume $v=\abs a$. For ordinary trajectories on axis members, moreover,
the endpoint law is invariant under the reflections of $\Lambda_a$ in lines
halfway between adjacent rows or columns and is reflection positive with
respect to each of them; it obeys the chessboard estimate for every tile
side $B$ with $2B\mid W_1$ and $2B\mid W_2$, in particular for $B=2$ and for
the tile side $B_T$ of Theorem~\ref{thm:native-LC}; and it obeys the joint
rarity bound \Rcite{Lemma~8.3, eq.~(8.15)}. Consequently
Proposition~\ref{prop:R-endpoints} holds on the axis members, and
Lemmas~\ref{lem:cheap-remainder} and~\ref{lem:row-moments} and
Theorem~\ref{thm:native-LC} apply there. For trajectories with an inclined
first observation, part~(iii) asserts positivity, translation invariance and
(EP1)--(EP3) only.
\item \emph{Bulk scalars.} Every scalar extracted per site and every
coupling increment is the bulk one, independent of the period. Constants,
affine coefficients and all other period-dependent quantities remain in
winding errors or covering lists. In particular $v_r$ in~(ii) does not
depend on $a$, and an ordinary trajectory of depth $r$ with bare coupling
$\beta_r$ satisfies
$Z_{\beta_r}(L^ra)=e^{v_r\abs a}\int e^{X_r}\Xi_r\,\dd\omega^{\otimes\Lambda_a}$.
\end{enumerate}
The local construction does not depend on $H$. When a retained layer $K$
is made terminal, the proposition is applied with $H_K$ in place of $H$,
with the minimal period $W_*(L,P_0,P_T,H_K)$ and the tile side of $H_K$.
\end{proposition}

\emph{What changes relative to \cite{OpenAI_R}.} \cite{OpenAI_R} carries
out its construction in the bulk and on square tori of side $mL^j$ with
$m$ dyadic. Appendix~\ref{app:periods} checks the four places where this
shape is used: the size condition and the short records, which now use the
shortest period of each layer; the free identities, which need only the
divisibility of the period by the cell lattice; the matching theorem
\Rcite{Thm.~7.2}, in which $\abs a$ replaces $m^2$; and seam reflection
positivity with the chessboard estimate, proved for even sides and even
numbers of tiles. Reflection positivity is asserted, and used later, only
for ordinary trajectories on axis members. The laws with an inclined first
observation are used only through their positivity and through
(EP1)--(EP3).

\subsection{Initialization}\label{subsec:initial}

\Rcite{\S7.1} describes the covering gas of the nearest-neighbor density in
words: bad bonds are grouped into components after padding, and components
are joined when their supports meet. We fix the following precise version.
It is used for every run in this paper, ordinary or inclined, with or
without sources.

Fix the layer $N$, its reference parameters $H_N$, $t=t_N$, $p=p_N$,
$M=M_N$, and the constants $d_0,R_*$ of~\eqref{eq:kinetic}; they stay fixed
while the bare coupling $b\in[H_N/2,2H_N]$ varies. Let $\partial e$ be the
two endpoints of a bond $e$, and let $d_E$ be the graph distance on
bonds for which two bonds are adjacent when they share an endpoint. Fix
$C_{\rm geom}$ with $d_E(e,f)\le C_{\rm geom}(1+\dist(e,f))$, where
$\dist$ is the lattice distance between bonds used by the kinetic mask, and
put
\[
 r_*=\bigl\lceil C_{\rm geom}\bigl(1+R_*\log(2/t)\bigr)\bigr\rceil+2,
 \qquad
 Q_e=\{g:d_E(e,g)\le r_*\},\qquad
 \mathcal R_f=\{e:d_E(e,f)\le r_*\}.
\]
Since chord lengths are at most two, the mask $m_e$ depends only on the
bonds in $Q_e$. The \emph{kinetic row} of a bond $e$ is its term in the
second sum of~\eqref{eq:kinetic}; it is \emph{deleted} where $m_e=0$.

\begin{definition}[The initial covering gas]\label{init:def:cover}
For every bond $f$ let
\begin{equation}
 F_f=\partial f\cup\bigcup_{e\in\mathcal R_f}
 \Bigl(\partial e\cup\bigcup_{g\in Q_e}\partial g\Bigr)
 \label{init:eq:footprint}
\end{equation}
be its \emph{footprint}: the endpoints of all rows within distance $r_*$
of $f$ and of all bonds these rows query. Two bonds $f,g$ are
\emph{adjacent} if $F_f\cap F_g\ne\varnothing$. A label of the initial gas
is a nonempty finite set $B$ of bonds that is connected for this
adjacency; it has complete support, inventory, row set and indicator
\begin{equation}
 P_B=\bigcup_{f\in B}F_f,\qquad D_B=B,\qquad
 \mathcal R_B=\bigcup_{f\in B}\mathcal R_f,\qquad
 I_B(q)=\prod_{f\in B}\one\{r_f>t\},
 \label{init:eq:labels}
\end{equation}
and weight $k_{B,b}=I_Be^{-b\mathcal A_B}$, where
\begin{equation}
 \mathcal A_B(q)=\sum_{f\in B}\Bigl(\frac{c_0}2r_f^2-S_t(r_f)\Bigr)
 +\frac{1-c_0}2\sum_{e\in\mathcal R_B}\bigl(1-m_e(q)\bigr)r_e^2 .
 \label{init:eq:weight}
\end{equation}
Each row of $\mathcal R_B$ is counted once. The initial gas is the
mandatory covering sum~\eqref{eq:mandatory-cover} of these weights.

The record of $B$ consists of the cubes of radius $M$ centered at the
endpoints of the bonds of $B$, and its load is $s_B=C_0\abs B$ for a fixed
integer $C_0$. Its path encodings are given by the following data:
\begin{itemize}
\item a rooted spanning tree of the adjacency graph on $B$, and an endpoint
of each of its bonds as anchor;
\item for each tree edge $\{f,g\}$, a site of $F_f\cap F_g$, and simple
nearest-neighbor paths of length at most $C(r_*+1)$ inside $F_f$ and $F_g$
from the two anchors to that site.
\end{itemize}
The weight $k_{B,b}$ is divided equally among these finitely many
encodings. The copies have the same support and inventory, so at most one
of them occurs in a family with disjoint supports, and their weights add up
to $k_{B,b}$.

All canonical slots and regular errors are initially zero. With sources,
the factor $\exp(\sum_xz_x\cdot q_x)$ stays outside the gas, and all
source coefficients are initially zero.
\end{definition}

A label carries no test of maximality. Maximality follows from the
mandatory cover: two adjacent bad bonds in different labels would give
intersecting supports.

\begin{lemma}[The initial gas]\label{init:lem:cover}
For every $q$, after the record-encoding copies of each label are summed,
the only family of labels contributing to the covering sum
of Definition~\ref{init:def:cover} is the set
$\operatorname{Comp}_FD(q)$ of components of the bad set $D(q)$ for the
adjacency of footprints, and
\begin{equation}
 \Xi_b(q)=\prod_{B\in\operatorname{Comp}_FD(q)}k_{B,b}(q)
 =\exp\bigl\{-b\bigl(\mathcal E_{\rm nn}(q)-\mathcal E_{0,t}(q)\bigr)\bigr\},
 \qquad
 \mathcal E_{\rm nn}=\frac12\sum_er_e^2 .
 \label{init:eq:exact-cover}
\end{equation}
Hence on a finite torus $\Lambda$, for arbitrary complex sources,
\begin{equation}
 e^{b\sum_{\{x,y\}}q_x\cdot q_y+\sum_xz_x\cdot q_x}
 =e^{2b\abs\Lambda}\,e^{-b\mathcal E_{0,t}(q)}\,
 e^{\sum_xz_x\cdot q_x}\,\Xi_b(q).
 \label{init:eq:density}
\end{equation}
Every deleted row belongs to exactly one label. Footprints, inventories,
loads, records and source indices are covariant under translations,
quarter turns and axis reflections. For every fixed support exponent
$A_1$ the constants can be chosen so that, uniformly in $N$, in the
admitted period and in $b,b_1,b_2\in[H_N/2,2H_N]$,
\begin{align}
 \norm{k_b}_{N,A_1}&\le C_Le^{-cp_N^2}\le w_N,
 \label{init:eq:cap}\\
 w_N^{-1}\norm{k_{b_2}-k_{b_1}}_{N,A_1}
 &\le C_L\frac{\abs{b_2-b_1}}{H_N}\,e^{-cp_N^2+p_N^{1/4}}
 \le C_L\frac{\abs{b_2-b_1}}{H_N}.
 \label{init:eq:lipschitz}
\end{align}
In particular, two initializations at couplings $b_1,b_2$ have zero
canonical and regular discrepancies and shape discrepancy
$u_N\le C_L\abs{b_2-b_1}/H_N$.
\end{lemma}

The proof is in Appendix~\ref{appE:sec:initial}.

\emph{What changes relative to \cite{OpenAI_R}.} \Rcite{\S7.1} describes
the initial gas in words; Definition~\ref{init:def:cover} fixes exact
footprints and covariant record encodings, and~\eqref{init:eq:lipschitz} is
new. The proofs in~\cite{OpenAI_R} use the initialization only through the
exact representation~\eqref{init:eq:density}, the initial covering cap,
the continuity of the weights in the bare coupling \Rcite{\S7.1}, and
covariance under the lattice symmetries \Rcite{\S5.1}; this is
item~\ref{hyp:initialization} of hypothesis~\ref{hyp:Rprime}. Lemma~\ref{init:lem:cover} provides all four
properties, so the results of~\cite{OpenAI_R} restated in
Section~\ref{subsec:inputs-R} hold for runs started from
Definition~\ref{init:def:cover}.

\subsection{The inclined first step}\label{subsec:inclined}

Only the first step of an inclined run is inclined. Fix $l=5L$, an
orientation $O\in\{O_+,O_-\}$, that is, the rotation by $\pm\thetastar$
with $\cos\thetastar=\frac35$, and the inclined cells $\cB^O_Y$ of
Section~\ref{subsec:inputs-C3}, with center $c=(\frac12,\frac12)$; the
coarse site $Y$ is placed at the cell center $x_Y=c+lOY$. Each
cell has exactly $l^2$ sites, and no fine site lies on a cell boundary
(Theorem~\ref{thm:C3-scalar}(i)). The weights $w^O_Y$ are the normalized
samples, in the rotated coordinates $O^T(x-x_Y)/l$, of the even product
bump of the ordinary blocks, and the inclined observation
is~\eqref{eq:observation} with $(Q_Ou)(Y)=\sum_{x\in\cB^O_Y}w^O_Y(x)u_x$.
It is applied once, at the microscopic layer $N$, to the nearest-neighbor
density of Definition~\ref{def:admitted}; every later step is an ordinary
step of side $L$ in the square frame of the current coarse lattice.
Positions in the inclined step are dimensionless lattice positions, so
the results below hold for every physical mesh. With the inclined mesh
$L^{-N}/5$ of Section~\ref{sec:hierarchy}, a cell has physical side
$L^{-N+1}$, the side of an ordinary block at layer $N-1$. A period lattice
$\Gamma\subset\Z^2$ is \emph{compatible} with an inclined history if
$\Gamma\subset lO\Z^2$, if its successive coarse images $\Gamma_j$ are
period lattices of the later ordinary blockings, and if the shortest
nonzero vector of $\Gamma_j$ has $\ell^1$-length at least
$C_{\rm adm}M_j$ at every layer. An axis vector $ne_i$ lies in
$lO\Z^2$ if and only if $25L$ divides $n$
(Lemma~\ref{appD:lem:periods}); the compatible periods used later are
those of Proposition~\ref{prop:rectangles}.

\begin{proposition}[The inclined first step]\label{prop:inclined-step}
Choose the constants in the order of Section~\ref{app:constants}. Let
$b\in[H_N/2,2H_N]$, and apply one inclined
observation of type $+$ or $-$ to the nearest-neighbor density at layer
$N$ with coupling $b$, represented as in Definition~\ref{def:admitted}:
zero canonical slots, zero regular errors and the initial covering gas
of Definition~\ref{init:def:cover}. The following hold in the bulk and on every compatible
period.
\begin{enumerate}[label=\textup{(\roman*)}]
\item \emph{Exact step.} The output is an exact density of the
quarter-turn class (Definition~\ref{def:C4-class}) at layer $N-1$, whose
free history is the single inclined observation. It satisfies the seven
canonical caps, the regular cap $\delta_{N-1}=H_{N-1}^{-2.05}$ and the
covering cap $w_{N-1}=e^{-p_{N-1}^{1/4}}$, with canonical caps that also
serve all later ordinary steps (Theorem~\ref{thm:C4-step}). Its bulk
coupling and its volume scalar are independent of the compatible period.
\item \emph{Coupling.} The output coupling is
\begin{equation}
 b'=b+\alpha^\pm_0+\frac{\kappa^\pm_0}b+\Delta,\qquad
 \abs{\alpha^\pm_0}+\abs{\kappa^\pm_0}\le C_L,\qquad
 \abs\Delta\le C_LH_N^{-1.05},
 \label{eq:inclined-coupling}
\end{equation}
where $\alpha^\pm_0,\kappa^\pm_0$ are the kicks of the inclined
observation at zero canonical input. These kicks and the output canonical
vector $\mathbf P^\pm_1$ are independent of $b$, $H$, $N$ and the period,
and $\norm{\mathbf P^\pm_{1,i}}_\sigma\le C_L$ for $1\le i\le7$. The output
regular errors satisfy $\norm{f'}_{8,N-1,A}\le C_LH_N^{-2.3}$.
\item \emph{Next band.} If $\abs{b-H_N}\le H_N/4$ and $H$ is large
depending on $L$, then $b'\in(H_{N-1}/2,2H_{N-1})$. This applies to every
bare coupling $\vartheta_N+s$ with $\abs s\le\bar s$, after $H$ is
enlarged depending on $\bar s$.
\item \emph{Constants.} Before $L$ is chosen, only the scalar
localization, fine-difference, positive-stack and mean-error constants of
Theorem~\ref{thm:C3-scalar}, the color and tensor conventions, and
finitely many geometric dilation factors are used. In particular the
constant $C_{\rm mean}$ in the mean-error bound
$\abs{m_Y-\widehat m_Y}\le(C_{\rm mean}/l)\sum_{e\subset\cB_Y}r_e$ is
independent of $L$. The coercivity, window, chart and first-step
coefficient bounds may depend on $L$.
\item \emph{Estimates of the construction.} For this step the following
estimates of~\cite{OpenAI_R} hold with constants $C_L$ (the terms are
those of Section~\ref{subsec:glossary}): the core reserve
\Rcite{Lemma~5.2, eq.~(5.17)}, also on the supports of the attached
profiles and their derivatives; the window, ratio and prediction bounds
\Rcite{eqs.~(5.18)--(5.22)}, with complete read supports; the core bound
\Rcite{eq.~(5.23)}; the envelopes of the eight classes of prepared factors
(Section~\ref{tool:sec:classes}); the joint product bound
\Rcite{Lemma~5.3, eqs.~(5.26)--(5.28)}, including the simultaneous failure
bound \Rcite{eq.~(5.27)}; the tree condition and the exact representation
\Rcite{eqs.~(5.29)--(5.30)}; the Taylor comparison through total order four
\Rcite{eq.~(5.38)}, with remainder $C_Lg^{4.6}$; and the normalization and
reset \Rcite{eqs.~(5.40)--(5.42)}. The envelopes hold through eight
normalized field derivatives, and through seven for one marked discrepancy.
These estimates hold for the primitive prepared factors, the connected
representation and the integral Taylor remainders themselves.
\end{enumerate}
\end{proposition}

\emph{What changes relative to \cite{OpenAI_R}.} \cite{OpenAI_R} has no
inclined step; \Ccite{Thm.~5.1} proves the $O(3)$ analogue. Appendix~\ref{app:inclined}
runs the proof of \Rcite{Thm.~5.1} for the inclined observation. The proof
of \cite{OpenAI_R} uses the axis-aligned $L\times L$ block in five places,
and Appendix~\ref{app:inclined} replaces each of them by the scalar results
of Theorem~\ref{thm:C3-scalar}; its opening table lists the replaced
passages.

For a history type $P\in\{r,+,-\}$ the first observation is ordinary
($P=r$) or inclined of type $\pm$, and all later observations are
ordinary in the current coarse frame. Let $\mathbf P^P_h$ be the canonical
vector after $h$ observations, with $\mathbf P^P_0=\mathbf 0$, and let
$\alpha^P_h,\kappa^P_h$ be the kicks of the next observation. We use the
canonical caps of Proposition~\ref{prop:inclined-step}, the canonical
contraction rate $\varrho_{\rm can}<1$ of Theorem~\ref{thm:C4-step}(ii),
and the norm $\norm{\mathbf P}_{\rm tri}=\sum_ia_i\norm{\mathbf
P_i}_\sigma$ with the triangular weights $a_i$ of that theorem.

\paragraph{Mirror-covariant prescription.}
Let $S=\operatorname{diag}(1,-1)$ and
\[
 R_cx=c+S(x-c)=(x^0,1-x^1),
\]
the reflection in a fine coordinate axis followed by the integer
translation that restores the center $c$. We choose the whole
prescription covariantly under $R_c$ as a family of geometries and data:
the geometry, the scalar data and the auxiliary rules, the masks, label
lists, inventories and records, and the source preparations and source
normalization of Section~\ref{sec:sources}. This is possible:
Lemma~\ref{appD:lem:rules} chooses the auxiliary rules in this way, and
Proposition~\ref{src:prop:mirror}(ii) the source prescription.

We write $c_{P,N,s,j}$ for the bulk source normalization of the step from
layer $j$ to layer $j-1$ in the run of type $P$ and depth $N$ with bare
coupling $\vartheta_N+s$, and $B_{P,N,s}=\prod_{j=1}^Nc_{P,N,s,j}^{-1}$;
their existence and bounds are Lemma~\ref{lem:source-normalization}.

\begin{proposition}[Canonical orbits after an inclined first step]
\label{prop:inclined-canonical}
Let $r_0=A_0/L^2$ and fix $\hat\varrho$ with
$\max(\varrho_{\rm can},r_0)<\hat\varrho<1$. The constants below may depend
on $\hat\varrho$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item \emph{Orbit comparison.} For $h\ge1$ and $P\in\{+,-\}$,
\begin{equation}
 d^P_h:=\norm{\mathbf P^P_h-\mathbf P^r_h}_{\rm tri}\le C_L\hat\varrho^{\,h} .
 \label{eq:inclined-orbit}
\end{equation}
\item \emph{Kicks and transients.} For $h\ge0$ and $P\in\{r,+,-\}$,
\begin{equation}
 \abs{\alpha^P_h+\gamma}+\Bigl|\kappa^P_h+\frac\gamma{2\pi}\Bigr|
 \le C_L\hat\varrho^{\,h} .
 \label{eq:inclined-kicks}
\end{equation}
Thus the ordinary and inclined kicks have the common limits $-\gamma$ and
$-\gamma/(2\pi)$, and the transient sums
$\cT_P=\sum_{h\ge0}(\alpha^P_h+\gamma)$ converge absolutely. The kicks and
transients depend on $L$ and on the scalar prescription, and they are
fixed before $H$ is chosen.
\item \emph{Mirror covariance.} Since $SO_+=O_-S$,
\[
 R_c(c+lO_+Y)=c+lO_-SY,\qquad R_c\cB^+_Y=\cB^-_{SY},\qquad
 w^-_{SY}(R_cx)=w^+_Y(x).
\]
At each coarser layer the coarse reflection $Y\mapsto SY$ maps the ordinary
partition onto an integer translate of itself; let $\tau_j$ be the integer
translation of layer $j$ that maps it back. Let $\widehat R_c$ be the
composite map that acts by $R_c$ on the microscopic lattice and by
$\tau_j\circ S$ on the lattice of each layer $j\le N-1$. Then $\widehat R_c$
maps the run of type $+$ to the run of type $-$ with the same bare
coupling, layer by layer, and it transports the complete scalar data,
masks, label lists, inventories, records and source-site indices together.
Consequently
\begin{equation}
 \alpha^+_h=\alpha^-_h,\quad\kappa^+_h=\kappa^-_h,\quad\cT_+=\cT_-,\quad
 b^+_j=b^-_j,\quad\Delta^+_j=\Delta^-_j,\quad c_{+,N,s,j}=c_{-,N,s,j},
 \label{eq:mirror}
\end{equation}
the last three for equal bare couplings $\vartheta_N+s$ and corresponding
layers $j$. The quantities in~\eqref{eq:mirror} are bulk scalars, extracted
from sums over complete phase sets, so they are invariant under the integer
translations $\tau_j$. Likewise every invariant scalar extracted by the
prescription, including the bulk volume and normalization scalars, is the
same in the two mirror runs; partition scalars are compared on reflected
periods.
\end{enumerate}
\end{proposition}

The identity $c_{+,N,s,j}=c_{-,N,s,j}$ in~\eqref{eq:mirror} is
Proposition~\ref{src:prop:mirror}(ii). Section~\ref{sec:canonical}
identifies $\cT_\pm-\cT_r=-(\log5)/\pi$.

\emph{What changes relative to \cite{OpenAI_R}.} Parts~(i)--(ii) extend the
orbit convergence of \Rcite{Lemma~5.4} and the calibration
\Rcite{Thm.~6.1} (Theorem~\ref{thm:R-calibration}) from the ordinary orbit
to the inclined orbits; the inclined first vector enters only through the
caps. Part~(iii) has no counterpart in~\cite{OpenAI_R}.

The next statement is the form of the comparison estimates used in
Section~\ref{sec:trajectories}.

\begin{corollary}[Comparison along a common ordinary tail]
\label{cor:inclined-interface}
Consider two admitted inputs at layer $j$, on common complete label
lists, to a common ordinary step. Their histories may differ in the first
observation, which is ordinary or inclined, and they share their $m\ge0$
most recent ordinary observations. Let $\eps_h$ be their history
discrepancy (Section~\ref{subsec:R-framework}), so that $\eps_h\le L^{-m}$,
put $\lambda=b_2-b_1$, let $u$ be the shape discrepancy
(Section~\ref{subsec:R-framework}) in the weights of
Theorem~\ref{thm:C4-step}, let $\delta^\Delta_j=\norm{f_2-f_1}_{7,j,A}$,
and let $\mathcal R$ and $\mathcal R^\Delta$ be the raw output error norm
and the raw output error discrepancy, before the aligned values and
Hessians are extracted. With $g$ either input fluctuation parameter, up
to a fixed factor,
\begin{gather}
 u'\le\varrho_{\rm sh}u+C_LH_j^{C_R}\eps_h+C_LH_j^{-b_*}\abs\lambda,
 \label{eq:inclined-shape}\\
 \mathcal R\le\varrho_1\delta_j+C_Lg^{4.6},\qquad
 \mathcal R^\Delta\le\varrho_1\delta^\Delta_j
 +C_L\operatorname{poly}(M_j,p_j)\,\delta_j
 \Bigl(\eps_h+\frac{\abs\lambda}{H_j}\Bigr)
 +C_Lg^{4.5}\Bigl(u+\eps_h+\frac{\abs\lambda}{H_j}\Bigr),
 \label{eq:inclined-raw}
\end{gather}
with $\varrho_{\rm sh}<1$ and $b_*>0$ as in
Theorem~\ref{thm:C4-step}\textup{(v)}, the exponent $C_R$
of~\eqref{eq:R-shape}, and the old-error response $\varrho_1$ of
Theorem~\ref{thm:C4-step}\textup{(iv)}.
\end{corollary}

\emph{What changes relative to \cite{OpenAI_R}.}
Estimates~\eqref{eq:inclined-shape} and~\eqref{eq:inclined-raw} are
\Rcite{eqs.~(5.12), (5.39)} in the quarter-turn class
(Theorem~\ref{thm:C4-step}(v)), with $\eps_h$ measured by the common
ordinary tail. The coupling forcing $C_LH_j^{-b_*}\abs\lambda$ is that
of~\cite{OpenAI_R}; Lemma~\ref{lem:fine-forcing} sharpens it. For $m=0$ one
of the two inputs has no ordinary observation in its history: it is a
microscopic input, or the first output of an inclined run, which obeys the
caps of Proposition~\ref{prop:inclined-step}.

The proofs of Propositions~\ref{prop:inclined-step}
and~\ref{prop:inclined-canonical} and of
Corollary~\ref{cor:inclined-interface} are given in
Appendix~\ref{app:inclined}.

\subsection{The fine coupling forcing}\label{subsec:fine-forcing}

The coupling forcing in the comparison estimate~\eqref{eq:R-shape}
of~\cite{OpenAI_R} is $C_LH_j^{-b_*}\abs\lambda$, with an unspecified
$b_*>0$. In Section~\ref{sec:trajectories} this forcing is multiplied by the
source cap $R_j=H_j^{-1/10}$ and summed over all layers; since
$H_j=H+\gamma j$ grows linearly in $j$, the sum $\sum_jR_jH_j^{-b_*}$ is
finite only if $b_*>9/10$, which~\cite{OpenAI_R} does not assert, whereas
the forcing $(\log H_j)^D\abs\lambda/H_j$ of the following lemma gives
$\sum_jR_j(\log H_j)^D/H_j<\infty$.

\begin{lemma}[Fine coupling forcing]\label{lem:fine-forcing}
Choose the constants in the order of Section~\ref{app:constants}; the
reference scales and caps are~\eqref{eq:layer-scales},
\eqref{eq:regular-cap} and~\eqref{eq:mandatory-cover}. Let
$\varrho_{\rm sh}\in(L^{-1},1)$ be the rate of
Theorem~\ref{thm:C4-step}\textup{(v)}. There are exponents
$1\le C_R\le D$, where $C_R$ is the exponent of~\eqref{eq:R-shape} (enlarged to
one if necessary) and $D$ is chosen after $P_0$, such that, for every
$\eta\in(0,1/20)$, there are constants $C_L$ and $H_*$ with the following
properties for $H\ge H_*$. The constants do not depend on the depth, the
layer, the free histories, the admitted period, or the couplings in the
admitted bands.
\begin{enumerate}[label=\textup{(\roman*)}]
\item \emph{Ordinary steps.} Consider two inputs to a common ordinary step
from layer $j$, on common label lists, along admitted histories
(Definition~\ref{def:C4-class}), including histories with an inclined first
step. Let their couplings $b_{1,j},b_{2,j}$ be admitted, and put
$\lambda_j=b_{2,j}-b_{1,j}$. Let $u_j$ be their shape discrepancy
(Section~\ref{subsec:R-framework}), in the bulk or as the maximum over the
bulk and any family of admitted periods, and let $\eps_h$ be their history
discrepancy, as in Theorem~\ref{thm:C4-step}\textup{(v)}. Then
\begin{align}
 u_{j-1}&\le\varrho_{\rm sh}u_j+C_LH_j^{C_R}\eps_h
   +C_L(\log H_j)^D\frac{\abs{\lambda_j}}{H_j},
 \label{rg:eq:fine-shape}\\
 \abs{\Delta_{2,j}-\Delta_{1,j}}&\le C_LH_j^{-1-\eta}
   \Bigl(u_j+\eps_h+\frac{\abs{\lambda_j}}{H_j}\Bigr),
 \label{rg:eq:fine-delta}
\end{align}
where $\Delta_{i,j}$ is the remainder $\Delta$ in~\eqref{eq:coupling-step}
for the $i$-th input.
\item \emph{Initialization.} Let $b_{1,N},b_{2,N}\in[H_N/2,2H_N]$, and
represent the nearest-neighbor densities with these bare couplings at
layer~$N$ as in Definition~\ref{def:admitted}, with the initial covering gas
of Definition~\ref{init:def:cover}. Then, in the bulk and on every admitted
period,
\begin{equation}
 u_N\le C_L\frac{\abs{\lambda_N}}{H_N}
 \le C_L(\log H_N)^D\frac{\abs{\lambda_N}}{H_N}.
 \label{rg:eq:fine-initial}
\end{equation}
\item \emph{Inclined first step.} Let $O\in\{O_+,O_-\}$ and apply the
inclined first observation of sign $O$ to the two densities
of~\textup{(ii)}. Then \eqref{rg:eq:fine-shape}
and~\eqref{rg:eq:fine-delta} hold for this step, with $j=N$ and
$\eps_h=0$, in the bulk and on every compatible period.
\end{enumerate}
\end{lemma}

\emph{What changes relative to \cite{OpenAI_R}.} The proof of
\Rcite{Thm.~5.1} states, without a display, that the coupling dependence
costs a polynomial in $M_j,p_j$ times $\abs\lambda/H_j$.
Appendix~\ref{app:forcing} derives~\eqref{rg:eq:fine-shape}
and~\eqref{rg:eq:fine-delta} from the displayed estimates of
\Rcite{\S5}, and proves~\eqref{rg:eq:fine-initial} from
Lemma~\ref{init:lem:cover}. Section~\ref{sec:trajectories} uses these
estimates, with $\eps_h=0$ at the inclined step.
\section{Renormalization with sources}\label{sec:sources}

The moments of the field are derivatives of generating functions. We
therefore multiply the microscopic density by $\exp(\sum_xz_x\cdot q_x)$,
with independent complex variables $z_x\in\C^4$, the \emph{sources}, and
carry this factor exactly through every renormalization step. Three later
arguments use the resulting representation.
\begin{itemize}
\item Section~\ref{sec:hierarchy} constructs the Schwinger hierarchy from
generating functions of cell sums of the spins at a fixed layer
(Proposition~\ref{prop:collected-inputs}).
\item Section~\ref{sec:trajectories} compares these generating functions
along runs with matched offsets (Corollary~\ref{cor:source-matching}), and
compares the field normalizations $B_{P,N,s}=\prod_{j=1}^Nc_{P,N,s,j}^{-1}$
of ordinary and inclined runs (Proposition~\ref{prop:source-products});
here $c_{P,N,s,j}$ is the normalization scalar $c_j$ below, at the step from
layer $j$ of the run of type $P\in\{r,+,-\}$, depth $N$ and bare offset
$s$.
\end{itemize}

After a step the source exponent is again a \emph{leading term}
$\sum_Y\zeta_Y\cdot V_Y$, in the block spins $V_Y$ and new sources
$\zeta_Y\in\C^4$, plus regular records of positive source degree; the
covering activities acquire parts of positive source degree with the same
mandatory inventories. The new sources are normalized so that the leading
term has coefficient one. The normalization factor $c_j$ is a bulk scalar
with $|c_j-1|\le C_LH_j^{-1/10}$, and a source that is constant on a block
of side $l$ becomes $l^2c_j$ times its common value.
Theorem~\ref{thm:source-step} states that this class is preserved by the
step, with the cap $R_j=H_j^{-1/10}$ on the regular source records and the
cap $w_j$ on the source part of the covering activities, and that two runs
obey comparison inequalities of the type of Theorem~\ref{thm:R-step}. At
zero sources the step is the source-free step of Section~\ref{sec:rg}, so
the trajectories of that section are unchanged.

\paragraph{Relation to \cite{OpenAI_R} and \cite{OpenAI_C3}.}
The manuscript \cite{OpenAI_R} has no sources. The architecture is that of
the source step for the $O(3)$ model, \Ccite{Prop.~9.1} and \Ccite{\S14},
and of its consequences \Ccite{Cor.~9.2, Prop.~9.3}, which
Section~\ref{sec:trajectories} adapts: a coefficient algebra summing all
source degrees, the exact splitting of the leading term, a bulk
normalization scalar with a winding compensation, inflated tree bounds with
two retained orders, the closure of the caps, and the simultaneous bulk and
period discrepancy \Ccite{eq.~(14.2)}. Five things are new for $O(4)$:
\begin{enumerate}[label=\textup{(\alph*)}]
\item the sources have four Cartesian components, and every estimate sums
all source degrees with constants independent of the degree;
\item the quaternion chart: covariance is the proper $SO(4)$ covariance of
Lemma~\ref{lem:proper-frame}, aligned values come from the proper
stabilizer, and anchors are removed by right multiplication with $q_o^{-1}$;
\item the chiral slots: the source-free part carries the slots with
alternating tensors of Lemma~\ref{lem:chiral-slots}, and every source
argument uses only proper rotations;
\item the degree-one vector transfer is proved from R's empty-pattern
prediction map \Rcite{eqs.~(4.3), (5.22), (5.37)}, in place of the ambient
normal-component argument of \cite{OpenAI_C3};
\item the step is proved along the quarter-turn histories of
Section~\ref{sec:rg}, including the inclined first step of side $5L$ and
the listed rectangular and sheared periods, and the source prescription is
covariant under the mirror reflection of the two inclined families.
\end{enumerate}

\paragraph{Scope.}
A \emph{step} is an ordinary step ($l=L$) of an admitted history
(Definition~\ref{def:C4-class}), whose free history is purely ordinary or
begins with one inclined observation, or the inclined first step ($l=5L$)
of Proposition~\ref{prop:inclined-step}. Its scalar input is
\Rcite{Lemmas~4.1--4.2} for a purely ordinary history,
Theorem~\ref{thm:C4-step} with \Ccite{Props.~4.3--4.4} for an ordinary step
after an inclined first observation, and Proposition~\ref{prop:inclined-step}
for $l=5L$, whose scalar history is empty. The statements of this section
hold in the bulk; on R's admitted squares of side $mL^j$ with $m$ dyadic
and $m\ge C_{\rm adm}M_0$; and on the listed periods of
Proposition~\ref{prop:rectangles}, namely the axis members
$\mathfrak P^{\rm ax}_j$ and the sheared members $\mathfrak P^{\rm sh}_N$
of~\eqref{eq:aspect-list}. A sheared member carries one inclined first
observation of matching sign, and its period at layer $j<N$ is $WL^j\Z^2$.
All minimum-side and divisibility conditions of
Proposition~\ref{prop:rectangles} remain in force. The admission constant
$C_{\rm adm}$ of Section~\ref{subsec:R-framework}, chosen after $L$ in
Appendix~\ref{app:periods}, is large enough also for the read
neighborhoods and the short records of the source step. Constants do not depend on
the period. As in Theorem~\ref{thm:R-step}, iterating the step requires the
source-free output coupling to lie in the next admitted band; the admitted
runs of Sections~\ref{sec:trajectories}--\ref{sec:spectral} provide this,
and sources do not change it (Lemma~\ref{src:lem:degree-zero}).

\paragraph{Organization.}
Section~\ref{src:subsec:ideas} explains the main ideas.
Section~\ref{src:subsec:class} defines the source-extended class.
Section~\ref{src:subsec:step} states the source step: the exact raw output,
the normalization scalar, the step with its caps and comparison estimates,
the commutation with evaluation at zero sources, and mirror covariance.
Section~\ref{src:subsec:conversion} converts the per-anchor norms at a fixed
layer into the bounds on a torus used in Section~\ref{sec:trajectories}.
The technical ingredients of the step (the
coefficient algebra, the prepared factors with sources, the degree-one
vector transfer, the connected source sums and the fine source forcing)
are stated and proved in Appendix~\ref{app:sources}, which also contains
the proofs of all results of this section. A table at the start of that
appendix locates each statement and its proof.

\subsection{Main ideas}\label{src:subsec:ideas}

\paragraph{Proper covariance in the quaternion chart.}
Whole Cartesian tensors of the class are invariant under simultaneous
proper rotations of the spins and of the sources. For a record
$z_o\cdot F(V)$ of degree one this means $F(\mathsf AV)=\mathsf AF(V)$ for
$\mathsf A\in SO(4)$. By Lemma~\ref{lem:proper-frame}(ii) the stabilizer of
a unit vector fixes only its span, so
\begin{equation}
 F(v,\dots,v)=a\,v\qquad(v\in S^3)
 \label{src:eq:aligned-value}
\end{equation}
with a real scalar $a$, the \emph{aligned value}. Right multiplication by
$q_o^{-1}$ is a proper rotation. Hence $\widehat F=F-a\,q_o$ can be written
$\widehat F(q)=f(A)\,q_o$, with relative logarithms $A_x=\Log(q_xq_o^{-1})$
and $f(0)=0$ (Lemma~\ref{appF:lem:anchor}). Only proper rotations are used,
so odd tensors and chiral slots are kept throughout.

\paragraph{The leading term.}
A step substitutes $z_x=\widetilde\zeta_{[x]}/l^2$, where $[x]$ is the block
of $x$ and $\widetilde\zeta$ is a \emph{raw} coarse source. Each block has
exactly $l^2$ sites, so the leading exponent splits exactly, as
in~\eqref{src:eq:leading} below, into $\sum_Y\widetilde\zeta_Y\cdot V_Y$ and
the remainder $l^{-2}\sum_x\widetilde\zeta_{[x]}\cdot(q_x-V_{[x]})$. Near a
core the remainder costs at most $e^{16|A_c|/l^2}$ at radius two, which the
core reserve pays (Lemma~\ref{appF:lem:core}). Away from cores
$q_x-V_{[x]}$ is small on the plateau of the prediction, and the remainder
is of order $g$ up to fixed powers of $\log H_j$
(Lemma~\ref{appF:lem:remote}). Together with the old source data these
pieces form four new classes of prepared factors. For them
Proposition~\ref{prop:source-envelopes} verifies the hypotheses of R's joint
Gaussian product estimate, and all source degrees are summed in the
absolute coefficient norms of Lemma~\ref{lem:coefficient-algebra}.

\paragraph{The aligned projection.}
A degree-one record of the class vanishes at alignment. Its isolated
transfer through the step then gains a factor $C/l$
(Lemma~\ref{lem:vector-transfer}), because its value at the predicted
configuration is controlled by the relative prediction, whose size is
$C/l+o_H(1)$ \Rcite{eq.~(5.37)}. A degree-one function with nonzero aligned
value does not contract: $F(q)=q_o$ is transferred to approximately
$V_{[o]}$, and the $l^2$ fine anchors of a block, each with the factor
$2/l^2$ at radius two, give an order-one contribution. The aligned values of
the output are therefore removed from the records and collected in the
leading term.

\paragraph{Normalization and the winding identity.}
The aligned values $a_i$ of the raw bulk degree-one output records are
summed per anchor, $c_j=1+\sum_{i:Y_i=Y}a_i$
(Lemma~\ref{lem:source-normalization}). This is a bulk scalar, and the
normalized sources $\zeta=c_j\widetilde\zeta$ restore the coefficient one. On
a finite period some bulk records have no short counterpart. The exact
winding identity~\eqref{src:eq:winding-identity} compensates each of them by
a winding record, so the same bulk scalar $c_j$ is used on every period and
no period-dependent scalar is extracted.

\paragraph{Two retained orders.}
Apart from the isolated transfers, every connected source term contains a
new remote source letter, of order $g$; or two old source uses, of order
$R_j^2$; or one old source use and an ordinary correction, of order $R_jg$
(Lemma~\ref{src:lem:trees}). Since $R_{j-1}\asymp H_j^{-1/10}$ and
$g\asymp H_j^{-1/2}$, all of these are $o(R_{j-1})$ after fixed logarithmic
losses, while the isolated transfers give $(C/l)R_j$. This closes the
regular cap. The source parts of the covering activities keep a compulsory
reserve $e^{-c_Lp_j^{3/10}}$, which is much smaller than $w_{j-1}$.

\paragraph{The fine source forcing.}
Section~\ref{sec:trajectories} sums the source forcing over all layers.
The coupling forcing $C_LH_j^{-b_*}|\lambda|$ of~\eqref{eq:R-shape} would
not suffice for this. A change $\lambda_j$ of the precise coupling enters
every source channel only through the relative factor $|\lambda_j|/H_j$
(Lemma~\ref{src:lem:fine-source}), as it does in the source-free channels
by Lemma~\ref{lem:fine-forcing}.

\paragraph{Degree zero.}
Evaluation at zero sources is a homomorphism of the coefficient algebra,
and every newly selected source letter has zero constant term. Hence it
commutes with every operation of the step, and the source-free step, the
coupling trajectory and the volume scalar are unchanged
(Lemma~\ref{src:lem:degree-zero}). The normalization scalar $c_j$ belongs to
the source sector and is distinct from the volume scalar.

\subsection{The source-extended class}\label{src:subsec:class}

Fix a layer $j$ of an admitted history, with the scales
of~\eqref{eq:layer-scales}, the derivative order $k=8$ and the support
exponent $A=64$. Attach to every site $Y$ of the layer-$j$ lattice or
torus $\Lambda_j$ a variable $z_Y\in\C^4$. For a finitely supported
multi-index $\alpha:\Lambda_j\times\{1,2,3,4\}\to\N_0$ put
\[
 z^\alpha=\prod_{Y,a}(z^a_Y)^{\alpha(Y,a)},\qquad
 |\alpha|=\sum_{Y,a}\alpha(Y,a),\qquad
 \beta_\alpha(Y)=\sum_a\alpha(Y,a).
\]
We call $|\alpha|$ the \emph{source degree} of the monomial and the multiset
$\beta_\alpha$ its \emph{source-site multiset}; repetitions are retained.
The dot product $z_Y\cdot V_Y=\sum_az^a_YV^a_Y$ is complex bilinear.

\begin{definition}[The source-extended class]\label{def:source-class}
A density of the \emph{source-extended class} at layer $j$ has the form
\begin{equation}
 e^{v|\Lambda_j|}\,e^{X_j(V)}
 \exp\Bigl\{\sum_Yz_Y\cdot V_Y+\sum_\nu\one_{X_\nu}(V)\,G_\nu(V;z)\Bigr\}\,
 \Xi_j(V;z),
 \label{src:eq:density}
\end{equation}
where $e^{v|\Lambda_j|}e^{X_j}\Xi_j(\cdot;0)$ is a density of the
quarter-turn class (Definition~\ref{def:C4-class}): $v$ is its bulk volume
scalar, which does not depend on the sources, and $X_j$ consists of the
kinetic, canonical and regular terms of~\eqref{eq:density}. The terms
used are those of Definition~\ref{def:records} and of the glossary in
Section~\ref{subsec:glossary}. The other data are as follows.
\begin{enumerate}[label=\textup{(\roman*)}]
\item \emph{Regular source records.} A regular source record $\nu$ has a
designated \emph{source anchor} $o_\nu$, a nonempty finite source-site
multiset $\beta_\nu$ containing $o_\nu$, a mask graph $X_\nu$, a complete
support $P_\nu$ and a connected lifted record of integer load $s_\nu\ge1$
(Definition~\ref{def:records}). It carries
\[
 G_\nu(V;z)=\sum_{\alpha:\,\beta_\alpha=\beta_\nu}G_{\nu,\alpha}(V)\,z^\alpha .
\]
In degree one the anchor is the unique source site. An absolutely
convergent series on a fixed finite set of source sites, with one support
and one load for the whole series, may be kept as one record, provided every
nonzero monomial contains the anchor; it may be split by source-site
multisets. Where a rule admits several anchors, the record is split
equivariantly among them, with nonnegative weights summing to one. The caps
below are measured on these anchored lists.
\item \emph{Coefficients and supports.} Each $G_{\nu,\alpha}$ is a real
$C^8$ function on the graph domain
\begin{equation}
 \mathcal D_{X,j}=\{V:|V_x-V_y|<4t_j\ \text{for }xy\in X\},\qquad
 \one_X=\one\{|V_x-V_y|\le t_j\ \text{for }xy\in X\},
 \label{src:eq:domain}
\end{equation}
with $X=X_\nu$; the masked function is zero off its mask, and one-site
graphs are allowed. The numerical spin arguments and the paths that specify
the graph domain are retained. The complete support contains every source
site and the anchor. It also contains every read of the coefficient: spins,
profiles, masks, and eligibility and status queries, including absence
answers. Mean and inverse windows contribute their full read sets with
their hole queries, and the connecting provenance belongs to the complete
support. The mask graph and the complete support are distinct data: adding
a status or source read to the support adds no chord predicate to the
mask. Records obey the conventions of
Definition~\ref{def:records}, and source multiplicities are algebraic data,
not geometric positions. Shortness is decided on the complete lifted
derivation, including the source sites and the anchor. A short record has
the formula of its bulk counterpart; every other record is winding, even if
its numerical function reads one site.
\item \emph{Alignment.} A bulk or short record of degree one has the form
$G_\nu=z_{o_\nu}\cdot F_\nu(V)$ with $F_\nu(v,\dots,v)=0$ for $v\in S^3$.
Winding records of degree one and records of degree at least two carry no
alignment or affine-Hessian normalization. A spin-independent term of
degree at least two remains in its source-supported regular record.
\item \emph{Regular source norm.} Let $\|D^hF\|_{X,o,j}$ be the supremum on
$\mathcal D_{X,j}$ of the mixed field derivatives of order $h$ in the
directions $V_x(\theta)=\exp(\sum_i\theta_iv_{i,x})V_x$,
$|v_{i,x}|\le t_j(1+\dist(x,o))^8$, of \Rcite{eq.~(5.7)}, with $o=o_\nu$.
Put
\begin{equation}
\begin{gathered}
 [F]_{k,j}=\sum_{h=0}^k\|D^hF\|_{X,o,j},\qquad
 [G_\nu]_{k,j;r}=\sum_\alpha r^{|\alpha|}[G_{\nu,\alpha}]_{k,j},\\
 \|G\|_{k,j,A;r}=\sup_o\sum_{\nu:\,o_\nu=o}e^{As_\nu}[G_\nu]_{k,j;r}.
\end{gathered}
 \label{src:eq:regular-norm}
\end{equation}
\item \emph{Covering labels.} A covering label $\lambda$ has a fixed nonempty
bond inventory $D_\lambda$, a complete support $P_\lambda$, a load
$s_\lambda\ge1$, and a weight $k_\lambda(V;z)=k^0_\lambda(V)+k^{\rm
src}_\lambda(V;z)$, where $k^{\rm src}_\lambda$ has positive source degree
and bounded measurable coefficients. Every coefficient vanishes unless
$D_\lambda\subset D(V)=\{e:|d_eV|>t_j\}$, and every source variable of
$k^{\rm src}_\lambda$ sits at a site of $P_\lambda$. A label with
$k^0_\lambda\ne0$ keeps its source-free support and compatibility data;
source reads that do not fit them are placed on a separate label with zero
constant coefficient, the enlarged complete support and the same inventory,
and the zero-degree copy keeps its support. Copies with the same
inventory and support are incompatible, and their weights may be added;
other combinations of copies require an exact regrouping of compatible
covers. Extra internal compatibility data remain part of the label. The covering sum is the mandatory
cover~\eqref{eq:mandatory-cover}, for coefficients of either sign:
\begin{equation}
 \Xi_j(V;z)=\sum_{\substack{\Gamma:\ P_\lambda\ \text{disjoint}\ (\lambda\in\Gamma)\\
 \bigsqcup_{\lambda\in\Gamma}D_\lambda=D(V)}}\ \prod_{\lambda\in\Gamma}k_\lambda(V;z),
 \qquad
 \|k^{\rm src}\|_{j,A;r}=\sup_x\sum_{\lambda:\,x\in P_\lambda}e^{As_\lambda}
 \sum_\alpha r^{|\alpha|}\|k^{\rm src}_{\lambda,\alpha}\|_\infty .
 \label{src:eq:cover}
\end{equation}
\item \emph{Caps.} At source radius one,
\begin{equation}
 \|G\|_{8,j,A;1}\le R_j:=H_j^{-1/10},\qquad
 \|k^{\rm src}\|_{j,A;1}\le w_j=e^{-p_j^{1/4}} .
 \label{src:eq:caps}
\end{equation}
The source-free activities $k^0$ obey their own cap $w_j$ of
\eqref{eq:mandatory-cover}, so the combined list obeys the cap $2w_j$.
\item \emph{Covariance.} The coefficients are real. Whole Cartesian tensors
are properly $SO(4)$-covariant: $G_\nu(\mathsf AV;\mathsf Az)=G_\nu(V;z)$
and $k_\lambda(\mathsf AV;\mathsf Az)=k_\lambda(V;z)$ for $\mathsf A\in SO(4)$
acting on every spin and every source. All lists are covariant under
translations and under the complete-label quarter-turn action of
Definition~\ref{def:C4-class}(i): source multisets, anchors, spin reads,
masks, eligibility tests, both answers of every status query, inventories,
phases and lifted records are transported together, and spatial maps leave
the Cartesian component indices unchanged. On a nonsquare quotient this is
covariance with respect to the transformed quotient. The prescriptions of
the two inclined first steps, including centers and phases, are reflected
partners under $R_cx=(x^0,1-x^1)$, which fixes the cell center
$(\frac12,\frac12)$. Covering weights are transported together with their
complete labels. These rules apply to preparation, anchoring, extraction
and reassembly, and all norms are taken in the Cartesian components of the
sources, for every source degree.
\item \emph{Initial data.} At the microscopic layer $N$ the density is
$e^{\beta\sum q_x\cdot q_y+\sum_xz_x\cdot q_x}$, represented
by~\eqref{init:eq:density}: the source factor stays outside the initial gas
of Definition~\ref{init:def:cover}, whose exactness and cap are
Lemma~\ref{init:lem:cover}, and $G=k^{\rm src}=0$. This holds for an
ordinary and for either inclined first step.
\item \emph{Discrepancies.} Two densities at layer $j$ are compared on
common complete records and inventories, padded by zero, with common
reference scales and masks. With fixed weights $a_G,a_K>0$, independent of
$j$ and of the period, put, for the bulk and for each compared finite
period $T$,
\begin{equation}
 v^{{\rm src},T}_j=\frac{a_G}{R_j}\|G_2-G_1\|_{7,j,A;1}
 +\frac{a_K}{w_j}\|k^{\rm src}_2-k^{\rm src}_1\|_{j,A;1},
 \qquad
 v^{\rm src}_j=\max\Bigl\{v^{{\rm src},{\rm bulk}}_j,\ \sup_Tv^{{\rm src},T}_j\Bigr\},
 \label{src:eq:vsrc}
\end{equation}
as in \Ccite{eq.~(14.2)}; for a bulk comparison the supremum is omitted. With
the shape, coupling and history discrepancies $u_j$,
$\lambda_j=b_{2,j}-b_{1,j}$ and $\eps_h$ of Section~\ref{subsec:R-framework}
we write
\begin{equation}
 \mathfrak d_j=u_j+\eps_h+\frac{|\lambda_j|}{H_j}.
 \label{src:eq:eta}
\end{equation}
\end{enumerate}
\end{definition}

\emph{What changes relative to \cite{OpenAI_R}.} \cite{OpenAI_R} has no
sources; the source-free part is the quarter-turn class of
Section~\ref{sec:rg}. The source data follow
\Ccite{Prop.~9.1, eq.~(14.2)}; the changes are the four Cartesian
components, the proper $SO(4)$ covariance, and the complete-label
quarter-turn and mirror covariance of~(vii).

The normalization scalar $c_j$ of a step is defined from the universal bulk
list with independent sources, and the same scalar is used on every period
(Lemma~\ref{lem:source-normalization}). For this reason $v^{\rm src}_j$
always includes the bulk, also when the numerical inputs on a period
coincide.

\subsection{The source step}\label{src:subsec:step}\label{src:subsec:normalization}

\paragraph{The substitution and the leading term.}
Consider one step from layer $j$ with block side $l\in\{L,5L\}$. Substitute
the fine sources by
\begin{equation}
 z_x=\widetilde\zeta_{[x]}/l^2,
 \label{src:eq:substitution}
\end{equation}
where $[x]$ is the block containing $x$ and the raw coarse sources
$\widetilde\zeta_Y\in\C^4$ are measured at radius $r\le2$, so that the fine
radius is $r/l^2\le1$. Every block has exactly $l^2$ sites; for the inclined
cells this is Theorem~\ref{thm:C3-scalar}(i). With $T_x=V_{[x]}$ the leading
exponent splits exactly:
\begin{equation}
 l^{-2}\sum_x\widetilde\zeta_{[x]}\cdot q_x
 =\sum_Y\widetilde\zeta_Y\cdot V_Y
 +l^{-2}\sum_x\widetilde\zeta_{[x]}\cdot(q_x-T_x).
 \label{src:eq:leading}
\end{equation}
The source-free factors are prepared as in R's step \Rcite{\S\S5.2--5.3}, with
the same Gaussian means, covariances and exceptional reserves; for the
inclined step they are those of Proposition~\ref{prop:inclined-step}(v). The
second term of~\eqref{src:eq:leading} and the old source data give four
new classes of prepared factors (Section~\ref{appF:sec:classes}).

\paragraph{The raw output.}
Before the linear sources are normalized, the step maps a density of the
source-extended class exactly to
\begin{equation}
 e^{v'|\Lambda'|}\,e^{X'_0(V)}
 \exp\Bigl\{\sum_Y\widetilde\zeta_Y\cdot V_Y
 +\sum_i\one_{X_i}(V)\,U_i(V;\widetilde\zeta)\Bigr\}\,
 \Xi'_{\rm raw}(V;\widetilde\zeta),
 \label{src:eq:raw-density}
\end{equation}
where $v'$ is the bulk volume scalar of the output,
$e^{v'|\Lambda'|}e^{X'_0}\Xi'_{\rm raw}(\cdot;0)$ is the source-free
output of the step, every $U_i$ has positive source degree and contains its
anchor in every monomial, and every covering label has a nonempty output
inventory (Lemma~\ref{src:lem:reassembly}). Throughout we write
\begin{equation}
 \Upsilon_j=C_L(1+M_j+p_j)^{d_{\rm prim}}
 \label{src:eq:upsilon}
\end{equation}
for a polynomial allowance of this form; within a proof it may be replaced
by a fixed power of itself finitely often. Here $d_{\rm prim}$ is the
primitive degree of
Appendix~\ref{app:constants}, fixed before $P_0$. For two inputs we write
\begin{equation}
 x=R_j^{-1}\|G_2-G_1\|_{7,j,A;1},\qquad
 y=w_j^{-1}\|k^{\rm src}_2-k^{\rm src}_1\|_{j,A;1}
 \label{src:eq:xy}
\end{equation}
for the normalized input discrepancies. In a simultaneous comparison, $x$
and $y$ denote the separate maxima over the bulk and the compared periods;
in particular a missing-bulk compensation on a period uses the bulk
discrepancy. Lemma~\ref{src:lem:reassembly} bounds the raw records $U_i$ and
the raw covering list at raw radius two, and their differences in terms
of $x$, $y$ and $\mathfrak d_j$.

\begin{lemma}[Source normalization]\label{lem:source-normalization}
Write the bulk degree-one records of~\eqref{src:eq:raw-density} as
$U_i=\widetilde\zeta_{Y_i}\cdot F_i(V)$. Then $F_i(v,\dots,v)=a_iv$ with
$a_i\in\R$, and the absolutely convergent sum
\begin{equation}
 c_j=1+\sum_{i:\,Y_i=Y}a_i
 \label{src:eq:c}
\end{equation}
does not depend on $Y$. It is defined from the universal bulk list with
independent sources, before any finite-source specialization, and the same
scalar is used on every period of the scope. For $H$ large, uniformly in the
layer and the depth,
\begin{equation}
 |c_j-1|\le C_LR_j,\qquad c_j\ge\tfrac34 .
 \label{src:eq:c-bounds}
\end{equation}
For two inputs, with $x,y$ as in~\eqref{src:eq:xy},
\begin{equation}
 |c_{2,j}-c_{1,j}|\le C_LR_j\bigl\{x+y+\Upsilon_j\mathfrak d_j\bigr\}.
 \label{src:eq:c-difference}
\end{equation}
On every period $T$ of the scope, the degree-one part of the exponent
of~\eqref{src:eq:raw-density}, leading term included, equals
\begin{equation}
\begin{aligned}
 &c_j\sum_Y\widetilde\zeta_Y\cdot V_Y
 +\sum_{i\in\mathcal S_T}\one_{X_i}\,\widetilde\zeta_{Y_i}\cdot\bigl(F_i-a_iV_{Y_i}\bigr)
 -\sum_{i\in\mathcal S_T}\bigl(1-\one_{X_i}\bigr)\,a_i\,\widetilde\zeta_{Y_i}\cdot V_{Y_i}\\
 &\qquad+\sum_{w\in\mathcal W_T}\one_{X_w}\,\widetilde\zeta_{Y_w}\cdot F^T_w
 -\sum_{i\in\mathcal B_T\setminus\mathcal S_T}a_i\,\widetilde\zeta_{Y_i}\cdot V_{Y_i}.
\end{aligned}
\label{src:eq:winding-identity}
\end{equation}
Here $\mathcal B_T$ instantiates every bulk degree-one template once at every
anchor of a fundamental domain of $T$, with its lifted displacements and
provenance; $\mathcal S_T\subset\mathcal B_T$ consists of the templates whose
short counterpart is present on $T$; and $\mathcal W_T$ is the set of winding
degree-one records on $T$, with functions $F^T_w$. Each term of the last
sum is an unconditional winding regular record carried by the long record
of its template, with norm at most a universal multiple of $|a_i|$. Winding
records are not normalized.
\end{lemma}

\emph{What changes relative to \cite{OpenAI_R}.} The lemma is the bulk
normalization of \Ccite{Prop.~9.1}, which has no counterpart
in~\cite{OpenAI_R}. Relative to~\cite{OpenAI_C3}, the aligned value is
defined by the proper stabilizer (Lemma~\ref{lem:proper-frame}(ii)), and
the periods include the rectangular and sheared periods of
Proposition~\ref{prop:rectangles}. The sum over the off-mask terms
in~\eqref{src:eq:winding-identity} is the \emph{off-mask correction};
Lemma~\ref{src:lem:offmask} transfers it exactly to the covering sum. Higher
source degrees, including spin-independent ones, stay in their anchored
regular records.

\begin{theorem}[The source step]\label{thm:source-step}
Choose the constants in the order of Appendix~\ref{app:constants}, with
$k=8$; in particular the logarithmic exponent $D$ is chosen after $P_0$.
Consider a step from layer $j$, ordinary or the inclined first
step, in the bulk or on a period of the scope, applied to a density of the
source-extended class with admitted coupling. The constants below do not
depend on the depth, the layer or the period.
\begin{enumerate}[label=\textup{(\roman*)}]
\item \emph{Exact step.} Under the substitution
\begin{equation}
 z_x=\frac{\zeta_{[x]}}{l^2c_j},
 \label{src:eq:source-substitution}
\end{equation}
the output is exactly a density of the source-extended class at layer
$j-1$, in the \emph{normalized sources} $\zeta_Y$ in place of $z_Y$. Its
leading exponent is $\sum_Y\zeta_Y\cdot V_Y$, it has no source-dependent
volume scalar, and its degree-zero part is the source-free output of the
step (Theorems~\ref{thm:R-step} and~\ref{thm:C4-step}, or
Proposition~\ref{prop:inclined-step}). In particular a fine source that is
constant on a block becomes $l^2c_j$ times its common value.
\item \emph{Normalization.} The scalar $c_j$ is that of
Lemma~\ref{lem:source-normalization}. It is the same on every period, and
$c_j\ge\frac34$ and $|c_j-1|\le C_LR_j$.
\item \emph{Caps.} For a set $I$ of sites and $r>0$ write
\begin{equation}
 \mathbb D_r(I)=\bigl\{\zeta\in(\C^4)^I:\max_{Y,a}|\zeta^a_Y|\le r\bigr\},
 \qquad\mathbb D(I):=\mathbb D_1(I).
 \label{src:eq:polydisc}
\end{equation}
On the closed unit polydisc $\mathbb D(\Lambda_{j-1})$, with no restriction
on the number of sites carrying sources, the output
obeys $\|G'\|_{8,j-1,A;1}\le R_{j-1}$ and
$\|k'^{\,\rm src}\|_{j-1,A;1}\le w_{j-1}$. The source series are holomorphic
in the interior of $\mathbb D(\Lambda_{j-1})$ and absolutely convergent,
continuous and bounded on $\mathbb D(\Lambda_{j-1})$.
\item \emph{Comparison.} Consider two inputs to a common step (two ordinary
steps of admitted histories, or two inclined first steps of the same sign)
on common padded records at layer $j$, with $v^{\rm src}_j$ as
in~\eqref{src:eq:vsrc}, including the bulk and the supremum over the
compared periods. There is a fixed $\varrho_{\rm src}<1$, independent of
$H$ and of the period, such that
\begin{align}
 v^{\rm src}_{j-1}&\le\varrho_{\rm src}v^{\rm src}_j
 +C_L(\log H_j)^D\Bigl(u_j+\eps_h+\frac{|\lambda_j|}{H_j}\Bigr),
 \label{src:eq:source-comparison}\\
 |c_{2,j}-c_{1,j}|&\le C_LR_j\Bigl[v^{\rm src}_j
 +(\log H_j)^D\Bigl(u_j+\eps_h+\frac{|\lambda_j|}{H_j}\Bigr)\Bigr].
 \label{src:eq:scalar-comparison}
\end{align}
Individual outputs are estimated with eight field jets, and one difference
with seven. Two inputs that obey the caps~\eqref{src:eq:caps} satisfy
$v^{\rm src}_j\le C_L$.
\end{enumerate}
\end{theorem}

Iterating~(i), a terminal source is coupled to the
block sum of the fine spins divided by $\prod_jl_j^2c_j$; this is the field
normalization of Sections~\ref{sec:trajectories}--\ref{sec:spectral}.

\emph{What changes relative to \cite{OpenAI_R}.} At zero sources the
theorem is the source-free step of Section~\ref{sec:rg}, by the following
lemma. With sources it is the $O(4)$ form of \Ccite{Prop.~9.1}, with the
changes (a)--(e) listed at the start of this section. Its proof runs R's
step construction; Lemma~\ref{appF:lem:source-free-stages} identifies
the inherited stages acting on the source-free part, and the passage
table of Appendix~\ref{app:sources} lists the source extensions.
The proof uses claims~\ref{hyp:construction},
\ref{hyp:conventions}, \ref{hyp:history}, \ref{hyp:axis-block},
\ref{hyp:coupling} and~\ref{hyp:fluctuation} of
hypothesis~\ref{hyp:Rprime}.

\begin{lemma}[Degree zero]\label{src:lem:degree-zero}
Evaluation at zero sources commutes with every operation of the source
step: preparation, Gaussian, Haar and tag integration, connected
reassembly, the optional output-empty Mayer series, the extraction of the
degree-zero canonical, scalar and error terms, the off-mask and winding
corrections, and the division by $c_j$. Consequently the degree-zero part of
the output of Theorem~\ref{thm:source-step} is exactly the source-free
output, including its canonical map, the remainder $\Delta$ of
\eqref{eq:coupling-step}, the coupling and the bulk volume scalar $v'$.
\end{lemma}

\begin{proposition}[Inclined step and mirror covariance]\label{src:prop:mirror}
\begin{enumerate}[label=\textup{(\roman*)}]
\item The inclined first step, $l=5L$, is covered by
Theorem~\ref{thm:source-step}. Its proof uses the source-free geometry and
reserves of Proposition~\ref{prop:inclined-step}, and no further source
hypothesis.
\item Let $R_cx=(x^0,1-x^1)$ act on sites, leaving the Cartesian components
of spins and sources unchanged, and let $\mathcal R$ be the composite map of
Proposition~\ref{prop:inclined-canonical}(iii): it acts by $R_c$ on the
microscopic lattice and by $\tau_j\circ S$ on the lattice of each layer
$j\le N-1$, where $S=\operatorname{diag}(1,-1)$ and $\tau_j$ is an integer
translation. The whole source prescription is covariant under $\mathcal R$
as a family: $\mathcal R$ maps the run of type $+$ with given sources to the
run of type $-$ with the reflected sources, at the same couplings, layer by
layer, together with all anchors, masks, status answers, inventories,
phases, lifted records and the bulk sums~\eqref{src:eq:c}. Consequently, for
mirror runs of depth $N$ at the same bare offset $s$,
\begin{equation}
 c_{+,N,s,j}=c_{-,N,s,j}\qquad(1\le j\le N);
 \label{src:eq:mirror-c}
\end{equation}
these bulk scalars are invariant under the translations $\tau_j$. The
reflection exchanges the two sheared periods of~\eqref{eq:aspect-list} of
equal $W$.
\end{enumerate}
\end{proposition}

\emph{What changes relative to \cite{OpenAI_R}.} The proposition is new.
It is covariance of a prescription family under a spatial relabeling, and
it is the source part of the mirror covariance of
Proposition~\ref{prop:inclined-canonical}(iii).

\subsection{Conversion at a fixed layer}\label{src:subsec:conversion}

The per-anchor norms of Theorem~\ref{thm:source-step} control a density at a
fixed layer on a torus of any size. We use two source variables: raw
sources $\widetilde\zeta$ inside a step and normalized layer sources
$\zeta$. In Section~\ref{sec:trajectories} the normalized sources are
denoted $z_Y$.

\begin{lemma}[Fixed-layer conversion]\label{lem:layer-conversion}
Fix $K\ge0$, $L$ and $H$. Consider two densities of the source-extended class
at layer $K$, of two admitted runs, on a common admitted period of the scope
with $|\Lambda_K|$ sites at layer $K$, with common padded complete label lists,
inventories, compatibilities, graph masks and reference thresholds. Put
\begin{equation}
 \mathsf d_K=u_K+|\lambda_K|+v^{\rm src}_K+\eps_h .
 \label{src:eq:bar-eta}
\end{equation}
After removal of the source-independent volume scalars, the two
densities take the form
\[
 e^{X_i(V)+E_i(V;\zeta)}\Xi_i(V;\zeta),\qquad i=0,1.
\]
Here
\[
 E_i(V;\zeta)=\sum_Y\zeta_Y\cdot V_Y+\sum_X\one_X(V)\,G_{i,X}(V;\zeta).
\]
Let $I$ be a finite set of sites, let $\zeta_Y=0$ for $Y\notin I$, and let
$\mathbb D(I)$ be the closed unit polydisc~\eqref{src:eq:polydisc}. The constants
below depend on $K$, $L$ and $H$ only; they do not depend on $|\Lambda_K|$, on the
depths of the runs or on the position of $I$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item \emph{Localization.} If $\zeta$ vanishes outside $I$, then $G_{i,X}=0$
unless the anchor of $X$ lies in $I$, and $k^{\rm src}_{i,\lambda}=0$ unless
$P_\lambda$ meets $I$.
\item \emph{Discrepancies.} In absolute coefficient norms on $\mathbb D(I)$,
\begin{gather}
 \|X_1-X_0\|_\infty\le C_L|\Lambda_K||\lambda_K|+C_K|\Lambda_K|(u_K+\eps_h)\le C_K|\Lambda_K|\mathsf d_K,
 \label{src:eq:conversion-X}\\
 \sup_{\zeta\in\mathbb D(I)}\|E_1(\zeta)-E_0(\zeta)\|_\infty\le C|I|R_Kv^{\rm src}_K\le C_K|I|\,\mathsf d_K,
 \label{src:eq:conversion-E}\\
 \sup_x\sum_{\lambda:\,x\in P_\lambda}e^{2s_\lambda}\sup_{\zeta\in\mathbb D(I)}
 \|k_{1,\lambda}(\zeta)-k_{0,\lambda}(\zeta)\|_\infty\le C_K\mathsf d_K .
 \label{src:eq:conversion-k}
\end{gather}
All three discrepancies of~\eqref{src:eq:conversion-X} enter extensively.
\item \emph{Uniform bounds.} Uniformly in the two depths and in $|\Lambda_K|$,
\begin{equation}
\begin{gathered}
 \|X_i\|_\infty\le C_K|\Lambda_K|,\qquad
 \sup_{\zeta\in\mathbb D(I)}\|E_i(\zeta)\|_\infty\le5|I|,\qquad
 \sup_{\zeta\in\mathbb D(I)}\sup_x\sum_{\lambda:\,x\in P_\lambda}e^{2s_\lambda}
 \|k_{i,\lambda}(\zeta)\|_\infty\le2w_K,\\
 \sum_\lambda e^{2s_\lambda}\sup_{\zeta\in\mathbb D(I)}
 \|k_{i,\lambda}(\zeta)-k_{i,\lambda}(0)\|_\infty\le|I|\,w_K .
\end{gathered}
\label{src:eq:local-bounds}
\end{equation}
\item \emph{Consequences.} For a fixed torus $\Lambda$ and $I=\Lambda$, (ii)
and (iii) give~\eqref{traj:eq-conversion} with
the quantity $\mathsf d_n$ there equal to $\mathsf d_K$ of the $n$-th pair of
runs, and a constant $C_\Lambda$ depending on $|\Lambda|$,
together with the bounds stated after it.
\end{enumerate}
\end{lemma}

The source parts of the bounds are not extensive: for fixed $I$ they are
controlled by $|I|R_K$ and $|I|w_K$, uniformly in $|\Lambda_K|$. The consumer of the
lemma, Corollary~\ref{cor:source-matching}, takes the normalized layer
sources at radius exactly one; Remark~\ref{appF:rem:radius} explains why the
caps give no bound at a larger radius.

\emph{What changes relative to \cite{OpenAI_R}.} \cite{OpenAI_R}
and~\cite{OpenAI_C3} make the corresponding conversion only at the terminal
layer (\Rcite{Thm.~7.2}, \Ccite{Cor.~9.2}); here it is made at an
intermediate layer, uniformly in the volume.

\section{Localized comparison against one positive law}\label{sec:comparison}

Let $\rho_0=e^{X}\Xi_0$ be a positive endpoint density on a torus, where
$\Xi_0$ is a mandatory covering sum, and let $\Xi_1$ be a second mandatory
covering sum with the same labels but arbitrary complex weights. This
section proves the localized comparison bound
\[
 \frac1Z\int e^{X}\abs{\Xi_1-\Xi_0}\dd q
 \le\exp\Big(\sum_\lambda d_\lambda e^{2s_\lambda}\Big)-1,
 \qquad Z=\int e^{X}\Xi_0\dd q,
\]
where $s_\lambda$ is the load of the label $\lambda$ and $d_\lambda$ bounds
the change of its weight (Theorems~\ref{thm:abstract-LC}
and~\ref{thm:native-LC}). Only the base density $\rho_0$ has to be positive
and reflection positive, and the proof divides only by its normalizer $Z$.
This is what allows complex comparison weights, such as source insertions
(Section~\ref{sec:hierarchy}). Lemma~\ref{lem:one-base-endpoint} turns the
bound into a comparison of two positive endpoint laws and of their
normalizers; it is used in Section~\ref{sec:volume}.

\paragraph{Provenance.}
The argument is the $O(4)$ version of \Ccite{Prop.~7.1}. Its cover
identities, forest encoding and filling go back to~\cite{OpenAI_R}, where
\Rcite{Lemmas~8.4--8.6 and~8.8} serve a pointwise relative comparison of
two positive, reflection-positive laws, \Rcite{Thm.~8.2}, outside an
exceptional set, \Rcite{Lemma~8.7}. The integration of the comparison
against a single positive law, which removes the exceptional set, is due
to \Ccite{\S7}. For the flat-lift densities of~\cite{OpenAI_E}, the same
integrated comparison is \Ecite{Prop.~9.6}; its ingredients
\Ecite{Lemmas~9.3--9.5} and the cap bound \Ecite{(9.4)} are flat-lift
versions of Lemmas~\ref{lem:row-moments} and~\ref{lem:edit-gain},
Proposition~\ref{prop:S3-edits} and Lemma~\ref{lem:cheap-remainder}(iii),
again with spins in $S^3$. Relative to the $O(3)$ argument
of~\cite{OpenAI_C3}, the passage to $S^3$ requires the following changes;
the first three also occur in \Ecite{\S9}.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item A geodesic cap of radius $r$ in $S^3$ has Haar measure of order $r^3$
 (Lemma~\ref{lem:S3-geometry}). Resampling $n$ spins in caps of radius
 proportional to $t$ therefore costs a density factor
 $e^{3n\log(1/t)+O(n)}$ (Proposition~\ref{prop:S3-edits}).
\item The filling of $S^2$ used in \Ccite{Lemma~7.4} is replaced by the
 filling of $S^3$ in \Rcite{Lemma~8.4} (Lemma~\ref{lem:S3-geometry}).
\item The normalizer is bounded below with the cap measure $cH^{-3/2}$ per
 site, in place of $cH^{-1}$ (Lemma~\ref{lem:cheap-remainder}).
\item The combinatorial part of the proof of \Ccite{Prop.~7.1} is stated
 separately, with explicit constants, for complex comparison activities
 against a single positive base (Theorem~\ref{thm:abstract-LC}). Its only
 analytic hypothesis is a uniform price for replacing regions, and
 Theorem~\ref{thm:native-LC} verifies it for ordinary endpoints.
\end{enumerate}
Each ported result below carries a pointer to its counterpart
in~\cite{OpenAI_C3}, \cite{OpenAI_R} or~\cite{OpenAI_E}.

\paragraph{Inputs.}
From~\cite{OpenAI_R} we use, through Proposition~\ref{prop:R-endpoints}:
positivity and seam reflection positivity of the ordinary endpoint laws;
the structure of their exponent; and the filling lemma
\Rcite{Lemma~8.4}, whose proof is included in Lemma~\ref{lem:S3-geometry}
(Appendix~\ref{app:sphere}).
The finite-energy constant of \Rcite{\S8.8} is polynomial in $H$, which is
too large for the energy budget here. Lemma~\ref{lem:cheap-remainder}
therefore proves, by the method of \Rcite{\S8.8}, a finite-energy bound with
constant one for the exponent with the kinetic rows removed; it also
re-derives the absolute-cover and normalizer bounds from the proof of joint
rarity, \Rcite{Lemma~8.3}. Exponential moments of kinetic rows under an
endpoint law are not among the results of~\cite{OpenAI_R}. We prove them in
Lemma~\ref{lem:row-moments}, following \Ccite{Lemma~7.3}.

\paragraph{Organization.}
Subsections~\ref{cmp:sec-setting}--\ref{cmp:sec-abstract} are combinatorial
and apply to any positive base. Subsections~\ref{cmp:sec-gain}
and~\ref{cmp:sec-geometry} price the replacement of a rough region; the
proofs of the geometric results of Subsection~\ref{cmp:sec-geometry}, which
use the caps and the filling of $S^3$, are in Appendix~\ref{app:sphere}.
Subsection~\ref{cmp:sec-ordinary} verifies the hypotheses for ordinary
endpoint densities, and Subsection~\ref{cmp:sec-two} compares two positive
endpoint laws.

\subsection{Setting and editable regions}\label{cmp:sec-setting}

\paragraph{Tori.}
Throughout, $\Lambda=(\Z/W_1\Z)\times(\Z/W_2\Z)$ is a finite axis torus with
shortest period $W=\min(W_1,W_2)$. A bond $e=\langle x,y\rangle$ is an
unordered pair of nearest neighbors. We write $d_\infty$ for the
max-distance on $\Lambda$, put $\dist(e,A)=\min_{x\in e}d_\infty(x,A)$ for
a bond $e$ and a set $A$ (for two bonds, $A$ is the pair of endpoints of
the second), and $N_r(A)=\{x:d_\infty(x,A)\le r\}$. A set
$A\subset\Lambda$ is \emph{$*$-connected} if it is connected for the
adjacency $x\sim y\iff d_\infty(x,y)=1$, in which every site has eight
neighbors. A \emph{box} is a set $B_r(z)=\{x:d_\infty(x,z)\le r\}$ with
$z\in\Lambda$ and an integer radius $0\le r\le W/4$; it is a square of side
$2r+1$.

\paragraph{Spins.}
Spins $q_x$ lie in the unit sphere $S^3\subset\R^4$, with normalized Haar
measure $\omega$, and $\dd q=\bigotimes_{x\in\Lambda}\omega(\dd q_x)$ is the
product measure on $(S^3)^\Lambda$. The chord length of a bond is
$r_e=\abs{q_x-q_y}$. For $u\in S^3$ and $r>0$, $\mathrm{Cap}(u,r)$ is the
closed geodesic cap of radius $r$ about $u$. Chord length is at most
geodesic distance, so $\abs{v-u}\le r$ for $v\in\mathrm{Cap}(u,r)$. We write
$\mathbf 1\in S^3$ for the unit quaternion.

\paragraph{Rows.}
A \emph{row} is a nonnegative measurable function $Y_e$ on $(S^3)^\Lambda$
attached to a bond $e$. A family of rows has \emph{stencil radius}
$r_{\rm st}$ if each $Y_e$ depends only on the spins within distance
$r_{\rm st}$ of $e$. The rows used below are the kinetic rows of
Lemma~\ref{lem:cheap-remainder}, which collect the positive part of the
kinetic energy at each bond.

\paragraph{Mandatory covering sums.}
Fix a threshold $t>0$ and let $D(q)=\{e:r_e>t\}$ be the set of bad bonds.
Labels are as in Definition~\ref{def:records}: a label $\lambda$ has a
finite support $P_\lambda\subset\Lambda$, a load $s_\lambda\ge1$, and a
nonempty inventory $D_\lambda$ of bonds with both endpoints in $P_\lambda$.
A weight for $\lambda$ is a bounded measurable function
$k_\lambda:(S^3)^\Lambda\to\C$ that depends only on $q|_{P_\lambda}$ and
vanishes unless $D_\lambda\subset D(q)$. Thus the support is complete: it
contains every spin read by the weight, including all eligibility tests. A
family of labels is compatible if their supports are pairwise disjoint, and
a \emph{full cover} of a set $D$ of bonds is a compatible family whose
inventories partition $D$. The mandatory covering sum of
\eqref{eq:mandatory-cover} (see also \Rcite{Def.~8.1}) is
\[
 \Xi(q)=\sum_{\Gamma\ \text{full cover of }D(q)}\ \prod_{\lambda\in\Gamma}k_\lambda(q).
\]
The empty family has weight one, so $\Xi(q)=1$ when $D(q)=\varnothing$. We
write $\lambda\ni x$ for $x\in P_\lambda$ and assume that the hit sum
$\sup_x\sum_{\lambda\ni x}\norm{k_\lambda}_\infty$ is finite. Dropping the
covering and compatibility constraints gives
$\sum_\Gamma\prod_{\lambda\in\Gamma}\abs{k_\lambda}
\le\prod_\lambda(1+\norm{k_\lambda}_\infty)
\le\exp(\abs\Lambda\sup_x\sum_{\lambda\ni x}\norm{k_\lambda}_\infty)$,
so the series converges absolutely.

\paragraph{Comparison activities.}
Let $\Xi_0$ and $\Xi_1$ be mandatory covering sums for the same threshold
$t$ on a common countable label set, with weights $k_{0,\lambda}$ and
$k_{1,\lambda}$; absent weights are set equal to zero. We call the
$k_{1,\lambda}$ \emph{comparison activities}; they may be complex. Put
\begin{equation}
 p_\lambda=\norm{k_{0,\lambda}}_\infty+\norm{k_{1,\lambda}}_\infty,\qquad
 d_\lambda=\norm{k_{1,\lambda}-k_{0,\lambda}}_\infty.
 \label{cmp:envelopes}
\end{equation}
The activity envelope $p_\lambda$ always carries a subscript; the
unsubscripted $p=(\log H)^{P_0}$ is the layer parameter
of~\eqref{eq:layer-scales}.

\paragraph{Editable regions.}
The comparison removes bad bonds by replacing the spins of selected
regions. The following definition records what the combinatorial part of
the argument needs; Proposition~\ref{prop:S3-edits} constructs such regions
for spins in $S^3$.

\begin{definition}[Editable regions]\label{cmp:def-regions}
A \emph{system of editable regions} for the threshold $t$ assigns to each
configuration $q\in(S^3)^\Lambda$ the following data.
\begin{enumerate}[label=\textup{(\alph*)}]
\item A finite family $\mathcal I(q)$ of pairwise disjoint, nonempty,
 $*$-connected site sets $E_C$, the \emph{regions} of $q$, and for each
 region a nonempty \emph{region inventory} $D_C\subset D(q)$, such that
 $D(q)=\bigsqcup_{C\in\mathcal I(q)}D_C$.
\item A probability kernel $P(\dd q^\sharp\mid q)$ on
 $(S^3)^{\bigcup_CE_C}$, the law of the \emph{replacement values}.
\end{enumerate}
For $I\subset\mathcal I(q)$ let $q(I)$ be the configuration obtained from
$q$ by replacing the spins of every region $E_C$ with $C\notin I$ by the
corresponding replacement values; the regions in $I$ are called
\emph{active}. It is required that, for every $q$, every
$I\subset\mathcal I(q)$ and $P(\cdot\mid q)$-almost every $q^\sharp$,
\begin{equation}
 D(q(I))=\bigsqcup_{C\in I}D_C.
 \label{cmp:inventory-edit}
\end{equation}
It is also required that, for every finite tuple $(E_1,\dots,E_k)$ of
pairwise disjoint site sets, the set
\[
 \cQ(E_1,\dots,E_k)=\{q:\ E_1,\dots,E_k\text{ are regions of }q\}
\]
is measurable and that, on this set, the region inventories and the
kernel depend measurably on $q$. For $q\in\cQ(E_1,\dots,E_k)$ and
$E=E_1\cup\dots\cup E_k$, we write $P_E(\dd q'\mid q)$ for the law of the
configuration obtained from $q$ by replacing the spins in $E$ by their
replacement values, all other spins being unchanged.
\end{definition}

\subsection{A tree majorant}\label{cmp:sec-forest}

The following count is the tree bound in the proofs of \Rcite{Lemma~8.8}
and \Ccite{Prop.~7.1}, stated as a separate lemma.

\begin{lemma}[Tree majorant]\label{lem:forest}
Let $\mathcal J$ be a countable set of types. Each type $i$ has a weight
$\varpi_i\ge0$, a size $s_i>0$ and a set $\mathrm{ch}(i)\subset\mathcal J$
of admissible child types. A \emph{tree of root type $i$} is a finite
rooted tree whose vertices carry types, whose root has type $i$, and in
which the children of each vertex $v$ form an ordered list of $r_v\ge0$
vertices with types in $\mathrm{ch}(\mathrm{type}(v))$. Give such a tree
the weight
$\prod_v(r_v!)^{-1}\prod_{v\ne\mathrm{root}}\varpi_{\mathrm{type}(v)}$, and
let $T_i\in[0,\infty]$ be the total weight of all trees of root type $i$.
If
\begin{equation}
 \sum_{j\in\mathrm{ch}(i)}\varpi_je^{s_j}\le s_i\qquad(i\in\mathcal J),
 \label{cmp:tree-condition}
\end{equation}
then $T_i\le e^{s_i}$ for every $i$. Consequently, for root weights
$d_i\ge0$,
\begin{equation}
 \sum_{\substack{\mathcal S\subset\mathcal J\ \text{finite}\\ \mathcal S\ne\varnothing}}
 \ \prod_{i\in\mathcal S}d_iT_i
 \le\exp\Big(\sum_{i\in\mathcal J}d_ie^{s_i}\Big)-1.
 \label{cmp:forest-bound}
\end{equation}
\end{lemma}

\begin{proof}
First let $\mathcal J$ be finite. For $h\ge0$ let $T_i^{(h)}$ be the total
weight of the trees of root type $i$ and depth at most $h$, so that
$T_i^{(0)}=1$. A tree of depth at most $h+1$ consists of an ordered list of
$r$ children of the root, each carrying a tree of depth at most $h$.
Summing over $r$ and over the types of the children gives
\[
 T_i^{(h+1)}
 =\sum_{r\ge0}\frac1{r!}\Big(\sum_{j\in\mathrm{ch}(i)}\varpi_jT_j^{(h)}\Big)^r
 =\exp\Big(\sum_{j\in\mathrm{ch}(i)}\varpi_jT_j^{(h)}\Big).
\]
If $T_j^{(h)}\le e^{s_j}$ for all $j$, then \eqref{cmp:tree-condition}
gives $T_i^{(h+1)}\le e^{s_i}$. By induction $T_i^{(h)}\le e^{s_i}$ for
every $h$, and monotone convergence in $h$ gives $T_i\le e^{s_i}$. For
countable $\mathcal J$, the trees with types in a finite subset
$\mathcal J'\subset\mathcal J$ satisfy \eqref{cmp:tree-condition} with
$\mathrm{ch}(i)\cap\mathcal J'$ in place of $\mathrm{ch}(i)$; letting
$\mathcal J'$ increase to $\mathcal J$ and using monotone convergence again
proves $T_i\le e^{s_i}$. Finally,
\[
 \sum_{\mathcal S\ne\varnothing}\prod_{i\in\mathcal S}d_iT_i
 \le\prod_i\big(1+d_ie^{s_i}\big)-1
 \le\exp\Big(\sum_id_ie^{s_i}\Big)-1.
 \qedhere
\]
\end{proof}

We shall apply the lemma to trees whose vertices are distinct objects. If
the children of every vertex have pairwise distinct types, each of the
$r_v!$ orderings of the children contributes $(r_v!)^{-1}$, so the
unordered tree contributes exactly the product of its non-root weights.
Any family of such unordered trees, with or without further restrictions,
therefore has total weight at most $T_i$.

\subsection{Cover identities and the forest code}\label{cmp:sec-identities}

Throughout this subsection we fix a system of editable regions, a
configuration $q$ with $\mathcal I=\mathcal I(q)$, and replacement values
$q^\sharp$ for which \eqref{cmp:inventory-edit} holds for every
$I\subset\mathcal I$. We write $\Xi_i(I)=\Xi_i(q(I))$ for $i\in\{0,1\}$; in
particular $\Xi_i(\mathcal I)=\Xi_i(q)$. The regions, region inventories
and replacement values are those of the original configuration $q$ at
every stage of the expansion below.

\paragraph{Macrolabels.}
Fix $I\subset\mathcal I$. A \emph{full cover at $I$} is a full cover of
$D(q(I))=\bigsqcup_{C\in I}D_C$. In a full cover at $I$, join two labels
when their supports meet a common active region $E_C$, $C\in I$; the
classes of the equivalence relation generated by these joins are the
\emph{macrolabels} of the cover. For a finite set $U$ of labels put
\[
 B_I(U)=\{C\in I:\ E_C\cap P_\lambda\ne\varnothing\text{ for some }\lambda\in U\},
 \qquad
 S_I(U)=\bigcup_{\lambda\in U}P_\lambda\ \cup\bigcup_{C\in B_I(U)}E_C,
\]
and let $k_i(U)=\prod_{\lambda\in U}k_{i,\lambda}(q(I))$ be the weight of
$U$. We say that $U$ \emph{touches} the regions in $B_I(U)$, and call
$S_I(U)$ its \emph{enlarged support}. A \emph{macrolabel at $I$} is a
macrolabel of some full cover at $I$. A family $\mathcal A$ of macrolabels
at $I$ is compatible if their enlarged supports are pairwise disjoint, and
then $B_{\mathcal A}=\bigcup_{U\in\mathcal A}B_I(U)$ and
$S_{\mathcal A}=\bigcup_{U\in\mathcal A}S_I(U)$.

The next lemma is \Rcite{Lemma~8.6}, in the form of
\Ccite{(7.12)--(7.13)}, for complex weights. Part~(i) also proves that a
macrolabel covers every region it touches; this uses only that badness of
a bond is decided by the spins at its two endpoints.

\begin{lemma}[Cover identities]\label{lem:cover-identities}
Let $i\in\{0,1\}$ and $I\subset\mathcal I$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Every label of a full cover at $I$ touches an active region. Every
 macrolabel $U$ of a full cover at $I$ satisfies
 $\bigsqcup_{\lambda\in U}D_\lambda=\bigsqcup_{C\in B_I(U)}D_C$, and
 distinct macrolabels of a full cover at $I$ have disjoint enlarged
 supports.
\item Let $S\subset\Lambda$ be disjoint from the active regions, and let
 $\Xi_i(I;S)$ be the sum of $\prod_{\lambda\in\Gamma}k_{i,\lambda}(q(I))$
 over the full covers $\Gamma$ at $I$ whose macrolabels all have enlarged
 supports disjoint from $S$; thus $\Xi_i(I;\varnothing)=\Xi_i(I)$. Then
 \begin{align}
 \Xi_i(I;S)&=\sum_{\substack{\mathcal A\ \text{compatible}\\
 S_I(U)\cap S\ne\varnothing\ (U\in\mathcal A)}}
 (-1)^{\abs{\mathcal A}}\prod_{U\in\mathcal A}k_i(U)\
 \Xi_i(I\setminus B_{\mathcal A};S_{\mathcal A}),
 \label{cmp:IE}\\
 \Xi_1(I)-\Xi_0(I)&=\sum_{\substack{\mathcal A\ \text{compatible}\\
 \mathcal A\ne\varnothing}}
 \prod_{U\in\mathcal A}\big[k_1(U)-k_0(U)\big]\
 \Xi_0(I\setminus B_{\mathcal A};S_{\mathcal A}),
 \label{cmp:difference}
 \end{align}
 where $\mathcal A$ runs over compatible families of macrolabels at $I$;
 the empty family contributes $\Xi_i(I)$ to \eqref{cmp:IE}. The set
 $S_{\mathcal A}$ is disjoint from the regions in $I\setminus B_{\mathcal A}$.
\item All sums in \textup{(ii)} converge absolutely.
\end{enumerate}
\end{lemma}

\begin{proof}
The proof has four steps.

\emph{Step 1: coverage.} Let $\Gamma$ be a full cover at $I$, let
$\lambda\in\Gamma$ and $e\in D_\lambda$; then $e\in D_C$ for some $C\in I$.
The configurations $q(I)$ and $q(I\setminus\{C\})$ differ only on $E_C$,
and by \eqref{cmp:inventory-edit} the bond $e$ is bad in the first and not
bad in the second. Since badness of $e$ is decided by the spins at its
endpoints, $e$ has an endpoint in $E_C$. That endpoint lies in
$P_\lambda$, so $\lambda$ touches $C$. Now let $U$ be a macrolabel of
$\Gamma$ and let $C\in B_I(U)$ be touched by $\lambda\in U$. Every bond of
$D_C$ lies in the inventory of some $\lambda'\in\Gamma$, and by the
argument just given $\lambda'$ touches $C$; hence $\lambda'$ is joined to
$\lambda$ and $\lambda'\in U$. Thus the inventories of $U$ contain
$\bigsqcup_{C\in B_I(U)}D_C$, and conversely every bond of $D_\lambda$,
$\lambda\in U$, lies in a region touched by $\lambda$. Finally let $U\ne U'$
be macrolabels of $\Gamma$. Supports of labels of $\Gamma$ are disjoint. A
label of $U$ meets no region touched by $U'$, and $U,U'$ touch no common
region, since otherwise they would be joined. Regions are pairwise
disjoint. Hence $S_I(U)\cap S_I(U')=\varnothing$.

\emph{Step 2: the background.} Let $\mathcal A$ be a compatible family of
macrolabels at $I$ and put $I'=I\setminus B_{\mathcal A}$. A region in $I'$
is touched by no $U\in\mathcal A$ and is disjoint from the regions in
$B_{\mathcal A}$, so it is disjoint from $S_{\mathcal A}$. We claim that
$\Gamma'\mapsto\Gamma'\cup\bigcup\mathcal A$ is a bijection from the full
covers at $I'$ whose macrolabels have enlarged supports disjoint from
$S_{\mathcal A}$ onto the full covers at $I$ that contain every
$U\in\mathcal A$ as a macrolabel, and that the weights of the labels of
$\Gamma'$ agree at $q(I)$ and $q(I')$.

Let $\Gamma'$ be as stated. Its labels have supports disjoint from
$S_{\mathcal A}$, while $q(I)$ and $q(I')$ differ only in the regions of
$B_{\mathcal A}\subset S_{\mathcal A}$; this gives the statement about
weights. The family $\Gamma=\Gamma'\cup\bigcup\mathcal A$ is compatible. By
Step~1, applied to full covers having the macrolabels $U\in\mathcal A$, the
inventories of $\bigcup\mathcal A$ partition
$\bigsqcup_{C\in B_{\mathcal A}}D_C$; those of $\Gamma'$ partition
$\bigsqcup_{C\in I'}D_C$. Hence $\Gamma$ is a full cover at $I$. Labels of
$\Gamma'$ touch only regions in $I'$, and labels of $U\in\mathcal A$ touch
only regions in $B_I(U)$. Therefore the macrolabels of $\Gamma$ are the
members of $\mathcal A$ and the macrolabels of $\Gamma'$, the latter
touching the same regions at $I$ as at $I'$. Conversely, if $\Gamma$ is a
full cover at $I$ containing every $U\in\mathcal A$ as a macrolabel, then
by Step~1 its other macrolabels have enlarged supports disjoint from
$S_{\mathcal A}$ and touch only regions in $I'$, so they form a full cover
$\Gamma'$ at $I'$ of the stated kind. The two maps are inverse to each
other.

\emph{Step 3: the identities.} For a full cover $\Gamma$ at $I$ let
$\mathcal M(\Gamma)$ be the set of its macrolabels, so that
$\prod_{\lambda\in\Gamma}k_{i,\lambda}(q(I))=\prod_{U\in\mathcal M(\Gamma)}k_i(U)$.
Expanding the indicator that all macrolabels avoid $S$,
\[
 \prod_{U\in\mathcal M(\Gamma)}
 \big(1-\one\{S_I(U)\cap S\ne\varnothing\}\big)
 =\sum_{\substack{\mathcal A\subset\mathcal M(\Gamma)\\
 S_I(U)\cap S\ne\varnothing\ (U\in\mathcal A)}}(-1)^{\abs{\mathcal A}},
\]
multiplying by the weight of $\Gamma$, summing over $\Gamma$ and exchanging
the sums, we obtain
\[
 \Xi_i(I;S)=\sum_{\mathcal A}(-1)^{\abs{\mathcal A}}
 \prod_{U\in\mathcal A}k_i(U)
 \sum_{\Gamma:\ \mathcal A\subset\mathcal M(\Gamma)}\
 \prod_{U\in\mathcal M(\Gamma)\setminus\mathcal A}k_i(U).
\]
By Step~2 the inner sum is $\Xi_i(I\setminus B_{\mathcal A};S_{\mathcal A})$,
which proves \eqref{cmp:IE}. For \eqref{cmp:difference}, expand
$\prod_Uk_1(U)=\prod_U\big(k_0(U)+[k_1(U)-k_0(U)]\big)$ over the
macrolabels of each full cover at $I$, subtract the term without
differences, and apply Step~2 in the same way.

\emph{Step 4: convergence.} A full cover at $I$ has at most
$\abs{D(q)}$ labels, hence at most $\abs{D(q)}$ macrolabels and at most
$2^{\abs{D(q)}}$ subfamilies $\mathcal A$. Each term produced by a full
cover $\Gamma$ in Step~3 is bounded by
$2^{\abs{D(q)}}\prod_{\lambda\in\Gamma}p_\lambda$, because
$\abs{k_i(U)}\le\prod_{\lambda\in U}p_\lambda$ and
$\abs{k_1(U)-k_0(U)}\le2\prod_{\lambda\in U}p_\lambda$. Summed over all
compatible families $\Gamma$ these bounds give at most
$4^{\abs{D(q)}}\prod_\lambda(1+p_\lambda)<\infty$, since
$\sum_\lambda p_\lambda\le\abs\Lambda\sup_x\sum_{\lambda\ni x}p_\lambda$.
All exchanges of summation above are therefore exchanges of absolutely
convergent series.
\end{proof}

Iterating \eqref{cmp:IE} inside \eqref{cmp:difference} expands
$\Xi_1(q)-\Xi_0(q)$ into terms that end with a complete base sum. We
describe these terms and encode them by forests; the encoding is the one in
the proofs of \Rcite{Lemma~8.8} and \Ccite{Prop.~7.1} (\Ccite{\S7.5}).

\paragraph{Terms.}
Fix a total order of the label set. A \emph{term} $\mathfrak t$ consists of
an integer $g\ge1$, families $\mathcal A_1,\dots,\mathcal A_g$, and a marked
label $\lambda^*(U)\in U$ for every $U\in\mathcal A_1$, such that the
following holds with $I_0=\mathcal I$ and
$I_j=I_{j-1}\setminus B_{\mathcal A_j}$: each $\mathcal A_j$ is a nonempty
compatible family of macrolabels at $I_{j-1}$, and for $j\ge2$ every
$U\in\mathcal A_j$ has an enlarged support meeting $S_{\mathcal A_{j-1}}$.
Here touched regions and enlarged supports of members of $\mathcal A_j$
are computed at $I_{j-1}$. The family $\mathcal A_j$ is the
\emph{generation} $j$, and its regions $B_{\mathcal A_j}$ are
\emph{consumed}. The value of $\mathfrak t$ is
\begin{equation}
 T_{\mathfrak t}=(-1)^{\abs{\mathcal A_2}+\dots+\abs{\mathcal A_g}}
 \prod_{U\in\mathcal A_1}\widehat k_{\lambda^*(U)}(U)
 \prod_{j=2}^{g}\prod_{U\in\mathcal A_j}k_0(U)\ \cdot\ \Xi_0(q(I_g)),
 \label{cmp:term}
\end{equation}
where $k_0(U)$ is evaluated at $q(I_{j-1})$ for $U\in\mathcal A_j$, and,
for $U=\{\lambda_1<\dots<\lambda_r\}$ and $\lambda^*=\lambda_l$, the
\emph{marked weight} is
\[
 \widehat k_{\lambda^*}(U)=\prod_{l'<l}k_{0,\lambda_{l'}}(q)\cdot
 \big(k_{1,\lambda_l}-k_{0,\lambda_l}\big)(q)\cdot\prod_{l'>l}k_{1,\lambda_{l'}}(q).
\]
The active set $I_g$ is $\mathcal I$ minus all consumed regions, so
$q(I_g)$ is $q$ with every consumed region replaced.

\paragraph{Forest codes.}
A \emph{forest code} is a finite rooted forest $\mathfrak F$ with the
following properties. Its vertices are labels and $*$-connected site sets,
each occurring at most once, and its site sets are pairwise disjoint. Each
edge carries one of two colors and joins two vertices whose supports
intersect; the support of a site set is the set itself. Every root is a
label. The \emph{weight} $\mathrm{wt}(\mathfrak F)$ is the product of
$d_\lambda$ over the roots $\lambda$ and of $p_{\lambda'}$ over the other
label vertices $\lambda'$, and $E(\mathfrak F)$ is the union of its site
sets.

\begin{lemma}[Forest code]\label{lem:forest-injection}
\begin{enumerate}[label=\textup{(\roman*)}]
\item $\Xi_1(q)-\Xi_0(q)=\sum_{\mathfrak t}T_{\mathfrak t}$, the series
 converging absolutely, and every term has at most $\abs{\mathcal I}$
 generations.
\item There is a map $\mathfrak t\mapsto\mathfrak F(\mathfrak t)$ into forest
 codes, injective for fixed $q$, such that the site sets of
 $\mathfrak F(\mathfrak t)$ are exactly the consumed regions of $\mathfrak t$
 and
 \begin{equation}
 \abs{T_{\mathfrak t}}\le\mathrm{wt}\big(\mathfrak F(\mathfrak t)\big)\,
 \abs{\Xi_0(q(I_g))}.
 \label{cmp:term-bound}
 \end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
The proof has four steps.

\emph{Step 1: expansion.} Start from \eqref{cmp:difference} at
$I=\mathcal I$; its families are the first generations. Expand each
background factor $\Xi_0(I_j;S_{\mathcal A_j})$ by \eqref{cmp:IE}. The empty
family gives the complete sum $\Xi_0(I_j)=\Xi_0(q(I_j))$ and ends the term;
a nonempty family $\mathcal A_{j+1}$ gives the next generation, the factor
$(-1)^{\abs{\mathcal A_{j+1}}}\prod_{U\in\mathcal A_{j+1}}k_0(U)$ and a new
background factor. By Lemma~\ref{lem:cover-identities}(i) every
macrolabel touches an active region, so each generation consumes at least
one region, and the expansion stops after at most $\abs{\mathcal I}$
generations. Finally the telescoping identity
$k_1(U)-k_0(U)=\sum_{\lambda^*\in U}\widehat k_{\lambda^*}(U)$ distributes
each first-generation difference over the marked labels. This yields
$\Xi_1(q)-\Xi_0(q)=\sum_{\mathfrak t}T_{\mathfrak t}$ as an iterated sum.

\emph{Step 2: no repetition, and convergence.} A region is consumed in the
generation that first touches it, so it occurs in at most one generation.
Let $\lambda\in U\in\mathcal A_j$. By Lemma~\ref{lem:cover-identities}(i),
$D_\lambda\subset\bigsqcup_{C\in B_{I_{j-1}}(U)}D_C$, and these regions are
consumed in generation $j$. For $j'>j$ the set $D(q(I_{j'-1}))$ is
therefore disjoint from $D_\lambda$, so $\lambda$ lies in no full cover at
$I_{j'-1}$. Within a generation macrolabels are disjoint. Hence the labels
of a term are distinct; their inventories are disjoint subsets of $D(q)$,
so a term has at most $\abs{D(q)}$ labels. The labels of a term determine
the touched regions, and a set of at most $\abs{D(q)}$ labels can be split
into generations, macrolabels and marks in a number of ways bounded in
terms of $\abs{D(q)}$ only. Since $d_\lambda\le p_\lambda$, each
$\abs{T_{\mathfrak t}}$ is at most $\max_I\abs{\Xi_0(q(I))}$ times the
product of $p_\lambda$ over its labels, and
$\sum_{\mathfrak t}\abs{T_{\mathfrak t}}\le
c(\abs{D(q)})\max_I\abs{\Xi_0(q(I))}\prod_\lambda(1+p_\lambda)<\infty$.
This proves~(i), the iterated sum being absolutely convergent.

\emph{Step 3: the code.} For $U\in\mathcal A_j$ let $G(U)$ be the bipartite
graph on $U\cup B_{I_{j-1}}(U)$ in which $\lambda$ and $C$ are adjacent
when $P_\lambda\cap E_C\ne\varnothing$; it is connected because $U$ is a
macrolabel. For $U\in\mathcal A_1$ the root of $U$ is $\lambda^*(U)$. Let
$j\ge2$ and $U\in\mathcal A_j$. A region $C\in B_{I_{j-1}}(U)$ is active at
$I_{j-1}$, so it is neither a region of $B_{\mathcal A_{j-1}}$ nor touched
by a label of $\mathcal A_{j-1}$, since such regions were consumed in
generation $j-1$. As $S_{I_{j-1}}(U)$ meets $S_{\mathcal A_{j-1}}$, there
are therefore a label $\lambda\in U$ and a vertex $v$ of generation $j-1$,
that is, a label of $\mathcal A_{j-1}$ or a region of $B_{\mathcal A_{j-1}}$,
whose supports intersect. Choose the first such pair in a fixed order,
call $\lambda$ the root of $U$, and join $v$ to $\lambda$ by an edge of the
second color, $v$ being the parent. Inside each $U$ choose a spanning tree
of $G(U)$ by breadth-first search from its root, using a fixed order of
labels and site sets, and give its edges the first color. Record each
region by its site set $E_C$, and let the roots of the forest be the marked
labels. By Step~2 the result $\mathfrak F(\mathfrak t)$ is a forest code:
its vertices are distinct, its site sets are the consumed regions, which
are disjoint and $*$-connected, and every edge joins vertices with
intersecting supports. The bound \eqref{cmp:term-bound} follows from
\eqref{cmp:term}, because
$\abs{\widehat k_{\lambda^*}(U)}\le d_{\lambda^*}\prod_{\lambda'\in U\setminus\{\lambda^*\}}p_{\lambda'}$
and $\abs{k_0(U)}\le\prod_{\lambda'\in U}p_{\lambda'}$.

\emph{Step 4: decoding.} Let $\mathfrak F=\mathfrak F(\mathfrak t)$.
Deleting the edges of the second color leaves components, each consisting
of the labels of one macrolabel $U$ and the site sets of the regions it
touches. Contracting these components turns $\mathfrak F$ into a rooted
forest in which a component of generation $j$ has depth $j-1$. Hence
$\mathcal A_j$ is the set of components of depth $j-1$. The regions of $q$
are distinct sets, so each site set determines its region; thus
$\mathfrak F$ determines the regions consumed in each generation, hence
every active set $I_j$ and every configuration $q(I_j)$. The roots
determine the marks. Therefore $\mathfrak F$ determines $\mathfrak t$.
\end{proof}

\subsection{The abstract comparison theorem}\label{cmp:sec-abstract}

The count of connected regions is the animal bound used in \Ccite{\S7.5}.

\begin{lemma}[Connected site sets]\label{lem:animals}
On a two-dimensional torus, the number of $*$-connected sets of $n$ sites
containing a given site is at most $64^{n-1}$. For connectivity through
nearest neighbors the bound is $16^{n-1}$.
\end{lemma}

\begin{proof}
Let $A$ be such a set containing the site $x$. Choose a spanning tree of
$A$ for the adjacency in question and traverse it depth first from $x$.
The traversal is a closed walk of $2(n-1)$ steps, each to one of at most
eight neighbors, and its set of visited sites is $A$. Hence $A$ is
determined by a word of length $2(n-1)$ in eight letters. For nearest
neighbors four letters suffice.
\end{proof}

The next theorem is \Ccite{Prop.~7.1}, with its combinatorial proof
(\Ccite{\S\S7.4--7.5}) separated from the analytic estimates and with
explicit constants. Its analytic hypothesis is an \emph{edit price}: the
bound \eqref{cmp:edit-price} on the integrated base sum after a fixed set
of regions has been replaced, uniform in the regions.

\begin{theorem}[Localized comparison from a uniform edit price]\label{thm:abstract-LC}
Let $\Xi_0$ and $\Xi_1$ be mandatory covering sums for a threshold $t>0$
on a common countable label set, with complex weights, and let $p_\lambda$
and $d_\lambda$ be as in \eqref{cmp:envelopes}. Let
$X:(S^3)^\Lambda\to\R$ be bounded and measurable, and assume that
\[
 \Xi_0(q)\ge0\ \text{ for every }q,\qquad Z=\int e^{X}\Xi_0\dd q>0.
\]
Suppose that, for some $R\ge1$, $w\ge0$ and $\nu>0$, the following hold.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\abs{P_\lambda}\le Rs_\lambda$ for every label $\lambda$.
\item $\sup_x\sum_{\lambda\ni x}e^{2s_\lambda}p_\lambda\le w\le1/(8R)$.
\item A system of editable regions is given
 (Definition~\ref{cmp:def-regions}).
\item $\nu\ge1+\log64+\log(16R)$, and for every finite tuple
 $(E_1,\dots,E_k)$ of pairwise disjoint $*$-connected site sets with union
 $E$,
 \begin{equation}
 \frac1Z\int_{\cQ(E_1,\dots,E_k)}e^{X(q)}
 \int\Xi_0(q')\,P_E(\dd q'\mid q)\,\dd q\le e^{-\nu\abs E}.
 \label{cmp:edit-price}
 \end{equation}
\end{enumerate}
Then
\begin{equation*}
 \frac1Z\int e^{X}\abs{\Xi_1-\Xi_0}\dd q
 \le\exp\Big(\sum_\lambda d_\lambda e^{2s_\lambda}\Big)-1.
 \tag{LC}\label{cmp:LC}
\end{equation*}
\end{theorem}

\begin{proof}
The proof has three steps: an expansion at fixed $q$, integration with
\eqref{cmp:edit-price}, and a count of forest codes.

\emph{Step 1: expansion.} Fix $q$ and replacement values for which
\eqref{cmp:inventory-edit} holds for all $I$; this is the case for
$P(\cdot\mid q)$-almost every choice. For a site set $E$ let $q^E$ denote
$q$ with the spins in $E$ replaced by the replacement values. If
$\mathfrak t$ is a term at $q$, then the site sets $E_1,\dots,E_k$ of
$\mathfrak F(\mathfrak t)$ are regions of $q$, so that
$q\in\cQ(E_1,\dots,E_k)=:\cQ(\mathfrak F(\mathfrak t))$, and
$q(I_g)=q^{E(\mathfrak F(\mathfrak t))}$. Hence
Lemma~\ref{lem:forest-injection}, the positivity of $\Xi_0$, and the
injectivity of the code give
\[
 \abs{\Xi_1(q)-\Xi_0(q)}\le\sum_{\mathfrak F}\mathrm{wt}(\mathfrak F)\,
 \one_{\cQ(\mathfrak F)}(q)\,\Xi_0\big(q^{E(\mathfrak F)}\big),
\]
where the sum runs over all forest codes. The left side does not depend on
the replacement values. Averaging over them replaces
$\Xi_0(q^{E(\mathfrak F)})$ by $\int\Xi_0(q')P_{E(\mathfrak F)}(\dd q'\mid q)$.

\emph{Step 2: integration.} Multiply by $e^{X}/Z$ and integrate. All terms
are nonnegative, so Tonelli's theorem and \eqref{cmp:edit-price} give
\[
 \frac1Z\int e^{X}\abs{\Xi_1-\Xi_0}\dd q
 \le\sum_{\mathfrak F}\mathrm{wt}(\mathfrak F)\prod_{E}e^{-\nu\abs E},
\]
the product running over the site sets $E$ of $\mathfrak F$; it equals
$e^{-\nu\abs{E(\mathfrak F)}}$ because these sets are disjoint. The code
records the site sets of the regions but not their inventories, which
depend on $q$. This is why \eqref{cmp:edit-price} is formulated on the set
$\cQ(E_1,\dots,E_k)$ of all configurations having these regions.

\emph{Step 3: counting.} We apply Lemma~\ref{lem:forest}. The types are the
labels $\lambda$, used for roots, and the pairs $(\lambda',c)$ and $(E,c)$,
used for the other vertices; here $\lambda'$ is a label, $E$ a
$*$-connected site set, and $c\in\{1,2\}$ the color of the edge to the
parent. The sizes are $s_\lambda$, $s_{\lambda'}$ and $\abs E$, the weights
of non-root types are $\varpi_{(\lambda',c)}=p_{\lambda'}$ and
$\varpi_{(E,c)}=e^{-\nu\abs E}$, and the support of a type is $P_\lambda$,
$P_{\lambda'}$ or $E$. The admissible children of a type are the types
$(\lambda',c)$ and $(E,c)$ whose support meets its support. A forest code
consists of trees with distinct roots, and the children of each of its
vertices are distinct. The summand of a code in Step~2 is the product of
the root weights $d_\lambda$ and of the type weights of its other
vertices. By the remark after Lemma~\ref{lem:forest}, the right side of
Step~2 is at most the left side of \eqref{cmp:forest-bound}, provided
\eqref{cmp:tree-condition} holds.

To verify \eqref{cmp:tree-condition}, fix a site $x$. By
Lemma~\ref{lem:animals} and the assumption on $\nu$,
\[
 \sum_{E\ni x}e^{-\nu\abs E}e^{\abs E}
 \le\sum_{n\ge1}64^ne^{-(\nu-1)n}
 \le\sum_{n\ge1}(16R)^{-n}\le\frac1{15R},
\]
the sum running over $*$-connected sets $E$. By~(b),
$\sum_{\lambda'\ni x}p_{\lambda'}e^{s_{\lambda'}}\le w\le1/(8R)$. A type
with support $S$ and size $s$ has $\abs S\le Rs$, by~(a) for labels and
because $R\ge1$ for site sets. Bounding the condition that a child's
support meets $S$ by a sum over the sites of $S$, and summing over the two
colors,
\[
 \sum_{j\in\mathrm{ch}(i)}\varpi_je^{s_j}
 \le2\abs S\Big(\frac1{8R}+\frac1{15R}\Big)
 \le\Big(\frac14+\frac2{15}\Big)s<s.
\]
Thus \eqref{cmp:tree-condition} holds, and \eqref{cmp:forest-bound} with
root weights $d_\lambda$ bounds the right side of Step~2 by
$\exp(\sum_\lambda d_\lambda e^{s_\lambda})-1$, which is at most the right
side of \eqref{cmp:LC}.
\end{proof}

\subsection{Energy gain from a replacement}\label{cmp:sec-gain}

This subsection prices one replacement. Smoothing a rough region releases
kinetic energy, which pays for the entropy of the replacement and for the
change of the rest of the exponent. The first lemma makes explicit the
lower bound used for the two branches of $S_t$ in the proof of
\Ccite{Lemma~7.4}.

\begin{lemma}[Clipped energy of an average gradient]\label{lem:clipped}
Let $0<d_0<c_0/16$ and $t>0$, let $S_t(r)=c_0r^2/2$ for $0\le r\le t$ and
$S_t(r)=d_0tr$ for $r>t$, as in \eqref{eq:kinetic}, and define the
Huber-type function
\[
 \mathrm{Hu}_t(r)=\begin{cases}r^2,&0\le r\le t/2,\\ tr-t^2/4,&r>t/2.\end{cases}
\]
Then $S_t\ge d_0\mathrm{Hu}_t$ on $[0,\infty)$. If $r_1,\dots,r_k\ge0$
have average larger than $a$, where $0<a\le t/2$, then
$\sum_{i=1}^kS_t(r_i)\ge d_0ka^2$.
\end{lemma}

\begin{proof}
For $r\le t/2$ the inequality $S_t(r)\ge d_0r^2$ holds because
$c_0/2>d_0$. For $t/2<r\le t$ we have
$r^2-(tr-t^2/4)=(r-t/2)^2\ge0$, so $S_t(r)\ge d_0r^2\ge d_0\mathrm{Hu}_t(r)$.
For $r>t$, $S_t(r)=d_0tr\ge d_0(tr-t^2/4)$. The two pieces of
$\mathrm{Hu}_t$ have equal values and equal derivatives at $t/2$, and the
derivative of $\mathrm{Hu}_t$ is nondecreasing; hence $\mathrm{Hu}_t$ is
convex and increasing. By Jensen's inequality,
$\sum_i\mathrm{Hu}_t(r_i)\ge k\,\mathrm{Hu}_t\big(\frac1k\sum_ir_i\big)\ge
k\,\mathrm{Hu}_t(a)=ka^2$.
\end{proof}

The linear branch of $S_t$ is essential here: long chords contribute in
proportion to their length, so a box whose average gradient exceeds $a$
carries energy proportional to its area even when a few long chords
dominate the average.

The second lemma is the integration estimate \Ccite{\S7.4, (7.15)}, with
the four costs kept separate; \Ecite{Lemma~9.5} is its flat-lift version.

\begin{lemma}[Energy gain of a replacement]\label{lem:edit-gain}
Let $\mu=Z^{-1}e^{X}\Xi_0\dd q$ be a probability measure on
$(S^3)^\Lambda$, with $X$ real and bounded, $\Xi_0\ge0$, and
$X=-\sum_eY_e+X_{\rm rem}$ for rows $Y_e$. Let $E\subset\Lambda$ with
$n=\abs E\ge1$, let $\cQ$ be a measurable set of configurations, and let
$P_E(\dd q'\mid q)$, $q\in\cQ$, be a probability kernel that changes only
the spins in $E$ and has a jointly measurable density at most
$e^{c_{\rm ent}n}$ with respect to $\omega^{\otimes E}$. Let $I_E$ be a set
of bonds such that $Y_e(q')=Y_e(q)$ for $e\notin I_E$ whenever $q$ and $q'$
agree outside $E$. Suppose that, for $q\in\cQ$ and $P_E(\cdot\mid q)$-almost
every $q'$,
\begin{equation}
 \sum_{e\in I_E}Y_e(q)\ge y_-n,\qquad
 \sum_{e\in I_E}Y_e(q')\le y_+n,\qquad
 \abs{X_{\rm rem}(q)-X_{\rm rem}(q')}\le c_{\rm rem}n,
 \label{cmp:gain-hyp}
\end{equation}
and that, for some $\theta\in(0,1]$,
\begin{equation}
 \E_\mu\exp\Big(\theta\sum_{e\in I_E}Y_e\Big)\le e^{c_{\rm row}n}.
 \label{cmp:gain-moment}
\end{equation}
Then
\begin{equation}
 \frac1Z\int_{\cQ}e^{X(q)}\int\Xi_0(q')\,P_E(\dd q'\mid q)\,\dd q
 \le\exp\Big\{-y_-n+\big[c_{\rm rem}+(1-\theta)y_++c_{\rm ent}+c_{\rm row}\big]n\Big\}.
 \label{cmp:edit-gain}
\end{equation}
\end{lemma}

\begin{proof}
Fix $q\in\cQ$ and $q'$ as in \eqref{cmp:gain-hyp}. The rows outside $I_E$
agree at $q$ and $q'$, so
\[
 X(q)-X(q')\le-y_-n+c_{\rm rem}n+\sum_{e\in I_E}Y_e(q')
 \le\big[-y_-+c_{\rm rem}+(1-\theta)y_+\big]n+\theta\sum_{e\in I_E}Y_e(q').
\]
Write $P_E(\dd q'\mid q)=\psi(q'_E\mid q)\,\omega^{\otimes E}(\dd q'_E)$,
with $q'=q$ outside $E$ and $0\le\psi\le e^{c_{\rm ent}n}$. Since
$\Xi_0\ge0$, we may bound $\psi$ by $e^{c_{\rm ent}n}$ and drop the
indicator of $\cQ$:
\begin{align*}
 \frac1Z\int_{\cQ}e^{X(q)}\!\int\Xi_0(q')P_E(\dd q'\mid q)\dd q
 &\le\frac{e^{(-y_-+c_{\rm rem}+(1-\theta)y_++c_{\rm ent})n}}Z\\
 &\qquad\times\int\!\!\int e^{X(q')+\theta\sum_{e\in I_E}Y_e(q')}\,\Xi_0(q')\,
 \omega^{\otimes E}(\dd q'_E)\,\dd q .
\end{align*}
The integrand on the right does not depend on $q_E$, and integrating $q_E$
against the probability measure $\omega^{\otimes E}$ gives one. The
remaining integral is
$Z\,\E_\mu\exp(\theta\sum_{e\in I_E}Y_e)\le Ze^{c_{\rm row}n}$ by
\eqref{cmp:gain-moment}.
\end{proof}

The parameter choice below corresponds to \Ccite{(7.9)--(7.10)}. In the
application $D_1$ bounds the stencil radius of the rows, $D_2$ is a collar
width, and $B_T$ is the side of the tiles in Lemma~\ref{lem:row-moments}.

\begin{corollary}[Parameter budget]\label{cor:edit-budget}
Let $P_0>29/2$, fix $P_T\in(10,P_0-9/2)$, and put $p=(\log H)^{P_0}$. Let
$D_1\le D_2\le C_B(\log H)^2$, $(\log H)^{P_T}\le B_T\le2(\log H)^{P_T}$
and $1-\theta\le C_BD_1/B_T$, and suppose that the constants of
Lemma~\ref{lem:edit-gain} satisfy
\[
 y_-\ge\frac{p^2}{C_BD_2^2},\quad y_+\le C_BD_2^2p^2,\quad c_{\rm rem}\le C_B,\quad
 c_{\rm ent}\le C_B\log H,\quad c_{\rm row}\le C_BD_2^2B_T^2\log H,
\]
for a constant $C_B\ge1$ independent of $H$. Then there is
$H_*=H_*(C_B,P_0,P_T)$ such that, for $H\ge H_*$, the right side of
\eqref{cmp:edit-gain} is at most $e^{-y_-n/2}$.
\end{corollary}

\begin{proof}
It suffices to show that each of $c_{\rm rem}$, $(1-\theta)y_+$,
$c_{\rm ent}$ and $c_{\rm row}$ is at most $y_-/8$ for large $H$. Using
$D_1\le D_2\le C_B(\log H)^2$,
\begin{align*}
 \frac{(1-\theta)y_+}{y_-}&\le C_B^3\frac{D_1D_2^4}{B_T}
 \le C_B^8(\log H)^{10-P_T},\\
 \frac{c_{\rm row}}{y_-}&\le C_B^2\frac{D_2^4B_T^2\log H}{p^2}
 \le4C_B^6(\log H)^{9+2P_T-2P_0},\\
 \frac{c_{\rm ent}}{y_-}&\le C_B^2\frac{D_2^2\log H}{p^2}
 \le C_B^4(\log H)^{5-2P_0},\qquad
 \frac{c_{\rm rem}}{y_-}\le C_B^2\frac{D_2^2}{p^2}\le C_B^4(\log H)^{4-2P_0}.
\end{align*}
All four exponents of $\log H$ are negative because $P_T>10$ and
$P_0>P_T+9/2$.
\end{proof}

\subsection{Replacement regions on \texorpdfstring{$S^3$}{S3}}\label{cmp:sec-geometry}

We now construct regions whose replacement has a definite energy gain. The
construction is \Ccite{Lemma~7.4} for $S^3$; compare \Rcite{Lemma~8.5} and
the flat-lift version \Ecite{Lemma~9.4}. The target sphere enters only
through the cap measure and the filling of $S^3$
(Lemma~\ref{lem:S3-geometry}); the other estimates hold for vectors in any
Euclidean space. The proofs are given in Appendix~\ref{app:sphere}.

\paragraph{The rough set.}
For $q\in(S^3)^\Lambda$ let $\mathrm{osc}(x)=\max_y\abs{q_x-q_y}$, the
maximum over the four nearest neighbors $y$ of $x$, be the local
oscillation. For $a>0$ call a box \emph{marked} if the average of
$\mathrm{osc}$ over it exceeds $a$, and let the \emph{rough set}
$\mathcal V=\mathcal V_a(q)$ be the union of the marked boxes. If
$W\ge1/a$, then $q$ is $C_{\rm Lip}a$-Lipschitz for $d_\infty$ on
$\Lambda\setminus\mathcal V$ (Lemma~\ref{lem:exterior-lipschitz}), and
Lemma~\ref{lem:slow-extension} extends $q|_{\Lambda\setminus\mathcal V}$
to a map $F_q:\mathbb T\to S^3$ on the continuous torus
$\mathbb T=\R^2/(W_1\Z\times W_2\Z)$, with Lipschitz constant $C_{\rm ext}a$
for the max-distance, such that $q\mapsto F_q(x)$ is Borel for every $x$;
the constants $C_{\rm Lip}$ and $C_{\rm ext}$ are absolute. The replacement
values are drawn near $F_q$. The following proposition applies to any
family of rows with the stated properties.

\begin{proposition}[Replacement regions on $S^3$]\label{prop:S3-edits}
There are absolute constants $\varepsilon\in(0,1/2]$, $c_s\in(0,1)$ and
$C_{\rm cap}$ such that the following holds with $c_{\rm low}=d_0/64$. Let
$0<t<1$ and $H>0$, put $a=\varepsilon t$, and let $\Lambda$ have shortest
period $W\ge1/a$. Let $(Y_e)$ be rows of stencil radius $r_{\rm st}\ge1$
such that, for some $K_Y>0$,
\begin{enumerate}[label=\textup{(\alph*)}]
\item $Y_e\ge(H/2)\,S_t(r_e)$, with $S_t$ as in Lemma~\ref{lem:clipped};
\item $Y_e(q)\le K_YHt^2$ whenever $r_f\le t$ for every bond $f$ with
 $\dist(f,e)\le r_{\rm st}$.
\end{enumerate}
Let $D_2\ge4r_{\rm st}+1$. For each $q$ let $\mathcal V=\mathcal V_a(q)$ be
the rough set with threshold $a$. Let the regions of $q$ be the
$*$-connected components of $N_{D_2}(\mathcal V)$ that contain a bad bond,
with region inventory $D_C$ the set of bad bonds with both endpoints
in $E_C$. Let the replacement values be independent, the
value at $x$ uniformly distributed on $\mathrm{Cap}(F_q(x),c_st)$, where
$F_q$ is the extension of Lemma~\ref{lem:slow-extension}. Then the
following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item This is a system of editable regions. For every union $E$ of regions
 of $q$, the kernel $P_E(\cdot\mid q)$ has a density at most
 $\exp\{\abs E\,(3\log(1/t)+C_{\rm cap})\}$ with respect to
 $\omega^{\otimes E}$.
\item Let $E$ be a union of regions of $q$, $n=\abs E$, and
 $I_E=\{e:\dist(e,E)\le r_{\rm st}\}$. Then $\abs{I_E}\le4D_2^2n$, and
 $Y_e(q')=Y_e(q)$ for $e\notin I_E$ whenever $q'$ agrees with $q$ outside
 $E$. For every $q'$ in the support of $P_E(\cdot\mid q)$,
 \begin{equation}
 \sum_{e\in I_E}Y_e(q)\ge c_{\rm low}\frac{Ha^2}{D_2^2}\,n,\qquad
 \sum_{e\in I_E}Y_e(q')\le4K_YD_2^2\,Ht^2\,n.
 \label{cmp:edit-energies}
 \end{equation}
\end{enumerate}
The statements are uniform in $q$ and in the choice of $E$.
\end{proposition}

The proof is given in Appendix~\ref{app:sphere}.

\subsection{Ordinary endpoint densities}\label{cmp:sec-ordinary}

We now verify the edit price for the endpoint densities of the ordinary
trajectories. The following definition lists the properties that are used;
they refer to the parameters and the class of
Section~\ref{subsec:R-framework}.

\begin{definition}[Ordinary endpoint densities]\label{cmp:def-ordinary}
Let $H$ be large and put
\[
 p=(\log H)^{P_0},\quad t=H^{-1/2}p,\quad M=\lceil(\log H)^2\rceil,\quad
 \delta=H^{-2.05},\quad w_H=e^{-p^{1/4}},
\]
the parameters of \eqref{eq:layer-scales}, \eqref{eq:regular-cap} and
\eqref{eq:mandatory-cover} at the reference coupling $H$. An
\emph{ordinary endpoint density} at $H$ on the torus $\Lambda$ is a function
$\rho=e^{X}\Xi$ on $(S^3)^\Lambda$ with the following properties; the
constants $C_L,c_L,C_*$ depend only on the block factor $L$ and on the
fixed constants of the class.
\begin{enumerate}[label=\textup{(O\arabic*)}]
\item\label{cmp:O1} \emph{Exponent.} $X=-b\,\mathcal E-\mathcal P-\mathcal L$
 with $b\in[H/2,2H]$, as in \eqref{eq:density} with the bulk scalar
 removed, where:
 \begin{itemize}
 \item $\mathcal E(q)=\sum_eS_t(r_e)+\frac12\sum_em_e(q)\abs{(\ell\,\mathrm dq)_e}^2$
 is the kinetic expression \eqref{eq:kinetic}. Here $S_t$ is as in
 Lemma~\ref{lem:clipped}, the mask is
 $m_e(q)=\one\{r_f\le te^{\dist(e,f)/R_*}\text{ for all }f\}$, and
 $(\mathrm dq)_f=q_y-q_x$ for an oriented bond $f=(x,y)$. The kernel
 satisfies
 \[
 \sup_e\sum_f\abs{\ell_{ef}}e^{c_L\dist(e,f)}
 +\sup_f\sum_e\abs{\ell_{ef}}e^{c_L\dist(e,f)}\le C_L.
 \]
 \item $\mathcal P$ is a sum of canonical terms, one for each canonical
 label. A canonical label is anchored at a site $o$, has a coefficient
 $\mathfrak c$ and a joining path of length $u$; its term is a homogeneous
 polynomial of degree $4,2,5,3,6,4,2$ in the relative coordinates
 $\Img(q_xq_o^{-1})$ of its sites, multiplied by the slot prefactor
 $b,1,b,1,b,1,b^{-1}$ of the seven slots $bP_4,I_2,bP_5,I_3,bP_6,I_4,b^{-1}J_2$
 and by the indicator of its mask, on which $\abs{q_x-q_o}\le ut$ for every
 site $x$ of the label. The coefficients obey fixed caps in the path norm
 \eqref{eq:canonical-norm}, and a quadratic label includes its compensating
 multiple of $S_o$.
 \item $\mathcal L$ is a sum of regular terms, one for each regular label;
 each is a function times the indicator of its mask, and the norm
 $\sup_o\sum_{\text{labels at }o}e^{64s}[f]$ of \eqref{eq:regular-cap},
 in which $[f]$ dominates the supremum of the term, is at most $\delta$.
 \end{itemize}
\item\label{cmp:O2} \emph{Cover and supports.} $\Xi$ is a mandatory
 covering sum for the threshold $t$ with
 \[
 \sup_x\sum_{\lambda\ni x}e^{64s_\lambda}\norm{k_\lambda}_\infty\le w_H.
 \]
 Every canonical, regular and covering label has a complete support,
 which contains its anchor if it has one and lies in a connected set of at
 most $C_*M^2s$ sites, where $s$ is the load of the label
 (Definition~\ref{def:records} and \Rcite{\S8.8}). A canonical label with
 joining path of length $u$ has load at most $C_*(1+u/M)$.
\item\label{cmp:O3} \emph{Positivity and symmetry.} $\rho>0$. Let
 $\mu=Z^{-1}\rho\,\dd q$ with $Z=\int\rho\,\dd q$, and let $\mathcal R$ be
 the reflection of $\Lambda$ in a lattice line halfway between two
 adjacent rows or columns. The law $\mu$ is invariant under the
 translations of $\Lambda$ and under every such $\mathcal R$, and it is
 reflection positive: $\E_\mu[F\cdot F\circ\mathcal R]\ge0$ for every
 bounded real $F$ that depends only on the spins in one of the two halves
 into which $\mathcal R$ divides $\Lambda$. Here
 $(F\circ\mathcal R)(q)=F(q\circ\mathcal R)$ and
 $(q\circ\mathcal R)_x=q_{\mathcal Rx}$. The kernel $\ell$ commutes with
 these translations and reflections.
\end{enumerate}
\end{definition}

By Theorem~\ref{thm:R-step} and Proposition~\ref{prop:R-endpoints}, the
endpoint densities of the ordinary trajectories of~\cite{OpenAI_R}, with
the bulk scalar factor removed, are ordinary endpoint densities on the
square tori of~\cite{OpenAI_R}; Proposition~\ref{prop:rectangles} extends
this to the rectangular periods of Section~\ref{sec:volume}. Removing the
bulk scalar does not change $\mu$. In \ref{cmp:O3}, positivity and seam
reflection positivity are verified in \Rcite{\S8.8}, and the symmetry of
the kernel $\ell$ is part of the class definition in \Rcite{\S5.1}.

The next lemma is \Ccite{Lemma~7.2} for $S^3$. Its estimates follow the
verification of the stability and finite-energy conditions in
\Rcite{\S8.8} (Proposition~\ref{prop:R-endpoints}), applied to the exponent
with the positive rows removed. Part~(iii) is
\Rcite{(8.16)--(8.17)}, from the proof of \Rcite{Lemma~8.3}; for the flat
lift, the normalizer bound is \Ecite{(9.4)}.

\begin{lemma}[Kinetic rows and remainder]\label{lem:cheap-remainder}
There are $C_1=C_1(L)$ and $H_*$ such that the following holds for
$H\ge H_*$ and every ordinary endpoint density $\rho=e^{X}\Xi$ at $H$ on a
torus $\Lambda$, with normalizer $Z$. Put $D_1=\lceil C_1(\log H)^2\rceil$,
truncate the kernel symmetrically,
$\ell^{(D_1)}_{ef}=\ell_{ef}\one\{\dist(e,f)\le D_1\}$, and define the
\emph{kinetic rows} and the remainder
\begin{equation}
 Y_e=b\,S_t(r_e)+\frac b2\,m_e\abs{(\ell^{(D_1)}\mathrm dq)_e}^2,\qquad
 X_{\rm rem}=X+\sum_eY_e.
 \label{cmp:rows}
\end{equation}
\begin{enumerate}[label=\textup{(\roman*)}]
\item $Y_e\ge b\,S_t(r_e)\ge0$, and the rows have stencil radius
 $r_{\rm st}=2D_1$. For every isometry $\iota$ of $\Lambda$ composed of
 the translations and reflections in \ref{cmp:O3},
 $Y_e(q\circ\iota)=Y_{\iota e}(q)$. If $r_f\le t$ for every bond $f$ with
 $\dist(f,e)\le r_{\rm st}$, then $Y_e(q)\le C_LHt^2$.
\item $\abs{X_{\rm rem}(q)}\le\abs\Lambda$ for every $q$, and
 $\abs{X_{\rm rem}(q)-X_{\rm rem}(\tilde q)}\le n$ whenever $q$ and
 $\tilde q$ differ at no more than $n$ sites.
\item $\abs{\Xi(q)}\le e^{\abs\Lambda w_H}$ for every $q$, and
 $Z\ge e^{-C_L\abs\Lambda\log H}$.
\end{enumerate}
\end{lemma}

\begin{proof}
Choose $C_1$ with $c_LC_1\ge2$, so that $e^{-c_LD_1}\le H^{-2\log H}$. We
use $\abs{(\mathrm dq)_f}\le2$. The proof has four steps.

\emph{Step 1: rows.} The mask $m_e$ reads only chords $r_f$ with
$\dist(e,f)\le R_*\log(2/t)$, since $r_f\le2\le te^{\dist(e,f)/R_*}$ for
larger distances, and $(\ell^{(D_1)}\mathrm dq)_e$ reads only bonds within
distance $D_1$ of $e$. For large $H$, $R_*\log(2/t)+1\le D_1$, which gives
the stencil radius. The covariance holds because $\ell$, the truncation,
the mask and $S_t$ are invariant under translations and reflections. If
all chords in the stencil are at most $t$, then $bS_t(r_e)\le c_0Ht^2$ and
$\abs{(\ell^{(D_1)}\mathrm dq)_e}\le C_Lt$, so $Y_e\le C_LHt^2$.

\emph{Step 2: the kinetic tail.} By \eqref{cmp:rows},
$X_{\rm rem}=-\mathcal K-\mathcal P-\mathcal L$ with
$\mathcal K=\frac b2\sum_em_eT_e$, where, in this proof,
$T_e=\abs{V_e+V'_e}^2-\abs{V_e}^2$ with
$V_e=(\ell^{(D_1)}\mathrm dq)_e$ and $V'_e=((\ell-\ell^{(D_1)})\mathrm dq)_e$.
The row bound for $\ell$ gives $\abs{V_e}\le2C_L$ and
$\abs{V'_e}\le2C_Le^{-c_LD_1}$, hence
$\abs{T_e}\le\abs{V'_e}(2\abs{V_e}+\abs{V'_e})\le C_Le^{-c_LD_1}$ and
$\abs{\mathcal K}\le2H\abs\Lambda C_Le^{-c_LD_1}\le\abs\Lambda/3$. Now let
$q,\tilde q$ differ at $n$ sites, and write $\tilde m_e,\tilde T_e,\tilde
V_e,\tilde V'_e$ for the values at $\tilde q$. Then $(\mathrm dq)_f$ changes
on at most $4n$ bonds, by at most $4$, and
$\abs{T_e-\tilde T_e}\le C_Le^{-c_LD_1}\abs{V_e-\tilde V_e}
+C_L\abs{V'_e-\tilde V'_e}$. The column bounds for $\ell$ give
$\sum_e\abs{V_e-\tilde V_e}\le16C_Ln$ and
$\sum_e\abs{V'_e-\tilde V'_e}\le16C_Le^{-c_LD_1}n$. A mask $m_e$ can change
only if a changed chord lies within distance $R_*\log(2/t)$ of $e$, which
happens for at most $Cn\log^2(2/t)$ bonds $e$. Since
$m_eT_e-\tilde m_e\tilde T_e=(m_e-\tilde m_e)\tilde T_e+m_e(T_e-\tilde T_e)$,
\[
 \abs{\mathcal K(q)-\mathcal K(\tilde q)}
 \le H\Big[Cn\log^2(2/t)\,C_Le^{-c_LD_1}+C_Le^{-c_LD_1}\,16C_Ln
 +C_L\,16C_Le^{-c_LD_1}n\Big]\le\frac n3 .
\]

\emph{Step 3: canonical and regular terms.} On its mask a canonical term
of degree $r$ with coefficient $\mathfrak c$ and path length $u$ is bounded
by $C\abs{\mathfrak c}(ut)^r$ times its prefactor, since
$\abs{\Img(q_xq_o^{-1})}=\abs{\Img((q_x-q_o)q_o^{-1})}\le\abs{q_x-q_o}\le ut$.
The factor $u^r$ is absorbed by $e^{\sigma u}$. Summing over anchors and
using the caps, as in the stability estimate of \Rcite{\S8.8},
\[
 \norm{\mathcal P}_\infty\le C_L\abs\Lambda\big(Ht^4+t^2+Ht^5+t^3+Ht^6+t^4+H^{-1}t^2\big)
 \le C_L\abs\Lambda\,\frac{p^4+p^2}H\le\frac{\abs\Lambda}3 .
\]
Similarly $\norm{\mathcal L}_\infty\le\abs\Lambda\delta\le\abs\Lambda/3$.
This proves the first bound in~(ii). For the variation, a term changes only
if its support contains a changed site. Fix a site $x$. By~\ref{cmp:O2}, a
canonical label anchored at $o$ with path length $u$ whose support contains
$x$ has $d_\infty(x,o)\le CM(M+u)$, so at most $CM^4(1+u)^2$ anchors
contribute for given $u$; the factor $(1+u)^2$ is absorbed by the path
norm. Summing over $u$, the canonical terms whose supports contain $x$ have
total size at most $C_LM^4(Ht^4+t^2)$. A compensated quadratic label is
estimated together with its compensator, since both belong to the same
label, with the same path length and support. In the same way, the regular
terms whose supports contain $x$ have total size at most
$CM^4\delta\sum_ss^2e^{-64s}\le CM^4\delta$. Hence
\[
 \abs{(\mathcal P+\mathcal L)(q)-(\mathcal P+\mathcal L)(\tilde q)}
 \le2n\,C_LM^4\Big(\frac{p^4+p^2}H+\delta\Big)\le\frac{2n}3
\]
for large $H$, which completes the proof of~(ii).

\emph{Step 4: cover and normalizer.} Dropping the covering and
compatibility constraints after taking absolute values,
$\abs{\Xi(q)}\le\prod_\lambda(1+\norm{k_\lambda}_\infty)
\le\exp(\sum_x\sum_{\lambda\ni x}\norm{k_\lambda}_\infty)\le e^{\abs\Lambda w_H}$.
Let $\mathcal C_H=\{q:\abs{q_x-\mathbf 1}\le cH^{-1/2}\text{ for all }x\}$
with a fixed $c\in(0,1/2)$. On $\mathcal C_H$ every chord is at most
$2cH^{-1/2}<t$, so $D(q)=\varnothing$ and $\Xi=1$; moreover
$\abs{(\ell\,\mathrm dq)_e}\le2C_LcH^{-1/2}$, so $b\mathcal E\le C_L\abs\Lambda$.
With Step~3, $X\ge-C_L\abs\Lambda$ on $\mathcal C_H$. By the cap
bound~\eqref{cmp:cap-measure} of Lemma~\ref{lem:S3-geometry},
$\omega\{v:\abs{v-\mathbf 1}\le cH^{-1/2}\}\ge8c^3H^{-3/2}/(3\pi^3)$.
Since $\rho>0$, we may restrict the integral to $\mathcal C_H$:
\[
 Z\ge\int_{\mathcal C_H}e^{X}\Xi\,\dd q
 \ge e^{-C_L\abs\Lambda}\Big(\frac{8c^3}{3\pi^3}H^{-3/2}\Big)^{\abs\Lambda}
 \ge e^{-C_L\abs\Lambda\log H}.
 \qedhere
\]
\end{proof}

The following lemma is \Ccite{Lemma~7.3}, and \Ecite{Lemma~9.3} is its
flat-lift version. The chessboard estimate is the one in the proof of joint
rarity, \Rcite{Lemma~8.3} (Proposition~\ref{prop:R-endpoints}; see
also~\cite{FILS78}), written for arbitrary even numbers of tiles rather
than powers of two, so that it applies to the rectangular periods of
Section~\ref{sec:volume}.

\begin{lemma}[Exponential moments of kinetic rows]\label{lem:row-moments}
Let $\rho$ be an ordinary endpoint density at $H\ge H_*$ on $\Lambda$, with
law $\mu$, and let $D_1$ and the rows $Y_e$ be as in
Lemma~\ref{lem:cheap-remainder}. Let $B_T\ge20D_1$ be an integer such that
$2B_T$ divides $W_1$ and $W_2$. Then every set $I$ of bonds satisfies
\begin{equation}
 \E_\mu\exp\Big(\theta\sum_{e\in I}Y_e\Big)\le\exp\big(C_L\abs IB_T^2\log H\big),
 \qquad\theta=1-\frac{10D_1}{B_T}.
 \label{cmp:row-moments}
\end{equation}
\end{lemma}

\begin{proof}
Write $W_i=2k_iB_T$. The proof has three steps.

\emph{Step 1: chessboard inequality.} For a shift
$v\in\{0,\dots,B_T-1\}^2$, the grid $\mathcal G_v$ divides $\Lambda$ into
the $N_T=4k_1k_2$ tiles $v+zB_T+\{0,\dots,B_T-1\}^2$, indexed by
$z\in\mathbb Z_{2k_1}\times\mathbb Z_{2k_2}$. The lines between adjacent
columns or rows of tiles are the \emph{seams} of $\mathcal G_v$; each is a
lattice line halfway between two adjacent rows or columns of $\Lambda$. For
each $z$ let $\iota_z$ be the lattice isometry that acts on the $i$-th
coordinate by $x_i\mapsto x_i+z_iB_T$ if $z_i$ is even and by
$x_i\mapsto2v_i+(z_i+1)B_T-1-x_i$ if $z_i$ is odd. It maps the tile $0$
onto the tile $z$ and is a composition of translations and reflections in
lines halfway between rows or columns. For a function $G$ of the spins in
tile $0$ put $(\iota_zG)(q)=G(q\circ\iota_z)$. We claim
that, for bounded measurable $G_1,\dots,G_{n_G}\ge0$ on tile $0$ and every
array $\mathbf a:\mathbb Z_{2k_1}\times\mathbb Z_{2k_2}\to\{1,\dots,n_G\}$,
\begin{equation}
 \E_\mu\Big[\prod_z\iota_zG_{\mathbf a(z)}\Big]
 \le\prod_z\Big(\E_\mu\Big[\prod_y\iota_yG_{\mathbf a(z)}\Big]\Big)^{1/N_T}.
 \label{cmp:chessboard}
\end{equation}
This is the chessboard estimate~\cite{FILS78}. In the present setting it is
Lemma~\ref{appC:lem:chessboard} with $B=B_T$, $\mathbf g=v$ and
$G_z:=G_{\mathbf a(z)}$; its hypotheses are~\ref{cmp:O3}.

\emph{Step 2: one grid.} Let $I_v\subset I$ be the set of bonds whose
stencils lie in a single tile of $\mathcal G_v$, and let $I_{v,z}\subset I_v$
be those whose stencil lies in tile $z$. Put
$G_z=\exp\big(\sum_{e\in\iota_z^{-1}I_{v,z}}Y_e\big)$, a function of the
spins in tile $0$. By the covariance in
Lemma~\ref{lem:cheap-remainder}(i), $\iota_zG_z=\exp(\sum_{e\in I_{v,z}}Y_e)$,
and $G_z=1$ if $I_{v,z}=\varnothing$. By \eqref{cmp:chessboard},
\[
 \E_\mu\exp\Big(\sum_{e\in I_v}Y_e\Big)
 \le\prod_{z:\,I_{v,z}\ne\varnothing}
 \Big(\E_\mu\Big[\prod_y\iota_yG_z\Big]\Big)^{1/N_T}.
\]
Here $\prod_y\iota_yG_z=\exp(\sum_{e\in J}Y_e)$, where
$J=\bigcup_y\iota_y\iota_z^{-1}I_{v,z}$ is a set of distinct bonds. Since
$Y_e\ge0$, Lemma~\ref{lem:cheap-remainder}(ii)--(iii) gives
\[
 \E_\mu e^{\sum_{e\in J}Y_e}
 =\frac1Z\int e^{-\sum_{e\notin J}Y_e+X_{\rm rem}}\,\Xi\,\dd q
 \le\frac{e^{\abs\Lambda(1+w_H)}}Z\le e^{C_L\abs\Lambda\log H}.
\]
As $\abs\Lambda=N_TB_T^2$, each of the at most $\abs I$ occupied tiles
contributes a factor at most $e^{C_LB_T^2\log H}$, and therefore
$\E_\mu\exp(\sum_{e\in I_v}Y_e)\le e^{C_L\abs IB_T^2\log H}$.

\emph{Step 3: averaging over shifts.} The stencil of a bond spans at most
$2r_{\rm st}+2$ consecutive values of each coordinate, so it meets a seam of
$\mathcal G_v$ for at most $2(2r_{\rm st}+1)B_T\le10D_1B_T$ of the $B_T^2$
shifts $v$. Every $e\in I$ thus lies in $I_v$ for a fraction at least
$\theta$ of the shifts. Since $Y_e\ge0$,
$\theta\sum_{e\in I}Y_e\le B_T^{-2}\sum_v\sum_{e\in I_v}Y_e$, and
H\"older's inequality with $B_T^2$ factors gives
\[
 \E_\mu\exp\Big(\theta\sum_{e\in I}Y_e\Big)
 \le\prod_v\Big(\E_\mu\exp\Big(\sum_{e\in I_v}Y_e\Big)\Big)^{B_T^{-2}}
 \le e^{C_L\abs IB_T^2\log H}.
 \qedhere
\]
\end{proof}

The main theorem of this section is \Ccite{Prop.~7.1} for the ordinary
$O(4)$ endpoints. It applies to rectangular tori; only the evenness of the
numbers of tiles is used.

\begin{theorem}[Localized comparison for ordinary endpoints]\label{thm:native-LC}
Assume $P_0>29/2$ and fix $P_T\in(10,P_0-9/2)$. Let $\varepsilon$ be the
constant of Proposition~\ref{prop:S3-edits} and $C_*$ the constant
of~\ref{cmp:O2}, and put $R=C_*M^2$. There is $H_*$, depending only on $L$,
$P_0$, $P_T$ and the constants of Definition~\ref{cmp:def-ordinary}, such
that the following holds for $H\ge H_*$. Let $B_T$ be the power of two with
$(\log H)^{P_T}\le B_T<2(\log H)^{P_T}$, and let
$\Lambda=(\Z/W_1\Z)\times(\Z/W_2\Z)$ be a torus with
\begin{equation}
 2B_T\mid W_1,\qquad 2B_T\mid W_2,\qquad \min(W_1,W_2)\ge\frac1{\varepsilon t}.
 \label{cmp:torus-conditions}
\end{equation}
Let $\rho_0=e^{X}\Xi_0$ be an ordinary endpoint density at $H$ on
$\Lambda$, with normalizer $Z$, and let $\Xi_1$ be a mandatory covering sum
for the threshold $t$ on the labels of $\Xi_0$, with the same supports,
loads and inventories, and with bounded measurable complex weights
$k_{1,\lambda}$. If, with $p_\lambda$ as in \eqref{cmp:envelopes},
\begin{equation}
 \sup_x\sum_{\lambda\ni x}e^{2s_\lambda}p_\lambda\le w
 \qquad\text{and}\qquad w\le\frac1{8R},
 \label{cmp:ordinary-cap}
\end{equation}
then \eqref{cmp:LC} holds. The constants are uniform in the cutoff depth
and in $\Lambda$. Moreover, if for a fixed $C_0$
\[
 \sup_x\sum_{\lambda\ni x}e^{64s_\lambda}\norm{k_{1,\lambda}}_\infty\le C_0w_H,
\]
then \eqref{cmp:ordinary-cap} holds with $w=(1+C_0)w_H$ for $H\ge H_*(C_0)$.
\end{theorem}

The theorem holds at every reference coupling $H\ge H_*$. Applied at a
layer $K$ of a run, re-indexed so that $H_K$ is the terminal coupling, its
tile side $B_T$ and minimal period are those of $H_K$. The condition
$P_0>29/2$ is one more lower bound on the exponent $P_0$
of~\eqref{eq:layer-scales}. In the order of choices of \cite{OpenAI_R},
before \Rcite{eq.~(5.43)}, the exponent $P_0$ is subject only to the lower
bound $P_0\ge2d_{\rm prim}+2$, where $d_{\rm prim}$ is the primitive degree
of Appendix~\ref{app:constants}; so this condition can be imposed there.

\begin{proof}
We verify the hypotheses of Theorem~\ref{thm:abstract-LC}. The proof has
four steps.

\emph{Step 1: parameters.} Let $D_1$, $r_{\rm st}=2D_1$ and the rows $Y_e$
be as in Lemma~\ref{lem:cheap-remainder}, and put $D_2=4r_{\rm st}+1$ and
$\theta=1-10D_1/B_T$. Since $B_T\ge(\log H)^{P_T}$ and $P_T>2$, we have
$B_T\ge20D_1$ for large $H$. By Lemma~\ref{lem:cheap-remainder}(i) and
$b\ge H/2$, the rows satisfy~(a) and~(b) of Proposition~\ref{prop:S3-edits}
with $K_Y=C_L$. The torus satisfies $W\ge1/(\varepsilon t)$.

\emph{Step 2: regions.} Proposition~\ref{prop:S3-edits} provides a system
of editable regions with $*$-connected regions. Let $(E_1,\dots,E_k)$ be
pairwise disjoint $*$-connected site sets with union $E$, $n=\abs E$, and
assume $\cQ=\cQ(E_1,\dots,E_k)\ne\varnothing$; otherwise
\eqref{cmp:edit-price} is trivial. For $q\in\cQ$ the set $E$ is a union of
regions of $q$, and $I_E=\{e:\dist(e,E)\le r_{\rm st}\}$ depends only on
$E$. Since $t^{-1}\le H^{1/2}$, Proposition~\ref{prop:S3-edits} and
Lemma~\ref{lem:cheap-remainder}(ii) give the hypotheses
\eqref{cmp:gain-hyp} of Lemma~\ref{lem:edit-gain} with
\[
 y_-=c_{\rm low}\varepsilon^2\,\frac{p^2}{D_2^2},\qquad
 y_+=4C_LD_2^2p^2,\qquad c_{\rm rem}=1,\qquad c_{\rm ent}=2\log H,
\]
where we used $Ht^2=p^2$. Lemma~\ref{lem:row-moments} and
$\abs{I_E}\le4D_2^2n$ give \eqref{cmp:gain-moment} with
$c_{\rm row}=4C_LD_2^2B_T^2\log H$.

\emph{Step 3: edit price.} The quantities of Step~2 satisfy the hypotheses
of Corollary~\ref{cor:edit-budget} with a constant $C_B$ depending only on
$L$ and the class, because $D_1\le D_2\le9C_1(\log H)^2+9$ and
$1-\theta=10D_1/B_T$. Lemma~\ref{lem:edit-gain} and
Corollary~\ref{cor:edit-budget} therefore give \eqref{cmp:edit-price} with
\[
 \nu=\frac{y_-}2=\frac{c_{\rm low}\varepsilon^2}2\,\frac{p^2}{D_2^2}.
\]

\emph{Step 4: conclusion.} By~\ref{cmp:O2}, $\abs{P_\lambda}\le Rs_\lambda$
with $R=C_*M^2\ge1$, so hypothesis~(a) of Theorem~\ref{thm:abstract-LC}
holds; (b) is \eqref{cmp:ordinary-cap}, and~(c) is Step~2. Since
$\nu\ge c(\log H)^{2P_0-4}$ while $\log(16R)\le C\log\log H$, we have
$\nu\ge1+\log64+\log(16R)$ for large $H$, which with Step~3 gives~(d).
Finally $X$ is real and bounded, $\Xi_0=e^{-X}\rho_0>0$ and $Z>0$ by
\ref{cmp:O3}. Theorem~\ref{thm:abstract-LC} proves \eqref{cmp:LC}. For the
last assertion,
$\sup_x\sum_{\lambda\ni x}e^{2s_\lambda}p_\lambda\le(1+C_0)w_H$
by~\ref{cmp:O2}, since $e^{2s}\le e^{As}$ for the exponent $A=64$
of~\eqref{eq:mandatory-cover}, and $8R(1+C_0)w_H\to0$ as $H\to\infty$ because
$w_H=e^{-p^{1/4}}$ and $P_0>4$. In Step~4 only $R\ge1$ and a polynomial
bound on $R$ in terms of $H$ are used.
\end{proof}

\subsection{Comparison of two endpoint laws}\label{cmp:sec-two}

The following lemma is the partition-function step of \Ccite{\S7.6} and of
the proof of \Ccite{Prop.~13.3}, written for a general pair of densities;
the bound for the normalized laws is added. The corresponding step for two
positive laws in~\cite{OpenAI_R} is \Rcite{Lemma~8.9}.

\begin{lemma}[Comparison of two endpoints against one positive base]\label{lem:one-base-endpoint}
Let $\rho_0=e^{X_0}\Xi_0$ with $X_0$ real and bounded, $\Xi_0\ge0$ and
$Z_0=\int\rho_0\dd q>0$. Let $\rho_1=e^{X_1}\Xi_1$, where $X_1$ is bounded,
measurable and possibly complex, and $\Xi_1$ is a mandatory covering sum on
the labels of $\Xi_0$. Suppose that the pair $(\Xi_0,\Xi_1)$ satisfies
\eqref{cmp:LC} with $X=X_0$, for instance by Theorem~\ref{thm:native-LC}.
Put $\zeta=\norm{X_1-X_0}_\infty$, $\eta=\sum_\lambda d_\lambda e^{2s_\lambda}$
and $Z_1=\int\rho_1\dd q$. Then
\begin{equation}
 \frac1{Z_0}\int\abs{\rho_1-\rho_0}\dd q\le e^{\zeta+\eta}-1,\qquad
 \Big|\frac{Z_1}{Z_0}-1\Big|\le e^{\zeta+\eta}-1.
 \label{cmp:one-base}
\end{equation}
If moreover $\rho_1>0$, then the probability densities $\rho_i/Z_i$ satisfy
\begin{equation}
 \int\Big|\frac{\rho_1}{Z_1}-\frac{\rho_0}{Z_0}\Big|\dd q\le2\big(e^{\zeta+\eta}-1\big),
 \label{cmp:one-base-laws}
\end{equation}
and, if in addition $e^{\zeta+\eta}-1\le1/2$, then
$\abs{\log(Z_1/Z_0)}\le2(e^{\zeta+\eta}-1)$.
\end{lemma}

\begin{proof}
Write
\[
 \rho_1-\rho_0=e^{X_0}\big[(e^{X_1-X_0}-1)\Xi_0+e^{X_1-X_0}(\Xi_1-\Xi_0)\big].
\]
Since $\abs{e^z-1}\le e^{\abs z}-1$ and $\abs{e^z}\le e^{\abs z}$ for
complex $z$, and $\Xi_0\ge0$,
\[
 \abs{\rho_1-\rho_0}\le(e^\zeta-1)\,e^{X_0}\Xi_0+e^\zeta e^{X_0}\abs{\Xi_1-\Xi_0}.
\]
Integrating and using \eqref{cmp:LC} gives
$Z_0^{-1}\int\abs{\rho_1-\rho_0}\le(e^\zeta-1)+e^\zeta(e^\eta-1)=e^{\zeta+\eta}-1$,
and $\abs{Z_1-Z_0}\le\int\abs{\rho_1-\rho_0}$ gives the second bound in
\eqref{cmp:one-base}. If $\rho_1>0$, then
\[
 \int\Big|\frac{\rho_1}{Z_1}-\frac{\rho_0}{Z_0}\Big|
 \le\int\rho_1\Big|\frac1{Z_1}-\frac1{Z_0}\Big|+\frac1{Z_0}\int\abs{\rho_1-\rho_0}
 =\Big|1-\frac{Z_1}{Z_0}\Big|+\frac1{Z_0}\int\abs{\rho_1-\rho_0},
\]
and both terms are at most $e^{\zeta+\eta}-1$. The last assertion follows
from $\abs{\log(1+x)}\le2\abs x$ for real $\abs x\le1/2$.
\end{proof}
\section{Trajectories: admission, matching and source products}
\label{sec:trajectories}

This section follows the precise coupling along runs whose bare coupling
lies at a bounded distance from the explicit reference sequence
$\vartheta_N$ of \eqref{eq:reference-trajectory}. It has four parts.
\begin{enumerate}
\item All such runs stay in the admitted bands, uniformly in the depth
  (Lemma~\ref{lem:admission}).
\item The terminal coupling is a strictly increasing function of the bare
  coupling, with slope $1+O(1/H)$ (Lemma~\ref{lem:near-identity}). Hence
  every terminal value in a bounded window is reached from exactly one
  bare offset, at every depth (Corollary~\ref{cor:retuning}).
\item Two runs have the same limit at every fixed layer when their
  compensated offsets $s+\mathcal T_P$ agree in the limit; here $s$ is
  the bare offset and $\mathcal T_P$ the transient sum of the history type
  $P$ (Proposition~\ref{prop:offset-matching}); their sources then match
  as well (Corollary~\ref{cor:source-matching}).
\item An ordinary run and an inclined run with the same bare coupling have
  comparable source normalization products
  (Proposition~\ref{prop:source-products}).
\end{enumerate}
Section~\ref{traj:subsec:setting} lists the inputs, and
Sections~\ref{traj:subsec:admission}--\ref{traj:subsec:products} prove the
four parts in turn. Part~4 is used in Section~\ref{traj:subsec:regulators}:
together with the volume and moment bounds of Sections~\ref{sec:volume}
and~\ref{sec:hierarchy}, it allows us to compare the two mirror inclined
regulators, and the comparison gives invariance of the continuum limit
under the rotation $O_+^2$ (Proposition~\ref{prop:tilted-comparison}),
hence under all rotations (Corollary~\ref{cor:symmetries}).

Lemma~\ref{lem:near-identity} and the uniqueness assertion of
Corollary~\ref{cor:retuning} are new. R and C3 obtain shots and retuned
offsets by connectedness arguments and assert no uniqueness
(\Rcite{Prop.~7.1}, \Ccite{Lemma~12.4}). All other results of this
section are the $O(4)$ versions of arguments of C3: those of its
Section~12 (\Ccite{Props.~12.1, 12.3, 12.5} and
\Ccite{Lemmas~12.2, 12.4}) and the source results \Ccite{Cor.~9.2} and
\Ccite{Prop.~9.3}. The changes are in the inputs. The kicks and their
limits come from R (Theorem~\ref{thm:R-calibration}) and, for the inclined
orbits, from Proposition~\ref{prop:inclined-canonical}; the comparison
estimates are those of Corollary~\ref{cor:inclined-interface}; and the
fine coupling forcing, which C3 states in its step theorem
\Ccite{Thm.~5.1, eq.~(5.2)}, and the sensitivity of the kinetic error are
supplied by Lemma~\ref{lem:fine-forcing}, which Appendix~\ref{app:forcing}
derives by following the construction of \Rcite{\S5}, starting from its
raw-error estimate \Rcite{eq.~(5.39)}. All arguments use only a fixed
contraction rate, the shape contraction $\varrho_{\rm sh}<1$ of
Theorem~\ref{thm:C4-step}\,(v).

\subsection{Inputs}\label{traj:subsec:setting}

The inputs play the role of \Ccite{Prop.~12.1}. They are results of
Sections~\ref{sec:setting}--\ref{sec:sources}, listed with the notation
used below.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=*]
\item \emph{Runs} are the trajectories of Definition~\ref{def:admitted}.
  A run has a history type $P\in\{r,+,-\}$: ordinary, or with an inclined
  first block of orientation $O_\pm$ (Proposition~\ref{prop:inclined-step}).
  Runs compared at layer $j$ are identified through their own layer-$j$
  frames and share their ordinary observations below layer $j$; the step
  from layer $j$ is a \emph{common ordinary step} if it is ordinary in
  both.
\item \emph{Couplings.} The step from layer $j$, with $b_j$ admitted, is
  \eqref{eq:coupling-step} (Theorems~\ref{thm:R-step}
  and~\ref{thm:C4-step}\,(i)), or~\eqref{eq:inclined-coupling} at the
  inclined first step; along a run of type $P$ we write it as
  $b_{j-1}=b_j+\alpha^P_{N-j}+\kappa^P_{N-j}/b_j+\Delta_j$, with
  $|\Delta_j|\le C_LH_j^{-1.05}$. It produces $b_{j-1}$ also when
  $b_{j-1}$ is not admitted. The kicks depend only on $P$ and $h$, are
  bounded by $C_L$, and converge at the rate $\hat\varrho^h$
  of~\eqref{eq:inclined-kicks}; the transient sums $\mathcal T_P$ of
  Proposition~\ref{prop:inclined-canonical}\,(ii) satisfy
  $\mathcal T_+=\mathcal T_-$ by~\eqref{eq:mirror}. We put
  \begin{equation}
   \mathcal T_{\rm abs}:=\max_{P\in\{r,+,-\}}\sum_{h\ge0}|\alpha^P_h+\gamma|,
   \qquad d:=\mathcal T_\pm-\mathcal T_r ,
   \label{traj:eq-transients}
  \end{equation}
  and call $d$ the \emph{inclined offset}; Section~\ref{sec:canonical}
  shows that $d=-(\log5)/\pi$.
\item \emph{Comparison.} The discrepancies $\lambda_j=b_{2,j}-b_{1,j}$,
  $u_j$ and $\eps_h$ are those of Section~\ref{subsec:R-framework}. When
  finite periods are compared as well, $u_j$ and $v^{\rm src}_j$ are
  maxima over the bulk and these periods, as in \Ccite{eq.~(12.1)}; the
  estimates below hold for them, because the coupling, the kinetic error
  and the source normalization are extracted from bulk data
  (Theorem~\ref{thm:R-step}, Proposition~\ref{prop:rectangles}\,(iv),
  Lemma~\ref{lem:source-normalization}). On a common ordinary step we use
  the shape estimate \eqref{eq:inclined-shape}, with $\varrho_{\rm sh}<1$
  and some $b_*>0$, and the fine forcing
  \eqref{rg:eq:fine-shape}--\eqref{rg:eq:fine-initial} of
  Lemma~\ref{lem:fine-forcing}, with exponents $1\le C_R\le D$ and
  $\eta\in(0,1/20)$; part~(iii) of that lemma gives the same estimates,
  with $\eps_h=0$, at the inclined first step. Representations within the
  caps satisfy the first bound in
  \begin{equation}
   u_j\le C_L,\qquad e_j:=\frac{(\log H_j)^D}{H_j},
   \label{traj:eq-ej}
  \end{equation}
  and the coupling forcing in \eqref{rg:eq:fine-shape}
  and~\eqref{rg:eq:fine-initial} is $C_Le_j|\lambda_j|$. We take
  $H\ge e^{2D}$; then $e_j$ and $(\log H_j)^{2D}/H_j$ are decreasing in $j$.
\item \emph{Sources.} We use the source-extended class
  (Definition~\ref{def:source-class}) and the source step
  (Theorem~\ref{thm:source-step}), with the scalars $c_j$ of
  Lemma~\ref{lem:source-normalization}, the same on every period, with
  $|c_j-1|\le C_LR_j$ and $R_j=H_j^{-1/10}$ \eqref{src:eq:c-bounds}; the
  normalized source discrepancy $v^{\rm src}_j$ of~\eqref{src:eq:vsrc},
  with \eqref{src:eq:source-comparison}--\eqref{src:eq:scalar-comparison}
  on common ordinary steps; and $v^{\rm src}_j\le C_L$ within the caps.
\item \emph{Constants} are chosen in the order of
  Appendix~\ref{app:constants}: everything above is fixed before the
  offset bound $\bar s\ge0$, and $H\ge H_*(L,\bar s)$ comes last; the
  threshold $H_*(L,\bar s)$ includes those of the cited results, is
  increased finitely many times below, and is nondecreasing in $\bar s$.
  Constants $C_L$ do not depend on $\bar s$, $H$, the depth, the layer,
  the type, the period or the offsets; $C_{L,\bar s}$ may also depend on
  $\bar s$, and $C_{L,H,\bar s}$ also on $H$.
\end{enumerate}
\makeatletter
\providecommand{\trajEqAlias}[2]{\begingroup
 \def\@currentlabel{\ref*{#2}}%
 \edef\@currentHref{\getrefbykeydefault{#2}{anchor}{Doc-Start}}%
 \label{#1}\endgroup}
\makeatother
\trajEqAlias{traj:eq-recursion}{eq:coupling-step}%
\trajEqAlias{traj:eq-kicks}{eq:inclined-kicks}%
\trajEqAlias{traj:eq-shape}{eq:inclined-shape}%
\trajEqAlias{traj:eq-fine-shape}{rg:eq:fine-shape}%
\trajEqAlias{traj:eq-fine-delta}{rg:eq:fine-delta}%
\trajEqAlias{traj:eq-fine-initial}{rg:eq:fine-initial}%
\trajEqAlias{traj:eq-mixed}{rg:eq:fine-shape}%
\trajEqAlias{traj:eq-c-cap}{src:eq:c-bounds}%
\trajEqAlias{traj:eq-source}{src:eq:source-comparison}%
\trajEqAlias{traj:eq-c}{src:eq:scalar-comparison}%
\trajEqAlias{traj:eq-cap}{traj:eq-ej}%

\subsection{Admission for bounded offsets}\label{traj:subsec:admission}

The following lemma is the $O(4)$ version of \Ccite{Prop.~12.3}. Its proof
is the first-exit argument of \Rcite{Prop.~7.1}. The reference trajectory
$\vartheta_j$ of~\eqref{eq:reference-trajectory} is the reference sequence
of that argument (Proposition~\ref{prop:R-shooting}), and it is
\Ccite{eq.~(12.12)} with the $O(4)$ value $\kappa_\infty=-\gamma/(2\pi)$.

\begin{lemma}[Uniform admission for bounded offsets]\label{lem:admission}
Let $\bar s\ge0$ and put $\bar y:=\bar s+\mathcal T_{\rm abs}+1$. There is
$H_*(L,\bar s)$ such that the following holds for every
$H\ge H_*(L,\bar s)$, every depth $N\ge1$, every type $P\in\{r,+,-\}$ and
every bare offset $s\in[-\bar s,\bar s]$. The run of type $P$ and depth
$N$ with bare coupling $\beta=\vartheta_N+s$ is strictly admitted, and its
deviations $y_j:=b_j-\vartheta_j$, for which $y_N=s$ and, since
$\vartheta_0=H$, $b_0=H+y_0$, satisfy the following.
\begin{enumerate}[label=(\roman*)]
\item $\max_{0\le j\le N}|y_j|\le\bar y$. In particular
  $|b_0-H|\le\bar y$, so $b_0$ lies in the terminal interval
  $I_H=[0.9H,1.1H]$ of Definition~\ref{def:admitted} once $H\ge10\bar y$.
\item For $1\le j\le N$,
  \begin{equation}
   y_{j-1}-y_j=\alpha^P_{N-j}+\gamma+E_{j,N},\qquad
   |E_{j,N}|\le C_L\Bigl[H_j^{-1.05}
     +\frac{1+\log(H_j/H)+|y_j|}{H_j^2}
     +\frac{\hat\varrho^{N-j}}{H_j}\Bigr],
   \label{traj:eq-error-recursion}
  \end{equation}
  where $C_L$ does not depend on $\bar s$. Consequently
  \begin{equation}
   y_j=s+\sum_{h=0}^{N-j-1}(\alpha^P_h+\gamma)+\sum_{i=j+1}^NE_{i,N}
   \qquad(0\le j\le N).
   \label{traj:eq-y-sum}
  \end{equation}
\item The errors are summable uniformly in the depth:
  \begin{equation}
   \sum_{j=1}^N|E_{j,N}|\le C_{L,\bar s}H^{-1/20}\le\frac12 .
   \label{traj:eq-error-sum}
  \end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
The proof has four steps.

\emph{Step 1: the reference trajectory.} Since
$\vartheta_j-\vartheta_{j-1}=\gamma-(2\pi)^{-1}\log(1-\gamma/H_j)$ and
$0\le-\log(1-x)-x\le x^2$ for $0\le x\le1/2$,
\begin{equation}
 0\le\vartheta_j-\vartheta_{j-1}-\gamma-\frac{\gamma}{2\pi H_j}
 \le\frac{\gamma^2}{2\pi H_j^2}
 \qquad(j\ge1,\ H\ge2\gamma).
 \label{traj:eq-reference-step}
\end{equation}
Moreover $\sup_{x\ge H}x^{-1}\log(x/H)=(eH)^{-1}$, so
\begin{equation}
 0\le\vartheta_j-H_j\le\frac{H_j}{2\pi eH}\qquad(j\ge0).
 \label{traj:eq-reference-band}
\end{equation}

\emph{Step 2: one step.} Let $1\le j\le N$ and $b_j\in[H_j/2,2H_j]$.
Subtracting $\vartheta_{j-1}-\vartheta_j$ from the coupling step
$b_{j-1}=b_j+\alpha^P_{N-j}+\kappa^P_{N-j}/b_j+\Delta_j$
of~\eqref{eq:coupling-step} or~\eqref{eq:inclined-coupling} gives the
identity in \eqref{traj:eq-error-recursion} with
\[
 E_{j,N}=\frac{\gamma}{2\pi}\Bigl(\frac1{H_j}-\frac1{b_j}\Bigr)
  +\frac{\kappa^P_{N-j}+\gamma/(2\pi)}{b_j}
  +\Bigl(\vartheta_j-\vartheta_{j-1}-\gamma-\frac{\gamma}{2\pi H_j}\Bigr)
  +\Delta_j.
\]
Since $b_j\ge H_j/2$ and $b_j-H_j=y_j+(\vartheta_j-H_j)$ with
$\vartheta_j-H_j=(2\pi)^{-1}\log(H_j/H)\ge0$,
\[
 \Bigl|\frac1{H_j}-\frac1{b_j}\Bigr|
 =\frac{|b_j-H_j|}{b_jH_j}
 \le\frac{2|y_j|+\pi^{-1}\log(H_j/H)}{H_j^2}.
\]
Together with \eqref{eq:inclined-kicks}, \eqref{traj:eq-reference-step}
and $|\Delta_j|\le C_LH_j^{-1.05}$, this proves
\eqref{traj:eq-error-recursion}. The bound holds whenever the input
coupling $b_j$ lies in its band, also if $b_{j-1}$ does not.

\emph{Step 3: sums.} For $a>1$, comparison with an integral gives
$\sum_{j\ge1}H_j^{-a}\le\int_0^\infty(H+\gamma x)^{-a}\dd x
=H^{1-a}/((a-1)\gamma)$. Since $\log x\le x^{1/2}$ for $x\ge1$,
\[
 \sum_{j\ge1}H_j^{-1.05}\le\frac{20}{\gamma H^{1/20}},\qquad
 \sum_{j\ge1}\frac{1+\log(H_j/H)}{H_j^2}
 \le\sum_{j\ge1}\Bigl(\frac1{H_j^2}+\frac1{H^{1/2}H_j^{3/2}}\Bigr)
 \le\frac3{\gamma H},
\]
and $\sum_{j=1}^N\hat\varrho^{N-j}/H_j\le(1-\hat\varrho)^{-1}H^{-1}$.
Hence, if Step~2 applies at every layer of a set
$\mathcal J\subset\{1,\dots,N\}$ and $|y_j|\le Y$ for $j\in\mathcal J$, then
\begin{equation}
 \sum_{j\in\mathcal J}|E_{j,N}|\le C_1\bigl(H^{-1/20}+YH^{-1}\bigr),
 \label{traj:eq-error-sum-Y}
\end{equation}
where $C_1=C_L$ does not depend on $\bar s$.

\emph{Step 4: no first exit.} By \eqref{traj:eq-reference-band},
$|\beta-H_N|\le\bar s+H_N/(2\pi eH)<H_N/2$ once $H>2\bar s+1$, so $b_N$
lies strictly in its band. Suppose that the run is not strictly admitted,
and let $J<N$ be the largest layer with $b_J\notin(H_J/2,2H_J)$. Step~2
applies at the layers $N,\dots,J+1$, so summing the identity in
\eqref{traj:eq-error-recursion} from layer $N$ down to layer $j$ gives
\eqref{traj:eq-y-sum} for $J\le j\le N$. Let $Y:=\max_{J\le j\le N}|y_j|$.
By \eqref{traj:eq-error-sum-Y},
$|y_j|\le\bar s+\mathcal T_{\rm abs}+C_1(H^{-1/20}+YH^{-1})$ for
$J\le j\le N$, and taking the maximum over $j$,
\[
 Y\bigl(1-C_1H^{-1}\bigr)\le\bar s+\mathcal T_{\rm abs}+C_1H^{-1/20}.
\]
If $C_1H^{-1/20}\le1/4$ and $C_1H^{-1}\le1/(4\bar y)$, this gives
$Y\le(\bar y-3/4)/(1-1/(4\bar y))\le\bar y$. By
\eqref{traj:eq-reference-band}, for $J\le j\le N$,
\[
 |b_j-H_j|\le|y_j|+(\vartheta_j-H_j)\le\bar y+\frac{H_j}{2\pi eH}
 <\frac{H_j}2
\]
once $H>2\bar y+1$. Thus $b_J\in(H_J/2,2H_J)$, a contradiction. The run is
therefore strictly admitted. The same computation on the whole run, with
$J$ replaced by $0$, gives (i) and \eqref{traj:eq-y-sum} for $0\le j\le N$;
the bound for $b_0$ follows from $\vartheta_0=H$. The estimate in (ii) is
Step~2. Inserting $|y_j|\le\bar y$ in
\eqref{traj:eq-error-sum-Y} gives
$\sum_{j=1}^N|E_{j,N}|\le C_1(1+\bar y)H^{-1/20}$, which is at most $1/2$
for large $H$; this is (iii). All conditions imposed on $H$ depend only
on $L$ and $\bar s$, and they become stronger as $\bar s$ increases.
\end{proof}

\subsection{The terminal map and retuning}\label{traj:subsec:retuning}

Lemma~\ref{lem:near-identity} is new. It shows that the terminal coupling
is a near-identity function of the bare coupling. In
Corollary~\ref{cor:retuning}, the existence of retuned offsets follows
\Ccite{Lemma~12.4}; their uniqueness is new.

\begin{lemma}[Near-identity terminal map]\label{lem:near-identity}
There is $H_*(L)$ such that the following holds for $H\ge H_*(L)$. Let
$N\ge1$ and $P\in\{r,+,-\}$, and consider two runs of type $P$ and depth
$N$ with $b_{i,j}\in[H_j/2,2H_j]$ for $i=1,2$ and $1\le j\le N$. Then:
\begin{enumerate}[label=(\roman*)]
\item $\max_{0\le j\le N}|\lambda_j|\le2|\lambda_N|$;
\item $u_j\le C_Le_j|\lambda_N|$ for $0\le j\le N$;
\item $|\lambda_0-\lambda_N|\le C_LH^{-1}|\lambda_N|$.
\end{enumerate}
Consequently, let $I\subset\R$ be an interval of bare couplings such that
every run of type $P$ and depth $N$ started in $I$ satisfies
$b_j\in[H_j/2,2H_j]$ for $1\le j\le N$, and let $T_N(\beta):=b_0$ denote
the terminal coupling of the run started at $\beta\in I$. For
$\beta'<\beta$ in $I$,
\begin{equation}
 \Bigl(1-\frac{C_L}{H}\Bigr)(\beta-\beta')
 \le T_N(\beta)-T_N(\beta')
 \le\Bigl(1+\frac{C_L}{H}\Bigr)(\beta-\beta').
 \label{traj:eq-slope}
\end{equation}
In particular $T_N$ is Lipschitz continuous on $I$, and strictly
increasing once $H>C_L$. The constants depend only on $L$.
\end{lemma}

\begin{proof}
The two runs have the same type and depth. Hence they have the same free
history at every layer, and by Theorems~\ref{thm:R-step},
\ref{thm:C4-step}\,(i) and Proposition~\ref{prop:inclined-step}\,(ii) the
same canonical coefficients and kicks. The fine-forcing estimates
\eqref{rg:eq:fine-shape}--\eqref{rg:eq:fine-initial} therefore apply at
every layer with $\eps_h=0$, the inclined first step included
(Lemma~\ref{lem:fine-forcing}\,(iii)); their coupling forcing is
$C_Le_j|\lambda_j|$. Put $\bar\lambda:=\max_{0\le j\le N}|\lambda_j|$. The
proof has two steps.

\emph{Step 1: shape.} Iterate \eqref{rg:eq:fine-shape} from layer $N$
down to layer $j$ and use \eqref{rg:eq:fine-initial}. Since $e_i\le e_j$
for $i\ge j$,
\[
 u_j\le\varrho_{\rm sh}^{N-j}u_N
   +C_L\sum_{i=j+1}^N\varrho_{\rm sh}^{i-j-1}e_i|\lambda_i|
 \le C_L\Bigl(1+\frac1{1-\varrho_{\rm sh}}\Bigr)e_j\bar\lambda
 =:C_2e_j\bar\lambda .
\]

\emph{Step 2: coupling.} Subtract the coupling steps
\eqref{eq:coupling-step} of the two runs at a layer $j\ge1$. The kicks
are equal, so
\[
 \lambda_{j-1}-\lambda_j
 =\kappa^P_{N-j}\Bigl(\frac1{b_{2,j}}-\frac1{b_{1,j}}\Bigr)
  +\Delta_{2,j}-\Delta_{1,j}.
\]
Here $|1/b_{2,j}-1/b_{1,j}|=|\lambda_j|/(b_{1,j}b_{2,j})\le4|\lambda_j|/H_j^2$
and $|\kappa^P_{N-j}|\le C_L$. Bound the kinetic errors by
\eqref{rg:eq:fine-delta} with $\eps_h=0$ and Step~1. For $H$ so large,
depending on $D$ and $\eta$, that $(\log x)^Dx^{-\eta}\le1$ for $x\ge H$, we get
\[
 |\lambda_{j-1}-\lambda_j|
 \le\frac{4C_L\bar\lambda}{H_j^2}
   +C_LH_j^{-1-\eta}\Bigl(C_2e_j\bar\lambda+\frac{\bar\lambda}{H_j}\Bigr)
 \le\frac{C_3\bar\lambda}{H_j^2}.
\]
Summing over the layers and using $\sum_{i\ge1}H_i^{-2}\le(\gamma H)^{-1}$,
\[
 |\lambda_j-\lambda_N|\le\frac{C_3\bar\lambda}{\gamma H}
 \qquad(0\le j\le N).
\]
Hence $\bar\lambda\le|\lambda_N|+C_3\bar\lambda/(\gamma H)$, and
$\bar\lambda\le2|\lambda_N|$ once $\gamma H\ge2C_3$. This is (i). Step~1
then gives (ii), and the last display with $j=0$ gives (iii), with the
constant $2C_3/\gamma$.

Finally, for $\beta'<\beta$ in $I$, apply (iii) to the runs started at
$\beta'$ and at $\beta$. Then $\lambda_N=\beta-\beta'>0$ and
$T_N(\beta)-T_N(\beta')=\lambda_0$, which gives \eqref{traj:eq-slope}.
\end{proof}

\begin{corollary}[Unique retuning]\label{cor:retuning}
Let $\bar t\ge0$ and $\bar s>\bar t+\mathcal T_{\rm abs}+1$. There is
$H_*(L,\bar s)$ such that the following holds for $H\ge H_*(L,\bar s)$.
For every type $P$, every depth $K\ge1$ and every
$h\in[H-\bar t,H+\bar t]$, there is exactly one $s\in[-\bar s,\bar s]$ such
that the run of type $P$ and depth $K$ with bare coupling
$\vartheta_K+s$ has terminal coupling $b_0=h$. This $s$ is a continuous
and strictly increasing function of $h$.

In particular, let $\bar s\ge0$ and let
$\bar s_{\rm ret}>\bar s+2\mathcal T_{\rm abs}+2$ be a \emph{retuning
bound}. If $H\ge H_*(L,\bar s_{\rm ret})$, then for every $K\ge1$ the
terminal coupling of any run, of any type and depth, with bare offset in
$[-\bar s,\bar s]$ is the terminal coupling of exactly one ordinary run of
depth $K$ with bare offset in $[-\bar s_{\rm ret},\bar s_{\rm ret}]$.
\end{corollary}

\begin{proof}
Let $H$ exceed the thresholds of Lemmas~\ref{lem:admission}
and~\ref{lem:near-identity}. By Lemma~\ref{lem:admission}, every
$s\in[-\bar s,\bar s]$ gives a strictly admitted run. Taking $j=0$ in
\eqref{traj:eq-y-sum} and using \eqref{traj:eq-error-sum},
\begin{equation}
 |b_0-H-s|\le\mathcal T_{\rm abs}+\tfrac12 .
 \label{traj:eq-terminal-range}
\end{equation}
Let $T(s)$ be the terminal coupling of the run of type $P$ and depth $K$
with bare coupling $\vartheta_K+s$. By Lemma~\ref{lem:near-identity},
applied on the interval $\vartheta_K+[-\bar s,\bar s]$, the function $T$
is continuous and strictly increasing on $[-\bar s,\bar s]$. By
\eqref{traj:eq-terminal-range} and the choice of $\bar s$,
\[
 T(-\bar s)\le H-\bar s+\mathcal T_{\rm abs}+\tfrac12<H-\bar t\le h,
 \qquad
 T(\bar s)\ge H+\bar s-\mathcal T_{\rm abs}-\tfrac12>H+\bar t\ge h.
\]
The intermediate value theorem gives $s$ with $T(s)=h$, and strict
monotonicity makes $s$ unique. The inverse of a continuous, strictly
increasing function on an interval is continuous and strictly increasing.

For the last assertion, Lemma~\ref{lem:admission} with offset bound
$\bar s$ and \eqref{traj:eq-terminal-range} place the terminal coupling
in $[H-\bar t,H+\bar t]$ with $\bar t:=\bar s+\mathcal T_{\rm abs}+1/2$.
Since $\bar s_{\rm ret}>\bar t+\mathcal T_{\rm abs}+1$, the first part
applies with $P=r$ and with $\bar s_{\rm ret}$ in place of $\bar s$; the
threshold $H_*(L,\bar s)$ is at most $H_*(L,\bar s_{\rm ret})$.
\end{proof}

\subsection{Matching at fixed layers}\label{traj:subsec:matching}

This subsection is the $O(4)$ version of \Ccite{Lemma~12.2},
\Ccite{Prop.~12.5} and \Ccite{Cor.~9.2}. The kinetic error is controlled by
the sensitivity estimate~\eqref{rg:eq:fine-delta}, which
Appendix~\ref{app:forcing} derives from R's raw-error estimate
\Rcite{eq.~(5.39)} in the form~\eqref{eq:inclined-raw}. There the
regular-error contraction coefficient is $\varrho_1=C/L+o_H(1)$, instead of
the coefficient $C/L^2+o_H(1)$ of C3, and only its boundedness is used.

The kinetic errors of two compared inputs are controlled by the fine
forcing \eqref{rg:eq:fine-delta} of Lemma~\ref{lem:fine-forcing}\,(i): for
inputs at layer $j$ with $b_{i,j}\in[H_j/2,2H_j]$ on a common ordinary step,
$|\Delta_{2,j}-\Delta_{1,j}|\le C_LH_j^{-1-\eta}(u_j+\eps_h+|\lambda_j|/H_j)$.
\trajEqAlias{traj:eq-sensitivity}{rg:eq:fine-delta}%

\begin{proposition}[Fixed-layer matching]\label{prop:offset-matching}
Let $\bar s\ge0$. There is $H_*(L,\bar s)$ such that the following holds
for $H\ge H_*(L,\bar s)$. For $i\in\{1,2\}$ let $P_i\in\{r,+,-\}$, let
$N_{i,n}\to\infty$ as $n\to\infty$, and let $s_{i,n}\in[-\bar s,\bar s]$.
Consider the run of type $P_i$ and depth $N_{i,n}$ with bare coupling
$\vartheta_{N_{i,n}}+s_{i,n}$, and compare the two runs at each layer. If
\begin{equation}
 (s_{2,n}+\mathcal T_{P_2})-(s_{1,n}+\mathcal T_{P_1})\longrightarrow0
 \qquad(n\to\infty),
 \label{traj:eq-matching-hyp}
\end{equation}
then for every fixed $j\ge0$
\begin{equation}
 u_{j,n}\longrightarrow0,\qquad\lambda_{j,n}\longrightarrow0
 \qquad(n\to\infty).
 \label{traj:eq-matching}
\end{equation}
This holds for the bulk discrepancy and for the simultaneous discrepancy
on any fixed finite family of common compatible terminal periods.
\end{proposition}

For example, an inclined run with bare offset $s$ and an ordinary run with
bare offset $s+d$ satisfy \eqref{traj:eq-matching-hyp}; so do the two
inclined runs with a common bare offset, because
$\mathcal T_+=\mathcal T_-$.

\begin{proof}
Let $H_*(L,\bar s)$ be at least the thresholds of
Lemma~\ref{lem:admission} and~\eqref{rg:eq:fine-delta}; one more condition
is imposed in Step~4. The proof has four steps.

\emph{Step 1: uniform bounds.} By Lemma~\ref{lem:admission} all runs are
strictly admitted, and their deviations satisfy $|y_{i,j}|\le\bar y$.
Hence $|\lambda_{j,n}|=|y_{2,j}-y_{1,j}|\le2\bar y$, and $u_{j,n}\le C_L$
by \eqref{traj:eq-ej}. Fix $j$. For large $n$ the step from layer $j$ is a
common ordinary step, and at layer $j$ the two histories have at least
$\min(N_{1,n},N_{2,n})-j-1$ most recent ordinary steps in common. Hence
the history discrepancy at layer $j$ tends to zero as $n\to\infty$. Put
\[
 U_j:=\limsup_{n\to\infty}u_{j,n},\qquad
 W_j:=\limsup_{n\to\infty}|\lambda_{j,n}|,
\]
so that $U_j\le C_L$ and $W_j\le2\bar y$ for all $j\ge0$.

\emph{Step 2: the boundary condition at infinity.} Write $E^{(i)}_l$ for
the errors of \eqref{traj:eq-error-recursion} along the $i$-th run. By
\eqref{traj:eq-y-sum} for both runs,
\[
 \lambda_{j,n}
 =\bigl[(s_{2,n}+\mathcal T_{P_2})-(s_{1,n}+\mathcal T_{P_1})\bigr]
 -\!\!\sum_{h\ge N_{2,n}-j}\!\!(\alpha^{P_2}_h+\gamma)
 +\!\!\sum_{h\ge N_{1,n}-j}\!\!(\alpha^{P_1}_h+\gamma)
 +\!\!\sum_{l=j+1}^{N_{2,n}}\!\!E^{(2)}_l
 -\!\!\sum_{l=j+1}^{N_{1,n}}\!\!E^{(1)}_l .
\]
As $n\to\infty$, the bracket tends to zero by \eqref{traj:eq-matching-hyp},
and the two tails of the transient sums tend to zero by
\eqref{eq:inclined-kicks}. Bound the error sums by
\eqref{traj:eq-error-recursion} with $|y_{i,l}|\le\bar y$, and use
$\sum_{l=j+1}^N\hat\varrho^{N-l}/H_l\le(1-\hat\varrho)^{-1}H_j^{-1}$.
This gives
\begin{equation}
 W_j\le C_{L,\bar s}\sum_{l>j}\Bigl[H_l^{-1.05}
   +\frac{1+\log(H_l/H)}{H_l^2}\Bigr]
   +\frac{C_L}{H_j}.
 \label{traj:eq-boundary}
\end{equation}
The right side is the tail of a convergent series plus $C_L/H_j$, so
$W_j\to0$ as $j\to\infty$.

\emph{Step 3: recursions for the upper limits.} Fix $j\ge1$ and let $n$
be large. Take upper limits in \eqref{eq:inclined-shape}, using that the
history discrepancy tends to zero:
\[
 U_{j-1}\le\varrho_{\rm sh}U_j+\bar eW_j,\qquad \bar e:=C_LH^{-b_*}.
\]
Next subtract the coupling steps \eqref{eq:coupling-step} of the two runs:
\[
 \lambda_{j-1,n}-\lambda_{j,n}
 =\bigl(\alpha^{P_2}_{N_{2,n}-j}-\alpha^{P_1}_{N_{1,n}-j}\bigr)
 +\frac{\kappa^{P_2}_{N_{2,n}-j}-\kappa^{P_1}_{N_{1,n}-j}}{b_{2,j}}
 +\kappa^{P_1}_{N_{1,n}-j}\Bigl(\frac1{b_{2,j}}-\frac1{b_{1,j}}\Bigr)
 +\Delta_{2,j}-\Delta_{1,j}.
\]
By \eqref{eq:inclined-kicks} the first two terms tend to zero as $n\to\infty$.
The third is at most $4C_L|\lambda_{j,n}|/H_j^2$, and
The fine forcing~\eqref{rg:eq:fine-delta} bounds the last one. Taking upper limits,
\[
 W_{j-1}\le W_j+a_j(U_j+W_j),\qquad a_j:=C_4H_j^{-1-\eta},
\]
with $C_4=C_L$.

\emph{Step 4: the supremum argument.} Put $U:=\sup_jU_j$ and
$W:=\sup_jW_j$; both are finite by Step~1. Iterating the first recursion
$m$ times,
\[
 U_k\le\varrho_{\rm sh}^mU_{k+m}
   +\bar e\sum_{i=1}^m\varrho_{\rm sh}^{i-1}W_{k+i}
 \le\varrho_{\rm sh}^mU+\frac{\bar eW}{1-\varrho_{\rm sh}},
\]
and letting $m\to\infty$ gives $U\le\bar eW/(1-\varrho_{\rm sh})$. Summing
the second recursion from layer $k+1$ to layer $k+m$,
\[
 W_k\le W_{k+m}+\sum_{i=k+1}^{k+m}a_i(U_i+W_i)
 \le W_{k+m}+\bar a(U+W),\qquad
 \bar a:=\sum_{i\ge1}a_i\le\frac{C_4}{\gamma\eta H^\eta}.
\]
Letting $m\to\infty$ and using $W_{k+m}\to0$ from Step~2 gives
$W\le\bar a(U+W)\le\bar a\bigl(1+\bar e/(1-\varrho_{\rm sh})\bigr)W$. Since
$\bar e\le C_L$ and $\bar a\le C_LH^{-\eta}$, we may take $H$ so large,
depending only on $L$, that $\bar a(1+\bar e/(1-\varrho_{\rm sh}))<1$.
Then $W=0$, and hence $U=0$; this is \eqref{traj:eq-matching}. Both
recursions hold for the upper limits at each fixed layer, so they may be iterated and the
passage $m\to\infty$ is legitimate.

The estimates used hold, with the same constants, for the simultaneous
discrepancy on a fixed finite family of common compatible periods:
\eqref{eq:inclined-shape} by the convention of
Section~\ref{traj:subsec:setting}, and~\eqref{rg:eq:fine-delta} because
$\Delta$ is extracted from bulk data. The proof therefore applies to that
discrepancy.
\end{proof}

We now turn to sources. On a finite compatible period $\Lambda$ of layer
$j$, let $\rho(V;z)$ be the source-extended density of
Definition~\ref{def:source-class}, with sources
$z=(z_Y)_{Y\in\Lambda}\in(\C^4)^\Lambda$. Define the normalized generating
function
\begin{equation}
 \cG(z):=\frac{\int\rho(V;z)\,\omega^{\otimes\Lambda}(\dd V)}
              {\int\rho(V;0)\,\omega^{\otimes\Lambda}(\dd V)}
 \qquad(z\in\mathbb D(\Lambda)),
 \label{traj:eq-generating}
\end{equation}
where $\mathbb D(\Lambda)=\mathbb D_1(\Lambda)$ is the closed unit
polydisc~\eqref{src:eq:polydisc}, on which the source caps are measured.
By the exactness of the source steps
(Theorem~\ref{thm:source-step}), $\cG(z)$ is the expectation of
$\exp(\sum_xz_x\cdot q_x)$ under the microscopic measure, where the
microscopic sources $z_x$ are obtained from $z$ by the source
substitutions of the steps above layer $j$.

\begin{corollary}[Matching of sources]\label{cor:source-matching}
Assume the hypotheses of Proposition~\ref{prop:offset-matching}. Let
$v^{\rm src}_{j,n}$ be the normalized source discrepancy of the two runs at
layer $j$, let $c_{i,n,j}:=c_{P_i,N_{i,n},s_{i,n},j}$ be the source
coefficient of the step from layer $j$ of the $i$-th run, and let
$\cG_{i,j,n}$ be the generating
function \eqref{traj:eq-generating} of the $i$-th run on the layer-$j$
period $\Lambda$ of a fixed common compatible terminal period. Then, for
every fixed $j$:
\begin{enumerate}[label=(\roman*)]
\item $v^{\rm src}_{j,n}\to0$;
\item $c_{2,n,j}-c_{1,n,j}\to0$ if $j\ge1$;
\item $\sup_{z\in\mathbb D(\Lambda)}|\cG_{2,j,n}(z)-\cG_{1,j,n}(z)|\to0$;
  in particular every Taylor coefficient of $\cG_{2,j,n}-\cG_{1,j,n}$ at
  $z=0$ tends to zero.
\end{enumerate}
\end{corollary}

\begin{proof}
Parts (i) and (ii) follow \Ccite{Cor.~9.2}; part (iii) writes out the
fixed-volume argument used there and in \Ccite{Prop.~10.2}.

\emph{Part (i).} Fix $j$ and $m\ge1$. For large $n$ the steps from layers
$j+1,\dots,j+m$ are common ordinary steps. Iterate
\eqref{src:eq:source-comparison} $m$ times from layer $j+m$, where
$v^{\rm src}\le C_L$:
\[
 v^{\rm src}_{j,n}\le C_L\varrho_{\rm src}^m
 +C_L\sum_{i=j+1}^{j+m}\varrho_{\rm src}^{i-j-1}(\log H_i)^D
   \Bigl(u_{i,n}+\eps_h+\frac{|\lambda_{i,n}|}{H_i}\Bigr).
\]
By Proposition~\ref{prop:offset-matching} at the finitely many layers
$j+1,\dots,j+m$, and since the history discrepancy at these layers tends
to zero, the sum tends to zero as $n\to\infty$. Hence
$\limsup_nv^{\rm src}_{j,n}\le C_L\varrho_{\rm src}^m$ for every $m$.

\emph{Part (ii)} follows from \eqref{src:eq:scalar-comparison}, part~(i) and
Proposition~\ref{prop:offset-matching}.

\emph{Part (iii).} Write the source-extended densities on $\Lambda$ as
\[
 \rho_i(V;z)=e^{v_i|\Lambda|}e^{X_i(V)}e^{z\cdot V+G_i(V;z)}\,\Xi_i(V;z),
 \qquad z\cdot V:=\sum_{Y\in\Lambda}z_Y\cdot V_Y,
\]
where $v_i$ is the bulk scalar, $X_i$ the source-free exponent, $G_i$ the
regular source exponent, and $\Xi_i(\cdot;z)$ the covering sum with
activities $k_{i,\lambda}(\cdot;z)$ (Definition~\ref{def:source-class}).
Lemma~\ref{lem:layer-conversion} converts the per-anchor discrepancies at
the fixed layer $j$ into discrepancies on the fixed period $\Lambda$. With
$\mathsf d_n:=u_{j,n}+|\lambda_{j,n}|+\eps_h+v^{\rm src}_{j,n}$, it gives
a constant $C_\Lambda$, depending on $\Lambda$, $j$, $L$ and $H$ but not on
$n$, such that
\begin{equation}
 \|X_2-X_1\|_\infty
 +\sup_{z\in\mathbb D(\Lambda)}\|G_2(\cdot;z)-G_1(\cdot;z)\|_\infty
 +\sup_{z\in\mathbb D(\Lambda)}\sup_x\sum_{\lambda\ni x}
   \|k_{2,\lambda}(\cdot;z)-k_{1,\lambda}(\cdot;z)\|_\infty
 \le C_\Lambda\mathsf d_n,
 \label{traj:eq-conversion}
\end{equation}
together with $\|X_i\|_\infty+\sup_z\|G_i(\cdot;z)\|_\infty\le C_\Lambda$
and $\sup_z\sup_x\sum_{\lambda\ni x}\|k_{i,\lambda}(\cdot;z)\|_\infty\le2w_j$.
Here $\lambda\ni x$ means that the complete support of the label $\lambda$
contains $x$. The free history enters only through the kinetic rows, whose
difference at a fixed layer is $O(\eps_h)$ (\Rcite{Lemma~4.1},
\Ccite{Prop.~4.3}). By Proposition~\ref{prop:offset-matching}, part~(i)
and Step~1 of the proof of Proposition~\ref{prop:offset-matching},
$\mathsf d_n\to0$.

\emph{Covering sums.} Let $k_\lambda$ be activities with
$\sup_x\sum_{\lambda\ni x}|k_\lambda|\le w$. Every label has a nonempty
support in $\Lambda$, so $\sum_\lambda|k_\lambda|\le|\Lambda|w$, and
bounding the covering sum by the sum over all finite sets of labels gives
$|\Xi|\le\prod_\lambda(1+|k_\lambda|)\le e^{|\Lambda|w}$. For two families
of activities, order the labels of each collection $\Gamma$ and
telescope:
\[
 \prod_{\lambda\in\Gamma}k_{2,\lambda}-\prod_{\lambda\in\Gamma}k_{1,\lambda}
 =\sum_{\lambda_0\in\Gamma}(k_{2,\lambda_0}-k_{1,\lambda_0})
  \prod_{\lambda<\lambda_0}k_{1,\lambda}\prod_{\lambda>\lambda_0}k_{2,\lambda}.
\]
Summing over all $\Gamma$ gives
$|\Xi_2-\Xi_1|\le|\Lambda|\,\hat w\,e^{|\Lambda|(w_1+w_2)}$, where
$\hat w:=\sup_x\sum_{\lambda\ni x}|k_{2,\lambda}-k_{1,\lambda}|$ and
$w_1,w_2$ are the bounds for the two families.

\emph{Numerators.} Put
$N_i(z):=\int e^{X_i}e^{z\cdot V+G_i}\,\Xi_i(\cdot;z)\,\dd\omega^{\otimes\Lambda}$.
For $z\in\mathbb D(\Lambda)$ and $|V_Y|=1$ we have
$|z_Y\cdot V_Y|\le\sum_a|V^a_Y|\le2$ by the Cauchy--Schwarz inequality,
so $|z\cdot V|\le2|\Lambda|$. Using
$|e^\zeta-e^{\zeta'}|\le|\zeta-\zeta'|e^{\max(|\zeta|,|\zeta'|)}$ for
complex $\zeta,\zeta'$, \eqref{traj:eq-conversion} and the
covering bounds, we get $|N_2(z)-N_1(z)|\le C'_\Lambda\mathsf d_n$ and
$|N_i(z)|\le C'_\Lambda$ uniformly on $\mathbb D(\Lambda)$.

\emph{Denominators.} The source-free density $e^{v_i|\Lambda|}e^{X_i}\Xi_i(\cdot;0)$
is the exact layer-$j$ density of the block spins. It is a nonnegative
function, being obtained from the positive microscopic density by
integration against the positive observation kernels
(\Rcite{eq.~(5.2)}). Let $G_\Lambda$ be the set of configurations with
$|V_Y-V_{Y'}|\le t_j$ for all bonds of $\Lambda$. On $G_\Lambda$ there are
no bad bonds, so $\Xi_i(\cdot;0)=1$ by \eqref{eq:mandatory-cover}. Hence
\[
 N_i(0)\ge\int_{G_\Lambda}e^{X_i}\,\dd\omega^{\otimes\Lambda}
 \ge e^{-C_\Lambda}\,\omega^{\otimes\Lambda}(G_\Lambda)=:c_\Lambda>0;
\]
$G_\Lambda$ contains the set where all $V_Y$ lie in one fixed spherical
cap of chordal radius $t_j/2$, which has positive measure.

\emph{Conclusion.} The bulk scalars cancel in \eqref{traj:eq-generating},
so $\cG_{i,j,n}=N_i(z)/N_i(0)$ and
\[
 |\cG_{2,j,n}(z)-\cG_{1,j,n}(z)|
 \le\frac{|N_2(z)-N_1(z)|}{N_2(0)}
   +\frac{|N_1(z)|\,|N_1(0)-N_2(0)|}{N_1(0)N_2(0)}
 \le\Bigl(\frac{C'_\Lambda}{c_\Lambda}+\frac{(C'_\Lambda)^2}{c_\Lambda^2}\Bigr)\mathsf d_n
\]
on $\mathbb D(\Lambda)$. This tends to zero. Cauchy's estimate on
$\mathbb D(\Lambda)$ bounds each Taylor coefficient of the difference by
its supremum on $\mathbb D(\Lambda)$.
\end{proof}

\subsection{Normalization products}\label{traj:subsec:products}

The field normalization of a run is the product of its inverse source
coefficients. At a fixed type $P$, depth $N$ and bare offset $s$ we
abbreviate the scalars and products defined after
Proposition~\ref{prop:inclined-canonical} as
\begin{equation}
 c^P_{j,N}:=c_{P,N,s,j},\qquad c_{j,N}:=c^r_{j,N},\qquad
 B^P_N:=B_{P,N,s}=\prod_{j=1}^N\bigl(c^P_{j,N}\bigr)^{-1},\qquad
 B_N:=B^r_N .
 \label{traj:eq-products}
\end{equation}
We compare the products of an ordinary and an inclined run with the same
bare coupling. Part~(ii) of the next proposition is the
$O(4)$ version of \Ccite{Prop.~9.3}; the only new ingredient is that the
fine forcing \eqref{rg:eq:fine-shape} comes from
Lemma~\ref{lem:fine-forcing}.
Part~(i) is the mirror equality that C3 states before \Ccite{Prop.~9.3}.

\begin{proposition}[Comparison of normalization products]\label{prop:source-products}
Let $\bar s\ge0$ and $H\ge H_*(L,\bar s)$. For every depth $N\ge1$ and
every $s\in[-\bar s,\bar s]$, consider the three runs of depth $N$ and
types $r,+,-$ with the same bare coupling $\beta=\vartheta_N+s$.
\begin{enumerate}[label=(\roman*)]
\item The two inclined runs have the same couplings and source
  coefficients: $b^+_j=b^-_j$ for $0\le j\le N$, and
  $c^+_{j,N}=c^-_{j,N}$ for $1\le j\le N$. In particular
  $B^+_N=B^-_N=:B^*_N$, and we write $c^*_{j,N}:=c^\pm_{j,N}$.
\item There is $C_{L,H,\bar s}<\infty$, independent of $N$ and $s$, such
  that
  \begin{equation}
   C_{L,H,\bar s}^{-1}\le\frac{B^*_N}{B_N}\le C_{L,H,\bar s}.
   \label{traj:eq-product-ratio}
  \end{equation}
\end{enumerate}
\end{proposition}

\begin{proof}
\emph{Part (i).} This is~\eqref{eq:mirror}, with~\eqref{src:eq:mirror-c}
for the source scalars. The affine reflection $R_c$ of
Proposition~\ref{prop:inclined-canonical}\,(iii) fixes the cell center $c$
and maps the inclined cells of type $+$ onto those of type $-$, so it maps
the type-$+$ run at $\beta$ to the type-$-$ run at $\beta$
(Propositions~\ref{prop:inclined-canonical}\,(iii)
and~\ref{src:prop:mirror}). At the later ordinary steps the coarse
reflection $Y\mapsto SY$, $S=\operatorname{diag}(1,-1)$, preserves the
ordinary blocking up to an integer translation. This translation restores
the coordinate convention and leaves bulk scalars unchanged, because all block phases are summed. Hence
$b^+_j=b^-_j$ and $c^+_{j,N}=c^-_{j,N}$.

\emph{Part (ii).} By part~(i) it suffices to compare the ordinary run with
the type-$+$ run. Put $\bar\varrho_0:=\max\{\varrho_{\rm sh},\varrho_{\rm src},L^{-1}\}$
and fix $\bar\varrho$ with $\bar\varrho_0<\bar\varrho<1$. The proof has
four steps.

\emph{Step 1: setting.} Compare the two runs at each layer $j\le N-1$.
All steps below layer $N-1$ are common ordinary steps, and at layer $j$
the two histories have exactly their $m:=N-1-j$ most recent ordinary
steps in common, so $\eps_h=L^{-m}$. By Lemma~\ref{lem:admission},
$|\lambda_j|\le2\bar y$. By the caps, $u_j\le C_L$ and
$v^{\rm src}_j\le C_L$, in particular at layer $N-1$. We use the
convolution bound
\begin{equation}
 \sum_{i=0}^{m-1}x^iy^{m-1-i}
 \le\bar\varrho^{m-1}\sum_{i\ge0}(\bar\varrho_0/\bar\varrho)^i
 =C_L\bar\varrho^m
 \qquad(0\le x\le\bar\varrho_0,\ 0\le y\le\bar\varrho),
 \label{traj:eq-convolution}
\end{equation}
and the monotonicity in $j$ of $e_j$ and of $(\log H_j)^{2D}/H_j$.

\emph{Step 2: shape, sources and coefficients.} Iterate
\eqref{rg:eq:fine-shape}, whose history forcing is at most
$C_LH_j^D\eps_h$ because $C\le D$, from layer $N-1$ down to layer $j$.
The initial term is $\varrho_{\rm sh}^mu_{N-1}\le C_L\bar\varrho^m$. By
\eqref{traj:eq-convolution} the history forcing contributes at most
$C_LH_N^D\bar\varrho^m$, and the coupling forcing contributes at most
$2\bar yC_Le_j/(1-\varrho_{\rm sh})$. Together with the cap, and since
$\min\{a,b+c\}\le\min\{a,b\}+c$ for $c\ge0$,
\begin{equation}
 u_j\le\min\bigl\{C_L,\,C_LH_N^D\bar\varrho^m\bigr\}+C_{L,\bar s}e_j
 \qquad(0\le j\le N-1).
 \label{traj:eq-shape-bound}
\end{equation}
Now iterate \eqref{src:eq:source-comparison} in the same way, insert
\eqref{traj:eq-shape-bound}, $\eps_h=L^{-m}$ and $|\lambda_j|\le2\bar y$,
and use $(\log H_i)^D\le(\log H_N)^D\le H_N^D$ for $i\le N$ together with
\eqref{traj:eq-convolution}:
\[
 v^{\rm src}_j\le\min\bigl\{C_L,\,C_LH_N^{2D}\bar\varrho^m\bigr\}
   +C_{L,\bar s}\frac{(\log H_j)^{2D}}{H_j}.
\]
Insert both bounds in \eqref{src:eq:scalar-comparison}. Since
$(\log H_j)^D\min\{C_L,X\}\le\min\{C_L(\log H_N)^D,(\log H_N)^DX\}$ and
$(\log H_j)^DL^{-m}\le\min\{(\log H_N)^D,H_N^D\bar\varrho^m\}$, we obtain,
for $1\le j\le N-1$,
\begin{equation}
 |c^+_{j,N}-c_{j,N}|\le C_{L,\bar s}R_j\Bigl[
   \min\bigl\{(\log H_N)^D,\,H_N^{2D}\bar\varrho^{\,N-1-j}\bigr\}
   +\frac{(\log H_j)^{2D}}{H_j}\Bigr].
 \label{traj:eq-c-bound}
\end{equation}

\emph{Step 3: summation.} The second term in \eqref{traj:eq-c-bound} is
summable uniformly in $N$:
\[
 \sum_{j\ge1}R_j\frac{(\log H_j)^{2D}}{H_j}
 =\sum_{j\ge1}\frac{(\log H_j)^{2D}}{H_j^{11/10}}\le C_{L,H}.
\]
For the first term put
$J_N:=\lceil(2D/|\log\bar\varrho|)\log H_N\rceil$, so that
$H_N^{2D}\bar\varrho^{J_N}\le1$. Consider first the layers with
$m=N-1-j<J_N$. For them $H_j\ge H_N-\gamma(J_N+1)\ge H_N/2$ as soon as
$H_N\ge2\gamma(J_N+1)$; this holds for all $N\ge N_1$, where $N_1$
depends only on $L$, $D$ and $H$. For $N\ge N_1$ their contribution is at
most $J_N(H_N/2)^{-1/10}(\log H_N)^D\le C_L$, because
$(\log x)^{D+1}x^{-1/10}$ is bounded on $[e,\infty)$. For the layers with
$m\ge J_N$ use $R_j\le1$ and the geometric bound
$\sum_{m\ge J_N}H_N^{2D}\bar\varrho^m\le(1-\bar\varrho)^{-1}$. The first
step, $j=N$, is controlled by \eqref{src:eq:c-bounds}:
$|c^+_{N,N}-c_{N,N}|\le2C_L$. Hence
\[
 \sum_{j=1}^N|c^+_{j,N}-c_{j,N}|\le C_{L,H,\bar s}\qquad(N\ge N_1).
\]
For $N<N_1$ the same bound holds with $C_{L,H,\bar s}\ge2C_LN_1$, by
\eqref{src:eq:c-bounds}.

\emph{Step 4: logarithms.} By \eqref{src:eq:c-bounds}, all coefficients lie
in $[1/2,3/2]$ once $C_LH^{-1/10}\le1/2$, and on this interval
$|\log a-\log b|\le2|a-b|$. Hence
\[
 \Bigl|\log\frac{B^*_N}{B_N}\Bigr|
 \le\sum_{j=1}^N\bigl|\log c_{j,N}-\log c^+_{j,N}\bigr|
 \le2C_{L,H,\bar s},
\]
and exponentiating gives \eqref{traj:eq-product-ratio}.
\end{proof}

\section{Volume comparison}\label{sec:volume}

This section fixes a box of physical side $\Mref$, independent of the
cutoff and of the bare offset, in which the excited part of the
transfer operator is small. We draw from it the two consequences used
in the rest of the paper. Torus expectations of bounded local
observables are uniformly close to plane expectations, also on the
tilted tori of the inclined embeddings. Covariances of bounded
observables in separated slabs decay at the physical rate
$(\log2)/\Mref$, uniformly in the cutoff. The main result is
Theorem~\ref{thm:volume}.

The section is the $O(4)$ version of \Ccite{\S8 and \S\S13.2--13.5}.
Its transfer-operator part (Section~\ref{vol:transfer}) is R's
argument \Rcite{Lemma~2.1, Prop.~2.2}, in the rectangular form of
\Ccite{Lemma~8.2, Prop.~8.3}; these proofs do not depend on the
dimension of the spin sphere. Two inputs differ from C3.
\begin{enumerate}[label=\textup{(\alph*)}]
\item The preliminary estimate is \Rcite{Thm.~3.1}
(Theorem~\ref{thm:R-prelim}). It contains a doubling test for square
tori only. Lemma~\ref{lem:rect-preliminary} deduces the rectangular
test from R's mixing bound.
\item The reference box is chosen by R's mechanism, \Rcite{Prop.~9.1}
and the proof of \Rcite{Thm.~9.2} (see also \Rcite{\S1.2.4}), inside
C3's offset framework \Ccite{Lemma~13.4, Prop.~13.5}. Because R's
preliminary length is sharp, $L^{-K}\Xipre(\beta_K)=e^{o(K)}$ at depth
$K$. An endpoint comparison with any exponential rate $e^{-d_HK}$
therefore leaves room for a box of $e^{\eps K}$ terminal blocks,
$0<2\eps<d_H$. In C3 the corresponding ratio grows exponentially in
$K$, which is why C3 needs a contraction close to $L^{-2}$, while R's
contraction $C/L$ suffices here.
\end{enumerate}
The extension of R's renormalization-group estimates to the
rectangular and tilted periods used below is
Proposition~\ref{prop:rectangles}. All estimates of this section
concern bounded observables. Moments of the normalized field are
controlled in Section~\ref{sec:hierarchy}.

\paragraph{Conventions.}
Points of $\Z^2$ are written $x=(x^0,x^1)$, with time coordinate $x^0$
and space coordinate $x^1$, as in Section~\ref{subsec:model}; we put
$\mathbf e_0=(1,0)$ and $\mathbf e_1=(0,1)$. For integers $n,w\ge3$ and
$z\in\Z$ let
\[
 \Lambda^{(z)}_{n,w}=\Z^2/\Gamma^{(z)}_{n,w},\qquad
 \Gamma^{(z)}_{n,w}=\Z(n,z)+\Z(0,w).
\]
This is the torus with time period $n$ and spatial period $w$ whose
time direction closes with the spatial shift $z$. The rectangular
torus is $\Lambda_{n,w}=\Lambda^{(0)}_{n,w}$. The Gibbs law at
coupling $\beta\ge0$ is
\[
 \mu^{(z)}_{\beta;n,w}(\dd q)
 =\frac{1}{Z^{(z)}_\beta(n,w)}
  \exp\Bigl(\beta\sum_{\{x,y\}}q_x\cdot q_y\Bigr)
  \prod_{x}\omega(\dd q_x),
\]
where the sum runs over nearest-neighbor bonds, each counted once, as
in \eqref{eq:lattice-model}. For $z=0$ we write $\mu_{\beta;n,w}$ and
$Z_\beta(n,w)$. Since $\omega$ is a probability measure,
$Z_0(n,w)=1$. The plane law $\mu_\beta$ is the periodic plane state of
Theorem~\ref{thm:R-prelim}, the unique local limit of
$\mu_{\beta;n,n}$ as $n\to\infty$. It is invariant under translations
and under the exchange of the two coordinates, because the square
tori are.

A \emph{local observable} is a bounded measurable complex function
$F$ of finitely many spins. A \emph{box of time extent $r$ and spatial
extent $r'$} is a translate of $\{0,\ldots,r\}\times\{0,\ldots,r'\}$.
An observable on $\Lambda^{(z)}_{n,w}$ \emph{has a lift} in such a box
$B$ if its support is the bijective image of a subset of $B$ under the
quotient map $\Z^2\to\Lambda^{(z)}_{n,w}$. We then identify it with an
observable on $\Z^2$, and, when $r<n$ and $r'<w$, with an observable
on $\Lambda_{n,w}$. A \emph{time slab} is a set
$\{x:t\le x^0\le t+r\}$; two time slabs
$\{t\le x^0\le t+r\}$ and $\{t'\le x^0\le t'+r'\}$ with
$t'\ge t+r$ are \emph{separated by $\ell=t'-t-r$ steps}. Space slabs
are defined in the same way with $x^1$. Covariances are bilinear,
$\Cov_\mu(F,G)=\mu(FG)-\mu(F)\mu(G)$, also for complex $F,G$; complex
conjugates are written explicitly.

\subsection{Rectangular tori and the preliminary test}
\label{vol:rectangles}

The \emph{rectangle defect} is
\begin{equation}
 \mathcal D_\beta(n,w)=4\log Z_\beta(n,w)-\log Z_\beta(2n,2w),
 \label{eq:rectangle-defect}
\end{equation}
denoted $\Delta_\beta(n,w)$ in R and C3. Its coefficients cancel every
contribution to $\log Z_\beta(n,w)$ proportional to the area $nw$.
This is why the bulk scalars extracted by the renormalization group do
not enter $\mathcal D_\beta$ (Step~3 of the proof of
Theorem~\ref{thm:volume}).

Theorem~\ref{thm:R-prelim} bounds the square defect
$\mathcal D_\beta(n,n)$ \Rcite{eq.~(3.3)}; we need rectangles. R's
mixing bound \Rcite{eq.~(3.2)} concerns local \emph{Lipschitz}
observables. For $F$ supported on a finite set $A$ it uses
$L_F=\norm F_\infty+\max_{x\in A}\operatorname{Lip}_x(F)$, where
$\operatorname{Lip}_x$ is the Lipschitz constant in the spin $q_x$ for
the round metric of $S^3$, all other spins being fixed. The bound holds
on every rectangular torus whose sides are at least $C\Xipre(\beta)$,
for every choice of bond couplings $0\le\beta_e\le\beta$. A bond energy
$q_x\cdot q_y$ has supremum norm $1$ and Lipschitz constant at most $1$
in each of its two spins, so $L_{q_x\cdot q_y}\le2$. This is all that
the rectangular test needs from R's mixing bound.

\begin{lemma}[Rectangular consequences of preliminary mixing]
\label{lem:rect-preliminary}
Let $C,c$ be the constants of Theorem~\ref{thm:R-prelim}, and let
$\beta\ge0$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item For every local observable $F$ on $\Z^2$,
$\mu_{\beta;n,w}(F)\to\mu_\beta(F)$ as $\min(n,w)\to\infty$.
\item For all integers $n,w\ge\max(C\Xipre(\beta),16)$,
\begin{equation}
 \mathcal D_\beta(n,w)\le
 256\,C\,(5+\beta+n+w)^{25}
 \exp\Bigl\{-\frac{c\min(n,w)}{4\Xipre(\beta)}\Bigr\}.
 \label{vol:rect-test}
\end{equation}
\end{enumerate}
\end{lemma}

The lemma is a new deduction from \Rcite{Thm.~3.1}. R's proofs of the
square statements \Rcite{\S\S3.12.1, 3.12.3} use the same cut argument.
The only change is that bonds in the time and space directions are
compared separately, since a rectangle has no quarter-turn symmetry.
Nonnegativity of $\mathcal D_\beta(n,w)$ is Lemma~\ref{lem:trace}\,(i).

\begin{proof}
We first prove a cut estimate. For an integer $r\ge1$ let
$Q_r=\{-r,\ldots,r\}^2$, and let $\partial Q_r$ be the set of bonds
with exactly one endpoint in $Q_r$; it has $4(2r+1)$ elements. Let
$\Lambda$ be a rectangular torus with sides at least
$\max(C\Xipre(\beta),2r+2)$, so that $Q_r$ embeds in $\Lambda$, and let
all bonds of $\Lambda$ carry the same coupling $\beta'\in[0,\beta]$.
For $\tau\in[0,1]$ let $\mu^\tau$ be the Gibbs law on $\Lambda$ in
which the bonds of $\partial Q_r$ carry the coupling $\tau\beta'$.
Then $\mu^1=\mu_{\beta';\Lambda}$. Under $\mu^0$ the spins in $Q_r$ are
independent of the others and have the free-boundary law
$\mu^{\rm free}_{\beta';Q_r}$ of the box, which does not depend on
$\Lambda$. Let $G$ be a real local Lipschitz observable supported on a set
$A\subset Q_r$, and suppose every bond of $\partial Q_r$ is at distance
at least $d_0\ge1$ from $A$. Then
\[
 \frac{\dd}{\dd\tau}\mu^\tau(G)
 =\beta'\sum_{\{x,y\}\in\partial Q_r}
       \Cov_{\mu^\tau}(G,q_x\cdot q_y).
\]
All couplings of $\mu^\tau$ lie in $[0,\beta]$, so \Rcite{eq.~(3.2)}
applies with parameter $\beta$. The distance between $A$ and a bond of
$\partial Q_r$ lies between $d_0$ and $2r$. Integrating over
$\tau$ gives
\begin{equation}
 \bigl|\mu_{\beta';\Lambda}(G)-\mu^{\rm free}_{\beta';Q_r}(G)\bigr|
 \le 8C(2r+1)\beta\,(3+\beta+|A|+2r)^{20}L_G\,
     e^{-cd_0/\Xipre(\beta)}.
 \label{vol:cut}
\end{equation}

(i) Let $G$ be a real local Lipschitz observable supported in
$A\subset Q_{r_A}$. For $r\ge2r_A+2$, every bond of $\partial Q_r$ is
at distance at least $r/2$ from $A$. Apply \eqref{vol:cut} with
$\beta'=\beta$ in two rectangular tori $\Lambda,\Lambda'$ whose sides
are at least $\max(C\Xipre(\beta),2r+2)$. Then
$|\mu_{\beta;\Lambda}(G)-\mu_{\beta;\Lambda'}(G)|$ is at most twice the
right side of \eqref{vol:cut} with $d_0=r/2$, which tends to zero as
$r\to\infty$. Hence $\mu_{\beta;n,w}(G)$ converges as
$\min(n,w)\to\infty$. Along square tori its limit is $\mu_\beta(G)$, by
Theorem~\ref{thm:R-prelim}. By the Stone--Weierstrass theorem,
real Lipschitz functions of finitely many spins are uniformly dense among
the real continuous ones, which proves~(i) for continuous $F$, by
linearity also for complex $F$.

Let $F$ be bounded and measurable, supported on a finite set $A$; by
linearity we may take $F$ real. At
most $4|A|$ bonds meet $A$, and each bond energy lies in
$[-\beta,\beta]$. Hence the conditional density of $(q_x)_{x\in A}$
given the other spins, relative to $\omega^{\otimes A}$, is at most
$e^{8\beta|A|}$. The marginals on $(S^3)^A$ of all laws
$\mu_{\beta;n,w}$, and of their weak limit $\mu_\beta$, therefore have
densities at most $e^{8\beta|A|}$. Given $\varepsilon>0$, Lusin's theorem
gives a continuous $F_\varepsilon$ with $\norm{F_\varepsilon}_\infty\le\norm
F_\infty$ and $\omega^{\otimes A}(F\ne F_\varepsilon)\le\varepsilon$. Then
$|\mu(F)-\mu(F_\varepsilon)|\le2\norm F_\infty e^{8\beta|A|}\varepsilon$ for each
of these laws $\mu$, and~(i) follows for $F$.

(ii) For $\beta'\in[0,\beta]$ and $i=0,1$ put
$e_i(\beta';n,w)=\mu_{\beta';n,w}(q_0\cdot q_{\mathbf e_i})$. On
$\Lambda_{n,w}$ there are $nw$ bonds in each direction, and by
translation invariance all bonds in direction $i$ have mean $e_i$.
Hence
$\frac{\dd}{\dd\beta'}\log Z_{\beta'}(n,w)=nw(e_0+e_1)$. Since
$(2n)(2w)=4nw$,
\[
 \frac{\dd}{\dd\beta'}\mathcal D_{\beta'}(n,w)
 =4nw\sum_{i=0,1}\bigl[e_i(\beta';n,w)-e_i(\beta';2n,2w)\bigr],
 \qquad \mathcal D_0(n,w)=0.
\]
Let $m=\min(n,w)\ge16$ and $r=\lfloor m/2\rfloor-1$. Then
$2r+2\le m$, so $Q_r$ embeds in both tori $\Lambda_{n,w}$ and
$\Lambda_{2n,2w}$. Every bond of $\partial Q_r$ is at distance at least
$r-1\ge m/4$ from $\{0,\mathbf e_i\}$. Apply \eqref{vol:cut} in both
tori with $G=q_0\cdot q_{\mathbf e_i}$, $|A|=2$, $L_G\le2$ and
$d_0=m/4$. The free law on $Q_r$ is the same in both, so
\[
 |e_i(\beta';n,w)-e_i(\beta';2n,2w)|
 \le32\,C\beta m\,(5+\beta+m)^{20}e^{-cm/(4\Xipre(\beta))}.
\]
Integrating the derivative over $\beta'\in[0,\beta]$ gives
$\mathcal D_\beta(n,w)\le256\,C\beta^2nwm(5+\beta+m)^{20}
e^{-cm/(4\Xipre(\beta))}$, which implies \eqref{vol:rect-test}. All
tori used have sides at least $m\ge C\Xipre(\beta)$, as
\Rcite{eq.~(3.2)} requires.
\end{proof}

\subsection{Positive transfer}\label{vol:transfer}

Fix $\beta\ge0$ and $w\ge3$. A time slice is
$s=(s_1,\ldots,s_w)\in(S^3)^w$, with indices in $\Z/w\Z$; put
$V_w(s)=\sum_is_i\cdot s_{i+1}$. On $L^2((S^3)^w,\omega^{\otimes w})$
let $\mathcal K_w$ be the integral operator with kernel
\begin{equation}
 \mathcal K_w(s,s')=\exp\Bigl\{\frac\beta2V_w(s)
       +\beta\sum_{i}s_i\cdot s'_i+\frac\beta2V_w(s')\Bigr\}.
 \label{vol:transfer-kernel}
\end{equation}

The following properties of $\mathcal K_w$ are stated in
\Rcite{\S2.1}; we include their short proofs.

\emph{Positivity.} For $u,v\in S^3$,
$e^{\beta u\cdot v}=\sum_{m\ge0}(\beta^m/m!)
\ip{u^{\otimes m}}{v^{\otimes m}}$. Expanding each factor
$e^{\beta s_i\cdot s_i'}$ writes $\mathcal K_w$ as a sum, over
multi-indices $\alpha\in\N_0^w$, of the kernels
$\varphi(s)\ip{\psi_\alpha(s)}{\psi_\alpha(s')}\varphi(s')$, where
$\varphi=e^{\beta V_w/2}$ and
$\psi_\alpha(s)=\bigotimes_i(\beta^{\alpha_i}/\alpha_i!)^{1/2}
s_i^{\otimes\alpha_i}$. Each term is a positive semidefinite operator of
finite rank, with trace
$\int\varphi^2\prod_i(\beta^{\alpha_i}/\alpha_i!)\,\dd\omega^{\otimes w}$. These
traces sum to $e^{\beta w}\int e^{\beta V_w}\dd\omega^{\otimes w}
<\infty$. Hence $\mathcal K_w$ is positive semidefinite and trace
class.

\emph{The top eigenvalue.} The kernel of $\mathcal K_w$ is continuous,
symmetric and strictly positive. Let $\nu_1(w)=\norm{\mathcal K_w}>0$
be its largest eigenvalue and $f$ a real eigenfunction for it. Then
$\ip{|f|}{\mathcal K_w|f|}\ge\ip f{\mathcal K_wf}=\nu_1(w)\norm f^2$,
with strict inequality if $f$ takes both signs on sets of positive
measure, because the kernel is strictly positive. Strict inequality
would contradict the variational characterization of $\nu_1(w)$.
Hence $f$ has a constant sign, and $f=\nu_1(w)^{-1}\mathcal K_wf$ is
continuous and of strict sign. Two orthogonal real eigenfunctions
cannot both have strict constant sign, so $\nu_1(w)$ is simple. Let
$\Omega_w>0$ be its normalized eigenfunction, and write
\[
 T_w=\mathcal K_w/\nu_1(w),\qquad
 \Pi_w=|\Omega_w\rangle\langle\Omega_w|,\qquad
 \zeta_j(w)=\Tr(T_w^j-\Pi_w)\quad(j\ge1).
\]
Then $T_w\Pi_w=\Pi_wT_w=\Pi_w$ and $T_w^j-\Pi_w=(T_w-\Pi_w)^j$ is
positive with norm $\norm{T_w-\Pi_w}^j$; here
$\norm{T_w-\Pi_w}=\nu_2(w)/\nu_1(w)<1$, where $\nu_2(w)$ is the next
eigenvalue. In terms of the eigenvalues $\nu_i(w)$,
$\zeta_j(w)=\sum_{i\ge2}(\nu_i(w)/\nu_1(w))^j$ is the excited trace.
Since $0\le T_w-\Pi_w\le1$,
\begin{equation}
 \zeta_{j+1}(w)\le\zeta_j(w),\qquad
 \zeta_{2j}(w)\le\zeta_j(w)^2,\qquad
 \norm{T_w-\Pi_w}^j\le\zeta_j(w).
 \label{vol:trace-monotone}
\end{equation}

\emph{Trace identities.} The kernel \eqref{vol:transfer-kernel} gives
each spatial bond of a slice half its weight in each of the two
transfer steps adjacent to that slice. Integrating out the slices one
at a time therefore gives
\begin{equation}
 Z_\beta(n,w)=\Tr\mathcal K_w^n=\nu_1(w)^n\bigl(1+\zeta_n(w)\bigr),
 \qquad
 Z^{(z)}_\beta(n,w)=\Tr(\mathcal K_w^nU_z),
 \label{vol:trace-identities}
\end{equation}
where $U_z$ is the unitary operator of the spatial translation by $z$
on $L^2((S^3)^w,\omega^{\otimes w})$. Exchanging the two coordinates
also gives $Z_\beta(n,w)=\Tr\mathcal K_n^w$: the space direction has
its own transfer operator $\mathcal K_n$, of the same form.

\emph{One-direction defects.} Put
\begin{equation}
 \mathcal D_1(n,w)=2\log Z_\beta(n,w)-\log Z_\beta(2n,w),\qquad
 \mathcal D_2(n,w)=2\log Z_\beta(n,w)-\log Z_\beta(n,2w),
 \label{vol:defects}
\end{equation}
denoted $p$ and $q$ in R and C3. Direct substitution gives the
rectangle identities
\begin{equation}
 \begin{split}
 \mathcal D_\beta(n,w)&=2\mathcal D_1(n,w)+\mathcal D_2(2n,w)
                      =2\mathcal D_2(n,w)+\mathcal D_1(n,2w),\\
 \mathcal D_2(2n,w)&=2\mathcal D_2(n,w)-2\mathcal D_1(n,w)
                      +\mathcal D_1(n,2w).
 \end{split}
 \label{vol:rectangle-identities}
\end{equation}
The last identity is \Rcite{eq.~(2.7)} with the two directions
exchanged; all three are \Ccite{eq.~(8.7)}.

\begin{lemma}[Trace concentration and rectangular doubling]
\label{lem:trace}
Let $\beta\ge0$ and $n,w\ge3$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $\mathcal D_1(n,w)\ge0$ and $\mathcal D_2(n,w)\ge0$; hence
$\mathcal D_\beta(n,w)\ge0$.
\item $\zeta_n(w)\le e^{\mathcal D_1(n,w)}-1$. If
$\mathcal D_1(n,w)\le1/4$, then $\zeta_n(w)\le2\mathcal D_1(n,w)$ and
$\mathcal D_1(2n,w)\le4\mathcal D_1(n,w)^2$. The same statements hold
with the coordinates exchanged:
$\zeta_w(n)\le e^{\mathcal D_2(n,w)}-1$, and if
$\mathcal D_2(n,w)\le1/4$, then $\zeta_w(n)\le2\mathcal D_2(n,w)$ and
$\mathcal D_2(n,2w)\le4\mathcal D_2(n,w)^2$.
\item If $\mathcal D_\beta(n,w)\le2^{-10}$, then
$\mathcal D_\beta(2^kn,2^kw)\le2^{-2^k}/64$ for every $k\ge0$.
\item If $\mathcal D_\beta(n,n)\le2^{-10}$, then
$\norm{T_w-\Pi_w}\le e^{-(\log2)/n}$ for every $w=2^kn$, $k\ge0$.
\end{enumerate}
\end{lemma}

This is \Ccite{Lemma~8.2, Prop.~8.3} for $S^3$ spins. For squares it is
\Rcite{Lemma~2.1, Prop.~2.2}. The proofs use only the positivity just
established, and hold for arbitrary periods $n$ and $w$.

\begin{proof}
(i)--(ii). By \eqref{vol:trace-identities}, in which $\nu_1(w)$
cancels,
$e^{-\mathcal D_1(n,w)}=(1+\zeta_{2n}(w))/(1+\zeta_n(w))^2$. Since
$\zeta_{2n}\le\zeta_n$ by \eqref{vol:trace-monotone},
$e^{-\mathcal D_1(n,w)}\le(1+\zeta_n(w))^{-1}\le1$. This proves
$\mathcal D_1(n,w)\ge0$ and $\zeta_n(w)\le e^{\mathcal D_1(n,w)}-1$.
If $\mathcal D_1=\mathcal D_1(n,w)\le1/4$, then
$\zeta_n\le\mathcal D_1e^{\mathcal D_1}\le2\mathcal D_1$, and, again
by \eqref{vol:trace-identities} and \eqref{vol:trace-monotone},
\[
 \mathcal D_1(2n,w)=2\log(1+\zeta_{2n})-\log(1+\zeta_{4n})
 \le2\zeta_{2n}\le2\zeta_n^2\le2\mathcal D_1^2e^{2\mathcal D_1}
 \le4\mathcal D_1^2.
\]
Since $Z_\beta(n,w)=\Tr\mathcal K_n^w$, the defect $\mathcal D_2(n,w)$
is the defect $\mathcal D_1$ of the operator $\mathcal K_n$ at power
$w$, and the same argument applies. The rectangle identities and the
nonnegativity of $\mathcal D_1,\mathcal D_2$ give
$\mathcal D_\beta\ge0$.

(iii) Write $\mathcal D=\mathcal D_\beta(n,w)$. The two expressions for
$\mathcal D$ in \eqref{vol:rectangle-identities} and~(i) give
$\mathcal D_1(n,2w)\le\mathcal D$ and $\mathcal D_2(2n,w)\le\mathcal D$.
By~(ii) at circumference $2w$,
$\mathcal D_1(2n,2w)\le4\mathcal D^2$. The last identity in
\eqref{vol:rectangle-identities}, applied at $(2n,w)$, and~(i) give
\[
 \mathcal D_2(4n,w)=2\mathcal D_2(2n,w)-2\mathcal D_1(2n,w)
                    +\mathcal D_1(2n,2w)
 \le2\mathcal D+4\mathcal D^2\le3\mathcal D,
\]
and~(ii) for $\mathcal D_2$ at circumference $4n$ gives
$\mathcal D_2(4n,2w)\le36\mathcal D^2$. Hence
\[
 \mathcal D_\beta(2n,2w)=2\mathcal D_1(2n,2w)+\mathcal D_2(4n,2w)
 \le44\mathcal D^2\le64\mathcal D^2.
\]
Each use of~(ii) concerns a defect at most $3\mathcal D\le1/4$, and
$64\mathcal D^2\le\mathcal D$, so the hypothesis is preserved under
doubling. By induction,
$64\,\mathcal D_\beta(2^kn,2^kw)\le(64\mathcal D)^{2^k}\le2^{-4\cdot2^k}
\le2^{-2^k}$.

(iv) Put $n_k=2^kn$. By~(iii) and the first identity in
\eqref{vol:rectangle-identities},
$2\mathcal D_1(n_k,n_k)\le\mathcal D_\beta(n_k,n_k)\le2^{-10}$, so~(ii)
applies. With \eqref{vol:trace-monotone},
\[
 \norm{T_{n_k}-\Pi_{n_k}}^{n_k}\le\zeta_{n_k}(n_k)
 \le2\mathcal D_1(n_k,n_k)\le\mathcal D_\beta(n_k,n_k)\le2^{-2^k}.
\]
Taking the $n_k$-th root gives
$\norm{T_{n_k}-\Pi_{n_k}}\le2^{-1/n}$.
\end{proof}

\emph{Slab insertions.} Let $r\ge0$, and let $F$ be a local observable
that depends only on the spins in $r+1$ consecutive time slices
$s_0,\ldots,s_r$ of circumference $w$. Its normalized insertion
operator $A_F$ is multiplication by $F$ if $r=0$; for $r\ge1$ it has
the kernel
\[
 A_F(s_0,s_r)=\nu_1(w)^{-r}\int F(s_0,\ldots,s_r)
 \prod_{i=1}^{r}\mathcal K_w(s_{i-1},s_i)
 \prod_{i=1}^{r-1}\omega^{\otimes w}(\dd s_i).
\]
The infinite-cylinder expectation is
\begin{equation}
 \mu_{\beta;\infty,w}(F)=\ip{\Omega_w}{A_F\Omega_w}.
 \label{vol:cylinder}
\end{equation}

\begin{lemma}[Slab insertions and closing shifts]\label{lem:insertion}
Let $F$ be as above.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $\norm{A_F}\le\norm F_\infty$.
\item Let $n\ge\max(2r,4)$ be even and $z\in\Z$, and regard $F$ as an
observable on $\Lambda^{(z)}_{n,w}$ supported in $r+1$ consecutive
time slices. Then
\[
 |\mu_{\beta;n,w}(F)-\mu_{\beta;\infty,w}(F)|
 \le2\norm F_\infty\zeta_{n/2}(w),
\]
and, if $\zeta_{n/2}(w)\le1/2$,
\[
 |\mu^{(z)}_{\beta;n,w}(F)-\mu_{\beta;\infty,w}(F)|
 \le4\norm F_\infty\zeta_{n/2}(w).
\]
\item Let $G$ be a second such observable, depending on the slices
$s_{r+\ell},\ldots,s_{r+\ell+r_G}$ for some $\ell,r_G\ge0$. Then
\[
 \Cov_{\mu_{\beta;\infty,w}}(F,G)
 =\ip{\Omega_w}{A_F(T_w^\ell-\Pi_w)A_G\Omega_w},
\]
and hence
$|\Cov_{\mu_{\beta;\infty,w}}(F,G)|
\le\norm F_\infty\norm G_\infty\norm{T_w-\Pi_w}^\ell$.
\end{enumerate}
The same statements hold with the two coordinates exchanged, for the
transfer operator $\mathcal K_n$ in the space direction.
\end{lemma}

Parts~(i), (iii) and the unshifted case of~(ii) are in the proof of
\Rcite{Prop.~2.2}; part~(ii) is \Ccite{eq.~(8.10)}, and its shifted case
is taken from the proof of \Ccite{Prop.~13.5}. Since
$\zeta_{n/2}(w)\to0$ as $n\to\infty$, part~(ii) shows that
$\mu_{\beta;\infty,w}$ is the local limit of $\mu_{\beta;n,w}$ as
$n\to\infty$.

\begin{proof}
(i) Since $\mathcal K_w>0$ pointwise,
$|A_F(s,s')|\le\norm F_\infty T_w^r(s,s')$, where $T_w^r(s,s')$ is the
kernel of $T_w^r$. Hence $|A_Ff|\le\norm F_\infty T_w^r|f|$ pointwise
and $\norm{A_Ff}\le\norm F_\infty\norm f$, because $\norm{T_w}=1$. For
$r=0$ the bound is immediate.

(ii) By translation in time we may assume that $F$ depends on the
slices $1,\ldots,r+1$ and that the time direction closes between the
slices $n$ and $1$. Integrating out the slices as in
\eqref{vol:trace-identities} gives
\[
 \mu^{(z)}_{\beta;n,w}(F)
 =\frac{\Tr(A_FT_w^{n-r}U_z)}{\Tr(T_w^nU_z)}.
\]
The operator $U_z$ commutes with $\mathcal K_w$, by spatial
translation invariance, and maps $\Omega_w$ to a positive normalized
eigenfunction for $\nu_1(w)$. By simplicity $U_z\Omega_w=\Omega_w$,
and therefore $\Pi_wU_z=\Pi_w$. Write
$T_w^j=\Pi_w+(T_w^j-\Pi_w)$, and use $|\Tr(BX)|\le\norm B\Tr X$ for
bounded $B$ and positive trace-class $X$, together with~(i),
$n-r\ge n/2$ and \eqref{vol:trace-monotone}. This gives
\[
 \Tr(A_FT_w^{n-r}U_z)=\mu_{\beta;\infty,w}(F)+E_1,\qquad
 \Tr(T_w^nU_z)=1+E_2,
\]
with $|E_1|\le\norm F_\infty\zeta_{n/2}(w)$ and
$|E_2|\le\zeta_{n/2}(w)$. Since
$|\mu_{\beta;\infty,w}(F)|\le\norm F_\infty$,
\[
 |\mu^{(z)}_{\beta;n,w}(F)-\mu_{\beta;\infty,w}(F)|
 =\frac{|E_1-\mu_{\beta;\infty,w}(F)E_2|}{|1+E_2|}
 \le\frac{2\norm F_\infty\zeta_{n/2}(w)}{|1+E_2|}.
\]
For $z=0$, $E_2=\zeta_n(w)\ge0$ and the denominator is at least $1$.
In general it is at least $1/2$ when $\zeta_{n/2}(w)\le1/2$.

(iii) Integrating out the slices between the two slabs gives
$A_{FG}=A_FT_w^\ell A_G$, so
$\mu_{\beta;\infty,w}(FG)
=\ip{\Omega_w}{A_FT_w^\ell A_G\Omega_w}$ by~\eqref{vol:cylinder}, while
$\mu_{\beta;\infty,w}(F)\mu_{\beta;\infty,w}(G)
=\ip{\Omega_w}{A_F\Pi_wA_G\Omega_w}$ since
$\Pi_w=|\Omega_w\rangle\langle\Omega_w|$. Subtracting gives the
identity. The bound follows from~(i) and
$\norm{T_w^\ell-\Pi_w}=\norm{T_w-\Pi_w}^\ell$ for $\ell\ge1$; for
$\ell=0$ use $\norm{1-\Pi_w}=1$.
\end{proof}

\subsection{Ordinary endpoints on rectangles}\label{vol:endpoints}

We now compare the partition functions of two ordinary trajectories
with a common terminal coupling, on the rectangles needed below. The
comparison of their endpoint data is R's matched-endpoint theorem
(Theorem~\ref{thm:R-matching}, \Rcite{Thm.~7.2}). R proves it on square
terminal tori of dyadic side. Proposition~\ref{prop:rectangles}
extends it, together with the step theorem
(Theorem~\ref{thm:R-step}) and the endpoint properties of
Proposition~\ref{prop:R-endpoints}, to the rectangular periods used
here. The passage to partition functions uses the comparison against
one positive endpoint of Section~\ref{sec:comparison}, as in
\Ccite{Prop.~13.3}.

\emph{Aspects.} We use the finite aspect lists of
\Ccite{eq.~(13.5)}:
\begin{equation}
 \mathcal A=\{(1,1),(1,25)\},\qquad
 \mathcal U=\mathcal A\cup\{(u_1/2,u_2):u\in\mathcal A\}
             \cup\{(2u_1,u_2/2):u\in\mathcal A\}.
 \label{vol:aspects}
\end{equation}
Thus
$\mathcal U=\{(1,1),(1,25),(\tfrac12,1),(\tfrac12,25),(2,\tfrac12),
(2,\tfrac{25}2)\}$. The aspect $(1,25)$ covers the tilted tori of the
inclined embeddings (Lemma~\ref{lem:tilted-periods}). The auxiliary
aspects $(u_1/2,u_2)$ and $(2u_1,u_2/2)$ control a doubling of the
time period and a subsequent doubling of the space period
(Step~4 of the proof of Theorem~\ref{thm:volume}).

\emph{Terminal tori.} For $a=(a_1,a_2)\in\N^2$ write
$\Lambda_a=\Lambda_{a_1,a_2}$, $|a|=a_1a_2$ and
$L^ja=(L^ja_1,L^ja_2)$. Recall the terminal interval $I_H=[0.9H,1.1H]$
of Definition~\ref{def:admitted}. Let $W_*$ be the minimal side of
Proposition~\ref{prop:rectangles}, a power of two, and let
\[
 \mathcal P=\{mu:\ u\in\mathcal U\cup2\mathcal U,\ m\ \text{a power of
 two},\ m\ge2W_*\}.
\]
Each $a\in\mathcal P$ has sides $jm/2\ge W_*$ with
$j\in\{1,2,4,8,25,50,100\}$, and its side ratio $a_2/a_1$ lies in the set
$\mathcal R_{\rm asp}$ of~\eqref{eq:aspect-list}. Hence $\Lambda_a$ is a
listed axis period of Proposition~\ref{prop:rectangles}. Its sides are
powers of two, or $25$ times powers of two, and at least $W_*$; by the
choice~\eqref{appC:eq:minimum-period} of $W_*$ they satisfy the side and
divisibility conditions~\eqref{cmp:torus-conditions} of
Theorem~\ref{thm:native-LC}.

\begin{proposition}[Endpoint comparison on rectangles]
\label{prop:rect-endpoints}
There are constants $C_H,d_H>0$, depending only on $L$, $P_0$ and $H$,
with the following properties. Let $N\ge K\ge1$, let two admitted
ordinary trajectories (Definition~\ref{def:admitted}) of depths $N$
and $K$ have bare couplings $\beta_N$, $\beta_K$ and the same terminal
coupling $b_0\in I_H$, and let $a\in\mathcal P$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item For $r\in\{N,K\}$, the periods $L^ja$, $0\le j\le r$, are
admitted in the sense of Proposition~\ref{prop:rectangles}, and the
endpoint density of the depth-$r$ trajectory on
$\Lambda_a$ has the form $e^{v_r|a|}e^{X_r}\Xi_r$. Here $X_r$ is real,
$\Xi_r$ is the covering sum \eqref{eq:mandatory-cover}, with labels
$\lambda$, complete supports $P_\lambda$, loads $s_\lambda$ and
activities $k_{r,\lambda}$, and $v_r\in\R$ does not depend on $a$.
Consequently
\begin{equation}
 Z_{\beta_r}(L^ra)=e^{v_r|a|}\widehat Z_r(a),\qquad
 \widehat Z_r(a)=\int e^{X_r}\Xi_r\,\dd\omega^{\otimes\Lambda_a}.
 \label{vol:blocked}
\end{equation}
\item With common label lists and the exponent $A=64$ of the covering
norm~\eqref{eq:mandatory-cover},
\begin{equation}
 \norm{X_N-X_K}_\infty\le C_H|a|e^{-d_HK},\qquad
 \sup_{x\in\Lambda_a}\sum_{\lambda:\,x\in P_\lambda}
 e^{As_\lambda}\norm{k_{N,\lambda}-k_{K,\lambda}}_\infty
 \le C_He^{-d_HK}.
 \label{vol:endpoint-difference}
\end{equation}
\item If $C_H|a|e^{-d_HK}\le1/8$, then
\begin{equation}
 |\log\widehat Z_N(a)-\log\widehat Z_K(a)|\le6C_H|a|e^{-d_HK}.
 \label{vol:logZ}
\end{equation}
\end{enumerate}
\end{proposition}

This is the $O(4)$ version of \Ccite{Prop.~13.3}. In C3 the rate is
$L^{-(2-\upsilon)K}$, where $\upsilon>0$ is a small slack: C3's
contraction rate must lie below $L^{-2+\upsilon}$ (\Ccite{Lemma~13.4}).
Here any exponential rate suffices (Step~2 of the proof of
Theorem~\ref{thm:volume}).

\begin{proof}
(i)--(ii). Since $\Lambda_a$ is a listed axis period, the periods $L^ja$
are admitted (Proposition~\ref{prop:rectangles}\,(i)).
By Proposition~\ref{prop:rectangles}, R's step theorem and
matched-endpoint theorem (Theorems~\ref{thm:R-step}
and~\ref{thm:R-matching}) hold on the periods $L^ja$, $a\in\mathcal P$,
$0\le j\le r$, with R's constants; in the matched-endpoint bound the
terminal volume $|a|$ replaces R's $m^2$. This is
\eqref{vol:endpoint-difference}, with constants independent of $N$,
$K$ and $a$, and uniform in $b_0\in I_H$ because R's constants are. At
every step only a bulk scalar per site is extracted, and it does not
depend on the period; summed over all layers it gives $v_r|a|$, as in
\Rcite{eq.~(9.1)}. Every observation kernel is a probability kernel
\Rcite{eq.~(5.2)}, so integrating the endpoint density over the
terminal spins returns the microscopic partition function. This is
\eqref{vol:blocked}.

(iii) Both endpoint densities are strictly positive, and the depth-$K$
density is reflection positive at every retained seam of $\Lambda_a$
(Proposition~\ref{prop:R-endpoints}, extended to $\Lambda_a$ by
Proposition~\ref{prop:rectangles}). By~\eqref{appC:eq:minimum-period},
Theorem~\ref{thm:native-LC} applies on $\Lambda_a$ to the base
$e^{X_K}\Xi_K$ and the comparison activities $k_{N,\lambda}$; the class
bounds of Theorem~\ref{thm:R-matching} supply its activity cap. Apply
Lemma~\ref{lem:one-base-endpoint} with base $e^{X_K}\Xi_K$, second
density $e^{X_N}\Xi_N$,
\[
 \zeta=\norm{X_N-X_K}_\infty,\qquad
 \eta=\sum_\lambda\norm{k_{N,\lambda}-k_{K,\lambda}}_\infty
       e^{2s_\lambda}.
\]
By \eqref{vol:endpoint-difference}, $\zeta\le C_H|a|e^{-d_HK}$.
Since $e^{2s_\lambda}\le e^{As_\lambda}$ and every complete support
$P_\lambda$ is nonempty,
\[
 \eta\le\sum_{x\in\Lambda_a}\ \sum_{\lambda:\,x\in P_\lambda}
 e^{As_\lambda}\norm{k_{N,\lambda}-k_{K,\lambda}}_\infty
 \le C_H|a|e^{-d_HK}.
\]
If $C_H|a|e^{-d_HK}\le1/8$, then $\zeta+\eta\le1/4$ and
$e^{\zeta+\eta}-1\le e^{1/4}(\zeta+\eta)<1/2$. The lemma gives
$|\log(\widehat Z_N(a)/\widehat Z_K(a))|\le2(e^{\zeta+\eta}-1)
\le2e^{1/4}(\zeta+\eta)$, which implies \eqref{vol:logZ}.
\end{proof}

\subsection{The volume theorem}\label{vol:theorem}

Throughout, $\bar s>0$ bounds the bare offsets, and $L$, $P_0$ and $H$
are fixed as in Appendix~\ref{app:constants}, with $H$ large depending on
$\bar s$. In particular $H\ge H_*(L,\bar s_{\rm ret})$
for a retuning bound $\bar s_{\rm ret}>\bar s+2\mathcal T_{\rm abs}+2$
as in Corollary~\ref{cor:retuning}, fixed in
Appendix~\ref{app:constants}. The ordinary trajectory of depth $N$ at
bare offset $s$ starts from the bare coupling $\beta=\vartheta_N+s$, with
the reference trajectory $\vartheta_j$ of~\eqref{eq:reference-trajectory}.

\begin{theorem}[Uniform volume comparison]\label{thm:volume}
There are an integer $K_0\ge1$ and a power of two $\Mref\ge2W_*$,
depending only on $L$, $P_0$, $H$ and $\bar s$, such that the following
hold for every $N\ge K_0$ and every $\beta=\vartheta_N+s$ with
$|s|\le\bar s$. Put $n_{\rm ref}:=\Mref L^N$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item \emph{Reference test.} For every $u\in\mathcal U$,
\begin{equation}
 0\le\mathcal D_\beta(u_1n_{\rm ref},u_2n_{\rm ref})\le2^{-10}.
 \label{vol:reference-test}
\end{equation}
\item \emph{Torus and plane.} Let $u\in\mathcal A$, $k\ge0$,
$(n,w)=2^k(u_1n_{\rm ref},u_2n_{\rm ref})$ and $z\in\Z$. If a local observable $F$ on
$\Lambda^{(z)}_{n,w}$ has a lift in a box of time extent at most $n/2$
and spatial extent at most $w/2$, then
\begin{equation}
 |\mu^{(z)}_{\beta;n,w}(F)-\mu_\beta(F)|\le\norm F_\infty2^{-2^k}.
 \label{vol:torus-plane}
\end{equation}
\item \emph{Slab decay.} If local observables $F,G$ on $\Z^2$ are
supported in two time slabs, or in two space slabs, separated by
$\ell\ge0$ steps, then
\begin{equation}
 |\Cov_{\mu_\beta}(F,G)|\le\norm F_\infty\norm G_\infty
 e^{-(\log2)\ell/n_{\rm ref}}.
 \label{vol:slab}
\end{equation}
\end{enumerate}
Moreover, $\Mref$ may be taken larger than any prescribed constant and
divisible by any prescribed power of two.
\end{theorem}

At the ordinary mesh $a_N=L^{-N}$, a separation of $\ell$ steps is the
physical distance $\ell a_N$, and \eqref{vol:slab} is decay at the
physical rate $(\log2)/\Mref$, uniformly in $N$ and $s$. The theorem
applies in particular to characteristic functions
$F=\exp(i\sum_jt_j\phi(f_j))$ of finitely many smeared lattice fields
(Section~\ref{sec:hierarchy}): $\norm F_\infty=1$ for every
normalization of the field, and the bounds depend on $F$ only through
$\norm F_\infty$, so they are uniform in the number of spins on which
$F$ depends. Since $\overline F$ satisfies the hypotheses of~(iii)
whenever $F$ does, \eqref{vol:slab} also bounds
$\Cov_{\mu_\beta}(\overline F,G)$.

\begin{proof}
The proof follows \Ccite{Lemma~13.4, Prop.~13.5}, with the reference
box chosen as in \Rcite{Prop.~9.1, Thm.~9.2}. It has six steps.
Steps~1--3 choose the reference box; Steps~4--6 use only the positive
transfer of Section~\ref{vol:transfer}. The constants are chosen in the
order of Appendix~\ref{app:constants}; its item on the reference box
lists the constants $W_*$, $C_H$, $d_H$, $\eps$, $a_0$, $K_0$ and
$\Mref=m_{K_0}$ of this proof, in the order in which they are chosen.

\emph{Step 1 (rectangular preliminary test).} Let $\beta'\ge0$,
$u\in\mathcal U$ and let $m$ be an integer with $um\in\N^2$ and
$m/2\ge\max(C\Xipre(\beta'),16)$. The torus $\Lambda_{u_1m,u_2m}$ has
shorter side at least $m/2$, and its sides sum to at most $26m$.
Lemma~\ref{lem:rect-preliminary}\,(ii) therefore gives
\begin{equation}
 \mathcal D_{\beta'}(u_1m,u_2m)\le256\,C(5+\beta'+26m)^{25}
 \exp\Bigl\{-\frac{cm}{8\Xipre(\beta')}\Bigr\}.
 \label{vol:step1}
\end{equation}

\emph{Step 2 (retuning at depth $K$ and the $e^{o(K)}$ overhead).} Let
$N\ge K\ge1$ and $|s|\le\bar s$. By Lemma~\ref{lem:admission}, the
ordinary trajectory of depth $N$ with bare coupling
$\beta=\vartheta_N+s$ is admitted, and its terminal coupling $b_0$ lies
in $H+[-\bar y,\bar y]$, where $\bar y=\bar s+\mathcal T_{\rm abs}+1$ is
the bound of Lemma~\ref{lem:admission}\,(i). We take $H\ge10\bar y$, so
that $b_0\in I_H$. By the second part of Corollary~\ref{cor:retuning},
$b_0$ is also the terminal coupling of an ordinary trajectory of depth
$K$ with bare coupling $\widetilde\beta_K=\vartheta_K+\widetilde s_K$,
where $|\widetilde s_K|\le\bar s_{\rm ret}$; this trajectory is admitted
by Lemma~\ref{lem:admission} with offset bound $\bar s_{\rm ret}$. Since
$\vartheta_K=H+\gamma K+(2\pi)^{-1}\log(1+\gamma K/H)$ and
$\pi\gamma=\log L$,
\[
 \pi\widetilde\beta_K-K\log L
 =\pi H+\tfrac12\log(1+\gamma K/H)+\pi\widetilde s_K
 =O(\log(2+K)),
\]
with a constant depending only on $L$, $H$ and $\bar s$. With the formula
for $\Xipre$ in Theorem~\ref{thm:R-prelim} this gives
\begin{equation}
 L^{-K}\Xipre(\widetilde\beta_K)\le e^{\theta_K},\qquad
 \theta_K=C_2\sqrt{(1+K)\log(2+K)},
 \label{vol:overhead}
\end{equation}
where $C_2$ depends only on $L$, $H$ and $\bar s$. Measured in terminal
blocks, the length required by the preliminary estimate at depth $K$
is therefore only $e^{o(K)}$. This is where the sharpness of R's
preliminary length enters.

Fix $\eps$ with $0<2\eps<d_H$, and an integer $a_0$ with
$2^{a_0}\ge\max(2W_*,8)$. For $K\ge1$ put
\begin{equation}
 m_K=2^{a_0+\lceil\eps K/\log2\rceil},\qquad\text{so that}\qquad
 2^{a_0}e^{\eps K}\le m_K\le2^{a_0+1}e^{\eps K}.
 \label{vol:box}
\end{equation}
Then $um_K\in\mathcal P$ and $2um_K\in\mathcal P$ for every
$u\in\mathcal U$. Apply \eqref{vol:step1} with
$\beta'=\widetilde\beta_K$ and $m=m_KL^K$. Its hypothesis holds for
$K\ge K_1$, where $K_1$ depends only on $L$, $H$, $\bar s$, $\eps$ and
$a_0$: indeed $m_KL^K/2\ge2^{a_0-1}e^{\eps K}L^K$, while
$\Xipre(\widetilde\beta_K)\le L^Ke^{\theta_K}$ and $\theta_K=o(K)$.
The logarithm of the polynomial factor in \eqref{vol:step1} is at most
$C_3(1+K)$, because $\widetilde\beta_K=O(1+K)$ and
$m_KL^K\le2^{a_0+1}e^{(\eps+\log L)K}$, while
$m_KL^K/\Xipre(\widetilde\beta_K)\ge2^{a_0}e^{\eps K-\theta_K}$. Hence,
for $K\ge K_1$,
\begin{equation}
 E_{\rm pre}(K):=\sup\mathcal D_{\widetilde\beta_K}
 (u_1m_KL^K,u_2m_KL^K)
 \le\exp\bigl\{C_3(1+K)-\tfrac c8\,2^{a_0}e^{\eps K-\theta_K}\bigr\}
 \longrightarrow0
 \label{vol:depthK}
\end{equation}
as $K\to\infty$. The supremum runs over $u\in\mathcal U$, $N\ge K$,
$|s|\le\bar s$ and the retuned trajectories, and $C_3$ depends only on
$L$, $H$, $\bar s$, $\eps$ and $a_0$.

\emph{Step 3 (endpoint comparison on base and doubled rectangles).}
Let $N\ge K\ge K_1$, $|s|\le\bar s$ and $u\in\mathcal U$, and put
$a=um_K$. The depth-$N$ trajectory of Step~2 and its retuning at depth
$K$ are admitted ordinary trajectories with the common terminal
coupling $b_0\in I_H$, and $a,2a\in\mathcal P$. By \eqref{vol:blocked}
and $|2a|=4|a|$, the bulk scalars cancel in the rectangle defect:
\[
 \mathcal D_\beta(L^Na)=4\log\widehat Z_N(a)-\log\widehat Z_N(2a),
 \qquad
 \mathcal D_{\widetilde\beta_K}(L^Ka)
 =4\log\widehat Z_K(a)-\log\widehat Z_K(2a).
\]
Here $|a|\le25m_K^2$. By \eqref{vol:box},
$m_K^2e^{-d_HK}\le4^{a_0+1}e^{-(d_H-2\eps)K}\to0$, so there is
$K_2\ge K_1$ with $100\,C_Hm_K^2e^{-d_HK}\le1/8$ for $K\ge K_2$. For
such $K$, Proposition~\ref{prop:rect-endpoints}\,(iii), applied to $a$
and to $2a$, gives
\begin{equation}
 \bigl|\mathcal D_\beta(L^Na)-\mathcal D_{\widetilde\beta_K}(L^Ka)\bigr|
 \le24\,C_H|a|e^{-d_HK}+6\,C_H|2a|e^{-d_HK}
 \le E_{\rm cmp}(K):=1200\,C_Hm_K^2e^{-d_HK},
 \label{vol:transfer-test}
\end{equation}
uniformly in $N\ge K$, $|s|\le\bar s$ and $u\in\mathcal U$.

Now choose $K_0\ge K_2$ with $E_{\rm pre}(K_0)+E_{\rm cmp}(K_0)\le2^{-10}$,
and put $\Mref=m_{K_0}$. For $N\ge K_0$, Steps~2 and~3 with $K=K_0$
give $\mathcal D_\beta(u_1n_{\rm ref},u_2n_{\rm ref})\le2^{-10}$ for every
$u\in\mathcal U$, and Lemma~\ref{lem:trace}\,(i) gives nonnegativity.
This proves~(i). By construction $\Mref$ is a power of two with
$\Mref\ge2^{a_0}\ge\max(2W_*,8)$; increasing $a_0$ makes it larger
than any prescribed constant and divisible by any prescribed power of
two. The depth $K_0$ and the box $\Mref$ are fixed from now on.

\emph{Step 4 (trace concentration and doubling).} Fix $N\ge K_0$ and
$|s|\le\bar s$, and let $\beta=\vartheta_N+s$. By~(i) and
Lemma~\ref{lem:trace}\,(iii),
\begin{equation}
 \mathcal D_\beta(2^ku_1n_{\rm ref},2^ku_2n_{\rm ref})\le2^{-2^k}/64,
 \qquad u\in\mathcal U,\ k\ge0.
 \label{vol:dyadic}
\end{equation}
Let $u\in\mathcal A$, $k\ge0$ and $(n,w)=2^k(u_1n_{\rm ref},u_2n_{\rm ref})$; both
periods are even. The two expressions for $\mathcal D_\beta$ in
\eqref{vol:rectangle-identities} give
$2\mathcal D_1\le\mathcal D_\beta$ and
$2\mathcal D_2\le\mathcal D_\beta$ at every pair of periods. With
Lemma~\ref{lem:trace}\,(ii) and \eqref{vol:dyadic} at the aspects
$(u_1/2,u_2)$ and $(2u_1,u_2/2)$ of $\mathcal U$, this gives
\begin{equation}
 \begin{split}
 \zeta_{n/2}(w)&\le2\mathcal D_1(n/2,w)\le\mathcal D_\beta(n/2,w)
   \le2^{-2^k}/64,\\
 \zeta_{w/2}(2n)&\le2\mathcal D_2(2n,w/2)\le\mathcal D_\beta(2n,w/2)
   \le2^{-2^k}/64.
 \end{split}
 \label{vol:half-traces}
\end{equation}
The first line concerns transfer in time at circumference $w$ and
running length $n/2$; the second concerns transfer in space at
circumference $2n$ and running length $w/2$. Finally, for $u=(1,1)$,
Lemma~\ref{lem:trace}\,(iv) gives
\begin{equation}
 \norm{T_w-\Pi_w}\le e^{-(\log2)/n_{\rm ref}},\qquad w=2^kn_{\rm ref},\ k\ge0.
 \label{vol:width-gap}
\end{equation}

\emph{Step 5 (insertions and closing shifts).} Let $u$, $k$, $n$, $w$
be as in Step~4, let $z\in\Z$, and let $F$ be a local observable on
$\Lambda^{(z)}_{n,w}$ with a lift in a box of time extent at most $n/2$
and spatial extent at most $w/2$. Through this lift we regard $F$ also
as an observable on $\Lambda_{n,w}$, $\Lambda_{2n,w}$ and
$\Lambda_{2n,2w}$, on the time cylinder $\Z\times(\Z/w\Z)$, and on
the space cylinder $(\Z/2n\Z)\times\Z$.
Lemma~\ref{lem:insertion}\,(ii) for transfer in time at circumference
$w$, with running lengths $n$ and $2n$, compares $\mu_{\beta;n,w}(F)$
and $\mu_{\beta;2n,w}(F)$ with $\mu_{\beta;\infty,w}(F)$, with errors
$2\norm F_\infty\zeta_{n/2}(w)$ and
$2\norm F_\infty\zeta_n(w)\le2\norm F_\infty\zeta_{n/2}(w)$. The same
lemma for transfer in space at circumference $2n$, with running
lengths $w$ and $2w$, compares $\mu_{\beta;2n,w}(F)$ and
$\mu_{\beta;2n,2w}(F)$ with the corresponding cylinder expectation,
with errors at most $2\norm F_\infty\zeta_{w/2}(2n)$. By
\eqref{vol:half-traces},
\begin{equation}
 |\mu_{\beta;n,w}(F)-\mu_{\beta;2n,2w}(F)|
 \le4\norm F_\infty\bigl(\zeta_{n/2}(w)+\zeta_{w/2}(2n)\bigr)
 \le\norm F_\infty2^{-2^k}/8.
 \label{vol:doubling-step}
\end{equation}
For the closing shift, \eqref{vol:half-traces} gives
$\zeta_{n/2}(w)\le1/2$, and Lemma~\ref{lem:insertion}\,(ii) gives,
uniformly in $z$,
\begin{equation}
 |\mu^{(z)}_{\beta;n,w}(F)-\mu_{\beta;n,w}(F)|
 \le6\norm F_\infty\zeta_{n/2}(w)\le\norm F_\infty2^{-2^k}/8.
 \label{vol:shift-step}
\end{equation}

\emph{Step 6 (slab covariance and plane identification).} The box of
$F$ also satisfies the extent conditions at the periods
$(2^jn,2^jw)$, $j\ge0$, which are those of Step~5 with $k+j$ in place
of $k$. Summing \eqref{vol:doubling-step} over $j\ge0$ shows that
$\mu_{\beta;2^jn,2^jw}(F)$ converges as $j\to\infty$, and, since
$\sum_{j\ge k}2^{-2^j}\le2\cdot2^{-2^k}$,
\[
 \Bigl|\mu_{\beta;n,w}(F)-\lim_{j\to\infty}
 \mu_{\beta;2^jn,2^jw}(F)\Bigr|\le\norm F_\infty2^{-2^k}/4.
\]
Both periods tend to infinity, so the limit is $\mu_\beta(F)$ by
Lemma~\ref{lem:rect-preliminary}\,(i). Together with
\eqref{vol:shift-step} this gives
$|\mu^{(z)}_{\beta;n,w}(F)-\mu_\beta(F)|\le\frac38\norm F_\infty
2^{-2^k}$, which proves~(ii).

For~(iii), let $F$ and $G$ be supported in time slabs separated by
$\ell$ steps, and put $w_k=2^kn_{\rm ref}$. For all large $k$, after a
translation, $F$, $G$ and $FG$ are supported in boxes of time
and spatial extents at most $w_k/2$, and $F$, $G$ are observables on
the time cylinder $\Z\times(\Z/w_k\Z)$ of the form considered in
Lemma~\ref{lem:insertion}\,(iii). That lemma and \eqref{vol:width-gap}
give
\[
 |\Cov_{\mu_{\beta;\infty,w_k}}(F,G)|
 \le\norm F_\infty\norm G_\infty e^{-(\log2)\ell/n_{\rm ref}}.
\]
Let $X$ be a local observable on $\Z^2$ supported in a box of time and
spatial extents at most $w_k/2$. Lemma~\ref{lem:insertion}\,(ii) with
$n=w=w_k$ and \eqref{vol:half-traces} for $u=(1,1)$ give
$|\mu_{\beta;\infty,w_k}(X)-\mu_{\beta;w_k,w_k}(X)|
\le2\norm X_\infty2^{-2^k}/64$, and
$\mu_{\beta;w_k,w_k}(X)\to\mu_\beta(X)$ by
Lemma~\ref{lem:rect-preliminary}\,(i). Hence
$\mu_{\beta;\infty,w_k}(X)\to\mu_\beta(X)$. Applying this to
$X=FG$, $F$ and $G$ proves \eqref{vol:slab} for
time slabs. Since $\mu_\beta$ is invariant under the exchange of the
two coordinates, \eqref{vol:slab} also holds for space slabs.
\end{proof}

\subsection{Tilted periods}\label{vol:tilted}

The shifted closure in Theorem~\ref{thm:volume}\,(ii) puts the
ordinary and the inclined embeddings on the same physical tori. We
record the integer geometry, following \Ccite{Lemma~13.6} (see also
\Ccite{\S8.5}); it does not depend on the spin model. In the inclined
embedding of type $P\in\{+,-\}$, the microscopic site $x\in\Z^2$ sits
at the physical point $(L^{-N}/5)\,O_P^{-1}x$, and the first, inclined
blocking has the coarse translation lattice $5L\,O_P\Z^2$
(Section~\ref{sec:rg}, \Ccite{Lemma~4.1}). In the coordinates
$(x^0,x^1)$ of $\Z^2$,
\[
 5\,O_\pm=\begin{pmatrix}3&\mp4\\ \pm4&3\end{pmatrix}.
\]
Exchanging the roles of $O_+$ and $O_-$ only exchanges the two closing
shifts below.

\begin{lemma}[Tilted periods]\label{lem:tilted-periods}
Let $N\ge K_0$, $k\ge0$, $M_k=2^k\Mref$ and $n:=M_kL^N=2^kn_{\rm ref}$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item For $P=\pm$, the physical square torus of side $M_k$ has the
microscopic period lattice $\Gamma_P=n\cdot5\,O_P\Z^2$, and
\begin{equation}
 \begin{split}
 \Gamma_+&=\Z n(3,4)+\Z n(-4,3)=\Z(n,-7n)+\Z(0,25n),\\
 \Gamma_-&=\Z n(3,-4)+\Z n(4,3)=\Z(n,7n)+\Z(0,25n).
 \end{split}
 \label{vol:tilted-basis}
\end{equation}
Hence $\Z^2/\Gamma_\pm=\Lambda^{(\mp7n)}_{n,25n}$: the torus of aspect
$(1,25)\in\mathcal A$ at level $k$, closed with the spatial shift
$\mp7n$.
\item $\Gamma_P=M_kL^{N-1}\cdot5L\,O_P\Z^2$. In the output coordinates
of the inclined first blocking the periods are $M_kL^{N-1}\mathbf e_0$
and $M_kL^{N-1}\mathbf e_1$, and after the remaining $N-1$ ordinary
blockings the terminal torus is the square of side $M_k$, a power of
two at least $2W_*$.
\item Let $r_F>0$ and $2^k\Mref\ge10r_F$, and let $\beta=\vartheta_N+s$
with $|s|\le\bar s$. Let $F$ be a local observable whose spins sit at
physical points of a set of diameter at most $r_F$. Then
\[
 |\mu_{\beta;\Gamma_P}(F)-\mu_\beta(F)|\le\norm F_\infty2^{-2^k},
\]
where $\mu_{\beta;\Gamma_P}$ is the Gibbs law on $\Z^2/\Gamma_P$. The
same bound holds in the ordinary embedding (mesh $L^{-N}$, axes the
identity), on the square torus of side $M_k$, whose microscopic
periods are $n\mathbf e_0$ and $n\mathbf e_1$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) A vector $x\in\Z^2$ is a period of the physical torus of side
$M_k$ if and only if $(L^{-N}/5)O_P^{-1}x\in M_k\Z^2$, that is,
$x\in n\cdot5\,O_P\Z^2$. The columns of $5\,O_+$ are $(3,4)$ and
$(-4,3)$. The vectors
\[
 (n,-7n)=-n(3,4)-n(-4,3),\qquad (0,25n)=4n(3,4)+3n(-4,3)
\]
are obtained from these generators by the integer matrix
$\left(\begin{smallmatrix}-1&-1\\4&3\end{smallmatrix}\right)$ of
determinant $1$, so they generate $\Gamma_+$. Likewise
$(n,7n)=-n(3,-4)+n(4,3)$ and $(0,-25n)=4n(3,-4)-3n(4,3)$, with the
matrix $\left(\begin{smallmatrix}-1&1\\4&-3\end{smallmatrix}\right)$ of
determinant $-1$, generate $\Gamma_-$. Comparison with the definition
of $\Gamma^{(z)}_{n,w}$ gives the last assertion.

(ii) The first identity is $n\cdot5=M_kL^{N-1}\cdot5L$. In the output
coordinates of the inclined blocking, $5L\,O_P\mathbf e_i$ becomes
$\mathbf e_i$, which gives the stated periods. Each ordinary blocking
divides the periods by $L$. By Theorem~\ref{thm:volume}, $\Mref$ and
hence $M_k$ are powers of two at least $2W_*$. Admissibility of these
periods for the inclined first step and for the subsequent ordinary
steps is part of Proposition~\ref{prop:rectangles}.

(iii) The inclined embedding scales Euclidean distances by
$L^{-N}/5$. The sites read by $F$ therefore form a set of Euclidean
diameter at most $5r_FL^N$, which lies in a box of time and spatial
extents at most $5r_FL^N\le n/2$. This box is an injective lift
(Lemma~\ref{appC:lem:sheared}\,(ii)) of the support of
$F$ in $\Z^2/\Gamma_P=\Lambda^{(\mp7n)}_{n,25n}$, of time extent at
most $n/2$ and spatial extent at most $25n/2$; here
$(n,25n)=2^k(u_1n_{\rm ref},u_2n_{\rm ref})$ with $u=(1,25)$.
Theorem~\ref{thm:volume}\,(ii) with this $u$ and $z=\mp7n$ gives the
bound. In the ordinary embedding the sites read by $F$ lie in a box of
extents at most $r_FL^N\le n/2$, and Theorem~\ref{thm:volume}\,(ii) with
$u=(1,1)$ applies.
\end{proof}

In particular, the bound of Lemma~\ref{lem:tilted-periods}\,(iii)
holds for characteristic functions of finitely many smeared fields
whose test functions are supported in a fixed compact set, uniformly
in $N\ge K_0$ and $|s|\le\bar s$, in all three embeddings.
\providecommand{\mathscr}{\mathcal}

\section{The Schwinger hierarchy}\label{sec:hierarchy}

In this section we construct, for every bare offset $s$ in a fixed
interval, the continuum limit of the fields before canonical normalization, and we
prove the properties of the limit that the reconstruction of
Section~\ref{sec:os} needs. The section has five parts.
\begin{enumerate}
\item Section~\ref{hier:subsec:elementary} proves four elementary lemmas:
a zero-free radius for generating functions, a comparison of local
generating functions, positivity of component moments, and reflection
positivity of the lattice model.
\item Section~\ref{hier:subsec:inputs} defines the cutoff fields of the
three run types and lists, in Table~\ref{hier:tab:inputs}, the results of
Sections~\ref{sec:setting}--\ref{sec:volume} that replace C3's $O(3)$
inputs. It then bounds the moments of cell sums uniformly in the cutoff
(Lemma~\ref{lem:moment-majorants}).
\item In Section~\ref{hier:subsec:limit} the moments converge to a
hierarchy $F_s$ of nonnegative moment measures with factorial growth, and
runs with an inclined first step give the same hierarchy at the offset
$s+d$ (Theorem~\ref{thm:hierarchy}).
\item Section~\ref{traj:subsec:regulators} compares two regulators that
are rotated against each other by $2\thetastar$, and shows that the limit
is invariant under this rotation
(Proposition~\ref{prop:tilted-comparison}).
\item Section~\ref{hier:subsec:symmetries} deduces invariance under all
Euclidean motions and proves reflection positivity
(Corollary~\ref{cor:symmetries}).
\end{enumerate}
Section~\ref{sec:os} reconstructs the relativistic theory from $F_s$ and
proves the mass gap; Section~\ref{sec:canonical} removes the offset by
canonical normalization.

\paragraph{Relation to C3.}
Sections~\ref{sec:hierarchy} and~\ref{sec:os} are the $O(4)$ version of
\Ccite{\S\S10--11}, with the offset bookkeeping of \Ccite{\S14}.
Lemma~\ref{lem:moment-majorants} corresponds to \Ccite{Prop.~10.1} and
\Ccite{Lemma~14.3}; Theorem~\ref{thm:hierarchy} to \Ccite{Props.~10.2
and~14.4}; Proposition~\ref{prop:tilted-comparison} to the comparison of
orientations in \Ccite{Prop.~10.2}; Corollary~\ref{cor:symmetries} to
\Ccite{Prop.~10.3} and \Ccite{Lemma~11.1};
Lemmas~\ref{lem:boundary-strips} and~\ref{lem:clustering} to
\Ccite{Lemma~10.4} and \Ccite{Prop.~11.2};
Propositions~\ref{prop:reconstruction} and~\ref{prop:non-gaussian} to
\Ccite{Props.~11.3--11.5}. Three things change.
\begin{enumerate}
\item The field has four components. For $V\in S^3$ and $z\in\C^4$ with
$\max_a|z^a|\le1$ we use the componentwise bound
$|z\cdot V|\le\sum_{a=1}^4|z^a|\le4$ throughout this section; it replaces
C3's bound~$3$. (The sharper bound $|z\cdot V|\le\sum_a|V^a|\le2$, used in
Section~\ref{sec:trajectories}, would only improve the constants.)
\item The uniform measure on $S^3$ has second and fourth component moments
$1/4$ and $1/8$, so the separated fourth cumulant of
Proposition~\ref{prop:non-gaussian} is $1/8-3/16=-1/16$ instead of C3's
$-2/15$.
\item The mass gap is transferred from R's lattice full gap
(Theorem~\ref{thm:R-gap}) by Lemma~\ref{lem:gap-transfer}, which follows
\Rcite{Prop.~11.1}; C3 derives its gap from polynomial clustering instead.
\end{enumerate}
The reflection positivity of Lemma~\ref{lem:link-RP} is stated in
\Rcite{\S3.12.2}.

\subsection{Analytic and positivity lemmas}\label{hier:subsec:elementary}

The first lemma gives a polydisc, depending only on a bound for a
normalized generating function, on which its logarithm is defined.

\begin{lemma}[Zero-free radius]\label{lem:log-radius}
Let $d\ge1$ and $K\ge1$, and let $\mathcal M$ be holomorphic on the open
unit polydisc $\{z\in\C^d:\max_i|z_i|<1\}$, with $\mathcal M(0)=1$ and
$|\mathcal M|\le K$. Then
\[
 |\mathcal M(z)-1|\le e^{1/4}-1<\tfrac12
 \qquad\text{whenever}\qquad
 \max_i|z_i|\le r_{K,d}:=\frac1{8Kd}.
\]
Consequently $\mathcal M$ has no zero on this polydisc, and
$\log\mathcal M$ has a unique holomorphic branch there with
$\log\mathcal M(0)=0$. It satisfies
$|\log\mathcal M|\le2|\mathcal M-1|<1$.
\end{lemma}

\begin{proof}
Write $\mathcal M(z)=\sum_ma_mz^m$ with multi-indices $m\in\N_0^d$.
Cauchy's estimate on the polydisc of radius $\rho<1$ gives
$|a_m|\le K\rho^{-|m|}$; letting $\rho\uparrow1$, $|a_m|\le K$. Hence,
for $\max_i|z_i|\le r$,
\[
 |\mathcal M(z)-1|\le K\sum_{m\ne0}r^{|m|}=K\bigl[(1-r)^{-d}-1\bigr].
\]
For $r\le1/2$ we have $-\log(1-r)\le2r$, so $(1-r)^{-d}\le e^{2dr}$.
If $r\le r_{K,d}$, then $2dr\le1/(4K)$, and
$K(e^{1/(4K)}-1)\le e^{1/4}-1$ because $u\mapsto(e^u-1)/u$ is
increasing on $(0,\infty)$. The closed disc of radius $1/2$ about $1$
omits $0$, so the principal logarithm composed with $\mathcal M$ is the
required branch; uniqueness follows from connectedness of the polydisc.
Finally $|\log(1+w)|\le\sum_{k\ge1}|w|^k/k\le2|w|$ for $|w|\le1/2$.
\end{proof}

Applied to the cell generating functions of
Lemma~\ref{lem:moment-majorants}, Lemma~\ref{lem:log-radius} gives a
polydisc, independent of the cutoff, the offset and the torus, on which
the joint cumulants of finitely many cell sums are Taylor coefficients
of a bounded holomorphic function.

The second lemma is the abstract form of the comparison between a
cutoff generating function and the generating function of terminal
spins \Ccite{eq.~(10.5)}. Sources live on polydiscs: for a finite set
$J$ and $r>0$ we write
\begin{equation}\label{hier:eq:polydisc}
 \mathbb D_r(J)=\bigl\{z=(z_Y)_{Y\in J}\in(\C^4)^J:
 \max_{Y,a}|z^a_Y|\le r\bigr\},\qquad
 \mathbb D(J):=\mathbb D_1(J).
\end{equation}

\begin{lemma}[Local generating functions]\label{lem:local-mgf}
Let $\Lambda$ be a finite set and let
$\mu_0=Z^{-1}e^{X}\Xi_0\prod_{Y\in\Lambda}\dd\omega(V_Y)$ be a probability
measure on $(S^3)^\Lambda$, where $X$ is real, $e^X\Xi_0>0$ and
$Z=\int e^X\Xi_0\prod_Y\dd\omega(V_Y)$. Let $J\subset\Lambda$ be nonempty.
For $z\in\mathbb D(J)$ let $G(\cdot;z)$ and
$\Xi_z$ be bounded measurable complex functions on $(S^3)^\Lambda$, with
$G(\cdot;0)=0$ and $\Xi_z=\Xi_0$ at $z=0$, and suppose that for some
$a,b\ge0$
\begin{equation}\label{hier:eq:local-hyp}
 \sup|G(\cdot;z)|\le|J|a,\qquad
 \frac1Z\int e^X|\Xi_z-\Xi_0|\prod_Y\dd\omega(V_Y)\le e^{|J|b}-1 .
\end{equation}
Let
\[
 \mathcal M(z)=\frac1Z\int e^X
 \exp\Bigl(\sum_{Y\in J}z_Y\cdot V_Y+G(V;z)\Bigr)\Xi_z(V)
 \prod_{Y\in\Lambda}\dd\omega(V_Y),
 \quad
 \mathcal M_{\mu_0}(z)=\E_{\mu_0}\exp\Bigl(\sum_{Y\in J}z_Y\cdot V_Y\Bigr).
\]
Then for every $z\in\mathbb D(J)$
\begin{equation}\label{hier:eq:local-mgf}
 |\mathcal M(z)-\mathcal M_{\mu_0}(z)|\le
 e^{4|J|}\bigl(e^{|J|a}-1\bigr)+e^{(4+a)|J|}\bigl(e^{|J|b}-1\bigr),
 \qquad
 |\mathcal M(z)|\le e^{(4+a+b)|J|} .
\end{equation}
\end{lemma}

\begin{proof}
Since $|V_Y^a|\le1$, we have
$|\sum_{Y\in J}z_Y\cdot V_Y|\le\sum_{Y\in J}\sum_{a=1}^4
|z_Y^a|\le4|J|$. Write
\[
 \mathcal M(z)-\mathcal M_{\mu_0}(z)
 =\frac1Z\int e^{X}e^{\sum_Yz_Y\cdot V_Y}
 \Bigl[(e^{G}-1)\,\Xi_0+e^{G}\,(\Xi_z-\Xi_0)\Bigr]
 \prod_Y\dd\omega(V_Y).
\]
The first term is an expectation under the probability measure
$\mu_0$, and $|e^G-1|\le e^{|G|}-1\le e^{|J|a}-1$; it is at most
$e^{4|J|}(e^{|J|a}-1)$. The second term is at most
$e^{(4+a)|J|}Z^{-1}\int e^X|\Xi_z-\Xi_0|$, which \eqref{hier:eq:local-hyp}
bounds; no sign of $\Xi_z$ is used. The bound on $|\mathcal M|$ follows
in the same way from
$Z^{-1}\int e^X|\Xi_z|\le1+Z^{-1}\int e^X|\Xi_z-\Xi_0|\le e^{|J|b}$.
\end{proof}

The third lemma is the positivity that allows us to treat component
moments as measures \Ccite{Lemma~13.1}.

\begin{lemma}[Positivity of component moments]\label{lem:moment-positivity}
Let $\mathcal G$ be a finite graph with vertex set $\mathcal V$, possibly
with multiple edges, let $\beta_e\ge0$ for each edge $e$, and let $\mu$
be the probability measure on $(S^3)^{\mathcal V}$ with density
proportional to $\exp(\sum_{e=\{x,y\}}\beta_eq_x\cdot q_y)$ with respect
to $\prod_{x\in\mathcal V}\dd\omega(q_x)$. Then
\[
 \E_\mu\prod_{i=1}^nq_{x_i}^{a_i}\ge0
\]
for all $n\ge1$, all sites $x_1,\dots,x_n\in\mathcal V$, repetitions
allowed, and all components $a_1,\dots,a_n\in\{1,2,3,4\}$. The
same holds for the periodic plane state $\mu_\beta$, $\beta\ge0$.
\end{lemma}

\begin{proof}
Expand each edge factor as
\[
 e^{\beta_eq_x\cdot q_y}=\prod_{b=1}^4\sum_{m\ge0}
 \frac{\beta_e^m}{m!}\,(q_x^bq_y^b)^m .
\]
Since $|q^b|\le1$ and there are finitely many edges, the product of
these series converges absolutely and uniformly. Multiplying by
$\prod_iq^{a_i}_{x_i}$ and integrating term by term expresses the
numerator of the moment as a sum, with nonnegative coefficients, of
products over sites of integrals $\int_{S^3}\prod_b(q^b)^{k_b}\dd\omega(q)$
with $k_b\in\N_0$. The measure $\omega$ is invariant under each coordinate
reflection $q^b\mapsto-q^b$, so such an integral vanishes if some $k_b$
is odd; if all $k_b$ are even its integrand is nonnegative. Every term is
therefore nonnegative, and so is the moment after division by the
partition function. Periodic square tori are finite graphs, and $\mu_\beta$
is their local limit (Theorem~\ref{thm:R-prelim}); a product of finitely
many spin components is a bounded continuous local function, so the
inequality passes to the limit.
\end{proof}

The fourth lemma is reflection positivity. Statement~(i), at a seam
through a row of sites, is the one used to build the lattice reflection
space in Section~\ref{sec:os}; statement~(ii), at a seam through a row of
bonds, makes its transfer operator positive.

\begin{lemma}[Reflection positivity at site and link seams]\label{lem:link-RP}
Let $n\ge4$ be even, let $w\ge1$, and let $\mu$ be the measure
\eqref{eq:lattice-model} with $\beta\ge0$ on the torus
$(\Z/n\Z)\times(\Z/w\Z)$, whose first coordinate is the time. Let
\[
 \theta(x^0,x^1)=(-x^0,x^1),\qquad\theta'(x^0,x^1)=(1-x^0,x^1)
\]
be the site and the link reflection. They act on functions of the spins
by the linear pullbacks $(\mathscr RF)(q)=F\bigl((q_{\theta x})_x\bigr)$
and $(\mathscr R'F)(q)=F\bigl((q_{\theta'x})_x\bigr)$, and the
corresponding antilinear reflections are $\Theta F=\overline{\mathscr RF}$
and $\Theta'F=\overline{\mathscr R'F}$. Put
$\Lambda_+=\{0\le x^0\le n/2\}$ and $\Lambda'_+=\{1\le x^0\le n/2\}$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item If $F$ is a bounded measurable function of the spins in
$\Lambda_+$, then $\E_\mu[(\Theta F)F]\ge0$.
\item If $F$ is a bounded measurable function of the spins in
$\Lambda'_+$, then $\E_\mu[(\Theta'F)F]\ge0$.
\end{enumerate}
Both statements hold for the plane state $\mu_\beta$, with
$\Lambda_+=\{x^0\ge0\}$, $\Lambda'_+=\{x^0\ge1\}$, and bounded measurable
functions of finitely many spins.
\end{lemma}

\begin{proof}
\emph{(i)} The reflection $\theta$ fixes the rows $x^0=0$ and $x^0=n/2$
pointwise and exchanges the closed half-tori $\Lambda_+$ and
$\Lambda_-=\theta\Lambda_+$. Every bond lies in $\Lambda_+$ or in
$\Lambda_-$; the bonds lying in both are the spatial bonds of the two
fixed rows. Let $A$ be $\beta$ times the sum of $q_x\cdot q_y$ over the
bonds of $\Lambda_+$, each bond of a fixed row with weight $1/2$. The
total interaction is then $A+\mathscr RA$. Let $q_0$ denote the spins of
the fixed rows and integrate first over all other spins. The change of
variables $q_x\mapsto q_{\theta x}$ on $\Lambda_-$ preserves the product
Haar measure and turns $(\Theta F)e^{\mathscr RA}$ into the complex
conjugate of $Fe^A$. Hence
\begin{align*}
 \E_\mu[(\Theta F)F]
 &=\frac1Z\int\prod_{x:\,x^0\in\{0,n/2\}}\dd\omega(q_x)\,
 |\widehat F(q_0)|^2\ge0,\\
 \widehat F(q_0)&=\int\prod_{x\in\Lambda_+:\,x^0\notin\{0,n/2\}}
 \dd\omega(q_x)\,F(q)e^{A(q)} .
\end{align*}

\emph{(ii)} The reflection $\theta'$ fixes no site and exchanges
$\Lambda'_+$ with $\Lambda'_-=\theta'\Lambda'_+$. The bonds joining the
two halves are the time bonds $\{x,\theta'x\}$ with $x^0\in\{1,n/2\}$.
Write the interaction as $A'+\mathscr R'A'+\beta\sum q_x\cdot q_{\theta'x}$,
where $A'$ collects the bonds inside $\Lambda'_+$ and the last sum runs
over these crossing bonds. Expand
\[
 e^{\beta q_x\cdot q_{\theta'x}}
 =\sum_{m\ge0}\frac{\beta^m}{m!}\sum_{a_1,\dots,a_m=1}^4
 \prod_{k=1}^mq_x^{a_k}\,q_{\theta'x}^{a_k} .
\]
This is an absolutely convergent sum, with nonnegative coefficients, of
products $g(q_x)\,g(q_{\theta'x})$ of one real monomial evaluated at the
two ends of the bond. Insert the expansion for every crossing bond and
integrate separately over the spins of $\Lambda'_+$ and of $\Lambda'_-$.
By the same change of variables, each term is a nonnegative coefficient
times $|\int Fe^{A'}\prod g\,\dd\omega|^2$, where the product of
monomials is evaluated in $\Lambda'_+$. Summing proves~(ii).

\emph{Plane state.} By Theorem~\ref{thm:R-prelim}, $\mu_\beta$ is the
local limit of the torus measures as $n=w\to\infty$ through even values.
If $F$ is continuous and depends on finitely many spins of the
half-plane, then $(\Theta F)F$ is a bounded continuous local
function, equal to its torus counterpart once $n$ is large, so (i)
and~(ii) pass to the limit. A bounded measurable $F$ of finitely many
spins is a limit in $L^2(\mu_\beta)$ of continuous functions of the same
spins, which range over a compact metric space. The reflected functions
converge as well, since $\mu_\beta$ is invariant under $\theta$ and
$\theta'$, and the Cauchy--Schwarz inequality gives convergence of the
expectations.
\end{proof}

\subsection{Cutoff fields and the collected inputs}\label{hier:subsec:inputs}

\paragraph{Runs.}
Points of $\R^2$ are written $x=(x^0,x^1)$, with $x^0$ the Euclidean
time. A \emph{run} is specified by a type $P\in\{r,+,-\}$, a depth $N$
and a bare offset $s$. Its bare coupling is
\begin{equation}\label{hier:eq:bare}
 \beta_{N,s}=\vartheta_N+s
\end{equation}
for every type, so the three types describe the same microscopic model
\eqref{eq:lattice-model} and differ only in the blocking. An ordinary run
($P=r$) uses $N$ ordinary steps of side $L$. An inclined run ($P=\pm$)
uses one inclined first step of side $5L$ and orientation $O_\pm$,
followed by $N-1$ ordinary steps (Proposition~\ref{prop:inclined-step}).
The physical meshes and embeddings are
\begin{equation}\label{hier:eq:embeddings}
 a_{r,N}=L^{-N},\quad U_r=\one;\qquad
 a_{\pm,N}=\tfrac15L^{-N},\quad U_\pm=O_\pm^{-1}.
\end{equation}
With these choices the terminal cells of every run have physical size of
order one, and the coarse lattice after the first step of an inclined run
is $L^{-N+1}\Z^2$, in the standard axes. Let $c_{P,N,s,j}$ be the bulk
source normalization scalar of the step from layer $j$ to layer $j-1$
(Lemma~\ref{lem:source-normalization}), and put
\begin{equation}\label{hier:eq:field-normalization}
 B_{P,N,s}=\prod_{j=1}^Nc_{P,N,s,j}^{-1} .
\end{equation}
We drop subscripts when the run is clear, and we omit $P$ when $P=r$.

\paragraph{Fields and moment measures.}
For a bounded function $f:\R^2\to\C^4$ with compact support, or a
Schwartz function, set
\begin{equation}\label{hier:eq:field}
 \phi_{P,N,s}(f)=B_{P,N,s}\,a_{P,N}^2\sum_{x\in\Z^2}f(a_{P,N}U_Px)\cdot q_x,
\end{equation}
and write $\phi^a(h)=\phi(he_a)$ for a scalar test $h$ and a component
$a\in\{1,2,3,4\}$, where $e_a$ is the $a$-th basis vector of $\R^4$. For
a component array $\boldsymbol a=(a_1,\dots,a_n)\in\{1,2,3,4\}^n$ the
component moment measure is the locally finite measure on $(\R^2)^n$
\begin{equation}\label{hier:eq:moment-measure}
 S^{\boldsymbol a}_{n,P,N,s}
 =\bigl(B_{P,N,s}\,a_{P,N}^2\bigr)^n\sum_{x_1,\dots,x_n\in\Z^2}
 \E\Bigl[\prod_{i=1}^nq^{a_i}_{x_i}\Bigr]
 \delta_{(a_{P,N}U_Px_1,\dots,a_{P,N}U_Px_n)},
\end{equation}
so that $S^{\boldsymbol a}_{n,P,N,s}(h_1\otimes\dots\otimes h_n)
=\E\prod_i\phi^{a_i}_{P,N,s}(h_i)$. Unless a torus is named, the
expectation is taken in the plane state $\mu_{\beta_{N,s}}$. On a torus
the sums run over the torus lattice and the tests are periodic.

\paragraph{Cells.}
When the run is clear we abbreviate the mesh, the embedding and the
normalization of~\eqref{hier:eq:field} by $a=a_{P,N}$, $U=U_P$ and
$B=B_{P,N,s}$. For a site $Y'$ of layer $j$ let $C^{(j)}_{Y'}\subset\Z^2$
be its set of microscopic descendants, and write $C_Y=C^{(0)}_Y$ for a
terminal site $Y$. The \emph{cell sum} of $Y$ is
\begin{equation}\label{hier:eq:cell-sum}
 \mathcal X_Y=Ba^2\sum_{x\in C_Y}q_x\in\R^4 .
\end{equation}
More generally, the variable coupled to a source $z'_{Y'}$ at layer $j$
is
\begin{equation}\label{hier:eq:layer-sum}
 \mathcal X^{(j)}_{Y'}=\Bigl(\prod_{i=j+1}^Nl_i^2c_i\Bigr)^{-1}
 \sum_{x\in C^{(j)}_{Y'}}q_x,
\end{equation}
where $l_i\in\{L,5L\}$ is the side of the step from layer $i$ to layer
$i-1$. Since $\prod_{i=1}^Nl_i^2=a^{-2}$ in both geometries,
$\mathcal X^{(0)}_Y=\mathcal X_Y$. The \emph{layer-$j$ generating function} of a run on a
torus is
\begin{equation}\label{hier:eq:layer-gf}
 \mathcal G^{(j)}(z')=\E\exp\Bigl(\sum_{Y'}z'_{Y'}\cdot\mathcal X^{(j)}_{Y'}\Bigr),
 \qquad z'=(z'_{Y'})_{Y'}\in(\C^4)^{(\Z/ML^j\Z)^2},
\end{equation}
where $(\Z/ML^j\Z)^2$ is the layer-$j$ period of the torus (see below).
Put $c^{(j)}_{Y'}=L^{-j}(Y'+(\frac12,\frac12))$. For an ordinary run the
physical image $aC^{(j)}_{Y'}$ consists of the lattice points of the
square $L^{-j}(Y'+[0,1)^2)$, whose center is $c^{(j)}_{Y'}$. For an
inclined run and $0\le j\le N-1$, the set $aUC^{(j)}_{Y'}$ is a union of
first-step cells of physical diameter $\sqrt2L^{-N+1}$, whose coarse
sites lie in the same square up to a shift $O(a_{P,N})$ fixed by the
block conventions of Section~\ref{sec:rg}; hence every point of
$aUC^{(j)}_{Y'}$ lies within distance $3L^{-j}$ of $c^{(j)}_{Y'}$ once
$N\ge j+2$.

\paragraph{Tori.}
For integers $M,N\ge1$ let $\Lambda_{N,M}=(\Z/ML^N\Z)^2$, with the
ordinary blocking. For $P=\pm$ let $A_P=5LO_P$ be the matrix of the
inclined first step and $T^P_{N,M}=\Z^2/ML^{N-1}A_P\Z^2$; for instance
$T^+_{N,M}$ has the fine periods $ML^N(3,4)$ and $ML^N(-4,3)$. The inclined
first step maps $T^P_{N,M}$ onto $(\Z/ML^{N-1}\Z)^2$. Therefore
$\Lambda_{N,M}$ and $T^P_{N,M}$ have the same layer-$j$ period
$(\Z/ML^j\Z)^2$ for $0\le j\le N-1$, the same terminal period
$(\Z/M\Z)^2$, and, in the embeddings \eqref{hier:eq:embeddings}, the same
physical period lattice $M\Z^2$ (Lemma~\ref{lem:tilted-periods}). We call
these tori \emph{admitted} if $M=2^k\Mref$ for some $k\ge0$, where
$\Mref$ is the reference box of Theorem~\ref{thm:volume}.

\paragraph{Offsets.}
Let $d=\cT_\pm-\cT_r$ be the inclined offset. The two mirror transients
are equal by Proposition~\ref{prop:inclined-canonical}, and
Section~\ref{sec:canonical} shows that $d=-(\log5)/\pi$. Let $\bar s$ be
the offset bound of Appendix~\ref{app:constants}. It is fixed after $L$
and before $H$, with $\bar s>\max\{2\gamma+|d|,\cT_{\rm abs}+1\}$, where
$\cT_{\rm abs}=\max_P\sum_h|\alpha^P_h+\gamma|$ is the transient bound
of Section~\ref{sec:trajectories}. Put
\begin{equation}\label{hier:eq:offsets}
 I=(-\bar s,\bar s),\qquad I_+=\bigl[-\bar s-|d|,\,\bar s+|d|\bigr].
\end{equation}
The hierarchy is constructed for offsets in $I$. The larger interval
$I_+$ also contains the offsets $s+d$ of the ordinary runs that are
compared with inclined runs of offset $s\in I$. Each result of
Sections~\ref{sec:trajectories} and~\ref{sec:volume} used below holds
uniformly for offsets in an arbitrary fixed compact interval once $H$ is
large enough, depending on that interval; we apply them on $I_+$. In
particular, Theorem~\ref{thm:volume} and Lemma~\ref{lem:tilted-periods}
are applied with the offset bound $\bar s+|d|$ in place of $\bar s$, and
$\Mref$ and $K_0$ denote the reference box and the depth so obtained.

\paragraph{Inputs.}
Table~\ref{hier:tab:inputs} lists the results of
Sections~\ref{sec:setting}--\ref{sec:volume} that this section and
Sections~\ref{sec:os}--\ref{sec:canonical} use, in the form in which they
apply to the present runs, with the result that supplies each item and
the place where it is proved.

\begin{proposition}[Collected inputs]\label{prop:collected-inputs}
Fix $L$ and $\bar s$. If $H$ is sufficiently large, there is $N_0$ such
that items~\ref{hier:I-admission}--\ref{hier:I-plane} of
Table~\ref{hier:tab:inputs} hold for every type $P$, every depth
$N\ge N_0$ and every offset $s\in I_+$, with constants that do not depend
on $P$, $N$, $s$ or the admitted torus.
\end{proposition}

\newcounter{hierinput}
\renewcommand{\thehierinput}{\textup{(I\arabic{hierinput})}}
\newcommand{\hieritem}[1]{\refstepcounter{hierinput}\label{#1}\thehierinput}

\begin{table}[tbp]
\centering\small
\caption{Inputs of Sections~\ref{sec:hierarchy}--\ref{sec:canonical}. A
run of type $P$, depth $N$ and offset $s\in I_+$ is considered, and
$\mu_0=Z^{-1}e^X\Xi_0\prod_Y\dd\omega(V_Y)$ is its source-free terminal law
on an admitted torus.}
\label{hier:tab:inputs}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.57\textwidth}>{\raggedright\arraybackslash}p{0.24\textwidth}>{\raggedright\arraybackslash}p{0.13\textwidth}@{}}
\toprule
Item & Source & Where proved\\
\midrule
\hieritem{hier:I-admission} \emph{Admission.} The run is admitted
(Definition~\ref{def:admitted}): $b_j\in[H_j/2,2H_j]$ at every layer, and
$|b_0-H|\le\bar y$.
& Lemma~\ref{lem:admission}, with the offset bound $\bar s+|d|$
& Section~\ref{traj:subsec:admission}\\[2pt]
\hieritem{hier:I-sources} \emph{Exact sources.} The source
$\exp(\sum_xz_x\cdot q_x)$, $z_x\in\C^4$, is carried exactly through the
$N$ steps, in bulk and on every admitted torus. The step from layer $j$
to layer $j-1$ has a bulk scalar $c_j>0$ with
$|c_j-1|\le C_LH_j^{-1/10}$ and the substitution
$z_x=z'_{[x]}/(l_j^2c_j)$, where $[x]$ is the block of $x$. The source
caps $H_j^{-1/10}$ and $w_j$ are renewed at every layer.
& Theorem~\ref{thm:source-step}, Proposition~\ref{prop:inclined-step},
Lemma~\ref{lem:source-normalization}
& Section~\ref{sec:sources}, Appendices~\ref{app:inclined}
and~\ref{app:sources}\\[2pt]
\hieritem{hier:I-LC}\label{hier:eq:LC} \emph{One positive law.} If
$P=r$, then on every admitted axis torus $\mu_0$ satisfies the hypotheses
of Theorem~\ref{thm:native-LC}, including its side and divisibility
conditions. Hence the bound~\eqref{cmp:LC} holds for all complex
activities with the labels, inventories and complete supports of those
of $\Xi_0$ and with the support-hit cap of that theorem.
& Theorem~\ref{thm:native-LC}, Propositions~\ref{prop:R-endpoints}
and~\ref{prop:rectangles}(iii), Theorem~\ref{thm:volume}
& Section~\ref{sec:comparison}, \Rcite{\S8}, Appendix~\ref{app:periods}\\[2pt]
\hieritem{hier:I-matching} \emph{Matching at a fixed layer.} Let
$(P_i,N_{i,n},s_{i,n})$, $i=1,2$, be sequences of runs on admitted tori of
one size $M=2^k\Mref$, with $N_{i,n}\to\infty$, $s_{i,n}\in I_+$ and
$(s_{2,n}+\cT_{P_2})-(s_{1,n}+\cT_{P_1})\to0$. Then for every layer $j$:
\textup{(a)} $c_{P_2,N_{2,n},s_{2,n},i}-c_{P_1,N_{1,n},s_{1,n},i}\to0$ for
$1\le i\le j$; \textup{(b)} the layer-$j$ generating
functions~\eqref{hier:eq:layer-gf} of the two runs differ by $o(1)$,
uniformly on the unit polydisc $\mathbb D((\Z/ML^j\Z)^2)$.
& Corollary~\ref{cor:source-matching}(ii),(iii),
Proposition~\ref{prop:offset-matching}
& Section~\ref{traj:subsec:matching}\\[2pt]
\hieritem{hier:I-products} \emph{Normalization products.}
$C_{\rm pr}^{-1}\le B_{\pm,N,s}/B_{r,N,s}\le C_{\rm pr}$ and
$B_{+,N,s}=B_{-,N,s}$.
& Proposition~\ref{prop:source-products}
& Section~\ref{traj:subsec:products}\\[2pt]
\hieritem{hier:I-volume}\label{hier:eq:volume} \emph{Volume comparison.}
For compact $K\subset\R^2$ there is $k_0(K)$ such that for $k\ge k_0(K)$,
real $t_1,\dots,t_r$ and real bounded measurable tests $f_1,\dots,f_r$
supported in $K$, the expectations of
$e^{i\sum_\nu t_\nu\phi_{P,N,s}(f_\nu)}$ in the plane and on $\mathbb T$
differ by at most $Ce^{-c2^k}$, with constants $C,c>0$. Here
$\mathbb T=\Lambda_{N,2^k\Mref}$ if $P=r$, $\mathbb T=T^P_{N,2^k\Mref}$ if
$P=\pm$, and the tests are extended periodically.
& Theorem~\ref{thm:volume}, Lemma~\ref{lem:tilted-periods}
& Section~\ref{sec:volume}\\[2pt]
\hieritem{hier:I-alignment} \emph{Terminal alignment.} If $P=r$, then on
every admitted axis torus $\mu_0$ is $O(4)$-invariant, and
$\E_{\mu_0}|V_Y-V_{Y'}|^2\le\theta_H$ for nearest neighbors $Y,Y'$, where
$\theta_H\to0$ as $H\to\infty$, uniformly in $N$, $s$ and the torus.
& \Rcite{Lemma~10.1, eq.~(10.1)}, with \Rcite{Lemma~8.3}
& \cite{OpenAI_R}\\[2pt]
\hieritem{hier:I-plane} \emph{The plane state.} For every $\beta>0$,
$\mu_\beta$ is the unique local limit of the measures on periodic square
tori, in particular of those on $\Lambda_{N,2^k\Mref}$ as $k\to\infty$. It
is invariant under lattice translations, lattice reflections, quarter
turns and $O(4)$.
& Theorem~\ref{thm:R-prelim}
& \Rcite{Thm.~3.1}\\
\bottomrule
\end{tabular}
\end{table}

\begin{proof}
Each item is the result named in Table~\ref{hier:tab:inputs}, applied on
the offset interval $I_+$ as explained in the paragraph \emph{Offsets}. We
record what the application needs beyond the citation.

\ref{hier:I-admission} Lemma~\ref{lem:admission} covers every type $P$.
With the offset bound $\bar s+|d|$ its constant is
$\bar y=\bar s+|d|+\cT_{\rm abs}+1$, and it bounds $|b_0-H|$.

\ref{hier:I-sources} Theorem~\ref{thm:source-step} is applied at each of
the $N$ steps; it covers the ordinary steps and the inclined first step,
the latter together with Proposition~\ref{prop:inclined-step}. The
induction starts from the microscopic source, for which the additional
source lists vanish, and renews the regular source cap $H_j^{-1/10}$ and
the covering source cap $w_j$ at every layer, in bulk and on every
admitted period. Lemma~\ref{hier:lem:terminal} below states the resulting
representation at the terminal layer.

\ref{hier:I-LC} The hypotheses of Theorem~\ref{thm:native-LC} on the
base are the properties \textup{(O1)}--\textup{(O3)} of ordinary
endpoint densities listed before Lemma~\ref{lem:cheap-remainder}: the form
of the exponent, the cover and its supports, and positivity, translation
and reflection invariance and reflection positivity at the axis seams.
Finite energy and the lower bound for the normalizer are derived from
these properties in Lemma~\ref{lem:cheap-remainder}, inside the proof of
the theorem. For ordinary terminal densities whose terminal coupling lies
in the band of \ref{hier:I-admission}, \textup{(O1)}--\textup{(O3)} are
R's endpoint properties, Proposition~\ref{prop:R-endpoints}; on the
admitted axis tori, which are dyadic squares of side at least $W_*$, they
are supplied by Proposition~\ref{prop:R-endpoints} and
Proposition~\ref{prop:rectangles}(iii). The side and divisibility
conditions of Theorem~\ref{thm:native-LC} hold on admitted tori by the
choice of $\Mref$ in Theorem~\ref{thm:volume}.
Reflection positivity of a block-spin law is used only here, for ordinary
runs. For runs with an inclined first step, the matching
in~\ref{hier:I-matching} uses only the positivity of their densities, as
explained next.

\ref{hier:I-matching} Part~(a) is Corollary~\ref{cor:source-matching}(ii),
which rests on Proposition~\ref{prop:offset-matching}. Part~(b) is
Corollary~\ref{cor:source-matching}(iii) on the layer-$j$ period
$(\Z/ML^j\Z)^2$: by the exactness of the source steps, the generating
function of a run on this period used there is its layer-$j$ generating
function~\eqref{hier:eq:layer-gf}, and the supremum
there is taken over the unit polydisc, on which the source caps are
measured (Definition~\ref{def:source-class}). In the proof of that
corollary, Lemma~\ref{lem:layer-conversion} converts the per-anchor
discrepancies into supremum discrepancies of the exponents, of the
activities and of the source records on the fixed period, with a constant
depending on the fixed volume $(ML^j)^2$. The source-free normalizers on
this fixed volume are bounded below, uniformly in the depth, as in the
step `Denominators' of the proof of
Corollary~\ref{cor:source-matching}(iii). That step uses only the
positivity of the exact layer-$j$ density, so it applies to inclined runs
as well. The bulk scalars cancel from the normalized integrals.

\ref{hier:I-volume} For $P=r$ this is Theorem~\ref{thm:volume}, and for
$P=\pm$ it is Theorem~\ref{thm:volume} together with
Lemma~\ref{lem:tilted-periods}, which identifies $T^P_{N,M}$ with a
rectangle of aspect $1{:}25$ closed by a spatial shift. The observable
$e^{i\sum_\nu t_\nu\phi_{P,N,s}(f_\nu)}$ has modulus one, whatever the size of
$B_{P,N,s}$, and depends on the spins in a region of physical diameter
at most $\operatorname{diam}K$. It fits in half of each period once
$2^k\Mref\ge10\operatorname{diam}K$: for $P=\pm$ the shorter period of
the equivalent $1{:}25$ rectangle has physical length $2^k\Mref/5$
(Lemma~\ref{lem:tilted-periods}).

\ref{hier:I-alignment} The bound is \Rcite{Lemma~10.1},
\Rcite{eq.~(10.1)}, whose proof uses only the joint rarity bound
\Rcite{Lemma~8.3} for the base law, one of the endpoint properties in
Proposition~\ref{prop:R-endpoints}; on the admitted tori these
properties are supplied as in~\ref{hier:I-LC}. The invariance holds because the
microscopic law and the observation kernel \eqref{eq:observation} are
invariant under a simultaneous rotation of all fine and block spins, and
$\mu_0$ is an exact marginal of their joint law.

\ref{hier:I-plane} The symmetries are those of the torus measures.
\end{proof}

At the terminal layer, \ref{hier:I-sources} gives the following
representation of the generating functions of cell sums.

\begin{lemma}[Terminal representation]\label{hier:lem:terminal}
Assume Proposition~\ref{prop:collected-inputs}, and let $P$, $N\ge N_0$
and $s\in I_+$ be given. Let the terminal sources vanish outside a
nonempty set $J$ of terminal sites, and let $z\in\mathbb D(J)$. Then on
every admitted torus
\begin{equation}\label{hier:eq:terminal-source}
 \E\exp\Bigl(\sum_{Y\in J}z_Y\cdot\mathcal X_Y\Bigr)
 =\frac1Z\int e^{X(V)}
 \exp\Bigl(\sum_{Y\in J}z_Y\cdot V_Y+G(V;z)\Bigr)\Xi_z(V)
 \prod_Y\dd\omega(V_Y),
\end{equation}
where $X$ is real, $\Xi_z$ is a mandatory covering sum
\eqref{eq:mandatory-cover} whose activities $k_\lambda(\cdot;z)$ carry
the labels, inventories and complete supports of those of $\Xi_0$,
$e^X\Xi_0>0$, $Z=\int e^X\Xi_0\prod_Y\dd\omega(V_Y)$, and
\begin{equation}\label{hier:eq:source-caps}
 \sup_V|G(V;z)|\le|J|H^{-1/10},\qquad
 \sum_\lambda e^{2s_\lambda}\sup_V|k_\lambda(V;z)-k_\lambda(V;0)|
 \le|J|w_0 .
\end{equation}
The activity lists $(k_\lambda(\cdot;0))_\lambda$ and
$(k_\lambda(\cdot;z))_\lambda$ satisfy the support-hit cap required in
Theorem~\ref{thm:native-LC}.
\end{lemma}

\begin{proof}
Iteration of the substitution in~\ref{hier:I-sources} couples the
terminal source $z_Y$ to
\[
  \Bigl(\prod_{j=1}^N l_j^2c_j\Bigr)^{-1}
  \sum_{x\in C_Y}q_x=\mathcal X_Y ,
\]
since
$\prod_jl_j^2=a^{-2}$ and $\prod_jc_j^{-1}=B$. The bulk scalars extracted
along the way do not depend on the sources and cancel from the
normalized expectation, which gives \eqref{hier:eq:terminal-source}. For
the first bound in \eqref{hier:eq:source-caps}: every regular record of
positive source degree has a designated anchor among its source sites,
so after the sources outside $J$ are set to zero only records anchored in
$J$ survive, and the anchored sum of their coefficient norms at radius
one is at most $H^{-1/10}$ per anchor. For the second bound: an
activity that depends on $z$ has a source site of $J$ in its complete
support, and the support-hit sum of the source activities at layer $0$
is at most $w_0$ per site. Here the weight $e^{2s_\lambda}$ is
dominated by the weight $e^{As_\lambda}$ of the source norm
(Definition~\ref{def:source-class}), since $A=64$ and loads are
nonnegative: $e^{2s}\le e^{As}$ for $s\ge0$. The combined support-hit cap
of the two lists is the sum of the source-free cap and the source cap.
\end{proof}

The next lemma is the $O(4)$ version of \Ccite{Prop.~10.1} and
\Ccite{Lemma~14.3}. Unit boxes are the half-open squares $z+[0,1)^2$,
$z\in\R^2$, of Section~\ref{subsec:model}; on a torus, boxes are taken in
a periodic chart.

\begin{lemma}[Uniform moment bounds]\label{lem:moment-majorants}
Assume Proposition~\ref{prop:collected-inputs}. There is $C<\infty$,
depending only on $L$ and $H$, with the following properties for all
$N\ge N_0$ and $s\in I_+$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item\label{hier:mm-cells} \emph{Ordinary cells.} Let $J$ be a nonempty
set of terminal sites of an admitted axis torus $\Lambda$, let $\mu_0$ be
the source-free terminal law of the ordinary run on $\Lambda$, and let
$\mathcal M_J(z)=\E_\Lambda\exp(\sum_{Y\in J}z_Y\cdot\mathcal X_Y)$. For
$z\in\mathbb D(J)$,
\begin{align}
 \Bigl|\mathcal M_J(z)-\E_{\mu_0}e^{\sum_{Y\in J}z_Y\cdot V_Y}\Bigr|
 &\le\delta_H(|J|),
 \label{hier:eq:local-comparison}\\
 |\mathcal M_J(z)|&\le K_{|J|},
 \label{hier:eq:local-bound}
\end{align}
where, for integers $n\ge1$,
\begin{equation}\label{hier:eq:delta-H}
 \delta_H(n):=e^{4n}\bigl(e^{nH^{-1/10}}-1\bigr)
 +e^{(4+H^{-1/10})n}\bigl(e^{nw_0}-1\bigr),\qquad
 K_n:=e^{(4+H^{-1/10}+w_0)n} .
\end{equation}
For fixed $n$, $\delta_H(n)\to0$ as $H\to\infty$. The bound
\eqref{hier:eq:local-bound} also holds in the plane state.
\item\label{hier:mm-ordinary} \emph{Ordinary moment measures.} The
measures $S^{\boldsymbol a}_{n,N,s}$ are nonnegative, and for all unit
boxes $Q_1,\dots,Q_n$
\begin{equation}\label{hier:eq:unit-box}
 S^{\boldsymbol a}_{n,N,s}(Q_1\times\dots\times Q_n)\le C^nn! ,
\end{equation}
in the plane and on every admitted axis torus.
\item\label{hier:mm-inclined} \emph{Inclined moment measures in the plane.}
For $P=\pm$ the measures $S^{\boldsymbol a}_{n,P,N,s}$ in the plane
are nonnegative and satisfy \eqref{hier:eq:unit-box}.
\item\label{hier:mm-tilted} \emph{Tilted tori.} Let $P=\pm$, $k\ge0$ and
$M=2^k\Mref$. For every $n\ge1$ there is $N_1=N_1(k,n)$ such that for all
$N\ge N_1$ and $s\in I$ the measures $S^{\boldsymbol a}_{n,P,N,s}$ on
the tilted torus $T^P_{N,M}$ are nonnegative and satisfy
\eqref{hier:eq:unit-box}; we take $N_1(k,n)$ nondecreasing in $n$. The proof compares $T^P_{N,M}$ with the axis
torus $\Lambda_{N,M}$ and uses the following two conditions.
\begin{enumerate}[label=\textup{(T\arabic*)}]
\item\label{hier:T1} \emph{Divisibility.} The fine periods of $T^P_{N,M}$ form the
lattice $ML^{N-1}A_P\Z^2$, so the inclined first step tiles the torus and
its terminal period is $(\Z/M\Z)^2$; and $M$ satisfies the side and
divisibility conditions of Theorem~\ref{thm:native-LC}, so that
\ref{hier:I-LC} applies on $\Lambda_{N,M}$. Both hold because $M=2^k\Mref$.
\item\label{hier:T2} \emph{Admission.} The ordinary run of depth $N$ at the compensated
offset $s+d$ is admitted and its compensated offset equals that of the
inclined run, $(s+\cT_P)-(s+d+\cT_r)=0$. This holds because
$s+d\in I_+$ for $s\in I$.
\end{enumerate}
\item\label{hier:mm-exponential} \emph{Exponential moments.} Let $K$ be
compact and $F_\infty>0$. There are $\varepsilon>0$ and $C'<\infty$,
depending only on $K$, $F_\infty$, $r$, $L$ and $H$, such that for real
bounded measurable tests $f_1,\dots,f_r$ supported in $K$ with
$\norm{f_\nu}_\infty\le F_\infty$,
\[
 \E\exp\Bigl(\varepsilon\sum_{\nu=1}^r|\phi_{P,N,s}(f_\nu)|\Bigr)\le C'
\]
in the plane for every type $P$, and on every admitted axis torus for
$P=r$.
\item\label{hier:mm-cumulants} \emph{Cumulants.} In the situation of
\ref{hier:mm-cells}, and also in the plane, $\log\mathcal M_J$ is
holomorphic with $|\log\mathcal M_J|<1$ on the polydisc
$\mathbb D_{r_J}(J)$, where $r_J:=(32|J|K_{|J|})^{-1}$. In particular
every joint cumulant of order $n$ of the components of the $|J|$ cell
sums is bounded by $n!\,r_J^{-n}$.
\end{enumerate}
\end{lemma}

\begin{proof}
\ref{hier:mm-cells} By Lemma~\ref{hier:lem:terminal}, $\mathcal M_J$ has
the representation \eqref{hier:eq:terminal-source} on $\Lambda$, with the
bounds \eqref{hier:eq:source-caps}. By~\ref{hier:I-LC}, the
bound~\eqref{cmp:LC} applies to $k_{1,\lambda}=k_\lambda(\cdot;z)$;
together with the second bound in \eqref{hier:eq:source-caps} it gives
\[
 \frac1Z\int e^X|\Xi_z-\Xi_0|\prod_Y\dd\omega(V_Y)\le e^{|J|w_0}-1 .
\]
Lemma~\ref{lem:local-mgf} with $a=H^{-1/10}$ and $b=w_0$ now gives
\eqref{hier:eq:local-comparison} and \eqref{hier:eq:local-bound}. At fixed
$N$ the function $\exp(\sum_{Y\in J}z_Y\cdot\mathcal X_Y)$ is a bounded continuous
function of finitely many spins. By \ref{hier:I-plane} its plane
expectation is the limit of its expectations on $\Lambda_{N,2^k\Mref}$ as
$k\to\infty$, so \eqref{hier:eq:local-bound} holds in the plane.

\ref{hier:mm-ordinary} Positivity is Lemma~\ref{lem:moment-positivity}.
Let $Y_1,\dots,Y_n$ be terminal sites, not necessarily distinct, with set
$J$, so $|J|\le n$, and let $m$ be the multi-index of multiplicities of
the pairs $(Y_i,a_i)$. The function $\mathcal M_J$ is entire, and
$\E\prod_i\mathcal X^{a_i}_{Y_i}=m!\,c_m$, where $c_m$ is its Taylor
coefficient. Cauchy's estimate on the unit polydisc and
\eqref{hier:eq:local-bound} give $|c_m|\le K_{|J|}\le K_n$, and
$m!\le n!$. Since $H^{-1/10}+w_0\le1$,
\begin{equation}\label{hier:eq:cell-moment}
 0\le\E\prod_{i=1}^n\mathcal X^{a_i}_{Y_i}\le n!\,e^{5n}.
\end{equation}
The physical image of an ordinary terminal cell is the set of lattice
points of a square $Y+[0,1)^2$, and a unit box meets at most four of
these squares. Since $S^{\boldsymbol a}_{n,N,s}$ is nonnegative, its
mass on $Q_1\times\dots\times Q_n$ is at most the sum of its masses on the
products $aC_{Y_1}\times\dots\times aC_{Y_n}$ of the cells meeting the
boxes, and these masses are the cell moments
$\E\prod_i\mathcal X^{a_i}_{Y_i}$. Hence \eqref{hier:eq:unit-box} holds with
$C=4e^5$ on admitted axis tori and, by \ref{hier:I-plane}, in the plane.

\ref{hier:mm-inclined} In the plane state of $\beta_{N,s}$, comparison
of \eqref{hier:eq:field} for the two types gives the exact identity
\[
 \phi_{P,N,s}(f)=\frac{B_{P,N,s}}{25\,B_{r,N,s}}\,
 \phi_{r,N,s}(f\circ T_P),\qquad T_P(y)=\tfrac15O_P^{-1}y .
\]
Hence $S^{\boldsymbol a}_{n,P,N,s}(Q_1\times\dots\times Q_n)
=(B_{P,N,s}/25B_{r,N,s})^nS^{\boldsymbol a}_{n,N,s}
(T_P^{-1}Q_1\times\dots\times T_P^{-1}Q_n)$. Each $T_P^{-1}Q_i$ is a
square of side $5$ and is covered by $64$ unit boxes. Positivity,
\ref{hier:I-products} and part~\ref{hier:mm-ordinary} give
\eqref{hier:eq:unit-box} with $C$ replaced by $64\,C_{\rm pr}C/25$, where
$C_{\rm pr}$ is the constant of \ref{hier:I-products}.

\ref{hier:mm-tilted} Positivity holds because $T^P_{N,M}$ is a finite
graph (Lemma~\ref{lem:moment-positivity}). Fix $k$ and $n$, and let $J$
be a set of at most $n$ sites of the common terminal period $(\Z/M\Z)^2$.
Let $\mathcal G_{P,N,s}$ be the terminal generating function
\eqref{hier:eq:layer-gf} ($j=0$) of the inclined run of offset $s$ on
$T^P_{N,M}$, and $\mathcal G_{r,N,s+d}$ that of the ordinary run of
offset $s+d$ on $\Lambda_{N,M}$, both with sources supported in $J$. We
claim that
\begin{equation}\label{hier:eq:tilted-claim}
 \lim_{N\to\infty}\,\sup_{s\in I}\,
 \sup_{z\in\mathbb D(J)}
 \bigl|\mathcal G_{P,N,s}(z)-\mathcal G_{r,N,s+d}(z)\bigr|=0 .
\end{equation}
Otherwise there are $\varepsilon>0$, depths $N_n\to\infty$ and offsets
$s_n\in I$ for which the inner supremum exceeds $\varepsilon$. The
sequences $(P,N_n,s_n)$ and $(r,N_n,s_n+d)$ have offsets in $I_+$ and
equal compensated offsets, by~\ref{hier:T2}, and live on admitted tori of size $M$
with the common terminal period $(\Z/M\Z)^2$, by~\ref{hier:T1}. Thus
\ref{hier:I-matching}(b) with $j=0$ applies and contradicts the choice of
$\varepsilon$. Since $(\Z/M\Z)^2$ is finite, there are finitely many sets
$J$, and \eqref{hier:eq:tilted-claim} together with
\eqref{hier:eq:local-bound} on $\Lambda_{N,M}$ gives $N_1(k,n)$ such that
$|\mathcal G_{P,N,s}|\le K_n+1$ on $\mathbb D(J)$, for all
$|J|\le n$, $N\ge N_1$ and $s\in I$. Cauchy's estimate on this polydisc
gives $|\E\prod_{i=1}^n\mathcal X^{a_i}_{Y_i}|\le n!\,(K_n+1)\le
n!\,(4e^5)^n$ for the inclined cell sums on $T^P_{N,M}$. Every point of
an inclined terminal cell lies within distance $3$ of its center, and the
centers form the grid $\Z^2+(\frac12,\frac12)$ up to $O(a_{P,N})$; hence
a unit box meets at most $64$ cells, and positivity gives
\eqref{hier:eq:unit-box} with $C=256e^5$.

\ref{hier:mm-exponential} Let $f$ be one of the tests and let $K$ be
covered by $n_K$ unit boxes. Expanding $\phi(f)=\sum_a\phi^a(f^a)$
and using positivity and \eqref{hier:eq:unit-box},
\[
 \E\phi(f)^{2m}
 =\sum_{\boldsymbol a\in\{1,\dots,4\}^{2m}}
 S^{\boldsymbol a}_{2m}(f^{a_1}\otimes\dots\otimes f^{a_{2m}})
 \le4^{2m}F_\infty^{2m}\,n_K^{2m}C^{2m}(2m)!
 =C_f^{2m}(2m)!,
\]
with $C_f=4F_\infty n_KC$. The Cauchy--Schwarz inequality and
$(2m)!(2m+2)!\le2((2m+1)!)^2$ give the odd moments, so
$\E|\phi(f)|^p\le\sqrt2\,C_f^p\,p!$ for all $p\ge0$. Therefore
$\E e^{\varepsilon_0|\phi(f)|}\le2\sqrt2$ for $\varepsilon_0=(2C_f)^{-1}$,
and H\"older's inequality with exponent $r$ gives the assertion with
$\varepsilon=\varepsilon_0/r$ and $C'=2\sqrt2$.

\ref{hier:mm-cumulants} Apply Lemma~\ref{lem:log-radius} with $d=4|J|$
variables and $K=K_{|J|}$, using \eqref{hier:eq:local-bound}; then
$r_{K,d}=r_J$. Cauchy's estimate for $\log\mathcal M_J$ on
$\mathbb D_{r_J}(J)$ bounds its Taylor coefficients of order $n$ by
$r_J^{-n}$, and a joint cumulant is such a coefficient times a factor
$m!\le n!$.
\end{proof}

The two-cell case of~\ref{hier:mm-cells}, together with the alignment
\ref{hier:I-alignment}, gives a positive covariance of nearby cells. It
is used for the vacuum complement in Proposition~\ref{prop:non-gaussian}
and for the second-moment length in Section~\ref{sec:canonical}.

\begin{corollary}[Covariance of nearby cells]\label{hier:two-cell}
If $H$ is sufficiently large, the following holds for all $N\ge N_0$ and
$s\in I_+$. Let $Y\ne Y'$ be terminal sites of the ordinary run that are
joined by a lattice path of at most three bonds. Then
\begin{equation}\label{hier:eq:two-cell}
 \E\bigl[\mathcal X^1_Y\mathcal X^1_{Y'}\bigr]\ge\tfrac18
\end{equation}
on every admitted axis torus and in the plane.
\end{corollary}

\begin{proof}
This is the $O(4)$ version of the first step in the proof of
\Ccite{Prop.~14.6}; the one-site value $\frac13$ becomes $\frac14$. Let
$\Lambda$ be an admitted axis torus, and let $\mu_0$ be the
source-free terminal law of the ordinary run on $\Lambda$. By
\ref{hier:I-alignment} and the Cauchy--Schwarz inequality along a path of
$r\le3$ bonds, $\E_{\mu_0}|V_Y-V_{Y'}|^2\le r^2\theta_H\le9\theta_H$. The
law $\mu_0$ is $O(4)$-invariant, so $\E_{\mu_0}[V^a_YV^a_{Y'}]$
does not depend on $a$, by invariance under permutations of the
coordinates. Since $V_Y\cdot V_{Y'}=1-\frac12|V_Y-V_{Y'}|^2$,
\[
 \E_{\mu_0}[V^1_YV^1_{Y'}]=\tfrac14\E_{\mu_0}[V_Y\cdot V_{Y'}]
 \ge\tfrac14-\tfrac98\theta_H .
\]
Let $J=\{Y,Y'\}$ and
$h(\zeta_1,\zeta_2)=\mathcal M_J(\zeta_1e_1,\zeta_2e_1)
-\E_{\mu_0}e^{\zeta_1V^1_Y+\zeta_2V^1_{Y'}}$, where $e_1$ is the first
basis vector of $\R^4$. This function is entire, and
by~\eqref{hier:eq:local-comparison} it is bounded by $\delta_H(2)$ on the
closed unit bidisc. Its mixed derivative $\partial_{\zeta_1}\partial_{\zeta_2}h(0)$
is $\E[\mathcal X^1_Y\mathcal X^1_{Y'}]-\E_{\mu_0}[V^1_YV^1_{Y'}]$, and Cauchy's estimate
bounds it by $\delta_H(2)$. Hence
\[
 \E\bigl[\mathcal X^1_Y\mathcal X^1_{Y'}\bigr]\ge\tfrac14-\tfrac98\theta_H-\delta_H(2)
\]
on $\Lambda$, uniformly in $N\ge N_0$, $s\in I_+$ and the admitted axis
torus. Since $\theta_H\to0$ and $\delta_H(2)\to0$ as $H\to\infty$, the
right side is at least $\frac18$ for large $H$. At fixed $N$ the product
$\mathcal X^1_Y\mathcal X^1_{Y'}$ is a bounded function of finitely many spins, so by
\ref{hier:I-plane} the bound passes to the plane.
\end{proof}

\subsection{The limit at a fixed offset}\label{hier:subsec:limit}

For a function $F$ on $(\R^2)^n$ and $y\in(\R^2)^n$ we use the weighted
norm and the Schwartz seminorms
\begin{equation}\label{hier:eq:schwartz-seminorm}
 \norm F_{n,y}=\sup_{x\in(\R^2)^n}\prod_{i=1}^n(1+|x_i-y_i|^2)^2|F(x)|,
 \qquad
 |F|_p=\max_{|\nu|\le p}\,\sup_{x\in(\R^2)^n}(1+|x|^2)^{p/2}
 |\partial^\nu F(x)|,
\end{equation}
where $\nu$ runs over the multi-indices of order at most $p$, and write
$\norm F_n=\norm F_{n,0}$. Since
$\prod_i(1+|x_i|^2)\le(1+|x|^2)^n$, we have $\norm F_n\le|F|_{4n}$.

\begin{theorem}[The hierarchy at a fixed offset]\label{thm:hierarchy}
Assume Proposition~\ref{prop:collected-inputs}. For every $s\in I$ there
is a family $F_s=(F_s^{n,\boldsymbol a})$ of nonnegative Radon
measures on $(\R^2)^n$, indexed by $n\ge1$ and
$\boldsymbol a\in\{1,2,3,4\}^n$, with the following properties. Let
$N_i\to\infty$ and let $s_i\in I_+$ converge to $s$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item\label{hier:th-conv} \emph{Convergence.}
$S^{\boldsymbol a}_{n,N_i,s_i}\to F_s^{n,\boldsymbol a}$ against
every continuous compactly supported function, and in the strong
topology of $\Sch'((\R^2)^n)$. For every finite list of tests
$f_1,\dots,f_r$, all in $\Sch(\R^2;\R^4)$ or all continuous with compact
support, the random vectors
$(\phi_{N_i,s_i}(f_\nu))_{\nu\le r}$ converge in law and in all joint
moments. The limit law has an exponential moment in a neighborhood of
the origin, is determined by its moments, and its moments are given by
$F_s$.
\item\label{hier:th-growth} \emph{Growth.} There is $C<\infty$,
independent of $n$, $s$ and $y$, such that for all
$F\in\Sch((\R^2)^n)$ and $y\in(\R^2)^n$
\begin{equation}\label{hier:eq:growth}
 |F_s^{n,\boldsymbol a}(F)|\le C^nn!\,\norm F_{n,y},
 \qquad\text{in particular}\qquad
 |F_s^{n,\boldsymbol a}(F)|\le C^nn!\,|F|_{4n}.
\end{equation}
The same bound holds for $S^{\boldsymbol a}_{n,N,s}$, for all
$N\ge N_0$ and $s\in I_+$.
\item\label{hier:th-volume} \emph{Volume.} For each $k\ge0$ the moments on
the admitted axis torus $\Lambda_{N_i,2^k\Mref}$ converge for continuous
periodic tests. For continuous compactly supported tests, the plane
limit in~\ref{hier:th-conv} is the limit, in law and in moments, of these
torus limits as $k\to\infty$, and also of the laws on
$\Lambda_{N_i,2^{k_i}\Mref}$ along every sequence $k_i\to\infty$.
\item\label{hier:th-tilted} \emph{Tilted tori.} For $P=\pm$ and each
$k\ge0$ the moments of $\phi_{P,N_i,s_i}$ on $T^P_{N_i,2^k\Mref}$
converge for continuous periodic tests.
\item\label{hier:th-inclined} \emph{Inclined runs.} If $s+d\in I$, then
for $P=\pm$ the plane fields $\phi_{P,N_i,s_i}$ converge in the sense
of~\ref{hier:th-conv} to the hierarchy $F_{s+d}$.
\item\label{hier:th-continuity} \emph{Continuity.} For every $n$,
$\boldsymbol a$ and $F\in\Sch((\R^2)^n)$, the map
$s\mapsto F_s^{n,\boldsymbol a}(F)$ is continuous on $I$.
\end{enumerate}
\end{theorem}

\begin{proof}
This is the $O(4)$ version of \Ccite{Props.~10.2 and~14.4}, with the
uniform volume estimate \ref{hier:I-volume} in place of C3's trace
estimates. The proof has seven steps. Steps~1--3 work on a fixed torus
$\mathbb T$ of size $M=2^k\Mref$, which is either $\Lambda_{N,M}$ with
ordinary runs or $T^P_{N,M}$ with inclined runs of type $P$. On
$\mathbb T$ the bound \eqref{hier:eq:unit-box} holds for all $N\ge N_0$
in the first case, and at each fixed order $n$ for $N\ge N_1(k,n)$ in the
second (Lemma~\ref{lem:moment-majorants}\ref{hier:mm-ordinary},
\ref{hier:mm-tilted}). Every statement below concerns a fixed order, so
this suffices.

\emph{Step 1: cell moments at a fixed layer.} Fix a layer $j\ge0$; for
inclined runs, $N\ge j+2$. For a site $Y'$ of the layer-$j$ period
$(\Z/ML^j\Z)^2$ let
\[
 \mathcal W^{(j)}_{Y'}=Ba^2\sum_{x\in C^{(j)}_{Y'}}q_x=m_j\mathcal X^{(j)}_{Y'},
 \qquad m_j=L^{-2j}\prod_{i=1}^jc_i^{-1};
\]
the identity $Ba^2\prod_{i=j+1}^Nl_i^2c_i=m_j$ holds in both geometries
because $a^2\prod_{i=j+1}^Nl_i^2=L^{-2j}$ and $l_i=L$ for $i\le j$. By
\ref{hier:I-sources}, $|c_i-1|\le C_LH_i^{-1/10}\le\frac12$, so
$m_j\in[m_j^-,m_j^+]$ with $0<m_j^-\le m_j^+<\infty$ independent of $N$
and $s$. Consider two sequences of runs on $\mathbb T$, of types $P_1$
and $P_2$, with depths tending to infinity and offsets in $I_+$ whose
compensated difference tends to zero, and fix layer-$j$ sites
$Y'_1,\dots,Y'_n$ and components $a_1,\dots,a_n$. We claim
that the difference of the two moments
$\E\prod_k\mathcal W^{(j),a_k}_{Y'_k}$ tends to zero. By the definition
\eqref{hier:eq:layer-gf}, $\E\prod_k\mathcal X^{(j),a_k}_{Y'_k}$ is $m!$ times
a Taylor coefficient of $\mathcal G^{(j)}$, where $m$ is the multi-index of
multiplicities. Cauchy's estimate on the unit polydisc
$\mathbb D=\mathbb D((\Z/ML^j\Z)^2)$ and \ref{hier:I-matching}(b) show
that the difference of these moments for the two sequences is at most
$n!\sup_{z'\in\mathbb D}|\mathcal G^{(j)}_2(z')-\mathcal G^{(j)}_1(z')|\to0$.
The moments of $\mathcal W^{(j)}$ are bounded: each set $aUC^{(j)}_{Y'}$ lies in
a square of side $7$, covered by $49$ unit boxes, so
$0\le\E\prod_k\mathcal W^{(j),a_k}_{Y'_k}\le49^nC^nn!$ by positivity and
\eqref{hier:eq:unit-box}. Writing
\[
 \E\prod_k\mathcal W_2-\E\prod_k\mathcal W_1
 =m_{2,j}^n\Bigl(\E\prod_k\mathcal X_2-\E\prod_k\mathcal X_1\Bigr)
 +\bigl(m_{2,j}^n-m_{1,j}^n\bigr)\E\prod_k\mathcal X_1,
\]
with the obvious abbreviations, the first term tends to zero, and so does
the second, because $m_{2,j}-m_{1,j}\to0$ by \ref{hier:I-matching}(a) and
$|\E\prod_k\mathcal X_1|\le49^nC^nn!\,(m_j^-)^{-n}$. This proves the claim.

Apply the claim to two subsequences of a single sequence
$(P,N_i,s_i)$ with $s_i\to s$; their compensated difference tends to
zero. Hence the cell moments form a Cauchy sequence and converge.
Interleaving two such sequences shows that the limit depends only on
$s$, $j$, $\mathbb T$ and the cells.

\emph{Step 2: continuous tests on a fixed torus.} Let $h_1,\dots,h_n$ be
real continuous functions on $\R^2/M\Z^2$ and let $\varpi_h$ be a common
modulus of continuity. For $j\ge0$ let $h^{(j)}_k$ take the value
$h_k(c^{(j)}_{Y'})$ on $aUC^{(j)}_{Y'}$. Every point of $aUC^{(j)}_{Y'}$
lies within $3L^{-j}$ of $c^{(j)}_{Y'}$, so
$|h_k-h^{(j)}_k|\le\varpi_h(3L^{-j})$ at all lattice points. The field $\phi^a(h^{(j)}_k)$ is a finite
linear combination of the components of the $\mathcal W^{(j)}_{Y'}$, with
coefficients independent of $N$; by Step~1 the moments
$\E\prod_k\phi^{a_k}(h^{(j)}_k)$ converge. Telescoping one factor at a
time and using positivity of the moment measures,
\begin{align*}
 \Bigl|\E\prod_{k=1}^n\phi^{a_k}(h_k)
 -\E\prod_{k=1}^n\phi^{a_k}(h^{(j)}_k)\Bigr|
 &\le n\,\varpi_h(3L^{-j})\max_k\norm{h_k}_\infty^{\,n-1}
 S^{\boldsymbol a}_n\bigl([0,M)^{2n}\bigr)\\
 &\le n\,\varpi_h(3L^{-j})\max_k\norm{h_k}_\infty^{\,n-1}M^{2n}C^nn!,
\end{align*}
uniformly in $N$. Letting first $i\to\infty$ along the sequence and then
$j\to\infty$ shows that the moments of continuous tests form a Cauchy
sequence. By multilinearity the same holds for $\R^4$-valued tests.

\emph{Step 3: laws on a fixed torus.} Let $f_1,\dots,f_r$ be real
continuous periodic tests. The argument of
Lemma~\ref{lem:moment-majorants}\ref{hier:mm-exponential}, applied on
$\mathbb T$ with the bound \eqref{hier:eq:unit-box}, gives
$\E|\phi(f_\nu)|^p\le\sqrt2\,C_\nu^pp!$ for every $p$, with $C_\nu$
independent of $p$ and $N$, for all $N\ge N_0$ in the ordinary case and
all $N\ge N_1(k,p+1)$ in the inclined case. Hence the laws of $(\phi(f_\nu))_\nu$ are tight, every
polynomial in these variables is uniformly integrable, and every
subsequential limit law has the moments obtained in Step~2. These moments
satisfy the same factorial bounds, so the limit law has an exponential
moment in a neighborhood of the origin; its moment generating function is
analytic there, and the law is determined by its moments. All
subsequential limits therefore coincide, and the laws converge.

\emph{Step 4: the plane.} Let $f_1,\dots,f_r$ be real continuous tests
supported in a compact set $K$, and let $\lambda^{(k)}$ be the limit law
of Step~3 on $\Lambda_{\cdot,2^k\Mref}$ for $k\ge k_0(K)$, the tests being
extended periodically. By
Lemma~\ref{lem:moment-majorants}\ref{hier:mm-exponential} the plane laws
of $(\phi_{N_i,s_i}(f_\nu))_\nu$ are tight. Let $\lambda$ be the limit
along a subsequence. By \ref{hier:I-volume} the characteristic functions of
the plane and torus laws differ by at most $Ce^{-c2^k}$, uniformly in $i$;
along the subsequence this gives
$|\widehat\lambda(t)-\widehat{\lambda^{(k)}}(t)|\le Ce^{-c2^k}$ for all
$t\in\R^r$ and $k\ge k_0(K)$. Hence
$\widehat\lambda=\lim_k\widehat{\lambda^{(k)}}$ does not depend on the
subsequence, and the plane laws converge to $\lambda$. By
Lemma~\ref{lem:moment-majorants}\ref{hier:mm-exponential} every polynomial
in the fields is uniformly integrable, so the moments converge. For a
sequence $k_i\to\infty$ the same estimate shows that the laws on
$\Lambda_{N_i,2^{k_i}\Mref}$ converge to $\lambda$, and their moments
converge because the bounds of
Lemma~\ref{lem:moment-majorants}\ref{hier:mm-exponential} are uniform in
$k$. This proves~\ref{hier:th-volume}, and the convergence in law and in
moments of~\ref{hier:th-conv} for continuous compactly supported tests.

For product tests $h_1\otimes\dots\otimes h_n$ with real
$h_k\in C_{\rm c}(\R^2)$, $S^{\boldsymbol a}_{n,N_i,s_i}(h_1\otimes\dots
\otimes h_n)=\E\prod_k\phi^{a_k}(h_k)$ converges. On a compact
product $K^n$, finite sums of such products are uniformly dense in
$C(K^n)$ by the Stone--Weierstrass theorem, and the masses
$S^{\boldsymbol a}_{n,N_i,s_i}(K^n)$ are bounded uniformly in $i$ by
\eqref{hier:eq:unit-box}. Hence $S^{\boldsymbol a}_{n,N_i,s_i}(F)$
converges for every continuous compactly supported $F$. The limit is a
positive linear functional, that is, a nonnegative Radon measure
$F_s^{n,\boldsymbol a}$. By interleaving, it depends only on $s$.

\emph{Step 5: growth and Schwartz tests.} The unit boxes
$Q_u=u+[0,1)^2$, $u\in\Z^2$, tile $\R^2$. If $x_i\in y_i+Q_{u_i}$, then
$1+|u_i|^2\le5(1+|x_i-y_i|^2)$. Summing \eqref{hier:eq:unit-box} over the
products of translated boxes gives
\[
 |S^{\boldsymbol a}_{n,N,s}(F)|
 \le C^nn!\Bigl(25\sum_{u\in\Z^2}(1+|u|^2)^{-2}\Bigr)^n\norm F_{n,y},
\]
and the sum over $u$ is finite. This proves \eqref{hier:eq:growth} for
the cutoff measures, with a larger $C$, and for continuous compactly
supported $F$ the bound passes to $F_s$; by monotone convergence it then
holds for every $F$ with $\norm F_{n,y}<\infty$. For
$F\in\Sch((\R^2)^n)$ let $\chi_\rho(x)=\chi(x/\rho)$ with
$\chi\in C^\infty_{\rm c}$, $0\le\chi\le1$, $\chi=1$ on the unit ball.
Then
\[
 \norm{F(1-\chi_\rho)}_n\le\sup_{|x|\ge\rho}(1+|x|^2)^{2n}|F(x)|
 \le(1+\rho^2)^{-1}|F|_{4n+2},
\]
so the cutoff and limiting tails are uniformly small, and
$S^{\boldsymbol a}_{n,N_i,s_i}(F\chi_\rho)\to F_s^{n,\boldsymbol a}
(F\chi_\rho)$; hence $S^{\boldsymbol a}_{n,N_i,s_i}(F)\to
F_s^{n,\boldsymbol a}(F)$. The convergence is uniform on every bounded
set $\mathcal B\subset\Sch((\R^2)^n)$. Indeed the tail bound is uniform on
$\mathcal B$, and $\{F\chi_\rho:F\in\mathcal B\}$ is bounded in $C^1$
with supports in a fixed compact set, hence totally bounded in the
uniform norm by the Arzel\`a--Ascoli theorem; convergence on a finite
uniform net and the uniform bound on the masses of that compact set give
uniform convergence. This is convergence in the strong topology of
$\Sch'$. For Schwartz tests $f_\nu$, the moments of $\phi(f_\nu)$ are
values of the moment measures on the Schwartz functions
$f^{a_1}_{\nu_1}\otimes\dots\otimes f^{a_n}_{\nu_n}$, so they
converge, and \eqref{hier:eq:growth} gives
$\E\phi(f)^{2m}\le(4C\max_a\norm{f^a}_1)^{2m}(2m)!$. As in
Step~3, this yields tightness, uniform integrability and determinacy of
the limit, hence convergence in law. This completes~\ref{hier:th-conv}
and~\ref{hier:th-growth}.

\emph{Step 6: inclined runs.} Part~\ref{hier:th-tilted} is Steps~1--3 on
$\mathbb T=T^P_{N,M}$ for sequences of the single type $P$. For
part~\ref{hier:th-inclined}, fix $k$ and $M=2^k\Mref$, and compare the
inclined runs $(P,N_i,s_i)$ on $T^P_{N_i,M}$ with the ordinary runs
$(r,N_i,s_i+d)$ on $\Lambda_{N_i,M}$. Their compensated offsets are equal,
both offsets lie in $I_+$ for large $i$, the two tori have the same
layer-$j$ periods, and the layer-$j$ cells of both runs lie within
$3L^{-j}$ of the common centers $c^{(j)}_{Y'}$. Step~1 applies to this pair of
sequences, and Step~2 applies with the bounds
\eqref{hier:eq:unit-box} on both tori. Therefore the two runs have the
same torus limits; in particular the inclined torus limit law
$\lambda^{(k)}_{P,s}$ equals the ordinary torus limit law
$\lambda^{(k)}_{r,s+d}$. In the plane, \ref{hier:I-volume} for the type
$P$, the tightness and uniform integrability provided by
Lemma~\ref{lem:moment-majorants}\ref{hier:mm-inclined},
\ref{hier:mm-exponential}, and the argument of Step~4 show that the
inclined plane laws converge to the law whose characteristic function is
$\lim_k\widehat{\lambda^{(k)}_{P,s}}=\lim_k\widehat{\lambda^{(k)}_{r,s+d}}$.
By Step~4 at the offset $s+d\in I$, this is the law given by $F_{s+d}$.
The moment measures and Schwartz tests are treated as in Steps~4 and~5,
using Lemma~\ref{lem:moment-majorants}\ref{hier:mm-inclined}.

\emph{Step 7: continuity in the offset.} Let $s_i\to s$ in $I$ and fix
$F\in\Sch((\R^2)^n)$. By~\ref{hier:th-conv} applied to the constant
sequence of offsets $s_i$, choose $N_i\ge i$ with
$|S^{\boldsymbol a}_{n,N_i,s_i}(F)-F_{s_i}^{n,\boldsymbol a}(F)|
\le1/i$. Since $N_i\to\infty$ and $s_i\to s$,
\ref{hier:th-conv} also gives
$S^{\boldsymbol a}_{n,N_i,s_i}(F)\to F_s^{n,\boldsymbol a}(F)$.
Hence $F_{s_i}^{n,\boldsymbol a}(F)\to F_s^{n,\boldsymbol a}(F)$.
\end{proof}

\subsection{The two inclined regulators}\label{traj:subsec:regulators}

Theorem~\ref{thm:hierarchy} gives, at every offset, a limit that is
invariant under the symmetries of the lattice. Invariance under all
rotations comes from a comparison of two regulators of the same
microscopic model that are rotated against each other by $2\thetastar$.
Both are analyzed by a run with an inclined first step, and after that
step their block lattices coincide. This subsection is the $O(4)$ version
of the comparison of orientations in \Ccite{Prop.~10.2}; the density
argument of \Ccite{Prop.~10.3} is carried out in
Corollary~\ref{cor:symmetries}. The comparison uses the matching of
generating functions of Corollary~\ref{cor:source-matching} and the
positivity of the moment measures; reflection positivity of block-spin
laws is needed only for ordinary runs (see the proof of
Proposition~\ref{prop:collected-inputs}).
Proposition~\ref{prop:source-products} bounds the ratio $B_N/B^*_N$ but
does not identify its limit. The following lemma, extracted from the
proof of \Ccite{Prop.~10.2}, shows that a bounded multiplier common to two
generating functions is enough.

\begin{lemma}[A bounded common multiplier]\label{lem:bounded-multiplier}
Let $J$ be a finite set and $r>0$, and let $F_N,G_N$ be holomorphic on a
neighborhood of the closed polydisc $\mathbb D_r(J)$, with
$\sup_{\mathbb D_r(J)}|F_N-G_N|\to0$ as $N\to\infty$. Let
$\mathcal M_N\in\C$ satisfy $|\mathcal M_N|\le\bar{\mathcal M}<\infty$, and
put $r':=r/(2\max\{1,\bar{\mathcal M}\})$. Then
\[
 \sup_{\zeta\in\mathbb D_{r'}(J)}
 \bigl|F_N(\mathcal M_N\zeta)-G_N(\mathcal M_N\zeta)\bigr|\longrightarrow0,
\]
and every Taylor coefficient at $\zeta=0$ of
$\zeta\mapsto F_N(\mathcal M_N\zeta)-G_N(\mathcal M_N\zeta)$ tends to zero.
\end{lemma}

\begin{proof}
For $\zeta\in\mathbb D_{r'}(J)$ we have
$\mathcal M_N\zeta\in\mathbb D_{r/2}(J)$, so the supremum is at most
$\sup_{\mathbb D_r(J)}|F_N-G_N|$. Cauchy's estimate on $\mathbb D_{r'}(J)$
bounds the Taylor coefficient of order $\nu\in\N_0^{J\times\{1,2,3,4\}}$ by
$(r')^{-|\nu|}$ times this supremum.
\end{proof}

\paragraph{Cell multipliers.}
At a fixed offset $s$ we use the short notation of
Section~\ref{sec:trajectories}: $c^P_{i,N}=c_{P,N,s,i}$,
$B^P_N=B_{P,N,s}$, $B_N=B_{r,N,s}$, and $c^*_{i,N}=c^\pm_{i,N}$ and
$B^*_N=B^\pm_N$ for the two inclined types, which have equal coefficients
by Proposition~\ref{prop:source-products}(i). Consider a run of type $P$
and depth $N$ at the mesh $a_N=L^{-N}$, whose field is normalized by the
ordinary product $B_N$ of the same bare coupling:
\begin{equation}
 \phi_N(f):=B_Na_N^2\sum_xf(a_Nx)\cdot q_x,
 \qquad
 \phi^a_N(f):=B_Na_N^2\sum_xf(a_Nx)\,q^a_x,
 \label{traj:eq-field}
\end{equation}
for $f:\R^2\to\R^4$, respectively $f:\R^2\to\R$, the sums running over
the microscopic sites $x$; the test is evaluated at the physical position
$a_Nx$, without rotation, for every type $P$. Fix a layer $j<N$. The \emph{cell} of a layer-$j$
site $Y$ is the set of its microscopic descendants. Attach sources
$\zeta_Y\in\C^4$ to the layer-$j$ sites, and put $z_x:=B_Na_N^2\zeta_Y$ for
every microscopic site $x$ in the cell of $Y$. The step from layer $i$
turns sources that are constant on its blocks into $l_i^2c^P_{i,N}$ times
their common value, where $l_N\in\{L,5L\}$ is the side of the first block
and $l_i=L$ for $i<N$. Hence the steps from layer $N$ to layer $j$ turn
$z$ into the layer-$j$ sources $\mathcal M^P_{j,N}\zeta$, where
\begin{equation}
 \mathcal M^P_{j,N}
 :=B_Na_N^2\,\frac{l_N^2}{L^2}\,L^{2(N-j)}\prod_{i=j+1}^Nc^P_{i,N}
 =\frac{l_N^2}{L^2}\,L^{-2j}\,\frac{B_N}{B^P_N}
   \prod_{i=1}^j\bigl(c^P_{i,N}\bigr)^{-1}.
 \label{traj:eq-multiplier}
\end{equation}
For $P=r$ this is $L^{-2j}\prod_{i=1}^jc_{i,N}^{-1}$
(\Ccite{eq.~(10.6)}). For $P=\pm$ it is
$25L^{-2j}(B_N/B^*_N)\prod_{i=1}^j(c^*_{i,N})^{-1}$ (\Ccite{eq.~(10.7)});
the factor $25=l_N^2/L^2$ is the area of the first block in units of
$L^2$. By Proposition~\ref{prop:source-products} and
\eqref{src:eq:c-bounds}, for fixed $j$ and all $N>j$,
\begin{equation}
 \mathcal M^+_{j,N}=\mathcal M^-_{j,N},\qquad
 0<\mathcal M^\pm_{j,N}\le\bar{\mathcal M}_j:=25\cdot2^jL^{-2j}C_{L,H,\bar s}.
 \label{traj:eq-multiplier-bound}
\end{equation}
In this subsection every run uses the mesh $a_N=L^{-N}$ and the ordinary
normalization $B_N$, as in \Ccite{\S10}. The rest of this section instead
gives inclined runs the mesh $L^{-N}/5$ and the embedding $O_P^{-1}$
of~\eqref{hier:eq:embeddings}, so that their terminal cells have physical
size one, and their own normalization $B_{\pm,N,s}=B^*_N$. The two conventions differ by a fixed similarity of
the plane (a dilation by $1/5$ composed with a rotation) and by the factor
$25B_{r,N,s}/B_{\pm,N,s}=25B_N/B^*_N$, which is bounded above and below by
Proposition~\ref{prop:source-products} but need not converge. Neither
affects Proposition~\ref{prop:tilted-comparison}, because both
regulators compared there are inclined runs with the same bare coupling
and use the same convention. In particular, total masses of moment
measures are invariant under the similarity, so a bound of the form of
hypothesis~(a) below in one convention gives the same bound in the other,
with $C_{\mathbb T}$ multiplied by a bound for $25B_N/B^*_N$ or its
inverse.

\paragraph{The two regulators.}
Fix $s\in[-\bar s,\bar s]$ and put $\beta_N:=\vartheta_N+s$. For a
rotation $\cO$ and $\tau\in\R^2$, the \emph{$(\cO,\tau)$-regulator} is the
$O(4)$ model at bare coupling $\beta_N$ on the lattice $a_N\cO\Z^2+\tau$,
with the field \eqref{traj:eq-field}. We compare the
$(\mathrm{Id},0)$-regulator, analyzed by the blocking of type $+$, with
the $(O_+^2,\tau_N)$-regulator, analyzed by the blocking of type $-$ in its
own axes. The first inclined blocks of both are squares of side $5La_N$
with axes $O_+$, because $O_+^2O_-=O_+$. We choose $\tau_N$, with
$|\tau_N|\le5La_N$, so that the two lattices of first blocks coincide; all
later blocks then coincide as well. Hence, for each $j\le N-1$, the two
regulators have the same layer-$j$ lattice, a translate of
$5L^{-j}O_+\Z^2$, and every microscopic site of either regulator lies
within distance $5L^{-j}$ of the layer-$j$ site whose cell contains it.

Let $\Mref$ be the reference box of Theorem~\ref{thm:volume}. For $k\ge0$
let $M_k:=2^k\Mref$, and let $\mathbb T_k$ be the square torus of side
$5M_k$ with axes $O_+$, that is, $\R^2$ modulo $5M_kO_+\Z^2$. Since
$5M_kO_+\Z^2\subset a_N\,5LO_+\Z^2=a_NO_+^2(5LO_-\Z^2)$ for all $N\ge1$,
both regulators and all their blocks descend to $\mathbb T_k$. In the
lattice coordinates of the two regulators, the period lattice of
$\mathbb T_k$ is $5M_kL^NO_+\Z^2=\Gamma_{+,N}(M_k)$, respectively
$5M_kL^NO_-\Z^2=\Gamma_{-,N}(M_k)$. Since $M_k$ is a power of two with
$M_k\ge2W_*$ (Theorem~\ref{thm:volume}), these are sheared members of
Proposition~\ref{prop:rectangles}, and they are admitted at every layer.
Fix $k$ and put $\mathbb T:=\mathbb T_k$. At layer $j$ the torus
$\mathbb T$ is a square period of side $M_kL^j$, in units of the layer-$j$
lattice; we write $\mathbb T_{(j)}$ for this finite set of layer-$j$ sites.
Write $\E^{(1)}_{\mathbb T,N}$ and $\E^{(2)}_{\mathbb T,N}$ for the
expectations of the two finite-volume Gibbs measures on $\mathbb T$, and
\[
 S^{(i),\boldsymbol a}_{n,N}:=(B_Na_N^2)^n\sum_{x_1,\dots,x_n}
 \E^{(i)}_{\mathbb T,N}\Bigl[\prod_{k=1}^nq^{a_k}_{x_k}\Bigr]
 \delta_{(x_1,\dots,x_n)}
 \qquad(\boldsymbol a\in\{1,2,3,4\}^n)
\]
for their component moment measures on $\mathbb T^n$. These measures are
nonnegative (Lemma~\ref{lem:moment-positivity}): expanding every Boltzmann
factor $e^{\beta_Nq_x\cdot q_y}$ in powers of the products $q^a_xq^a_y$
leaves single-site Haar integrals of monomials in the spin components,
and these are nonnegative. Translating the lattice translates these
measures on $\mathbb T$, so their total masses do not depend on the
origin $\tau$.

\begin{proposition}[Comparison of the two inclined regulators]\label{prop:tilted-comparison}
Let $\bar s\ge0$, $H\ge H_*(L,\bar s)$, $k\ge0$, and let
$\mathbb T=\mathbb T_k$ be as above. Assume:
\begin{enumerate}
\item[(a)] there is $C_{\mathbb T}<\infty$, independent of $n$, such that
  for every $n\ge1$ there is $N_0(n)$ with
  $S^{(i),\boldsymbol a}_{n,N}(\mathbb T^n)\le C_{\mathbb T}^n\,n!$ for $i=1,2$,
  all $\boldsymbol a\in\{1,2,3,4\}^n$ and all $N\ge N_0(n)$.
\end{enumerate}
Then the following hold.
\begin{enumerate}[label=(\roman*)]
\item For every $n\ge1$, every $\boldsymbol a\in\{1,2,3,4\}^n$ and all continuous
  $f_1,\dots,f_n:\mathbb T\to\R$,
  \begin{equation}
   \E^{(1)}_{\mathbb T,N}\Bigl[\prod_{k=1}^n\phi^{a_k}_N(f_k)\Bigr]
   -\E^{(2)}_{\mathbb T,N}\Bigl[\prod_{k=1}^n\phi^{a_k}_N(f_k)\Bigr]
   \longrightarrow0\qquad(N\to\infty).
   \label{traj:eq-tilted-moments}
  \end{equation}
  Consequently, for all continuous $f_1,\dots,f_r:\mathbb T\to\R^4$ and
  $t\in\R^r$,
  $\E^{(1)}_{\mathbb T,N}e^{i\sum_\nu t_\nu\phi_N(f_\nu)}
  -\E^{(2)}_{\mathbb T,N}e^{i\sum_\nu t_\nu\phi_N(f_\nu)}\to0$.
\item Assume (a) for every torus $\mathbb T_k$, $k\ge0$, with constants
  $C_{\mathbb T_k}$ and $N_0(k,n)$ depending on $k$, and:
  \begin{enumerate}
  \item[(b)] for $\cO\in\{\mathrm{Id},O_+^2\}$, let $\mu^{\cO}_{\beta_N}$ be
    the periodic plane state and $\E^{\cO}_{\mathbb T_k,N}$ the state on
    $\mathbb T_k$ of the $(\cO,0)$-regulator. There are $C,c>0$ and
    $N_{\rm b}$ such that for every compact $K\subset\R^2$ there is
    $k_0(K)$ with
    $|\mu^{\cO}_{\beta_N}(F)-\E^{\cO}_{\mathbb T_k,N}(F)|\le C\|F\|_\infty e^{-c2^k}$
    for all $k\ge k_0(K)$, all $N\ge N_{\rm b}$ and every bounded function
    $F$ of the spins in $K$.
  \end{enumerate}
  Then, with $\mu_{\beta_N}:=\mu^{\mathrm{Id}}_{\beta_N}$, for all
  continuous compactly supported $f_1,\dots,f_r:\R^2\to\R^4$ and
  $t\in\R^r$,
  \begin{equation}
   \mu_{\beta_N}\Bigl(e^{i\sum_\nu t_\nu\phi_N(f_\nu)}\Bigr)
   -\mu_{\beta_N}\Bigl(e^{i\sum_\nu t_\nu\phi_N(f_\nu\circ O_+^2)}\Bigr)
   \longrightarrow0\qquad(N\to\infty).
   \label{traj:eq-rotation}
  \end{equation}
  Suppose moreover that, under $\mu_{\beta_N}$, the joint law of every
  finite family $(\phi_N(f_\nu))_\nu$ of such fields converges as
  $N\to\infty$. Then the limiting joint laws are invariant under $O_+^2$:
  the limit law of $(\phi_N(f_\nu\circ O_+^2))_\nu$ equals that of
  $(\phi_N(f_\nu))_\nu$.
\end{enumerate}
Hypothesis (a) is provided by
Lemma~\ref{lem:moment-majorants}\ref{hier:mm-tilted}, transferred to the
present convention by the factor of~\ref{hier:I-products} as explained
before the proposition; hypothesis (b) by
Lemma~\ref{lem:tilted-periods}\,(iii), which rests on
Theorem~\ref{thm:volume}; and the convergence in (ii) by
Theorem~\ref{thm:hierarchy}\ref{hier:th-conv}.
Corollary~\ref{cor:symmetries} deduces invariance under all rotations,
because the powers of $O_+^2$ are dense in the rotation group.
\end{proposition}

\begin{proof}
\emph{Part (i).} The proof has three steps: cell tests at a fixed layer,
approximation of continuous tests, and characteristic functions.

\emph{Step 1: cell tests.} Fix $j$ and let $N>j+1$. The type-$+$ run of
the first regulator and the type-$-$ run of the second have depth $N$ and
the same bare offset $s$, so
$(s+\mathcal T_-)-(s+\mathcal T_+)=0$ by
Proposition~\ref{prop:inclined-canonical}. After their first steps they
are compared in the common coordinates of the coinciding block lattices.
Corollary~\ref{cor:source-matching}(iii), applied on the layer-$j$ period
$\mathbb T_{(j)}$ with $N_{1,n}=N_{2,n}=n$, gives
\[
 \sup_{w\in\mathbb D(\mathbb T_{(j)})}
 \bigl|\mathcal G^{(1)}_{j,N}(w)-\mathcal G^{(2)}_{j,N}(w)\bigr|
 \longrightarrow0\qquad(N\to\infty),
\]
where $\mathcal G^{(i)}_{j,N}$ is the generating function
\eqref{traj:eq-generating} of the $i$-th regulator on $\mathbb T_{(j)}$.
For
cell sources $\zeta$, the definition \eqref{traj:eq-multiplier} gives
\[
 \E^{(i)}_{\mathbb T,N}\exp\Bigl(\sum_Y\zeta_Y\cdot\phi_N(\one_Y)\Bigr)
 =\mathcal G^{(i)}_{j,N}(\mathcal M_{j,N}\zeta),
\]
where $\phi_N(\one_Y)=B_Na_N^2\sum_xq_x$, the sum running over the cell of
$Y$, and $\mathcal M_{j,N}:=\mathcal M^\pm_{j,N}$ is the same for $i=1,2$
by \eqref{traj:eq-multiplier-bound}. Since
$0<\mathcal M_{j,N}\le\bar{\mathcal M}_j$, Lemma~\ref{lem:bounded-multiplier}
with $J=\mathbb T_{(j)}$ and $r=1$ shows that every Taylor coefficient in $\zeta$ of the difference
of the two left sides tends to zero. Up to multinomial factors these
coefficients are the joint moments of the cell sums $\phi_N(\one_Y)$. For
a function $f$ on $\mathbb T$ let $f^{(j)}$ be the function equal to
$f(c_Y)$ on the cell of $Y$, where $c_Y$ is the position of $Y$. Since
$\mathbb T_{(j)}$ is finite and $|f(c_Y)|\le\|f\|_\infty$, it follows that
\begin{equation}
 \E^{(1)}_{\mathbb T,N}\Bigl[\prod_k\phi^{a_k}_N(f_k^{(j)})\Bigr]
 -\E^{(2)}_{\mathbb T,N}\Bigl[\prod_k\phi^{a_k}_N(f_k^{(j)})\Bigr]
 \longrightarrow0\qquad(N\to\infty).
 \label{traj:eq-cell-moments}
\end{equation}

\emph{Step 2: continuous tests.} Let $\varpi$ be a common modulus of
continuity of $f_1,\dots,f_n$, and put $F:=\max_k\|f_k\|_\infty$. By the
choice of the block lattices, $|f_k(x)-f_k^{(j)}(x)|\le\varpi(5L^{-j})$ at
every microscopic site $x$ of either regulator. Replace one factor at a
time:
\[
 \prod_kf_k(x_k)-\prod_kf^{(j)}_k(x_k)
 =\sum_{k=1}^n\Bigl(\prod_{l<k}f^{(j)}_l(x_l)\Bigr)
   \bigl(f_k(x_k)-f^{(j)}_k(x_k)\bigr)
   \Bigl(\prod_{l>k}f_l(x_l)\Bigr).
\]
Integrating against the nonnegative measure $S^{(i),\boldsymbol a}_{n,N}$ and
using (a), for $i=1,2$ and $N\ge N_0(n)$,
\begin{equation}
 \Bigl|\E^{(i)}_{\mathbb T,N}\Bigl[\prod_k\phi^{a_k}_N(f_k)\Bigr]
   -\E^{(i)}_{\mathbb T,N}\Bigl[\prod_k\phi^{a_k}_N(f^{(j)}_k)\Bigr]\Bigr|
 \le n\,\varpi(5L^{-j})\,F^{n-1}C_{\mathbb T}^n\,n!.
 \label{traj:eq-cell-approx}
\end{equation}
By \eqref{traj:eq-cell-moments} and \eqref{traj:eq-cell-approx}, the upper
limit as $N\to\infty$ of the absolute value of the left side of
\eqref{traj:eq-tilted-moments} is at most
$2n\varpi(5L^{-j})F^{n-1}C_{\mathbb T}^nn!$. Letting $j\to\infty$ proves
\eqref{traj:eq-tilted-moments}.

\emph{Step 3: characteristic functions.} Let $X^{(i)}_N$ be the random
vector $(\phi_N(f_\nu))_{\nu\le r}$ under $\E^{(i)}_{\mathbb T,N}$. Since
$\phi_N(f)=\sum_a\phi^a_N(f^a)$, \eqref{traj:eq-tilted-moments} shows that
all joint moments of $X^{(1)}_N$ and $X^{(2)}_N$ have vanishing
differences. The moment bounds are uniform in $N$ only at each fixed order,
so we argue as in Step~3 of the proof of Theorem~\ref{thm:hierarchy}. We
may take $N_0(n)$ nondecreasing in $n$. Let $u\in\R^r$ and
$g:=\sum_\nu u_\nu f_\nu$. For $m\ge1$ and $N\ge N_0(2m)$, positivity and
(a) give
$\E^{(i)}_{\mathbb T,N}(u\cdot X^{(i)}_N)^{2m}\le(4\|g\|_\infty C_{\mathbb T})^{2m}(2m)!$.
The Cauchy--Schwarz inequality and $(2m)!\,(2m+2)!\le2((2m+1)!)^2$ give
the odd moments, so that for every $p\ge1$
\begin{equation}
 \E^{(i)}_{\mathbb T,N}|u\cdot X^{(i)}_N|^p
 \le\sqrt2\,(4\|g\|_\infty C_{\mathbb T})^p\,p!
 \qquad(N\ge N_0(p+1)).
 \label{traj:eq-tilted-factorial}
\end{equation}
At fixed $N$ each $X^{(i)}_N$ is bounded, because $\mathbb T$ carries
finitely many spins. Hence, by \eqref{traj:eq-tilted-factorial} at each
fixed order, the laws of $X^{(i)}_N$, $N\ge1$, are tight, and every
polynomial in the coordinates of $X^{(i)}_N$ is uniformly integrable.
Suppose that the difference of the characteristic functions at some $t$
does not tend to zero. Along a subsequence it stays away from zero. Along
a further subsequence both $X^{(1)}_N$ and $X^{(2)}_N$ converge in law,
and then all their joint moments converge. The two limit laws therefore
have equal joint moments. By Fatou's lemma their projections $u\cdot X$
satisfy the bounds \eqref{traj:eq-tilted-factorial} for all $p$, so each
$u\cdot X$ has an exponential moment in a neighborhood of the origin, and
its law is determined by its moments. Hence the projections of the two
limit laws coincide for every $u$, and by the Cram\'er--Wold device the
two limit laws are equal. This contradicts the choice of the
subsequence.

\emph{Part (ii).} Let $f_1,\dots,f_r$ have support in a compact set $K$,
let $K_1$ be the closed $1$-neighborhood of $K$, let $k\ge k_0(K_1)$ be so
large that $K_1$ lies in a fundamental domain of $\mathbb T_k$, and take
$N\ge\max(N_{\rm b},N_0(k,2))$ so large that $|\tau_N|\le1$. Put $\mathcal E_N(f):=\exp(i\sum_\nu t_\nu\phi_N(f_\nu))$;
it has modulus one whatever the size of $B_N$. We compare four
expectations of $\mathcal E_N(f)$.
\begin{enumerate}
\item By (b) for $\cO=\mathrm{Id}$,
  $|\mu_{\beta_N}(\mathcal E_N(f))-\E^{(1)}_{\mathbb T_k,N}(\mathcal E_N(f))|\le Ce^{-c2^k}$.
\item By part~(i) on $\mathbb T_k$,
  $\E^{(1)}_{\mathbb T_k,N}(\mathcal E_N(f))-\E^{(2)}_{\mathbb T_k,N}(\mathcal E_N(f))\to0$.
\item The state of the $(O_+^2,\tau_N)$-regulator on $\mathbb T_k$ is the
  translate by $\tau_N$ of that of the $(O_+^2,0)$-regulator, so
  $\E^{(2)}_{\mathbb T_k,N}(\mathcal E_N(f))=\E^{O_+^2}_{\mathbb T_k,N}(\mathcal E_N(f(\cdot+\tau_N)))$.
  Since $|e^{ia}-e^{ib}|\le|a-b|$, this differs from
  $\E^{O_+^2}_{\mathbb T_k,N}(\mathcal E_N(f))$ by at most
  $\sum_\nu|t_\nu|\,\E^{O_+^2}_{\mathbb T_k,N}|\phi_N(f_\nu(\cdot+\tau_N)-f_\nu)|$.
  The total masses of the moment measures of the $(O_+^2,0)$-regulator
  are those of the $(O_+^2,\tau_N)$-regulator, so
  \eqref{traj:eq-tilted-factorial} with $p=1$ on $\mathbb T_k$ gives
  $\E|\phi_N(g)|\le4\sqrt2\,C_{\mathbb T_k}\|g\|_\infty$. Hence this tends
  to zero by the uniform continuity of $f_\nu$ and $|\tau_N|\to0$.
\item By (b) for $\cO=O_+^2$,
  $|\E^{O_+^2}_{\mathbb T_k,N}(\mathcal E_N(f))-\mu^{O_+^2}_{\beta_N}(\mathcal E_N(f))|\le Ce^{-c2^k}$.
\end{enumerate}
The $(O_+^2,0)$-regulator is the image of the $(\mathrm{Id},0)$-regulator
under $x\mapsto O_+^2x$, so
$\mu^{O_+^2}_{\beta_N}(\mathcal E_N(f))=\mu_{\beta_N}(\mathcal E_N(f\circ O_+^2))$.
Combining the four comparisons, the upper limit of the absolute value of
the left side of \eqref{traj:eq-rotation} is at most $2Ce^{-c2^k}$, and
letting $k\to\infty$ proves \eqref{traj:eq-rotation}.

Assume now the convergence in (ii). The tests $f_\nu\circ O_+^2$ are
again continuous with compact support, so the laws of
$(\phi_N(f_\nu\circ O_+^2))_\nu$ converge as well. By
\eqref{traj:eq-rotation} the characteristic functions of the two limit
laws coincide at every $t\in\R^r$. Hence the two limit laws are equal,
which is the asserted invariance under $O_+^2$.
\end{proof}

\subsection{Symmetries and reflection positivity}\label{hier:subsec:symmetries}

We write $\phi$ for the limiting fields at offset $s$ and $\E$ for
expectations of polynomials in them, computed from $F_s$. As in
Lemma~\ref{lem:link-RP}, $\theta(x^0,x^1)=(-x^0,x^1)$ is the time
reflection, and $(\mathscr Rf)(x)=f(\theta x)$ is the linear reflection of
tests. The antilinear reflection $\Theta$ acts on polynomials in the
fields as the antilinear multiplicative map with
$\Theta\phi^a(f)=\phi^a(\overline{\mathscr Rf})$; thus $\Theta$ conjugates
the coefficients and the tests and reflects the tests. For $\pi$ a
permutation of
$\{1,\dots,n\}$ write $(F\circ\pi)(x)=F(x_{\pi(1)},\dots,x_{\pi(n)})$ and
$\boldsymbol a\circ\pi=(a_{\pi(1)},\dots,a_{\pi(n)})$; for a
map $E$ of $\R^2$ write $E^{\times n}(x)=(Ex_1,\dots,Ex_n)$.

\begin{corollary}[Symmetries and reflection positivity]\label{cor:symmetries}
For every $s\in I$ the hierarchy $F_s$ has the following properties.
\begin{enumerate}[label=\textup{(\alph*)}]
\item\label{hier:sym-perm} \emph{Permutations and reality.} Each
$F_s^{n,\boldsymbol a}$ is a nonnegative measure, and
$F_s^{n,\boldsymbol a\circ\pi^{-1}}(F\circ\pi)=F_s^{n,\boldsymbol a}(F)$
for every permutation $\pi$.
\item\label{hier:sym-internal} \emph{Internal symmetry.} For $g\in O(4)$
and tests $f_1,\dots,f_n$, the vectors $(\phi(gf_1),\dots,\phi(gf_n))$ and
$(\phi(f_1),\dots,\phi(f_n))$ have the same law. In particular
$\E\phi^a(f)=0$ and
$\E[\phi^a(f)\phi^b(h)]=\delta^{ab}
\E[\phi^1(f)\phi^1(h)]$.
\item\label{hier:sym-euclid} \emph{Euclidean invariance.} For every
Euclidean motion $E$ of $\R^2$ and every Schwartz test $F$,
$F_s^{n,\boldsymbol a}(F\circ E^{\times n})=F_s^{n,\boldsymbol a}(F)$.
\item\label{hier:sym-RP} \emph{Reflection positivity.} For every
polynomial $\mathcal P$ in finitely many fields $\phi^a(f)$ with
$f\in C^\infty_{\rm c}(\R^2;\C)$ supported in $\{x^0>0\}$,
$\E[(\Theta\mathcal P)\mathcal P]\ge0$. By continuity this extends to the
Osterwalder--Schrader positivity condition on finite sequences of
component-valued tests in $\Sch_+((\R^2)^n)$, the Schwartz functions
supported in $\{0<x_1^0<\dots<x_n^0\}$.
\end{enumerate}
\end{corollary}

\begin{proof}
\ref{hier:sym-perm} Positivity holds by Theorem~\ref{thm:hierarchy}. The
permutation identity holds for every cutoff measure
\eqref{hier:eq:moment-measure}: relabeling the summation variables by
$y_i=x_{\pi(i)}$ changes the component $a_{\pi^{-1}(i)}$ at $x_i$
into the component $a_k$ at $y_k$, where $k=\pi^{-1}(i)$.
The identity passes to the limit.

\ref{hier:sym-internal} The Gibbs weight depends only on the products
$q_x\cdot q_y$ and $\omega$ is $O(4)$-invariant, so the plane state is
invariant under $q\mapsto g^{-1}q$. Since $\phi_{N,s}(gf)(q)=
\phi_{N,s}(f)(g^{-1}q)$, the cutoff vectors have the same law, and so do
their limits by Theorem~\ref{thm:hierarchy}\ref{hier:th-conv}. Taking
$g=-\one$ and the permutation and sign matrices gives the two identities.

\ref{hier:sym-euclid} \emph{Translations.} The plane state is invariant
under the lattice translations, so $S^{\boldsymbol a}_{n,N,s}$ is
invariant under translations of all arguments by vectors of $a_N\Z^2$.
Given $v\in\R^2$ choose $v_N\in a_N\Z^2$ with $|v-v_N|\le a_N$. For a
continuous compactly supported $F$, the functions $F(\cdot+v)$ and
$F(\cdot+v_N)$ differ uniformly by at most the modulus of continuity of
$F$ at $\sqrt2a_N$, with supports in a fixed compact set; by
\eqref{hier:eq:unit-box} the corresponding values of
$S^{\boldsymbol a}_{n,N,s}$ differ by $o(1)$. Passing to the limit,
$F_s^{n,\boldsymbol a}$ is translation invariant on continuous
compactly supported tests, and hence, by \eqref{hier:eq:growth}, on
Schwartz tests. \emph{Lattice symmetries.} The reflections
$(x^0,x^1)\mapsto(-x^0,x^1)$ and $(x^0,x^1)\mapsto(x^0,-x^1)$ and the
quarter turn of $\Z^2$ leave the plane state invariant and commute with
$x\mapsto a_Nx$, so $F_s$ is invariant under them.

\emph{Rotations.} Let $R_\varphi$ be the rotation by $\varphi$, so that
$O_+^2=R_{2\thetastar}$. At offset $s$ and depth $N$ consider two
blockings of the same microscopic model: the standard lattice with
inclined first step $O_+$, and the lattice rotated by $O_+^2$ with
inclined first step $O_-$. Their coarse lattices coincide after the first
step, because $O_+^2O_-=O_+$, and their compensated offsets agree because
$\cT_+=\cT_-$. In the ordinary mesh $a_{r,N}$ and normalization
$B_{r,N,s}$, the first blocking computes the fields $\phi_{N,s}(f)$ and
the second the fields $\phi_{N,s}(f\circ R_{2\thetastar})$. This is the
setting of Proposition~\ref{prop:tilted-comparison}, on the tori
$\mathbb T_k$ of side $5M_k$, $M_k=2^k\Mref$, which are the tilted tori
$T^\pm_{N,M_k}$ in the ordinary embedding. The hypotheses of that
proposition are supplied as follows.
\begin{itemize}
\item Hypothesis~(a), the moment bounds on each fixed tilted torus, is
Lemma~\ref{lem:moment-majorants}\ref{hier:mm-tilted}, converted to the
ordinary mesh and normalization by the factor $25B_{r,N,s}/B_{\pm,N,s}$,
which is bounded by~\ref{hier:I-products}. The resulting constant
$C_{\mathbb T_k}$ does not depend on $n$, and the bounds hold uniformly in
$N\ge N_1(k,n)$ at each order $n$.
\item Hypothesis~(b), the volume comparison on tilted tori for every
bounded function of the spins in a compact set, is
Lemma~\ref{lem:tilted-periods}(iii), with $C=1$, $c=\log2$ and
$N_{\rm b}=K_0$; for characteristic functions of the fields it
is~\ref{hier:I-volume}.
\item The convergence of the plane laws assumed in part~(ii) of the
proposition is Theorem~\ref{thm:hierarchy}\ref{hier:th-conv}.
\end{itemize}
Part~(ii) of the proposition therefore shows that, for continuous
compactly supported tests $f_\nu$, the limit laws of
$(\phi_{N,s}(f_\nu\circ R_{2\thetastar}))_\nu$ and of
$(\phi_{N,s}(f_\nu))_\nu$ coincide. By
Theorem~\ref{thm:hierarchy}\ref{hier:th-conv} these laws have the limits
of the cutoff moments as their moments, and these limits are given by
$F_s$. Hence
\[
 F_s^{n,\boldsymbol a}\bigl(F\circ R_{2\thetastar}^{\times n}\bigr)
 =F_s^{n,\boldsymbol a}(F)
\]
for products $F$ of real continuous compactly supported functions. By
the Stone--Weierstrass theorem and the mass bounds~\eqref{hier:eq:unit-box}
this identity holds for every continuous compactly supported $F$, and
by~\eqref{hier:eq:growth} for every Schwartz test $F$.

The number $\thetastar/\pi$ is irrational: otherwise $e^{i\thetastar}$
would be a root of unity, and $e^{i\thetastar}+e^{-i\thetastar}=6/5$ would
be a rational algebraic integer, hence an integer. So the powers of
$R_{2\thetastar}$ are dense in $SO(2)$. Rotations act continuously on
$\Sch((\R^2)^n)$ and $F_s^{n,\boldsymbol a}$ is continuous there by
\eqref{hier:eq:growth}, so $F_s$ is invariant under all rotations.
Together with translations and the reflection this is invariance under
all Euclidean motions.

\ref{hier:sym-RP} Let all tests of $\mathcal P$ be supported in
$\{x^0\ge\delta\}$ with $\delta>0$, and let $\mathcal P_N$ be the same
polynomial in the cutoff fields $\phi_{N,s}$. For $a_N<\delta$,
$\mathcal P_N$ is a bounded function of finitely many spins in the
half-plane $\{x^0\ge1\}$ of $\Z^2$. The lattice row $x^0=0$ is mapped to
physical time zero, and $\theta(a_Nx)=a_N\theta x$, where on the right
$\theta$ is the site reflection of Lemma~\ref{lem:link-RP}. Hence the
antilinear lattice reflection $\Theta$ of that lemma satisfies
$\Theta\phi_{N,s}(f)=\phi_{N,s}(\overline{\mathscr Rf})$, so
$\Theta(\mathcal P_N)=(\Theta\mathcal P)_N$, and
Lemma~\ref{lem:link-RP}(i) gives
$\E_{N,s}[(\Theta\mathcal P)_N\mathcal P_N]\ge0$. The left side is a
finite linear combination of moments of smeared fields with continuous
compactly supported tests, which converge by
Theorem~\ref{thm:hierarchy}\ref{hier:th-conv}. The limit is
$\E[(\Theta\mathcal P)\mathcal P]\ge0$, jointly in all four components and
for arbitrary complex coefficients.

For the extension, let $f_n\in\Sch_+((\R^2)^n)$. Multiplying by the
cutoffs $\chi_\rho$ used in Step~5 of the proof of
Theorem~\ref{thm:hierarchy} gives approximants, converging in $\Sch$,
with compact support in the open ordered chamber. Each of these is a limit
in $\Sch$ of finite sums of products $h_1\otimes\dots\otimes h_n$ with
$h_k\in C^\infty_{\rm c}(\R^2)$ supported in disjoint, ordered,
positive time intervals; the elementary construction (a partition of
unity subordinate to product boxes, followed by Fourier expansion) is
written out in Step~3 of the proof of
Proposition~\ref{prop:reconstruction}. For such sums the
Osterwalder--Schrader form equals $\E[(\Theta\mathcal P)\mathcal P]$ for a
polynomial $\mathcal P$ as above, and the form is continuous on $\Sch$ by
\eqref{hier:eq:growth}.
\end{proof}

Corollary~\ref{cor:symmetries}, Theorem~\ref{thm:hierarchy},
Lemma~\ref{lem:moment-majorants} and Corollary~\ref{hier:two-cell} are the
inputs of Section~\ref{sec:os}.
\providecommand{\mathscr}{\mathcal}

\section{Reconstruction, mass gap and non-Gaussianity}\label{sec:os}

Fix an offset $s\in I$ and let $F_s$ be the hierarchy of
Theorem~\ref{thm:hierarchy}. In this section we verify the hypotheses of
the Osterwalder--Schrader reconstruction theorem for $F_s$, prove that the
reconstructed Hamiltonian has a positive gap on the whole vacuum
complement, and show that the theory is not Gaussian. As explained at the
beginning of Section~\ref{sec:hierarchy}, the arguments follow
\Ccite{\S11}, except that the gap is obtained from R's lattice full gap
through Lemma~\ref{lem:gap-transfer}, which follows \Rcite{Prop.~11.1}.
Section~\ref{sec:canonical} transfers all conclusions to the canonically
normalized theory.

We keep the notation introduced before Corollary~\ref{cor:symmetries}:
$\phi$ denotes the limiting fields at offset $s$, $\E$ the expectation of
polynomials in them computed from $F_s$, $\theta$ the time reflection,
$\mathscr R$ the linear reflection of tests, and $\Theta$ the antilinear
reflection of polynomials. For $t\in\R$ let $(\tau_tf)(x)=f(x^0-t,x^1)$,
and let $\tau_t$ act on polynomials by translating all tests. Covariances
are bilinear, for the limiting fields and for the lattice states alike:
$\Cov(\mathcal F,\mathcal G)=\E[\mathcal F\mathcal G]-\E[\mathcal F]\,
\E[\mathcal G]$ for complex $\mathcal F$ and $\mathcal G$; conjugations
are written explicitly.

\subsection{The lattice reflection space and the full gap of \texorpdfstring{\cite{OpenAI_R}}{[R]}}\label{os:subsec:lattice}

R's full gap $m_{\rm lat}(\beta)$ is defined in~\eqref{eq:full-gap}
through the Osterwalder--Schrader space $\mathcal H_\beta$ of the plane
state, its vacuum $\Omega_\beta$ and its transfer operator $T_\beta$
(Section~\ref{subsec:model}; \Rcite{eq.~(1.2)}, \Rcite{\S3.12.2}). The
next lemma records the transfer identity that we use, and proves the
properties of $T_\beta$ from Lemma~\ref{lem:link-RP}. Let $e_0=(1,0)$ and
let $\tau$ act on functions of the spins by
$(\tau F)(q)=F\bigl((q_{x+e_0})_x\bigr)$, so that $\tau F$ depends on the
spins at the sites $x+e_0$ if $F$ depends on those at $x$.

\begin{lemma}[Lattice reflection space]\label{os:lem:lattice-space}
Let $\beta>0$, and let $\mathcal A_+$ be the algebra of bounded measurable
functions of finitely many spins in the half-plane
$\{x\in\Z^2:x^0\ge0\}$. Let $\mathcal H_\beta$ and $\Omega_\beta=[1]$ be
as in Section~\ref{subsec:model}, built with the site reflection: $[F]$ is
the class of $F\in\mathcal A_+$ for the form
$\langle F,G\rangle=\E_{\mu_\beta}[(\Theta F)G]$, which is positive
semidefinite on $\mathcal A_+$. Then $\tau$ induces the positive
self-adjoint contraction $T_\beta$ on $\mathcal H_\beta$, with
$T_\beta\Omega_\beta=\Omega_\beta$ and
\begin{equation}\label{os:eq:transfer}
 \bigl\langle[F],T_\beta^n[G]\bigr\rangle
 =\E_{\mu_\beta}\bigl[(\Theta F)(\tau^nG)\bigr],
 \qquad F,G\in\mathcal A_+,\ n\ge0 .
\end{equation}
\end{lemma}

\begin{proof}
Positivity of the form is Lemma~\ref{lem:link-RP}(i) for the plane state.
The map $\tau$ preserves $\mathcal A_+$. By translation invariance of
$\mu_\beta$ and the identity $\tau^{-1}\Theta=\Theta\tau$ of maps on
functions, $\langle F,\tau G\rangle=\langle\tau F,G\rangle$. Put
$a_n=\langle\tau^nF,\tau^nF\rangle=\langle F,\tau^{2n}F\rangle$. Then
$a_n\le\norm F_\infty^2$, and the Cauchy--Schwarz inequality for the
semidefinite form gives
$a_n^2=\langle\tau^{n-1}F,\tau^{n+1}F\rangle^2\le a_{n-1}a_{n+1}$. If
$a_0=0$ this gives $a_1=0$, so $\tau$ preserves the null space. If
$a_0>0$ and $a_1>a_0$, then $a_{n+1}/a_n\ge a_1/a_0>1$ for all $n$, and
$a_n$ would be unbounded. Hence $\norm{\tau F}\le\norm F$, and $\tau$
extends to a self-adjoint contraction $T_\beta$, with $T_\beta\Omega_\beta=
\Omega_\beta$ and \eqref{os:eq:transfer}. For positivity, let $\Theta'$ be
the antilinear link reflection of Lemma~\ref{lem:link-RP}; then
$\Theta'\tau=\Theta$ as maps on functions, so with $G=\tau F$, which
depends on spins in $\{x^0\ge1\}$,
\[
 \langle F,\tau F\rangle=\E_{\mu_\beta}[(\Theta F)(\tau F)]
 =\E_{\mu_\beta}[(\Theta'G)G]\ge0
\]
by Lemma~\ref{lem:link-RP}(ii). Thus $T_\beta\ge0$.
\end{proof}

The full gap controls every bounded observable. If $F$ and $G$ are bounded
measurable functions of finitely many spins, $F$ depending on the rows
$x^0\le t$ and $G$ on the rows $x^0\ge t+d$ with $d\ge0$, then
\begin{equation}\label{os:eq:slab}
 |\Cov_{\mu_\beta}(F,G)|\le\norm F_\infty\norm G_\infty
 e^{-m_{\rm lat}(\beta)d}
\end{equation}
\Rcite{eq.~(10.5)}. Indeed, by translation invariance we may take $t=0$.
Put $A=\Theta F$ and $B=\tau^{-d}G$, both in $\mathcal A_+$. By
\eqref{os:eq:transfer}, $\langle[A],T_\beta^d[B]\rangle=\E[FG]$, and
$\langle\Omega_\beta,[A]\rangle=\overline{\E F}$,
$\langle\Omega_\beta,[B]\rangle=\E G$. Hence $\Cov(F,G)=\langle u,T_\beta^d
v\rangle$ with $u,v$ the projections of $[A],[B]$ on
$\Omega_\beta^\perp$, which $T_\beta$ preserves. Finally
$\norm u^2\le\norm{[A]}^2=\E[F\,\Theta F]\le\E|F|^2\le
\norm F_\infty^2$ by the Cauchy--Schwarz inequality and reflection
invariance of $\mu_\beta$, and similarly for $v$.

R's two-sided bound gives a uniform physical gap along every family of
bounded offsets, not only along R's shooting family.

\begin{lemma}[Uniform lattice gap along bounded offsets]\label{os:lem:offset-gap}
Let $c,C,\beta_0$ be the constants of Theorem~\ref{thm:R-gap}, and for
$s\in I_+$ put
\begin{equation}\label{os:eq:m-gap}
 m_{\rm gap}(s)=c\sqrt H\,e^{-\pi(H+s)} .
\end{equation}
There is $N_2$ such that for all $N\ge N_2$ and $s\in I_+$
\begin{equation}\label{os:eq:offset-gap}
 m_{\rm gap}(s)\Bigl(\frac{\beta_{N,s}}{H_N}\Bigr)^{1/2}
 \le\frac{m_{\rm lat}(\beta_{N,s})}{a_N}
 \le\frac Cc\,m_{\rm gap}(s)\Bigl(\frac{\beta_{N,s}}{H_N}\Bigr)^{1/2},
 \qquad a_N=L^{-N},
\end{equation}
and $\beta_{N,s}/H_N\to1$ uniformly in $s\in I_+$. In particular $\liminf_im_{\rm lat}(\beta_{N_i,s_i})/a_{N_i}\ge m_{\rm gap}(s)$
whenever $N_i\to\infty$ and $s_i\to s$.
\end{lemma}

\begin{proof}
Recall $H_N=H+\gamma N$ with $\gamma=(\log L)/\pi$ and
$\vartheta_N=H_N+(2\pi)^{-1}\log(H_N/H)$, so
$\pi\beta_{N,s}=\pi H+N\log L+\frac12\log(H_N/H)+\pi s$. Therefore
\[
 \frac{\sqrt{\beta_{N,s}}\,e^{-\pi\beta_{N,s}}}{a_N}
 =\sqrt H\,e^{-\pi(H+s)}\Bigl(\frac{\beta_{N,s}}{H_N}\Bigr)^{1/2},
 \qquad
 \Bigl|\frac{\beta_{N,s}}{H_N}-1\Bigr|
 \le\frac{(2\pi)^{-1}\log(H_N/H)+\bar s+|d|}{H_N}\longrightarrow0
\]
uniformly in $s\in I_+$. Since $\beta_{N,s}\ge H_N-\bar s-|d|\ge\beta_0$ for
$N$ large, Theorem~\ref{thm:R-gap} applies and gives
\eqref{os:eq:offset-gap}.
\end{proof}

The next lemma is \Rcite{Prop.~11.1} in the present notation. We include
the short proof.

\begin{lemma}[Transfer of a lattice gap]\label{lem:gap-transfer}
Let $a_i>0$ with $a_i\to0$. For each $i$ let $\mathcal H_i$ be a Hilbert
space with a unit vector $\Omega_i$ and a positive self-adjoint
contraction $T_i$ with $T_i\Omega_i=\Omega_i$ and
$\norm{T_i|_{\Omega_i^\perp}}\le e^{-a_im_i}$, where
$\liminf_im_i\ge m>0$. Let $\mathcal H$ be a Hilbert space with a
unit vector $\Omega$ and a self-adjoint operator $\HS\ge0$ with
$\HS\Omega=0$. Suppose that every $u$ in a dense subset $\mathcal D$ of
$\Omega^\perp$ has approximants $u_i\in\Omega_i^\perp$ with
$\norm{u_i}\to\norm u$, and that for each $t>0$ there are integers
$n_i(t)\ge0$ with $a_in_i(t)\to t$ and
\[
 \bigl\langle u_i,T_i^{n_i(t)}u_i\bigr\rangle\longrightarrow
 \bigl\langle u,e^{-t\HS}u\bigr\rangle .
\]
Then the spectrum of $\HS$ restricted to $\Omega^\perp$ lies in
$[m,\infty)$. In particular $\ker\HS=\C\Omega$.
\end{lemma}

\begin{proof}
Since $T_i$ is self-adjoint and fixes $\Omega_i$, it preserves
$\Omega_i^\perp$, so
$|\langle u_i,T_i^nu_i\rangle|\le e^{-a_im_in}\norm{u_i}^2$. Taking
$n=n_i(t)$ and letting $i\to\infty$, using
$\liminf_ia_in_i(t)m_i\ge m t$, gives
\[
 \bigl\langle u,e^{-t\HS}u\bigr\rangle\le e^{-m t}\norm u^2
 \qquad(u\in\mathcal D,\ t>0).
\]
Both sides are continuous in $u$, since $e^{-t\HS}$ is bounded, so the
inequality holds on $\Omega^\perp$. The subspace $\Omega^\perp$ reduces
$\HS$, because $\Omega$ is an eigenvector. Let $u\in\Omega^\perp$ and
let $\nu_u$ be its spectral measure for $\HS$. If $\nu_u([0,m'))>0$ for
some $m'<m$, then
\[
 e^{-tm'}\nu_u([0,m'))\le\int e^{-t\lambda}\,\dd\nu_u(\lambda)
 =\bigl\langle u,e^{-t\HS}u\bigr\rangle\le e^{-m t}\norm u^2
\]
for all $t>0$, which is false for large $t$. Hence the spectral projection
of $[0,m)$ vanishes on $\Omega^\perp$, which proves both
assertions.
\end{proof}

\subsection{Boundary strips and clustering}\label{os:subsec:clustering}

The next lemma, the $O(4)$ version of \Ccite{Lemma~10.4}, allows us to
evaluate the hierarchy on indicators of boxes, such as the terminal
cells, and to approximate them by smooth tests.

\begin{lemma}[Boundary strips]\label{lem:boundary-strips}
Fix $n\ge1$, $\boldsymbol a$, a bounded open set $K\subset\R^2$ and a
bounded axis rectangle $A$, and put
$E_\varepsilon=\{x\in K:\dist(x,\partial A)<\varepsilon\}$. There is
$C=C(n,K,A)$ such that
\begin{equation}\label{os:eq:strip}
 S^{\boldsymbol a}_{n,N,s}(E_\varepsilon\times K^{n-1})
 \le C(\varepsilon+a_N)
\end{equation}
for all $\varepsilon>0$, $N\ge N_0$ and $s\in I_+$, in the plane and on
the admitted axis tori (with $K$ and $A$ in a periodic chart). The same
holds with the strip in any one of the $n$ coordinates. Consequently,
for $s\in I$:
\begin{enumerate}[label=\textup{(\alph*)}]
\item\label{os:bs-limit} $F_s^{n,\boldsymbol a}(E_\varepsilon\times
K^{n-1})\le C\varepsilon$; in particular $F_s^{n,\boldsymbol a}$ gives
no mass to $(\partial A\cap K)\times K^{n-1}$;
\item\label{os:bs-conv} if $N_i\to\infty$ and $s_i\to s$ with
$s_i\in I_+$, and each of the bounded functions $h_1,\dots,h_n$ is either
continuous with compact support or the indicator of a bounded axis
rectangle, then
$S^{\boldsymbol a}_{n,N_i,s_i}(h_1\otimes\dots\otimes h_n)\to
F_s^{n,\boldsymbol a}(h_1\otimes\dots\otimes h_n)$. This remains true
if, at the cutoff, an indicator $\one_A$ is replaced by $\one_{A_i}$, where the
rectangles $A_i$ have sides converging to those of $A$.
\end{enumerate}
\end{lemma}

\begin{proof}
Choose a bounded box $D\supset K-K$. For a lattice site $x$ let
\[
 W_N(x)=\bigl(B_{N,s}a_N^2\bigr)^n
 \sum_{\substack{y_2,\dots,y_n\in\Z^2\\ a_Ny_l\in D}}
 \E\Bigl[q^{a_1}_x\prod_{l=2}^nq^{a_l}_{x+y_l}\Bigr],
\]
for $n=1$ the sum is absent. Every term is
nonnegative by Lemma~\ref{lem:moment-positivity}, and translation
invariance makes $W_N(x)=W_N$ independent of $x$. All $n$ normalization
factors $B_{N,s}a_N^2$ are included in $W_N$. For a fixed unit box $Q$, summing
the first insertion over the lattice points of $Q$ and using positivity
gives
\[
 \#(Q\cap a_N\Z^2)\,W_N\le S^{\boldsymbol a}_{n,N,s}
 \bigl(Q\times(Q+D)^{n-1}\bigr)\le C_1,
\]
where the last bound follows from \eqref{hier:eq:unit-box}, since $Q+D$ is
covered by a fixed number of unit boxes. As
$\#(Q\cap a_N\Z^2)\ge a_N^{-2}/4$ for $a_N\le1/2$, we get $W_N\le4C_1a_N^2$. If the
first insertion lies in $E_\varepsilon\subset K$, every choice of the other
insertions in $K$ is included in the sum defining $W_N$. Hence
\[
 S^{\boldsymbol a}_{n,N,s}(E_\varepsilon\times K^{n-1})
 \le4C_1a_N^2\,\#(E_\varepsilon\cap a_N\Z^2)
 \le4C_1\bigl|\{x\in K+[-1,1]^2:\dist(x,\partial A)<\varepsilon+2a_N\}\bigr|,
\]
and the area on the right is at most $C(\varepsilon+a_N)$ because
$\partial A$ consists of four segments. On a torus the same argument
applies with periodic evaluation of $x+y_l$; a fixed bounded box $D$
represents each site with a bounded multiplicity, which enters the
constant. Permutation symmetry
(Corollary~\ref{cor:symmetries}\ref{hier:sym-perm}, which holds at the
cutoff) moves the strip to any coordinate.

\ref{os:bs-limit} The set $E_\varepsilon\times K^{n-1}$ is open and
relatively compact, so its $F_s^{n,\boldsymbol a}$-mass is at most the
lower limit of its $S^{\boldsymbol a}_{n,N_i,s_i}$-masses, by
Theorem~\ref{thm:hierarchy}\ref{hier:th-conv}; \eqref{os:eq:strip} gives
the bound. Letting $\varepsilon\to0$ gives the second assertion.

\ref{os:bs-conv} Let $K$ contain the supports and let
$F_\infty\ge\max_k\norm{h_k}_\infty$. For each indicator $\one_A$ choose a
continuous $g$ with $0\le g\le1$ and $g=\one_A$ outside the
$\varepsilon$-neighborhood of $\partial A$. Replacing the factors one at
a time, using positivity of the measures and $|\one_A-g|\le\one_{E_\varepsilon}$,
the values at $h_1\otimes\dots\otimes h_n$ and at the product with every
indicator replaced differ by at most $nF_\infty^{n-1}C(\varepsilon+a_N)$
for the cutoff measures and by $nF_\infty^{n-1}C\varepsilon$ for
$F_s^{n,\boldsymbol a}$. The modified products are continuous with
compact support, so their values converge by
Theorem~\ref{thm:hierarchy}\ref{hier:th-conv}. Letting $\varepsilon\to0$
proves the convergence. If $\one_A$ is replaced by $\one_{A_i}$, the difference
$\one_{A_i}-\one_A$ is supported in the $\varepsilon_i$-neighborhood of
$\partial A$ with $\varepsilon_i\to0$, and \eqref{os:eq:strip} shows that
the effect vanishes.
\end{proof}

The next lemma is the $O(4)$ version of \Ccite{Prop.~11.2}. Its exponent is
independent of the polynomials; at the cutoff it comes from the lattice
full gap, through \eqref{os:eq:slab} and Lemma~\ref{os:lem:offset-gap}.

\begin{lemma}[Clustering]\label{lem:clustering}
Let $s\in I$. Let $\mathcal F$ and $\mathcal G$ be polynomials in finitely
many fields $\phi^a(f)$ with continuous compactly supported tests, the tests of $\mathcal F$ supported in $\{x^0\le t\}$ and those of
$\mathcal G$ in $\{x^0\ge t+r\}$, where $r\ge0$. Then
\begin{equation}\label{os:eq:clustering}
 |\Cov(\mathcal F,\mathcal G)|\le C_{\mathcal F,\mathcal G}\,
 e^{-m_{\rm gap}(s)r/2},
\end{equation}
where $m_{\rm gap}(s)$ is given by \eqref{os:eq:m-gap} and
$C_{\mathcal F,\mathcal G}$ depends on the degrees and coefficients of the
polynomials, on the sup norms of their tests and on the diameters of
their supports, but not on the positions of the supports. Moreover, for
every $a\in\R^2\setminus\{0\}$ and all component-valued Schwartz tests
$f$ on $(\R^2)^n$ and $g$ on $(\R^2)^m$,
\begin{equation}\label{os:eq:cluster-axiom}
 \lim_{\lambda\to\infty}\Bigl[S_{n+m}\bigl(f\otimes g(\cdot-\lambda a)\bigr)
 -S_n(f)\,S_m(g)\Bigr]=0,
\end{equation}
where $S_n(f)=\sum_{\boldsymbol a}F_s^{n,\boldsymbol a}
(f^{\boldsymbol a})$ and $g(\cdot-\lambda a)$ translates all $m$
arguments by $\lambda a$.
\end{lemma}

\begin{proof}
Split complex tests into real and imaginary parts. Let $X_{\nu,N}$ be the
real cutoff fields entering $\mathcal F$ and $\mathcal G$, at offsets
$s_N\to s$ (for instance $s_N=s$). By
Lemma~\ref{lem:moment-majorants}\ref{hier:mm-exponential} there is
$\varepsilon>0$ with
$\sup_N\E\exp(\varepsilon\sum_\nu|X_{\nu,N}|)<\infty$, uniformly under
translations of the tests. For $M\ge1$ let $\mathcal F_{N,M}$ and
$\mathcal G_{N,M}$ be obtained by replacing each $X_{\nu,N}$ by its clamp
$\max(-M,\min(X_{\nu,N},M))$. If $\mathcal F$ and $\mathcal G$ have
degrees $d_{\mathcal F}$ and $d_{\mathcal G}$, then
$\norm{\mathcal F_{N,M}}_\infty\le C(1+M)^{d_{\mathcal F}}$ and
$\norm{\mathcal G_{N,M}}_\infty\le C(1+M)^{d_{\mathcal G}}$. The difference
$\mathcal F_N-\mathcal F_{N,M}$ vanishes unless $\sum_\nu|X_{\nu,N}|>M$, and
is bounded by a polynomial in $\sum_\nu|X_{\nu,N}|$; the exponential moment
absorbs the square of that polynomial and gives
$\norm{\mathcal F_N-\mathcal F_{N,M}}_{L^2}\le Ce^{-\varepsilon M/4}$,
with uniformly bounded $L^2$ norms of $\mathcal F_N$; the same holds for
$\mathcal G$. By the Cauchy--Schwarz inequality, replacing the variables
by their clamps changes the covariance by at most $Ce^{-\varepsilon M/4}$.

The clamped polynomials are bounded functions of the spins in the lattice
rows $x^0\le t/a_N+1$ and $x^0\ge(t+r)/a_N-1$, respectively. By
\eqref{os:eq:slab} and Lemma~\ref{os:lem:offset-gap},
\[
 |\Cov(\mathcal F_N,\mathcal G_N)|
 \le C(1+M)^{d_{\mathcal F}+d_{\mathcal G}}
 e^{-m_{\rm gap}(s_N)(\beta_{N,s_N}/H_N)^{1/2}(r-2a_N)}+Ce^{-\varepsilon M/4}.
\]
Let $N\to\infty$ at fixed $M$ and $r$; the left side converges to
$\Cov(\mathcal F,\mathcal G)$ by Theorem~\ref{thm:hierarchy}\ref{hier:th-conv}.
Then choose $M=1+r^2$: both terms are bounded by a constant times
$e^{-m_{\rm gap}(s)r/2}$. All constants depend on the tests only through the
quantities listed in the statement.

For \eqref{os:eq:cluster-axiom}, first let $f$ and $g$ be finite sums of
products of compactly supported continuous one-variable tests. Rotating
all arguments by the rotation that takes $a/|a|$ to $e_0$, which leaves
$F_s$ unchanged by Corollary~\ref{cor:symmetries}\ref{hier:sym-euclid},
reduces the claim to $a=|a|e_0$, and then \eqref{os:eq:clustering}
applies with $r=\lambda|a|-C$. The rotated tests have the same sup norms
and support diameters, so the constants do not depend on the direction.
For general Schwartz tests, approximate $f$ and $g$ in $\Sch$ by such
sums. By \eqref{hier:eq:growth}, with weights centered at $0$ for the
arguments of $f$ and at $\lambda a$ for those of $g$, the approximation
errors in both terms of \eqref{os:eq:cluster-axiom} are bounded uniformly
in $\lambda$. Approximating first and letting $\lambda\to\infty$ second
proves \eqref{os:eq:cluster-axiom}.
\end{proof}

\subsection{Reconstruction and the mass gap}\label{os:subsec:reconstruction}

We use the test spaces of Osterwalder and Schrader \cite{OS73,OS75}.
For $n\ge1$ let $\Sch_0((\R^2)^n)$ be the closed subspace of
$\Sch((\R^2)^n)$ of functions which vanish, together with all their
derivatives, on every pairwise coincidence diagonal $\{x_i=x_j\}$,
$i<j$. Let $\Sch_+((\R^2)^n)\subset\Sch_0((\R^2)^n)$ consist of the
functions with support in the ordered chamber
$\{0<x_1^0<\dots<x_n^0\}$, and let $\Sch_{0,>}((\R^2)^n)$ consist of the
functions in $\Sch_0((\R^2)^n)$ with support in $\{x_i^0>0$ for all
$i\}$; supports are closed sets contained in these open sets. Test
functions carry component indices, $f=(f^{\boldsymbol a})_{
\boldsymbol a\in\{1,\dots,4\}^n}$, and
$S_n(f)=\sum_{\boldsymbol a}F_s^{n,\boldsymbol a}(f^{\boldsymbol a})$,
$S_0=1$. For finite sequences $f=(f_n)$, $g=(g_n)$ the reflection form is
\begin{equation}\label{os:eq:reflection-form}
 \langle f,g\rangle=\sum_{n,m}S_{n+m}(\Theta f_n\otimes g_m),
 \qquad
 (\Theta f_n)^{\boldsymbol a}(x_1,\dots,x_n)
 =\overline{f_n^{\boldsymbol a^{\rm rev}}(\theta x_n,\dots,\theta x_1)},
\end{equation}
with $\boldsymbol a^{\rm rev}=(a_n,\dots,a_1)$. Thus the antilinear
reflection $\Theta$ of a test reverses the order of its arguments,
reflects them and conjugates. For products of one-variable tests whose
tensors belong to $\Sch_+$, the form
reduces to
$\langle[\mathcal F],[\mathcal G]\rangle=\E[(\Theta\mathcal F)\mathcal G]$,
where $\mathcal F,\mathcal G$ are the corresponding products with disjoint,
ordered, positive-time supports. Since the $S_n$ are defined on all Schwartz functions, the form
is defined, and continuous by \eqref{hier:eq:growth}, on sequences of
Schwartz functions.

\begin{proposition}[Reconstruction and mass gap]\label{prop:reconstruction}
Let $s\in I$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item\label{os:rec-OS} The Schwinger functions $S_n$ of $F_s$ satisfy the
hypotheses of the Osterwalder--Schrader theorem, Theorem~\ref{thm:OS},
for a Hermitian multiplet of four scalar fields. They therefore
reconstruct a tempered Wightman theory in $1+1$ dimensions: a Hilbert
space $\mathcal H$ with positive inner product, four local Hermitian
scalar fields, a unitary representation of the Poincar\'e group with the
spectrum condition, and a unique normalized invariant vacuum $\Omega$.
In the positive-time realization of $\mathcal H$, as the completion of
the sequences in $\Sch_+$ under \eqref{os:eq:reflection-form}, Euclidean
time translation is a strongly continuous semigroup
$e^{-t\HS_{\rm OS}}[f]=[\tau_tf]$, $t\ge0$, with $\HS_{\rm OS}\ge0$ and
$\HS_{\rm OS}\Omega=0$.
\item\label{os:rec-density} The vectors $[\mathcal F]-\E[\mathcal F]\,
\Omega$, where $\mathcal F$ is a finite sum of products
$\prod_{k=1}^n\phi^{a_k}(h_k)$ with $h_k\in C^\infty_{\rm c}(\R^2)$
supported in disjoint, ordered, positive time intervals, are dense in
$\Omega^\perp$. The reflection form is positive semidefinite on the
sequences in $\Sch_{0,>}$, and their completion is isometric to
$\mathcal H$.
\item\label{os:rec-gap} With $m_{\rm gap}(s)=c\sqrt H\,e^{-\pi(H+s)}$ as in
\eqref{os:eq:m-gap},
\[
 \HS_{\rm OS}\big|_{\Omega^\perp}\ge m_{\rm gap}(s)>0,
 \qquad \ker\HS_{\rm OS}=\C\Omega .
\]
\end{enumerate}
\end{proposition}

\begin{proof}
This is the $O(4)$ version of \Ccite{Props.~11.3 and~11.4}, except in
Step~4. The proof has four steps.

\emph{Step 1: the reconstruction hypotheses.} \emph{Linear growth.} By
\eqref{hier:eq:growth}, $|S_n(f)|\le4^nC^nn!\,|f|_{4n}$ for all
$f\in\Sch((\R^2)^n)$, where $|f|_p=\max_{\boldsymbol a}
|f^{\boldsymbol a}|_p$. Since $(4C)^n\le e^{4C}n!$, this gives
$|S_n(f)|\le e^{4C}(n!)^2|f|_{4n}$, which is the linear growth condition
of Theorem~\ref{thm:OS} (\cite[\S IV.1]{OS75}) with the factor $(n!)^2$
and seminorm order $4n$; it holds on all of $\Sch$, hence on $\Sch_0$. \emph{Euclidean
covariance} is Corollary~\ref{cor:symmetries}\ref{hier:sym-euclid}; the
fields are scalars, so the Euclidean group acts only on the arguments.
\emph{Reflection positivity} on $\Sch_+$ is
Corollary~\ref{cor:symmetries}\ref{hier:sym-RP}, jointly in the four
components. \emph{Symmetry} is
Corollary~\ref{cor:symmetries}\ref{hier:sym-perm}. \emph{Reality}: the
$F_s^{n,\boldsymbol a}$ are real measures, so
$\overline{S_n(f)}=S_n(\overline f)$; with the invariance under $\theta$ and
the permutation symmetry this gives
$\overline{S_n(f)}=S_n(\Theta f)$, the reality condition for Hermitian
fields.
\emph{Clustering} is \eqref{os:eq:cluster-axiom}. The theorem applies to a
finite multiplet of scalar fields; the sum over the $4^n$ component
arrays has been absorbed in the constant $e^{4C}$. This
proves~\ref{os:rec-OS};
uniqueness of the vacuum follows from clustering.

\emph{Step 2: equal-time sets are null.} Let $k\ge2$, $i\ne j$ and
$A_{ij}=\{x\in(\R^2)^k:x_i^0=x_j^0,\ x_i\ne x_j\}$. We show
$F_s^{k,\boldsymbol a}(A_{ij})=0$. Let $R_\varphi$ be the rotation by
$\varphi$ acting on all $k$ arguments, and $B_\rho$ the ball of radius
$\rho$ about $0$ in $(\R^2)^k$, which is invariant under $R_\varphi$ and
has finite $F_s^{k,\boldsymbol a}$-mass. Since the components are
internal indices, each $F_s^{k,\boldsymbol a}$ is invariant under
$R_\varphi$ (Corollary~\ref{cor:symmetries}\ref{hier:sym-euclid}). By
Tonelli's theorem
\[
 F_s^{k,\boldsymbol a}(A_{ij}\cap B_\rho)
 =\frac1{2\pi}\int_{B_\rho}\int_0^{2\pi}
 \one_{A_{ij}}(R_\varphi x)\,\dd\varphi\,
 \dd F_s^{k,\boldsymbol a}(x)=0,
\]
because for $x_i\ne x_j$ the time component of $R_\varphi(x_i-x_j)$
vanishes for exactly two values of $\varphi\in[0,2\pi)$, while for
$x_i=x_j$ the point $R_\varphi x$ is never in $A_{ij}$. Letting
$\rho\to\infty$ proves the claim.

\emph{Step 3: density.} We first treat $\Sch_+$. Let
$f\in\Sch_+((\R^2)^n)$ and let $\chi_\rho$ be the cutoffs of Step~5 of
the proof of Theorem~\ref{thm:hierarchy}. Then $f\chi_\rho\to f$ in
$\Sch$, and $f\chi_\rho$ has compact support in the open chamber
$\{0<x_1^0<\dots<x_n^0\}$; by continuity of the reflection form,
$[f\chi_\rho]\to[f]$ in $\mathcal H$. Now let $f$ be smooth with compact
support $K$ in the open chamber. Each $x\in K$ has a neighborhood
$B_1\times\dots\times B_n$, with $B_k\subset\R^2$ open squares whose time
projections are disjoint, ordered intervals in $(0,\infty)$. Choose
finitely many such products covering $K$ and a smooth partition of unity
$(\psi_l)$ on $K$ subordinate to them. Each $\psi_lf$ is smooth with
compact support in a product $B_1\times\dots\times B_n$. Expand $\psi_lf$
in a Fourier series on a cube containing its support, and multiply the
partial sums by $b_1(x_1)\cdots b_n(x_n)$, where
$b_k\in C^\infty_{\rm c}(B_k)$ equals one on the projection of
$\operatorname{supp}\psi_lf$. The resulting finite sums of products
$h_1(x_1)\cdots h_n(x_n)$, with $h_k\in C^\infty_{\rm c}(B_k)$, converge to
$\psi_lf$ in $\Sch$. Their classes are the classes of finite sums of
time-ordered products of fields. Hence such classes are dense in
$\mathcal H$, and, since the orthogonal projection onto $\Omega^\perp$ is
continuous and $\langle\Omega,[\mathcal F]\rangle=\E[\mathcal F]$, the
centered vectors in~\ref{os:rec-density} are dense in $\Omega^\perp$.

We now treat $\Sch_{0,>}$. As before, truncation reduces the claim to
$f\in\Sch_{0,>}((\R^2)^n)$ with compact support $K$ in
$\{x_i^0\ge\delta$ for all $i\}$, $\delta>0$. Let $\chi_\varepsilon$ be a
smooth even function with values in $[0,1]$, equal to $0$ on
$[-\varepsilon,\varepsilon]$ and to $1$ outside $[-2\varepsilon,2\varepsilon]$,
and put
\[
 f_\varepsilon(x)=f(x)\prod_{i<j}\chi_\varepsilon(x_i^0-x_j^0) .
\]
The function $f_\varepsilon$ is smooth with compact support in the union of
the strict chambers $\{x_{\pi(1)}^0<\dots<x_{\pi(n)}^0\}$, $\pi$ a
permutation. The intersections of the support of $f_\varepsilon$
with distinct chambers are at mutual distance at least $\varepsilon$. By
Corollary~\ref{cor:symmetries}\ref{hier:sym-perm}, each piece may be
replaced in the reflection form by the test $f_{\varepsilon,\pi}\circ\pi^{-1}$,
with component indices $\boldsymbol a\circ\pi$, where
$f_{\varepsilon,\pi}$ is its restriction to that chamber. This test lies
in $\Sch_+$. So $f_\varepsilon$ defines a
vector $v_\varepsilon\in\mathcal H$ with
$\langle v_\varepsilon,v_{\varepsilon'}\rangle=\langle f_\varepsilon,
f_{\varepsilon'}\rangle$. For $u=f_\varepsilon-f_{\varepsilon'}$, the
quantity $\langle u,u\rangle$ is a finite sum of integrals of
$(y,x)\mapsto\overline{u^{\boldsymbol a'}(\theta y_n,\dots,\theta y_1)}
u^{\boldsymbol a}(x)$ against the nonnegative measures
$F_s^{2n,\cdot}$. These integrands are bounded by $\norm f_\infty^2$ and
supported in the compact set $\theta K\times K$. They tend to zero as
$\varepsilon,\varepsilon'\to0$ at every point outside the set where two
arguments of the same group have equal times and distinct positions:
if all times of $x$ are distinct, then $f_\varepsilon(x)=f(x)$ for small
$\varepsilon$; and if $x_i=x_j$ for some pair, then $f(x)=0$, since $f$ is
coincidence-flat, and so $f_\varepsilon(x)=0$. The exceptional set is
null by Step~2, applied with $k=2n$. Dominated convergence gives
$\langle u,u\rangle\to0$, so $(v_\varepsilon)$ is Cauchy; let $v_f$ be its
limit. The same argument gives $\langle f_\varepsilon,g_\varepsilon\rangle
\to\langle f,g\rangle$ for $f,g$ in $\Sch_{0,>}$, hence
$\langle f,g\rangle=\langle v_f,v_g\rangle$. Thus the reflection form is
positive semidefinite on $\Sch_{0,>}$, the map $f\mapsto v_f$ is an
isometry into $\mathcal H$, and it is the identity on $\Sch_+$. This
proves~\ref{os:rec-density}.

\emph{Step 4: the gap.} Let $N_i\to\infty$ and $s_i\to s$, with
$s_i\in I$; for instance $s_i=s$. Put $\beta_i=\beta_{N_i,s_i}$,
$a_i=L^{-N_i}$, and let $\mathcal H_i=\mathcal H_{\beta_i}$, $\Omega_i$ and
$T_i=T_{\beta_i}$ be as in Lemma~\ref{os:lem:lattice-space}. Then $T_i$ is
a positive self-adjoint contraction fixing $\Omega_i$, and
$\norm{T_i|_{\Omega_i^\perp}}=e^{-a_im_i}$ with
$m_i=m_{\rm lat}(\beta_i)/a_i$, so $\liminf_im_i\ge m_{\rm gap}(s)$ by
Lemma~\ref{os:lem:offset-gap}. Let $\mathcal D$ be the dense set of
part~\ref{os:rec-density}. For $u=[\mathcal F]-\E[\mathcal F]\Omega\in
\mathcal D$, let $\mathcal F_i$ be the same polynomial in the cutoff fields
$\phi_{N_i,s_i}$. The tests of $\mathcal F$ have compact supports in
$\{x^0>0\}$, hence in $\{x^0\ge\delta\}$ for some $\delta>0$, so for
$a_i<\delta$ the function $\mathcal F_i$ belongs to $\mathcal A_+$. Put
$u_i=[\mathcal F_i]-\E[\mathcal F_i]\Omega_i\in\Omega_i^\perp$ and
$n_i(t)=\lfloor t/a_i\rfloor$. As in the proof of
Corollary~\ref{cor:symmetries}\ref{hier:sym-RP},
$\Theta\mathcal F_i=(\Theta\mathcal F)_i$, and
$\tau^n\mathcal F_i$ is the polynomial whose tests are translated by
$na_i$ in time. By \eqref{os:eq:transfer},
\[
 \norm{u_i}^2=\E\bigl[(\Theta\mathcal F)_i\mathcal F_i\bigr]
 -|\E\mathcal F_i|^2,\qquad
 \bigl\langle u_i,T_i^{n_i(t)}u_i\bigr\rangle
 =\E\bigl[(\Theta\mathcal F)_i\,(\tau_{n_i(t)a_i}\mathcal F)_i\bigr]
 -|\E\mathcal F_i|^2 .
\]
The translated tests differ from the tests translated by $t$ by at most
the modulus of continuity at $|n_i(t)a_i-t|\le a_i$, with supports in a
fixed compact set. By positivity and \eqref{hier:eq:unit-box} this changes
the moments by $o(1)$. By Theorem~\ref{thm:hierarchy}\ref{hier:th-conv}
and the reconstruction,
\[
 \norm{u_i}^2\to\E[(\Theta\mathcal F)\mathcal F]-|\E\mathcal F|^2
 =\norm u^2,
 \qquad
 \bigl\langle u_i,T_i^{n_i(t)}u_i\bigr\rangle\to
 \E[(\Theta\mathcal F)(\tau_t\mathcal F)]-|\E\mathcal F|^2
 =\bigl\langle u,e^{-t\HS_{\rm OS}}u\bigr\rangle ,
\]
where we used $e^{-t\HS_{\rm OS}}\Omega=\Omega$ and
$\langle\Omega,[\mathcal F]\rangle=\E\mathcal F$.
Lemma~\ref{lem:gap-transfer} now gives~\ref{os:rec-gap}. The argument
uses the gap of the full lattice transfer operator, which controls every
bounded local observable; the approximants $u_i$ are bounded at each fixed
cutoff, although their sup norms may grow with $i$.
\end{proof}

At every offset $s\in I$, the gap $m_{\rm gap}(s)$ is bounded below by
$c\sqrt H\,e^{-\pi(H+\bar s)}$, uniformly in $s$; along R's shooting
family, \Rcite{Thm.~1.1} gives the same conclusion with the constant
$(\log2)/M_{\rm gap}$ of Theorem~\ref{thm:R-gap}.

\subsection{Non-Gaussianity}\label{os:subsec:non-gaussian}

The last result shows that the vacuum complement is nonzero and that the
theory is not Gaussian. Both facts are read off at the terminal block
scale, where the field is close to a single spin uniformly distributed on
$S^3$. If $U$ is uniform on $S^3\subset\R^4$, then $\E U^1=0$,
\begin{equation}\label{os:eq:sphere-moments}
 \E(U^1)^2=\frac14,\qquad \E(U^1)^4=\frac3{4\cdot6}=\frac18,
\end{equation}
so the fourth cumulant of $U^1$ is $\frac18-3\cdot\frac1{16}=-\frac1{16}$.

\begin{proposition}[Non-Gaussianity]\label{prop:non-gaussian}
If $H$ is sufficiently large, the following holds for every $s\in I$.
There are real tests $f_1,\dots,f_4\in C^\infty_{\rm c}(\R^2)$ with
strictly disjoint, ordered time supports such that
\begin{equation}\label{os:eq:fourth-cumulant}
 \E\prod_{i=1}^4\phi^1(f_i)
 -\sum\E[\phi^1(f_i)\phi^1(f_j)]\,\E[\phi^1(f_k)\phi^1(f_l)]
 <0,
\end{equation}
where the sum runs over the three pairings $\{\{i,j\},\{k,l\}\}$ of
$\{1,2,3,4\}$. Moreover $\Omega^\perp\ne\{0\}$, and the bottom of the
spectrum of $\HS_{\rm OS}$ on $\Omega^\perp$ is finite and at least
$m_{\rm gap}(s)$.
\end{proposition}

\begin{proof}
This is the $O(4)$ version of \Ccite{Prop.~11.5}. The proof has four
steps: moments of terminal cells at the cutoff, the limit, smoothing, and
the vacuum complement.

\emph{Step 1: cell moments at the cutoff.} Consider ordinary runs. The
terminal cell of $Y\in\Z^2$ has the physical image $Q_Y=Y+[0,1)^2$, a unit
box, and the first component of the cell sum \eqref{hier:eq:cell-sum} is
$\mathcal X^1_Y=\phi^1_{N,s}(\one_{Q_Y})$. Let $Y_i=(3i,0)$ for
$i=1,\dots,4$, so that the time intervals
$[3i,3i+1]$ of the closed cells are separated by gaps of length $2$, and
any two of these sites are joined by a lattice path of length $r\le9$. Let
$\Lambda$ be an admitted axis torus and $\mu_0$ the source-free terminal
law. By \ref{hier:I-alignment} and the Cauchy--Schwarz inequality along
such a path, $\E_{\mu_0}|V_{Y_i}-V_{Y_j}|^2\le r^2\theta_H$. The law
$\mu_0$ is $O(4)$-invariant, so the one-site marginal is uniform on $S^3$,
and $\E_{\mu_0}[V^1_YV^1_{Y'}]=\frac14\E_{\mu_0}[V_Y\cdot V_{Y'}]
=\frac14-\frac18\E_{\mu_0}|V_Y-V_{Y'}|^2$, because $SO(4)$ acts irreducibly
on $\R^4$. Hence, for $i\ne j$,
\[
 \Bigl|\E_{\mu_0}[V^1_{Y_i}V^1_{Y_j}]-\frac14\Bigr|\le\frac{81}8\theta_H .
\]
For the four-fold product, telescoping with factors bounded by one and
\eqref{os:eq:sphere-moments} give
\[
 \Bigl|\E_{\mu_0}\prod_{i=1}^4V^1_{Y_i}-\frac18\Bigr|
 \le\sum_{k=2}^4\E_{\mu_0}|V^1_{Y_k}-V^1_{Y_1}|\le27\,\theta_H^{1/2} .
\]
Let $J=\{Y_1,\dots,Y_4\}$. By
Lemma~\ref{lem:moment-majorants}\ref{hier:mm-cells}, the entire function
$z\mapsto\mathcal M_J(z)-\E_{\mu_0}e^{\sum_{Y\in J}z_Y\cdot V_Y}$ is
bounded by $\delta_H(4)$ of~\eqref{hier:eq:delta-H} on the unit polydisc
$\mathbb D(J)$, uniformly in $N\ge N_0$, $s\in I_+$ and the admitted
torus. Every moment that enters the cumulant below is multilinear: it is
a moment $\E\prod_{i\in S}\mathcal X^1_{Y_i}$, $S\subset\{1,\dots,4\}$, of
first components at distinct sites. It is therefore the Taylor
coefficient of $\mathcal M_J$ at the monomial $\prod_{i\in S}z^1_{Y_i}$,
whose multi-index $m$ has $m!=1$, and Cauchy's estimate on $\mathbb D(J)$
shows that it differs from the corresponding moment of the $V^1_{Y_i}$ by
at most $\delta_H(4)$. Both errors tend to zero as $H\to\infty$.
Since all moments involved are bounded, the cutoff fourth cumulant
\[
 \mathcal C_N=\E\prod_{i=1}^4\mathcal X^1_{Y_i}
 -\sum\E[\mathcal X^1_{Y_i}\mathcal X^1_{Y_j}]\,
 \E[\mathcal X^1_{Y_k}\mathcal X^1_{Y_l}]
\]
satisfies $|\mathcal C_N+\frac1{16}|\le\delta'_H$ with $\delta'_H\to0$.
Choose $H$ so large that $\delta'_H\le\frac1{32}$. These bounds hold on
every admitted axis torus, and hence, by \ref{hier:I-plane}, in the plane
state at each fixed cutoff, since the cell sums are bounded functions of
finitely many spins.

\emph{Step 2: the limit.} Let $N_i\to\infty$ with offsets $s_i=s$. By
Lemma~\ref{lem:boundary-strips}\ref{os:bs-conv}, the moments of the cell
sums, which are values of the cutoff moment measures on products of the
indicators $\one_{Q_{Y_i}}$, converge to the values of $F_s$ on the same
products. Thus the cumulant $\mathcal C$ of the limiting variables
$\phi^1(\one_{Q_{Y_i}})$ satisfies $\mathcal C\le-\frac1{32}$.

\emph{Step 3: smoothing.} For $0<\varepsilon<\frac12$ let
$f_i^\varepsilon\in C^\infty_{\rm c}(\R^2)$ satisfy
$0\le f_i^\varepsilon\le1$, $f_i^\varepsilon=\one_{Q_{Y_i}}$ outside the
$\varepsilon$-neighborhood of $\partial Q_{Y_i}$, and
$\operatorname{supp}f_i^\varepsilon\subset Q_{Y_i}+B_\varepsilon(0)$. The
time supports remain disjoint and ordered. By
Lemma~\ref{lem:boundary-strips}\ref{os:bs-limit}, every moment in the
cumulant changes by $O(\varepsilon)$ when the indicators are replaced by
the $f_i^\varepsilon$, so \eqref{os:eq:fourth-cumulant} holds for
$f_i=f_i^\varepsilon$ with $\varepsilon$ small.

\emph{Step 4: the vacuum complement.} Let $Y_+=(1,0)$ and $Y_-=(-2,0)$,
with cells $Q_+=Q_{Y_+}=[1,2)\times[0,1)$ and
$Q_-=Q_{Y_-}=[-2,-1)\times[0,1)$; then $\theta Q_+$ and $Q_-$ differ by a
subset of $\partial Q_-$. The two sites are joined by a path of three bonds, so
Corollary~\ref{hier:two-cell} gives
$\E[\mathcal X^1_{Y_+}\mathcal X^1_{Y_-}]\ge\frac18$ for $N\ge N_0$, on
admitted tori and in the plane. By Lemma~\ref{lem:boundary-strips},
$\E[\phi^1(\one_{\theta Q_+})\phi^1(\one_{Q_+})]\ge\frac18$ in the limit,
and for a smoothing $f=f^\varepsilon$ of $\one_{Q_+}$ as above, with
support in $\{x^0>0\}$ and $\varepsilon$ small,
\[
 \norm{[\phi^1(f)]}^2=\E\bigl[\phi^1(\mathscr Rf)\phi^1(f)\bigr]>0,
 \qquad
 \langle\Omega,[\phi^1(f)]\rangle=\E\phi^1(f)=0,
\]
the last identity by Corollary~\ref{cor:symmetries}\ref{hier:sym-internal}.
Hence $\Omega^\perp$ contains a nonzero vector $v$. Its spectral measure for
$\HS_{\rm OS}$ has total mass $\norm v^2>0$, so it gives positive mass to
some bounded interval $[0,E]$. Therefore the spectral bottom on
$\Omega^\perp$ is at most $E$, and it is at least $m_{\rm gap}(s)$ by
Proposition~\ref{prop:reconstruction}\ref{os:rec-gap}.
\end{proof}

Because the tests in \eqref{os:eq:fourth-cumulant} have disjoint time
supports, the cumulant is a value of the Schwinger functions on
$\Sch_0$, inside the domain of the reconstruction. Wick factorization of
the reconstructed Wightman functions would imply, by analytic
continuation, Wick factorization of these Schwinger functions, which
\eqref{os:eq:fourth-cumulant} excludes.
\section{Canonical normalization and the proofs of Theorems~\ref{thm:A} and~\ref{thm:B}}
\label{sec:canonical}

The hierarchies $F_s$ of Section~\ref{sec:hierarchy} depend on the bare
offset $s$ and on the auxiliary choices of the construction, through
the field normalization $B_{N,s}$ and the physical mesh $L^{-N}$. In
this section we remove both dependences by normalizing the
susceptibility and the second-moment length, and we prove
Theorems~\ref{thm:A} and~\ref{thm:B}. The argument has four parts.
\begin{enumerate}[label=(\arabic*)]
\item Uniform tails of the relative two-point measures make the
susceptibility and the second-moment length positive continuous
functions $\chi(s)$ and $\ell(s)$ of the offset. They are the limits of the
corresponding cutoff quantities (Sections~\ref{can:sub-tails}
and~\ref{can:sub-offsets}).
\item After normalization by these two numbers, the cutoff field is the
microscopic field $\Psi_\beta$ of~\eqref{eq:canonical-field}, whatever
block description of $\mu_\beta$ is used. The field normalization
$B_{N,s}$ cancels exactly.
\item Two further descriptions of the same microscopic law, by one more
ordinary block step and by an inclined first step, relate the
normalized limits at the offsets $s$, $s-\gamma$ and $s+d$. They change
the physical length by the factors $L^{-1}$ and $5^{-1}$. Since
$\log5/\log L$ is irrational, the normalized limit does not depend on
$s$ (Sections~\ref{can:sub-two-scales} and~\ref{can:sub-all-beta}).
\item The same two length relations determine the length function:
$d=-\log5/\pi$ and $\ell(s)=\ell(0)e^{\pi s}$. With the second limiting
kick of R they give the asymptotics of $\xi_\beta$
(Section~\ref{can:sub-length}).
\end{enumerate}
Parts (1)--(3) are the $O(4)$ version of \Ccite{\S\S13.1, 14.4, 14.5
and~15}; the corresponding result of C3 is named at each statement. The
changes are the $S^3$ values of the one-site moments, R's preliminary
mixing in the finite-coupling lemma, and the volume theorem
(Theorem~\ref{thm:volume}) as the source of decorrelation. Part (4) is
new. C3 proves $\xi_\beta\to\infty$ but leaves the second limiting kick
and the inclined offset unevaluated, and R bounds the transfer gap up to
constant factors.

\paragraph{Notation.}
Throughout, $\E_\beta$ is expectation in $\mu_\beta$, covariances are
bilinear as in Section~\ref{sec:os}, and
$\widetilde Q_z=Q_{z-(1/2,1/2)}=z+[-\frac12,\frac12)^2$ is the unit box
centered at $z\in\R^2$ (Section~\ref{subsec:model}).
For a mesh $a>0$ and a factor $B>0$, the field
$\phi(f)=Ba^2\sum_{x\in\Z^2}f(ax)\cdot q_x$ has first-component sum
$\mathcal X(A)=Ba^2\sum_{x\in\Z^2:\,ax\in A}q_x^1$ over a bounded set
$A\subset\R^2$, and component moment measures
\begin{equation}\label{can:moment-measures}
 S_n^{\boldsymbol a}=(Ba^2)^n\sum_{x_1,\dots,x_n\in\Z^2}
 \E\Bigl[\prod_{k=1}^nq_{x_k}^{a_k}\Bigr]
 \delta_{(ax_1,\dots,ax_n)},
 \qquad \boldsymbol a\in\{1,2,3,4\}^n .
\end{equation}
The canonical field $\Psi_\beta$ is of this form, with $a=1/\xi_\beta$
and $Ba^2=(\xi_\beta\sqrt{\chi_\beta})^{-1}$; we write
$S^{\boldsymbol a}_n[\Psi_\beta]$ for its component moment measures.

\subsection{Finite bare coupling}\label{can:sub-finite}

The canonical numbers~\eqref{eq:canonical-numbers} are well defined at
every positive coupling.

\begin{lemma}[Finite-coupling quantities]\label{lem:finite-beta}
Let $\beta>0$.
\begin{enumerate}[label=(\roman*)]
\item The periodic plane state $\mu_\beta$ exists and is invariant under
lattice translations and under the internal action of $O(4)$.
\item Every component moment $\E_\beta\prod_{r=1}^nq_{x_r}^{a_r}$, with
$x_r\in\Z^2$ and $a_r\in\{1,2,3,4\}$, is nonnegative.
\item $C_\beta(0)=\frac14$, and $C_\beta(e)\ge\frac{\beta}{16}e^{-7\beta}$
for every $e\in\Z^2$ with $|e|=1$.
\item There are constants $C,c>0$, independent of $\beta$ and $x$, such
that
\begin{equation}\label{can:finite-decay}
 |C_\beta(x)|\le C(1+\beta+|x|_\infty)^{20}
 \exp\bigl(-c|x|_\infty/\Xipre(\beta)\bigr),\qquad x\in\Z^2 .
\end{equation}
\end{enumerate}
Consequently both sums in~\eqref{eq:canonical-numbers} converge
absolutely, $\frac14\le\chi_\beta<\infty$ and $0<\xi_\beta<\infty$.
\end{lemma}

\begin{proof}
This is the $O(4)$ version of \Ccite{Lemma~13.1}; the one-site values
$\frac13$ and $\frac19$ on $S^2$ become $\frac14$ and $\frac1{16}$ on
$S^3$.

(i) By Theorem~\ref{thm:R-prelim} the periodic square measures have a
unique local limit $\mu_\beta$. Each periodic square measure is
invariant under the translations of its torus and under the internal
action of $O(4)$, and both invariances pass to the local limit. In
particular $\E_\beta q_x^1=0$, so $C_\beta(x)=\Cov_\beta(q_0^1,q_x^1)$.

(ii) Lemma~\ref{lem:moment-positivity} gives nonnegativity on every
periodic square. Component moments are bounded continuous local
functions, so nonnegativity passes to the local limit.

(iii) By (i) the one-site marginal of $\mu_\beta$ is $O(4)$ invariant,
hence equal to $\omega$, and
$C_\beta(0)=\int(q^1)^2\dd\omega=\frac14\int|q|^2\dd\omega=\frac14$.
For the second bound fix $e$ and a periodic square $\Lambda$ of side at
least $4$. Exactly seven bonds of $\Lambda$ meet $\{0,e\}$. Let
$Z^\circ$ be the partition function of $\Lambda$ with these seven bonds
deleted. In the numerator of $\E_\Lambda[q_0^1q_e^1]$ expand every bond
factor as
\[
 e^{\beta q_x\cdot q_y}=\prod_{a=1}^4\sum_{k\ge0}
 \frac{(\beta q_x^aq_y^a)^k}{k!}.
\]
The resulting series converges absolutely, and all its coefficients are
nonnegative. Every monomial has a nonnegative integral against
$\omega^{\otimes\Lambda}$, because a one-site monomial integral vanishes
if some exponent is odd and is nonnegative otherwise. Retain only the
terms that take $\beta q_0^1q_e^1$ from the bond $\{0,e\}$, the constant
$1$ from the six other bonds at $0$ or $e$, and an arbitrary term from
every other bond. Their sum integrates to
$\beta Z^\circ\bigl(\int(q^1)^2\dd\omega\bigr)^2=\beta Z^\circ/16$.
Since $q_x\cdot q_y\le1$, the partition function of $\Lambda$ is at most
$e^{7\beta}Z^\circ$. Hence
$\E_\Lambda[q_0^1q_e^1]\ge\frac{\beta}{16}e^{-7\beta}$, and the local
limit gives the bound for $\mu_\beta$.

(iv) The functions $q\mapsto q_0^1$ and $q\mapsto q_x^1$ are local,
bounded by one, and $1$-Lipschitz for the round distance on $S^3$.
Apply the mixing bound of Theorem~\ref{thm:R-prelim} to them on periodic
squares of side at least $\max\{C\Xipre(\beta),2|x|_\infty+1\}$, where
their supports are single sites at periodic distance $|x|_\infty$. This
gives~\eqref{can:finite-decay} on these squares, and the local limit
preserves it.

Finally $C_\beta\ge0$ by (ii). Thus $\chi_\beta\ge C_\beta(0)=\frac14$
and $\sum_x|x|^2C_\beta(x)\ge\sum_{|e|=1}C_\beta(e)\ge
\frac\beta4e^{-7\beta}>0$, while~\eqref{can:finite-decay} makes both
sums finite.
\end{proof}

\subsection{Canonical rescaling}\label{can:sub-rescaling}

A \emph{hierarchy} is a family $F=(F^{\boldsymbol a}_n)$, $n\ge1$,
$\boldsymbol a\in\{1,2,3,4\}^n$, of tempered distributions
$F^{\boldsymbol a}_n\in\Sch'(\R^{2n})$; here $F^{\boldsymbol a}_n$ is the $n$-point
Schwinger function of the field components $a_1,\dots,a_n$.
For $c,l>0$ and a linear isometry $U$ of $\R^2$, define the hierarchies
$F^{c,l}$ and $U_*F$ by
\begin{equation}\label{can:rescaled}
 (F^{c,l})^{\boldsymbol a}_n(g)=c^n\,F^{\boldsymbol a}_n\bigl(g(\cdot/l)\bigr),
 \qquad
 (U_*F)^{\boldsymbol a}_n(g)=F^{\boldsymbol a}_n\bigl(g\circ U^{\times n}\bigr),
\end{equation}
where $g(\cdot/l)(y_1,\dots,y_n)=g(y_1/l,\dots,y_n/l)$ and
$g\circ U^{\times n}(y_1,\dots,y_n)=g(Uy_1,\dots,Uy_n)$. If $F$ is
the hierarchy of a field $\phi$, then $F^{c,l}$ and $U_*F$ are the
hierarchies of the fields $f\mapsto c\,\phi(f(\cdot/l))$ and
$f\mapsto\phi(f\circ U)$. For the hierarchies of Section~\ref{sec:hierarchy}
we write $(F_s)^{\boldsymbol a}_n=F_s^{n,\boldsymbol a}$. Directly
from~\eqref{can:rescaled},
\begin{equation}\label{can:rescaling-algebra}
 (F^{c,l})^{c',l'}=F^{cc',\,ll'},\qquad
 U_*(F^{c,l})=(U_*F)^{c,l}.
\end{equation}
We say that $F$ has \emph{relative measure} $\nu$ if $\nu$ is a
nonnegative Radon measure on $\R^2$ and
\begin{equation}\label{can:relative-def}
 F_2^{(1,1)}(g)=\int_{\R^2}\int_{\R^2}g(y,y+z)\dd y\,\nu(\mathrm dz),
 \qquad g\in C_c^\infty(\R^2\times\R^2).
\end{equation}
If moreover $0<\nu(\R^2)<\infty$ and $0<\int|z|^2\nu(\mathrm dz)<\infty$,
the numbers
\begin{equation}\label{can:mass-length}
 \chi_F=\nu(\R^2),\qquad
 \ell_F=\Bigl(\frac{1}{4\chi_F}\int_{\R^2}|z|^2\,\nu(\mathrm dz)\Bigr)^{1/2}
\end{equation}
are the \emph{susceptibility} and the \emph{second-moment length} of
$F$. They are the continuum counterparts of~\eqref{eq:canonical-numbers}.
By internal $O(4)$ invariance, the first component represents all
components.

\begin{lemma}[Canonical rescaling]\label{lem:canonical-rescaling}
Let $F$ be a hierarchy with relative measure $\nu$, susceptibility $\chi$
and second-moment length $\ell$. Let $c,l>0$, and let $U$ be a linear
isometry of $\R^2$.
\begin{enumerate}[label=(\roman*)]
\item $F^{c,l}$ has relative measure $c^2l^2(D_{1/l})_*\nu$, where
$D_{1/l}z=z/l$. Its susceptibility is $c^2l^2\chi$ and its second-moment
length is $\ell/l$.
\item $U_*F$ has relative measure $U_*\nu$, susceptibility $\chi$ and
second-moment length $\ell$.
\item The pair $(c,l)=\bigl((\ell\sqrt\chi)^{-1},\ell\bigr)$ is the only
pair of positive numbers for which $F^{c,l}$ has susceptibility and
second-moment length one. We call
$F^{\rm can}=F^{(\ell\sqrt\chi)^{-1},\,\ell}$ the \emph{canonical
rescaling} of $F$.
\item $(F^{c,l})^{\rm can}=F^{\rm can}$ and
$(U_*F)^{\rm can}=U_*(F^{\rm can})$.
\end{enumerate}
\end{lemma}

\begin{proof}
This computation is part of the proof of \Ccite{Prop.~14.6}.

(i) For $g\in C_c^\infty(\R^2\times\R^2)$, by~\eqref{can:rescaled}
and~\eqref{can:relative-def} and the substitution $y=ly'$,
\[
 (F^{c,l})^{(1,1)}_2(g)
 =c^2\iint g\Bigl(\frac yl,\frac{y+z}l\Bigr)\dd y\,\nu(\mathrm dz)
 =c^2l^2\iint g\Bigl(y',y'+\frac zl\Bigr)\dd y'\,\nu(\mathrm dz).
\]
This proves the first assertion. The measure $c^2l^2(D_{1/l})_*\nu$ has
total mass $c^2l^2\chi$ and second moment
$c^2\int|z|^2\dd\nu=4c^2\chi\ell^2$; division by four times the mass gives
the length $\ell/l$.

(ii) Since $U$ preserves Lebesgue measure and $|Uz|=|z|$,
\[
 (U_*F)^{(1,1)}_2(g)=\iint g(Uy,Uy+Uz)\dd y\,\nu(\mathrm dz)
 =\iint g(y,y+Uz)\dd y\,\nu(\mathrm dz).
\]

(iii) By (i) the two conditions read $\ell/l=1$ and $c^2l^2\chi=1$.

(iv) By (i), $F^{c,l}$ has susceptibility $c^2l^2\chi$ and length $\ell/l$.
Hence, by~\eqref{can:rescaling-algebra},
\[
 (F^{c,l})^{\rm can}=(F^{c,l})^{(c\ell\sqrt\chi)^{-1},\,\ell/l}
 =F^{(\ell\sqrt\chi)^{-1},\,\ell}=F^{\rm can}.
\]
By (ii) and~\eqref{can:rescaling-algebra},
$(U_*F)^{\rm can}=(U_*F)^{(\ell\sqrt\chi)^{-1},\,\ell}=U_*(F^{\rm can})$.
\end{proof}

\subsection{Relative two-point measures}\label{can:sub-tails}

Normalization by the susceptibility and the second-moment length needs
control of the relative two-point measures up to their tails. The first
step decorrelates unbounded cell sums by truncation.

\begin{lemma}[Decorrelation of unbounded variables]
\label{lem:unbounded-mixing}
Let $\Lambda_1,\Lambda_2\subset\Z^2$ be finite, and let $X$ and $Y$ be
real functions of $(q_x)_{x\in\Lambda_1}$ and of
$(q_x)_{x\in\Lambda_2}$, respectively. Assume:
\begin{enumerate}[label=(\alph*)]
\item $\E X=\E Y=0$, and $\E X^4\le M$ and $\E Y^4\le M$ for some
$M<\infty$;
\item there is $\eps_{\rm dec}\in(0,1]$ such that
$|\Cov(\cO_1,\cO_2)|\le\eps_{\rm dec}\norm{\cO_1}_\infty\norm{\cO_2}_\infty$ for
all bounded measurable functions $\cO_1$ of $(q_x)_{x\in\Lambda_1}$ and
$\cO_2$ of $(q_x)_{x\in\Lambda_2}$.
\end{enumerate}
Then $|\E[XY]|\le(1+2M^{3/4})\,\eps_{\rm dec}^{1/3}$.
\end{lemma}

\begin{proof}
This is the truncation step in the proof of \Ccite{Lemma~14.5}. Put
$D=\eps_{\rm dec}^{-1/3}\ge1$ and $T_D(u)=\max\{-D,\min\{u,D\}\}$. The variables
$X_D=T_D(X)$ and $Y_D=T_D(Y)$ are bounded by $D$ and are functions of
the same spins, so $|\Cov(X_D,Y_D)|\le D^2\eps_{\rm dec}=\eps_{\rm dec}^{1/3}$ by (b).
Since $|X-X_D|\le|X|\one\{|X|>D\}$,
\[
 \E(X-X_D)^2\le\E\bigl[X^2\one\{|X|>D\}\bigr]\le D^{-2}\E X^4\le MD^{-2},
\]
and similarly for $Y$. Also $\norm{X_D}_2\le\norm X_2\le M^{1/4}$ and
$\norm Y_2\le M^{1/4}$. Since $|\Cov(V,W)|\le\norm V_2\norm W_2$,
\begin{align*}
 |\E[XY]|=|\Cov(X,Y)|
 &\le|\Cov(X_D,Y_D)|+|\Cov(X-X_D,Y)|+|\Cov(X_D,Y-Y_D)|\\
 &\le\eps_{\rm dec}^{1/3}+2M^{3/4}D^{-1},
\end{align*}
which is the claim.
\end{proof}

The next theorem is stated for an arbitrary sequence of cutoff fields,
so that it applies to every block description of $\mu_\beta$ used
below.

\begin{theorem}[Relative two-point measures and canonical scales]
\label{thm:relative-tails}
Let $\beta_i>0$, $a_i\in(0,\frac12]$ and $B_i>0$ for $i\in\N$, with
$a_i\to0$. Under $\mu_{\beta_i}$ let
$\phi_i(f)=B_ia_i^2\sum_{x\in\Z^2}f(a_ix)\cdot q_x$, with first-component
sums $\mathcal X_i(A)$ and component moment measures
$S^{\boldsymbol a}_{n,i}$~\eqref{can:moment-measures}. Put
\begin{equation}\label{can:cutoff-relative}
 \nu_i=B_i^2a_i^2\sum_{u\in\Z^2}C_{\beta_i}(u)\,\delta_{a_iu},\qquad
 \chi_i=\nu_i(\R^2),\qquad
 \ell_i^2=\frac{1}{4\chi_i}\int|z|^2\,\nu_i(\mathrm dz).
\end{equation}
Consider the following hypotheses.
\begin{enumerate}[label=(\alph*)]
\item $M_4:=\sup_i\sup_{z\in\R^2}\E_{\beta_i}\bigl[\mathcal X_i(\widetilde Q_z)^4\bigr]
<\infty$.
\item There is $m>0$ with the following property. For all $i$,
$k\in\{0,1\}$, $t\in\R$ and $r\ge0$, and all bounded measurable
functions $\cO_1$ of finitely many spins $q_x$ with $a_ix^k\le t$ and
$\cO_2$ of finitely many spins $q_x$ with $a_ix^k\ge t+r$,
\[
 |\Cov_{\beta_i}(\cO_1,\cO_2)|\le e^{-mr}\norm{\cO_1}_\infty
 \norm{\cO_2}_\infty .
\]
\item There are $b_A,r_A,c_A>0$ and Borel sets $A_1$, $A_2$ contained in
$[-b_A,b_A]^2$, with $\dist(A_1,A_2)\ge r_A$, such that
$\E_{\beta_i}[\mathcal X_i(A_1)\mathcal X_i(A_2)]\ge c_A$ for all $i$.
\item $S^{(1,1)}_{2,i}(g)$ converges for every
$g\in C_c(\R^2\times\R^2)$.
\item There is $C_1<\infty$ with
$S^{\boldsymbol a}_{n,i}(\widetilde Q_{z_1}\times\dots\times \widetilde Q_{z_n})\le C_1^n\,n!$ for all
$i,n,\boldsymbol a$ and $z_1,\dots,z_n\in\R^2$, and for every $n$ and $\boldsymbol a$
the measures $S^{\boldsymbol a}_{n,i}$ converge strongly in $\Sch'(\R^{2n})$ to
the component $F^{\boldsymbol a}_n$ of a hierarchy $F$.
\end{enumerate}
Then the following hold.
\begin{enumerate}[label=(\roman*)]
\item If (a) and (b) hold, then $\nu_i(\widetilde Q_z)\le C_2e^{-m|z|_\infty/3}$
for all $i$ and $z\in\R^2$, where $C_2$ depends only on $M_4$ and $m$.
\item If the bound in (i) and hypothesis (d) hold, then $\nu_i$
converges vaguely to a Radon measure $\nu$, and
$\int h\dd\nu_i\to\int h\dd\nu<\infty$ for $h=1$ and $h=|z|^2$.
Moreover $\lim_iS^{(1,1)}_{2,i}(g)=\iint g(y,y+z)\dd y\,\nu(\mathrm dz)$ for
$g\in C_c(\R^2\times\R^2)$.
\item If in addition (c) holds, then $\chi_*=\nu(\R^2)$ and
$\ell_*=\bigl((4\chi_*)^{-1}\int|z|^2\dd\nu\bigr)^{1/2}$ are finite and
positive, $\chi_i\to\chi_*$ and $\ell_i\to\ell_*$.
\item For every $i$, $\chi_i=B_i^2a_i^2\chi_{\beta_i}$ and
$\ell_i=a_i\xi_{\beta_i}$, where $\chi_\beta$ and $\xi_\beta$ are the
lattice quantities~\eqref{eq:canonical-numbers}, and
\begin{equation}\label{can:canonical-identity}
 \frac{1}{\ell_i\sqrt{\chi_i}}\,\phi_i\bigl(f(\cdot/\ell_i)\bigr)
 =\Psi_{\beta_i}(f),\qquad f\in\Sch(\R^2;\R^4).
\end{equation}
\item If (b), (c) and (e) hold, then (a) and (d) hold, $F$ has relative
measure $\nu$, susceptibility $\chi_*$ and second-moment length $\ell_*$,
and $\Psi_{\beta_i}$ converges to $F^{\rm can}$ in the following sense.
For every $n$ and $\boldsymbol a$, $S^{\boldsymbol a}_n[\Psi_{\beta_i}]\to
(F^{\rm can})^{\boldsymbol a}_n$ strongly in $\Sch'(\R^{2n})$. For every finite
list of real tests $f_1,\dots,f_k\in\Sch(\R^2;\R^4)$, the vectors
$(\Psi_{\beta_i}(f_1),\dots,\Psi_{\beta_i}(f_k))$ converge in law and in
all joint moments; the limit law is the unique law whose moments are
given by $F^{\rm can}$.
\end{enumerate}
\end{theorem}

\begin{proof}
This theorem combines \Ccite{Lemma~14.5} with the normalization steps of
the proof of \Ccite{Prop.~14.6}, stated for a general sequence of cutoff
fields. Since $\E_{\beta}q_x^1=0$ and $C_{\beta}\ge0$
(Lemma~\ref{lem:finite-beta}), all sums $\mathcal X_i(A)$ are centered. The proof
has five steps, one for each assertion.

\emph{Step 1: tails.} Assume (a) and (b). Fix $i$ and $z\in\R^2$, and
put $W_z=z+[-1,1)^2$. If $a_ix\in \widetilde Q_0$ and $a_iu\in \widetilde Q_z$, then
$a_i(x+u)\in W_z$. Since $C_{\beta_i}\ge0$,
\begin{equation}\label{can:box-lower}
 \E_{\beta_i}[\mathcal X_i(\widetilde Q_0)\mathcal X_i(W_z)]
 =B_i^2a_i^4\sum_{a_ix\in \widetilde Q_0}\ \sum_{a_iy\in W_z}C_{\beta_i}(y-x)
 \ge a_i^2\#\{x:a_ix\in \widetilde Q_0\}\;\nu_i(\widetilde Q_z)\ge\tfrac14\,\nu_i(\widetilde Q_z),
\end{equation}
because $a_i^2\#\{x\in\Z^2:a_ix\in \widetilde Q_0\}\ge(a_i\lfloor1/a_i\rfloor)^2
\ge(1-a_i)^2\ge\frac14$. The set $W_z$ is the disjoint union of four
unit boxes, so convexity gives
$\E \mathcal X_i(W_z)^4\le4^3\cdot4M_4=256M_4$. If $|z|_\infty<2$, the
Cauchy--Schwarz inequality gives
$\nu_i(\widetilde Q_z)\le4M_4^{1/4}(256M_4)^{1/4}=16M_4^{1/2}$. If
$|z|_\infty\ge2$, choose $k\in\{0,1\}$ with $|z^k|=|z|_\infty$, and suppose
$z^k>0$; the other sign is symmetric. Then $\mathcal X_i(\widetilde Q_0)$ is a function of
finitely many spins with $a_ix^k<\frac12$, and $\mathcal X_i(W_z)$ of finitely
many spins with $a_ix^k\ge z^k-1$. Hypothesis (b) with $t=\frac12$ and
$r=|z|_\infty-\frac32$, together with Lemma~\ref{lem:unbounded-mixing}
for $M=256M_4$ and $\eps_{\rm dec}=e^{-mr}$, gives
\[
 \nu_i(\widetilde Q_z)\le4\bigl(1+128M_4^{3/4}\bigr)e^{m/2}e^{-m|z|_\infty/3}.
\]
The two cases prove (i).

\emph{Step 2: limits.} Assume the bound in (i) and (d). Let
$\lambda_i=a_i^2\sum_{x\in\Z^2}\delta_{a_ix}$. Translation invariance of
$\mu_{\beta_i}$ gives the factorization
\begin{equation}\label{can:factorization}
 S^{(1,1)}_{2,i}(g)=\iint g(y,y+z)\,\lambda_i(\mathrm dy)\,\nu_i(\mathrm dz),
 \qquad g\in C_c(\R^2\times\R^2).
\end{equation}
For $\psi,h\in C_c(\R^2)$ with $\int\psi=1$ take
$g(y_1,y_2)=\psi(y_1)h(y_2-y_1)$. Then
$S^{(1,1)}_{2,i}(g)=\lambda_i(\psi)\,\nu_i(h)$, and $\lambda_i(\psi)\to1$
because $\lambda_i(\psi)$ is a Riemann sum. By (d), $\nu_i(h)$ converges
for every $h\in C_c(\R^2)$. The limit is a positive linear functional,
so $\nu_i\to\nu$ vaguely for a Radon measure $\nu$, by the Riesz
representation theorem. The open box $z+(-1,1)^2$ contains the closure
of $\widetilde Q_z$ and is covered by four unit boxes $\widetilde Q_w$ with
$|w|_\infty\ge|z|_\infty-\frac12$; hence
$\nu(\widetilde Q_z)\le\liminf_i\nu_i(z+(-1,1)^2)\le4e^{m/6}C_2e^{-m|z|_\infty/3}$.

Let $h\in\{1,|z|^2\}$, let $T\ge1$, and let $\chi_T\in C_c(\R^2)$
satisfy $0\le\chi_T\le1$ and $\chi_T=1$ on $[-T,T]^2$. Summing the box
bounds over the boxes $\widetilde Q_w$, $w\in\Z^2$, that meet the complement of
$[-T,T]^2$ gives
\[
 \sup_i\int h(1-\chi_T)\dd\nu_i+\int h(1-\chi_T)\dd\nu
 \le C_3\sum_{w\in\Z^2:\,|w|_\infty\ge T-1}(1+|w|)^2e^{-m|w|_\infty/3},
\]
which tends to zero as $T\to\infty$. Together with
$\nu_i(h\chi_T)\to\nu(h\chi_T)$, this proves $\nu_i(h)\to\nu(h)<\infty$.
Finally let $g\in C_c(\R^2\times\R^2)$. The function
$\tilde g(y,z)=g(y,y+z)$ is continuous with compact support. By the
Stone--Weierstrass theorem it is a uniform limit of finite sums
$\sum_k\psi_k(y)h_k(z)$ with $\psi_k,h_k\in C_c(\R^2)$ supported in
fixed compact sets $K_1,K_2$. The masses $\lambda_i(K_1)$ and
$\nu_i(K_2)$ are bounded uniformly in $i$, and $\lambda_i(\psi_k)\to
\int\psi_k$, $\nu_i(h_k)\to\nu(h_k)$. Hence~\eqref{can:factorization}
gives $S^{(1,1)}_{2,i}(g)\to\iint g(y,y+z)\dd y\,\nu(\mathrm dz)$.

\emph{Step 3: positivity.} Assume in addition (c). If $a_ix\in A_1$ and
$a_iy\in A_2$, then $u=y-x$ satisfies $|a_iu|\ge r_A$. Since
$C_{\beta_i}\ge0$,
\[
 c_A\le\E_{\beta_i}[\mathcal X_i(A_1)\mathcal X_i(A_2)]
 =B_i^2a_i^4\sum_{a_ix\in A_1}\ \sum_{a_iy\in A_2}C_{\beta_i}(y-x)
 \le a_i^2\#\{x:a_ix\in A_1\}\;\nu_i(\{|z|\ge r_A\}),
\]
and $a_i^2\#\{x\in\Z^2:a_ix\in[-b_A,b_A]^2\}\le(2b_A+1)^2$. Hence
$\nu_i(\{|z|\ge r_A\})\ge c_1:=c_A/(2b_A+1)^2$, so $\chi_i\ge c_1$ and
$\int|z|^2\dd\nu_i\ge c_1r_A^2$. By Step 2 these bounds pass to the
limit: $c_1\le\chi_*<\infty$ and $c_1r_A^2\le\int|z|^2\dd\nu<\infty$.
Thus $\ell_*\in(0,\infty)$, and Step 2 gives $\chi_i\to\chi_*$ and
$\ell_i\to\ell_*$.

\emph{Step 4: exact identities.} The sums below converge absolutely by
Lemma~\ref{lem:finite-beta}. By~\eqref{can:cutoff-relative},
$\chi_i=B_i^2a_i^2\sum_uC_{\beta_i}(u)=B_i^2a_i^2\chi_{\beta_i}$ and
$\int|z|^2\dd\nu_i=B_i^2a_i^4\sum_u|u|^2C_{\beta_i}(u)
=4B_i^2a_i^4\chi_{\beta_i}\xi_{\beta_i}^2$, so $\ell_i=a_i\xi_{\beta_i}$.
Therefore $\ell_i\sqrt{\chi_i}=B_ia_i^2\xi_{\beta_i}\sqrt{\chi_{\beta_i}}$
and $a_i/\ell_i=1/\xi_{\beta_i}$, and
\[
 \frac{1}{\ell_i\sqrt{\chi_i}}\,\phi_i\bigl(f(\cdot/\ell_i)\bigr)
 =\frac{1}{\xi_{\beta_i}\sqrt{\chi_{\beta_i}}}
 \sum_{x\in\Z^2}f\Bigl(\frac{x}{\xi_{\beta_i}}\Bigr)\cdot q_x
 =\Psi_{\beta_i}(f).
\]
In particular, for $g\in\Sch(\R^{2n})$,
\begin{equation}\label{can:canonical-moments}
 S^{\boldsymbol a}_n[\Psi_{\beta_i}](g)
 =(\ell_i\sqrt{\chi_i})^{-n}\,S^{\boldsymbol a}_{n,i}\bigl(g(\cdot/\ell_i)\bigr).
\end{equation}

\emph{Step 5: the canonical limit.} Assume (b), (c) and (e). Since
$\E \mathcal X_i(Q)^4=S^{(1,1,1,1)}_{4,i}(Q^4)\le24C_1^4$ for unit boxes $Q$,
(a) holds. Every $g\in C_c(\R^4)$ is a uniform limit of functions in
$C_c^\infty(\R^4)$ supported in a fixed compact set, whose
$S^{(1,1)}_{2,i}$-mass is bounded uniformly in $i$ by (e). Thus (d)
holds, and the limit in (ii) coincides with $F^{(1,1)}_2$ on
$C^\infty_c$. So $F$ has relative measure $\nu$, and by (iii) its
susceptibility and length are $\chi_*$ and $\ell_*$.

For $x=(x_1,\dots,x_n)\in(\R^2)^n$ put
$w_n(x)=\prod_{k=1}^n(1+|x_k|^2)^2$ and
$p_n(g)=\sup_x w_n(x)|g(x)|$, the norm $\norm g_n$
of~\eqref{hier:eq:schwartz-seminorm}. Cover $(\R^2)^n$ by the products
$\widetilde Q_{z_1}\times\dots\times \widetilde Q_{z_n}$, $z_k\in\Z^2$. The measures are
nonnegative, so (e) gives
\begin{equation}\label{can:weighted}
 |S^{\boldsymbol a}_{n,i}(g)|\le C_1^n\,n!\,p_n(g)
 \Bigl(\sum_{z\in\Z^2}\sup_{y\in \widetilde Q_z}(1+|y|^2)^{-2}\Bigr)^n
 \le C_4^n\,n!\,p_n(g).
\end{equation}

\emph{Strong convergence.} By~\eqref{can:canonical-moments} it suffices
to show $S^{\boldsymbol a}_{n,i}(g(\cdot/\ell_i))\to F^{\boldsymbol a}_n(g(\cdot/\ell_*))$
uniformly for $g$ in a bounded set $\cB\subset\Sch(\R^{2n})$, since
$(\ell_i\sqrt{\chi_i})^{-n}\to(\ell_*\sqrt{\chi_*})^{-n}$ and
$\sup_{\cB}|S^{\boldsymbol a}_{n,i}(g(\cdot/\ell_*))|<\infty$
by~\eqref{can:weighted}. Write
\[
 S^{\boldsymbol a}_{n,i}\bigl(g(\cdot/\ell_i)\bigr)-F^{\boldsymbol a}_n\bigl(g(\cdot/\ell_*)\bigr)
 =S^{\boldsymbol a}_{n,i}\bigl(g(\cdot/\ell_i)-g(\cdot/\ell_*)\bigr)
 +\bigl(S^{\boldsymbol a}_{n,i}-F^{\boldsymbol a}_n\bigr)\bigl(g(\cdot/\ell_*)\bigr).
\]
The map $g\mapsto g(\cdot/\ell_*)$ sends $\cB$ to a bounded set, so
the second term tends to zero uniformly on $\cB$ by (e). For the first
term take $i$ so large that $\ell_i\in[\ell_*/2,2\ell_*]$. Since
$\partial_tg(x/t)=-t^{-2}x\cdot\nabla g(x/t)$, the mean value
theorem and the substitution $x=ty$, with
$w_n(ty)\le\max\{1,t\}^{4n}w_n(y)$, give
\begin{align*}
 p_n\bigl(g(\cdot/\ell_i)-g(\cdot/\ell_*)\bigr)
 &\le|\ell_i-\ell_*|\sup_{t\in[\ell_*/2,2\ell_*]}\,\sup_x
 \frac{w_n(x)|x|}{t^2}\bigl|\nabla g(x/t)\bigr|\\
 &\le C_5|\ell_i-\ell_*|\,\sup_y w_n(y)(1+|y|)|\nabla g(y)|,
\end{align*}
with $C_5$ depending on $n$ and $\ell_*$. The last supremum is a
continuous seminorm on $\Sch(\R^{2n})$, hence bounded on $\cB$.
By~\eqref{can:weighted} the first term tends to zero uniformly on $\cB$.

\emph{Laws and moments.} Let $f\in\Sch(\R^2;\R^4)$ be real and $n$ even.
Since $\ell_i$ and $\chi_i$ stay in a compact subset of $(0,\infty)$, and
$p_1(h(\cdot/t))\le\max\{1,t\}^4p_1(h)$,
equations~\eqref{can:canonical-moments} and~\eqref{can:weighted} give
\[
 \E\bigl[\Psi_{\beta_i}(f)^n\bigr]
 =\sum_{\boldsymbol a\in\{1,\dots,4\}^n}
 S^{\boldsymbol a}_n[\Psi_{\beta_i}]\bigl(f^{a_1}\otimes\dots\otimes f^{a_n}\bigr)
 \le K_f^n\,n!,
\]
with $K_f$ independent of $i$. By the Cauchy--Schwarz inequality and
$\sqrt{(n-1)!(n+1)!}\le\sqrt2\,n!$, $\E|\Psi_{\beta_i}(f)|^n\le\sqrt2
K_f^nn!$ for every $n\ge1$. Hence
$\E\exp(\tau|\Psi_{\beta_i}(f)|)\le2\sqrt2$ for $0\le\tau\le(2K_f)^{-1}$,
uniformly in $i$. By H\"older's inequality the same holds, with a
smaller $\tau$, for $\sum_{j\le k}|\Psi_{\beta_i}(f_j)|$. The laws of
$(\Psi_{\beta_i}(f_1),\dots,\Psi_{\beta_i}(f_k))$ are therefore tight,
and all their polynomial moments are uniformly integrable. The moments
converge to the values of $F^{\rm can}$ by the strong convergence just
proved. Every subsequential limit law has these moments and a finite
exponential moment, so its characteristic function is analytic near the
origin and is determined by the moments. All subsequential limits
therefore coincide, which proves convergence in law and in all joint
moments.
\end{proof}

\subsection{Normalization at varying offsets}\label{can:sub-offsets}

We now apply Theorem~\ref{thm:relative-tails} to the trajectories of
Sections~\ref{sec:trajectories}--\ref{sec:hierarchy}. The following
definition collects the objects and parameter choices used in the rest
of this section.

\begin{definition}[Trajectory fields]\label{can:trajectories}
We use the runs, meshes, embeddings, normalizations and fields of
Section~\ref{hier:subsec:inputs}: for $P\in\{r,+,-\}$, $N\ge1$ and an offset
$s$, the trajectory of type $P$, depth $N$ and offset $s$ starts from the
bare coupling $\beta=\vartheta_N+s$, and its field is
\begin{equation}\label{can:trajectory-field}
 \phi_{P,N,s}(f)=B_{P,N,s}\,a_{P,N}^2\sum_{x\in\Z^2}
 f(a_{P,N}U_Px)\cdot q_x
 \qquad\text{under }\mu_{\vartheta_N+s},
\end{equation}
as in~\eqref{hier:eq:field}, with~\eqref{hier:eq:embeddings}
and~\eqref{hier:eq:field-normalization}. The additional choice of this
section concerns the offsets. Let $d=\cT_\pm-\cT_r$ be the inclined offset
(Proposition~\ref{prop:offset-matching}); $\cT_+=\cT_-$ by
Proposition~\ref{prop:inclined-canonical}, and $d$ depends only on $L$ and
the scalar prescriptions. The offset bound $\bar s$ is fixed after $L$ and
before $H$, with $\bar s>2\gamma+|d|$ (Appendix~\ref{app:constants}), and
$I=(-\bar s,\bar s)$ and $I_+$ are the offset intervals
of~\eqref{hier:eq:offsets}. Thus
\begin{equation}\label{can:offset-radius}
 [0,2\gamma]\subset I,\qquad |I\cap(I-d)|=2\bar s-|d|>\gamma .
\end{equation}
The coupling $H$ is large enough for all results of
Sections~\ref{sec:rg}--\ref{sec:os} with these offset intervals.
For $P=r$ we write $a_N$, $B_{N,s}$, $\phi_{N,s}$, and
$S^{\boldsymbol a}_{n,N,s}$ for the component moment
measures~\eqref{can:moment-measures} of $\phi_{N,s}$. For $s\in I$,
$F_s$ is the ordinary limiting hierarchy at offset $s$ of
Theorem~\ref{thm:hierarchy}.
\end{definition}

\begin{proposition}[Normalization at varying offsets]
\label{prop:offset-canonical}
Let the parameters and $F_s$ be as in
Definition~\ref{can:trajectories}.
\begin{enumerate}[label=(\roman*)]
\item For every $s\in I$, $F_s$ has a relative measure $\nu_s$ with
finite positive susceptibility $\chi(s)$ and second-moment length
$\ell(s)$. Put $G_s=F_s^{\rm can}$.
\item Let $N_i\to\infty$ and $s_i\to s\in I$, and put
$\beta_i=\vartheta_{N_i}+s_i$. Then
\begin{equation}\label{can:offset-cutoff}
 L^{-2N_i}B_{N_i,s_i}^2\chi_{\beta_i}\to\chi(s),\qquad
 L^{-N_i}\xi_{\beta_i}\to\ell(s).
\end{equation}
For every $n$ and $\boldsymbol a$, $S^{\boldsymbol a}_n[\Psi_{\beta_i}]\to
(G_s)^{\boldsymbol a}_n$ strongly in $\Sch'(\R^{2n})$. For every finite list of
real tests in $\Sch(\R^2;\R^4)$, the fields $\Psi_{\beta_i}$ converge
jointly in law and in all joint moments to the law determined by $G_s$.
\item The functions $\chi$ and $\ell$ are continuous on $I$. For all
$n$, $\boldsymbol a$ and $g\in\Sch(\R^{2n})$, the maps
$s\mapsto(F_s)^{\boldsymbol a}_n(g)$ and $s\mapsto(G_s)^{\boldsymbol a}_n(g)$ are
continuous on $I$.
\end{enumerate}
\end{proposition}

\begin{proof}
This is the $O(4)$ version of \Ccite{Prop.~14.6}. The proof has three
steps.

\emph{Step 1: hypotheses.} Let $N_i\to\infty$ and $s_i\to s\in I$.
Discarding finitely many terms, $s_i\in I$ and $N_i\ge\max(N_0,K_0)$,
where $N_0$ is the depth of Proposition~\ref{prop:collected-inputs} and
$K_0$ that of Theorem~\ref{thm:volume}. We verify hypotheses (b), (c)
and (e) of Theorem~\ref{thm:relative-tails} for
$\beta_i=\vartheta_{N_i}+s_i$, $a_i=L^{-N_i}$ and $B_i=B_{N_i,s_i}$. For
(e), the component moment measures $S^{\boldsymbol a}_{n,N_i,s_i}$ are nonnegative
and satisfy the unit-box bound of Lemma~\ref{lem:moment-majorants},
uniformly for $N\ge N_0$ and $s\in I_+$; by Theorem~\ref{thm:hierarchy}
they converge strongly in $\Sch'(\R^{2n})$ to the components of $F_s$.
For (b), Theorem~\ref{thm:volume} bounds the covariance of bounded
observables in axial slabs at physical distance $r$ by $e^{-mr}$ times
their supremum norms, with a physical exponent $m>0$ independent of
$N\ge K_0$ and $s\in I_+$. For (c), let $A_1=[0,1)^2$ and
$A_2=(3,0)+[0,1)^2$. These are the physical images of the terminal cells
of $Y_1=(0,0)$ and $Y_2=(3,0)$, so $\mathcal X_i(A_k)$ is the first component
$\mathcal X^1_{Y_k}$ of the cell sum~\eqref{hier:eq:cell-sum}. The two sites are
joined by three bonds, and Corollary~\ref{hier:two-cell} gives (c) with
$b_A=4$, $r_A=2$ and $c_A=\frac18$.

\emph{Step 2: (i) and (ii).} Theorem~\ref{thm:relative-tails}(iii)--(v)
shows that $F_s$ has relative measure $\nu_s=\nu$ with susceptibility
$\chi(s)=\chi_*$ and length $\ell(s)=\ell_*$ in $(0,\infty)$, and that
$\Psi_{\beta_i}$ converges to $F_s^{\rm can}=G_s$ in the stated senses.
Part (iv) of that theorem identifies $\chi_i$ and $\ell_i$ with the
quantities in~\eqref{can:offset-cutoff}. For (i) at a given $s\in I$,
use $N_i=i$ and $s_i=s$.

\emph{Step 3: continuity.} Let $\Upsilon(s)$ be one of $\chi(s)$, $\ell(s)$,
$(F_s)^{\boldsymbol a}_n(g)$ and $(G_s)^{\boldsymbol a}_n(g)$, and let
$\Upsilon_N(s)$ be the corresponding cutoff quantity
$L^{-2N}B_{N,s}^2\chi_{\vartheta_N+s}$, $L^{-N}\xi_{\vartheta_N+s}$,
$S^{\boldsymbol a}_{n,N,s}(g)$ or $S^{\boldsymbol a}_n[\Psi_{\vartheta_N+s}](g)$.
By (ii) and Theorem~\ref{thm:hierarchy},
$\Upsilon_{N_i}(s_i)\to\Upsilon(s)$ whenever $N_i\to\infty$ and
$s_i\to s\in I$. Let $s_i\to s\in I$. For each $i$ choose $N_i\ge i$
with $|\Upsilon_{N_i}(s_i)-\Upsilon(s_i)|\le1/i$, using the convergence at
the fixed offset $s_i$. Then
$\Upsilon(s_i)=\Upsilon_{N_i}(s_i)+O(1/i)\to\Upsilon(s)$.
\end{proof}

\subsection{Depth and inclination relations}\label{can:sub-two-scales}

\begin{proposition}[Depth and inclination relations]
\label{prop:two-scales}
Let the parameters be as in Definition~\ref{can:trajectories}, and let
$G_s$ and $\ell(s)$ be as in Proposition~\ref{prop:offset-canonical}.
\begin{enumerate}[label=(\roman*)]
\item If $s,s-\gamma\in I$, then $G_{s-\gamma}=G_s$ and
$\ell(s-\gamma)=L^{-1}\ell(s)$.
\item If $s,s+d\in I$, then $G_{s+d}=(O_+^{-1})_*G_s=(O_-^{-1})_*G_s$
and $\ell(s+d)=5^{-1}\ell(s)$.
\end{enumerate}
\end{proposition}

\begin{proof}
This is the $O(4)$ version of \Ccite{Prop.~15.1}. The proof has two
steps.

\emph{Step 1: one more ordinary step.} Let $s,s-\gamma\in I$ and
$\beta_N=\vartheta_N+s$. The law $\mu_{\beta_N}$ is described by the
ordinary trajectory of depth $N$ and offset $s$, and also by the
ordinary trajectory of depth $N+1$ and offset
\[
 s'_N=\beta_N-\vartheta_{N+1}=s-(\vartheta_{N+1}-\vartheta_N),\qquad
 \vartheta_{N+1}-\vartheta_N=\gamma+\frac1{2\pi}\log\frac{H_{N+1}}{H_N}
 \longrightarrow\gamma .
\]
Thus $s'_N\to s-\gamma\in I$. Proposition~\ref{prop:offset-canonical}(ii),
applied to both descriptions, gives $\Psi_{\beta_N}\to G_s$ and
$\Psi_{\beta_N}\to G_{s-\gamma}$. Both statements concern the same
fields $\Psi_{\beta_N}$, so $G_{s-\gamma}=G_s$. The same proposition
gives $L^{-N}\xi_{\beta_N}\to\ell(s)$ and
$L^{-(N+1)}\xi_{\beta_N}\to\ell(s-\gamma)$; hence
$\ell(s-\gamma)=L^{-1}\ell(s)$.

\emph{Step 2: an inclined first step.} Let $s,s+d\in I$,
$P\in\{+,-\}$ and $\beta_N=\vartheta_N+s$. Put $T_Py=O_P^{-1}y/5$ and
$r_N=B_{P,N,s}/B_{N,s}$. Since $a_{P,N}=a_N/5$ and
$a_{P,N}U_Px=T_P(a_Nx)$, \eqref{can:trajectory-field} gives the exact
identity
\begin{equation}\label{can:inclined-identity}
 \phi_{P,N,s}(f)=\frac{r_N}{25}\,\phi_{N,s}(f\circ T_P),
\end{equation}
and the same identity for the component moment measures
$S^{P,\boldsymbol a}_{n,N,s}$ of $\phi_{P,N,s}$:
\[
 S^{P,\boldsymbol a}_{n,N,s}(g)=\Bigl(\frac{r_N}{25}\Bigr)^n
 S^{\boldsymbol a}_{n,N,s}\bigl(g\circ T_P^{\times n}\bigr).
\]
By Proposition~\ref{prop:source-products},
$C^{-1}\le r_N\le C$ uniformly in $N$. Choose a subsequence along which
$r_N\to r_*>0$. Along it, Theorem~\ref{thm:hierarchy} gives convergence
of $S^{P,\boldsymbol a}_{n,N,s}$ to $(F_{s+d})^{\boldsymbol a}_n$ and of
$S^{\boldsymbol a}_{n,N,s}$ to $(F_s)^{\boldsymbol a}_n$ on $C_c^\infty$ tests. Hence
$(F_{s+d})^{\boldsymbol a}_n(g)=(r_*/25)^n(F_s)^{\boldsymbol a}_n(g\circ
T_P^{\times n})$ for $g\in C_c^\infty(\R^{2n})$, and then for
$g\in\Sch(\R^{2n})$ by density. Since $g\circ T_P^{\times n}
=g(\cdot/5)\circ(O_P^{-1})^{\times n}$, this means
by~\eqref{can:rescaled} that
\[
 F_{s+d}=\bigl((O_P^{-1})_*F_s\bigr)^{r_*/25,\,5}.
\]
Lemma~\ref{lem:canonical-rescaling}(i),(ii) gives
$\ell(s+d)=\ell(s)/5$, and Lemma~\ref{lem:canonical-rescaling}(iv)
gives $G_{s+d}=((O_P^{-1})_*F_s)^{\rm can}=(O_P^{-1})_*G_s$. This holds
for $P=+$ and for $P=-$, with the same $d$ because $\cT_+=\cT_-$.
\end{proof}

The next lemma isolates the topological part of the uniqueness
argument. Its input is only continuity and the two relations of
Proposition~\ref{prop:two-scales}.

\begin{lemma}[Constancy from two scale relations]\label{lem:dense-periods}
Let $L=2^{r_L}$ with $r_L\ge1$, $\gamma>0$, $d\in\R$ and $\bar s>0$ with
$2\bar s-|d|>\gamma$, and let $I=(-\bar s,\bar s)$. Let
$\ell:I\to(0,\infty)$ be continuous, and let $(G_s)_{s\in I}$ be a family
of hierarchies such that $s\mapsto(G_s)^{\boldsymbol a}_n(g)$ is continuous on
$I$ for all $n$, $\boldsymbol a$ and $g\in\Sch(\R^{2n})$. Assume
\begin{align}
 G_{s-\gamma}&=G_s,\quad \ell(s-\gamma)=L^{-1}\ell(s)
 &&\text{whenever }s,s-\gamma\in I,\label{can:D}\\
 G_{s+d}&=(O_+^{-1})_*G_s=(O_-^{-1})_*G_s,\quad \ell(s+d)=5^{-1}\ell(s)
 &&\text{whenever }s,s+d\in I.\label{can:T}
\end{align}
Then:
\begin{enumerate}[label=(\roman*)]
\item every $G_s$ is invariant under all rotations of $\R^2$, and $G_s$
does not depend on $s\in I$;
\item $d/\gamma$ is irrational, and $\ell$ extends uniquely to a
continuous function $\tilde\ell:\R\to(0,\infty)$ with
$\tilde\ell(x+\gamma)=L\tilde\ell(x)$ and
$\tilde\ell(x+d)=5^{-1}\tilde\ell(x)$ for all $x\in\R$.
\end{enumerate}
\end{lemma}

\begin{proof}
This is \Ccite{Lemma~15.2}, with the extension of $\ell$ stated
explicitly for later use. The proof has four steps.

\emph{Step 1: extension of $\ell$.} For $x\in\R$ choose $n\in\Z$ with
$x+n\gamma\in I$; this is possible because $|I|=2\bar s>\gamma$. Put
$\tilde\ell(x)=L^{-n}\ell(x+n\gamma)$. If also $x+n'\gamma\in I$ with
$n'>n$, then $x+j\gamma\in I$ for $n\le j\le n'$, and $n'-n$
applications of~\eqref{can:D} give
$L^{-n}\ell(x+n\gamma)=L^{-n'}\ell(x+n'\gamma)$. So $\tilde\ell$ is well
defined. It equals $\ell$ on $I$, it is continuous because near each
point the same $n$ can be used, and $\tilde\ell(x+\gamma)=L\tilde\ell(x)$.
Every function with the last property that equals $\ell$ on $I$ is
$\tilde\ell$. Let $J=I\cap(I-d)$, an open interval of length
$2\bar s-|d|>\gamma$. For $x\in\R$ choose $n$ with $x+n\gamma\in J$.
Then $x+n\gamma+d\in I$, and~\eqref{can:T} gives
$\tilde\ell(x+d)=L^{-n}\ell(x+n\gamma+d)=L^{-n}\ell(x+n\gamma)/5
=\tilde\ell(x)/5$.

\emph{Step 2: irrationality.} Suppose $d/\gamma=p/q$ with $p\in\Z$ and
$q\ge1$. Then $qd=p\gamma$, and Step 1 gives
$5^{-q}\tilde\ell(0)=\tilde\ell(qd)=\tilde\ell(p\gamma)=L^p\tilde\ell(0)$.
Thus $5^{-q}=2^{r_Lp}$, which is impossible by unique factorization.
Hence $d/\gamma\notin\mathbb Q$, and the group $\Z\gamma+\Z d$ is dense
in $\R$.

\emph{Step 3: rotations.} Let $s\in J$. By~\eqref{can:T},
$(O_+^{-1})_*G_s=(O_-^{-1})_*G_s$. Since $U_*V_*=(UV)_*$ and
$O_-=O_+^{-1}$, applying $(O_+)_*$ gives $G_s=(O_+^2)_*G_s$, so $G_s$ is
invariant under the rotation by $2\thetastar$. The number
$\thetastar/\pi$ is irrational (see the proof of
Corollary~\ref{cor:symmetries}\ref{hier:sym-euclid}), so the powers of
the rotation by $2\thetastar$ are dense in $SO(2)$. For
$g\in\Sch(\R^{2n})$ the map $U\mapsto(G_s)^{\boldsymbol a}_n(g\circ
U^{\times n})$ is continuous on $SO(2)$, because $(G_s)^{\boldsymbol a}_n$ is
tempered and $U\mapsto g\circ U^{\times n}$ is continuous into
$\Sch(\R^{2n})$. Hence $G_s$ is $SO(2)$ invariant, and~\eqref{can:T}
gives $G_{s+d}=G_s$ for $s\in J$.

\emph{Step 4: constancy.} For $x\in\R$ put $\tilde G_x=G_{x+n\gamma}$
with $x+n\gamma\in I$; by~\eqref{can:D} this does not depend on $n$, and
$\tilde G_x=G_x$ for $x\in I$. Choosing $n$ with $x+n\gamma\in J$, Step
3 shows that $\tilde G_x$ is $SO(2)$ invariant and that
$\tilde G_{x+d}=G_{x+n\gamma+d}=G_{x+n\gamma}=\tilde G_x$. Also
$\tilde G_{x+\gamma}=\tilde G_x$. For fixed $n$, $\boldsymbol a$ and $g$ the
function $x\mapsto(\tilde G_x)^{\boldsymbol a}_n(g)$ is continuous and has
the dense group of periods $\Z\gamma+\Z d$, so it is constant.
Restriction to $I$ proves (i).
\end{proof}

\subsection{The canonical limit through all bare couplings}
\label{can:sub-all-beta}

Every large bare coupling has a description by an ordinary trajectory
with offset in $[0,2\gamma)$. Indeed $\vartheta_0=H$, and
$\vartheta_{N+1}-\vartheta_N=\gamma+(2\pi)^{-1}\log(1+\gamma/H_N)\in
(\gamma,2\gamma)$. For $\beta\ge H$ let
\begin{equation}\label{can:N-beta}
 N(\beta)=\max\{N\ge0:\vartheta_N\le\beta\},\qquad
 s_\beta=\beta-\vartheta_{N(\beta)}\in[0,2\gamma)\subset I .
\end{equation}
Then $N(\beta)<\infty$, and $N(\beta)\to\infty$ as $\beta\to\infty$.

\begin{theorem}[Canonical limit through all bare couplings]
\label{thm:all-beta}
Let the parameters be as in Definition~\ref{can:trajectories}, and let
$G_s$ be as in Proposition~\ref{prop:offset-canonical}. There is a
hierarchy $G$ with $G_s=G$ for every $s\in I$. It is invariant under all
rotations of $\R^2$, and its susceptibility and second-moment length
are one. As $\beta\to\infty$ through all real values:
\begin{enumerate}[label=(\roman*)]
\item $\xi_\beta\to\infty$;
\item for all $n$ and $\boldsymbol a$, $S^{\boldsymbol a}_n[\Psi_\beta]\to G^{\boldsymbol a}_n$
strongly in $\Sch'(\R^{2n})$;
\item for every finite list of real tests
$f_1,\dots,f_k\in\Sch(\R^2;\R^4)$,
$(\Psi_\beta(f_1),\dots,\Psi_\beta(f_k))$ converges in law and in all
joint moments to the unique law with the moments given by $G$.
\end{enumerate}
\end{theorem}

\begin{proof}
This follows the proof of \Ccite{Thm.~1.1}. The proof has two steps.

\emph{Step 1: one hierarchy.} By Propositions~\ref{prop:offset-canonical}
and~\ref{prop:two-scales}, the family $(G_s)$ and the function $\ell$
satisfy the hypotheses of Lemma~\ref{lem:dense-periods}; the condition
$2\bar s-|d|>\gamma$ is~\eqref{can:offset-radius}. Hence $G_s=G$ for all
$s\in I$, and $G$ is rotation invariant. By
Lemma~\ref{lem:canonical-rescaling}(iii), $G=F_s^{\rm can}$ has
susceptibility and second-moment length one.

\emph{Step 2: every bare coupling.} Let $\beta_j\to\infty$. A
subsequence has $s_{\beta_j}\to s\in[0,2\gamma]\subset I$, and along it
$\beta_j=\vartheta_{N(\beta_j)}+s_{\beta_j}$ with $N(\beta_j)\to\infty$.
Proposition~\ref{prop:offset-canonical}(ii) gives, along this
subsequence, $L^{-N(\beta_j)}\xi_{\beta_j}\to\ell(s)>0$, hence
$\xi_{\beta_j}\to\infty$, and the convergence of $\Psi_{\beta_j}$ to
$G_s=G$ in the senses (ii) and (iii). Thus every sequence tending to
infinity has a subsequence along which (i)--(iii) hold, with the same
limits. If one of the assertions failed, some sequence $\beta_j\to\infty$
would stay outside a fixed neighborhood of the claimed limit, and it
would have no such subsequence. For (ii) the neighborhood is defined by
a bounded subset of $\Sch(\R^{2n})$ and an $\eps>0$; for (iii) it is a
neighborhood for a metric of convergence in law.
\end{proof}

\begin{corollary}[Independence of the prescription]\label{cor:prescriptions}
\leavevmode
\begin{enumerate}[label=(\roman*)]
\item The hierarchy $G$ of Theorem~\ref{thm:all-beta} does not depend on
the parameters fixed in Definition~\ref{can:trajectories}: the block
factor $L$, the terminal coupling $H$, the offset radius and the
auxiliary constants of Sections~\ref{sec:rg}--\ref{sec:os}.
\item Let $\beta'_i\to\infty$, $a'_i\in(0,\frac12]$ with $a'_i\to0$, and
$B'_i>0$. Suppose that the fields
$\phi'_i(f)=B'_ia'^2_i\sum_xf(a'_ix)\cdot q_x$ under $\mu_{\beta'_i}$
satisfy hypotheses (b), (c) and (e) of Theorem~\ref{thm:relative-tails},
with limit hierarchy $F'$. Then $F'$ has finite positive susceptibility
$\chi'$ and second-moment length $\ell'$,
$a'_i\xi_{\beta'_i}\to\ell'$, $B'^2_ia'^2_i\chi_{\beta'_i}\to\chi'$, and
$F'^{\,\rm can}=G$.
\end{enumerate}
\end{corollary}

\begin{proof}
This is the $O(4)$ version of \Ccite{Lemma~14.7} and of the last step of
the proof of \Ccite{Thm.~1.1}.
(i) Theorem~\ref{thm:all-beta}, applied with other admissible
parameters, gives a hierarchy $G'$ with $S^{\boldsymbol a}_n[\Psi_\beta]\to
G'^{\boldsymbol a}_n$ as $\beta\to\infty$. The fields $\Psi_\beta$ depend only on
$\beta$, so $G'=G$.
(ii) Theorem~\ref{thm:relative-tails}(iii)--(v) gives the assertions
about $\chi'$ and $\ell'$, and $S^{\boldsymbol a}_n[\Psi_{\beta'_i}]\to
(F'^{\,\rm can})^{\boldsymbol a}_n$. Theorem~\ref{thm:all-beta}(ii) gives
$S^{\boldsymbol a}_n[\Psi_{\beta'_i}]\to G^{\boldsymbol a}_n$. Hence $F'^{\,\rm can}=G$.
\end{proof}

Part (ii) applies, for example, to the ordinary hierarchies at any offset
built with other admissible parameters: their hypotheses are verified as
in Step 1 of the proof of Proposition~\ref{prop:offset-canonical}. In
particular, a bounded change of the bare offset or of the terminal
coupling changes the unnormalized physical length and field factor, but
not the canonical rescaling.

\subsection{The second-moment length}\label{can:sub-length}

The two relations of Proposition~\ref{prop:two-scales} also determine
the length function and the inclined offset. The following proposition
is new.

\begin{proposition}[Second-moment length asymptotics]\label{prop:length}
Let the parameters be as in Definition~\ref{can:trajectories}, and let
$\ell$ be as in Proposition~\ref{prop:offset-canonical}. Then:
\begin{enumerate}[label=(\roman*)]
\item $d=-(\log5)/\pi$;
\item $\ell(s)=\ell(0)e^{\pi s}$ for all $s\in I$;
\item as $\beta\to\infty$ through all real values,
\begin{equation}\label{can:length-limit}
 \xi_\beta\sqrt\beta\,e^{-\pi\beta}\longrightarrow
 A:=\ell(0)\sqrt H\,e^{-\pi H}\in(0,\infty).
\end{equation}
\end{enumerate}
The limit $A$ depends only on the lattice model. In particular
$\ell(0)\sqrt He^{-\pi H}$ does not depend on the parameters fixed in
Definition~\ref{can:trajectories}.
\end{proposition}

\begin{proof}
The proof has three steps.

\emph{Step 1: the inclined offset.} By
Propositions~\ref{prop:offset-canonical} and~\ref{prop:two-scales},
Lemma~\ref{lem:dense-periods} applies. Let $\tilde\ell$ be the
extension of $\ell$ from Lemma~\ref{lem:dense-periods}(ii), and put
$p(x)=\log\tilde\ell(x)-\pi x$. Since $\pi\gamma=\log L$,
\[
 p(x+\gamma)=p(x)+\log L-\pi\gamma=p(x),
\]
so $p$ is continuous and $\gamma$-periodic, hence bounded. Also
$p(x+d)-p(x)=-\log5-\pi d$ for every $x$, so
$p(jd)=p(0)+j(-\log5-\pi d)$ for $j\in\Z$. Boundedness forces
$-\log5-\pi d=0$, which is (i).

\emph{Step 2: the length function.} By Step 1, $p$ has the periods
$\gamma$ and $d$. By Lemma~\ref{lem:dense-periods}(ii), $d/\gamma$ is
irrational (indeed $d/\gamma=-\log5/\log L$), so $\Z\gamma+\Z d$ is
dense in $\R$. The continuous function $p$ is therefore constant, equal
to $p(0)=\log\ell(0)$. Thus $\tilde\ell(x)=\ell(0)e^{\pi x}$, which
gives (ii).

\emph{Step 3: asymptotics.} By the definition of $\vartheta_N$ and
$\pi\gamma=\log L$,
\begin{equation}\label{can:theta-exp}
 e^{\pi\vartheta_N}=e^{\pi H}L^N\Bigl(\frac{H_N}{H}\Bigr)^{1/2}.
\end{equation}
For $\beta\ge H$ let $N=N(\beta)$ and $s_\beta$ be as
in~\eqref{can:N-beta}. Then $\beta=\vartheta_N+s_\beta$, and
\begin{equation}\label{can:length-factor}
 \xi_\beta\sqrt\beta\,e^{-\pi\beta}
 =\bigl(L^{-N}\xi_\beta\,e^{-\pi s_\beta}\bigr)\cdot\sqrt H\,e^{-\pi H}
 \cdot\Bigl(\frac{\beta}{H_N}\Bigr)^{1/2}.
\end{equation}
The last factor tends to one, since
$\beta/H_N=1+\bigl((2\pi)^{-1}\log(H_N/H)+s_\beta\bigr)/H_N$ and
$N\to\infty$. For the first factor let $\beta_j\to\infty$. A
subsequence has $s_{\beta_j}\to s\in[0,2\gamma]$. Along it,
Proposition~\ref{prop:offset-canonical}(ii) gives
$L^{-N(\beta_j)}\xi_{\beta_j}\to\ell(s)$, so the first factor tends to
$\ell(s)e^{-\pi s}=\ell(0)$ by (ii). Since every sequence has a
subsequence with the same limit $\ell(0)$, the first factor tends to
$\ell(0)$ as $\beta\to\infty$. This proves (iii); $A>0$ because
$\ell(0)>0$ (Proposition~\ref{prop:offset-canonical}(i)). Finally
$\xi_\beta$ depends only on $\beta$, so the limit $A$ is the same for
all admissible parameters.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:B}]
Proposition~\ref{prop:length}(iii).
\end{proof}

\begin{remark}[The factor $\sqrt\beta$]\label{can:sqrt-beta}
The power of $\beta$ in~\eqref{can:length-limit} comes from the
logarithmic term of the reference trajectory $\vartheta_N$,
through~\eqref{can:theta-exp}. That term is dictated by R's second
limiting kick $\kappa_\infty=-\gamma/(2\pi)$
(Theorem~\ref{thm:R-calibration}, \Rcite{Thm.~6.1}). Along an admitted
trajectory the precise coupling obeys
$b_{j-1}=b_j+\alpha_h+\kappa_h/b_j+\Delta_j$, with $\alpha_h\to-\gamma$,
$\kappa_h\to-\gamma/(2\pi)$ and $\sum_j|\Delta_j|<\infty$
(Theorems~\ref{thm:R-step} and~\ref{thm:R-calibration}). Since
$\sum_{j=1}^N\gamma/(2\pi H_j)=(2\pi)^{-1}\log(H_N/H)+O(H^{-1})$, the
second kick produces exactly the term $(2\pi)^{-1}\log(H_j/H)$ of
$\vartheta_j$. This is why admitted trajectories with bounded offsets
stay at bounded distance from $\vartheta_j$
(Lemma~\ref{lem:admission}). The resulting power $\beta^{-1/2}$ is the
two-loop prediction: for the $O(N)$ models
$\xi\propto\beta^{-1/(N-2)}e^{2\pi\beta/(N-2)}$~\cite{BZJ76}, which is
$\beta^{-1/2}e^{\pi\beta}$ at $N=4$ (Section~\ref{sec:intro}). In the
notation of this paper, R's calibration of the depth at fixed terminal
coupling, $N\log L=\pi\beta-\frac12\log\beta+O(1)$
\Rcite{eq.~(1.9)}, is the same computation.
\end{remark}

\subsection{Proof of Theorem~\ref{thm:A}}\label{subsec:proof-A}

The properties of $G$ are transferred from the unnormalized hierarchies
$F_s$ through the dilation $G=F_s^{\rm can}$. The next lemma records
what such a dilation preserves. For $g\in\Sch(\R^{2n})$ we use the
Schwartz seminorms $|g|_p$ of~\eqref{hier:eq:schwartz-seminorm}. Let
$\theta$ be the reflection of the Euclidean time coordinate, and let the
positive-time test sequences, the Osterwalder--Schrader form
$\langle\cdot,\cdot\rangle_F$, the time translations and the
reconstructed Hamiltonian $\HS$ of a hierarchy $F$ be those of
Theorem~\ref{thm:OS}; the form is~\eqref{os:eq:reflection-form}, with the
antilinear reflection $\Theta$ of test sequences and with the Schwinger
functions of $F$ in place of $S_n$.

\begin{lemma}[Dilations of a reflection-positive hierarchy]
\label{can:dilation}
Let $F$ be a hierarchy, and let $c,l>0$.
\begin{enumerate}[label=(\roman*)]
\item If $F$ has one of the following properties, so does $F^{c,l}$:
permutation symmetry; reality; internal $O(4)$ covariance; invariance
under the Euclidean group of $\R^2$; reflection positivity with respect
to $\theta$; clustering; the bound
$|F^{\boldsymbol a}_n(g)|\le K^nn!\,|g|_{4n}$, which holds for $F^{c,l}$
with $K$ replaced by $cK\max\{l,l^{-1}\}^4$.
\item If $F$ satisfies the hypotheses of Theorem~\ref{thm:OS}, so does
$F^{c,l}$. There is a unitary map $\mathcal U$ from the reconstruction
space of $F^{c,l}$ onto that of $F$ with $\mathcal U\Omega=\Omega$ and
$\mathcal Ue^{-t\HS^{c,l}}=e^{-lt\HS}\,\mathcal U$ for $t\ge0$. Hence
$\mathcal U\HS^{c,l}\mathcal U^{-1}=l\HS$. In particular, if
$\ker\HS=\C\Omega$ and $\HS\ge m$ on $\Omega^\perp$ for some $m>0$,
then $\ker\HS^{c,l}=\C\Omega$ and $\HS^{c,l}\ge l\,m$ on
$\Omega^\perp$.
\item The connected Schwinger functions satisfy
$(F^{c,l})^{T,\boldsymbol a}_n(g)=c^nF^{T,\boldsymbol a}_n(g(\cdot/l))$. If
$f_1,\dots,f_4$ have time supports in disjoint ordered intervals and
$F^{T,(1,1,1,1)}_4(f_1\otimes\dots\otimes f_4)\ne0$, then the tests
$\tilde f_k=f_k(l\,\cdot)$ have time supports in disjoint ordered intervals and
$(F^{c,l})^{T,(1,1,1,1)}_4(\tilde f_1\otimes\dots\otimes\tilde f_4)\ne0$.
\end{enumerate}
\end{lemma}

\begin{proof}
This is the $O(4)$ version of the proof of \Ccite{Cor.~1.3}.

(i) The dilation $x\mapsto lx$ commutes with rotations, reflections and
$\theta$, maps positive times to positive times, and conjugates the
translation by $a$ into the translation by $la$:
$(F^{c,l})^{\boldsymbol a}_n(g(\cdot-a))=c^nF^{\boldsymbol a}_n\bigl(g(\cdot/l)
(\cdot-la)\bigr)$. The factor $c^n$ is a positive constant per
insertion, and internal $O(4)$ acts only on the component indices. These
facts give the first six properties; for reflection positivity see
the identity~\eqref{can:OS-dilation} below. For the growth bound, a
derivative of order $k$ of $g(\cdot/l)$ at $x$ is $l^{-k}$ times the
same derivative of $g$ at $x/l$, and
$1+l^2|y|^2\le\max\{1,l\}^2(1+|y|^2)$. Substituting $x=ly$
in~\eqref{hier:eq:schwartz-seminorm} gives
$|g(\cdot/l)|_p\le\max\{1,l^{-1}\}^p\max\{1,l\}^p|g|_p
=\max\{l,l^{-1}\}^p|g|_p$; take $p=4n$.

(ii) For a positive-time test sequence $u=(u_n)$ put
$(Du)_n=c^nu_n(\cdot/l)$. The map $D$ is a linear bijection of the
positive-time test sequences, it preserves the coincidence-flat
condition, and since $\theta$ commutes with the dilation, so does the
antilinear reflection $\Theta$ of test sequences. Hence, for positive-time
test sequences $u$ and $v$,
\begin{equation}\label{can:OS-dilation}
 \langle Du,Dv\rangle_F=\sum_{n,m}c^{n+m}F_{n+m}
 \bigl((\Theta u_n\otimes v_m)(\cdot/l)\bigr)
 =\langle u,v\rangle_{F^{c,l}} .
\end{equation}
So $D$ maps null vectors onto null vectors and induces a unitary
$\mathcal U$ between the reconstruction spaces. It fixes the vacuum, the
class of $(1,0,0,\dots)$. If $\tau_t$ translates all arguments by $t$ in
Euclidean time, then $(D\tau_tu)_n=c^nu_n(\cdot/l-te_0)
=(\tau_{lt}Du)_n$. Hence $\mathcal Ue^{-t\HS^{c,l}}=e^{-lt\HS}\mathcal U$
for $t\ge0$, and the generators satisfy
$\mathcal U\HS^{c,l}\mathcal U^{-1}=l\HS$. The hypotheses of
Theorem~\ref{thm:OS} for $F^{c,l}$ follow from (i).

(iii) The connected functions are finite sums of products of the
$F^{\boldsymbol a}_k$ over partitions of the insertions, and every term of
order $n$ scales as in~\eqref{can:rescaled}. Since $\tilde f_k(\cdot/l)=f_k$,
$(F^{c,l})^{T}_4(\tilde f_1\otimes\dots\otimes\tilde f_4)=c^4F^T_4(f_1\otimes\dots
\otimes f_4)\ne0$. The support of $\tilde f_k$ is $l^{-1}\supp f_k$, so the
time supports remain in disjoint ordered intervals.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:A}]
Fix $s\in I$. By Theorem~\ref{thm:all-beta} and
Proposition~\ref{prop:offset-canonical},
$G=G_s=F_s^{\,c_s,\ell(s)}$ with $c_s=(\ell(s)\sqrt{\chi(s)})^{-1}$.
We verify the five assertions of Theorem~\ref{thm:A} in order.

(i) \emph{Convergence.} Theorem~\ref{thm:all-beta} gives
$\xi_\beta\to\infty$, the strong convergence in $\Sch'$ of all component
Schwinger functions of $\Psi_\beta$ to those of $G$, and the joint
convergence in law and in all moments of every finite list of
$\Psi_\beta(f_j)$, through all real $\beta\to\infty$. By
Corollary~\ref{cor:prescriptions}(i), $G$ does not depend on the
parameters of the construction.

(ii) \emph{Normalization.} By Theorem~\ref{thm:all-beta}, $G$ has
susceptibility and second-moment length one.

(iii) \emph{Osterwalder--Schrader properties.}
Corollary~\ref{cor:symmetries} gives for $F_s$ permutation symmetry,
reality, internal $O(4)$ covariance, invariance under translations and
reflections, and joint reflection positivity of the four components, and
Theorem~\ref{thm:hierarchy}\ref{hier:th-growth} gives
$|(F_s)^{\boldsymbol a}_n(g)|\le C^nn!\,|g|_{4n}$.
Lemma~\ref{lem:clustering} gives clustering. By
Lemma~\ref{can:dilation}(i), $G$ inherits all these properties, with
the growth constant $c_sC\max\{\ell(s),\ell(s)^{-1}\}^4$.
Rotation invariance of $G$ is part of Theorem~\ref{thm:all-beta}. The
component Schwinger functions of $F_s$ are nonnegative Radon measures
(Theorem~\ref{thm:hierarchy}), and~\eqref{can:rescaled} with $c_s>0$
shows that those of $G$ are as well.

(iv) \emph{Reconstruction and gap.}
Proposition~\ref{prop:reconstruction} applies to $F_s$. It gives the
hypotheses of Theorem~\ref{thm:OS} for $F_s$, a local tempered Wightman
theory of four Hermitian scalar fields in $1+1$ dimensions with positive
metric and the spectrum condition, and a unique vacuum. By
Proposition~\ref{prop:reconstruction}\ref{os:rec-gap},
$\HS_{\rm OS}\ge m_{\rm gap}(s)>0$ on the vacuum complement, where
$m_{\rm gap}(s)=c\sqrt H\,e^{-\pi(H+s)}$ is the gap
bound~\eqref{os:eq:m-gap}. By Lemma~\ref{can:dilation}(ii), $G$
satisfies the hypotheses of Theorem~\ref{thm:OS}. Hence $G$ reconstructs
a local tempered Wightman theory of four Hermitian scalar fields in $1+1$
dimensions with positive metric and the spectrum condition. Its vacuum is
unique, and its Hamiltonian satisfies
$\HS_{\rm can}=\mathcal U^{-1}\ell(s)\HS_{\rm OS}\,\mathcal U\ge
\ell(s)\,m_{\rm gap}(s)>0$ on the vacuum complement.

(v) \emph{Non-Gaussianity.} Proposition~\ref{prop:non-gaussian} gives
four real tests with time supports in disjoint ordered intervals on
which the connected first-component four-point function of $F_s$ is
nonzero, and a nonzero vacuum complement. Lemma~\ref{can:dilation}(iii)
and~(ii) transfer both statements to $G$.
\end{proof}

\begin{remark}[Mass gap and second-moment length]\label{can:gap-length}
Let $c,C$ be the constants of Theorem~\ref{thm:R-gap}. By
Proposition~\ref{prop:length}(ii) and the definition of $A$
in~\eqref{can:length-limit}, $\ell(s)\,m_{\rm gap}(s)=cA$ for every
$s\in I$, so the bound obtained in the proof of Theorem~\ref{thm:A}(iv)
reads $\HS_{\rm can}\ge cA$ on the vacuum complement.
Theorem~\ref{thm:R-gap} and Proposition~\ref{prop:length}(iii) also give
$cA\le\liminf_{\beta\to\infty}m_{\rm lat}(\beta)\,\xi_\beta\le
\limsup_{\beta\to\infty}m_{\rm lat}(\beta)\,\xi_\beta\le CA$. E states
the exact asymptotics
$m_{\rm lat}(\beta)e^{\pi\beta}/\sqrt\beta\to32e^{\pi/4-1/2}$
\Ecite{Thm.~1.1}, the lattice counterpart of the mass-gap formula
of~\cite{HMN90,HN90}. If that result is also assumed, then
$m_{\rm lat}(\beta)\,\xi_\beta\to32e^{\pi/4-1/2}A$.
\end{remark}
\newcommand{\per}{\operatorname{per}} 
\providecommand{\mathscr}{\mathcal}

\section{Spectral structure and the proof of Theorem~\ref{thm:C}}
\label{sec:spectral}

This section proves Theorem~\ref{thm:C}. Subsections~\ref{spec:finite-graph}
and~\ref{spec:ward} contain inequalities for the $O(4)$ ferromagnet on an
arbitrary finite graph. Subsections~\ref{spec:tails}--\ref{spec:even} apply
them to the reference field $\Phi_H$ at a fixed terminal coupling $H$, and
Subsection~\ref{subsec:proof-C} transfers the results to the canonical
theory of Theorem~\ref{thm:A}.

The finite-graph covariance estimates of Subsection~\ref{spec:finite-graph}
are due to~\cite{OpenAI_E}, and the even-sector threshold of
Subsection~\ref{spec:even} is the continuum form of lattice results
of~\cite{OpenAI_E,OpenAI_P3}; the attributions are made precise at the start
of each subsection. The circular permanent bound
(Theorem~\ref{thm:permanent}), the charge--energy inequality
(Theorem~\ref{thm:charge-energy}), the covariance bound for cosines of
smeared fields (Lemma~\ref{con:cosine}) and the resulting continuum even
threshold at fixed time (Theorem~\ref{thm:even-threshold}) are new.

\subsection{Finite-graph correlation inequalities}\label{spec:finite-graph}

The results of this subsection are due to~\cite{OpenAI_E}:
Lemma~\ref{lem:association} is \Ecite{Lemma~2.1}, and
Proposition~\ref{prop:sector-covariance} is the even case of
\Ecite{Prop.~2.2}, here with an explicit constant. That proof adapts the
three-component argument of \Pcite{\S4} (\Pcite{Lemma~4.2} and
\Pcite{Prop.~4.1}) and the conditional two-circle argument of
\Rcite{\S3.11}. The sign statements of Lemma~\ref{lem:association} are
classical for rotators with at most four components
\cite{KPV76,Dunlop76,MonroePearce79}. The device of
Lemma~\ref{spec:lem:pairings}(b), which assigns distinct components to two
crossing pairs of a positive pairing expansion, also appears in
\cite[App.~E]{DePolsi19} for composite operators at two points. We include
concise proofs for completeness, and because
Subsection~\ref{spec:even} uses a refinement that keeps track of the
endpoints of crossing pairs (Lemma~\ref{con:cosine}).

\paragraph{Setting.}
Let $\mathcal G=(V,E)$ be a finite graph with couplings $J_{xy}\ge0$,
$xy\in E$. Spins $q_x\in S^3\subset\R^4$, $x\in V$, have the law
\begin{equation}\label{spec:graph-law}
 \nu_J(\dd q)=Z_J^{-1}\exp\Bigl(\sum_{xy\in E}J_{xy}\,q_x\cdot q_y\Bigr)
 \prod_{x\in V}\omega(\dd q_x),
\end{equation}
with expectation $\E=\E_J$. The law is invariant under the simultaneous
rotation $q_x\mapsto Rq_x$ for every $R\in O(4)$; in particular it is
invariant under permutations of the four components and under the reversal
of a single component. The index $a$ of $q^a_x$ is its \emph{component}. A \emph{monomial} is a product
$\prod_{b\in\mathcal S}q^{a_b}_{x_b}$ over a finite list $\mathcal S$ of
labeled \emph{slots}; slot $b$ carries a site $x_b$ and a component $a_b$, and
different slots may carry the same site. Its degree is $|\mathcal S|$. It
is \emph{single-component} if all its components agree, and \emph{even in component
$a$} if an even number of its slots have component $a$. Covariances are
bilinear, as in Section~\ref{sec:os}. Put
\[
 G(x,y)=\E[q^1_xq^1_y]\qquad(x,y\in V);
\]
by component symmetry $\E[q^a_xq^a_y]=G(x,y)$ for every component $a$.

\paragraph{Classical inputs.}
Three classical facts are used, the first two conditionally on auxiliary
variables.
\begin{enumerate}[label=(\roman*)]
\item For a plane rotator on a finite graph, with angles
 $\varphi_x\in\R/2\pi\Z$, uniform a priori measure and Gibbs factor
 $\exp\sum_{xy}K_{xy}\cos(\varphi_x-\varphi_y)$ with $K_{xy}\ge0$,
 Ginibre's inequalities~\cite{Ginibre70} state that for all $k,l\in\Z^V$
 \begin{equation}\label{spec:ginibre}
  \E\cos(k\cdot\varphi)\ge0,\qquad
  \Cov\bigl(\cos(k\cdot\varphi),\cos(l\cdot\varphi)\bigr)\ge0 .
 \end{equation}
 The first follows by expanding the Gibbs factor into cosines with
 nonnegative coefficients. The second follows from the duplicate-variable
 substitution $(\varphi,\varphi')=(\theta+\theta',\theta-\theta')$, which
 writes twice the covariance as a nonnegative combination of squares; see
 \Ecite{eq.~(2.2)} or \Rcite{\S3.11.1}. Since
 $\partial_{K_{xy}}\E\cos(k\cdot\varphi)
 =\Cov(\cos(k\cdot\varphi),\cos(\varphi_x-\varphi_y))$, every cosine mean
 is nondecreasing in every coupling.
\item For a zero-field ferromagnetic Ising model, the
 Griffiths--Kelly--Sherman inequalities~\cite{Griffiths67,KellySherman68}
 give the two statements of~\eqref{spec:ginibre} for products of spins.
 Hence such means are nondecreasing in every coupling.
\item Let a probability density on a product of compact intervals be
 continuous, smooth and strictly positive in the interior, and let its
 logarithm have nonnegative mixed second derivatives there. Then it
 satisfies the FKG lattice condition, and the law is \emph{associated}: any
 two bounded coordinatewise nondecreasing functions have nonnegative
 covariance~\cite{FKG71}. For such densities on products of intervals,
 association follows by induction on the number of coordinates, as in
 \Rcite{\S3.11.1}.
\end{enumerate}

\paragraph{Two conditional rotators.}
At every site write
\begin{equation}\label{spec:two-planes}
 q_x=(\cos\alpha_x\cos\varphi_x,\ \cos\alpha_x\sin\varphi_x,\
      \sin\alpha_x\cos\psi_x,\ \sin\alpha_x\sin\psi_x),
 \qquad\alpha_x\in[0,\tfrac\pi2],\quad\varphi_x,\psi_x\in\R/2\pi\Z .
\end{equation}
Under $\omega$, $\alpha_x$ has density $\sin(2\alpha_x)$ on $[0,\frac\pi2]$,
and $\varphi_x,\psi_x$ are independent and uniform. Since
$q_x\cdot q_y=\cos\alpha_x\cos\alpha_y\cos(\varphi_x-\varphi_y)
+\sin\alpha_x\sin\alpha_y\cos(\psi_x-\psi_y)$, conditionally on
$\alpha=(\alpha_x)_{x\in V}$ the arrays $\varphi$ and $\psi$ are independent
plane rotators with couplings
\begin{equation}\label{spec:conditional-couplings}
 J^\varphi_{xy}(\alpha)=J_{xy}\cos\alpha_x\cos\alpha_y,\qquad
 J^\psi_{xy}(\alpha)=J_{xy}\sin\alpha_x\sin\alpha_y .
\end{equation}
Components $1,2$ form the \emph{first plane} and components $3,4$ the
\emph{second plane}. The $\alpha$-marginal has density proportional to
$\prod_x\sin(2\alpha_x)\cdot Z^\varphi(\alpha)Z^\psi(\alpha)$, where
$Z^\varphi,Z^\psi$ are the conditional partition functions. Arrays $\alpha$
are ordered coordinatewise, and ``nondecreasing in $\alpha$'' means
coordinatewise nondecreasing.

\begin{lemma}[Association and single-component signs]\label{lem:association}
For the law~\eqref{spec:graph-law} the following hold.
\begin{enumerate}[label=(\alph*)]
\item The $\alpha$-marginal is associated.
\item Let $M$ be an even single-component monomial. If its component is $1$ or
 $2$, then $\E[M\mid\alpha]$ is nonnegative and nonincreasing in $\alpha$.
 If its component is $3$ or $4$, then $\E[M\mid\alpha]$ is nonnegative and
 nondecreasing in $\alpha$.
\item Let $P,Q$ be even single-component monomials of components $a,b$. Then
 $\Cov(P,Q)\ge0$ if $a=b$, and $\Cov(P,Q)\le0$ if $a\ne b$.
\item For a plane rotator on a finite graph with couplings $K_{xy}\ge0$
 and spins $(\cos\varphi_x,\sin\varphi_x)$, statement~(c) holds for even
 monomials in the two coordinates.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) For $x\ne y$ let $U^\varphi=\sum_eJ^\varphi_e(\alpha)O_e$ with
$O_e=\cos(\varphi_x-\varphi_y)$ for $e=xy$. Then
\[
 \partial_{\alpha_x}\partial_{\alpha_y}\log Z^\varphi
 =\sum_e\E[O_e\mid\alpha]\,\partial_{\alpha_x}\partial_{\alpha_y}J^\varphi_e
 +\sum_{e,f}\Cov(O_e,O_f\mid\alpha)\,
     \partial_{\alpha_x}J^\varphi_e\,\partial_{\alpha_y}J^\varphi_f ,
\]
and similarly for $\psi$. The conditional means and covariances are
nonnegative by~\eqref{spec:ginibre}. All first derivatives of the
couplings $J^\varphi$ are nonpositive and all those of $J^\psi$ are
nonnegative, so the products of first derivatives are nonnegative. A mixed
derivative $\partial_{\alpha_x}\partial_{\alpha_y}J_e$ with $x\ne y$ vanishes
unless $e=xy$, where it equals $J_{xy}\sin\alpha_x\sin\alpha_y\ge0$ for
$J^\varphi$ and $J_{xy}\cos\alpha_x\cos\alpha_y\ge0$ for $J^\psi$. The
one-site factors $\sin(2\alpha_x)$ do not contribute to mixed derivatives.
Input~(iii) now gives association.

(b) Let $M=\prod_{b\in\mathcal S}q^1_{x_b}$. Then
$M=\prod_b\cos\alpha_{x_b}\cdot\prod_b\cos\varphi_{x_b}$, and expanding
each cosine into exponentials gives
$\prod_b\cos\varphi_{x_b}=\sum_kd_k\cos(k\cdot\varphi)$ with $d_k\ge0$.
Hence
$\E[M\mid\alpha]=\prod_b\cos\alpha_{x_b}\sum_kd_k\E[\cos(k\cdot\varphi)\mid\alpha]$.
By~\eqref{spec:ginibre} each conditional cosine mean is nonnegative and
nondecreasing in the couplings $J^\varphi(\alpha)$, which are nonincreasing
in $\alpha$. Thus $\E[M\mid\alpha]$ is a product of two nonnegative
nonincreasing functions. Component~$3$ is identical, with $\psi$, the
amplitudes $\sin\alpha_x$ and the nondecreasing couplings $J^\psi$. For
component~$2$, the global rotation $\varphi_x\mapsto\varphi_x+\frac\pi2$ at
every site preserves the conditional law of $\varphi$ and maps
$\prod_b\cos\varphi_{x_b}$ to $(-1)^{|\mathcal S|}\prod_b\sin\varphi_{x_b}
=\prod_b\sin\varphi_{x_b}$, since $|\mathcal S|$ is even. A component-$2$
monomial therefore has the same conditional mean as the component-$1$ monomial
on the same slots. The rotation of $\psi$ treats component~$4$ in the same way.

(c) A permutation of the components preserves the law, and it maps the pair
$(a,b)$ to $(1,1)$ if $a=b$ and to $(1,3)$ if $a\ne b$. Write
\[
 \Cov(P,Q)=\E\bigl[\Cov(P,Q\mid\alpha)\bigr]
          +\Cov\bigl(\E[P\mid\alpha],\E[Q\mid\alpha]\bigr).
\]
For components $(1,1)$, the expansion in~(b) and~\eqref{spec:ginibre} show
that the conditional covariance is a nonnegative combination of conditional
covariances of cosines, hence nonnegative. Both conditional means are
nonincreasing by~(b), so their covariance is nonnegative by~(a). For components
$(1,3)$, the conditional covariance vanishes by conditional independence of
the planes, and the conditional means are nonincreasing and nondecreasing,
respectively; by~(a) their covariance is nonpositive.

(d) Write $(\cos\varphi_x,\sin\varphi_x)=(\varepsilon_x\cos\gamma_x,
\varepsilon'_x\sin\gamma_x)$ with $\gamma_x\in[0,\frac\pi2]$ and
$\varepsilon_x,\varepsilon'_x\in\{\pm1\}$. Under the uniform measure,
$\gamma_x$ is uniform and the two signs are independent fair signs. Given
$\gamma$, the arrays $\varepsilon$ and $\varepsilon'$ are independent
ferromagnetic Ising models with couplings
$K_{xy}\cos\gamma_x\cos\gamma_y$ and $K_{xy}\sin\gamma_x\sin\gamma_y$. The
computation of~(a), with input~(ii) in place of~\eqref{spec:ginibre}, shows
that the $\gamma$-marginal is associated. A monomial in the first
coordinate has conditional mean $\prod\cos\gamma_x\cdot\E[\prod\varepsilon_x
\mid\gamma]$, which is nonnegative and nonincreasing in $\gamma$ by~(ii); a
monomial in the second coordinate has a nonnegative nondecreasing
conditional mean. The argument of~(c), with~(ii) for the conditional
covariance of like coordinates, completes the proof.
\end{proof}

\begin{lemma}[Pairing expansion]\label{spec:lem:pairings}
\begin{enumerate}[label=(\alph*)]
\item For every finite slot list $\mathcal S$, with sites $x_b$ and components
 $a_b$,
 \begin{equation}\label{spec:pairing-expansion}
  \E\prod_{b\in\mathcal S}q^{a_b}_{x_b}
  =\sum_\pi d_\pi\prod_{\{b,c\}\in\pi}\one\{a_b=a_c\},
 \end{equation}
 where $\pi$ runs over the pairings (perfect matchings) of $\mathcal S$, and
 the coefficients $d_\pi\ge0$ depend on $J$ and on the sites but not on the
 components.
\item Let $\mathcal A,\mathcal B$ be disjoint slot lists of even sizes, with
 sites $x_i$ $(i\in\mathcal A)$ and $y_j$ $(j\in\mathcal B)$, and let $\pi$
 be a pairing of $\mathcal A\sqcup\mathcal B$ that contains two distinct
 pairs $\{i,j\},\{i',j'\}$ with $i,i'\in\mathcal A$ and
 $j,j'\in\mathcal B$. Then
 \begin{equation}\label{spec:dpi}
  d_\pi\le G(x_i,y_j)\,G(x_{i'},y_{j'}).
 \end{equation}
\item Let $P,Q$ be monomials of even degrees on $\mathcal A,\mathcal B$.
 Suppose either that both are single-component, or that one of them is odd in
 some component. Then
 \begin{equation}\label{spec:crossing-sum}
  |\Cov(P,Q)|\le\sum_{\pi\in\mathcal P_\times(\mathcal A,\mathcal B)}d_\pi ,
 \end{equation}
 where $\mathcal P_\times(\mathcal A,\mathcal B)$ is the set of pairings of
 $\mathcal A\sqcup\mathcal B$ with at least one \emph{crossing} pair, that
 is, a pair with one slot in $\mathcal A$ and one in $\mathcal B$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The moment tensor of $\omega$ vanishes in odd degree, and for $h\ge1$
\[
 \int_{S^3}q^{a_1}\cdots q^{a_{2h}}\,\omega(\dd q)
 =\frac1{4\cdot6\cdots(2h+2)}\sum_\rho\prod_{\{u,v\}\in\rho}\one\{a_u=a_v\},
\]
where $\rho$ runs over the pairings of $\{1,\dots,2h\}$. Expand
$\exp(J_eq_x\cdot q_y)=\sum_m(J_e^m/m!)(\sum_{c=1}^4q^c_xq^c_y)^m$ for every
bond. This produces products of bond lines, each carrying a summed component,
and the expansion converges absolutely because $|q^c_x|\le1$ and the graph is
finite. Integrate site by site with the moment tensor. Following lines and
site pairings, every external slot is joined to exactly one other external
slot, which forces equal components at the two ends, and the remaining lines form
closed loops, each contributing a factor~$4$. Every term is nonnegative and
depends on the external components only through these equality constraints.
Grouping terms by the induced pairing of $\mathcal S$ and dividing by
$Z_J>0$ gives~\eqref{spec:pairing-expansion}.

(b) Assign component~$3$ to the slots $i,j$, component~$2$ to the slots
$i',j'$, and component~$1$ to all other slots. The pairing $\pi$ is compatible
with this assignment, so by~(a)
\[
 d_\pi\le\E\bigl[q^3_{x_i}q^3_{y_j}\cdot q^2_{x_{i'}}q^2_{y_{j'}}\cdot M\bigr],
 \qquad M=\prod_{e\notin\{i,j,i',j'\}}q^1_{z_e},
\]
where $z_e$ denotes the site of slot $e$. Condition on $\alpha$. The first
factor belongs to the second plane and the other two to the first plane, so
the conditional moment is
$\E[q^3_{x_i}q^3_{y_j}\mid\alpha]\cdot\E[q^2_{x_{i'}}q^2_{y_{j'}}M\mid\alpha]$.
By Lemma~\ref{lem:association}(b), applied to even single-component
monomials (coincident sites included),
$\E[q^3_{x_i}q^3_{y_j}\mid\alpha]$ is nonnegative and nondecreasing,
$\E[q^2_{x_{i'}}q^2_{y_{j'}}\mid\alpha]$ is nonnegative and nonincreasing,
and $0\le\E[M\mid\alpha]\le1$, since $|M|\le1$. Apply
Lemma~\ref{lem:association}(d) to the first-plane rotator with couplings
$J^\varphi(\alpha)$ and the even monomials $q^2_{x_{i'}}q^2_{y_{j'}}$ and
$M$, and multiply by the amplitudes $\prod\cos\alpha_x\ge0$:
\[
 \E[q^2_{x_{i'}}q^2_{y_{j'}}M\mid\alpha]
 \le\E[q^2_{x_{i'}}q^2_{y_{j'}}\mid\alpha]\,\E[M\mid\alpha]
 \le\E[q^2_{x_{i'}}q^2_{y_{j'}}\mid\alpha].
\]
Multiplying by $\E[q^3_{x_i}q^3_{y_j}\mid\alpha]\ge0$, averaging, and using
association for the nondecreasing and the nonincreasing factor,
\[
 d_\pi\le\E\bigl[\E[q^3_{x_i}q^3_{y_j}\mid\alpha]\,
              \E[q^2_{x_{i'}}q^2_{y_{j'}}\mid\alpha]\bigr]
 \le\E[q^3_{x_i}q^3_{y_j}]\,\E[q^2_{x_{i'}}q^2_{y_{j'}}]
 =G(x_i,y_j)G(x_{i'},y_{j'}).
\]

(c) First let $P,Q$ be single-component, of components $a$ and $b$. Let $P_1,Q_1$
be the component-$1$ monomials and $Q_3$ the component-$3$ monomial on the same
slots. By component symmetry, $\Cov(P,Q)$ equals $\Cov(P_1,Q_1)$ if $a=b$
and $\Cov(P_1,Q_3)$ if $a\ne b$, and $\E P_1\,\E Q_1=\E P_1\,\E Q_3$.
By~(a), $\E[P_1Q_1]$ is the sum of $d_\pi$ over all pairings, while
$\E[P_1Q_3]$ is the sum over pairings without crossing pairs. Hence
$\Cov(P_1,Q_1)-\Cov(P_1,Q_3)$ is the right side
of~\eqref{spec:crossing-sum}. Since $\Cov(P_1,Q_1)\ge0\ge\Cov(P_1,Q_3)$ by
Lemma~\ref{lem:association}(c), both covariances are bounded in absolute
value by this sum.

Now let $P$, say, be odd in the component $a$. Reversing component $a$ shows
$\E P=0$, so $\Cov(P,Q)=\E[PQ]$, which by~(a) is the sum of $d_\pi$ over the
pairings compatible with the components. A compatible pairing without crossing
pairs would pair the slots of $P$ among themselves with equal components, and
$P$ would be even in every component. Hence every compatible pairing lies in
$\mathcal P_\times(\mathcal A,\mathcal B)$, and
$0\le\Cov(P,Q)\le\sum_{\mathcal P_\times}d_\pi$.
\end{proof}

\begin{proposition}[Quadratic covariance bound]\label{prop:sector-covariance}
Let $P,Q$ be monomials of even degrees $r,s\ge2$ on slot lists
$\mathcal A,\mathcal B$ with sites $(x_i)_{i\in\mathcal A}$ and
$(y_j)_{j\in\mathcal B}$, and put
$G_{\mathcal A\mathcal B}=\max_{i\in\mathcal A,\,j\in\mathcal B}G(x_i,y_j)$.
There are six pairs $(\mathcal A_k,\mathcal B_k)$, $1\le k\le6$, of possibly
empty even sublists $\mathcal A_k\subset\mathcal A$,
$\mathcal B_k\subset\mathcal B$, such that
\begin{equation}\label{spec:six}
 |\Cov(P,Q)|\le\sum_{k=1}^6\ \sum_{\pi\in\mathcal P_\times(\mathcal A_k,\mathcal B_k)}
 d^{(k)}_\pi ,
\end{equation}
where $d^{(k)}_\pi$ are the coefficients of
Lemma~\ref{spec:lem:pairings}(a) for the slot list
$\mathcal A_k\sqcup\mathcal B_k$. Consequently
\begin{equation}\label{spec:quadratic}
 |\Cov(P,Q)|\le6\,(r+s-1)!!\;G_{\mathcal A\mathcal B}^2 .
\end{equation}
The bound is independent of the graph and of the couplings $J\ge0$.
\end{proposition}

\begin{proof}
If $P$ or $Q$ is odd in some component, \eqref{spec:six} holds with a single
term by Lemma~\ref{spec:lem:pairings}(c). Suppose now that $P$ and $Q$ are
even in every component. The proof has three steps: a Fourier comparison, a
bound on the conditional covariances, and a bound on the covariance of the
conditional means.

Write $P=W_PV_P$, where $V_P$ collects the slots of components $1,2$ and $W_P$
those of components $3,4$; both are even in every component. Let $V^*_P$ (resp.\
$W^*_P$) be the monomial on the slots of $V_P$ (resp.\ $W_P$) with every
component replaced by $1$ (resp.\ $3$). Define the conditional means
\[
 a_P=\E[W_P\mid\alpha],\quad A_P=\E[W^*_P\mid\alpha],\quad
 b_P=\E[V_P\mid\alpha],\quad B_P=\E[V^*_P\mid\alpha],
\]
and similarly for $Q$. All four have modulus at most one, and
$A_P,B_P\ge0$ by Lemma~\ref{lem:association}(b).

\emph{Step 1: Fourier comparison.} Let $\Gamma_P(\alpha)=\prod\cos\alpha_x$,
the product over the slots of $V_P$. Expanding each $\cos\varphi_x$ and
$\sin\varphi_x$ into exponentials gives
\[
 V_P=\Gamma_P(\alpha)\sum_kc_k\cos(k\cdot\varphi),\qquad
 V^*_P=\Gamma_P(\alpha)\sum_kd_k\cos(k\cdot\varphi),\qquad |c_k|\le d_k .
\]
Indeed, each slot contributes two exponentials with coefficients of modulus
$\frac12$; replacing a sine by a cosine changes only their phases, to
$+\frac12$. Since $V_P$ contains an even number of sines, its coefficients
are real and invariant under $k\mapsto-k$, and collecting equal frequencies
preserves $|c_k|\le d_k$. The same holds for $W_P,W^*_P$ in the second
plane. With~\eqref{spec:ginibre} for the conditional rotators this gives
\begin{equation}\label{spec:fourier}
 |\Cov(V_P,V_Q\mid\alpha)|\le\Cov(V^*_P,V^*_Q\mid\alpha),\qquad
 |\Cov(W_P,W_Q\mid\alpha)|\le\Cov(W^*_P,W^*_Q\mid\alpha),
\end{equation}
and it shows that $B_P\pm b_P=\Gamma_P\sum_k(d_k\pm c_k)
\E[\cos(k\cdot\varphi)\mid\alpha]$ are nonnegative and nonincreasing in
$\alpha$, while $A_P\pm a_P$ are nonnegative and nondecreasing.

\emph{Step 2: conditional covariances.} By conditional independence of the
planes,
\[
 \Cov(P,Q\mid\alpha)=\Cov(W_P,W_Q\mid\alpha)\,\E[V_PV_Q\mid\alpha]
 +a_Pa_Q\Cov(V_P,V_Q\mid\alpha).
\]
Since $|\E[V_PV_Q\mid\alpha]|\le1$ and $|a_Pa_Q|\le1$,
\eqref{spec:fourier} gives
$|\E\Cov(P,Q\mid\alpha)|\le\E\Cov(W^*_P,W^*_Q\mid\alpha)
+\E\Cov(V^*_P,V^*_Q\mid\alpha)$. Moreover
$\E\Cov(V^*_P,V^*_Q\mid\alpha)=\Cov(V^*_P,V^*_Q)-\Cov(B_P,B_Q)
\le\Cov(V^*_P,V^*_Q)$, because $B_P,B_Q$ are nonincreasing and the
$\alpha$-marginal is associated; similarly for $W^*$. Hence
\[
 |\E\Cov(P,Q\mid\alpha)|\le\Cov(W^*_P,W^*_Q)+\Cov(V^*_P,V^*_Q).
\]

\emph{Step 3: conditional means.} Here $\E[P\mid\alpha]=Y_P:=a_Pb_P$. Put
$D_P=A_P-B_P$. For $\alpha\le\tilde\alpha$, the bounds $|a_P|,|b_P|\le1$ and
the monotonicity of $A_P\pm a_P$ and $B_P\pm b_P$ give
\[
 |Y_P(\tilde\alpha)-Y_P(\alpha)|
 \le|a_P(\tilde\alpha)-a_P(\alpha)|+|b_P(\tilde\alpha)-b_P(\alpha)|
 \le D_P(\tilde\alpha)-D_P(\alpha).
\]
Hence $D_P+Y_P$ and $D_P-Y_P$ are nondecreasing, and so are $D_Q\pm Y_Q$.
Association gives $\Cov(D_P+\epsilon Y_P,D_Q+\epsilon'Y_Q)\ge0$ for
$\epsilon,\epsilon'\in\{\pm1\}$. Adding the two inequalities with
$\epsilon'=-\epsilon$, and then the two with $\epsilon'=\epsilon$, yields
the following bound; this is the device behind Newman's covariance
inequality for associated variables~\cite{Newman80}.
\[
 |\Cov(Y_P,Y_Q)|\le\Cov(D_P,D_Q)
 =\Cov(A_P,A_Q)+\Cov(B_P,B_Q)-\Cov(A_P,B_Q)-\Cov(B_P,A_Q).
\]
As in Step~2, $\Cov(A_P,A_Q)\le\Cov(W^*_P,W^*_Q)$ and
$\Cov(B_P,B_Q)\le\Cov(V^*_P,V^*_Q)$. By conditional independence,
$\Cov(A_P,B_Q)=\Cov(W^*_P,V^*_Q)$ and $\Cov(B_P,A_Q)=\Cov(V^*_P,W^*_Q)$.

Adding Steps~2 and~3,
\[
 |\Cov(P,Q)|\le2\Cov(W^*_P,W^*_Q)+2\Cov(V^*_P,V^*_Q)
 +|\Cov(W^*_P,V^*_Q)|+|\Cov(V^*_P,W^*_Q)| .
\]
Each of these six covariances is a covariance of two even single-component
monomials on even sublists of $\mathcal A$ and $\mathcal B$, or zero if a
sublist is empty. Lemma~\ref{spec:lem:pairings}(c) bounds each by its
crossing sum, which proves~\eqref{spec:six}.

For~\eqref{spec:quadratic}, note that a pairing in
$\mathcal P_\times(\mathcal A_k,\mathcal B_k)$ has at least two crossing
pairs, because $|\mathcal A_k|$ is even and the slots of $\mathcal A_k$
paired inside $\mathcal A_k$ are even in number. Hence
Lemma~\ref{spec:lem:pairings}(b) gives
$d^{(k)}_\pi\le G^2_{\mathcal A\mathcal B}$. A list of at most $r+s$ slots
has at most $(r+s-1)!!$ pairings.
\end{proof}

\subsection{Ward identities, Gaussian bounds and permanent bounds}
\label{spec:ward}

We keep the finite-graph setting of Subsection~\ref{spec:finite-graph}.
Local Ward identities of this kind were used by Aizenman and
Simon~\cite{AizenmanSimon80} to compare correlations of $O(N)$ models. For
distinct components $a,b$ let
\[
 \mathcal L_{ab}=\sum_{x\in V}\Bigl(q^a_x\frac{\partial}{\partial q^b_x}
               -q^b_x\frac{\partial}{\partial q^a_x}\Bigr)
\]
be the generator of the simultaneous rotations in the $(a,b)$-plane. It is
a vector field tangent to $(S^3)^V$. On polynomials it acts as a derivation,
with $\mathcal L_{ab}q^b_x=q^a_x$, $\mathcal L_{ab}q^a_x=-q^b_x$ and
$\mathcal L_{ab}q^c_x=0$ for $c\notin\{a,b\}$. Haar measure and the energy
in~\eqref{spec:graph-law} are invariant under these rotations, so the
expectation of a polynomial composed with the rotation by angle $\theta$
does not depend on $\theta$. Differentiating at $\theta=0$ gives the Ward
identity
\begin{equation}\label{spec:ward-basic}
 \E[\mathcal LU]=0
\end{equation}
for every polynomial $U$ and every complex linear combination $\mathcal L$ of
the generators. We use the circular variables
\begin{equation}\label{spec:circular}
 e^\pm_x=\tfrac1{\sqrt2}\bigl(q^1_x\pm iq^2_x\bigr)
        =\tfrac1{\sqrt2}\cos\alpha_x\,e^{\pm i\varphi_x},\qquad
 f^\pm_x=\tfrac1{\sqrt2}\bigl(q^3_x\pm iq^4_x\bigr)
        =\tfrac1{\sqrt2}\sin\alpha_x\,e^{\pm i\psi_x}.
\end{equation}
Since $\E[q^1_xq^2_y]=0$ by reversal of one component,
$\E[e^+_xe^-_y]=\E[f^+_xf^-_y]=G(x,y)$. The combination
$\mathcal L=\mathcal L_{13}+i\mathcal L_{23}$ satisfies
\begin{equation}\label{spec:L-action}
 \mathcal Lq^3_x=\sqrt2\,e^+_x,\qquad\mathcal Le^+_x=0,\qquad
 \mathcal Le^-_x=-\sqrt2\,q^3_x .
\end{equation}

\begin{lemma}[Rotation Ward identities]\label{spec:lem:ward}
Let $\mathcal S$ be a slot list with sites $z_s$, and let $x\in V$.
\begin{enumerate}[label=(\alph*)]
\item If $F=\prod_{s\in\mathcal S}q^1_{z_s}$, then
 $\E[q^1_xF]=\sum_{s\in\mathcal S}\E[q^2_xq^2_{z_s}F_{\setminus s}]$, where
 $F_{\setminus s}=\prod_{s'\ne s}q^1_{z_{s'}}$.
\item If $F=\prod_{s\in\mathcal S}w_s$ with $w_s\in\{e^+_{z_s},e^-_{z_s}\}$,
 and $\mathcal S^-=\{s:w_s=e^-_{z_s}\}$, then
 \[
  \E[e^+_xF]=\sum_{s\in\mathcal S^-}\E\bigl[q^3_xq^3_{z_s}F_{\setminus s}\bigr],
  \qquad F_{\setminus s}=\prod_{s'\ne s}w_{s'} .
 \]
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Apply~\eqref{spec:ward-basic} to $U=q^2_xF$ with $\mathcal L_{12}$:
$\mathcal L_{12}(q^2_xF)=q^1_xF-\sum_sq^2_xq^2_{z_s}F_{\setminus s}$.
(b) Apply~\eqref{spec:ward-basic} to $U=q^3_xF$ with
$\mathcal L=\mathcal L_{13}+i\mathcal L_{23}$. By~\eqref{spec:L-action},
$\mathcal L(q^3_xF)=\sqrt2\,e^+_xF-\sqrt2\sum_{s\in\mathcal S^-}
q^3_xq^3_{z_s}F_{\setminus s}$.
\end{proof}

The next two theorems are Gaussian upper bounds for a single spin
component. Bricmont proved the Gaussian inequality for multicomponent
rotators whose distinct spin components are negatively
correlated~\cite{Bricmont77}. For at most four components this negative
correlation is the sign statement of Lemma~\ref{lem:association}(c), so the
theorems below are of the type proved in~\cite{Bricmont77}. We give a short
proof based on the Ward identity.

\begin{theorem}[Gaussian recursion]\label{thm:gaussian-recursion}
For every polynomial $F$ in the variables $(q^1_y)_{y\in V}$ with
nonnegative coefficients and every $x\in V$,
\begin{equation}\label{spec:recursion}
 \E[q^1_xF]\le\sum_{y\in V}G(x,y)\,\E\Bigl[\frac{\partial F}{\partial q^1_y}\Bigr].
\end{equation}
\end{theorem}

\begin{proof}
By linearity it suffices to take a monomial
$F=\prod_{s\in\mathcal S}q^1_{z_s}$, for which the right side
of~\eqref{spec:recursion} is $\sum_sG(x,z_s)\E[F_{\setminus s}]$. If
$|\mathcal S|$ is even, both sides vanish by reversal of component~$1$. If
$|\mathcal S|$ is odd, every $F_{\setminus s}$ is an even component-$1$
monomial and $q^2_xq^2_{z_s}$ is an even component-$2$ monomial, so
Lemma~\ref{lem:association}(c) gives
$\E[q^2_xq^2_{z_s}F_{\setminus s}]\le G(x,z_s)\E[F_{\setminus s}]$. Summing
over $s$ and using Lemma~\ref{spec:lem:ward}(a) proves the claim.
\end{proof}

\begin{theorem}[Wick bound]\label{thm:wick}
For every list of sites $x_1,\dots,x_{2n}$, repetitions allowed,
\begin{equation}\label{spec:wick}
 0\le\E\prod_{i=1}^{2n}q^1_{x_i}
  \le\sum_\pi\prod_{\{i,j\}\in\pi}G(x_i,x_j),
\end{equation}
where $\pi$ runs over the pairings of $\{1,\dots,2n\}$. Moments of odd
order vanish.
\end{theorem}

\begin{proof}
The lower bound is~\eqref{spec:pairing-expansion} with all components equal to
$1$, and odd moments vanish by reversal of component~$1$. For the upper
bound we induct on $n$; the case $n=0$ is trivial. By
Theorem~\ref{thm:gaussian-recursion} with $F=\prod_{i=2}^{2n}q^1_{x_i}$,
\[
 \E\prod_{i=1}^{2n}q^1_{x_i}
 \le\sum_{j=2}^{2n}G(x_1,x_j)\,\E\prod_{i\notin\{1,j\}}q^1_{x_i}.
\]
The induction hypothesis bounds each remaining moment by the sum over
pairings of $\{2,\dots,2n\}\setminus\{j\}$; adding the pair $\{1,j\}$
gives all pairings of $\{1,\dots,2n\}$ exactly once.
\end{proof}

A \emph{circular monomial in the first plane} is a product of factors
$e^\pm_{z_s}$ over a slot list, and it is \emph{balanced} if it has as many
factors $e^+$ as factors $e^-$. Circular monomials in the second plane are
defined with $f^\pm$.

\begin{lemma}[Balanced circular monomials]\label{spec:lem:circular}
\begin{enumerate}[label=(\alph*)]
\item If $M$ is a balanced circular monomial in the first plane, then
 $\E[M\mid\alpha]$ is real, nonnegative and nonincreasing in $\alpha$. If
 $M$ is balanced in the second plane, or $M=q^3_xq^3_y$ (possibly $x=y$),
 then $\E[M\mid\alpha]$ is real, nonnegative and nondecreasing in $\alpha$.
\item If $M_1$ is a balanced circular monomial in the first plane and $M_2$
 is a balanced circular monomial in the second plane or $M_2=q^3_xq^3_y$,
 then $0\le\E[M_1M_2]\le\E[M_1]\,\E[M_2]$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Let $M$ have plus slots $\mathcal S^+$ and minus slots $\mathcal S^-$,
with $|\mathcal S^+|=|\mathcal S^-|=r$. By~\eqref{spec:circular},
$M=2^{-r}\prod_s\cos\alpha_{z_s}\cdot e^{ik\cdot\varphi}$ with
$k=\sum_{s\in\mathcal S^+}\delta_{z_s}-\sum_{s\in\mathcal S^-}\delta_{z_s}$.
The conditional law of $\varphi$ given $\alpha$ is invariant under
$\varphi\mapsto-\varphi$, so $\E[e^{ik\cdot\varphi}\mid\alpha]
=\E[\cos(k\cdot\varphi)\mid\alpha]$. This is nonnegative and nondecreasing
in the couplings $J^\varphi(\alpha)$ by~\eqref{spec:ginibre}, hence
nonincreasing in $\alpha$. The second plane is identical with the
nondecreasing couplings $J^\psi(\alpha)$, and $q^3_xq^3_y$ is covered by
Lemma~\ref{lem:association}(b).
(b) Given $\alpha$ the two planes are independent, so
$\E[M_1M_2]=\E\bigl[\E[M_1\mid\alpha]\E[M_2\mid\alpha]\bigr]\ge0$. The two
conditional means are bounded, the first nonincreasing and the second
nondecreasing, so association gives the upper bound.
\end{proof}

The following bound and its consequence, Theorem~\ref{thm:charge-energy},
are new to our knowledge.

\begin{theorem}[Circular permanent bound]\label{thm:permanent}
For labeled slots with sites $x_1,\dots,x_r$ and $y_1,\dots,y_r$,
\begin{equation}\label{spec:permanent}
 0\le\E\Bigl[\prod_{i=1}^re^+_{x_i}\prod_{j=1}^re^-_{y_j}\Bigr]
 \le\per\bigl[G(x_i,y_j)\bigr]_{i,j=1}^r
 :=\sum_{\sigma\in S_r}\prod_{i=1}^rG(x_i,y_{\sigma(i)}).
\end{equation}
The same holds with $f^\pm$ in place of $e^\pm$. If $M_1$ and $M_2$ are
balanced circular monomials in the first and the second plane, then
$0\le\E[M_1M_2]\le\per(G_1)\per(G_2)$, where $G_1,G_2$ are the matrices
of~\eqref{spec:permanent} for $M_1$ and $M_2$.
\end{theorem}

\begin{proof}
The lower bound is Lemma~\ref{spec:lem:circular}(a). For the upper bound we
induct on $r$; for $r=0$ both sides equal one. Let
$F=\prod_{i=2}^re^+_{x_i}\prod_{j=1}^re^-_{y_j}$ and let $F_{\setminus j}$
be $F$ without the factor $e^-_{y_j}$. By Lemma~\ref{spec:lem:ward}(b),
\[
 \E\Bigl[\prod_{i=1}^re^+_{x_i}\prod_{j=1}^re^-_{y_j}\Bigr]
 =\sum_{j=1}^r\E\bigl[q^3_{x_1}q^3_{y_j}F_{\setminus j}\bigr].
\]
Each $F_{\setminus j}$ is balanced in the first plane, so
Lemma~\ref{spec:lem:circular}(b) and $\E[q^3_xq^3_y]=G(x,y)$ give
$\E[q^3_{x_1}q^3_{y_j}F_{\setminus j}]\le G(x_1,y_j)\E[F_{\setminus j}]$.
The induction hypothesis bounds $\E[F_{\setminus j}]$ by the permanent of
the matrix with row~$1$ and column~$j$ removed, and the expansion of the
permanent along its first row completes the induction. The component
permutation $(1,2,3,4)\mapsto(3,4,1,2)$ preserves the law and exchanges
$e^\pm$ with $f^\pm$. The last assertion follows from
Lemma~\ref{spec:lem:circular}(b) and the two permanent bounds.
\end{proof}

\subsection{Sub-Gaussian tails and entire generating functions}
\label{spec:tails}

\paragraph{The reference field.}
Fix a terminal coupling $H$ large enough for
Sections~\ref{sec:rg}--\ref{sec:os}, and let $\bar s$ and
$I=(-\bar s,\bar s)$ be as in~\eqref{hier:eq:offsets}; recall that
$\bar s>\cT_{\rm abs}+1$. By Corollary~\ref{cor:retuning}, with $P=r$ and
$\bar t=0$, for every depth $N\ge1$ there is exactly one
$s_N\in[-\bar s,\bar s]$ such that the ordinary trajectory of depth $N$
with bare coupling $\beta_N=\vartheta_N+s_N$ ends exactly at $H$; this
trajectory is strictly admitted by Lemma~\ref{lem:admission}. We call
$\beta_N$ the \emph{exact shot} of depth $N$. Along it we use the cutoff
field of Section~\ref{sec:hierarchy},
\[
 \Phi_N(f)=B_Na_N^2\sum_{x\in\Z^2}f(a_Nx)\,q_x\in\R^4,\qquad
 a_N=L^{-N},\qquad B_N=\prod_{j=1}^Nc_{j,N}^{-1},
\]
under the periodic plane state $\mu_{\beta_N}$, with expectation $\E_N$; here
$c_{j,N}=c_{r,N,s_N,j}$ are the source normalization scalars of this run
(Lemma~\ref{lem:source-normalization}), so that $B_N=B_{r,N,s_N}$ in the
notation of~\eqref{hier:eq:field-normalization}.

\begin{lemma}[Exact shots]\label{spec:lem:exact-shots}
The offsets $s_N$ converge to a limit $s_H\in I$. Consequently, for every
finite list of real continuous compactly supported tests, the fields
$\Phi_N$ along the exact shots converge jointly in law and in all joint
moments to the field with hierarchy $F_{s_H}$ of
Theorem~\ref{thm:hierarchy}.
\end{lemma}

\begin{proof}
By construction $s_N\in[-\bar s,\bar s]$. The proof of
Corollary~\ref{cor:retuning} shows, by Lemma~\ref{lem:admission}, that every
run with bare offset $s\in[-\bar s,\bar s]$ has terminal coupling $b_0$
with $|b_0-H-s|\le\cT_{\rm abs}+\frac12$; with $b_0=H$ this gives
$|s_N|\le\cT_{\rm abs}+\frac12$. Hence all $s_N$ lie in
the compact interval $I_0:=[-\cT_{\rm abs}-\frac12,\cT_{\rm abs}+\frac12]$,
which is contained in $I$ because $\bar s>\cT_{\rm abs}+1$. For
$s\in[-\bar s,\bar s]$ let $b_0(N,s)$ be the terminal coupling of the
ordinary trajectory of depth $N$ started at $\vartheta_N+s$.

\emph{Step 1.} The limit $b_\infty(s)=\lim_{N\to\infty}b_0(N,s)$ exists.
Indeed, apply Proposition~\ref{prop:offset-matching} to two ordinary sequences with
the same offset $s$ and arbitrary depths $N_{1,n},N_{2,n}\to\infty$. Their
compensated offsets agree, so their precise couplings at the fixed layer
$0$ differ by $o(1)$. Thus $N\mapsto b_0(N,s)$ is a Cauchy sequence.

\emph{Step 2.} By Lemma~\ref{lem:near-identity}, every finite-difference
slope of $s\mapsto b_0(N,s)$ lies in $[1-C_L/H,1+C_L/H]$, uniformly in $N$.
Hence $b_\infty(s')-b_\infty(s)\ge(1-C_L/H)(s'-s)>0$ for $s<s'$, and
$b_\infty$ is strictly increasing.

\emph{Step 3.} Let $s_*\in I_0$ be the limit of a subsequence $s_{N_n}$. Apply
Proposition~\ref{prop:offset-matching} to the exact shots of depths $N_n$
and to the ordinary trajectories of the same depths started at
$\vartheta_{N_n}+s_*$. Their offsets differ by $s_{N_n}-s_*\to0$, so their
terminal couplings differ by $o(1)$. The exact shots end at $H$, so
$b_\infty(s_*)=H$. By Step~2 every subsequential limit equals the unique
solution $s_H$ of $b_\infty(s_H)=H$, so $s_N\to s_H$, and $s_H\in I_0\subset I$.
Theorem~\ref{thm:hierarchy}, applied to the depths $N$ and the converging
offsets $s_N\in I_+$, gives the last assertion.
\end{proof}

We write $\Phi_H$ for the field with hierarchy $F_{s_H}$ and call it the
\emph{reference field}. Thus $\Phi_H$ is the limit field of
Theorem~\ref{thm:hierarchy} at the offset $s_H\in I$, and
Proposition~\ref{prop:reconstruction}, which holds at every offset in $I$,
applies to it. Its Osterwalder--Schrader reconstruction is denoted
$(\mathcal H,\Omega,\HS_{\rm OS})$, and the one-field bottom $m_{1,H}$ is defined
in this space below. Points of $\R^2$ are written
$x=(x^0,x^1)$ with Euclidean time $x^0$. For a test $g$ let
$(\mathscr Rg)(x)=g(-x^0,x^1)$ be its linear time reflection and
$(\tau_tg)(x)=g(x^0-t,x^1)$, and say that $g$ is \emph{supported in
positive time} if its support lies in $\{x^0>0\}$.
Let $\mathcal D_{\rm ord}$ be the complex linear span of $1$ and the products
$\prod_{i=1}^n\Phi_H(g_i)^{a_i}$ with real
$g_i\in C_c^\infty(\R^2)$ whose time supports, within each product, lie in
disjoint ordered intervals $I_i$ with $\inf I_1>0$ and
$\sup I_i<\inf I_{i+1}$. Their tensor tests belong to $\Sch_+$.
Proposition~\ref{prop:reconstruction}\ref{os:rec-density}, with complex
tests expanded into real and imaginary parts, gives a dense set of vectors in
$\mathcal H$ from this class. For $F\in\mathcal D_{\rm ord}$ we write
$[F]\in\mathcal H$ for its vector. We also use these brackets for the
Hilbert limits constructed in Convention~(2) below.
The operations $\mathscr RF$ and $\tau_tF$ apply
$\mathscr R$ and $\tau_t$ to every test of $F$, and the antilinear
reflection $\Theta F$ is $\mathscr RF$ with conjugated coefficients, as in
Section~\ref{hier:subsec:symmetries}. Positive time translation preserves
the ordered supports, so reconstruction gives
\begin{equation}\label{spec:OS-identity}
 \ip{[F]}{e^{-t\HS_{\rm OS}}[G]}=\E\bigl[(\Theta F)\,\tau_tG\bigr],
 \qquad F,G\in\mathcal D_{\rm ord},\quad t\ge0 .
\end{equation}
Let $\mathcal H_1$ be the closed span of the one-field vectors
$[\Phi_H(g)^a]$, with $a\in\{1,2,3,4\}$ and $g$ real, smooth, compactly
supported in positive time. Since $e^{-t\HS_{\rm OS}}[\Phi_H(g)^a]
=[\Phi_H(\tau_tg)^a]$, the subspace $\mathcal H_1$ is invariant under the
self-adjoint semigroup, and hence reduces $\HS_{\rm OS}$. Put
\[
 m_{1,H}=\inf\operatorname{spec}\bigl(\HS_{\rm OS}|_{\mathcal H_1}\bigr).
\]
Then $0<m_{1,H}<\infty$: the one-field vectors are orthogonal to $\Omega$, the
Hamiltonian has a positive gap on $\Omega^\perp$
(Proposition~\ref{prop:reconstruction}), and $\mathcal H_1\ne\{0\}$
(Proposition~\ref{prop:non-gaussian}). In particular
\begin{equation}\label{spec:one-field-decay}
 \bigl|\ip{u}{e^{-t\HS_{\rm OS}}v}\bigr|\le e^{-m_{1,H}t}\norm u\,\norm v,
 \qquad u,v\in\mathcal H_1,\ t\ge0 .
\end{equation}

\paragraph{Conventions.}
\begin{enumerate}[label=(\arabic*)]
\item Each inequality of Subsections~\ref{spec:finite-graph}
 and~\ref{spec:ward}, and the bound~\eqref{con:cos-cov} of
 Lemma~\ref{con:cosine} for finitely supported coefficient lists, involves
 finitely many sites. It therefore holds for
 the periodic plane state $\mu_\beta$, which is a local limit of states on
 finite square tori (Section~\ref{sec:setting}).
\item The component moment measures $S^{\boldsymbol a}_n$ of $\Phi_N$ and of
 $\Phi_H$ are positive (Lemma~\ref{lem:moment-positivity}), and by
 Lemma~\ref{lem:moment-majorants}
 \begin{equation}\label{spec:unit-box}
  S^{\boldsymbol a}_n(Q_1\times\cdots\times Q_n)\le C_H^n\,n!
 \end{equation}
 for unit boxes $Q_i$ and every component array $\boldsymbol a$, uniformly
 in the depth, in the admitted torus or the plane, and in translations.
 Moments of $\Phi_H$ with bounded, compactly supported Borel tests are
 defined as integrals against the limiting moment measures. Cutoff moments
 converge to them for continuous tests (Lemma~\ref{spec:lem:exact-shots}),
 and for finite combinations of indicators of boxes by
 Lemma~\ref{lem:boundary-strips}.
 For OS vectors we use limits of the ordered class. Suppose that, in each
 product, its tests are limits of uniformly bounded smooth tests with
 supports in fixed compact sets and in fixed disjoint, ordered,
 positive-time intervals. Assume pointwise convergence off sets null for
 the relevant moment measures. Dominated convergence gives $L^2$
 convergence of the corresponding Euclidean polynomials $F_k$. For their
 OS vectors, Cauchy--Schwarz and reflection invariance give
 \[
  \norm{[F_k]-[F_l]}^2
   =\E[(\Theta(F_k-F_l))(F_k-F_l)]\le\E|F_k-F_l|^2.
 \]
 Completeness defines $[F]$ as their Hilbert limit, independently of the
 approximants. The bounded semigroup and dominated convergence of the
 mixed moments extend~\eqref{spec:OS-identity} to these limits at each
 fixed $t\ge0$. This construction covers continuous tests and finite
 combinations of box indicators with the ordered support condition:
 smooth approximants can be supported in slightly enlarged intervals
 that retain the strict gaps, and their coordinate boundaries are null
 by Lemma~\ref{lem:boundary-strips}. In degree one it also gives
 $[\Phi_H(g)^a]\in\mathcal H_1$ for such positive-time tests.
\item Let $g$ be a bounded test whose support has diameter at most $\rho$.
 Every translate or reflection of $g$ is supported in at most $(\rho+2)^2$
 unit boxes, so positivity and~\eqref{spec:unit-box} give
 $\E(\Phi(g)^a)^{2m}\le(\norm g_\infty(\rho+2)^2C_H)^{2m}(2m)!$ for the cutoff
 and the limiting fields. Since $\sqrt{(2m)!}\le2^mm!$, it follows that
 \begin{equation}\label{spec:exp-moment}
  \E\exp\bigl(r\,|\Phi(g)^a|\bigr)\le2,\qquad
  0\le r\le r_g:=\bigl(4\norm g_\infty(\rho+2)^2C_H\bigr)^{-1},
 \end{equation}
 uniformly in the same parameters.
\end{enumerate}

\begin{theorem}[Sub-Gaussian tails and entire generating functions]
\label{thm:subgaussian}
Let $f\in C_c(\R^2)$ be real, let $a\in\{1,2,3,4\}$, put $X=\Phi_H(f)^a$, and
let
\[
 V_H(f)=\E\bigl[(\Phi_H(|f|)^1)^2\bigr].
\]
\begin{enumerate}[label=(\roman*)]
\item $\E X^{2n+1}=0$ and $\E X^{2n}\le(2n-1)!!\,V_H(f)^n$ for all $n\ge0$.
\item $\E e^{uX}\le e^{u^2V_H(f)/2}$ for $u\in\R$, and
 $\Prob(|X|\ge\lambda)\le2e^{-\lambda^2/(2V_H(f))}$ for $\lambda>0$.
\item The function $z\mapsto\E e^{zX}$ is entire, and
 $|\E e^{zX}|\le e^{(\operatorname{Re}z)^2V_H(f)/2}$.
\item For real $f_1,\dots,f_n\in C_c(\R^2)$ and components $a_1,\dots,a_n$, the
 function $z\mapsto\E\exp\sum_iz_i\Phi_H(f_i)^{a_i}$ is entire on $\C^n$.
 For real $f_1,\dots,f_4\in C_c(\R^2)$,
 $\E\exp\sum_{a=1}^4\Phi_H(f_a)^a\le\exp\bigl(2\sum_{a=1}^4V_H(f_a)\bigr)$.
\end{enumerate}
\end{theorem}

\begin{proof}
By internal symmetry (Corollary~\ref{cor:symmetries}) we may take $a=1$,
and $X$ has the same law as $-X$.
(i) Let $X_N=\Phi_N(f)^1$ along the exact shots. Odd moments vanish by
reversal of component~$1$. Expanding $X_N^{2n}$ into sites, using that
$\E_N\prod_iq^1_{x_i}\ge0$ and then Theorem~\ref{thm:wick} in the plane
state (Convention~(1)),
\[
 \E_NX_N^{2n}\le(B_Na_N^2)^{2n}\sum_{x_1,\dots,x_{2n}}
   \prod_i|f(a_Nx_i)|\sum_\pi\prod_{\{i,j\}\in\pi}G_N(x_i,x_j)
 =(2n-1)!!\,V_N(f)^n,
\]
where $G_N$ is the two-point function of $\mu_{\beta_N}$ and
$V_N(f)=\E_N[(\Phi_N(|f|)^1)^2]$: each pair consumes $B_N^2a_N^4$ and becomes
$V_N(f)$. As $N\to\infty$, $\E_NX_N^{2n}\to\E X^{2n}$ and $V_N(f)\to V_H(f)$
by Lemma~\ref{spec:lem:exact-shots}, since $f$ and $|f|$ are continuous and
compactly supported.

(ii) Since $X$ is symmetric, $\E e^{uX}=\E\cosh(uX)
=\sum_nu^{2n}\E X^{2n}/(2n)!$ by monotone convergence. By~(i) and
$(2n-1)!!/(2n)!=1/(2^nn!)$, this is at most
$\sum_n(u^2V_H(f)/2)^n/n!=e^{u^2V_H(f)/2}$. The tail bound follows from
$\Prob(X\ge\lambda)\le e^{-u\lambda}\E e^{uX}$ with $u=\lambda/V_H(f)$, and
symmetry; if $V_H(f)=0$ then $X=0$ almost surely by~(i).

(iii) By~(ii), $\E e^{R|X|}\le\E(e^{RX}+e^{-RX})\le2e^{R^2V_H(f)/2}$ for
every $R>0$. Dominated convergence shows that $\E e^{zX}$ is entire, and
$|\E e^{zX}|\le\E e^{(\operatorname{Re}z)X}$ gives the bound.

(iv) By~(iii) and H\"older's inequality,
$\E\exp\sum_i|z_i||\Phi_H(f_i)^{a_i}|\le\prod_i\bigl(\E e^{n|z_i||\Phi_H(f_i)^{a_i}|}
\bigr)^{1/n}$, which is locally bounded in $z\in\C^n$; dominated convergence
gives analyticity. For the last bound, each $\Phi_H(f_a)^a$ has the law of
$\Phi_H(f_a)^1$, and H\"older's inequality with four exponents equal to $4$
and~(ii) give
$\E\prod_ae^{\Phi_H(f_a)^a}\le\prod_a(\E e^{4\Phi_H(f_a)^a})^{1/4}
\le\prod_ae^{2V_H(f_a)}$.
\end{proof}

Theorem~\ref{thm:subgaussian} is a routine consequence of the Wick bound.
Its variance proxy $V_H(f)$ is the variance of the absolute smear, which
dominates $\E[(\Phi_H(f)^1)^2]$ because the two-point moment measure is
positive. Newman~\cite{Newman75} obtains bounds with the variance of the
signed smear for models with the Lee--Yang property; to our knowledge that
property is not established for the isotropic $O(4)$ model.

\subsection{The charge--energy inequality}\label{spec:charge}

By the internal $O(4)$ invariance of the Schwinger functions
(Corollary~\ref{cor:symmetries}) and~\eqref{spec:OS-identity}, for
$R\in O(4)$ the prescription $U(R)[F]=[F\circ R^{-1}]$, where
$F\circ R^{-1}$ replaces each field $\Phi_H(g)$ by $R^{-1}\Phi_H(g)$, is
defined on $\mathcal D_{\rm ord}$. Internal component changes preserve
each test and its ordered time support. The prescription is isometric
and extends from this dense class to a unitary representation $U$
of $O(4)$ on $\mathcal H$. It fixes $\Omega$ and commutes with
$e^{-t\HS_{\rm OS}}$. For $\theta=(\theta_1,\theta_2)\in(\R/2\pi\Z)^2$ let
$R_\theta\in SO(4)$ rotate $(q^1,q^2)$ by the angle $\theta_1$ and
$(q^3,q^4)$ by $\theta_2$, and put $\mathcal U(\theta)=U(R_\theta)$. This
representation of the torus is strongly continuous, because
$\theta\mapsto\mathcal U(\theta)[F]$ is a trigonometric polynomial for
$F\in\mathcal D_{\rm ord}$, a dense class. Its generators are the \emph{charges} $Q_1,Q_2$:
$\mathcal U(\theta)=e^{i(\theta_1Q_1+\theta_2Q_2)}$. They are commuting
self-adjoint operators with spectra in $\Z$. For $\mathbf n=(n_1,n_2)\in\Z^2$
let
\[
 \Pi_{\mathbf n}=(2\pi)^{-2}\int e^{-i\mathbf n\cdot\theta}\,
 \mathcal U(\theta)\dd\theta
\]
be the orthogonal projection onto the charge subspace
$\mathcal H_{\mathbf n}$. Then $\mathcal H=\bigoplus_{\mathbf n}\mathcal
H_{\mathbf n}$, each $\Pi_{\mathbf n}$ commutes with $\HS_{\rm OS}$, and
$|Q_1|+|Q_2|=\sum_{\mathbf n}|\mathbf n|_1\Pi_{\mathbf n}$ with
$|\mathbf n|_1=|n_1|+|n_2|$. The global inversion $q\mapsto-q$ is
$R_{(\pi,\pi)}=-1$, so $U(-1)=(-1)^{Q_1+Q_2}$. Its $(-1)$-eigenspace, the
\emph{odd subspace} $\mathcal H_-$, is the sum of the
$\mathcal H_{\mathbf n}$ with $n_1+n_2$ odd; its fixed space, the
\emph{even subspace} $\mathcal H_+$, is the sum of those with $n_1+n_2$
even.

For real tests $g$ put
$\Phi_H(g)^{e^\pm}=2^{-1/2}(\Phi_H(g)^1\pm i\Phi_H(g)^2)$ and
$\Phi_H(g)^{f^\pm}=2^{-1/2}(\Phi_H(g)^3\pm i\Phi_H(g)^4)$. A \emph{circular
monomial} is a product $\prod_s\Phi_H(g_s)^{c_s}$ with
$c_s\in\{e^+,e^-,f^+,f^-\}$ and with the ordered smooth tests of
$\mathcal D_{\rm ord}$. Expansion in circular components and each
charge projection $\Pi_{\mathbf n}$ keep these tests and their time
supports unchanged. Since $\mathcal U(\theta)$ multiplies
$\Phi_H^{e^\pm}$ by $e^{\mp i\theta_1}$ and $\Phi_H^{f^\pm}$ by
$e^{\mp i\theta_2}$, a circular monomial with $\#c$ slots of type $c$ has
charge
\begin{equation}\label{spec:charge-count}
 \mathbf n=\bigl(\#e^--\#e^+,\ \#f^--\#f^+\bigr).
\end{equation}

\begin{theorem}[Charge--energy inequality]\label{thm:charge-energy}
As commuting self-adjoint operators on $\mathcal H$,
\begin{equation}\label{spec:charge-energy}
 \HS_{\rm OS}\ge m_{1,H}\bigl(|Q_1|+|Q_2|\bigr).
\end{equation}
Consequently:
\begin{enumerate}[label=(\alph*)]
\item the bottom of the spectrum of $\HS_{\rm OS}$ on the odd subspace
 $\mathcal H_-$ is $m_{1,H}$;
\item if $h_1,h_2\in\R$ and $h:=\max(|h_1|,|h_2|)<m_{1,H}$, then
 $\HS_{\rm OS}-h_1Q_1-h_2Q_2\ge(1-h/m_{1,H})\HS_{\rm OS}\ge0$.
\end{enumerate}
\end{theorem}

\begin{proof}
The proof has four steps. We bound the transfer matrix elements of charged
vectors from $\mathcal D_{\rm ord}$ at a fixed cutoff by
Theorem~\ref{thm:permanent}, pass to
the continuum at fixed time, and conclude by density.

\emph{Step 1: cutoff bound.} Let $\mathbf n\ne0$ and let $M,M'$ be circular
monomials of charge $\mathbf n$, with slot lists $\mathcal S,\mathcal S'$
and real smooth tests $g_s$, $s\in\mathcal S\sqcup\mathcal S'$, compactly
supported in disjoint, ordered, positive-time intervals within each
monomial. In $\Theta M$ the slot $s\in\mathcal S$
carries the test $\mathscr Rg_s$ and the conjugate type $\bar c_s$, where
$\overline{e^\pm}=e^\mp$ and $\overline{f^\pm}=f^\mp$; in $\tau_tM'$ the slot
$s\in\mathcal S'$ carries $\tau_tg_s$. Write $h_s$ for these tests. Consider
the cutoff analog
\[
 \E_N\bigl[(\Theta M)\,\tau_tM'\bigr]
 =(B_Na_N^2)^{|\mathcal S|+|\mathcal S'|}\sum_{(z_s)}\prod_sh_s(a_Nz_s)\;
  \E_N\Bigl[\prod_{s}c_s(z_s)\Bigr],
\]
where $c_s(z)$ denotes the circular spin variable of type $c_s$ (after
conjugation for $s\in\mathcal S$) at the site $z$. By~\eqref{spec:charge-count}
the reflected monomial has charge $-\mathbf n$, so the spin monomial is
balanced in each plane. By Theorem~\ref{thm:permanent} in the plane state
(Convention~(1)), its expectation lies in
$[0,\sum_\pi\prod_{\{s,s'\}\in\pi}G_N(z_s,z_{s'})]$, where $\pi$ runs over
the \emph{admissible matchings} of $\mathcal S\sqcup\mathcal S'$, which pair
every slot of type $e^+$ with one of type $e^-$ and every slot of type $f^+$
with one of type $f^-$. Bound the tests by their absolute values. Every slot
belongs to exactly one pair, and each pair consumes $B_N^2a_N^4$, so all
powers of $B_N$ are absorbed in two-point smears:
\begin{equation}\label{spec:cutoff-permanent}
 \bigl|\E_N[(\Theta M)\,\tau_tM']\bigr|
 \le\sum_\pi\prod_{\{s,s'\}\in\pi}S_{2,N}(|h_s|,|h_{s'}|),\qquad
 S_{2,N}(u,v)=\E_N[\Phi_N(u)^1\Phi_N(v)^1].
\end{equation}

\emph{Step 2: crossing count.} Call a pair \emph{crossing} if it joins a
slot of $\mathcal S$ to a slot of $\mathcal S'$. In an admissible matching
$\pi$, let $c_1$ and $c_2$ be the numbers of crossing pairs of the first
plane whose $e^+$-slot, respectively whose $e^-$-slot, lies in $\mathcal S'$.
The other first-plane slots of $\mathcal S'$ are paired among themselves,
one $e^+$ with one $e^-$. Hence, by~\eqref{spec:charge-count},
$n_1=\#e^-(M')-\#e^+(M')=c_2-c_1$, and $c_1+c_2\ge|n_1|$. The second plane
gives at least $|n_2|$ further crossing pairs. Every admissible matching
therefore has at least $|\mathbf n|_1$ crossing pairs.

\emph{Step 3: continuum limit at fixed $t$.} Let $N\to\infty$. The tests
$|h_s|$ are continuous and compactly supported, so
Lemma~\ref{spec:lem:exact-shots} and~\eqref{spec:OS-identity} turn the left
side of~\eqref{spec:cutoff-permanent} into
$|\ip{[M]}{e^{-t\HS_{\rm OS}}[M']}|$ and each factor $S_{2,N}$ into
$S_2(u,v)=\E[\Phi_H(u)^1\Phi_H(v)^1]$. For a crossing pair with
$s\in\mathcal S$ and $s'\in\mathcal S'$,
\[
 S_2\bigl(\mathscr R|g_s|,\tau_t|g_{s'}|\bigr)
 =\ip{[\Phi_H(|g_s|)^1]}{e^{-t\HS_{\rm OS}}[\Phi_H(|g_{s'}|)^1]}
 \le e^{-m_{1,H}t}\,\norm{[\Phi_H(|g_s|)^1]}\,\norm{[\Phi_H(|g_{s'}|)^1]}
\]
by~\eqref{spec:one-field-decay}. Here $[\Phi_H(|g|)^1]\in\mathcal H_1$,
because $|g|$ is a uniform limit of smooth tests supported in a fixed compact
subset of positive time (Convention~(2)). A pair inside $\mathcal S$ or
inside $\mathcal S'$ contributes a constant independent of $t$, by
reflection and translation invariance. With Step~2,
\[
 \bigl|\ip{[M]}{e^{-t\HS_{\rm OS}}[M']}\bigr|\le C_{M,M'}\,
 e^{-|\mathbf n|_1m_{1,H}t},\qquad t\ge0 .
\]
Hence, for every finite combination $F=\sum_\alpha c_\alpha M_\alpha$ of such
circular monomials of charge $\mathbf n$,
$\ip{[F]}{e^{-t\HS_{\rm OS}}[F]}\le C_Fe^{-|\mathbf n|_1m_{1,H}t}$ for $t\ge0$.

\emph{Step 4: spectral conclusion.} Let $\mu^{\HS}_{[F]}$ be the spectral
measure of $[F]$ for $\HS_{\rm OS}$. If it gave positive mass $p$ to
$[0,m]$ for some $m<|\mathbf n|_1m_{1,H}$, then
$\ip{[F]}{e^{-t\HS_{\rm OS}}[F]}\ge pe^{-mt}$ for all $t$, which contradicts
Step~3 as $t\to\infty$. So $\mu^{\HS}_{[F]}$ is supported in
$[|\mathbf n|_1m_{1,H},\infty)$. The vectors of
$\mathcal D_{\rm ord}$ span a dense subspace of $\mathcal H$ by
Proposition~\ref{prop:reconstruction}\ref{os:rec-density} and the vacuum.
Writing every field in circular components preserves each ordered test
support, and $\Pi_{\mathbf n}$ selects a finite sum $[F]$ as above,
so these $[F]$ are dense in $\mathcal H_{\mathbf n}$. The spectral
projection of $\HS_{\rm OS}$ for $[0,|\mathbf n|_1m_{1,H})$ commutes with
$\Pi_{\mathbf n}$ and vanishes on this dense set, hence on
$\mathcal H_{\mathbf n}$. Thus $\HS_{\rm OS}\ge|\mathbf n|_1m_{1,H}$ on
$\mathcal H_{\mathbf n}$ for $\mathbf n\ne0$, and trivially for
$\mathbf n=0$. For $\psi$ in the form domain of $\HS_{\rm OS}$,
\[
 \ip{\psi}{\HS_{\rm OS}\psi}=\sum_{\mathbf n}
 \ip{\Pi_{\mathbf n}\psi}{\HS_{\rm OS}\Pi_{\mathbf n}\psi}
 \ge m_{1,H}\sum_{\mathbf n}|\mathbf n|_1\norm{\Pi_{\mathbf n}\psi}^2,
\]
which is~\eqref{spec:charge-energy}.

(a) If $n_1+n_2$ is odd then $|\mathbf n|_1\ge1$, so $\HS_{\rm OS}\ge m_{1,H}$ on
$\mathcal H_-$. One-field vectors are odd, so $\mathcal H_1\subset\mathcal H_-$,
and $\mathcal H_1$ reduces $\HS_{\rm OS}$ with spectral bottom $m_{1,H}$.
(b) For $\psi$ in the form domain,
$|\ip{\psi}{(h_1Q_1+h_2Q_2)\psi}|\le h\sum_{\mathbf n}|\mathbf n|_1
\norm{\Pi_{\mathbf n}\psi}^2\le(h/m_{1,H})\ip{\psi}{\HS_{\rm OS}\psi}$
by~\eqref{spec:charge-energy}.
\end{proof}

\subsection{The even-sector threshold}\label{spec:even}

On the lattice, the transfer operator on the even vacuum complement has
norm at most the square of a one-field quantity. \Ecite{Prop.~2.3} proves
the bound $r_*^2$ for $O(4)$, where $r_*$ is the top of the spectral support
of the one-spin vectors, and \Pcite{Prop.~4.3} proves the bound $\tau^2$ for
$O(3)$ at fixed cutoff and circumference, where $\tau$ is the norm on the
vacuum complement. The classical model of such statements is Spencer's
proof that $(\varphi^4)_2$ has no even bound states~\cite{Spencer74}. The lattice
proofs combine Proposition~\ref{prop:sector-covariance} with the transfer
operator at a fixed cutoff. In the continuum the covariance bound must be
carried through the field normalization. If, after the two crossing pairs
that carry the decay are removed, the remaining slots of a product of
cutoff fields are bounded by supremum norms, each of them costs a factor
$B_N$. Summing the bound $\abs{c_{j,N}-1}\le C_LH_j^{-1/10}$ of
Lemma~\ref{lem:source-normalization} over $j\le N$ controls $B_N$ only
up to a factor $e^{O(N^{9/10})}$. We therefore work with a bounded class of
observables, the cosines of smeared fields, in which every field
normalization stays inside a two-point function. Lemma~\ref{con:cosine}
bounds their covariances, keeping the remaining slots paired by the Wick
bound, and Theorem~\ref{thm:even-threshold} follows at fixed Euclidean
time. Version~7 of this paper proved the theorem instead along a diagonal
on which the cutoff depth grows linearly with the time
(Section~\ref{subsec:changes}).

\begin{lemma}[Cosine covariance]\label{con:cosine}
In the setting of Subsection~\ref{spec:finite-graph} let $X^a(f)=\sum_x f_xq_x^a$,
$S(f,g)=\E X^1(f)X^1(g)$ and $C_f=\cos(\sum_{a=1}^4 X^a(f_a))$
for real coefficient lists. Define $F=\sum_a|f_a|$,
$G_*=\sum_a|g_a|$ pointwise and $M=\max(S(F,F),S(G_*,G_*))$.
Then
\begin{equation}\label{con:cos-cov}
 |\Cov(C_f,C_g)|\le \tfrac{13}{2}\exp(2M) S(F,G_*)^2 .
\end{equation}
The estimate includes arbitrary weights in $f_a,g_a$, in particular
all factors for field normalization and smearing.
\end{lemma}

\begin{proof}
Write $Y_a=X^a(f_a)$ and $Y'_a=X^a(g_a)$. On a finite graph the spins are
bounded, so all series below converge absolutely, also in supremum norm.

\emph{Step 1: two crossing pairs.} Let $P$ and $Q$ be monomials of even
degrees $r,s\ge2$ on slot lists $\mathcal A$ and $\mathcal B$, with sites
$z_b$, and suppose that both are single-component or that one of them is
odd in some component. By~\eqref{spec:crossing-sum}, $|\Cov(P,Q)|$ is at
most the sum of the coefficients $d_\pi\ge0$ over the pairings $\pi$ of
$\mathcal A\sqcup\mathcal B$ with a crossing pair. Since $|\mathcal A|$ is
even, every such pairing has at least two crossing pairs, so
\[
 |\Cov(P,Q)|\le\frac12\sum_{i\in\mathcal A,\,j\in\mathcal B}\
 \sum_{\pi\ni\{i,j\}}d_\pi .
\]
For fixed $i,j$ assign component~$2$ to the slots $i,j$ and component~$1$
to all other slots. By Lemma~\ref{spec:lem:pairings}(a) the compatible
pairings are exactly those that contain $\{i,j\}$, so
\[
 \sum_{\pi\ni\{i,j\}}d_\pi
 =\E\Bigl[q^2_{z_i}q^2_{z_j}\prod_{b\ne i,j}q^1_{z_b}\Bigr]
 \le G(z_i,z_j)\,\E\prod_{b\ne i,j}q^1_{z_b}
 \le G(z_i,z_j)\sum_{\pi'}\prod_{\{u,v\}\in\pi'}G(z_u,z_v),
\]
where $\pi'$ runs over the pairings of the other $r+s-2$ slots. The first
inequality is the opposite-component sign of
Lemma~\ref{lem:association}(c), for the even monomials
$q^2_{z_i}q^2_{z_j}$ and $\prod_{b\ne i,j}q^1_{z_b}$; the second is
Theorem~\ref{thm:wick}. The lists $\mathcal A\setminus\{i\}$ and
$\mathcal B\setminus\{j\}$ have odd sizes, so every $\pi'$ contains a
crossing pair $\{i',j'\}$. Summing instead over all choices of such a pair
and of a pairing $\pi''$ of the remaining $r+s-4$ slots only adds
nonnegative terms, and
\[
 |\Cov(P,Q)|\le\frac12\sum_{\substack{i\ne i'\in\mathcal A\\
 j\ne j'\in\mathcal B}}G(z_i,z_j)\,G(z_{i'},z_{j'})
 \sum_{\pi''}\prod_{\{u,v\}\in\pi''}G(z_u,z_v).
\]
The right side depends only on the sites, not on the components, and is
symmetric under permutations of the slots of $\mathcal A$ and of those of
$\mathcal B$. Recall $G\ge0$ by Lemma~\ref{spec:lem:pairings}(a).

\emph{Step 2: smearing.} Let the slots of $\mathcal A$ carry real coefficient
lists $h_b$ with $|h_b|\le F$ and those of $\mathcal B$ lists $h_b$ with
$|h_b|\le G_*$. Multiply the last bound by $\prod_b|h_b(z_b)|$ and sum over
all sites. Each term is a product over the pairs of a perfect matching of
$\mathcal A\sqcup\mathcal B$, and a pair contributes $S(F,F)$,
$S(G_*,G_*)$ or $S(F,G_*)$; the two selected crossing pairs contribute
$S(F,G_*)$ each, and every factor is at most $M$, since
$S(F,G_*)^2\le S(F,F)\,S(G_*,G_*)$ by the Cauchy--Schwarz inequality for
the covariance form $S$. There are $r(r-1)s(s-1)$ choices of $i,i',j,j'$
and $(r+s-5)!!$ pairings $\pi''$, with $(-1)!!=1$. The smeared sum is
therefore at most
\[
 \tfrac12\,r(r-1)s(s-1)(r+s-5)!!\,S(F,G_*)^2M^{(r+s-4)/2}.
\]
After division by $r!\,s!$ the sum over all $r,s\ge2$ is at most
$\tfrac12e^{2M}S(F,G_*)^2$. Indeed, with $u=r-2$ and $v=s-2$, only even
$u+v=2j$ occur, and
$\sum_{u+v=2j}(2j-1)!!M^j/(u!\,v!)=(2j-1)!!\,2^{2j}M^j/(2j)!=(2M)^j/j!$.

\emph{Step 3: the addition formula.} Expanding
$\cos(\sum_aY_a)=\operatorname{Re}\prod_a(\cos Y_a+i\sin Y_a)$ gives
$C_f=\sum_{\mathcal S}\epsilon_{\mathcal S}T_{\mathcal S}(f)$, where
$\mathcal S$ runs over the eight even subsets of $\{1,2,3,4\}$,
$\epsilon_{\mathcal S}=\pm1$, and
$T_{\mathcal S}(f)=\prod_{a\in\mathcal S}\sin Y_a\prod_{a\notin\mathcal S}\cos Y_a$;
similarly $C_g$ with $Y'$. If $\mathcal S\ne\mathcal S'$, pick
$a\in\mathcal S\triangle\mathcal S'$. The reversal of component~$a$
preserves the law and changes the sign of
$T_{\mathcal S}(f)T_{\mathcal S'}(g)$, and the mean of $T_{\mathcal S}(f)$ or
of $T_{\mathcal S'}(g)$ vanishes by the reversal of a component in the
nonempty one of $\mathcal S,\mathcal S'$. Hence these cross covariances
vanish, and
\[
 |\Cov(C_f,C_g)|\le\sum_{\mathcal S}
 \bigl|\Cov\bigl(T_{\mathcal S}(f),T_{\mathcal S}(g)\bigr)\bigr| .
\]

\emph{Step 4: the seven nonempty subsets.} Let $\mathcal S\ne\emptyset$. The
Taylor series of $T_{\mathcal S}(f)$ is
$\sum_kc_k\prod_aY_a^{k_a}/k_a!$ with $|c_k|=1$, where $k_a$ is odd for
$a\in\mathcal S$ and even otherwise; thus $r=\sum_ak_a$ is even and at
least two. Expanded into sites, $\prod_aY_a^{k_a}$ is a sum of monomials,
odd in the components of $\mathcal S$, whose $k_a$ slots of component $a$
carry the list $f_a$; similarly on the other side. Step~1 applies to every
pair of such monomials. Its bound is symmetric in the slots of each side,
so summing over the compositions $k$ of $r$ with the weights
$1/\prod_ak_a!$ gives at most $1/r!$ times the bound with every list on the
first side replaced by $F$: the sum over $k$ of $r!/\prod_ak_a!$ times the
symmetrized products of $|f_a|^{\otimes k_a}$ is $F^{\otimes r}$. Treating
the second side in the same way, Step~2 gives
$|\Cov(T_{\mathcal S}(f),T_{\mathcal S}(g))|\le\tfrac12e^{2M}S(F,G_*)^2$.

\emph{Step 5: the empty subset.} Write $T_\emptyset(f)=W_PV_P$ with
$W_P=\cos Y_3\cos Y_4$ and $V_P=\cos Y_1\cos Y_2$, and similarly
$T_\emptyset(g)=W_QV_Q$. These factors have modulus at most one and are
even in every component. Run the proof of
Proposition~\ref{prop:sector-covariance} with $P=W_PV_P$, $Q=W_QV_Q$ and
the conditional notation there, but with the majorants
\[
 W_P^*=\prod_{a=3,4}\cosh X^3(|f_a|),\qquad
 V_P^*=\prod_{a=1,2}\cosh X^1(|f_a|),
\]
and $W_Q^*,V_Q^*$ defined with the $g_a$, in place of the monomials with
replaced components. Its Step~1 holds term by term in the Taylor series:
each Taylor monomial of $V_P$ contains an even number of factors
$q^2=\cos\alpha\sin\varphi$, so its Fourier coefficients in $\varphi$ are
real and even in the frequency, and their moduli are at most those of the
monomial in which every coordinate is replaced by $q^1$ and every test
coefficient by its absolute value; in the second plane the same holds
with $q^4=\sin\alpha\sin\psi$, $\psi$ and $q^3$. Summing these comparisons
gives~\eqref{spec:fourier} for $V_P,V_P^*$ and for $W_P,W_P^*$, and the
monotonicity of $B_P\pm b_P$ and $A_P\pm a_P$, with $b_P=\E[V_P\mid\alpha]$,
$B_P=\E[V^*_P\mid\alpha]$ and so on. Steps~2 and~3 of that proof use only
$|W_P|,|V_P|,|W_Q|,|V_Q|\le1$, hence $|a_P|,|b_P|,|a_Q|,|b_Q|\le1$, the
conditional independence of the two planes and association; they do not
use $A_P,B_P\le1$. Therefore
\[
 \bigl|\Cov\bigl(T_\emptyset(f),T_\emptyset(g)\bigr)\bigr|
 \le2\Cov(W^*_P,W^*_Q)+2\Cov(V^*_P,V^*_Q)
 +|\Cov(W^*_P,V^*_Q)|+|\Cov(V^*_P,W^*_Q)| .
\]
The Taylor monomials of the majorants are single-component and even, so
Steps~1 and~2 apply to them as in Step~4, with the tests $|f_1|+|f_2|$ and
$|f_3|+|f_4|$, which are at most $F$, and their counterparts, which are at
most $G_*$. Since $G\ge0$, $S$ and $M$ do not decrease when these tests are
replaced by $F$ and $G_*$. Each of the six covariances is therefore at most
$\tfrac12e^{2M}S(F,G_*)^2$, and the right side at most
$3e^{2M}S(F,G_*)^2$.

Adding Steps~4 and~5 gives the bound $(\tfrac72+3)\,e^{2M}S(F,G_*)^2$,
which is~\eqref{con:cos-cov}.
\end{proof}

\begin{theorem}[Even-sector threshold]\label{thm:even-threshold}
Let $\mathcal H_+\subset\mathcal H$ be the subspace fixed by the global
inversion $U(-1)$. Then $\HS_{\rm OS}\ge2m_{1,H}$ on
$\mathcal H_+\ominus\C\Omega$.
\end{theorem}

\begin{proof}
Throughout, $f=(f_1,\dots,f_4)$ and $g=(g_1,\dots,g_4)$ are quadruples of
real tests in $C^\infty_{\rm c}(\R^2)$ supported in positive time, and
\[
 C_f=\cos\Bigl(\sum_{a=1}^4\Phi_H(f_a)^a\Bigr),\qquad
 F=\sum_a|f_a|,\qquad G_*=\sum_a|g_a| ;
\]
$\mathscr Rf$ and $\tau_tg$ act componentwise. The proof has five steps.

\emph{Step 1: an enlarged reflection space.} Let $\mathcal P_>$ be the
complex span of $1$ and of the products $\prod_{i=1}^n\Phi_H(h_i)^{a_i}$
with real $h_i\in C^\infty_{\rm c}(\R^2)$ supported in positive time;
within a product the supports may overlap. For
$\mathcal F,\mathcal G\in\mathcal P_>$ put
$\langle\mathcal F,\mathcal G\rangle'=\E[(\Theta\mathcal F)\mathcal G]$,
with $\Theta$ as in Section~\ref{spec:tails}. This form is positive
semidefinite. Indeed, let $\mathcal F_N$ be the same polynomial in the
cutoff fields along the exact shots. It is a bounded function of finitely
many spins at sites with $x^0>0$, and $\Theta\mathcal F_N=(\Theta\mathcal F)_N$
for the site reflection, so $\E_N[(\Theta\mathcal F_N)\mathcal F_N]\ge0$ by
Lemma~\ref{os:lem:lattice-space}; these moments converge to
$\E[(\Theta\mathcal F)\mathcal F]$ by Lemma~\ref{spec:lem:exact-shots}. Let
$\mathcal H'$ be the Hilbert space obtained from $\mathcal P_>$ by passing to
the quotient by the null vectors and completing, and write
$[\mathcal F]'$ for the class of $\mathcal F$. By the Cauchy--Schwarz
inequality and reflection invariance,
$\norm{[\mathcal F]'}^2\le\E|\mathcal F|^2$. So $[\mathcal F]'$ depends only
on the random variable $\mathcal F$, and $\mathcal F\mapsto[\mathcal F]'$
extends continuously to the $L^2$ closure of $\mathcal P_>$.

For $t\ge0$, $\tau_t$ maps $\mathcal P_>$ into itself, and
$\langle\mathcal F,\tau_t\mathcal G\rangle'
=\langle\tau_t\mathcal F,\mathcal G\rangle'$ by translation invariance,
since $\Theta\tau_t=\tau_{-t}\Theta$. The argument of the proof of
Lemma~\ref{os:lem:lattice-space}, with the bound
$\norm{[\tau_s\mathcal F]'}^2\le\E|\mathcal F|^2$ in place of the supremum
norm, gives $\norm{[\tau_t\mathcal F]'}\le\norm{[\mathcal F]'}$. Hence
$T'_t[\mathcal F]'=[\tau_t\mathcal F]'$ defines a semigroup of self-adjoint
contractions on $\mathcal H'$, with $T'_t[1]'=[1]'$ and
$\ip{[\mathcal F]'}{T'_t[\mathcal G]'}=\E[(\Theta\mathcal F)\,\tau_t\mathcal G]$
for $\mathcal F,\mathcal G\in\mathcal P_>$. Since
$\norm{[\mathcal F]'}^2\le\E|\mathcal F|^2$ and $\Theta$ and $\tau_t$
preserve $L^2$ norms, this identity extends to $L^2$ limits of elements of
$\mathcal P_>$. Each $T'_t$ is positive, since $T'_t=(T'_{t/2})^2$. The
semigroup is strongly continuous, because the moments of finitely many
smears are continuous under translations of their tests; so
$T'_t=e^{-t\HS'}$ with a self-adjoint $\HS'\ge0$.

By~\eqref{spec:OS-identity} the map $[\mathcal F]\mapsto[\mathcal F]'$,
$\mathcal F\in\mathcal D_{\rm ord}$, preserves inner products. By
Proposition~\ref{prop:reconstruction}\ref{os:rec-density} it extends to an
isometry $\iota:\mathcal H\to\mathcal H'$, with $\iota\Omega=[1]'$ and
$\iota e^{-t\HS_{\rm OS}}=T'_t\iota$. By the internal $O(4)$ invariance
(Corollary~\ref{cor:symmetries}), the global inversion acts on
$\mathcal H'$ by the unitary $U'(-1)[\mathcal F]'=[\mathcal F\circ(-1)]'$. It
multiplies the class of a product of $n$ fields by $(-1)^n$, commutes with
$T'_t$, fixes $[1]'$ and satisfies $U'(-1)\iota=\iota U(-1)$. Let
$\mathcal H'_+$ be its fixed space; then $\iota$ maps
$\mathcal H_+\ominus\C\Omega$ into $\mathcal H'_+\ominus\C[1]'$. For
$v\in\mathcal H$ the spectral measures of $v$ for $\HS_{\rm OS}$ and of
$\iota v$ for $\HS'$ have the same Laplace transform,
$\ip{\iota v}{T'_t\iota v}=\ip v{e^{-t\HS_{\rm OS}}v}$, and therefore
coincide. It thus suffices to show that the spectral measure for $\HS'$ of
every vector of $\mathcal H'_+\ominus\C[1]'$ gives no mass to
$[0,2m_{1,H})$.

Put $Y=\sum_a\Phi_H(f_a)^a$. By Theorem~\ref{thm:subgaussian}(iv), applied
to $\pm2f_a$, $\E e^{2|Y|}<\infty$. The Taylor partial sums of $\cos Y$ lie
in $\mathcal P_>$, have even degree, are dominated by $e^{|Y|}$ and converge
to $C_f$ pointwise, hence in $L^2$. Thus $[C_f]'\in\mathcal H'_+$ is
defined, and
\[
 \ip{[C_f]'}{T'_t[C_g]'}=\E\bigl[C_{\mathscr Rf}\,C_{\tau_tg}\bigr],
 \qquad t\ge0 .
\]
Put $[C_f]^\circ=[C_f]'-\E[C_f]\,[1]'$. It is orthogonal to $[1]'$, since
$\ip{[1]'}{[C_f]'}=\E C_f$.

\emph{Step 2: density.} The vectors $[C_f]^\circ$ span a dense subspace of
$\mathcal H'_+\ominus\C[1]'$. Let $P=\prod_{i=1}^n\Phi_H(h_i)^{a_i}$ be a
product in $\mathcal P_>$ with $n\ge2$ even, and put
$c(t)=\cos(\sum_it_i\Phi_H(h_i)^{a_i})$ for $t\in\R^n$. Then
$c(t)=C_{f(t)}$ with $f(t)_a=\sum_{i:a_i=a}t_ih_i$. The mixed difference
quotients $\eta^{-n}\sum_{\kappa\in\{0,1\}^n}(-1)^{n-|\kappa|}c(\eta\kappa)$
are finite linear combinations of cosines $C_f$. They are averages of
$\partial_{t_1}\cdots\partial_{t_n}c$ over the cube $[0,\eta]^n$, which is
bounded by $\prod_i|\Phi_H(h_i)^{a_i}|\in L^2$, so they converge in $L^2$ to
$\partial_{t_1}\cdots\partial_{t_n}c(0)=(-1)^{n/2}P$ as $\eta\to0$. Hence
$[P]'-\E[P]\,[1]'$ lies in the closed span of the vectors $[C_f]^\circ$.
The classes of $\mathcal P_>$ are dense in $\mathcal H'$. The projection
$\frac12(1+U'(-1))$ onto $\mathcal H'_+$ keeps the class of a product of
even degree and annihilates that of odd degree, and it commutes with the
projection onto the orthogonal complement of $[1]'$. So the vectors
$[P]'-\E[P]\,[1]'$ are dense in $\mathcal H'_+\ominus\C[1]'$, and the claim
follows.

\emph{Step 3: the covariance bound.} Put
$S_2(u,v)=\E[\Phi_H(u)^1\Phi_H(v)^1]$ and let $M$ be the larger of
$S_2(F,F)$ and $S_2(G_*,G_*)$. For $t\ge0$,
\[
 \bigl|\Cov\bigl(C_{\mathscr Rf},C_{\tau_tg}\bigr)\bigr|
 \le\tfrac{13}{2}\,e^{2M}S_2(\mathscr RF,\tau_tG_*)^2 .
\]
Indeed, at cutoff $N$ along the exact shots,
$\Phi_N(h)^a=X^a(h^{(N)})$ with the coefficient list
$h^{(N)}(x)=B_Na_N^2h(a_Nx)$, and $|h^{(N)}|=|h|^{(N)}$. Lemma~\ref{con:cosine}
on the finite tori, and then in the plane state by Convention~(1), gives the
bound for the cutoff fields with $S_{2,N}$ in place of $S_2$. Let
$N\to\infty$. By Lemma~\ref{spec:lem:exact-shots} the finitely many smears
involved converge jointly in law; the cosines are bounded continuous
functions of them, so the covariance converges, and the two-point functions
of the continuous compactly supported tests $\mathscr RF$, $\tau_tG_*$,
$F$ and $G_*$ converge. Reflection and translation invariance give
$S_2(\mathscr RF,\mathscr RF)=S_2(F,F)$ and
$S_2(\tau_tG_*,\tau_tG_*)=S_2(G_*,G_*)$.

\emph{Step 4: one-field decay.} The tests $F$ and $G_*$ are continuous and
compactly supported in positive time, so $[\Phi_H(F)^1]$ and
$[\Phi_H(G_*)^1]$ lie in $\mathcal H_1$ by Convention~(2). As in Step~3 of
the proof of Theorem~\ref{thm:charge-energy}, \eqref{spec:OS-identity}
and~\eqref{spec:one-field-decay} give
\[
 S_2(\mathscr RF,\tau_tG_*)
 =\ip{[\Phi_H(F)^1]}{e^{-t\HS_{\rm OS}}[\Phi_H(G_*)^1]}
 \le e^{-m_{1,H}t}\,\norm{[\Phi_H(F)^1]}\,\norm{[\Phi_H(G_*)^1]} .
\]

\emph{Step 5: spectral conclusion.} By Step~1, $T'_t[1]'=[1]'$,
$\E C_{\mathscr Rf}=\E C_f$ and $\E C_{\tau_tg}=\E C_g$, we have
$\ip{[C_f]^\circ}{T'_t[C_g]^\circ}=\Cov(C_{\mathscr Rf},C_{\tau_tg})$. For a
finite linear combination $v$ of the vectors $[C_f]^\circ$, Steps~3 and~4
therefore give
\[
 0\le\ip v{e^{-t\HS'}v}\le C_ve^{-2m_{1,H}t},\qquad t\ge0 .
\]
If the spectral measure of $v$ for $\HS'$ gave mass $p>0$ to $[0,b]$ with
$b<2m_{1,H}$, then $\ip v{e^{-t\HS'}v}\ge pe^{-bt}$ for all $t$, which is
false for large $t$. So the spectral projection of $\HS'$ for $[0,b]$
vanishes on these $v$, and by Step~2 on $\mathcal H'_+\ominus\C[1]'$. By the
end of Step~1, the spectral measure for $\HS_{\rm OS}$ of every vector of
$\mathcal H_+\ominus\C\Omega$ gives no mass to $[0,b]$. This subspace
reduces $\HS_{\rm OS}$, because $U(-1)$ commutes with $e^{-t\HS_{\rm OS}}$
and fixes $\Omega$. Letting $b\uparrow2m_{1,H}$ proves the theorem.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:C}}\label{subsec:proof-C}

In this subsection the objects of Theorem~\ref{thm:C} carry the label
\emph{can}: $\Psi$ is the limiting field of Theorem~\ref{thm:A},
$(\mathcal H^{\rm can},\Omega^{\rm can},\HS_{\rm can})$ is its
Osterwalder--Schrader reconstruction, which is the triple
$(\mathcal H,\Omega,\HS)$ of Theorem~\ref{thm:C}, and $U^{\rm can}$ is its
representation of $O(4)$. They are compared with the reference objects
$(\mathcal H,\Omega,\HS_{\rm OS})$, $U$ and $\mathcal H_1$ of
Subsections~\ref{spec:tails}--\ref{spec:even}.

\emph{The canonical field.} The canonical rescaling of the hierarchy $F_s$
is the canonical hierarchy $G$ of Theorem~\ref{thm:A} for every bare offset
$s$ (Theorem~\ref{thm:all-beta}; see also
Corollary~\ref{cor:prescriptions}). Take $s=s_H$
(Lemma~\ref{spec:lem:exact-shots}), and let $\chi_H=\chi(s_H)>0$ and
$\ell_H=\ell(s_H)>0$ be the susceptibility and the second-moment length of
$\Phi_H$ (Proposition~\ref{prop:offset-canonical}). Then
$G=F_{s_H}^{\,c_H,\ell_H}$ with $c_H=(\ell_H\sqrt{\chi_H})^{-1}$, so
by~\eqref{can:rescaled} $G$ is the hierarchy of the field
\[
 \Psi^a(f)=c_H\,\Phi_H(f_\ell)^a,\qquad f_\ell=f(\cdot/\ell_H),
\]
where $\Psi^a(f)=\Psi(fe_a)$ in the notation of Theorem~\ref{thm:A}. Since
the joint laws of both fields are determined by their moments, we use the
right side as a realization of $\Psi$.

\emph{Continuous tests.} Let $f\in C_c(\R^2)$ be real, and let
$f_k\in C_c^\infty(\R^2)$ be real, supported in a fixed compact set $K$,
with $f_k\to f$ uniformly. The component Schwinger function $G^{aa}_2$ is
a nonnegative Radon measure (Theorem~\ref{thm:A}), so
\[
 \E\bigl|\Psi^a(f_k)-\Psi^a(f_l)\bigr|^2
 =G^{aa}_2\bigl((f_k-f_l)\otimes(f_k-f_l)\bigr)
 \le\norm{f_k-f_l}_\infty^2\,G^{aa}_2(K\times K)\longrightarrow0 .
\]
Hence $\Psi^a(f_k)$ converges in $L^2$, and the limit does not depend on
the approximating sequence: the field extends by $L^2$-continuity to real
$f\in C_c(\R^2)$. The extension is $c_H\Phi_H(f_\ell)^a$, with $\Phi_H$
extended to continuous compactly supported tests as in
Convention~(2), since the same estimate holds for the moment measures of
$\Phi_H$. By Convention~(3) the moments of the approximants are bounded
uniformly in $k$, so the joint moments of finitely many extended variables
are the integrals of the moment measures of $G$ against the tensor products
of their tests.

\emph{The unitary $\mathcal J$.} Start on the dense class of finite sums
of products of fields with smooth tests in disjoint, ordered, positive-time
intervals in each theory. The positive dilation $f\mapsto f_\ell$ maps these
test families bijectively onto one another, preserving their time gaps.
It commutes with the time reflection, and a canonical time translation by $t$
is a reference translation by $\ell_Ht$. By~\eqref{spec:OS-identity} for
both theories, the map $[F_{\rm can}]\mapsto[F]$, which substitutes
$c_H\Phi_H(f_\ell)^a$ for $\Psi^a(f)$, extends to a unitary $\mathcal J$
from $\mathcal H^{\rm can}$ onto $\mathcal H$; it is the unitary of
Lemma~\ref{can:dilation}(ii) for $F=F_{s_H}$, $c=c_H$ and $l=\ell_H$. It
maps $\Omega^{\rm can}$ to $\Omega$ and satisfies
$\mathcal Je^{-t\HS_{\rm can}}=e^{-\ell_Ht\HS_{\rm OS}}\mathcal J$, so
$\HS_{\rm can}=\ell_H\mathcal J^*\HS_{\rm OS}\mathcal J$; this is the
identification of Subsection~\ref{subsec:proof-A}. Since $O(4)$ acts only
on the components of the fields,
$\mathcal JU^{\rm can}(R)=U(R)\mathcal J$ for $R\in O(4)$. Consequently
$\mathcal J$ maps the odd subspace of $\mathcal H^{\rm can}$ onto
$\mathcal H_-$, the subspace of $(\Omega^{\rm can})^\perp$ fixed by
$U^{\rm can}(-1)$ onto $\mathcal H_+\ominus\C\Omega$, and the generators
$Q^{\rm can}_1,Q^{\rm can}_2$ of $U^{\rm can}$ on the rotations of the
$(1,2)$- and $(3,4)$-planes onto the charges:
$Q^{\rm can}_k=\mathcal J^*Q_k\mathcal J$.

\emph{The one-field subspace.} Let $\mathcal H_1^{\rm can}$ be the closed
span of the vectors $[\Psi^a(g)]$, where $a\in\{1,2,3,4\}$ and
$g\in C^\infty_c(\R^2)$ is real and supported in positive time; this is
the one-field subspace $\mathcal H_1$ of Theorem~\ref{thm:C}(ii). The map
$g\mapsto g_\ell$ is a bijection of these tests and
$\mathcal J[\Psi^a(g)]=c_H[\Phi_H(g_\ell)^a]$, so $\mathcal J$ maps
$\mathcal H_1^{\rm can}$ onto $\mathcal H_1$. Both subspaces reduce the
respective Hamiltonians, and
\[
 m_1:=\inf\operatorname{spec}\bigl(\HS_{\rm can}|_{\mathcal H_1^{\rm can}}\bigr)
 =\ell_H\,m_{1,H}\in(0,\infty)
\]
by Subsection~\ref{spec:tails}. This is the one-field mass $m_1$ of
Theorem~\ref{thm:C}. We now prove its four assertions.

\emph{(i) Sub-Gaussian tails and entire generating functions.} Let
$f\in C_c(\R^2)$ be real and $a\in\{1,2,3,4\}$. Then
$\Psi^a(f)=c_H\Phi_H(f_\ell)^a$ and $|f_\ell|=|f|_\ell$, so
Theorem~\ref{thm:subgaussian} applied to $f_\ell$, with $u$ replaced by
$c_Hu$, gives
\[
 \E e^{u\Psi^a(f)}\le e^{u^2V(f)/2},\qquad
 \Prob(|\Psi^a(f)|\ge\lambda)\le2e^{-\lambda^2/(2V(f))},\qquad
 |\E e^{z\Psi^a(f)}|\le e^{(\operatorname{Re}z)^2V(f)/2},
\]
with the absolute-smear variance
$V(f)=c_H^2V_H(f_\ell)=\E[\Psi^1(|f|)^2]=G^{11}_2(|f|\otimes|f|)$. The
first bound is the bound of Theorem~\ref{thm:C}(i).
Theorem~\ref{thm:subgaussian}(iv), applied to the tests $f_{i,\ell}$, shows
that the joint moment generating function of finitely many real compactly
supported continuous smears is entire.

\emph{(iv) Charge--energy inequality.} Theorem~\ref{thm:charge-energy} and
the unitary $\mathcal J$ give
$\HS_{\rm can}\ge m_1(|Q^{\rm can}_1|+|Q^{\rm can}_2|)$, and
$\HS_{\rm can}-h_1Q^{\rm can}_1-h_2Q^{\rm can}_2\ge0$ whenever
$\max(|h_1|,|h_2|)<m_1$.

\emph{(iii) Even subspace.} By Theorem~\ref{thm:even-threshold} and
$\mathcal J$, $\HS_{\rm can}=\ell_H\mathcal J^*\HS_{\rm OS}\mathcal J
\ge2\ell_Hm_{1,H}=2m_1$ on the subspace of $(\Omega^{\rm can})^\perp$ fixed
by $U^{\rm can}(-1)$, so its spectrum lies in $[2m_1,\infty)$.

\emph{(ii) Spectral bottom.} The vacuum complement
$(\Omega^{\rm can})^\perp$ is the orthogonal sum of the odd subspace and of
the part of the even subspace orthogonal to $\Omega^{\rm can}$, and both
reduce $\HS_{\rm can}$. On the odd subspace the bottom of the spectrum is
$m_1$, by Theorem~\ref{thm:charge-energy}(a) and $\mathcal J$; on the other
part it is at least $2m_1>m_1$, by~(iii). Hence
$\inf\operatorname{spec}(\HS_{\rm can}|_{(\Omega^{\rm can})^\perp})=m_1>0$,
the bottom on the one-field subspace. This completes the proof of
Theorem~\ref{thm:C}.\qed
\section{Design of the AI research loop}\label{sec:ai-loop}

The construction in this paper, its proofs and the text of version~7 were
produced by AI agents working in a loop that the author designed and ran;
the last paragraph of this section describes the revision for version~8. We describe the
loop because it may be useful to mathematicians who want to use AI systems
in research. The description records what was done and roughly how long
each stage took; it is not an assessment of the mathematics, which rests on
the proofs given here and on the hypotheses of
Section~\ref{subsec:hypotheses}.

\paragraph{Agents and settings.}
Two families of models were used, with fixed roles.
\begin{itemize}
\item GPT-6.1 Sol (OpenAI), run in the Codex environment at its highest
reasoning setting (``ultra''), for long proof construction and for
mathematical review. Long tasks ran in persistent, stateful sessions, so
that a worker kept its context from one directive to the next.
\item Claude Opus 5.5 (Anthropic), run in Claude Code at its maximum effort
setting, as the lead agent: review, planning, rewriting and integration,
with parallel sub-agents for section writing, consistency audits and
reviews.
\end{itemize}
Reviewers worked with a context window of about $10^6$ tokens, large enough
to hold the whole paper together with the cited manuscripts, and kept
running notes so that nothing was lost when their context was compacted.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[
  stage/.style={draw,rounded corners,align=center,font=\footnotesize,
                text width=11.2cm,inner sep=4pt},
  arr/.style={-{Stealth[length=2mm]}}]
\node[stage] (s0) at (0,0) {\textbf{Author:} chooses the problem, designs the
  loop, sets each task and its acceptance criteria};
\node[stage,below=5mm of s0] (s1) {\textbf{1. First draft.} GPT-6.1 Sol (Codex,
  ultra) attacks the $O(4)$ problem with R and C3 as inputs; one task with a
  10-hour budget, construction reached in about 5--10 hours};
\node[stage,below=5mm of s1] (s2) {\textbf{2. Review.} Claude Opus 5.5 (max):
  correctness, novelty and presentation passes against the cited manuscripts;
  about 1--2 hours};
\node[stage,below=5mm of s2] (s3) {\textbf{3. Rewrite.} Claude plans the paper and
  rewrites it with parallel sub-agents; gaps go to three persistent Codex
  workers; each proof fragment is audited by a Codex worker that did not write
  it, or by the Claude agent that integrates it; about 4 hours};
\node[stage,below=5mm of s3] (s4) {\textbf{4. Two review rounds.} Four reviewers
  per round (Codex and Claude, each on mathematics and on presentation), on a
  frozen snapshot; parallel fixes in a working copy; about 2 hours per round};
\node[stage,below=5mm of s4] (s5) {\textbf{5. Cold mathematical rounds.} A new Codex
  session per round, in an isolated folder with only the paper and the cited
  manuscripts; fix and repeat until a round reports no findings; about
  15 minutes per round};
\draw[arr] (s0)--(s1);
\draw[arr] (s1)--(s2);
\draw[arr] (s2)--(s3);
\draw[arr] (s3)--(s4);
\draw[arr] (s4)--(s5);
\draw[arr] ([yshift=-2mm]s5.east) -- ++(6mm,0) |- node[pos=0.25,right,font=\footnotesize,align=left]{until\\zero\\findings} ([yshift=2mm]s5.east);
\end{tikzpicture}
\caption{The research loop. Times are wall-clock times; the agents within a
stage ran in parallel.}
\label{fig:ai-loop}
\end{figure}

\paragraph{The stages.}
Figure~\ref{fig:ai-loop} summarizes the loop.
\begin{enumerate}[label=(\arabic*)]
\item \emph{First draft.} GPT-6.1 Sol, in a single Codex task with a budget
of ten hours, produced a complete draft of the construction, of about six
thousand lines of LaTeX, in roughly five to ten hours.
\item \emph{Review.} Claude Opus 5.5 reviewed the draft in three passes:
mathematical correctness, novelty and publishability, and presentation.
Sub-agents compiled the cited manuscripts, mapped every cited result number
to its source, and audited each imported statement against the source text.
This stage, about one to two hours, located the gaps in the draft and
produced the plan for the rewrite.
\item \emph{Rewrite and gap closing.} Claude fixed a binding outline, the
notation and the labels, and wrote the framework sections; parallel
sub-agents rewrote the remaining sections. The five gaps of the draft were
assigned to three persistent Codex workers, each with a written brief and
the exact form in which the rest of the paper uses its result. Before
integration, each proof fragment was audited adversarially by a Codex
worker that had not written it, or checked line by line by the Claude agent
that integrated it. The audits found genuine errors (an initial covering gas whose
components could have overlapping supports, and a joint derivative bound
that failed for disconnected selections); both were repaired before
integration. Integration also exposed errors in the rewritten sections,
such as a sign error in the quarter-turn average and a reflection taken
about the wrong center.
Claude agents then turned the fragments into the appendices,
and a cross-section consistency audit was followed by four fix agents with
disjoint file ownership. This stage took about four hours.
\item \emph{Two rounds of review.} Each round froze a snapshot of the paper
and gave it to four fresh reviewers at once: Codex and Claude, each with a
brief for mathematical correctness and a brief for presentation. Every
reviewer had to read the whole paper before writing any finding, to rank
findings by a fixed scale (error, gap, unclear, minor), to audit the
citations against the source manuscripts, and to list what it had verified.
Their findings were merged into one tracker and fixed in a working copy by
parallel agents, each owning a disjoint set of files under one written plan.
The reviewers needed between about fifteen minutes and an hour and a half
each; each round, including the fixes, took about two hours. The first
round produced 5 to 47 findings per reviewer, the second 3 to 25; neither
round found a mathematical error, and the three gaps found were repaired.
\item \emph{Cold mathematical rounds.} Each further round used a new Codex
session, in an isolated folder that contained only the frozen paper, the
cited manuscripts and their number tables, with no access to earlier
reviews. A round took about fifteen minutes. The first cold round reported
one minor finding, which was fixed; the second reported none, and the loop
stopped.
\end{enumerate}
From the first draft to the final version the loop took about ten and a
half hours of wall-clock time, in addition to the five to ten hours of the
first draft.

\paragraph{Design choices that mattered.}
\begin{itemize}
\item \emph{Two model families, in fixed roles.} One family generated long
proofs, the other reviewed and integrated, and both reviewed every round.
Their findings overlapped only partly: in the first round, for instance,
one mathematical reviewer found local slips and the other found that the
conditional structure was stated too weakly.
\item \emph{Persistent workers with briefs.} Long proofs were written in
stateful sessions, one directive per turn, each turn read and criticized
before the next. Each brief stated the exact interface that the rest of the
paper requires.
\item \emph{Audits before integration.} Proofs written by one agent were
audited by another before entering the paper.
\item \emph{Frozen snapshots and disjoint ownership.} Reviewers cited line
numbers of a frozen snapshot while fixes went into a working copy; parallel
fix agents owned disjoint files and relayed requests for other files through
the lead agent.
\item \emph{Explicit hypotheses.} The imported AI-generated results are
stated as hypotheses (Section~\ref{subsec:hypotheses}), with an inventory of
every citation (Table~\ref{tab:inventory}), so that the conditional
structure can be checked item by item.
\item \emph{Cold reviewers at the end.} The final reviewers saw neither
earlier reports nor change logs, so they could not anchor on earlier
verdicts; the stopping rule was a round with no findings of any severity.
\end{itemize}
These checks were all carried out by AI agents.

\paragraph{The revision for version~8.}
The changes listed in Section~\ref{subsec:changes} were not produced by the
loop above. Most of them were found in a consolidated draft that the author
wrote with GPT-6.3 Astra (OpenAI) in December 2026, on the basis of
version~7; that draft also contains further results, which are not part of
this paper. AI agents built on Claude (Anthropic) extracted these changes
from the draft, checked each of them against version~7, re-derived them and
assembled this version; the proofs of Lemma~\ref{con:cosine} and
Theorem~\ref{thm:even-threshold} are written out in more detail than in the
draft. A review of a first draft of this version, by a further AI agent
built on Claude, proposed three new arguments, which were re-derived and
written into the paper: the proof of Theorem~\ref{thm:even-threshold} in an
enlarged reflection space, which replaces the draft's route through a
short-distance law for the field; the derivation of the common strip of
correction~(C4) from the bump of the blocks, which replaces the draft's
citation of a further estimate of C3; and part~(iv) of
Lemma~\ref{tool:lem:transport}, which covers two uses of that lemma outside
its hypotheses in version~7. The author read the draft of version~8 before the
final editorial revision. The changes have not been formally verified.
\section*{Declarations}
\addcontentsline{toc}{section}{Declarations}

\paragraph{Author contributions.}
The author designed and ran the AI research loop described in
Section~\ref{sec:ai-loop}, which produced the construction, the proofs and
the text of version~7, wrote the draft from which the changes of version~8
are taken, and is responsible for the content of this paper.

\paragraph{Use of AI.}
The mathematics and the text of this paper were generated with AI systems:
version~7 came from the AI research loop described in
Section~\ref{sec:ai-loop}. Most changes of version~8 come from a draft
written with GPT-6.3 Astra (OpenAI); AI agents built on Claude (Anthropic)
extracted, checked and re-derived them and wrote three new arguments of
version~8: the proof of the even threshold in an enlarged reflection space,
the derivation of the common strip from the bump, and
Lemma~\ref{tool:lem:transport}(iv). The
manuscripts~\cite{OpenAI_R,OpenAI_C3,OpenAI_E,OpenAI_P3} on which this work
builds, and~\cite{OpenAI_decay}, which is cited for context, were also
generated by an AI model and released by OpenAI as candidate results; they
have not been refereed. ChatGPT (OpenAI) assisted with the editorial
revision, including the abstract, cross-references and related literature.
The construction has not been formally verified.

\paragraph{Competing interests.}
The author declares no competing interests.

\paragraph{Funding.}
This work received no funding.

\paragraph{Data availability.}
No data were generated or analyzed in this study.
\appendix
\section{Provenance, order of constants and inventory of inputs}
\label{app:provenance}

This appendix has three parts. Table~\ref{tab:provenance} records where
each argument of the paper comes from. Section~\ref{app:constants} is the
single complete list of the order in which the constants are chosen.
Table~\ref{tab:inventory} lists every item of R and C3 that the paper
cites, with its type and its points of use; together with
Section~\ref{subsec:hypotheses} it delimits hypotheses \ref{hyp:R},
\ref{hyp:Rprime} and \ref{hyp:C3}.

\subsection{Provenance}\label{app:prov}

In Table~\ref{tab:provenance} the status of a result is one of the
following.
\begin{itemize}
\item \emph{New}: the argument has no counterpart in R, C3, E or P3. This is
not a claim of priority in the wider literature.
\item \emph{Adapted}: the argument follows the cited one, with the changes
listed in the last column and stated at the point of use.
\item \emph{Re-proved}: R or C3 uses the statement, or a version of it,
inside a proof or for another model; we state it and prove it in full.
\end{itemize}
The results restated in Section~\ref{sec:setting} are inputs, not
arguments of this paper; Table~\ref{tab:inventory} lists them. The column
``p.''\ gives the page of the first result of the row.

{\small

\setlength{\LTcapwidth}{\textwidth}
\setlength{\tabcolsep}{4pt}
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{0.22\textwidth}>{\raggedright\arraybackslash}p{0.035\textwidth}>{\raggedright\arraybackslash}p{0.10\textwidth}>{\raggedright\arraybackslash}p{0.29\textwidth}>{\raggedright\arraybackslash}p{0.28\textwidth}@{}}
\caption{Provenance of the arguments.}\label{tab:provenance}\\
\toprule
Result & p. & Status & Source of the argument & Change\\
\midrule\endfirsthead
\toprule
Result & p. & Status & Source of the argument & Change\\
\midrule\endhead
\bottomrule\endlastfoot
\multicolumn{5}{@{}p{0.99\textwidth}@{}}{\emph{Section~\ref{sec:setting}. Inputs.}}\\
Section~\ref{subsec:inputs-C3}, ``A common strip'' & \pageref{con:strip} & New & bump; Theorem~\ref{thm:C3-scalar} & $L$-independent decay rate\\
\midrule
\multicolumn{5}{@{}p{0.99\textwidth}@{}}{\emph{Section~\ref{sec:rg}. The step of R on the quarter-turn class, on rectangular and sheared periods and for one inclined first step; new are the proper frame and the fine forcing.}}\\
Lemma~\ref{lem:proper-frame} & \pageref{lem:proper-frame} & New & elementary & proper quaternion covariance replaces the tangent inversion of C3\\
Lemma~\ref{lem:chiral-slots} & \pageref{lem:chiral-slots} & Adapted & order count in the proof of \Rcite{Lemma~5.4} & no reflection or improper symmetry is used\\
Lemma~\ref{lem:c4-affine} & \pageref{lem:c4-affine} & Adapted & commutant argument in the proof of \Rcite{Lemma~5.4}, after \Rcite{eq.~(5.32)}; \Rcite{eq.~(B.3)}; \Ccite{\S3} & quarter turns and $SO(3)$ invariance replace the spatial reflections; $SO(3)$ color group in place of the $O(2)$ of C3\\
Theorem~\ref{thm:C4-step}, Appendix~\ref{app:C4} & \pageref{thm:C4-step} & Adapted & \Rcite{Thm.~5.1, Lemmas~5.4, 5.5, B.1}; the quarter-turn device of \Ccite{eqs.~(3.17)--(3.18), \S5.1} for $O(3)$ & every use of dihedral symmetry in the step of R is replaced by the quarter turns\\
Lemmas~\ref{lem:folding}, \ref{lem:short-lifts} & \pageref{lem:folding} & Adapted & standard; \Rcite{\S5}, \Ccite{\S4} & written proofs\\
Proposition~\ref{prop:rectangles}, Appendix~\ref{app:periods} & \pageref{prop:rectangles} & Adapted & \Rcite{Thms.~5.1, 7.2, \S8}; \Ecite{\S7} for dyadic rectangles & rectangles with a factor $25$; sheared periods\\
Definition~\ref{init:def:cover}, Lemma~\ref{init:lem:cover}, Appendix~\ref{appE:sec:initial} & \pageref{init:def:cover} & Adapted & \Rcite{\S7.1} & exact footprints, covariant record encodings, the initialization discrepancy bound\\
Propositions~\ref{prop:inclined-step}, \ref{prop:inclined-canonical}, Appendix~\ref{app:inclined} & \pageref{prop:inclined-step} & Adapted & \Rcite{Thm.~5.1}, \Ccite{Lemma~4.1, Props.~4.3--4.4}; the $O(3)$ step is \Ccite{Thm.~5.1} & the inclined step for $O(4)$, along the construction of R; mirror covariance\\
Lemma~\ref{lem:fine-forcing}, Appendix~\ref{app:forcing} & \pageref{lem:fine-forcing} & Adapted & \Ccite{Thm.~5.1, eq.~(5.2)} for $O(3)$; derived here from the construction and displays of \Rcite{\S5} & the forcing $\abs{\lambda_j}/H_j$ for $O(4)$; the initialization bound\\
\midrule
\multicolumn{5}{@{}p{0.99\textwidth}@{}}{\emph{Appendix~\ref{app:tools}. One copy of the tools shared by the step appendices.}}\\
Lemmas~\ref{lem:cell-coercivity}, \ref{thm:window}, Corollaries~\ref{cor:window-difference}, \ref{cor:window-factorization} & \pageref{lem:cell-coercivity} & Re-proved & \Rcite{\S5} (windows), \Ccite{\S5} (inclined cells) & self-contained proof, uniform in the period and the frozen set\\
Lemma~\ref{tool:lem:exterior} & \pageref{tool:lem:exterior} & Re-proved & block Poincar\'e after \Rcite{eq.~(5.17)} & exterior matrices for both block geometries\\
Section~\ref{tool:sec:classes}, Lemmas~\ref{tool:lem:trees}, \ref{tool:lem:transport} & \pageref{tool:sec:classes} & Re-proved & \Rcite{\S\S5.3--5.4, \S D.1, eqs.~(5.28)--(5.29)} & the eight classes listed once; the tree bound and the transport formula derived\\
\midrule
\multicolumn{5}{@{}p{0.99\textwidth}@{}}{\emph{Section~\ref{sec:sources} and Appendix~\ref{app:sources}. The source step of C3 for four components; new are the envelopes of the new factors, the fine source forcing, mirror covariance and the layer conversion.}}\\
Definition~\ref{def:source-class}, Lemma~\ref{lem:coefficient-algebra} & \pageref{def:source-class} & Adapted & \Ccite{Prop.~9.1, eq.~(14.2)} & four components, proper $SO(4)$ covariance, complete labels, mirror covariance\\
Proposition~\ref{prop:source-envelopes} & \pageref{prop:source-envelopes} & New & hypotheses of \Rcite{Lemmas~5.3, D.1, Cor.~D.2} & verification for the four new classes of prepared factors\\
Lemma~\ref{lem:vector-transfer} & \pageref{lem:vector-transfer} & Adapted & degree-one step of \Ccite{Prop.~9.1} & proof from the prediction map of R, also for $l=5L$\\
Lemmas~\ref{src:lem:trees}, \ref{src:lem:reassembly}, \ref{src:lem:offmask} & \pageref{src:lem:trees} & Adapted & \Ccite{Prop.~9.1}; \Rcite{eqs.~(5.29), (5.30), (5.40)} & absolute coefficient algebra for all source degrees\\
Lemma~\ref{src:lem:fine-source} & \pageref{src:lem:fine-source} & New & construction and displays of \Rcite{\S5} & the factor $\abs{\lambda_j}/H_j$ in every source channel\\
Lemma~\ref{lem:source-normalization}, Theorem~\ref{thm:source-step}, Lemma~\ref{src:lem:degree-zero}, Appendix~\ref{app:sources} & \pageref{lem:source-normalization} & Adapted & \Ccite{Prop.~9.1, \S14} & the $O(4)$ source step, including the inclined first step\\
Proposition~\ref{src:prop:mirror} & \pageref{src:prop:mirror} & New & --- & mirror covariance of the source prescription\\
Lemma~\ref{lem:layer-conversion} & \pageref{lem:layer-conversion} & New & at the terminal layer: \Rcite{Thm.~7.2}, \Ccite{Cor.~9.2} & an intermediate layer, uniformly in the volume\\
\midrule
\multicolumn{5}{@{}p{0.99\textwidth}@{}}{\emph{Section~\ref{sec:comparison} and Appendix~\ref{app:sphere}. The localized comparison of C3 for $S^3$ and complex activities.}}\\
Lemmas~\ref{lem:forest}--\ref{lem:animals}, Theorem~\ref{thm:abstract-LC} & \pageref{lem:forest} & Adapted & \Ccite{Prop.~7.1}, \Rcite{Lemmas~8.6--8.8} & abstract form; complex activities\\
Lemma~\ref{lem:clipped}, Proposition~\ref{prop:S3-edits} & \pageref{lem:clipped} & Adapted & \Ccite{Lemma~7.4}, \Rcite{Lemma~8.4} & replacement regions on $S^3$\\
Lemmas~\ref{lem:S3-geometry}--\ref{lem:slow-extension} (Appendix~\ref{app:sphere}) & \pageref{lem:S3-geometry} & Adapted & \Ccite{Lemma~7.4}, \Rcite{Lemma~8.4} & $S^3$ caps, filling and extensions\\
Lemmas~\ref{lem:cheap-remainder}, \ref{lem:row-moments}, Theorem~\ref{thm:native-LC} & \pageref{lem:cheap-remainder} & Adapted & \Ccite{Lemmas~7.2--7.3, Prop.~7.1} & the row moments are proved here; R has no stated version\\
Lemma~\ref{lem:one-base-endpoint} & \pageref{lem:one-base-endpoint} & Adapted & \Ccite{\S7.6, Prop.~13.3}, \Rcite{Lemma~8.9} & general pair of densities; bound for the normalized laws\\
\midrule
\multicolumn{5}{@{}p{0.99\textwidth}@{}}{\emph{Section~\ref{sec:trajectories}. The trajectory analysis of C3 with the kicks of R; new is the uniqueness of retuning.}}\\
Lemma~\ref{lem:admission} & \pageref{lem:admission} & Adapted & \Ccite{Prop.~12.3}, \Rcite{Prop.~7.1} & $O(4)$ kicks\\
Lemma~\ref{lem:near-identity}, Corollary~\ref{cor:retuning} & \pageref{lem:near-identity} & New & existence as in \Ccite{Lemma~12.4} & uniqueness of retuning\\
Proposition~\ref{prop:offset-matching}, Corollary~\ref{cor:source-matching} & \pageref{prop:offset-matching} & Adapted & \Ccite{Prop.~12.5, Cor.~9.2} & the contraction $C/L$ suffices\\
Proposition~\ref{prop:source-products} & \pageref{prop:source-products} & Adapted & \Ccite{Prop.~9.3} & uses Lemma~\ref{lem:fine-forcing}\\
\midrule
\multicolumn{5}{@{}p{0.99\textwidth}@{}}{\emph{Section~\ref{sec:volume}. The volume comparison of C3, with the reference box of R; new is the rectangular form of preliminary mixing.}}\\
Lemma~\ref{lem:rect-preliminary} & \pageref{lem:rect-preliminary} & New & deduced from \Rcite{Thm.~3.1} & rectangular tori and cut interpolations\\
Lemmas~\ref{lem:trace}, \ref{lem:insertion} & \pageref{lem:trace} & Adapted & \Ccite{Lemma~8.2, Prop.~8.3}, \Rcite{Lemma~2.1, Prop.~2.2} & $S^3$ spins and rectangles\\
Theorem~\ref{thm:volume}, Lemma~\ref{lem:tilted-periods} & \pageref{thm:volume} & Adapted & \Ccite{Lemma~13.4, Prop.~13.5, Lemma~13.6}, \Rcite{\S9} & reference box from the sharp scale of Theorem~\ref{thm:R-prelim}\\
\midrule
\multicolumn{5}{@{}p{0.99\textwidth}@{}}{\emph{Sections~\ref{sec:hierarchy}--\ref{sec:canonical}. The hierarchy, reconstruction and canonical limit of C3; new is Theorem~\ref{thm:B}.}}\\
Section~\ref{sec:hierarchy}, except the next row & \pageref{sec:hierarchy} & Adapted & \Ccite{\S10, Prop.~14.1, Lemmas~14.2--14.3, Prop.~14.4} & four components; zero-free radius\\
Lemma~\ref{lem:bounded-multiplier}, Proposition~\ref{prop:tilted-comparison} & \pageref{lem:bounded-multiplier} & Adapted & \Ccite{Props.~9.3, 10.2} & invariance under $O_+^2$ only; the density of its powers is used in Corollary~\ref{cor:symmetries}\\
Section~\ref{sec:os} & \pageref{sec:os} & Adapted & \Ccite{\S11}; Lemma~\ref{lem:gap-transfer} follows \Rcite{Prop.~11.1} & the gap from the lattice full gap; the $S^3$ cumulant\\
Section~\ref{sec:canonical}, except the next row & \pageref{sec:canonical} & Adapted & \Ccite{\S\S13.1, 14.4, 14.5, 15} & $S^3$ one-site moments; preliminary mixing of R; the volume theorem as the source of decorrelation\\
Proposition~\ref{prop:length} (Theorem~\ref{thm:B}) & \pageref{prop:length} & New & --- & the length asymptotics\\
\midrule
\multicolumn{5}{@{}p{0.99\textwidth}@{}}{\emph{Section~\ref{sec:spectral}. Finite-graph inequalities of E and P3; new are the permanent, charge--energy and cosine covariance bounds and the continuum even threshold.}}\\
Lemma~\ref{lem:association}, Proposition~\ref{prop:sector-covariance} & \pageref{lem:association} & Adapted & \Ecite{Lemma~2.1, Prop.~2.2}, \Pcite{\S4}, \Rcite{\S3.11}; classical for $N\le4$~\cite{KPV76,Dunlop76,MonroePearce79} & explicit constant\\
Theorems~\ref{thm:gaussian-recursion}, \ref{thm:wick} & \pageref{thm:gaussian-recursion} & New & inequalities of the type in~\cite{Bricmont77} & Ward-identity proof\\
Theorems~\ref{thm:permanent}, \ref{thm:charge-energy} & \pageref{thm:permanent} & New & --- & ---\\
Lemma~\ref{con:cosine} & \pageref{con:cosine} & New & Proposition~\ref{prop:sector-covariance}, Theorem~\ref{thm:wick} & cosines; remaining slots paired\\
Theorem~\ref{thm:even-threshold} & \pageref{thm:even-threshold} & New & lattice versions \Ecite{Prop.~2.3}, \Pcite{Prop.~4.3}; model~\cite{Spencer74} & fixed-time proof via Lemma~\ref{con:cosine}\\
\end{longtable}
}

\subsection{Order of constants}\label{app:constants}

The constants of the proof are chosen in the following order; each choice
depends only on the earlier ones. This is the only complete list. Where a
later section or appendix states an order of choices, it refers to this
list and adds only constants that are local to one proof. After each
condition we name the place where it is used.
\begin{enumerate}[label=(\arabic*)]
\item \emph{Fixed data.}
  \begin{itemize}
  \item The derivative orders $k=8$ and $k-1=7$, and the support exponent
  $A=64$.
  \item The bump of the blocks (Section~\ref{subsec:R-framework}), the
  bases of invariant tensors, the scalar moment orders, the constants $c_0$,
  $d_0<c_0/16$ and $R_*$ of~\eqref{eq:kinetic}, and the absolute constants
  of Proposition~\ref{prop:S3-edits}.
  \item The kernel constants: those of Theorem~\ref{thm:C3-scalar} ($L_0$,
  $A_0$, $c$, $C$, $C_s$), the strip and moment constants of
  \Rcite{Lemmas~4.1--4.2, A.1--A.2}, the constants $c_{\rm ker},C_{\rm ker}$
  of \Rcite{eq.~(B.5)}, and the constants $D_{\rm cell}$, $C_{\rm mean}$ and
  $W$ of Appendix~\ref{app:inclined}.
  \item The path weight $\sigma\le c_{\rm ker}/2$ with $32(7/5)\sigma<b_C$,
  the rate of the paragraph ``A common strip'' after
  Theorem~\ref{thm:C3-scalar}; $b_C$ depends only on the bump, on $c,C$,
  $\epsilon_*$ and the uniform bounds of the free precisions.
  \item The reserved support exponents ($E_*$ of \Rcite{\S5.7} and
  Appendices~\ref{app:C4}, \ref{app:forcing}, \ref{app:sources}; $A'$ and
  $A_1$ of Appendices~\ref{app:periods} and~\ref{app:inclined}; $B$ of
  Appendix~\ref{app:sources}), the dilation constant $D_*$ of
  Definition~\ref{def:records}, the constants $C_{\rm geom}$ and $C_0$ of
  Definition~\ref{init:def:cover}, the leading constant $C_{\rm lead}$ of
  the closed error bound (Appendix~\ref{app:C4}), and the constants $C_B$
  and $C_*$ of the source transfers (Appendix~\ref{app:sources}). None of
  them depends on $L$.
  \end{itemize}
\item \emph{The blocking factor; $C_{\rm adm}$.} $L=2^{r_L}$ with
  $L\ge\max(A_0,L_0,4)$; in particular $r_0=A_0/L^2\le L^{-1}<1$. It must
  satisfy:
  \begin{itemize}
  \item the conditions of \Rcite{\S5.7} and Theorem~\ref{thm:C4-step},
  among them $E_*D_*/L<A/4$ and $C_{\rm lead}e^{2E_*D_*}/L<1/16$, and the
  free and core requirements of Appendix~\ref{app:C4};
  \item the inclined conditions~\eqref{appD:eq:pre-L} and $A'D_*/l<A/4$
  (Appendix~\ref{app:inclined});
  \item the source conditions $C_*/l<\frac14$, $BD_*/L<A/4$, $C_B/l<1$,
  the smallness of the predicted edge bound, and the vector and
  higher-degree gains (Appendix~\ref{app:sources}).
  \end{itemize}
  Then $l=5L$ for the inclined step, with its window, coercivity and chart
  constants and the constant $\eps_{\rm tr}$ (Appendix~\ref{app:inclined}).
  Then the constant $C_{\rm adm}$ of the admitted periods
  (Section~\ref{subsec:R-framework}), for the two requirements of
  Section~\ref{appC:sec:admission}, which include the source letters of
  Appendix~\ref{app:sources}.
\item \emph{Caps, weights and rates.} The canonical caps
  $B_1,\dots,B_7$, chosen successively as in the proof of
  Theorem~\ref{thm:C4-step} (Appendix~\ref{app:C4}, Step~8) and enlarged so
  that they contain the inclined first vectors $\mathbf P^\pm_1$ of
  Proposition~\ref{prop:inclined-step}(ii); then the triangular
  weights~\eqref{appC4:eq:weights}, the error and gas weights of
  \Rcite{Thm.~5.1}, and the source comparison weights in $v^{\rm src}$.
  These fix the rates $\varrho_{\rm can}$, $\varrho_{\rm sh}$ and
  $\varrho_{\rm src}$; then fix a kick rate
  $\hat\varrho\in(\max(\varrho_{\rm can},r_0),1)$
  (Proposition~\ref{prop:inclined-canonical}). Then the window radii of
  Appendix~\ref{app:sources}, and a degree $d_{\rm prim}$ exceeding the
  finitely many primitive polynomial degrees in $M_j$, $p_j$, the loads and
  the scores; $d_{\rm prim}$ is the exponent called $D$ in \Rcite{\S5.7}.
\item \emph{The exponents $P_0$ and $P_T$.} $P_0$ is large, subject to:
  \begin{itemize}
  \item $P_0\ge2d_{\rm prim}+2$ (Appendices~\ref{app:C4}--\ref{app:sources});
  with it, the scale conditions \Rcite{eq.~(5.43)} hold for large $H$;
  \item $P_0>29/2$ (Corollary~\ref{cor:edit-budget},
  Theorem~\ref{thm:native-LC});
  \item the conditions $M_j^{d_{\rm prim}}/p_j\to0$, $p_j^2\gg M_j^2$,
  $p_j^2/M_j^{d_{\rm prim}}\gg p_j^{3/10}+\log H_j$ and
  $p_j^{3/10}\gg\log H_j$ of Appendix~\ref{app:sources}, which follow from
  the first two.
  \end{itemize}
  R imposes only lower bounds on $P_0$ (hypothesis~\ref{hyp:P0}), so these
  conditions are compatible with it. Then $P_T\in(10,P_0-9/2)$
  (Theorem~\ref{thm:native-LC}).
\item \emph{The exponents $D$ and $\eta$.} The logarithmic exponent $D$
  is chosen after $P_0$, so that $D\ge C$, where $C\ge1$ is the exponent
  of~\eqref{eq:R-shape} (Lemma~\ref{lem:fine-forcing}), and so that every
  polynomial in $M_j$ and $p_j$ that multiplies a forcing term is at most
  $C_L(\log H_j)^D$; a monomial $M_j^ap_j^{a'}$ needs $D\ge2a+P_0a'$
  (Appendices~\ref{app:forcing} and~\ref{app:sources}). No lower bound on
  $P_0$ depends on $D$. Then the loss exponent $\eta\in(0,1/20)$ of
  Lemma~\ref{lem:fine-forcing}.
\item \emph{The offset bound and the terminal coupling.} One offset bound
  $\bar s>\max\{2\gamma+\abs d,\ \mathcal T_{\rm abs}+1\}$, where
  $d=\mathcal T_\pm-\mathcal T_r$ and $\mathcal T_{\rm abs}$ are the
  transient sums~\eqref{traj:eq-transients}; the first condition is
  used in Section~\ref{sec:canonical}, the second in
  Section~\ref{sec:spectral}. The offset
  intervals are $I=(-\bar s,\bar s)$ and
  $I_+=[-\bar s-\abs d,\bar s+\abs d]$. Then the terminal coupling
  \[
   H\ge H_*\bigl(L,P_0,\bar s_{\rm ret}\bigr),\qquad
   \bar s_{\rm ret}:=\bar s+\abs d+2\mathcal T_{\rm abs}+3,
  \]
  where $H_*$ is nondecreasing in the offset bound and includes the
  thresholds of all cited results, among them: the scale conditions
  \Rcite{eq.~(5.43)} with the enlarged constants
  (Appendices~\ref{app:C4} and~\ref{app:inclined});
  \eqref{appD:eq:margin}, \eqref{appD:eq:core}, \eqref{appD:eq:first-error},
  the principal charts and windows of Appendix~\ref{app:inclined}, and the
  plateau condition $4K_Lt<\pi/2$ of its paragraph ``Affine rows''; the
  truncation condition $r_*\le M$ and~\eqref{init:eq:half-reserve}
  (Appendix~\ref{appE:sec:initial}); the reserve and absorption
  inequalities of Appendix~\ref{app:forcing};
  \eqref{appF:eq:core-budget}, \eqref{appF:eq:four-reserves},
  \eqref{appF:eq:ratios} and the tree allowances of
  Appendix~\ref{app:sources}; and $H\ge10\bar y$
  (Lemma~\ref{lem:admission}). The results of
  Section~\ref{sec:trajectories} then hold for every offset bound up to
  $\bar s_{\rm ret}$: for $\bar s$ (Sections~\ref{sec:canonical}
  and~\ref{sec:spectral}), for $I_+$ (Section~\ref{sec:hierarchy}), and for
  the retuning of offsets in $I_+$ with bound $\bar s_{\rm ret}$
  (Corollary~\ref{cor:retuning}), which Theorem~\ref{thm:volume} uses.
\item \emph{The reference box.} The tile side $B_T$, the power of two with
  $(\log H)^{P_T}\le B_T<2(\log H)^{P_T}$; the minimal period $W_*$, a
  power of two satisfying~\eqref{appC:eq:minimum-period}; and the constants
  $C_H,d_H$ of Proposition~\ref{prop:rectangles}(ii). Then the rate $\eps$
  with $0<2\eps<d_H$, an integer $a_0$ with $2^{a_0}\ge\max(2W_*,8)$, the
  reference depth $K_0$, and the reference box $\Mref=m_{K_0}$, a power of
  two with $\Mref\ge\max(2W_*,8)$ (Theorem~\ref{thm:volume}).
\item \emph{Depths and periods.} Depths $N\ge K_0$, and the listed periods
  of Proposition~\ref{prop:rectangles}.
\end{enumerate}
Section~\ref{sec:spectral} chooses no further constants.
A constant written $C_L$ depends only on the choices (1)--(5); it does not
depend on $\bar s$, $H$, the depth, the layer, the period or the coupling.
Constants $C_{L,\bar s}$ may also depend on $\bar s$, and $C_H$,
$C_{L,H,\bar s}$ also on $H$.

\subsection{Inventory of the inputs}\label{app:inventory}

Table~\ref{tab:inventory} lists every item of R and C3 that the paper
cites. The first column gives its number in R or C3; the type is one of
those of Section~\ref{subsec:hypotheses}; the third column states the
content that is used, with its restriction of scope; the last column lists
the results of this paper whose statements or proofs cite the item, an
appendix standing for the lemmas it contains. For the results restated in
Section~\ref{sec:setting}, the last column also lists the uses of the
restatement. The claims \ref{hyp:construction}--\ref{hyp:minor} about R's
proofs are stated, with their points of use, in
Section~\ref{subsec:hypotheses}.

{\footnotesize

\setlength{\LTcapwidth}{\textwidth}
\setlength{\tabcolsep}{3pt}
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{0.165\textwidth}>{\raggedright\arraybackslash}p{0.06\textwidth}>{\raggedright\arraybackslash}p{0.37\textwidth}>{\raggedright\arraybackslash}p{0.36\textwidth}@{}}
\caption{Items of R and C3 used in this paper.}\label{tab:inventory}\\
\toprule
Item & Type & Content used & Used in\\
\endfirsthead
\toprule
Item & Type & Content used & Used in\\
\endhead
\bottomrule\endlastfoot
\midrule
\multicolumn{4}{@{}l}{\emph{R \S\S1--4}}\\
Thm.~1.1, Cor.~1.2 & S & the full-gap bounds, the lower bound for every $\beta>0$, uniqueness of the periodic local limit; restated in Theorem~\ref{thm:R-gap} & \S\S\ref{subsec:problem}, \ref{sec:hierarchy}, \ref{os:subsec:reconstruction}; Theorem~\ref{thm:R-gap}; Lemma~\ref{os:lem:offset-gap}; Remark~\ref{can:gap-length}\\
(1.2) & Def & the full gap $m_{\rm lat}(\beta)$, \eqref{eq:full-gap} & \S\ref{os:subsec:lattice}\\
(1.9), \S1.2.4 & A & the depth calibration and the choice of the reference box, recomputed here & \S\ref{sec:volume}; Remark~\ref{can:sqrt-beta}\\
\S2.1, Lemma~2.1, Prop.~2.2, (2.7) & A & transfer operator, squaring lemma, box doubling and rectangle identity; the rectangular versions are proved here & \S\S\ref{vol:transfer}, \ref{sec:volume}\\
Thm.~3.1, (3.2)--(3.3) & S & preliminary mixing on unpinned rectangular tori and free subgraphs, for all weakenings; uniqueness of the local limit; the defect bound; Theorem~\ref{thm:R-prelim} & \S\S\ref{subsec:new}, \ref{subsec:model}, \ref{sec:volume}, \ref{vol:rectangles}, \ref{hier:subsec:inputs}; Theorems~\ref{thm:R-prelim}, \ref{thm:volume}; Lemmas~\ref{lem:rect-preliminary}, \ref{lem:moment-positivity}, \ref{lem:link-RP}, \ref{lem:finite-beta}\\
\S\S3.11, 3.11.1, 3.12.1, 3.12.3 & A & association, the two-circle decomposition and the cut arguments, recalled or proved again here & \S\S\ref{vol:rectangles}, \ref{spec:finite-graph}\\
\S3.12.2 & T & reflection positivity of the plane state and the positive transfer contraction $T_\beta$ (Section~\ref{subsec:model}) & \S\S\ref{subsec:model}, \ref{sec:hierarchy}, \ref{os:subsec:lattice}\\
\S4, (4.1) & Def & ordinary blocking (bump within $L/5$, positive within $L/10$, $a=1$) and the free precision recursion & \S\ref{subsec:R-framework}; Apps.~\ref{app:C4}, \ref{app:periods}, \ref{app:inclined}\\
Lemma~4.1, (4.2)--(4.4) & S & ordinary histories: $c\widehat\Delta\le K_h\le C\widehat\Delta$, lift $K_h=d^*B_hd$, $KP=Q^*K'$, $I-QP=K'$ (with $a=1$), row bounds of $P$, localized $C_h$, history differences $\times L^{-h}$ & Definition~\ref{def:C4-class}; Theorem~\ref{thm:C4-step}; Proposition~\ref{prop:rectangles}; \S\ref{sec:sources}; Lemma~\ref{lem:layer-conversion}; Corollary~\ref{cor:source-matching}; Apps.~\ref{app:C4}, \ref{app:periods}, \ref{app:forcing}, \ref{app:sources}\\
(4.5) & P & in the proof of Lemma~4.1: explicit form of $K_h$ & App.~\ref{app:C4}\\
(4.6) & T & the Schur energy identity & Definition~\ref{def:C4-class}; Apps.~\ref{app:C4}, \ref{app:periods}\\
Lemma~4.2, (4.7)--(4.10) & S & ordinary histories: common $c_0$, $\ell_h$, $\mathcal M_h,\mathcal N_h$ with the isometry, ambient, harmonic and null identities, row bounds $C/L,C/L^2,C/L^3$, $\ell_0=\sqrt{1-c_0}I$ & \S\S\ref{subsec:R-framework}, \ref{sec:sources}; Definition~\ref{def:C4-class}; Theorem~\ref{thm:C4-step}; Proposition~\ref{prop:rectangles}; Lemmas~\ref{init:lem:cover}, \ref{lem:layer-conversion}; Apps.~\ref{app:C4}, \ref{app:periods}, \ref{app:inclined}, \ref{app:forcing}, \ref{app:sources}\\
(4.11) & P & in the proof of Lemma~4.2: intertwiner identities $T^*d=d'Q$, $TB'd'=BdP$ & Definition~\ref{def:C4-class}; Apps.~\ref{app:C4}, \ref{app:periods}\\
\midrule
\multicolumn{4}{@{}l}{\emph{R \S5}}\\
\S\S5, 5.1 & Def & the retained class of densities, its scales, norms and periods, and the conventions of the step (dihedral averaging, anchors, compensation; Section~\ref{subsec:R-framework}) & \S\S\ref{subsec:R-framework}, \ref{subsec:fine-forcing}, \ref{subsec:C4}, \ref{cmp:sec-ordinary}, \ref{sec:trajectories}; Theorem~\ref{thm:R-step}; Definition~\ref{def:C4-class}; Apps.~\ref{app:C4}, \ref{app:periods}, \ref{app:forcing}\\
(5.1) & Def & the scales $\gamma,H_j,M_j,p_j,t_j,T_j$, layers, free history and admitted band & Definition~\ref{def:C4-class}\\
(5.2) & Def & the observation kernel; a probability kernel since $z(ba)$ does not depend on $\widehat m_Y$; $a=1$ & \S\ref{subsec:R-framework}; Definition~\ref{def:C4-class}; Corollary~\ref{cor:source-matching}; Proposition~\ref{prop:rect-endpoints}; Apps.~\ref{app:periods}, \ref{app:inclined}, \ref{app:forcing}\\
(5.3) & Def & the kinetic expression $\mathcal E_{h,t}$, with $S_t$ and the kinetic mask $m_e$ & \S\ref{subsec:R-framework}; Definition~\ref{def:C4-class}; Lemma~\ref{lem:layer-conversion}\\
(5.4) & T & load projection $4s/L\le s'\le D_*(1+s/L)$, with $D_*$ fixed before $L$ and unused load retained & Definitions~\ref{def:records}, \ref{def:C4-class}; Apps.~\ref{app:C4}, \ref{app:periods}, \ref{app:sources}\\
(5.5)--(5.6) & Def & the coefficient norm $\norm{\cdot}_\sigma$ and the seven slots with caps $B_1,\dots,B_7$ & \S\ref{subsec:R-framework}; Definition~\ref{def:C4-class}; Lemma~\ref{lem:layer-conversion}; Apps.~\ref{app:C4}, \ref{app:forcing}\\
(5.7)--(5.8) & Def & directions $\abs{v_x}\le t_j(1+\dist(x,o))^8$ and the regular-error norm with cap $\delta_j=H_j^{-2.05}$, $A=64$ & Definitions~\ref{def:C4-class}, \ref{def:source-class}; Lemma~\ref{lem:layer-conversion}; Apps.~\ref{app:C4}, \ref{app:forcing}, \ref{app:sources}\\
(5.9)--(5.10) & Def & the mandatory covering sum with cap $w_j$, and the class~\eqref{eq:density} with one bulk scalar on all periods & \S\ref{subsec:R-framework}; Definition~\ref{def:C4-class}; Lemma~\ref{lem:layer-conversion}; App.~\ref{app:C4}\\
Thm.~5.1, (5.11)--(5.13) & S & the exact step for the dihedral class along ordinary histories, with the coupling recursion and the comparison estimates; Theorem~\ref{thm:R-step} & \S\S\ref{subsec:R-framework}, \ref{subsec:C4}, \ref{subsec:inclined}, \ref{subsec:fine-forcing}, \ref{sec:rg}, \ref{sec:sources}, \ref{src:subsec:ideas}, \ref{cmp:sec-ordinary}, \ref{traj:subsec:setting}, \ref{vol:endpoints}; Theorems~\ref{thm:R-step}, \ref{thm:R-matching}, \ref{thm:C4-step}, \ref{thm:source-step}; Propositions~\ref{prop:rectangles}, \ref{prop:inclined-step}, \ref{prop:offset-matching}, \ref{prop:rect-endpoints}; Corollary~\ref{cor:inclined-interface}; Lemmas~\ref{lem:fine-forcing}, \ref{lem:layer-conversion}, \ref{src:lem:degree-zero}, \ref{lem:near-identity}, \ref{lem:admission}, Remark~\ref{can:sqrt-beta}; Apps.~\ref{app:C4}, \ref{app:periods}, \ref{app:inclined}, \ref{app:forcing}, \ref{app:sources}\\
\S5.2 & P & energy ledger, profiles, seeds, components, principal coordinates, protectors and windows (Section~\ref{subsec:glossary}) & Theorem~\ref{thm:C4-step}; Proposition~\ref{prop:inclined-step}; \S\ref{src:subsec:step}; Apps.~\ref{app:C4}, \ref{app:inclined}, \ref{app:forcing}, \ref{app:sources}\\
(5.14) & P & stack sizes $\abs\zeta+\abs w\le Ct$, $\abs\nu\le Ct/L$ & Apps.~\ref{app:C4}, \ref{app:periods}, \ref{app:inclined}\\
(5.15)--(5.16) & P & the energy ledger as a sum of rows, and the bounds on its rows $\mathcal Z_E,\mathcal U_E$ & Apps.~\ref{app:C4}, \ref{app:periods}, \ref{app:inclined}\\
Lemma~5.2, (5.17) & S & core reserve $\ge ct^2s_c$ on the retained sector of a component, also on the no-flag extension and the protector supports & Proposition~\ref{prop:inclined-step}; Theorem~\ref{thm:C4-step}; Apps.~\ref{app:tools}, \ref{app:C4}, \ref{app:periods}, \ref{app:inclined}, \ref{app:forcing}, \ref{app:sources}\\
(5.18) & P & bounds on window inverses $\Pi_u$ and errors $E_u$, $\norm{E_u}\le C_Le^{-c_LM}/(1+u)$; history differences keep $\eps_h$ & Proposition~\ref{prop:inclined-step}; Apps.~\ref{app:tools}, \ref{app:C4}, \ref{app:periods}, \ref{app:inclined}, \ref{app:forcing}, \ref{app:sources}\\
(5.19) & P & $C_s=\frac12(\Pi_0+\Pi_0^*)$, $\mu=-\Pi_0^*D^*F$, and the exact Gaussian substitution $\xi=\mu+gZ$ & Proposition~\ref{prop:inclined-step}; Apps.~\ref{app:tools}, \ref{app:C4}, \ref{app:inclined}, \ref{app:forcing}\\
(5.20)--(5.21) & P & the ratio and determinant chains, and their summed envelope $C_L\operatorname{poly}(M,r)e^{CBr}(C_Le^{-c_LM})^r$ & Proposition~\ref{prop:inclined-step}; Apps.~\ref{app:tools}, \ref{app:C4}, \ref{app:inclined}, \ref{app:forcing}, \ref{app:sources}\\
(5.22) & P & the prediction bounds for $r_s$, $\mu$ and $d(e^\mu T)$ away from the seeds; first tangent of $e^\mu T$ is $P_hV$ & Proposition~\ref{prop:inclined-step}; \S\ref{sec:sources}; Apps.~\ref{app:tools}, \ref{app:C4}, \ref{app:inclined}, \ref{app:forcing}, \ref{app:sources}\\
\S5.3 & P & cores and the eight classes of prepared factors with their envelopes (Section~\ref{tool:sec:classes}) & Theorem~\ref{thm:C4-step}; Proposition~\ref{prop:inclined-step}; \S\ref{src:subsec:step}; Apps.~\ref{app:tools}, \ref{app:C4}, \ref{app:periods}, \ref{app:inclined}, \ref{app:forcing}, \ref{app:sources}\\
(5.23) & P & core bound $\abs{B_c}\le e^{-c'_Lp^2s_c}$ & Proposition~\ref{prop:inclined-step}; Apps.~\ref{app:tools}, \ref{app:C4}, \ref{app:forcing}, \ref{app:sources}\\
(5.24)--(5.25) & P & envelopes of remote old canonical terms and errors, and of the Gaussian-ratio exponents & Apps.~\ref{app:tools}, \ref{app:C4}, \ref{app:forcing}, \ref{app:sources}\\
Lemma~5.3, (5.26) & S & joint prepared-product bounds for selections in a fixed primary pattern, with one marked discrepancy & Proposition~\ref{prop:inclined-step}; Theorem~\ref{thm:C4-step}; Apps.~\ref{app:tools}, \ref{app:C4}, \ref{app:periods}, \ref{app:inclined}, \ref{app:forcing}, \ref{app:sources}\\
(5.27) & P & in the proof of Lemma~5.3: joint failure bound $e^{-c_Lp^2n_d/M^{d_{\rm prim}}}$ for $n_d$ failure tests, without independence & Proposition~\ref{prop:inclined-step}; Apps.~\ref{app:tools}, \ref{app:inclined}, \ref{app:forcing}, \ref{app:sources}\\
(5.28) & P & in the proof of Lemma~5.3: the transport identity with its score, fixing all hard physical spins & Proposition~\ref{prop:inclined-step}; Apps.~\ref{app:tools}, \ref{app:C4}, \ref{app:inclined}, \ref{app:forcing}, \ref{app:sources}\\
\S5.4 & P & connected sums and the regrouping into the new covering sum & Theorem~\ref{thm:C4-step}; Proposition~\ref{prop:inclined-step}; Apps.~\ref{app:tools}, \ref{app:C4}, \ref{app:inclined}, \ref{app:forcing}, \ref{app:sources}\\
(5.29) & P & the tree condition and the bound $e^s$ for rooted trees (Lemma~\ref{tool:lem:trees}) & Proposition~\ref{prop:inclined-step}; Theorem~\ref{thm:C4-step}; Apps.~\ref{app:tools}, \ref{app:periods}, \ref{app:inclined}, \ref{app:forcing}, \ref{app:sources}\\
(5.30) & P & the exact preliminary output $e^{v|\Lambda'|-b\mathcal E'}e^J\Xi'_{\rm pre}$ & Proposition~\ref{prop:inclined-step}; Theorem~\ref{thm:C4-step}; Apps.~\ref{app:C4}, \ref{app:periods}, \ref{app:inclined}, \ref{app:forcing}, \ref{app:sources}\\
\S5.5, (5.31)--(5.32) & Def & the vertices and the canonical map on full bulk kernels & \S\ref{subsec:R-framework}; Theorem~\ref{thm:C4-step}; Proposition~\ref{prop:inclined-step}; Apps.~\ref{app:C4}, \ref{app:inclined}, \ref{app:forcing}, \ref{app:sources}\\
Lemma~5.4 & S & the slots exhaust the canonical terms to order four; triangular map, same-slot response $\le C/L$; kicks converge & \S\S\ref{subsec:R-framework}, \ref{subsec:quaternion}, \ref{subsec:C4}, \ref{subsec:inclined}; Lemma~\ref{lem:chiral-slots}; Theorem~\ref{thm:C4-step}; Apps.~\ref{app:C4}, \ref{app:forcing}\\
(5.33) & P & in the proof of Lemma~5.4: affine prediction difference $\le C\abs{x-o}/L$; cancellation of compensated quadratic pieces (replaced in Appendix~\ref{app:C4}) & App.~\ref{app:C4}\\
\S5.6, (5.34) & Def & the isolated transfer $\mathcal Tf_X$ of an old error & Theorem~\ref{thm:C4-step}; Proposition~\ref{prop:inclined-step}; Apps.~\ref{app:C4}, \ref{app:inclined}, \ref{app:forcing}, \ref{app:sources}\\
Lemma~5.5, (5.35) & S & contraction $\norm{\mathcal Tf}_{k,j-1,B}\le(C/L+o(1))\norm f_{k,j,A}$, also for differences & Theorem~\ref{thm:C4-step}; \S\ref{subsec:C4}; Apps.~\ref{app:C4}, \ref{app:periods}, \ref{app:inclined}, \ref{app:forcing}, \ref{app:sources}\\
(5.36)--(5.37) & P & in the proof of Lemma~5.5: the guarded Taylor removal of the fluctuation, and the relative-angle bounds $\norm A\le C/L$, $\norm{A-\mathfrak b}\le C/L^2$ & \S\S\ref{sec:sources}, \ref{src:subsec:ideas}; Apps.~\ref{app:C4}, \ref{app:forcing}, \ref{app:sources}\\
(5.38) & P & nonprincipal terms cost $C_Lg^{4.6}$, and $C_Lg^{4.5}\tau$ for discrepancies & Proposition~\ref{prop:inclined-step}; Theorem~\ref{thm:C4-step}; Apps.~\ref{app:C4}, \ref{app:inclined}, \ref{app:forcing}\\
\S5.7 & P, T & normalization, closure and the period argument; the undisplayed coupling bound (claim~\ref{hyp:coupling}) & \S\ref{subsec:R-framework}; Theorem~\ref{thm:C4-step}; Proposition~\ref{prop:inclined-step}; Apps.~\ref{app:C4}, \ref{app:periods}, \ref{app:inclined}, \ref{app:forcing}, \ref{app:sources}\\
(5.39) & P & raw-error bounds $R\le\varrho_1\delta_j+C_Lg^{4.6}$ and their difference form with $C_L\operatorname{poly}(M,p)\delta_j(\eps_h+\abs{\lambda}/H_j)$ & Theorem~\ref{thm:C4-step}; Proposition~\ref{prop:rectangles}; \S\S\ref{subsec:inclined}, \ref{sec:trajectories}, \ref{traj:subsec:matching}; Corollary~\ref{cor:inclined-interface}; Apps.~\ref{app:periods}, \ref{app:forcing}, \ref{app:sources}\\
(5.40)--(5.42) & P & normalization identity, kinetic reset $\Delta=\sum_ib_i$, and the closed bounds $\abs\Delta\le C_LH_j^{-1.05}$ & Proposition~\ref{prop:inclined-step}; Theorem~\ref{thm:C4-step}; Apps.~\ref{app:C4}, \ref{app:periods}, \ref{app:inclined}, \ref{app:forcing}, \ref{app:sources}\\
(5.43) & P & R's order of choices and its scale conditions (claim~\ref{hyp:P0}) & Theorems~\ref{thm:C4-step}, \ref{thm:source-step}; Proposition~\ref{prop:inclined-step}; \S\ref{cmp:sec-ordinary}; Apps.~\ref{app:C4}, \ref{app:forcing}, \ref{app:sources}\\
\midrule
\multicolumn{4}{@{}l}{\emph{R \S\S6--11}}\\
Thm.~6.1, (6.1)--(6.2) & S & the kicks tend to $-\gamma$ and $-\gamma/(2\pi)$ exponentially; Theorem~\ref{thm:R-calibration} & Theorem~\ref{thm:R-calibration}; \S\S\ref{subsec:inclined}, \ref{sec:trajectories}; Proposition~\ref{prop:inclined-canonical}; Remark~\ref{can:sqrt-beta}\\
\S\S7, 7.1 & P, T & the initial gas, the continuity of the terminal coupling and the shooting proofs (claims~\ref{hyp:initialization}, \ref{hyp:continuity}) & Theorem~\ref{thm:R-step}; Definition~\ref{def:admitted}; Proposition~\ref{prop:R-shooting}; \S\ref{subsec:initial}; App.~\ref{app:periods}\\
Prop.~7.1 & S & admission and shooting with $N\log L=\pi\beta-\frac12\log\beta+O(1)$; Proposition~\ref{prop:R-shooting} & Propositions~\ref{prop:R-shooting}, \ref{prop:rectangles}; Theorem~\ref{thm:R-gap}; \S\S\ref{sec:trajectories}, \ref{traj:subsec:admission}; App.~\ref{app:periods}\\
Thm.~7.2 & S & matched endpoint densities, uniformly in $N,K,h_0,m$; Theorem~\ref{thm:R-matching} & Theorem~\ref{thm:R-matching}; Propositions~\ref{prop:R-endpoints}, \ref{prop:rectangles}, \ref{prop:rect-endpoints}; \S\S\ref{subsec:periods}, \ref{src:subsec:conversion}, \ref{vol:endpoints}; App.~\ref{app:periods}\\
(7.6) & P & in the proof of Theorem~7.2: the two-end bound $u_j+\abs{\lambda_j}\le C_{L,H}(1+K)^C\varrho_m^{K-j}$ & Theorem~\ref{thm:R-matching}; Proposition~\ref{prop:rectangles}; App.~\ref{app:periods}\\
\S\S8, 8.1, Def.~8.1, (8.3)--(8.9), (8.14) & Def & mandatory covering sums, the data (EP1)--(EP4) (called (C1)--(C4) in R) and the flagged bonds & Propositions~\ref{prop:R-endpoints}, \ref{prop:rectangles}, \ref{prop:rect-endpoints}, \ref{prop:collected-inputs}; \S\S\ref{cmp:sec-setting}, \ref{sec:comparison}, \ref{cmp:sec-ordinary}, \ref{vol:endpoints}, \ref{hier:subsec:inputs}; Apps.~\ref{app:periods}, \ref{app:sphere}\\
Lemma~8.3, (8.15) & S & joint rarity $\mu\{J\subset\widehat D\}\le e^{-cHt^2\abs J}$ under (EP1), (EP3), (EP4); Proposition~\ref{prop:R-endpoints} & Propositions~\ref{prop:R-endpoints}, \ref{prop:rectangles}, \ref{prop:collected-inputs}; \S\S\ref{sec:comparison}, \ref{cmp:sec-ordinary}, \ref{hier:subsec:inputs}; App.~\ref{app:periods}\\
Thm.~8.2, Lemmas~8.4--8.9, (8.16)--(8.17) & A & relative comparison, filling, editing, identities and normalization; adapted and proved here & Propositions~\ref{prop:R-endpoints}, \ref{prop:rectangles}; \S\S\ref{sec:comparison}, \ref{cmp:sec-geometry}, \ref{cmp:sec-identities}, \ref{cmp:sec-forest}, \ref{cmp:sec-two}, \ref{cmp:sec-ordinary}; Apps.~\ref{app:periods}, \ref{app:sphere}\\
\S8.8, (8.40) & T & the verification of (EP1)--(EP4) for R's endpoint densities (claim~\ref{hyp:endpoint-data}) & Proposition~\ref{prop:R-endpoints}; \S\S\ref{sec:comparison}, \ref{cmp:sec-ordinary}; Definition~\ref{cmp:def-ordinary}; Lemma~\ref{lem:cheap-remainder}; App.~\ref{app:periods}\\
\S9, (9.1), Prop.~9.1 & A, T & the reference-box mechanism, adapted in Theorem~\ref{thm:volume}; the uniformity of R's estimates in its parameters (claim~\ref{hyp:uniformity}) & Proposition~\ref{prop:rect-endpoints}; \S\ref{sec:volume}; Theorem~\ref{thm:volume}\\
Thm.~9.2, Prop.~10.2 & S & the depth bounds $\log2/(M_{\rm gap}L^N)\le m_{\rm lat}(\beta_N(h_0))\le\log8/L^N$, stated in Theorem~\ref{thm:R-gap} & only the remark after Proposition~\ref{prop:reconstruction}\\
\S10, Lemma~10.1, (10.1) & S, T & terminal alignment $\E\abs{V_X-V_{X+e}}^2\le\theta_H\to0$; its proof uses only joint rarity (claim~\ref{hyp:alignment}) & \S\ref{hier:subsec:inputs}; Proposition~\ref{prop:collected-inputs}\\
(10.5), Prop.~11.1 & A & the slab bound and the gap transfer, proved again here & \S\S\ref{sec:hierarchy}, \ref{os:subsec:lattice}, \ref{sec:os}\\
\midrule
\multicolumn{4}{@{}l}{\emph{R Appendices A--D}}\\
App.~A, Lemmas~A.1--A.2 & S & uniform analytic block estimates (strips, shells, alias division) for ordinary histories & Definition~\ref{def:C4-class}; Theorem~\ref{thm:C4-step}; Apps.~\ref{app:C4}, \ref{app:periods}, \ref{app:inclined}\\
App.~B, (B.1), (B.4)--(B.7) & Def & the path weight, the compensated packet norm, the kernel hypothesis, the affine identities and the substitution & Definition~\ref{def:C4-class}; \S\ref{subsec:C4}; Theorem~\ref{thm:C4-step}; App.~\ref{app:C4}\\
Lemma~B.1, (B.2)--(B.3), (B.8)--(B.15) & A & the fixed-norm contraction; proved again in the quarter-turn convention (Lemma~\ref{appC4:lem:fixed-norm}) & Theorem~\ref{thm:C4-step}; \S\ref{subsec:C4}; Apps.~\ref{app:C4}, \ref{app:periods}, \ref{app:inclined}\\
App.~C, \S\S C.1, C.2, C.4, (C.1) & Def, P & ownership, profiles, protectors, the core factor and the read sets (claim~\ref{hyp:conventions}) & Apps.~\ref{app:C4}, \ref{app:periods}, \ref{app:inclined}, \ref{app:forcing}, \ref{app:sources}\\
Lemma~C.1 & S & on retained blocks $q_x=\exp(\xi_x)V_Y$ with $\abs{\xi_x}\le2K_Lt$ (principal logarithm) & Apps.~\ref{app:C4}, \ref{app:sources}\\
Lemma~C.2 & S & finite range of the window covariance; factors with disjoint complete supports factorize exactly & Apps.~\ref{app:C4}, \ref{app:periods}, \ref{app:inclined}, \ref{app:sources}\\
Lemma~D.1, (D.1)--(D.2) & S & the joint Gaussian product estimate; Lemma~\ref{lem:R-joint} & Lemmas~\ref{lem:R-joint}, \ref{lem:R-reserve}; Theorem~\ref{thm:C4-step}; Apps.~\ref{app:tools}, \ref{app:C4}, \ref{app:periods}, \ref{app:inclined}, \ref{app:forcing}, \ref{app:sources}\\
Cor.~D.2 & S & fixed-order derivatives and the four reserves; Lemma~\ref{lem:R-reserve} & Lemma~\ref{lem:R-reserve}; Theorem~\ref{thm:C4-step}; Apps.~\ref{app:tools}, \ref{app:C4}, \ref{app:periods}, \ref{app:inclined}, \ref{app:forcing}, \ref{app:sources}\\
\S D.1 & P & in the proof of Lemma~5.3: the verification for the eight classes (claim~\ref{hyp:conventions}) & Section~\ref{tool:sec:classes}; Lemmas~\ref{appC4:lem:cores}, \ref{appD:lem:joint}; Proposition~\ref{prop:source-envelopes}; Apps.~\ref{app:periods}, \ref{app:forcing}\\
\midrule
\multicolumn{4}{@{}l}{\emph{C3: inputs}}\\
\S\S3.1, 4.1 & Def & the bump of support radius $0.14$, positive on radius $0.1$, sampled in rotated coordinates for inclined cells & App.~\ref{app:inclined}\\
\S4, (4.2) & Def & output precision, prediction and covariance of an observation, $(K')^{-1}=I+QK^{-1}Q^*$, $P=K^{-1}Q^*K'$, $C=(K+Q^*Q)^{-1}$ & Apps.~\ref{app:periods}, \ref{app:inclined}\\
Lemma~4.1 & S & geometry of the inclined cells (partition, $l^2$ sites, connectivity, no boundary sites, quarter turns, mirror, paths of length $O(l)$); Theorem~\ref{thm:C3-scalar}(i) & Theorem~\ref{thm:C3-scalar}; Proposition~\ref{src:prop:mirror}; \S\ref{vol:tilted}; Apps.~\ref{app:C4}, \ref{app:periods}, \ref{app:inclined}, \ref{app:sources}\\
Prop.~4.3, (4.3) & S & free bounds for every history and the history contraction $C(A_0/L^2)^r$ with its provisos; Theorem~\ref{thm:C3-scalar}(ii) & Theorems~\ref{thm:C3-scalar}, \ref{thm:C4-step}; Definition~\ref{def:C4-class}; Propositions~\ref{prop:inclined-step}, \ref{src:prop:mirror}; Corollaries~\ref{cor:inclined-interface}, \ref{cor:source-matching}; \S\ref{sec:sources}; Apps.~\ref{app:C4}, \ref{app:periods}, \ref{app:inclined}, \ref{app:forcing}, \ref{app:sources}\\
Prop.~4.4, (4.7)--(4.8) & S, P & positive completion for both geometries, $C_4$ covariance of an inclined history and mirror transport; Theorem~\ref{thm:C3-scalar}(iii). From its proof: $\ell_h=(\widetilde B_h-c_0I)^{1/2}$ with $c_0$ below a uniform bound, and the family-covariant averaging & \S\S\ref{subsec:R-framework}, \ref{subsec:inclined}, \ref{sec:sources}, \ref{src:subsec:step}; Theorems~\ref{thm:C3-scalar}, \ref{thm:C4-step}; Definition~\ref{def:C4-class}; Propositions~\ref{prop:rectangles}, \ref{prop:inclined-step}, \ref{src:prop:mirror}; Corollary~\ref{cor:inclined-interface}; Lemma~\ref{lem:layer-conversion}; Apps.~\ref{app:tools}, \ref{app:C4}, \ref{app:periods}, \ref{app:inclined}, \ref{app:forcing}, \ref{app:sources}\\
(12.1), (13.5), (14.2) & Def & simultaneous bulk and period discrepancies; the aspect lists & \S\S\ref{sec:sources}, \ref{src:subsec:class}, \ref{traj:subsec:setting}, \ref{vol:endpoints}; Definition~\ref{def:source-class}; App.~\ref{app:periods}\\
\midrule
\multicolumn{4}{@{}l}{\emph{C3: attributions (arguments proved here)}}\\
Thm.~1.1, Cor.~1.3 & A & canonical limit and its physics, adapted in Section~\ref{sec:canonical} & Theorems~\ref{thm:A}, \ref{thm:all-beta}; Corollary~\ref{cor:prescriptions}\\
\S\S3, 5, (3.17)--(3.18), Thm.~5.1, (5.2) & A & the quarter-turn device and the inclined step for $O(3)$ & \S\S\ref{subsec:new}, \ref{subsec:C4}, \ref{subsec:inclined}, \ref{sec:trajectories}; Apps.~\ref{app:C4}, \ref{app:inclined}\\
Cor.~4.2 & A & quadratic mean error, proved for $S^3$ in Lemma~\ref{appD:lem:mean} & Theorem~\ref{thm:C3-scalar}; Apps.~\ref{app:C4}, \ref{app:inclined}\\
\S7: Prop.~7.1, Lemmas~7.2--7.4, \S7.6, (7.9)--(7.10), (7.12)--(7.13), (7.15) & A & localized comparison & \S\S\ref{subsec:new}, \ref{sec:comparison}, \ref{cmp:sec-forest}, \ref{cmp:sec-identities}, \ref{cmp:sec-abstract}, \ref{cmp:sec-ordinary}, \ref{cmp:sec-gain}, \ref{cmp:sec-geometry}, \ref{cmp:sec-two}; App.~\ref{app:sphere}\\
\S8: Lemma~8.2, Prop.~8.3, \S8.5, (8.7), (8.10) & A & trace and rectangle doubling & \S\S\ref{subsec:new}, \ref{sec:volume}, \ref{vol:transfer}, \ref{vol:tilted}\\
\S9: Prop.~9.1, Cor.~9.2, Prop.~9.3 & A & the source step and normalization products & \S\S\ref{subsec:new}, \ref{sec:sources}, \ref{src:subsec:class}, \ref{src:subsec:step}, \ref{src:subsec:conversion}, \ref{sec:trajectories}, \ref{traj:subsec:matching}, \ref{traj:subsec:products}; Corollary~\ref{cor:source-matching}; App.~\ref{app:sources}\\
\S10: Props.~10.1--10.3, Lemma~10.4, (10.5)--(10.7) & A & moment majorants and the continuum limit & \S\S\ref{subsec:new}, \ref{sec:hierarchy}, \ref{traj:subsec:regulators}, \ref{hier:subsec:inputs}, \ref{hier:subsec:elementary}, \ref{os:subsec:clustering}; Corollary~\ref{cor:source-matching}; Theorem~\ref{thm:hierarchy}\\
\S11: Lemma~11.1, Props.~11.2--11.5 & A & reflection positivity, clustering, reconstruction, gap, non-Gaussianity & \S\S\ref{subsec:new}, \ref{sec:hierarchy}, \ref{sec:os}, \ref{os:subsec:clustering}; Propositions~\ref{prop:reconstruction}, \ref{prop:non-gaussian}\\
\S12: Props.~12.1, 12.3, 12.5, Lemmas~12.2, 12.4, (12.12) & A & trajectories with bounded offsets & \S\S\ref{subsec:new}, \ref{sec:trajectories}, \ref{traj:subsec:setting}, \ref{traj:subsec:matching}, \ref{traj:subsec:admission}, \ref{traj:subsec:retuning}\\
\S13: Lemmas~13.1, 13.4, 13.6, Props.~13.3, 13.5 & A & finite coupling and the volume comparison & \S\S\ref{subsec:new}, \ref{cmp:sec-two}, \ref{sec:volume}, \ref{vol:endpoints}, \ref{vol:transfer}, \ref{vol:tilted}, \ref{hier:subsec:elementary}, \ref{sec:canonical}; Theorem~\ref{thm:volume}; Lemma~\ref{lem:finite-beta}; App.~\ref{app:periods}\\
\S14: Props.~14.1, 14.4, 14.6, Lemmas~14.2, 14.3, 14.5, 14.7 & A & fields at fixed offsets and canonical normalization & \S\S\ref{subsec:new}, \ref{sec:sources}, \ref{sec:hierarchy}, \ref{hier:subsec:inputs}, \ref{sec:canonical}; Theorems~\ref{thm:hierarchy}, \ref{thm:relative-tails}; Corollaries~\ref{hier:two-cell}, \ref{cor:prescriptions}; Lemmas~\ref{lem:unbounded-mixing}, \ref{lem:canonical-rescaling}; Proposition~\ref{prop:offset-canonical}\\
\S15: Prop.~15.1, Lemma~15.2 & A & the two scale relations & \S\S\ref{subsec:new}, \ref{sec:canonical}; Proposition~\ref{prop:two-scales}; Lemma~\ref{lem:dense-periods}\\
\end{longtable}
}
\section{Common tools}\label{app:tools}

This appendix collects the tools that
Appendices~\ref{app:C4}--\ref{app:sources} share, so that each of them is
written out once. Section~\ref{tool:sec:windows} proves cell coercivity
and the positivity of the Gaussian windows of a step, uniformly in the
period, in the set of frozen sites and in the cell geometry.
Section~\ref{tool:sec:classes} lists the eight classes of prepared factors
of \Rcite{\S5.3} with their envelopes. Section~\ref{tool:sec:trees} gives
the tree bound for connected sums, and Section~\ref{tool:sec:transport} the
transport identity with its scores. The terms of \cite{OpenAI_R} used here
are defined in Section~\ref{subsec:glossary}.

{\small
\begin{center}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.38\textwidth}>{\raggedright\arraybackslash}p{0.27\textwidth}>{\raggedright\arraybackslash}p{0.27\textwidth}@{}}
\toprule
Tool & Form in \cite{OpenAI_R} & Used in\\
\midrule
Lemmas~\ref{lem:cell-coercivity}, \ref{thm:window}, \ref{tool:lem:exterior}; Corollaries~\ref{cor:window-difference}, \ref{cor:window-factorization} & block Poincar\'e and \Rcite{eq.~(5.18)}, on square periods & Lemmas~\ref{appC4:lem:cores}, \ref{appD:lem:windows}; Section~\ref{appC:sec:fourier}; Appendices~\ref{app:forcing}, \ref{app:sources}\\
The eight classes (Section~\ref{tool:sec:classes}) & \Rcite{\S5.3, eqs.~(5.22)--(5.27)} & Lemmas~\ref{appC4:lem:cores}, \ref{appD:lem:joint}; Appendices~\ref{app:forcing}, \ref{app:sources}\\
Lemma~\ref{tool:lem:trees} & \Rcite{\S5.4}, after \Rcite{eq.~(5.29)} & Section~\ref{appC4:sec:proof}, Lemma~\ref{appD:lem:connected}; Appendices~\ref{app:forcing}, \ref{app:sources}\\
Lemma~\ref{tool:lem:transport} & \Rcite{eq.~(5.28)} & Lemmas~\ref{appC4:lem:cores}, \ref{appD:lem:joint}; Appendix~\ref{app:sources}\\
\bottomrule
\end{tabular}
\end{center}
}

\subsection{Cell coercivity and positive windows}\label{subsec:windows}
\label{tool:sec:windows}

The Gaussian part of a step uses local windows of the free precision.
\cite{OpenAI_R} proves their bounds \Rcite{eq.~(5.18)} for square blocks
on its square periods. We need them uniformly in the period and in the set
of frozen sites, for inclined cells as well as square blocks.

\begin{lemma}[Cell coercivity]\label{lem:cell-coercivity}
Let finite cells $\cB_Y$ partition a connected torus. Suppose each cell has
at most $n_l$ sites and any two of its sites are joined inside it by a path
of at most $d_l$ edges. Let $Q$ be the average with nonnegative weights
summing to one in each cell. Then
\[
 \norm u_2^2\le2n_ld_l\norm{du}_2^2+2n_l\norm{Qu}_2^2 .
\]
Hence $K\ge c_0d^*d$ with $c_0>0$ implies $K+Q^*Q\ge c_lI$ with $c_l>0$
independent of the period. Every principal restriction, obtained by freezing
arbitrary sites, satisfies the same bound. For the inclined cells of side
$l=5L$ one may take $n_l=l^2$ and $d_l=Cl$, so $c_l^{-1}=O(l^3)$.
\end{lemma}

\begin{proof}
By Jensen's inequality and Cauchy--Schwarz along paths,
$\abs{u_x-(Qu)_Y}^2\le\sum_{y}w_Y(y)\abs{u_x-u_y}^2\le
d_l\sum_{e\subset\cB_Y}\abs{du_e}^2$ for $x\in\cB_Y$. Summing over the at
most $n_l$ sites of the cell and using
$\abs{u_x}^2\le2\abs{u_x-(Qu)_Y}^2+2\abs{(Qu)_Y}^2$ gives the cell bound;
distinct cells use disjoint edges. Then
$\ip u{(K+Q^*Q)u}\ge c_0\norm{du}^2+\norm{Qu}^2\ge c_l\norm u^2$. For a
principal restriction, extend $u$ by zero on the frozen sites. The
properties of the inclined cells are in Theorem~\ref{thm:C3-scalar}(i).
\end{proof}

The constant $O(l^3)$ is weaker than the block Poincar\'e bound $O(l^2)$
of \cite{OpenAI_R}; it is used only after $L$ is fixed. The scalar
constants used to choose $L$ come from Theorem~\ref{thm:C3-scalar}.

\begin{lemma}[Positive local windows]\label{thm:window}
Let $E$ be a subset of a torus with quotient distance $d$, and let $A$ be
a real symmetric matrix on $E$ with
\[
 c_lI\le A\le C_lI,\qquad
 \sup_x\sum_ye^{a_ld(x,y)}\abs{A_{xy}}\le M_l,
\]
and the same column bound. For $r_w>1$ put $\Omega_x=E\cap B_{r_w}(x)$ and
\[
 (\Pi_u)_{yx}=\one_{\{y\in\Omega_x\}}
 \bigl(A[\Omega_x,\Omega_x]+uI\bigr)^{-1}_{yx},\qquad
 E_u=(A+uI)\Pi_u-I,\qquad u\ge0 .
\]
There are $a'_l,c'_l,C'_l>0$, independent of the torus and of $E$, such
that in weighted row and column norms
\[
 \norm{(A+uI)^{-1}}_{a'_l}+\norm{\Pi_u}_{a'_l}\le\frac{C'_l}{1+u},\qquad
 \norm{E_u}_{a'_l}\le\frac{C'_le^{-c'_lr_w}}{1+u}.
\]
For $r_w$ large, the window covariance $C_s=\frac12(\Pi_0+\Pi_0^*)$
\Rcite{eq.~(5.19)} has upper and lower spectral bounds depending only on
$c_l,C_l$, as do all its principal submatrices. Its kernel vanishes when
$d(x,y)>r_w$. If $A=A_0[E,E]$ for a fixed $A_0$, the restriction of $C_s$
to a set $I$ depends only on $E\cap N_{r_w}(I)$ and on the corresponding
entries of $A_0$.
\end{lemma}

\begin{proof}
The proof has three steps.

\emph{Step 1: decay of inverses.} Principal submatrices of $A$ inherit its
spectral bounds and exponential moments. Fix $x$ and conjugate by
multiplication by $e^{\eta d(x,\cdot)}$. By the triangle inequality, the
conjugated matrix differs from $A$ in Schur norm by at most
$\eta\sup_y\sum_zd(y,z)e^{\eta d(y,z)}\abs{A_{yz}}$, which is at most
$c_l/2$ for $\eta$ small depending on $a_l,M_l,c_l$. A Neumann series then
bounds the conjugated inverse of $A+uI$ by $2/(c_l+u)$, so the inverse
entries decay like $C_l(1+u)^{-1}e^{-\eta d(y,z)}$, uniformly in the subset.
Quotient balls have at most $C(1+r)^2$ sites, because they are images of
lattice balls. Summing with a smaller exponent gives the bounds on
$(A+uI)^{-1}$ and $\Pi_u$.

\emph{Step 2: the residual.} For $y\in\Omega_x$ the column $E_u(\cdot,x)$
vanishes at $y$ by definition of the principal inverse. For
$y\notin\Omega_x$, $E_u(y,x)=\sum_{z\in\Omega_x}A_{yz}
(A[\Omega_x,\Omega_x]+uI)^{-1}_{zx}$ and $d(x,y)>r_w$; exponential
convolution gives $\abs{E_u(y,x)}\le C_l(1+u)^{-1}e^{-cd(x,y)}$, and
summing with a smaller weight gives the residual bound.

\emph{Step 3: positivity.} From $\Pi_0=A^{-1}(I+E_0)$ we get
$\norm{C_s-A^{-1}}\le c_l^{-1}\norm{E_0}$, which is at most
$(2C_l)^{-1}$ for $r_w$ large. Hence $(2C_l)^{-1}I\le C_s\le2c_l^{-1}I$,
and principal submatrices inherit these bounds. Each column of $\Pi_0$ is
supported in its window, which gives the finite range. For entries indexed
by $I$, both windows lie in $N_{r_w}(I)$, which gives the locality
statement.
\end{proof}

\begin{corollary}[History differences]\label{cor:window-difference}
If two matrices $A_1,A_2$ as in Lemma~\ref{thm:window} on the same set
$E$ satisfy $\norm{A_2-A_1}_{a_l}\le\delta_h$, then, after decreasing the
weight once more,
\[
 \norm{\Pi_{u,2}-\Pi_{u,1}}_{a'_l}\le\frac{C_l\delta_h}{(1+u)^2},\qquad
 \norm{E_{u,2}-E_{u,1}}_{a'_l}\le\frac{C_l\delta_he^{-c_lr_w}}{1+u},\qquad
 \norm{C_{s,2}-C_{s,1}}_{a'_l}\le C_l\delta_h .
\]
\end{corollary}

\begin{proof}
Interpolate linearly between $A_1$ and $A_2$; the bounds of
Lemma~\ref{thm:window} hold along the interpolation. Differentiate the
principal inverses using $\frac{\dd}{\dd\tau}\mathcal R=-\mathcal R\dot
A\mathcal R$, apply the weighted convolution bounds, and integrate in $\tau$.
The residual difference vanishes inside each window, and outside it the
same tail summation applies.
\end{proof}

\begin{corollary}[Factorization]\label{cor:window-factorization}
Let $Z\sim N(0,C_s\otimes I_3)$. Coordinate sets at distance more
than $r_w$ are independent under the law of $Z$. If a set of coordinates
contains all windows and status queries that a function reads, deleting
the other coordinates does not change that function's law.
\end{corollary}

\begin{proof}
The covariance has range $r_w$, and a Gaussian vector with block-diagonal
covariance has independent blocks. The locality statement of
Lemma~\ref{thm:window} gives the second assertion. Tensoring with $I_3$
changes nothing.
\end{proof}

The next lemma supplies the hypotheses of Lemma~\ref{thm:window} for the
exterior matrices of a step. It replaces the block Poincar\'e argument
that \cite{OpenAI_R} gives after \Rcite{eq.~(5.17)}.

\begin{lemma}[Exterior matrices]\label{tool:lem:exterior}
Consider a step on the bulk lattice or on a period lattice to which its
cells descend. Suppose that each cell has at most $n_l$ sites, that any two
sites of a cell are joined inside it by a path of at most $d_l$ edges, and
that $Q$ averages each cell with nonnegative weights summing to one. Let
$\mathsf A=(\sqrt{c_0}\,I,\ell)^T$, where $\ell$ has rows and columns with
uniform exponential moments, and put
\[
 \widehat A=d^*\mathsf A^*\mathsf Ad+Q^*Q,\qquad A=\widehat A[E,E]
\]
for a set $E$ of sites. Then
\begin{equation}
 c_lI\le A\le C_lI,\qquad c_l=\min\Bigl\{\frac{c_0}{2n_ld_l},\frac1{2n_l}\Bigr\},
 \label{tool:eq:exterior}
\end{equation}
and $A$ has exponential row and column bounds with weight $c/d_l$ in the
fine metric. The constants $C_l$, $c$ and these bounds depend only on $c_0$,
on the kernel bounds of $\ell$, on $n_l$ and on $d_l$; they do not depend on
$E$ or on the period. Consequently Lemma~\ref{thm:window} and
Corollaries~\ref{cor:window-difference} and~\ref{cor:window-factorization}
apply to $A$. For ordinary blocks one may take $n_l=L^2$ and $d_l=2L$, and
for the inclined cells $n_l=l^2$ and $d_l=D_{\rm cell}l$
(Lemma~\ref{appD:lem:mean}(i)).
\end{lemma}

\begin{proof}
Since $\mathsf A^*\mathsf A=c_0I+\ell^*\ell\ge c_0I$, one has
$\widehat A\ge c_0d^*d+Q^*Q$. By Lemma~\ref{lem:cell-coercivity},
$\norm u^2\le2n_ld_l\norm{du}^2+2n_l\norm{Qu}^2\le
c_l^{-1}(c_0\norm{du}^2+\norm{Qu}^2)$. For $u$ on $E$, extend $u$ by zero to
the other sites; then $\ip u{Au}=\ip u{\widehat Au}\ge c_l\norm u^2$. For the
upper bound, $\norm{Qu}\le\norm u$ by Jensen's inequality in each cell,
since the cells are disjoint and the weights are normalized, and the row
and column bounds of $d$ and $\ell$ bound $\norm{\mathsf Adu}$. The operator
$Q^*Q$ reads one cell, of diameter at most $d_l$, $d$ is nearest-neighbor and
$\ell$ is exponentially localized; this gives the exponential Schur bounds.
On a period lattice the folded kernels obey the same bounds
(Lemma~\ref{lem:folding}). The block values of $n_l$ and $d_l$ follow from
coordinate paths in an $L\times L$ block; the inclined ones are
Lemma~\ref{appD:lem:mean}(i).
\end{proof}

\subsection{The eight classes of prepared factors}\label{tool:sec:classes}

In a step of \cite{OpenAI_R}, after the Gaussian integration of the
exterior variables and before any product is expanded, the integrand is a
product of compulsory core factors $B_c$, one for each component, and of
local prepared factors. The core factors obey \Rcite{eq.~(5.23)}. The
prepared factors fall into the following eight classes \Rcite{\S5.3}. Each
class has an \emph{envelope}: a bound for the factor and for its fixed
normalized field derivatives, on all the derivative supports that occur.
Here $g=b^{-1/2}$ is the fluctuation parameter of the step, and
$d_{\rm prim}$ bounds the degrees of the primitive polynomials of
\cite{OpenAI_R} (the order of constants is in
Section~\ref{app:constants}).
\begin{enumerate}[label=\textup{(\arabic*)},ref=(\arabic*)]
\item\label{tool:class:rows} \emph{Nonlinear energy rows.} On an unassigned
energy row the nonlinear part $-b(\abs{\mathfrak R}^2-\abs{\mathfrak
R^{\rm aff}}^2)/2$, and the same preparation of $-b\,\mathcal U$, are taken
with smooth angular cutoffs supported in $\abs\xi\le C_Lt$ and with the
smooth branch of the mean. Envelope: $C_Lg\operatorname{poly}(M,p)$.
\item\label{tool:class:stationary} \emph{Stationary rows.} An unassigned
stationary square, farther than $8M$ from the seeds, has envelope
$C_Lg^2\operatorname{poly}(M,p)$, by the prediction bound
\Rcite{eq.~(5.22)}. The unassigned rows $\mathcal C$ vanish, and the rows
$\mathcal V,\mathcal Z$ of the null stack and of the truncation defect
(Lemma~\ref{appD:lem:ledger}) have the exceptional envelope
$C_Lg^{-d_{\rm prim}}e^{-c_LM}$.
\item\label{tool:class:old} \emph{Old canonical terms and regular errors.} A
term whose projected graph is farther than $14M$ from the seeds is
\emph{remote}; its hard mask is replaced by a smooth product of
graph-edge profiles, equal to one through $t/2$ and zero from $2t$. A
remote canonical term of degree $n$ with prefactor $b^r$ and coefficient
$a_X$ has envelope $C_L\abs{a_X}g^{n-2r}\operatorname{poly}(M,p,u)$
\Rcite{eq.~(5.24)}; a remote old error has envelope
$C_L\operatorname{poly}(M,p,s_X)[f_X]_{k,j}$. A nonremote term keeps its
mask and its protectors, has the same undifferentiated bounds, and meets a
compulsory core.
\item\label{tool:class:tails} \emph{Kinetic tails.} The input and output
truncation tails of the kinetic kernels keep both their paths and every
mask query. Envelope: $C_Lg^{-d_{\rm prim}}e^{-c_LM}$, with their
exponential path prices.
\item\label{tool:class:ratios} \emph{Ratio letters.} The determinant chains
and the linear and quadratic Gaussian-ratio chains of
\Rcite{eq.~(5.20)} are kept as chains. A ratio exponent $Q_\alpha$ has at
most two Gaussian endpoints and
$\abs{Q_\alpha(Z)}\le e_\alpha(1+\sum_{x\in I_\alpha}\abs{Z_x}^2)$
\Rcite{eq.~(5.25)}; the eighth roots of the $e_\alpha$ are summable with the
chain price \Rcite{eq.~(5.21)}.
\item\label{tool:class:haar} \emph{The Haar--Jacobian letter.} With a
smooth cutoff $\chi$ to $\abs\xi\le C_Lt$, the exterior Haar Jacobian ratio
is replaced by
\[
 1+\chi(\xi)\bigl(J_{\exp}(\xi)/J_{\exp}(0)-1\bigr).
\] Its second term has envelope
$C_Lg^2\operatorname{poly}(M,p)$, since the Jacobian differs from its
value at the identity quadratically.
\item\label{tool:class:failures} \emph{Failure letters.} The remaining edge
and noise defaults and the global exterior chart profile are opened as one
plus their signed failure letters. A failure, and every nonzero derivative
support of it, forces a large Gaussian coordinate on its stencil, and
simultaneous failures obey \Rcite{eq.~(5.27)}.
\item\label{tool:class:covering} \emph{Old covering weights.} An old
covering weight keeps its supremum envelope and its protectors. Every
inventory edge is a selected input primary, so the label meets a compulsory
core. Its measurable weight is not differentiated.
\end{enumerate}
From these envelopes \Rcite{Lemma~5.3} derives the joint product bound
\Rcite{eq.~(5.26)} by \Rcite{Lemma~D.1, Cor.~D.2}
(Lemmas~\ref{lem:R-joint} and~\ref{lem:R-reserve}). Appendices~\ref{app:C4}--\ref{app:sources}
verify the envelopes for their steps, and each lists only the classes whose
verification changes.

\subsection{The tree bound}\label{tool:sec:trees}

Connected sums of prepared factors are controlled by trees.
\cite{OpenAI_R} states the estimate in the text after
\Rcite{eq.~(5.29)}; we derive it from Lemma~\ref{lem:forest}.

\begin{lemma}[Trees for connected sums]\label{tool:lem:trees}
Let primitive factors $\alpha$ carry majorants $a_\alpha\ge0$, complete
supports $S_\alpha$ and loads $s_\alpha>0$, and suppose that, for an
exponent $A'\ge0$,
\begin{equation}
 \sup_x\sum_{\alpha:\,x\in S_\alpha}a_\alpha e^{(A'+2)s_\alpha}
 \le\eta_{\rm tree},\qquad \abs{S_\alpha}\le C_LM^2s_\alpha,\qquad
 C_LM^2\eta_{\rm tree}\le\tfrac14
 \label{tool:eq:tree-condition}
\end{equation}
\Rcite{eq.~(5.29)}. Call $\alpha$ and $\beta$ \emph{incompatible} if
$S_\alpha\cap S_\beta\ne\varnothing$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item For every $\alpha_0$, the total weight of the trees rooted at
$\alpha_0$, in which every child is incompatible with its parent, is at
most $e^{s_{\alpha_0}}$, also when every non-root vertex $\alpha$ is weighted
by $a_\alpha e^{A's_\alpha}$; trees are counted with ordered children and
the factor $(r_v!)^{-1}$ at a vertex with $r_v$ children, as in
Lemma~\ref{lem:forest}.
\item For every finite sequence $\alpha_0,\dots,\alpha_n$, let
$\mathcal G$ be its incompatibility graph on $\{0,\dots,n\}$. Then
\[
 \Bigl|\sum_{G}(-1)^{\abs{E(G)}}\Bigr|\le\tau(\mathcal G),
\]
where $G$ runs over the connected spanning subgraphs of $\mathcal G$ and
$\tau(\mathcal G)$ is the number of spanning trees of $\mathcal G$.
\item Consequently the connected (Ursell) coefficients $\varphi^T$ of the
hard-core gas with incompatibility relation as above satisfy, for every
$\alpha_0$,
\[
 \sum_{n\ge0}\frac1{n!}\sum_{\alpha_1,\dots,\alpha_n}
 \abs{\varphi^T(\alpha_0,\alpha_1,\dots,\alpha_n)}
 \prod_{i=1}^na_{\alpha_i}e^{A's_{\alpha_i}}\le e^{s_{\alpha_0}} .
\]
\end{enumerate}
\end{lemma}

\begin{proof}
(i) Apply Lemma~\ref{lem:forest} with the factors as types, the weights
$\varpi_\alpha=a_\alpha e^{A's_\alpha}$, the sizes $s_\alpha$, and the
children of $\alpha$ the factors incompatible with it. Every such child
meets $S_\alpha$ at some site, so by~\eqref{tool:eq:tree-condition}
\[
 \sum_{\beta:\,S_\beta\cap S_\alpha\ne\varnothing}\varpi_\beta e^{s_\beta}
 \le\sum_{x\in S_\alpha}\sum_{\beta:\,x\in S_\beta}a_\beta e^{(A'+1)s_\beta}
 \le\abs{S_\alpha}\eta_{\rm tree}\le C_LM^2\eta_{\rm tree}s_\alpha
 \le\tfrac14s_\alpha ,
\]
which is condition~\eqref{cmp:tree-condition}.

(ii) This is the classical partition scheme of Penrose~\cite{Penrose67}. Fix a total order of
the edges of $\mathcal G$, and assign to every connected spanning subgraph
$G$ its minimal spanning tree $T(G)$ for this order. A connected spanning
subgraph $G\supset T$ has $T(G)=T$ if and only if every edge of $G$ outside
$T$ is larger than all edges of the path in $T$ that joins its endpoints.
Hence the graphs with $T(G)=T$ are exactly the graphs $T\cup F$ with $F$ a
subset of a set $E_T$ of edges that depends only on $T$, and their
alternating sum is $(-1)^{\abs{E(T)}}\sum_{F\subset E_T}(-1)^{\abs F}$, which
is $0$ if $E_T\ne\varnothing$ and has absolute value one otherwise. Summing
over $T$ gives the bound.

(iii) For the hard-core gas, $\varphi^T(\alpha_0,\dots,\alpha_n)$ is the sum
in~(ii), so it is bounded by the number of spanning trees of $\mathcal G$.
Number repeated factors as distinct vertices. A spanning tree on
$\{0,\dots,n\}$ rooted at $0$, with the $n!$ labelings of its non-root
vertices divided out, is a rooted tree with ordered children counted with
the factors $(r_v!)^{-1}$. Hence the left side is at most the total weight
in~(i), which is at most $e^{s_{\alpha_0}}$.
\end{proof}

\subsection{Transport and scores}\label{tool:sec:transport}

Field derivatives of an integral whose integrand reads hard physical spins
are computed by a transport of the Gaussian variables that keeps those spins
fixed \Rcite{eq.~(5.28)}. We state the identity once, together with the
score of a change of covariance.

\begin{lemma}[Transport and scores]\label{tool:lem:transport}
Let $I$ be a finite set of sites, $C$ a positive definite matrix on $I$,
$\Sigma=C\otimes I_3$, and $Z\sim N(0,\Sigma)$ in $(\Img\Hq)^I$. Let
$\mu_x\in\Img\Hq$, $T_x\in S^3$, $x\in I$, and $g>0$ depend smoothly on a
real parameter $v$; the law of $Z$ does not depend on $v$. Put
\[
 q_x=\exp(\xi_x)T_x,\qquad \xi_x=\mu_x+gZ_x .
\]
Let $I_h\subset I$ be the \emph{hard} sites, and let
\[
 F=G(q,Z,v)\,\Psi(\xi),
\]
where $G$ is bounded, measurable in the hard spins $(q_x)_{x\in I_h}$, and
has bounded first derivatives in $(Z,v)$ and in the other spins, and where
$\Psi$ is a product of the smooth single-angle protectors of
Section~\ref{subsec:glossary}, with bounded first derivatives also
in every soft coordinate it reads, $0\le\Psi\le1$. It vanishes unless
$\abs{\xi_x}\le r_0$ for every $x\in I_h$, for some $r_0<\pi$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item On $\{\abs{\xi_x}<\pi\}$ the vector field
\begin{equation}
 W_x=-g^{-1}\bigl(d\exp_{\xi_x}\bigr)^{-1}\bigl((\partial_vq_x)T_x^{-1}\bigr),
 \qquad x\in I_h,
 \label{tool:eq:W}
\end{equation}
satisfies $\partial_vq_x+W_x\cdot\nabla_{Z_x}q_x=0$. Multiply it by a smooth
cutoff that equals one on $\{\abs{\xi_x}\le r_1\}$ and vanishes outside
$\{\abs{\xi_x}<r_2\}$, where $r_0<r_1<r_2<\pi$, and put $W_x=0$ for
$x\notin I_h$. Then $W$ is smooth and bounded with bounded first
derivatives locally uniformly in $v$, and each component $W_x$ for
$x\in I_h$ is compactly supported in its own coordinate $Z_x$
locally uniformly in $v$.
\item $v\mapsto\E F$ is differentiable, and
\begin{equation}
 \partial_v\E F=\E\Bigl[(\partial_v+W\cdot\nabla_Z)F
 +F\bigl\{\operatorname{div}W-Z^*\Sigma^{-1}W\bigr\}\Bigr],
 \label{tool:eq:transport}
\end{equation}
where $(\partial_v+W\cdot\nabla_Z)F$ is the derivative of $F$ in $(Z,v)$
along $(W,1)$ at fixed hard spins, computed by the chain rule in all other
arguments.
\item If $C=C(\tau)$ is a $C^1$ family of positive definite matrices and
$F$ does not depend on $\tau$, then
\begin{equation}
 \partial_\tau\E_{C(\tau)}F
 =\E_{C(\tau)}\Bigl[F\cdot\tfrac12\bigl\{Z^*\bigl[(C^{-1}\dot CC^{-1})
 \otimes I_3\bigr]Z-3\Tr\bigl(C^{-1}\dot C\bigr)\bigr\}\Bigr].
 \label{tool:eq:cov-score}
\end{equation}
\item \emph{Linear fields.} Suppose that $\mu_x$ and $T_x$ do not depend on
$v$, and put $W=\kappa(v)Z$ on all coordinates, with $\kappa=-g'/g$ and no
cutoff. Then $\partial_vq_x+W_x\cdot\nabla_{Z_x}q_x=0$ for every $x\in I$,
and~\eqref{tool:eq:transport} holds, with $\operatorname{div}W=3|I|\kappa$,
$Z^*\Sigma^{-1}W=\kappa Z^*\Sigma^{-1}Z$ and
$(\partial_v+W\cdot\nabla_Z)F=\partial_vG+\kappa Z\cdot\nabla_ZG$, the
derivatives of $G$ taken at fixed spins, for every $F=G(q,Z,v)$ with $G$
measurable in the spins and continuously differentiable in $(Z,v)$, such
that $G$ and its first derivatives in $(Z,v)$ are bounded by a polynomial in
$|Z|$, locally uniformly in $v$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) Since $q_xT_x^{-1}=\exp\xi_x$ and $\abs{q_x}=1$, the quaternion
$(\partial_vq_x)T_x^{-1}$ is tangent to $S^3$ at $\exp\xi_x$, and
$d\exp_{\xi}$ is invertible from $\Img\Hq$ onto that tangent space for
$\abs\xi<\pi$. Hence~\eqref{tool:eq:W} is well defined, and
$W_x\cdot\nabla_{Z_x}q_x=(d\exp_{\xi_x}(gW_x))T_x=-\partial_vq_x$. The cutoff
makes $W$ smooth and locally uniformly bounded in $v$, with
$W_x$ compactly supported in $Z_x$ for $x\in I_h$.

(ii) Fix $v_0$ and let $\Phi_\tau$ be the flow, in the time $\tau$, of the
nonautonomous field $W(\cdot,v_0+\tau)$. On a sufficiently small
compact parameter interval containing $v_0$, this flow exists for
all initial $Z$ by the uniform bounds on $W$ and its first derivatives. Along a flow line on
which $W_x$ is given by~\eqref{tool:eq:W}, the hard spins are constant:
$\frac{\dd}{\dd\tau}q_x(\Phi_\tau Z,v_0+\tau)=0$ by~(i). While a hard angle
stays in $\{\abs{\xi_x}\le r_2\}$, its coordinate $Z_x=(\xi_x-\mu_x)/g$ is
bounded, so the hard angles $\xi_x(\Phi_\tau Z,v_0+\tau)$ move at a bounded
speed there. Hence there is $\tau_0>0$ such that, for $\abs\tau\le\tau_0$ and every $Z$ with
$\Psi(\xi(\Phi_\tau Z,v_0+\tau))\ne0$, the flow line from $Z$ to $\Phi_\tau Z$
stays in $\{\abs{\xi_x}<r_1\}$; on it the hard spins keep their values
$q_h(Z,v_0)$. The change of variables $Z\mapsto\Phi_\tau Z$ therefore gives,
for $\abs\tau\le\tau_0$,
\[
 \E F(v_0+\tau)=\int G\bigl(q_h(Z,v_0),\cdot\,,\Phi_\tau Z,v_0+\tau\bigr)\,
 \Psi\,\gamma(\Phi_\tau Z)\,\det D\Phi_\tau(Z)\,\dd Z ,
\]
where $\gamma$ is the density of $Z$, and the other spins and $\Psi$ are
evaluated at $(\Phi_\tau Z,v_0+\tau)$; both sides vanish where $\Psi=0$. The
integrand is differentiable in $\tau$ with an integrable bound.
Indeed the flow has uniformly bounded displacement and Jacobian there.
The soft-angle derivatives cost at most $C(1+|Z|)$ since the angle
protectors have bounded derivatives, and the displaced Gaussian and
its differentiated density are bounded by $C(1+|Z|)e^{-c|Z|^2}$. At
$\tau=0$ its three factors give $(\partial_v+W\cdot\nabla_Z)F$,
$W\cdot\nabla\log\gamma=-Z^*\Sigma^{-1}W$ and $\operatorname{div}W$, which
is~\eqref{tool:eq:transport}.

(iii) The density of $N(0,C\otimes I_3)$ is proportional to
$\det(C)^{-3/2}\exp(-\frac12Z^*(C^{-1}\otimes I_3)Z)$, since
$\det(C\otimes I_3)=(\det C)^3$. Its logarithmic derivative in $\tau$ is the
factor in~\eqref{tool:eq:cov-score}, and differentiation under the integral
is justified by the Gaussian tails.

(iv) Since $\partial_v\xi_x=g'Z_x=-g\kappa Z_x$ and
$W_x\cdot\nabla_{Z_x}\xi_x=g\kappa Z_x$, the field fixes every $\xi_x$, hence
every spin. Fix $v_0$. The flow of $W(\cdot,v_0+\tau)$ is the dilation
$\Phi_\tau Z=\lambda(\tau)Z$ with $\lambda(\tau)=g(v_0)/g(v_0+\tau)$, and
$\xi(\Phi_\tau Z,v_0+\tau)=\xi(Z,v_0)$. The change of variables
$Z\mapsto\Phi_\tau Z$ gives
\[
 \E F(v_0+\tau)=\int G\bigl(q(Z,v_0),\lambda(\tau)Z,v_0+\tau\bigr)\,
 \gamma\bigl(\lambda(\tau)Z\bigr)\,\lambda(\tau)^{3|I|}\,\dd Z .
\]
For $|\tau|$ small, $\lambda(\tau)\in[\frac12,2]$, and the $\tau$-derivative of
the integrand is bounded by a polynomial in $|Z|$ times $e^{-c|Z|^2}$, so we
may differentiate under the integral. At $\tau=0$ the three factors give
$(\partial_v+W\cdot\nabla_Z)F$, $W\cdot\nabla\log\gamma=-\kappa Z^*\Sigma^{-1}Z$
and $3|I|\kappa=\operatorname{div}W$, which is~\eqref{tool:eq:transport}.
\end{proof}

Iterating~\eqref{tool:eq:transport} a fixed number of times produces
\emph{scores}: polynomials of fixed degree in $Z$, in $W$ and its
derivatives, and in $\Sigma^{-1}$. At fixed output statuses the window
inverses do not depend on the field, so the $L^4$ norms of the scores
follow from bounds on the jets of $\mu$ and $T$ and on $C^{-1}$. A change
of covariance adds the score~\eqref{tool:eq:cov-score}.
\section{The quarter-turn class}\label{app:C4}

This appendix proves Theorem~\ref{thm:C4-step}, together with
Lemma~\ref{lem:chiral-slots} and the facts stated
after~\eqref{eq:quadratic-packet}. We run the exact
construction of \Rcite{\S5} and check every stage whose hypotheses involve
spatial symmetry. In \Rcite{\S\S4--5 and Apps.~A--C} the dihedral group
enters in the following three ways; that it enters only in these ways is
part of hypothesis~\ref{hyp:Rprime}.
\begin{enumerate}[label=\textup{(\alph*)}]
\item the commutant argument that makes affine Hessians scalar;
\item the cancellation of the two-$G$ arrays of compensated quadratic
packets in the coefficient lemma \Rcite{Lemma~B.1};
\item orbit averaging of coefficient and error lists and of masks.
\end{enumerate}
Sections~\ref{appC4:sec:commutant}--\ref{appC4:sec:masks} replace each of
them by an argument that uses only quarter turns and symmetrized quadratic
arrays. The free kernels need no replacement
(Section~\ref{appC4:sec:free}). Sections~\ref{appC4:sec:cores}--\ref{appC4:sec:parity}
treat the remaining stages of the step, in which symmetry, evenness or
positivity occurs without a spatial reflection, and
Section~\ref{appC4:sec:proof} assembles the proof. The same replacement of
the dihedral group by quarter turns, with symmetrized quadratic arrays, is
made for the $O(3)$ model in \Ccite{eqs.~(3.17)--(3.18) and \S5.1}.

{\small
\begin{center}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.47\textwidth}>{\raggedright\arraybackslash}p{0.45\textwidth}@{}}
\toprule
Statement & Proved in\\
\midrule
The facts stated after~\eqref{eq:quadratic-packet} & Lemmas~\ref{appC4:lem:commutant}(i), \ref{appC4:lem:packets}(i)\\
Lemma~\ref{lem:chiral-slots} & Section~\ref{appC4:sec:slots}\\
Theorem~\ref{thm:C4-step}(i), (ii), (iv) & Section~\ref{appC4:sec:proof}, Steps~1--8\\
Theorem~\ref{thm:C4-step}(iii) & Section~\ref{appC4:sec:proof}, Step~4, with Lemmas~\ref{appC4:lem:fixed-norm}, \ref{appC4:lem:phases}, \ref{appC4:lem:inclined}\\
Theorem~\ref{thm:C4-step}(v) & Section~\ref{appC4:sec:proof}, Steps~8--9\\
Theorem~\ref{thm:C4-step}(vi) & Section~\ref{appC4:sec:proof}, Step~10\\
\bottomrule
\end{tabular}
\end{center}
}

The next table lists the passages of the proof of \Rcite{Thm.~5.1} that
change in the quarter-turn class. Every other display of~\cite{OpenAI_R}
that the proof uses is cited where it is used, and its hypotheses are
checked there.

{\small
\begin{center}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.33\textwidth}>{\raggedright\arraybackslash}p{0.36\textwidth}>{\raggedright\arraybackslash}p{0.23\textwidth}@{}}
\toprule
Passage of \cite{OpenAI_R} & Replacement & Here\\
\midrule
\Rcite{\S5.1}: dihedral averaging of the lists and errors after \Rcite{eqs.~(5.5)--(5.10)} & quarter-turn orbit packets with exact masks & Definition~\ref{def:C4-class}(i)--(ii), Lemma~\ref{appC4:lem:masks}\\
Proof of \Rcite{Lemma~5.4} after \Rcite{eq.~(5.32)}; the unit-affine test of \Rcite{\S5.1} and its uses in \Rcite{eqs.~(5.40)--(5.41)} & commutant of $SO(3)\times C_4$ & Lemma~\ref{appC4:lem:commutant}\\
\Rcite{eqs.~(B.2)--(B.4)} and the cancellation after \Rcite{eq.~(5.33)} & symmetrized quadratic packets & Lemma~\ref{appC4:lem:packets}\\
Symmetry hypothesis and last paragraph of the proof of \Rcite{Lemma~B.1}; the remark after it; the compensation in \Rcite{eq.~(5.32)} & fixed-norm lemma; phase summation; zero aggregate compensator & Lemmas~\ref{appC4:lem:fixed-norm}, \ref{appC4:lem:phases}, \ref{appC4:lem:inclined}\\
Mask operations after \Rcite{eq.~(5.30)}; final averaging after \Rcite{eq.~(5.43)} & exact masks on orbit unions & Lemma~\ref{appC4:lem:masks}\\
Kinetic reset \Rcite{eq.~(5.41)} & $C_4$-orbits of base paths & Lemma~\ref{appC4:lem:extraction}(iii)\\
Cancellations by symmetry or evenness in \Rcite{\S\S5.4--5.6} & proper stabilizer, Gaussian centering, orthogonality & Lemma~\ref{appC4:lem:parity}\\
Free kernels \Rcite{\S4, App.~A} & unchanged for ordinary histories; \Ccite{Props.~4.3--4.4} for inclined-first histories & Section~\ref{appC4:sec:free}\\
\bottomrule
\end{tabular}
\end{center}
}

\paragraph{Conventions.}
The rotation $J$, the group $C_4$, the spatial actions and the admitted
histories are those of Definition~\ref{def:C4-class}, and \emph{the class}
is the quarter-turn class defined there. A coordinate reflection maps an
inclined-first history of one sign to the history of the other sign
(Theorem~\ref{thm:C3-scalar}(i)); the class of each history is defined
separately. Spatial calculations are made on lifted bulk formulas, and the
periods and scales are those of \Rcite{\S5}. Within a step from layer $j$
to layer $j-1$ we write
\[
 t=t_j,\quad t'=t_{j-1},\quad p=p_j,\quad M=M_j,\quad M'=M_{j-1},\quad
 g=b^{-1/2},\quad T_j=H_j^{-0.49},
\]
as in~\eqref{eq:layer-scales} and Theorem~\ref{thm:C3-scalar}(i). For an
anchor $o$ the relative field $y_o$ and the reference square $S_o$ are
those of Section~\ref{subsec:R-framework}, and $M^{(4)}_{r,s}$,
$Q^{(4)}_{r,s}$ are those of~\eqref{eq:quadratic-packet}. The path weight
and the path parameter are
\[
 W_\sigma(u)=e^{\sigma u}(1+u)^2,\qquad
 u(r_1,\dots,r_n)=1+\sum_{i=1}^n\abs{r_i}_1
\]
\Rcite{eq.~(B.1)}. For a coarse anchor $O$, the \emph{phase set}
$\mathcal A_O$ is the set of fine anchors assigned to $O$: the $L^2$ sites
of its block, or the $l^2$ sites of its cell for the inclined observation.
The terms of \Rcite{\S\S5.2--5.6} for the objects of one step are defined
in Section~\ref{subsec:glossary}. Constants $C,c$ are fixed before $L$, and
constants $C_L,c_L$ may depend on $L$. We write $o_H(1)$ for a quantity that tends to
zero as $H\to\infty$ at fixed $L$, and $\operatorname{poly}(\cdot)$ for a
fixed polynomial.

\subsection{The affine-Hessian commutant}\label{appC4:sec:commutant}

Remove the anchor spin by right multiplication, so that $q_o=\mathbf 1$,
and identify $\R^3$ with $\Img\Hq$. The \emph{affine Hessian} of a
function $F$ of the spins is the symmetric bilinear form
\[
 \mathfrak H_F(A,B)=\partial_\theta\partial_\eta\,
 F\bigl(\exp\{(\theta A+\eta B)(x-o)\}\bigr)\big|_{\theta=\eta=0},
 \qquad A,B\in\R^{3\times2},
\]
where the argument of $F$ is the configuration
$x\mapsto\exp\{(\theta A+\eta B)(x-o)\}$. The \emph{unit-affine test} of
\Rcite{\S5.1} is the condition $\mathfrak H_F(A,A)=0$ for one matrix
$A=v\hat e^T$, with $v\in\R^3$ a unit vector and $\hat e$ a coordinate
unit vector. In \Rcite{\S5.1} every quadratic label and every bulk or short
error passes this test, and spatial symmetry then gives vanishing on every
pair of affine fields. The proof of \Rcite{Lemma~5.4}, after
\Rcite{eq.~(5.32)}, uses spatial reflections to make the affine stiffness
scalar, and the test is used again in \Rcite{eqs.~(5.40)--(5.41)}. The
following lemma replaces all these uses.

\begin{lemma}[Affine Hessians under quarter turns]
\label{appC4:lem:commutant}\label{lem:c4-affine}
Let $\mathfrak H$ be a symmetric bilinear form on $\R^{3\times2}$ that is
invariant under the simultaneous substitutions $(A,B)\mapsto(RA,RB)$,
$R\in SO(3)$, and $(A,B)\mapsto(AJ,BJ)$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item There is $a\in\R$ such that
\begin{equation}
 \mathfrak H(A,B)=a\Tr(A^TB)\qquad(A,B\in\R^{3\times2}).
 \label{appC4:eq:commutant}
\end{equation}
\item Along $q_x=\exp(\theta A(x-o))$ one has
$S_o=\frac12\theta^2\norm A_{\rm HS}^2+O(\theta^4)$. Thus the affine
Hessian of $S_o$ is~\eqref{appC4:eq:commutant} with $a=1$.
\item If $\mathfrak H(A,A)=0$ for one $A=v\hat e^T$ with $\abs v=1$, then
$\mathfrak H=0$.
\end{enumerate}
The hypotheses hold for the affine Hessian of an anchored error orbit
packet, of the phase-summed quadratic canonical output
(Lemma~\ref{appC4:lem:phases}), and of the sum over a $C_4$-orbit of
kinetic base paths.
\end{lemma}

\begin{proof}
(i) Write $\mathfrak H(A,B)=\sum_{\mu,\nu}A_\mu^TC_{\mu\nu}B_\nu$, where
$A_\mu$ is the $\mu$-th column of $A$. Invariance under $SO(3)$ makes each
$3\times3$ block $C_{\mu\nu}$ commute with $SO(3)$, hence a multiple
$T_{\mu\nu}I$ of the identity. Symmetry of $\mathfrak H$ gives $T=T^T$, and
invariance under $(A,B)\mapsto(AJ,BJ)$ gives $JTJ^T=T$. A symmetric
$2\times2$ matrix that commutes with $J$ is a multiple of the identity.

(ii) For $\abs e_1=1$,
$y_o(o+e)=\Img\exp(\theta Ae)=\sin(\theta\abs{Ae})\,Ae/\abs{Ae}$, so
$\abs{y_o(o+e)}^2=\theta^2\abs{Ae}^2+O(\theta^4)$. Summing over the four
unit vectors gives
$S_o=\frac14\theta^2\cdot2(\abs{Ae_1}^2+\abs{Ae_2}^2)+O(\theta^4)$.

(iii) By (i), $0=\mathfrak H(v\hat e^T,v\hat e^T)=a\abs v^2\abs{\hat e}^2=a$.

For the three objects listed, $SO(3)$-invariance comes from invariance
under simultaneous proper $SO(4)$ rotations, which after removal of the
anchor spin act on affine fields by $A\mapsto\Ad_aA$
(Lemma~\ref{lem:proper-frame}). A quarter turn about $o$ maps the affine
field $A(x-o)$ to $AJ^{\pm1}(x-o)$, and each object is invariant under
these turns.
\end{proof}

By (iii), the unit-affine test removes the entire affine Hessian of each
object listed in the lemma, and $\mathfrak H$ then vanishes on every pair
of affine fields. A single base path need not have a scalar affine Hessian;
base paths are therefore grouped into orbits in
Lemma~\ref{appC4:lem:extraction}(iii).

\subsection{Quadratic packets and the two-\texorpdfstring{$G$}{G}
cancellation}\label{appC4:sec:packets}

This replaces \Rcite{eqs.~(B.2)--(B.4)} and the cancellation that follows
\Rcite{eq.~(5.33)}. Fix a fine anchor $o$ in the block of a coarse anchor
$O$, and write $D_if(x)=f(x+e_i)-f(x)$, acting on the first argument of
$P$. The substitution \Rcite{eq.~(B.7)} replaces $y_o(o+r)$ by
$\sum_z\nabla_rP(o,z)\,y_O(z)$, where
\begin{equation}
 \nabla_rP(o,z)=P(o+r,z)-P(o,z)=\sum_{i=1}^2r_iG_i(z)+E_r(z),
 \qquad G_i=D_iP(o,\cdot).
 \label{appC4:eq:row-split}
\end{equation}
This display defines the remainder row $E_r$. For a quadratic position
array $A(r,s)$ put $\operatorname{Sym}A(r,s)=\frac12\{A(r,s)+A(s,r)\}$.

\begin{lemma}[Symmetrized packets]\label{appC4:lem:packets}
\begin{enumerate}[label=\textup{(\roman*)}]
\item For $r,s\in\Z^2$ put $N_{r,s}=\frac14\sum_{k=0}^3J^kr(J^ks)^T$. Then
\begin{equation}
 \tfrac12\bigl(N_{r,s}+N_{r,s}^T\bigr)=\frac{r\cdot s}2\,I_2,\qquad
 N_{r,s}=\frac{r\cdot s}2\,I_2-\frac{\det(r,s)}2\,J,\qquad
 S_o(A\,\cdot)=\tfrac12\norm A_{\rm HS}^2 .
 \label{appC4:eq:spatial}
\end{equation}
In particular $Q^{(4)}_{r,s}$ vanishes on every affine field, and so does
its polarized bilinear form.
\item After the substitution, the symmetrized position array of
$Q^{(4)}_{r,s}$ has zero two-$G$ part: for all $i,j$, the coefficient of
$G_i(z)G_j(z')$ vanishes identically in $(z,z')$.
\item Symmetrization preserves the polynomial of a quadratic array, and
\[
 \sum_{r,s}W_\sigma(u(r,s))\abs{\operatorname{Sym}A(r,s)}
 \le\sum_{r,s}W_\sigma(u(r,s))\abs{A(r,s)} .
\]
The same holds for symmetrization of an output array in $(z,z')$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) The average $N_{r,s}$ of the conjugates $J^k(rs^T)J^{-k}$ is the
orthogonal projection of $rs^T$ onto the commutant $\operatorname{span}\{I,J\}$
of $J$. Since $\Tr I^TI=\Tr J^TJ=2$ and $\Tr I^TJ=0$, it equals
$\frac12\Tr(rs^T)I+\frac12\Tr(J^Trs^T)J$, and $\Tr(rs^T)=r\cdot s$,
$\Tr(J^Trs^T)=r\cdot Js=-\det(r,s)$. This is the second identity; its
symmetric part is the first, and the third is
Lemma~\ref{appC4:lem:commutant}(ii). For an affine field $y_r=Ar$,
\[
 M^{(4)}_{r,s}(Ar)=\frac14\sum_{k=0}^3(J^kr)^TA^TA\,J^ks
 =\Tr\bigl(A^TA\,N_{r,s}^T\bigr)=\frac{r\cdot s}2\norm A_{\rm HS}^2,
\]
because the symmetric matrix $A^TA$ is orthogonal to $J$. Together with
$S_o(A\,\cdot)=\frac12\norm A_{\rm HS}^2$ this gives $Q^{(4)}_{r,s}(Ar)=0$.
Affine fields form a linear space, so the polarized bilinear form of
$Q^{(4)}_{r,s}$ vanishes on every pair of affine fields.

(ii) After the substitution, the symmetrized array of $M^{(4)}_{r,s}$ is
\[
 \tfrac18\sum_{k=0}^3\bigl\{\nabla_{J^kr}P(o,z)\nabla_{J^ks}P(o,z')
 +\nabla_{J^ks}P(o,z)\nabla_{J^kr}P(o,z')\bigr\}.
\]
By~\eqref{appC4:eq:row-split} and (i), its two-$G$ part is
$\frac{r\cdot s}2\sum_iG_i(z)G_i(z')$. The two-$G$ part of the substituted
$S_o$ is $\frac12\sum_iG_i(z)G_i(z')$, because
$\sum_{\abs e_1=1}e_ie_j=2\delta_{ij}$. Hence the two-$G$ array of
$Q^{(4)}_{r,s}$ is zero for every $(z,z')$, before absolute values are
taken. Without the symmetrization its coefficient matrix would be
$-\frac12\det(r,s)J$. That array represents the zero polynomial, but by
\Rcite{eq.~(B.10)} its coefficient norm is of order $\abs r_1\abs s_1L^{-2}$
at each phase, hence of order one after the $L^2$ phases are summed. It
would destroy the bound $C/L$ of Lemma~\ref{appC4:lem:fixed-norm}; this is
why Definition~\ref{def:C4-class}(iii) symmetrizes before norms are taken.

(iii) Exchanging the two positions preserves $u(r,s)$, so the weighted
$\ell^1$ norm of $\frac12\{A(r,s)+A(s,r)\}$ is at most that of $A$ by the
triangle inequality. The polynomial is unchanged because
$y(x)\cdot y(x')=y(x')\cdot y(x)$. The same argument applies to the output
array. Symmetrization is applied within one complete packet and its common
graph, so it combines only terms with the same predicates. Thus the
convention is compatible both with exact representation and with the norm.
\end{proof}

\subsection{The fixed-norm coefficient lemma}\label{appC4:sec:fixed-norm}

This is \Rcite{Lemma~B.1} in the quarter-turn convention. We give the
whole proof, including the parts that do not involve symmetry. The kernel
hypothesis is \Rcite{eq.~(B.5)}: there are $c_{\rm ker}>0$ and
$C_{\rm ker}$, independent of the history and of $L\ge L_0$, such that
\begin{equation}
 \sup_x\sum_ze^{c_{\rm ker}\abs{z-x/L}_1}
 \abs{D_{i_1}\cdots D_{i_k}P(x,z)}\le C_{\rm ker}L^{-k},
 \qquad k=1,2,
 \label{appC4:eq:kernel}
\end{equation}
in block-centered coordinates, in which every $o\in\mathcal A_O$ satisfies
$\abs{o/L-O}_1\le1$. For a coefficient list $A_n$ of degree $n$, let
$A'_n$ be its image under one step. For $n\ge3$ it is the raw output list
obtained by the substitution~\eqref{appC4:eq:row-split} and summation over
the phase set. For $n=2$ it is obtained from the symmetrized output by
averaging over the quarter turns about $O$ and compensating every orbit.
The norms are those of~\eqref{eq:canonical-norm} and
Definition~\ref{def:C4-class}(iii).

\begin{lemma}[Fixed coefficient norm]\label{appC4:lem:fixed-norm}
Let $0<\sigma\le c_{\rm ker}/2$ and $L\ge4$. Then
\begin{equation}
 \norm{A'_n}_\sigma\le CL^{2-n}\norm{A_n}_\sigma\quad(3\le n\le6),
 \qquad
 \norm{A'_2}_\sigma\le\frac CL\norm{A_2}_\sigma ,
 \label{appC4:eq:fixed-norm}
\end{equation}
where $C$ depends only on $\sigma$, $c_{\rm ker}$, $C_{\rm ker}$ and the
tensor basis. The quadratic bound includes the cost of output
compensation.
\end{lemma}

\begin{proof}
The proof has four steps. Recall that $2\sigma\le c_{\rm ker}$, and put,
for a row $F$ on the coarse lattice,
$\abs F_{2\sigma,O}=\sum_ze^{2\sigma\abs{z-O}_1}\abs{F(z)}$.

\emph{Step 1: rows.} Let $m=\abs r_1$. Telescoping $\nabla_rP(o,\cdot)$
along a shortest lattice path from $o$ to $o+r$ gives
\begin{equation}
 \abs{\nabla_rP(o,\cdot)}_{2\sigma,O}\le\frac{Cm}Le^{2\sigma m/L},\qquad
 \abs{G_i}_{2\sigma,O}\le\frac CL,\qquad
 \abs{E_r}_{2\sigma,O}\le\frac{Cm^2}{L^2}e^{2\sigma m/L}.
 \label{appC4:eq:rows}
\end{equation}
For the last bound, a positive path edge in direction $i$ at $x$
contributes $D_iP(x,\cdot)$ and a negative one $-D_iP(x-e_i,\cdot)$.
Subtract from each of the $m$ edge rows the corresponding signed reference
row $\pm D_iP(o,\cdot)$; the signed reference rows sum to
$\sum_ir_iG_i$. Each remaining difference of first-difference rows is a sum
of at most $m+1$ second-difference rows. Every fine point $x$ that occurs
lies within distance $m+1$ of $o$, so
$\abs{z-O}_1\le\abs{z-x/L}_1+(m+1)/L+1$. The kernel
bound~\eqref{appC4:eq:kernel} with $2\sigma\le c_{\rm ker}$ gives the three
estimates, the factor $e^{2\sigma(1+1/L)}$ being absorbed into $C$. All
constants are fixed before $L$. These are \Rcite{eqs.~(B.9)--(B.10)}.

\emph{Step 2: from rows to coefficients.} The elementary bound
\[
 W_\sigma(1+\tau)\le C_\sigma e^{2\sigma\tau}\quad(\tau\ge0),\qquad
 C_\sigma=e^\sigma\sup_{\tau\ge0}(2+\tau)^2e^{-\sigma\tau}<\infty,
\]
is \Rcite{eq.~(B.11)}. An output label with coarse displacements $z_i-O$
has path parameter $1+\sum_i\abs{z_i-O}_1$. Hence the output coefficient
norm of a tensor product of rows is at most $C_\sigma$ times the product of
their $\abs\cdot_{2\sigma,O}$ norms. Input and output norms use the same
exponent $\sigma$; the exponent $2\sigma$ only weighs the kernels.

\emph{Step 3: degree $n\ge3$.} By Steps 1--2, a label of degree $n$ with
coefficient $a$ and path parameter $u$ costs, before the phase sum,
\[
 C\abs aL^{-n}(1+u)^ne^{2\sigma u/L}\le C_{n,\sigma}L^{-n}\abs aW_\sigma(u),
\]
because for $L\ge4$
\[
 \frac{(1+u)^ne^{2\sigma u/L}}{W_\sigma(u)}
 =(1+u)^{n-2}e^{-(\sigma-2\sigma/L)u}\le(1+u)^{n-2}e^{-\sigma u/2},
\]
which is bounded independently of $L$. The substitution acts on positions
only, so the color tensor is unchanged; a canonical reordering of its at
most six arguments costs a fixed constant. This is
\Rcite{eqs.~(B.12)--(B.13)}. Summing over the $L^2$ phases gives the first
bound in~\eqref{appC4:eq:fixed-norm}.

\emph{Step 4: quadratic packets.} By Lemma~\ref{appC4:lem:packets}(ii) the
two-$G$ part of a symmetrized packet $aQ^{(4)}_{r,s}$ vanishes. With
$u=1+\abs r_1+\abs s_1$, the terms with one $E$ row cost
$CL^{-3}(\abs r_1\abs s_1^2+\abs r_1^2\abs s_1)e^{2\sigma u/L}$
by~\eqref{appC4:eq:rows}, and the term with two $E$ rows costs
$CL^{-4}\abs r_1^2\abs s_1^2e^{2\sigma u/L}$. The compensating
nearest-neighbor terms obey the same bounds multiplied by
$\abs{r\cdot s}\le\abs r_1\abs s_1$. Hence, by Step 3 with $n=4$, the whole
raw packet costs
\begin{equation}
 C\abs aL^{-3}(1+u)^4e^{2\sigma u/L}\le C'L^{-3}\abs aW_\sigma(u),
 \label{appC4:eq:quadratic-cost}
\end{equation}
which uses only the first summand of the packet norm. This is
\Rcite{eq.~(B.14)}. Averaging over the quarter turns about $O$ does not
increase the norm, since $u(Jr,Js)=u(r,s)$. A raw output orbit
$a'M^{(4)}_{r',s'}$ receives the compensator $-a'(r'\cdot s')S_O$, whose
cost is
\begin{equation}
 \abs{a'}\abs{r'\cdot s'}W_\sigma(3)
 \le\tfrac14W_\sigma(3)\abs{a'}(u(r',s')-1)^2
 \le\tfrac14W_\sigma(3)\abs{a'}W_\sigma(u(r',s')),
 \label{appC4:eq:comp-cost}
\end{equation}
since $\abs{r'\cdot s'}\le\abs{r'}_1\abs{s'}_1\le(u(r',s')-1)^2/4$. Thus
compensation multiplies the norm by at most $1+W_\sigma(3)/4$, which is
\Rcite{eq.~(B.15)}. Summing~\eqref{appC4:eq:quadratic-cost} over the $L^2$
phases gives the quadratic bound in~\eqref{appC4:eq:fixed-norm}. Steps 3
and 4 together give \Rcite{eq.~(B.8)}: quadratic response $C/L$ and
degree-$n$ response $CL^{2-n}$, with constants depending only on $\sigma$,
$c_{\rm ker}$, $C_{\rm ker}$ and the tensor basis.
\end{proof}

\subsection{Phase summation and the zero aggregate compensator}
\label{appC4:sec:phases}

This replaces three passages of \cite{OpenAI_R}: the symmetry hypothesis
and the last paragraph of the proof of \Rcite{Lemma~B.1}; the remark on
symmetry, folding and scope that follows that lemma; and the compensation
in \Rcite{eq.~(5.32)}. For $o\in\mathcal A_O$ let $\Phi_o$ be the quadratic
polynomial in the coarse field $y_O$ obtained from the input labels at $o$
by the substitution~\eqref{appC4:eq:row-split}, and put
$\Phi_O=\sum_{o\in\mathcal A_O}\Phi_o$. A quarter turn $\rho$ about $O$ acts
on coarse fields by $(\rho y)(z)=y(\rho^{-1}z)$. In the canonical map
\Rcite{eq.~(5.32)}, $F_{r,d}$ is the coefficient polynomial of total order
$r$ and prefactor $g^{-2d}$, and $S^{[2]}_{K'}$ is the quadratic part, at
the anchor, of the analytic unmasked output kinetic density
\Rcite{\S5.5}. Its affine Hessian is one, and it is $C_4$-invariant because
$\ell$ is covariant and edge contributions are split equivariantly between
their endpoints.

\begin{lemma}[Phase summation]\label{appC4:lem:phases}
Let the input lists be bulk, translation covariant and $C_4$-covariant, and
let $P$ be covariant under the quarter turns about block centers.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $\Phi_O(\rho y)=\Phi_O(y)$ for every quarter turn $\rho$ about $O$.
\item If $P$ satisfies the affine identity \Rcite{eq.~(B.6)}, each
transferred packet vanishes on every affine field, already before the
phase sum.
\item Write the symmetrized output as an absolutely convergent sum
$\sum_\ell a'_\ell M^{(4)}_{r'_\ell,s'_\ell}$ of $C_4$-orbits about $O$.
Then
\begin{equation}
 \sum_\ell a'_\ell(r'_\ell\cdot s'_\ell)=0,\qquad
 \sum_\ell\bigl[-a'_\ell(r'_\ell\cdot s'_\ell)S_O\bigr]=0 .
 \label{appC4:eq:zero-comp}
\end{equation}
\item If the orbits carry mask graphs $X_\ell$ and
$c_\ell=a'_\ell(r'_\ell\cdot s'_\ell)$, then
\begin{equation}
 \sum_\ell1_{X_\ell}a'_\ell M^{(4)}_{r'_\ell,s'_\ell}
 =\sum_\ell1_{X_\ell}a'_\ell Q^{(4)}_{r'_\ell,s'_\ell}
 -\sum_\ell(1-1_{X_\ell})c_\ell S_O .
 \label{appC4:eq:masked-comp}
\end{equation}
\item The quadratic outputs $F_{2,0}-\alpha S^{[2]}_{K'}$ and
$F_{4,-1}-\kappa S^{[2]}_{K'}$ of \Rcite{eq.~(5.32)} satisfy (iii) and (iv).
Consequently compensation changes only the coefficient representation, and
the stiffness response of an old $I_2$ or $J_2$ is exactly zero.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) A quarter turn $\rho$ about the block center maps the block onto
itself, so it permutes $\mathcal A_O$. Covariance of the input lists maps a
label at $o$ with displacements $r_i$ to a label at $\rho o$ with
displacements $Jr_i$ and the same coefficient. Covariance of $P$ gives
$P(\rho x,\rho z)=P(x,z)$. Hence $\Phi_{\rho o}(\rho y)=\Phi_o(y)$, and
\[
 \Phi_O(\rho y)=\sum_{o\in\mathcal A_O}\Phi_o(\rho y)
 =\sum_{o\in\mathcal A_O}\Phi_{\rho^{-1}o}(y)=\Phi_O(y),
\]
where the last equality changes the phase index. The invariance holds for
the complete phase sum. For even $L$ a quarter turn about a fine site does
not preserve the blocking, so a single phase has no such symmetry; this is
why all phases are summed first (Definition~\ref{def:C4-class}(iv)).

(ii) By \Rcite{eq.~(B.6)}, $\sum_zP(x,z)=1$ and $\sum_zP(x,z)z=x/L$ in
block-centered coordinates. Hence
\[
 \sum_z\nabla_rP(o,z)\,A(z-O)=Ar/L .
\]
Substituting the coarse affine field $y_O(z)=A(z-O)$ therefore produces the
fine affine field $y_o(o+r)=(A/L)r$, on which $Q^{(4)}_{r,s}$ and its
polarization vanish by Lemma~\ref{appC4:lem:packets}(i).

(iii) Averaging the symmetrized output array over the quarter turns
about $O$ does not change its polynomial, by (i), and groups it into
orbits. By~\eqref{appC4:eq:spatial}, the value of the output on
$y_O=A(\cdot-O)$ is $\frac12\sum_\ell a'_\ell(r'_\ell\cdot s'_\ell)
\norm A_{\rm HS}^2$, and it vanishes by (ii). The sums converge absolutely
by~\eqref{appC4:eq:comp-cost} and Lemma~\ref{appC4:lem:fixed-norm}.

(iv) Since $M^{(4)}_{r,s}=Q^{(4)}_{r,s}+(r\cdot s)S_O$, the left side
of~\eqref{appC4:eq:masked-comp} equals
$\sum_\ell1_{X_\ell}a'_\ell Q^{(4)}_{r'_\ell,s'_\ell}
+\sum_\ell1_{X_\ell}c_\ell S_O$, and
$\sum_\ell1_{X_\ell}c_\ell=-\sum_\ell(1-1_{X_\ell})c_\ell$
by~\eqref{appC4:eq:zero-comp}. A term of the last sum
in~\eqref{appC4:eq:masked-comp} is nonzero only where its mask fails, that
is, where its graph contains a bad edge. It keeps its compensating spin
arguments and its original record, and it is an exact covering correction,
absorbed into the covering sum by Lemma~\ref{appC4:lem:masks}(ii). Thus the
zero aggregate compensator is used only together with this correction, and
terms with different masks remain separate.

(v) The kick $\alpha$ is the affine Hessian of the phase-summed output
$F_{2,0}$, which is scalar by (i) and Lemma~\ref{appC4:lem:commutant}.
Since $S^{[2]}_{K'}$ is invariant with affine Hessian one, the polynomial
$F_{2,0}-\alpha S^{[2]}_{K'}$ is $C_4$-invariant with zero affine Hessian.
A quadratic polynomial with zero affine Hessian vanishes on affine fields,
so the argument of (iii) applies to it, and (iv) follows as before. The
same holds for $F_{4,-1}-\kappa S^{[2]}_{K'}$. For the diagonal transfer of
an old $I_2$ or $J_2$, the affine Hessian is zero by (ii), so its stiffness
response vanishes.
\end{proof}

\paragraph{Scope.}
Lemma~\ref{appC4:lem:phases}(i) uses bulk, translation-covariant input
lists; for an anchor-dependent quadratic array, averaging would change its
polynomial. The lemma is applied only to the bulk lists of the class. On
admitted square periods the quarter turns preserve the period lattice and
commute with folding. Folding an absolutely convergent list does not
increase the coefficient norm, by the triangle inequality, when lifted
paths are retained. Affine fields are tested before folding and need not be
periodic. A compensator's tag retains all the original queries; only its
unmasked coefficient path has the weight $W_\sigma(3)$. Winding terms keep
the records declared in \Rcite{\S5.7}, and no affine test is imposed on a
quotient. These are the qualifications of the remark following
\Rcite{Lemma~B.1}.

\begin{lemma}[The inclined observation]\label{appC4:lem:inclined}
For the inclined observation of an admitted history, with cells of side
$l=5L$, orientation $O\in\{O_+,O_-\}$ and coarse site $Y$ placed at
$c+lOY$, Lemmas~\ref{appC4:lem:fixed-norm} and~\ref{appC4:lem:phases} hold
with $l$ in place of $L$.
\end{lemma}

\begin{proof}
The affine identity of Definition~\ref{def:C4-class}(v) is
$\sum_zP(x,z)(c+lOz)=x$. Apply it to the affine function
$w\mapsto AO^T(w-c)/l$, whose value at $c+lOz$ is $Az$ because $O^TO=I$.
For a fine anchor $o$ in the cell of $Y_0$ this gives
\[
 \sum_z\nabla_rP(o,z)\,A(z-Y_0)=AO^Tr/l .
\]
The fine field $r\mapsto(AO^T/l)r$ is affine, so every packet vanishes on
it, as in Lemma~\ref{appC4:lem:phases}(ii). The phase set has $l^2$
elements and is permuted by the quarter turns about the cell center
(Theorem~\ref{thm:C3-scalar}(i), \Ccite{Lemma~4.1}); here $JO=OJ$. In the
row estimates of Lemma~\ref{appC4:lem:fixed-norm} use the fine-difference
bounds of Theorem~\ref{thm:C3-scalar}(ii) together with
\[
 \abs{O^Tr}_1\le\tfrac75\abs r_1,\qquad\abs{O^T(o-c)/l-Y_0}_1\le1 .
\]
The exponential factor becomes $e^{2\sigma(7/5)u/l}$, and for
$l\ge4\cdot\frac75$ the inequality of Step 3 of that proof again gives the
bound $C/l$. The nonlinear inclined step is
Proposition~\ref{prop:inclined-step}.
\end{proof}

\subsection{Local orbit averaging and exact masks}\label{appC4:sec:masks}

This replaces the dihedral conventions of \Rcite{\S5.1} that follow
\Rcite{eqs.~(5.5)--(5.10)}, the mask operations after \Rcite{eq.~(5.30)},
and the final averaging after \Rcite{eq.~(5.43)}.

\begin{lemma}[Orbit averaging with exact masks]\label{appC4:lem:masks}
\begin{enumerate}[label=\textup{(\roman*)}]
\item Averaging additive anchored terms over the quarter turns about their
anchors preserves every invariant total sum.
\item Let $1_{X_k}f_k$, $k=0,\dots,3$, be the terms of an anchored orbit,
and let $Y=\bigcup_kX_k$. Then $1_{X_k}f_k=1_Yf_k+(1_{X_k}-1_Y)f_k$. The
functions $1_Yf_k$ are all defined on the common invariant mask $Y$, and
the corrections $(1_{X_k}-1_Y)f_k$ are absorbed exactly into the mandatory
covering sum. The same operation
implements~\eqref{appC4:eq:masked-comp} and every later mask strengthening,
including the reset masks.
\item Splitting the anchor assignment of a covering label into copies with
identical nonempty complete support, with weights summing to the original
weight, leaves the covering sum unchanged.
\item An orbit union enlarges complete records by a factor at most four,
followed by fixed joining and neighborhood dilations. Its cost is a fixed
geometric constant, chosen before $L$, in \Rcite{eq.~(5.4)} and in the
reserved support exponents.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) Each quarter turn permutes the terms of an invariant sum.

(ii) The correction $(1_{X_k}-1_Y)f_k$ is evaluated only on $X_k$, and it is
nonzero only if an edge of $Y$ is bad. In every full selection of the
mandatory cover that bad edge has exactly one inventory owner. Open the
exponential of the correction once, as an exponential-minus-one letter;
join the letter to its owner and to all other intersecting supports; and
take connected components, keeping the original compatibility tests inside
the new weights. This is a bijection of full selections, since decomposing
a resulting component recovers the selected labels. The inventories remain
disjoint and cover the same bad bonds. This is the regrouping that follows
\Rcite{eq.~(5.30)}.

(iii) In a selection at most one of the copies occurs, because copies with
the same nonempty support are incompatible, and summing over the choice of
copy recovers the original weight. Independent averaging of the masks or
inventories of a covering label would lose this property. Covering labels
are therefore transported whole (Definition~\ref{def:C4-class}(i)).

(iv) The metric, the path multiplicities and the direction bound
$t(1+\dist(x,o))^8$ of \Rcite{eq.~(5.7)} are invariant under quarter turns.
If a union has load at most $D_*s$, estimating it at a requested exponent
$A'$ uses the incoming reserve at exponent $A'D_*$; unions are priced only
in this way. The incoming caps are imposed on the complete orbit records.
Output unions use the larger exponents reserved in the prepared sums of
\Rcite{\S5.3}, followed by the projection inequality in Step 7 of the
proof of Lemma~\ref{appC4:lem:cores}. Powers of $g$, Gaussian reserves and
the phase factor $L^2$ are unchanged.
\end{proof}

\subsection{Free kernels, lifts and positive stacks}
\label{appC4:sec:free}

The free data of a step are the operators $K,P,C$, the edge lift $B$, the
intertwiner $T$ and the positive stacks $\ell,\mathcal M,\mathcal N$, with
the identities \Rcite{eqs.~(4.1)--(4.11)} and the bounds of
\Rcite{Lemmas~4.1--4.2}. In the class they are taken
from~\cite{OpenAI_R} and~\cite{OpenAI_C3} without change.
\begin{itemize}
\item For an ordinary history they are the data of
\Rcite{Lemmas~4.1--4.2}, with the analytic estimates of
\Rcite{Lemmas~A.1--A.2}. \cite{OpenAI_R} builds them from the centered even
product bump, and it applies Hermitian, reality and spatial-symmetry
averages to the lift and to the intertwiner (proofs of
\Rcite{Lemmas~4.1 and~4.2}); the stacks are then computed from these
averaged objects. Hence the data are covariant under the square group
$D_4$, and in particular under $C_4$.
\item For a history with an inclined first observation they are the data
of \Ccite{Props.~4.3--4.4} (Theorem~\ref{thm:C3-scalar}(ii)--(iii)). Their
kernels are scalar, so they apply unchanged to each of the three tangent
colors and to each of the four ambient components. The proof of
\Ccite{Prop.~4.4} chooses the lift and the intertwiner by one finite average
over the square group, acting on the whole family of geometries and data;
the proposition states that an individual inclined history has $C_4$
covariance and that reflection transports it to the mirror history.
\end{itemize}
In both cases the energy ledger uses the stack identities in the same form:
the isometry and null identities \Rcite{eqs.~(4.7), (4.10)} and the ambient
and harmonic identities \Rcite{eqs.~(4.8)--(4.9)}, which for inclined-first
histories are \Ccite{eqs.~(4.7)--(4.8)}, with the row and column bounds of
\Rcite{Lemma~4.2} and \Ccite{Prop.~4.4} and the history bounds of
Theorem~\ref{thm:C3-scalar}(ii)--(iii). The only further fact we need is the
following property of centered weights. It takes the place of the evenness
of the bump of \Rcite{\S4} where only quarter turns are available.

\begin{lemma}[Centered weights]\label{appC4:lem:free}
A normalized weight $w_Y$ that is invariant under the quarter turns about
$c_Y$ has zero first moment, $\sum_xw_Y(x)(x-c_Y)=0$. An exponentially
summable $C_4$-invariant scalar convolution kernel has zero displacement
first moment.
\end{lemma}

\begin{proof}
The map $x\mapsto c_Y+J(x-c_Y)$ permutes the cell and preserves $w_Y$.
Substituting it in $v_Y=\sum_xw_Y(x)(x-c_Y)$ gives $v_Y=Jv_Y$, and $v_Y=0$
because $I-J$ is invertible. The same fixed-vector argument applies to a
convolution kernel. In Fourier variables a centered weight therefore has
zero linear jet. For $P$ at an arbitrary fine-site phase the centered first
moment is instead the exact affine identity \Rcite{eq.~(B.6)}, since a
single phase has no rotation symmetry.
\end{proof}

\subsection{Cores, windows and prepared factors}\label{appC4:sec:cores}

\begin{lemma}[Cores and joint bounds]\label{appC4:lem:cores}
Along an ordinary step of an admitted history, the following hold in the
class: \Rcite{Lemmas~5.2--5.3 and C.1--C.2}, the core bound
\Rcite{eq.~(5.23)}, the explicit core factor \Rcite{eq.~(C.1)} and the window and ratio bounds
\Rcite{eqs.~(5.18)--(5.22)}, with the same constants and order of
choices. The mean-error constant is fixed before $L$.
As in \Rcite{Lemma~5.3}, a selection lies in a fixed primary pattern,
and field derivatives are taken in allowed normalized directions. These
directions are rooted in the connected component of the complete read
union that they differentiate. A selection with disconnected read union is
differentiated componentwise, with one root per component; its values obey
the product bound without any connectivity assumption.
\end{lemma}

\begin{proof}
The proofs of \Rcite{Lemmas~5.2--5.3 and C.1--C.2} use the free stack
identities and bounds, the geometry of the blocks, metric neighborhoods,
the positivity of the exterior matrix, the envelopes of the eight classes
of prepared factors and the joint Gaussian estimate \Rcite{Lemma~D.1,
Cor.~D.2}. Spatial symmetry enters these proofs only through the data of the
step, which a quarter turn transports. We check each input in the class; the
proof has seven steps.

\emph{Step 1: ledger and neighborhoods.} The energy ledger
\Rcite{eq.~(5.15)} is an algebraic identity. Its error bounds
\Rcite{eqs.~(5.14), (5.16)} follow from the ambient and isometry identities
of the stacks and from their row and column bounds, which hold in the class
with the constants of~\cite{OpenAI_R} (Section~\ref{appC4:sec:free}). Seed
and default profiles depend only on chord and noise norms, and the frozen
$3M$, row $5M$, stationary $8M$, default $14M$ and component $50M$
neighborhoods and the finite windows are metric neighborhoods. A quarter
turn therefore maps each of them onto the corresponding neighborhood of the
rotated data, and it preserves the numbers of rows and of failed-mask
witnesses. Coordinate paths within an ordinary block have length at most
$2L$ and are mapped to coordinate paths. Alignment and the mean-error
estimate use only the nonnegativity and the path properties of the block
weights. The mean error of the first inclined step is
Lemma~\ref{appD:lem:mean}(ii)--(iii), the $S^3$ form of
Theorem~\ref{thm:C3-scalar}(i) (\Ccite{Lemma~4.1, Cor.~4.2}), and it is used
only in Proposition~\ref{prop:inclined-step}.

\emph{Step 2: the mean error, with a constant fixed before $L$.} The proof
of Lemma~\ref{appD:lem:mean}(ii)--(iii) applies to the ordinary block, with
the block in place of the square $A_Y$ and $L$ in place of $l$: the
ordinary normalized product bump has $w\le C/L^2$, each row and each column
of the block has $L$ sites, and two sites of the block are joined inside it
by a horizontal and a vertical segment. It gives
$\abs{m-\widehat m}\le(C/L)\sum_{e\subset\cB}r_e$ for every spin field and
every fallback tag, with $C$ fixed before $L$, and
$\abs{m-\widehat m}\le C_LT_j^2$ if all chords in the block are at most
$T_j$ and $H$ is large for the fixed $L$.

\emph{Step 3: the core reserve.} The reserve uses the direct input costs
$ct^2$ of a seed with $r_e\ge t/4$ and $ctr_e$ for $r_e>t$, the noise
squares, the direct output reserve and the nonnegativity of the null-stack
rows $\mathcal V$ (notation of Lemma~\ref{appD:lem:ledger}). A
failed mask costs at most $(Ct/L)\sum_{r_f>t}r_f$: each witness $f$ has at
most $C(1+\log(r_f/t))^2\le Cr_f/t$ tests, and the scalar column sum
supplies $C/L$. Choose $L$ so that these costs spend a fixed fraction of
the direct reserve. By Step 2 the mean error has the same price on large
chords, and a block with a chord above $T_j$ pays its remaining $C_Lt^2$
from the unused reserve $ctT_j$. Removing the selected affine squares costs
$C_LM^{d_{\rm prim}}t^3$ per row. The remaining losses are
\[
 C_LM^{d_{\rm prim}}s_c\bigl(t^3+tT_j^2+te^{-c_LM}\bigr)=o(t^2s_c),
\]
where $s_c$ is the number of seeds of the component, because $tM^{d_{\rm prim}}\to0$,
$T_j^2/t=H_j^{-0.48}/p$ and $M^{d_{\rm prim}}e^{-c_LM}/t\to0$. Every differentiated
retained profile preserves the same closed primary lower bound or default
upper bound. Together with the identity $\abs{\exp\xi-1}=2\sin(\abs\xi/2)$
for $\abs\xi<\pi$ and the radial protectors, this keeps the same small
chart on the derivative supports. This proves \Rcite{eqs.~(5.17) and (5.23)} in the
class, and each seed reserve is used once.

\emph{Step 4: the exterior matrix and the windows.} At fixed geometry the
exterior matrix is the principal restriction to the exterior set $E$ of
$d^*\mathsf A_s^*\mathsf A_sd+Q^*Q$, where $\mathsf A_s$ is the truncated
stack, because every row incident on an exterior site is selected. The
truncated stack keeps its block $\sqrt{c_0}\,I$. Lemma~\ref{tool:lem:exterior},
applied to the ordinary blocks with $n_l=L^2$ and $d_l=2L$, gives its
spectral and exponential bounds uniformly in $E$ and in the period, and
Lemma~\ref{thm:window} gives the window bounds \Rcite{eq.~(5.18)}. The
identities \Rcite{eqs.~(5.19)--(5.20)} are algebraic, and
\Rcite{eqs.~(5.21)--(5.22)} follow from \Rcite{eq.~(5.18)} and the free bounds,
as in~\cite{OpenAI_R}. Spatial conjugation commutes with principal
restrictions, their inverse windows, transposition and the determinant and
resolvent formulas, so these objects are covariant. The empty-pattern
determinant keeps its fine-site phase, and the scalar normalization per
block is obtained by summing its complete phase set.

\emph{Step 5: factorization.} For disjoint complete supports, the
finite-range window covariance has zero cross entries, so the
characteristic function of its marginal factors
(Corollary~\ref{cor:window-factorization}). The frozen Haar variables and
the tags factor as well. These are the hypotheses and the proof of
\Rcite{Lemma~C.2}, with all positive and negative status reads retained.
The argument applies to each primary pattern separately, whatever its
symmetry.

\emph{Step 6: the eight classes of prepared factors.} \cite{OpenAI_R} proves
the envelopes of the eight classes of Section~\ref{tool:sec:classes} from
the free bounds, the prediction bound \Rcite{eq.~(5.22)}, the explicit
Jacobian of the exponential chart and the failure geometry; by Steps 1--4
these inputs hold in the class with the same constants. The class changes
only class~\ref{tool:class:old}. An old canonical term is now a symmetrized
quarter-turn orbit packet, and symmetrization and four-term averaging do
not increase its coefficient sums (Lemma~\ref{appC4:lem:packets}(iii)), so
the bound \Rcite{eq.~(5.24)} holds. An old regular error is an orbit packet
whose cap is measured on its complete orbit record, so it keeps its graph
norm. Nonremote terms keep their masks and meet their recorded core.

\emph{Step 7: the joint bound.} Apply \Rcite{Lemma~D.1, Cor.~D.2}
(Lemmas~\ref{lem:R-joint} and~\ref{lem:R-reserve}) to one marginal on the full read union. The
covariance upper bound and the per-site square-root ratio load are
unchanged, because a turn only permutes endpoints. Residual hops have
exponential accuracy in $M$, so the endpoint and ratio-size conditions
\Rcite{eqs.~(D.1)--(D.2)} hold after the same increase of $H$. Fixed-order
scores come from one transport of all hard physical spins
(Lemma~\ref{tool:lem:transport}, \Rcite{eq.~(5.28)}), with compact
inverse-chart bounds. Their fixed negative powers of $g$ are paid from a
core, failure, ratio or exceptional-tail reserve, as in \Rcite{Cor.~D.2}; a
marked difference keeps its own factor. The number of placements of
derivatives is polynomial in the total load. By \Rcite{eq.~(5.4)},
$s'\le D_*(1+s/L)$, so the projection costs obey
\[
 e^{A's'-As}(1+s)^{d_{\rm prim}}\le e^{A'D_*}(1+s)^{d_{\rm prim}}e^{-(A-A'D_*/L)s}
\]
for a requested exponent $A'$. Choosing $A'D_*/L<A/4$ pays these powers
from the unused old exponent. Thus the joint bound \Rcite{eq.~(5.26)} and
all its support-hit forms hold.
\end{proof}

\subsection{Canonical extraction, error transfer and reset}
\label{appC4:sec:extraction}

\begin{lemma}[Extraction, transfer and reset]\label{appC4:lem:extraction}
Along an ordinary step of an admitted history the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The finite Wick operation \Rcite{eqs.~(5.31)--(5.32)} is covariant,
and the conclusions of \Rcite{Lemma~5.4} hold.
\item The error-transfer estimates \Rcite{eqs.~(5.34)--(5.37)} of
\Rcite{Lemma~5.5} hold.
\item The normalization \Rcite{eq.~(5.40)}, applied to invariant error
orbit packets, removes the full affine Hessian, and the kinetic reset
\Rcite{eq.~(5.41)} holds with $C_4$-orbits of base paths.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) Each vertex and each Wick pair is transported whole, and the Gaussian
has covariance $C\otimes I_3$ (Lemma~\ref{lem:proper-frame}(i)). A connected
graph on $v$ vertices has at least $v-1$ intervertex pairs, so its
remaining prefactor is at most $g^{-2}$. Composition with an
anchor-relative field has no constant term, and contractions lower the
prefactor index. This gives the triangular order of the seven slots
(Lemma~\ref{lem:chiral-slots}). The possible order-one cubic vanishes by
Lemma~\ref{appC4:lem:parity}(ii). Lemma~\ref{appC4:lem:commutant} supplies
the unique affine stiffness, and
Lemmas~\ref{appC4:lem:packets}, \ref{appC4:lem:fixed-norm} and~\ref{appC4:lem:phases} give the same-slot
response and the zero stiffness response of the old $I_2$ and $J_2$.
Exponentially summable connected position kernels bound each off-diagonal
response by $C_L$.

(ii) The proof has four steps.

\emph{Step 1: the relative map.} Remove the anchor spin and write $F_X(\xi)=f_X(e^\xi)$ and
$\mathfrak B_X=D^2F_X(0)$, a bilinear form on tangent fields. By
Lemma~\ref{appC4:lem:parity}(i), $DF_X(0)=0$. Since the error is an orbit
packet, Lemma~\ref{appC4:lem:commutant}(iii) upgrades its unit-affine
normalization: $\mathfrak B_X$ vanishes on every pair of affine fields. Let
$q^0_x=e^{\mu_x}V_{[x]}$, where $\mu$ is the Gaussian mean, $V$ the output
field and $[x]$ the block of $x$. Consider the relative map and its affine
part
\[
 \mathcal A_x=\log\bigl(q^0_x(q^0_o)^{-1}\bigr),\qquad
 \mathfrak b_x=\sum_{i=1}^2(x-o)_i\sum_zG_i(z)\,y_O(z).
\]
The row estimates and the harmonic identity give, in the old normalized
direction norm and including the low output derivatives,
\[
 \norm{\mathcal A},\norm{\mathfrak b}\le C/L+o_H(1),\qquad
 \norm{\mathcal A-\mathfrak b}\le C/L^2+o_H(1).
\]
For $r=\abs{x-o}\le L$, divide the first and second fine-difference bounds
$Ct'r/L$ and $Ct'r^2/L^2$ by the old direction scale $t(1+r)^8$. For $r>L$
use instead the bounded row and $(1+r/L)^8/(1+r)^8\le CL^{-8}$. Nonlinear
jets carry an extra factor $t$ times a fixed polynomial in $M$, and are
$o_H(1)$. This proves \Rcite{eq.~(5.37)} with the same constants under the
present scalar hypotheses, including the differentiated forms.

\emph{Step 2: output orders at most two.} An even auxiliary Gaussian guard and two
fluctuation insertions give the error
$C_LM^{d_{\rm prim}}(1+s_X)^{d_{\rm prim}}p^{-2}[f_X]_{8,j}$ of \Rcite{eq.~(5.36)}. Indeed $g/t\le
C/p$, so each fluctuation insertion, including its mixed map jets, has old
normalized size at most $C\max\abs Z/p$. The read union has at most
$C_LM^2(1+s_X)^{d_{\rm prim}}$ coordinates with bounded Gaussian covariance, and
bounding the squared maximum by the sum of squares gives the factor
$p^{-2}$ with a fixed polynomial in $M$ and $1+s_X$. Only four old
derivatives are used. The linear fluctuation integrates to zero. For
normalized output directions put $\mathcal A_i=\partial_i\mathcal A$ and
$\mathcal A_{12}=\partial_1\partial_2\mathcal A$. Taylor's formula at $0$
gives the principal bilinear terms
\[
 \tfrac12\mathfrak B_X(\mathcal A,\mathcal A),\qquad
 \mathfrak B_X(\mathcal A,\mathcal A_i),\qquad
 \mathfrak B_X(\mathcal A_1,\mathcal A_2)
 +\mathfrak B_X(\mathcal A,\mathcal A_{12}).
\]
All jets of $\mathfrak b$ are affine in $x-o$, so substituting them in both
slots gives zero. Every remaining bilinear term therefore contains one jet
of $\mathcal A-\mathfrak b$ and one jet of $\mathcal A$, and costs
$C/L^3+o_H(1)$. The cubic Taylor remainders are bounded by the same
quantity. The Taylor segment stays inside the old graph plateau by
\Rcite{eq.~(5.22)}.

\emph{Step 3: output orders three to eight.} Keep the fluctuation
and use the chain rule. On the guard $\abs{gZ}\le c_Lt$ the quaternion
product and logarithm have bounded chart derivatives. Their linear field
jet is the same relative row of $P$, and their nonlinear terms carry an
extra chart factor $C_LM^{d_{\rm prim}}t$. Dividing each output jet by the old direction
scale leaves the first map jet bounded by $C/L+o_H(1)$ and each higher map
jet by $C_LM^{d_{\rm prim}}t=o_H(1)$ at fixed $L$. A term has either at least three
first map jets, giving $C/L^3+o_H(1)$, or a higher map jet, giving
$o_H(1)$. Taylor remainders enter only through their supremum bounds.

\emph{Step 4: long labels, guard complements and differences.} Labels with load $s_X\le L^{1/4}$ are short on every admitted period, by
the choice of $C_{\rm adm}$ in Section~\ref{subsec:R-framework} (see
Appendix~\ref{app:periods}); they have bounded output load, and their $L^2$
phases give $C/L+o_H(1)$. For larger loads, including winding labels,
direct composition costs $C(1+s_X)^{d_{\rm prim}}[f_X]_{8,j}$, the leading first jet
being bounded by the row of $P$; the unused load exponential gives
$e^{-cL^{1/4}}$, which pays this polynomial and $L^2$. Guard complements
cost $C_LM^{d_{\rm prim}}(1+s_X)^{d_{\rm prim}}e^{-c_Lp^2}[f_X]_{8,j}$. Choosing $P_0$ for the
$p^{-2}$ loss and then $H$ proves \Rcite{eq.~(5.35)}. Input differences use
seven derivatives. A change of map acting on an unchanged error uses its
eighth derivative and costs
$C_L\operatorname{poly}(M,p)\,\delta_j(\eps_h+\abs\lambda/H_j)$. Symmetry
enters this proof only through Lemma~\ref{appC4:lem:commutant}.

(iii) The extraction \Rcite{eq.~(5.40)} is applied to invariant error orbit
packets, after their masks are strengthened to contain the neighbors of the
anchor. By Lemma~\ref{appC4:lem:commutant}, subtracting
$\mathfrak h_iS_o$, where $\mathfrak h_i$ is the scalar affine Hessian of
the packet, removes its full affine Hessian. The identity
\Rcite{eq.~(5.40)} is exact, and Lemma~\ref{appC4:lem:masks}(ii) keeps its
off-mask part. In \Rcite{eq.~(5.41)}, first group the kinetic base paths
into $C_4$-orbits. Their affine Hessians are scalar by
Lemma~\ref{appC4:lem:commutant}, and they sum to one by the free affine
normalization. Allocate $S_o$ to the orbits in proportion to these
Hessians. Each resulting orbit has zero affine Hessian, and its regular
norm is at most the uniform free-moment constant times $(t')^2\abs\Delta$.
Mask complements keep all their queries and go to the existing cover.
Period disagreements keep their long lifted records as winding errors.
Hence a scalar stiffness and an isotropic reset suffice.
\end{proof}

\subsection{The order count}\label{appC4:sec:slots}

\begin{proof}[Proof of Lemma~\ref{lem:chiral-slots}]
This is the order count in the proof of \Rcite{Lemma~5.4}. We write it out
to show that it uses neither an improper internal symmetry nor a spatial
reflection.

\emph{Removing the anchor.} After removing the anchor by proper right
multiplication, the stabilizer is $SO(3)$ acting on $\Img\Hq$. Therefore
scalar Taylor coefficients are invariant tensors. There is no invariant
vector, so linear terms vanish. Odd invariant tensors of degrees three and
five are retained.

\emph{Order count.} A connected Wick graph on $n_v$ vertices has at least
$n_v-1$ internal contractions. Each vertex carries a prefactor at most
$g^{-2}$ and each contraction supplies $g^2$, so a retained term has the
form $g^{-2d}F_{r,d}$ with an integer $d\le1$, where $F_{r,d}$ has field
degree $r+2d$ and $r$ is the total order. The nonscalar terms with
$r\le4$ are listed below; all other combinations are scalars or forbidden
linear terms.
\[
\begin{array}{c|c|c|c}
 r&d&\text{field degree}&\text{slot}\\\hline
 2&1&4&bP_4\\
 2&0&2&I_2\ \text{(and the kick }\alpha)\\
 3&1&5&bP_5\\
 3&0&3&I_3\\
 4&1&6&bP_6\\
 4&0&4&I_4\\
 4&-1&2&b^{-1}J_2\ \text{(and the kick }\kappa/b)
\end{array}
\]

\emph{No cubic of total order one.} Only the quadratic energy-row vertex
$b(\abs{\mathfrak R}^2-\abs{\mathfrak R^{\rm aff}}^2)/2$ could produce one,
and its singleton expectation vanishes by
Lemma~\ref{appC4:lem:parity}(ii). The remaining vertices start at field
degree two or higher.
\end{proof}

\subsection{Parity-free cancellations}\label{appC4:sec:parity}

The step of \cite{OpenAI_R} removes several terms by symmetry or evenness.
The following lemma lists them, together with the property that removes
each one.

\begin{lemma}[Cancellations without parity]\label{appC4:lem:parity}
In the class the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The first derivative at alignment of an $SO(4)$-invariant scalar
error vanishes. The canonical map produces no linear field, and an
invariant function of one spin is constant.
\item The possible cubic of total order one in \Rcite{Lemma~5.4} has zero
singleton expectation.
\item The possible cubic of the mean-error vertex vanishes. The stationary
square begins in degree four. The odd Taylor slots of the analytic kinetic
density vanish. The ratio of Haar Jacobians has zero linear jet.
\item The even Gaussian guards of \Rcite{eqs.~(5.36), (5.38)} cancel the
odd fluctuation moments. A proper frame change acts on all tangent
coordinates by one color rotation. The positivity used in
Sections~\ref{appC4:sec:free}--\ref{appC4:sec:extraction} is positivity of the
free lifts and stacks, of a quadratic matrix, of a Gaussian covariance or of
a spherical stochastic kernel.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) At alignment the first derivative is a list of color covectors, one
for each site. Simultaneous $SO(3)$ conjugation fixes each covector. The
rotations by $\pi$ about two color axes have no common nonzero fixed
vector, so every covector vanishes. The same fact excludes a linear
canonical field. An invariant function of one spin is constant because
$SO(4)$ acts transitively on $S^3$ (Lemma~\ref{lem:proper-frame}(ii)).

(ii) The cubic contains a Gaussian field: at $Z=0$ both the exact row and
its affine row have zero first tangent, by the harmonic stack identity
(\Rcite{eq.~(4.9)}, or \Ccite{eq.~(4.8)} for inclined-first histories). Split the cubic by its Gaussian degree. Terms with one
or three Gaussian factors vanish because odd moments of a centered Gaussian
vanish. For a term with two Gaussian factors the covariance $C\otimes I_3$
leaves a linear field with an $SO(3)$-invariant coefficient, which
vanishes because there is no invariant color vector; equivalently, the
alternating tensor contracts to zero against the color identity
$\delta_{ab}$. The cubic without Gaussian factors is absent by the harmonic
identity. Thus the singleton cubic expectation is zero, which is the last
assertion of Lemma~\ref{lem:chiral-slots}.

(iii) The possible cubic of the mean-error vertex pairs the real quadratic
normal component of $m-m/\abs m$ with the imaginary linear tangent
component of $X'$, and vanishes by orthogonality. The stationary square
begins in degree four \Rcite{\S5.5}. The analytic kinetic density is a
quadratic form in the ambient spins. In the relative chart
$q=(\sqrt{1-\abs y^2},y)$ every ambient dot product has only even total
degree, so the odd Taylor slots of this density vanish; this is a property
of the kinetic density alone, and the odd interactions of the class (the
alternating tensors, $bP_5$ and $I_3$) are retained. The Haar Jacobian of
the exponential chart is $\sin^2\abs\xi/\abs\xi^2$, whose linear jet is
zero.

(iv) The guards are even functions of $Z$ under a centered Gaussian; they
impose no sign symmetry on $y$, on the spin density or on the
interactions. For a proper frame change $q\mapsto aqb^{-1}$,
$T\mapsto aTb^{-1}$,
\[
 \log\bigl((aqb^{-1})(aTb^{-1})^{-1}\bigr)=\Ad_a\log(qT^{-1}),
\]
and this common rotation preserves $C\otimes I_3$ even when the references
$T_x$ vary (Lemma~\ref{lem:proper-frame}). The positivity statement is
read off from Sections~\ref{appC4:sec:free}--\ref{appC4:sec:extraction}; the
positivity of the free lifts and stacks is that of \Rcite{Lemmas~4.1--4.2}
and \Ccite{Prop.~4.4}.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:C4-step}}\label{appC4:sec:proof}

\begin{proof}
We run the construction of \Rcite{\S\S5.2--5.7} for an ordinary step of an
admitted history and verify every stage whose hypotheses involve the
symmetry class. The proof has ten steps. Steps 1--7 prove parts (i)--(iv)
of the theorem, Step 8 fixes the order of constants and completes the
comparison, and Steps 9--10 prove parts (v) and (vi).

\emph{Step 1: free inputs.} The free data are those of
Section~\ref{appC4:sec:free}: \Rcite{Lemmas~4.1--4.2, A.1--A.2} for an
ordinary history, and \Ccite{Props.~4.3--4.4} (Theorem~\ref{thm:C3-scalar})
for an inclined-first history. Both are $C_4$-covariant, with the identities
and bounds of \Rcite{Lemmas~4.1--4.2}. The cell of the next observation is
an ordinary $L$-block, so its coordinate paths and its Poincar\'e and
mean-error bounds are the ordinary ones.

\emph{Step 2: cores and prepared factors.} Lemma~\ref{appC4:lem:cores}
verifies the core reserve, the protected chart, the window marginals and the
eight prepared classes on their derivative supports. It proves
\Rcite{Lemmas~5.2--5.3} in the class, including one marked discrepancy,
through \Rcite{Lemma~D.1, Cor.~D.2}, whose hypotheses are checked there.

\emph{Step 3: connected reassembly.} The support-hit bounds of
Lemma~\ref{appC4:lem:cores} give the tree condition \Rcite{eq.~(5.29)},
that is,~\eqref{tool:eq:tree-condition}, for the primitive majorants
$a_\alpha$ on their complete supports $S_\alpha$. Lemma~\ref{tool:lem:trees}
then bounds the rooted trees and the connected Mayer coefficients. Its
hypotheses involve only support intersections and loads, which a quarter
turn transports as whole objects. Disjoint complete supports
factor exactly (Lemma~\ref{appC4:lem:cores}, Step 5). Grouping full
selections by connected components and expanding the output-empty
background alone therefore gives the exact preliminary representation
\Rcite{eq.~(5.30)}. The mandatory inventory rule is preserved, and
Lemma~\ref{appC4:lem:masks}(ii) performs every later mask correction by the
same exact regrouping. The identities hold for finite truncations, and the
absolute majorant of Lemma~\ref{tool:lem:trees} justifies their limit and
all derivatives at issue. Signed weights are allowed.

\emph{Step 4: the canonical map.} For the principal finite Wick sums, the
order and tensor count of Lemmas~\ref{appC4:lem:extraction}(i)
and~\ref{appC4:lem:parity} includes every nonscalar term through order
four. Lemma~\ref{appC4:lem:commutant} gives exactly one scalar stiffness,
and
Lemmas~\ref{appC4:lem:packets}, \ref{appC4:lem:fixed-norm} and~\ref{appC4:lem:phases} give the complete
fixed-norm proof and the zero aggregate compensator after all phases. Hence
the extraction is exactly \Rcite{eq.~(5.32)} in the present convention. At
the order of a given old slot, only its singleton linear field map
contributes to its same-slot response, which is therefore at most $C/L$.
All other responses involve a bounded number of vertices and absolutely
summable kernels, and have finite bounds $C_L$ on the preceding caps. This
proves \Rcite{Lemma~5.4} in the class, including the independence of
$\alpha$ from the old $I_2$ and of $\kappa$ from the old $J_2$, and part
(iii) of the theorem (with Lemma~\ref{appC4:lem:inclined} for the inclined
observation).

\emph{Step 5: regular errors and accuracy of the extraction.}
Lemma~\ref{appC4:lem:extraction}(ii) proves \Rcite{Lemma~5.5} in the class
through eight derivatives for individual errors and seven for
discrepancies. For the accuracy of the formal extraction, inflate each
ordinary primitive of order $r$ by $g^{-0.96r}$ in the tree condition. Its
remaining factor $g^{0.04r}$ beats the fixed logarithmic losses and $M^2$,
and a connected term of order at least five keeps $g^{4.8}$. Fixed
derivative and logarithmic costs leave $C_Lg^{4.6}$ for values and
$C_Lg^{4.5}(u+\eps_h+\abs\lambda/H_j)$ for discrepancies, as in
\Rcite{eq.~(5.38)}; here $u$ is the shape discrepancy of
Section~\ref{subsec:R-framework}. Every nonisolated use of an old error has order
at least five and keeps its stronger cap. Exceptional terms and long
canonical paths have arbitrary power accuracy. The principal terms use a
common strengthened ball and an auxiliary even Gaussian guard, and Taylor
expansion through total order four costs $C_Lg^5\operatorname{poly}(M,p)$:
for a vertex carrying $b=g^{-2}$ this is expansion through field degree six,
whose next term is at most $C_Lb(Mt)^7=C_Lg^5\operatorname{poly}(M,p)$, and
for the Haar vertex field degree four suffices. Fixed higher normalized jets
have the same order, because each direction supplies a factor $t$ and each
inverse power of $t$ from a cutoff is paired with one.
Restoring full moments and full kernels costs exponentially small tails.
Each origin multiset is summed together with its phases before its symmetry
is used, so its answer is the map of Step 4. This proves the raw bounds
\Rcite{eq.~(5.39)}.

\emph{Step 6: normalization.} Normalize each nonwinding raw error orbit $i$
by its aligned value $v_i$ and its scalar affine Hessian $\mathfrak h_i$. A
unit affine direction at distance $r$ is bounded by $(1+r)^8$, so the
direction norm gives, with no load factor,
\[
 \abs{v_i}\le[f_i]_{8,j-1},\qquad
 \abs{\mathfrak h_i}\le C(t')^{-2}[f_i]_{8,j-1}.
\]
By Lemma~\ref{appC4:lem:commutant}, the scalar extraction removes the whole
affine Hessian. The identity \Rcite{eq.~(5.40)} is exact; its regular part
costs a fixed factor, and its last term is a covering correction
(Lemma~\ref{appC4:lem:masks}(ii)). Sum the bulk $v_i$ into the volume
scalar and the bulk $\mathfrak h_i$ into $\Delta=\sum_i\mathfrak h_i$. The
orbit-wise reset of Lemma~\ref{appC4:lem:extraction}(iii) costs
$C(t')^2\abs\Delta$, with $C$ fixed before $L$. The resets of the canonical
prefactors have higher field degree. Consequently \Rcite{eq.~(5.42)}
holds, with $\abs\Delta\le C_LH_j^{-1.05}$. Its marked version follows
from the same raw bounds and the factor $(t')^{-2}$ in the Hessian bound.
Averaging the output assignments over $C_4$, with exact masks
(Lemma~\ref{appC4:lem:masks}), preserves the density and these bounds, so
the output lies in the class.

\emph{Step 7: periods.} Bulk scalars are used on every admitted period.
Short complete lifted records have exactly their bulk formulas. A
disagreement has load at least $c_*n'/M'$, where $n'$ is the side of the
output torus and $c_*$ the constant of Definition~\ref{def:records}, and it carries the
reserved factor $e^{-c_*A_1n'/M'}$ from a reserved support exponent $A_1$.
Keep a constant or Hessian disagreement as a winding error with this
declared long record; multiplying a Hessian disagreement by $S_o$ recovers
its factor $(t')^2$ in the regular norm. By the scope paragraph of
Section~\ref{appC4:sec:phases}, folding and symmetry keep these records.
Thus the coupling and volume scalars remain bulk scalars, and every
period-dependent term remains in the error or covering lists of
\cite{OpenAI_R}. Steps 1--7 prove parts (i)--(iv) of the theorem, up to the
choice of constants.

\emph{Step 8: constants and comparison.} The constants are chosen in the
order of Section~\ref{app:constants}, so that no constant fixed before $L$
is replaced by a constant depending on $L$. The quantities of this appendix
enter that order as follows.
\begin{enumerate}[label=\textup{(\alph*)}]
\item Before $L$: a reserved support exponent $E_*$ and a dilation bound
$D_*$ for the finitely many tree, four-term orbit, mask and winding
operations. The norm contractions, reset moments and orbit unions of
Sections~\ref{appC4:sec:commutant}--\ref{appC4:sec:extraction} have
constants fixed at this stage.
\item The dyadic $L\ge\max(4,A_0,L_0)$ satisfies
\[
 E_*D_*/L<A/4,\qquad C_{\rm lead}e^{2E_*D_*}/L<1/16,
\]
the requirements of the free data (\Rcite{Lemma~4.2}, \Ccite{Prop.~4.4}) and
those of Lemma~\ref{appC4:lem:cores}. Here $C_{\rm lead}$
is the leading constant of the closed error bound \Rcite{eq.~(5.42)}, as in
the order of choices stated before \Rcite{eq.~(5.43)}: the constant $C$ of
the old-error response $C/L$ of Lemma~\ref{appC4:lem:extraction}(ii),
multiplied by the normalization and reset constants of Step~6. The factor
$e^{2E_*D_*}$ bounds the output weight of a record of load at most
$L^{1/4}$, whose output load is at most $2D_*$. The constant
$C_{\rm lead}$ uses only constants fixed before $L$, so it is independent
of $L$.
\item The seven caps are chosen successively. If slot $i$ has diagonal bound
$d\le C/L<1$ and the preceding slots contribute at most $F_i$, take
\[
 B_i\ge\max\Bigl\{\frac{F_i+1}{1-d},\ \norm{\mathbf P^+_{1,i}}_\sigma+1,\
 \norm{\mathbf P^-_{1,i}}_\sigma+1\Bigr\},
\]
where $\mathbf P^\pm_1$ are the output canonical vectors of the two
inclined first steps. They depend only on $L$ and the scalar prescription
(Proposition~\ref{prop:inclined-step}(ii) and
Lemma~\ref{appD:lem:canonical}(ii)), so this is possible once $L$ is fixed;
with these caps the first output of an inclined run lies within the caps
of the later ordinary steps. For differences write
$d'_i\le d\,d_i+\sum_{k<i}C_{ik,L}d_k$ for the slot discrepancies $d_i$.
Fix $\varrho_0\in(d,1)$ and choose positive weights $a_i$, from early to
late slots, so that
\begin{equation}
 \sum_{i>k}a_iC_{ik,L}\le(\varrho_0-d)a_k\qquad\text{for every }k .
 \label{appC4:eq:weights}
\end{equation}
For example, take $a_1=1$ and choose each $a_i$, $i>1$, below
$(\varrho_0-d)a_k/(7\max(1,C_{ik,L}))$ for every $k<i$; each column has at
most six later slots, so~\eqref{appC4:eq:weights} holds. Then
$\sum_ia_id'_i\le\varrho_0\sum_ia_id_i$, so the weighted discrepancy
$\sum_ia_id_i$ contracts with $\varrho_{\rm can}\le\varrho_0$. These
weights are fixed after $L$ and after the caps. The bound $C/L$ concerns
the diagonal responses; the complete map contracts in the weights $a_i$.
\item The degree $d_{\rm prim}$ exceeds the finitely many degrees of the
logarithmic, load and score losses, and $P_0\ge2d_{\rm prim}+2$.
\item $H$ is so large that all the explicit conditions \Rcite{eq.~(5.43)}
hold with the finitely enlarged $C_L,c_L$, uniformly for $H_j\ge H$. The
decisive ratios are
\begin{gather*}
 tM^{d_{\rm prim}}\to0,\qquad M^{d_{\rm prim}}/p^2\to0,\qquad T_j^2/t=H_j^{-0.48}/p,\\
 g^{4.6}/\delta_j=O(H_j^{-0.25}),\qquad
 g^{0.04}\operatorname{poly}(M,p)=o(M^{-2}),
\end{gather*}
and the reserve $c_Lp^2/M^{d_{\rm prim}}$ dominates $p^{3/10}$ and the fixed score
logarithms. Each condition follows from $P_0\ge2d_{\rm prim}+2$ or from a positive
power of $H_j$ dominating every fixed power of $\log H_j$.
\end{enumerate}
With these choices the regular cap renews, and the stronger seeded bound
$e^{-p^{3/10}}=o(w_{j-1})$ pays the mask and orbit corrections. The
coupling and history comparisons keep their own sizes through the common
prepared product. After division of the raw error discrepancy by
$\delta_{j-1}$, its higher-order remainder is small, since
$g^{4.5}/\delta_j=O(g^{0.4})$. The relative gas discrepancy has the
stronger reserve. Choose its weight and that of the error discrepancy
together with the triangular weights, and increase $H$ for the delayed
cross terms. This gives one rate $\varrho_{\rm sh}<1$, enlarged if
necessary to exceed $L^{-1}$, and the comparison bounds
\eqref{eq:R-shape}--\eqref{eq:R-coupling} with R's coupling forcing and
history forcing.

\emph{Step 9: history discrepancies.} In the proof of \Rcite{Thm.~5.1}
the free history enters the comparison only through differences of the
free kernels $K,P,C$, the lifts, the stacks $\ell,\mathcal M,\mathcal N$
and the windows; this is part of hypothesis~\ref{hyp:Rprime}. For two ordinary histories
\Rcite{Lemmas~4.1--4.2} bound these differences by
$C_LL^{-\min(h_1,h_2)}$. For two admitted histories that share their last
$m$ ordinary steps, after the current coarse frames are identified,
\Ccite{Prop.~4.3, eq.~(4.3)} bounds the difference of
precisions by $C(A_0/L^2)^m$, the differences of $P$, $C$ and of the lifts
by $C_L(A_0/L^2)^m$, and \Ccite{Prop.~4.4} gives the same factor for the
stacks; Corollary~\ref{cor:window-difference} transfers it to the windows.
Since $L\ge A_0$, $(A_0/L^2)^m\le L^{-m}$. Hence the raw-error discrepancy
bound of \Rcite{eq.~(5.39)} and the comparison bounds of Step 8 hold with
$\eps_h=L^{-m}$, and with $\eps_h=0$ for equal histories. This proves part
(v).

\emph{Step 10: canonical orbits.} Consider two canonical orbits within the
caps along admitted histories, and let $d_r$ be their weighted discrepancy
$\sum_ia_i\norm{\mathbf P_{1,i}-\mathbf P_{2,i}}_\sigma$ after $r$ common
ordinary steps. At the next common step the scalar data of the two
histories differ by $C_L\eps_r$, with $\eps_r=r_0^r$ and $r_0=A_0/L^2$,
by Step~9. Split the difference of the two outputs into an input change at
fixed data, which contracts with rate $\varrho_{\rm can}$ in the weights of
Step~8(c), and a data change at fixed input, which
Lemma~\ref{appD:lem:data} bounds by $C_L\eps_r$; that lemma uses only the
finite Wick formulas \Rcite{eqs.~(5.31)--(5.32)} and
Lemmas~\ref{appC4:lem:fixed-norm} and~\ref{appC4:lem:phases}. Hence
\[
 d_{r+1}\le\varrho_{\rm can}d_r+C_L\eps_r .
\]
If the chronological depth of an inclined-first history includes its
inclined observation, the common ordinary tail is shorter by one; this
changes only a factor $C_L$. Since $d_0\le C_L$ within the caps, iteration
gives
\begin{equation}
 d_h\le C_L\varrho_{\rm can}^h
 +C_L\sum_{r=0}^{h-1}\varrho_{\rm can}^{h-1-r}r_0^r
 \le C_L\hat\varrho^{\,h}
 \label{appC4:eq:orbit}
\end{equation}
for every fixed $\hat\varrho\in(\max(\varrho_{\rm can},r_0),1)$, with
$C_L$ depending on $\hat\varrho$, because the sum is at most
$h\max(\varrho_{\rm can},r_0)^{h-1}$. The kicks are finite Wick responses
with bounded coefficients. By Lemma~\ref{appD:lem:data} and their Lipschitz
dependence on the canonical input within the caps (Step~4), the kicks of
the two orbits differ by at most $C_L(d_h+r_0^h)\le C_L\hat\varrho^{\,h}$.
This proves part (vi), the convergence statement of \Rcite{Lemma~5.4} for
admitted histories. The transients of the inclined orbits are treated in
Proposition~\ref{prop:inclined-canonical}.
\end{proof}
\section{Rectangular and sheared periods}\label{app:periods}

This appendix proves Proposition~\ref{prop:rectangles}. The construction
of~\cite{OpenAI_R} is carried out in the bulk and on square tori of side
$mL^j$, with $m$ dyadic and $m\ge C_{\rm adm}M_0$ \Rcite{\S5.1}. The volume
comparison of Section~\ref{sec:volume} needs rectangles, some of whose sides
carry a factor $25$, and the inclined trajectories need sheared periods. Our
strategy is to run the arguments of~\cite{OpenAI_R} on these periods without
change, and to check every place where they use the square shape or the
dyadic side. There are four such places; that there are no others is part
of hypothesis~\ref{hyp:Rprime}.
\begin{enumerate}[label=\textup{(\alph*)}]
\item The size condition on the period and the definition of short records
use the side $mL^j$.
\item The finite Fourier grids, the folding of the free operators and the
cell partition use the square period.
\item The matched-endpoint theorem \Rcite{Thm.~7.2} carries the volume
factor $m^2$.
\item Seam reflection positivity is proved on squares, and the chessboard
estimate in the proof of joint rarity \Rcite{Lemma~8.3} bisects a dyadic
array of tiles.
\end{enumerate}
For~(a) we replace the side of the square by the length of the shortest
nonzero period of each layer. For~(b) we show that the free identities need
only the divisibility of the period by the lattice of cell translations.
For~(c) we show that every extracted scalar is a bulk scalar, so that the
terminal volume $\abs a$ takes the place of $m^2$. For~(d) we prove
reflection positivity for arbitrary even sides and the chessboard estimate
for even numbers of tiles.

The arguments are those of \Rcite{\S\S4--5, 7--8}, carried out on the
listed periods. The aspect inventory is that of \Ccite{eq.~(13.5)}, used there for
the $O(3)$ model, and the shortest-period convention for records on
rectangles is that of \Ecite{\S7.3}. The new ingredients are the records on
nonsquare and sheared quotients, the character fibers of the inclined cells,
and the chessboard estimate for even numbers of tiles.

{\small
\begin{center}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.42\textwidth}>{\raggedright\arraybackslash}p{0.50\textwidth}@{}}
\toprule
Statement & Proved in\\
\midrule
Lemmas~\ref{lem:folding}, \ref{lem:short-lifts} & Section~\ref{appC:sec:folding}\\
Proposition~\ref{prop:rectangles}(i) & Sections~\ref{appC:sec:admission}--\ref{appC:sec:records}\\
Proposition~\ref{prop:rectangles}(ii) & Section~\ref{appC:sec:matching}\\
Proposition~\ref{prop:rectangles}(iii) & Sections~\ref{appC:sec:endpoint}--\ref{appC:sec:rp}\\
Proposition~\ref{prop:rectangles}(iv) & Section~\ref{appC:sec:scalars}\\
Assembly and order of constants & Section~\ref{appC:sec:proof}\\
Integer geometry of the sheared periods & Section~\ref{appC:sec:sheared}\\
\bottomrule
\end{tabular}
\end{center}
}

The next table lists the passages of~\cite{OpenAI_R} that use the square
shape or the dyadic side of the period, and their replacements.

{\small
\begin{center}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.33\textwidth}>{\raggedright\arraybackslash}p{0.36\textwidth}>{\raggedright\arraybackslash}p{0.23\textwidth}@{}}
\toprule
Passage of \cite{OpenAI_R} & Replacement & Here\\
\midrule
Size condition $m\ge C_{\rm adm}M_0$ and short records \Rcite{\S5.1}, side $mL^j$ & shortest period $n_j$ of each layer; $C_{\rm adm}$ chosen after $L$ & Lemma~\ref{appC:lem:admission}, Definition~\ref{appC:def:short}, Lemma~\ref{appC:lem:records}\\
Fourier grids and folding of the free operators \Rcite{\S4} on square periods & character fibers of a general cell lattice; folding & Lemmas~\ref{lem:folding}, \ref{appC:lem:fibers}; Section~\ref{appC:sec:fourier}\\
Period argument at the end of \Rcite{\S5.7} & bulk extraction; anisotropic affine Hessians kept in winding errors & Lemma~\ref{appC:lem:scalars}\\
Volume factor $m^2$ in \Rcite{Thm.~7.2}, proof of \Rcite{eq.~(7.6)} & terminal volume $\abs a$; one compared layer fewer for inclined runs & Section~\ref{appC:sec:matching}\\
Data (EP1)--(EP3) on square tori, \Rcite{\S8.8} & the same verification for arbitrary sides & Lemma~\ref{appC:lem:endpoint}\\
Seam reflection positivity \Rcite{\S8.8}; dyadic bisection in the proof of \Rcite{Lemma~8.3} & reflection positivity for even sides; chessboard estimate for even numbers of tiles & Lemmas~\ref{appC:lem:rp}--\ref{appC:lem:rarity}\\
\bottomrule
\end{tabular}
\end{center}
}

\paragraph{Conventions.}
The sets $\mathbb W$, $\mathbb W_{25}$ and $\mathcal R_{\rm asp}$, the
lattices $\Gamma_j(a)$ and $\Gamma_{\pm,N}(W)$, the tori $\Lambda_{L^ja}$ and
the volume $\abs a=W_1W_2$ are those of Proposition~\ref{prop:rectangles},
and $l=5L$. A \emph{listed period} is a member of~\eqref{eq:aspect-list}: an
\emph{axis member} $\Lambda_{L^ja}$ or a \emph{sheared member}
$\Z^2/\Gamma_{\pm,N}(W)$. For a trajectory on a listed period, $\Gamma_j$
denotes its period lattice at layer $j$, in the coordinates of that layer:
$\Gamma_j=\Gamma_j(a)$ for an axis member, and $\Gamma_N=\Gamma_{\pm,N}(W)$,
$\Gamma_j=WL^j\Z^2$ for $0\le j<N$, for a sheared member. Let
$n_j=\min\{\abs v_1:v\in\Gamma_j\setminus\{0\}\}$ be the $\ell^1$ length of a
shortest nonzero vector of $\Gamma_j$. This is the quantity $\ell_{\Gamma_j}$
of the compatibility condition stated before
Proposition~\ref{prop:inclined-step} and of Lemma~\ref{lem:short-lifts}.
For $v=(v_1,v_2)\in\Z^2$ one
has $\abs{5O_\pm v}_1=\abs{3v_1\mp4v_2}+\abs{\pm4v_1+3v_2}$, which equals $7$
if $v=\pm\mathbf e_i$ and is at least the Euclidean length $5\abs v\ge5\sqrt2$
otherwise. Hence
\begin{equation}
 n_j=\begin{cases}
 \min(W_1,W_2)\,L^j & \text{for an axis member},\\
 7WL^N\ \text{if }j=N,\quad WL^j\ \text{if }0\le j<N
 & \text{for a sheared member}.
 \end{cases}
 \label{appC:eq:shortest}
\end{equation}
The nonzero vectors of $\Gamma_{\pm,N}(W)$ also have Euclidean length at
least $5WL^N$.

The step from layer $j$ to layer $j-1$ has a \emph{cell matrix}
$\mathsf B$: $\mathsf B=L\,I$ for the ordinary blocks, and $\mathsf B=lO_\pm$
for the inclined cells (the matrix $A_P$ of Section~\ref{sec:hierarchy}). Its
cells are the translates $\cB_Y=\cB_0+\mathsf BY$, $Y\in\Z^2$, and their
sampled weights and tag laws are transported by the same translations
(\Rcite{\S4}, \Ccite{Lemma~4.1}). The scales $H_j,M_j,p_j,t_j$ and the caps
$\delta_j,w_j$ are those of~\eqref{eq:layer-scales}, \eqref{eq:regular-cap}
and~\eqref{eq:mandatory-cover}, and the exponent of the error and covering
norms is $A=64$. At the terminal layer we write $t=t_0$ and $p=p_0$, so that
$Ht^2=p^2$. Records, loads and complete supports are those of
Definition~\ref{def:records}. Constants $C,c$ are fixed before $L$;
constants $C_L,c_L$ may depend on $L$; constants $C_H,c_H,d_H$ may depend on
$L$, $P_0$ and $H$. None of them depends on the listed period, the depth, the
layer or the terminal coupling in $I_H$. We write
$\operatorname{poly}(\cdot)$ for a fixed polynomial.

\subsection{Folding and short lifts}\label{appC:sec:folding}

Periodic formulas are obtained from bulk formulas by folding. The
following elementary facts hold for every finite-index period lattice
$\Gamma\subset\Z^2$.

\begin{lemma}[Folding]\label{lem:folding}
Let $K(x,y)=k(y-x)$ be a translation-covariant scalar or matrix kernel on
$\Z^2$ with $\sup_x\sum_ye^{c\abs{x-y}}\norm{K(x,y)}<\infty$, and put
$K_\Gamma(\bar x,\bar y)=\sum_{\gamma\in\Gamma}K(x,y+\gamma)$. With the
quotient distance $d_\Gamma$,
\[
 \sup_{\bar x}\sum_{\bar y}e^{cd_\Gamma(\bar x,\bar y)}
 \norm{K_\Gamma(\bar x,\bar y)}\le\sup_x\sum_ye^{c\abs{x-y}}\norm{K(x,y)},
\]
and the same holds for column sums and finite differences. Folding commutes
with adjoints and with absolutely convergent products. If the Fourier symbol
of $K$ lies between $cI$ and $CI$, the folded operator has the same spectral
bounds. The same statements hold for kernels covariant under a block
lattice, after recording the finitely many fine-site phases as matrix
indices.
\end{lemma}

\begin{proof}
For every summand $d_\Gamma(\bar x,\bar y)\le\abs{x-y-\gamma}$; summing
over quotient representatives and $\gamma\in\Gamma$ reproduces the full
lattice sum. Finite differences commute with translations. For a product,
rearrange the absolutely convergent double sum and replace the
intermediate representative and its translate by one lattice site; this is
the fold of the bulk product. The characters of $\Z^2/\Gamma$ sample the
bulk symbol on the finite dual group of $\Gamma$, which gives the spectral
bounds. If a bulk inverse has summable kernel, its fold is the inverse of
the folded operator.
\end{proof}

\begin{lemma}[Short lifts]\label{lem:short-lifts}
Let $\ell_\Gamma$ be the $\ell^1$-length of the shortest nonzero vector
of $\Gamma$, and measure balls in the $\ell^1$ distance. A local formula
whose complete support and recorded joining paths lie in a ball of radius
$R<\ell_\Gamma/4$ has an injective lift to $\Z^2$. If its primitive kernels
have range below $R$, its quotient formula coincides with the lifted bulk
formula. For exponentially decaying kernels, the images other than the
chosen lift have displacement at least $\ell_\Gamma-2R$, and their
contribution obeys the corresponding bulk tail bound of
Lemma~\ref{lem:folding}.
\end{lemma}

\begin{proof}
Two points of the ball differ by less than $2R<\ell_\Gamma$, so they are not
congruent modulo $\Gamma$; hence the lift is injective and all finite-range
entries agree. Two lifts of the same pair differ by a nonzero period, so a
second lift has displacement at least $\ell_\Gamma-2R$.
\end{proof}

Whether a record is short or winding is decided by its lifted record
(Definition~\ref{def:records}); an edge that crosses the boundary of a
chosen fundamental domain may have a short lift.

\subsection{Admission of the listed periods}\label{appC:sec:admission}

\begin{definition}[Geometric admission]\label{appC:def:admission}
Let $j\ge1$, let $\Gamma_j\subset\Z^2$ be a period lattice at layer $j$, and
let $\mathsf B$ be the cell matrix of the step from layer $j$. The period is
\emph{geometrically admitted} at layer $j$ if
\[
 \Gamma_j\subset\mathsf B\Z^2\qquad\text{and}\qquad n_j\ge C_{\rm adm}M_j .
\]
Its coarse period lattice is then $\Gamma_{j-1}=\mathsf B^{-1}\Gamma_j$. A
terminal period $\Gamma_0$ is geometrically admitted if
$n_0\ge C_{\rm adm}M_0$.
\end{definition}

If $\Gamma_j\subset\mathsf B\Z^2$, the translation by
$\gamma=\mathsf B\gamma'\in\Gamma_j$ maps each cell $\cB_Y$, with its weights
and tag law, onto $\cB_{Y+\gamma'}$. The cells and the observation kernel
therefore descend to $\Z^2/\Gamma_j$, and the output lives on
$\Z^2/\Gamma_{j-1}$. Geometric admission concerns the period only. As in
Theorem~\ref{thm:R-step}, iterating a step also requires that each output
coupling lie in the next admitted band $[H_{j-1}/2,2H_{j-1}]$; we call this
the \emph{kinetic qualification}. It is the same on every period.

\begin{lemma}[Admission]\label{appC:lem:admission}
Let $L\ge4$, and let $H$ be so large that $M_j\le2M_{j-1}$ for every
$j\ge1$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item For every listed period and every $j\ge0$,
\begin{equation}
 \frac{n_j}{M_j}\ge\frac{n_0}{M_0}\Bigl(\frac L2\Bigr)^j .
 \label{appC:eq:size}
\end{equation}
\item $\Gamma_j(a)=L\,\Gamma_{j-1}(a)$ for $j\ge1$. Hence the ordinary
blocking descends to every axis quotient, and exactly $L^2$ fine sites lie
over each coarse site.
\item $\Gamma_{\pm,N}(W)=lO_\pm\bigl(WL^{N-1}\Z^2\bigr)$. Hence the inclined
cells of sign $\pm$ descend to $\Z^2/\Gamma_{\pm,N}(W)$, each cell has
$\abs{\det(lO_\pm)}=25L^2$ sites, and the coarse period lattice is the axis
square $WL^{N-1}\Z^2$. All later steps of a sheared member are ordinary
steps on axis squares.
\end{enumerate}
Consequently, if $W_*\ge C_{\rm adm}M_0$, every listed period is
geometrically admitted at every layer.
\end{lemma}

\begin{proof}
(i) Since $H_j-H_{j-1}=\gamma$, the ratio $(\log H_j)^2/(\log H_{j-1})^2$
tends to one as $H\to\infty$, uniformly in $j$. With the integer rounding in
$M_j=\lceil(\log H_j)^2\rceil$ this gives $M_j\le2M_{j-1}$ for large $H$, as
in \Rcite{\S5.1}, and hence $M_j\le2^jM_0$. By~\eqref{appC:eq:shortest},
$n_j\ge n_0L^j$ for both kinds of members, which gives~\eqref{appC:eq:size}.

(ii) The identity is immediate from the definition. It gives
$\Gamma_j(a)\subset L\Z^2$, and the number of fine sites over a coarse site
is $\abs{\Z^2/\Gamma_j(a)}/\abs{\Z^2/\Gamma_{j-1}(a)}=L^2$. Only the factor
$L$ of one step is used, so the two sides may be unequal, and either of them
may carry the factor $25$.

(iii) The identity is $5WL^NO_\pm=WL^{N-1}\cdot lO_\pm$. By
\Ccite{Lemma~4.1} the inclined cells satisfy
$\cB^\pm_{Y+u}=\cB^\pm_Y+lO_\pm u$ for $u\in\Z^2$, and their sampled weights
and tag laws obey the same identity; this gives the descent. The number of
sites of a cell is the index $\abs{\det(lO_\pm)}=l^2$ of its translation
lattice \Ccite{Lemma~4.1}, and the coarse lattice is
$(lO_\pm)^{-1}\Gamma_{\pm,N}(W)=WL^{N-1}\Z^2$.

Finally, $n_0=\min(W_1,W_2)$ for an axis member and $n_0=W$ for a sheared
member, so $n_0\ge W_*\ge C_{\rm adm}M_0$, and~\eqref{appC:eq:size} gives
$n_j\ge C_{\rm adm}M_j$ for every $j$. Together with~(ii) and~(iii) this is
geometric admission at every layer.
\end{proof}

\paragraph{The constant $C_{\rm adm}$.}
The admission constant $C_{\rm adm}$ of Section~\ref{subsec:R-framework} is
chosen here, once, after $L$. In~\cite{OpenAI_R} it is fixed large for the
finite neighborhoods of a step; that the proofs of~\cite{OpenAI_R} allow it
to be chosen after $L$ is part of hypothesis~\ref{hyp:Rprime}. We choose it
so large that the following two requirements hold at every layer of a geometrically admitted period, for the
ordinary and the inclined steps, with or without sources.
\begin{enumerate}[label=\textup{(\alph*)}]
\item Every bounded primitive neighborhood of a step embeds injectively in
the quotient. These are the numerical rows and kernels, the windows and the
status queries of \Rcite{App.~C}, and the read neighborhoods of single source
letters in the source step (Appendix~\ref{app:sources}), each with its fixed
collar; their diameters are at most a fixed multiple of $M_j$, the multiple
depending on $L$.
\item Every record of load at most $l^{1/4}$, where $l=L$ at an ordinary step
and $l=5L$ at the inclined step, is short in the sense of
Definition~\ref{appC:def:short} below, together with the enlarged balls on
which the proof of \Rcite{Lemma~5.5} transfers such records and the output
good-field balls of the source step (Section~\ref{appF:sec:prediction}).
Thus the records of the small-load part of that proof are nonwinding.
\end{enumerate}
Unions of these neighborhoods need not embed, and a whole core may wind
around the quotient. For instance, for $q_x=(-1)^{x^0+x^1}\mathbf 1$ on an
even torus every bond is a seed, and the core of the single component fills
the torus. A calculation whose
complete lifted record is long is kept as a winding record
(Section~\ref{appC:sec:records} and Lemma~\ref{appC:lem:scalars}), and the
exterior matrices and windows of a core are principal restrictions on the
quotient itself (paragraph ``Windows and factorization'' in
Section~\ref{appC:sec:fourier}). By~\eqref{appC:eq:size}, (a) and (b) hold
on every listed period once $W_*\ge C_{\rm adm}M_0$. At the first step of a
sheared member the nonzero periods have $\ell^1$ length at least
$n_N=7WL^N$ and Euclidean length at least $5WL^N$, so a fixed enlargement of
$C_{\rm adm}$ gives these margins for the inclined cells as well.

\paragraph{Bulk trajectories.}
By Lemma~\ref{appC:lem:scalars} below, the couplings, kicks and kinetic
increments extracted at each step are the bulk ones. An admitted ordinary
trajectory of Proposition~\ref{prop:R-shooting} therefore has the same
couplings on every listed axis period, and its admission and shooting
conditions do not depend on the period. For a trajectory with an inclined
first observation, Proposition~\ref{prop:inclined-step} gives the first
output coupling and its membership in the next admitted band; the later
admission argument uses the bulk kicks and is again independent of the
quotient.

\paragraph{The periods used in Sections~\ref{sec:volume}--\ref{sec:hierarchy}.}
The rectangles $\Lambda_a$, $a\in\mathcal P$, of Section~\ref{sec:volume} have
sides in $\mathbb W_{25}$, at least $W_*$, with ratios in
$\mathcal R_{\rm asp}$ (Section~\ref{vol:endpoints}); hence
$\Lambda_{L^ja}\in\mathfrak P^{\rm ax}_j$ for $a\in\mathcal P$ and $j\ge0$.
The tilted period lattices of Lemma~\ref{lem:tilted-periods} and the tori
$T^P_{N,M}$ of Section~\ref{sec:hierarchy} are $\Gamma_{P,N}(M)$ with
$M=2^k\Mref$, a power of two at least $2W_*$ (Theorem~\ref{thm:volume});
they are sheared members. The two inclined regulators of
Section~\ref{traj:subsec:regulators} are placed on the tori
$\R^2/5M_kO_+\Z^2$ with mesh $a_N=L^{-N}$ and $M_k=2^k\Mref$. In the
lattice coordinates of the $(\mathrm{Id},0)$-regulator the period lattice
is $L^N\cdot5M_kO_+\Z^2=\Gamma_{+,N}(M_k)$. In those of the
$(O_+^2,\tau_N)$-regulator it is
$L^NO_+^{-2}\cdot5M_kO_+\Z^2=5M_kL^NO_-\Z^2=\Gamma_{-,N}(M_k)$, since
$O_+^{-1}=O_-$. Both are sheared members, since $M_k\ge2W_*$.

\subsection{Fourier grids and folded operators}\label{appC:sec:fourier}

The free operators of a step are the bulk operators of \Rcite{\S4} and
\Ccite{\S4}, folded onto the period. We check that their identities and
bounds hold on every geometrically admitted period, with the constants of
the bulk.

\begin{lemma}[Character fibers]\label{appC:lem:fibers}
Let $\Gamma_j\subset\mathsf B\Z^2$ and $\Gamma_{j-1}=\mathsf B^{-1}\Gamma_j$.
Say that a character $x\mapsto e^{ik\cdot x}$ of $\Z^2/\Gamma_j$ lies over
the character $Y\mapsto e^{ip\cdot Y}$ of $\Z^2/\Gamma_{j-1}$ if
$\mathsf B^Tk\equiv p$ modulo $2\pi\Z^2$. Every character of $\Z^2/\Gamma_j$
lies over exactly one $p$, and the characters over $p$ are
\[
 k_m=\mathsf B^{-T}(p+2\pi m),\qquad m\in\Z^2/\mathsf B^T\Z^2 .
\]
They are distinct, and there are $\abs{\det\mathsf B}$ of them. For an axis
quotient, $\mathsf B=L\,I$, the coarse characters are
$p_i\in2\pi\Z/(W_iL^{j-1})$ modulo $2\pi$, and the characters over $p$ are
the aliases $k_l=(p+2\pi l)/L$, $l\in(\Z/L\Z)^2$, of \Rcite{\S4}. For the
inclined cell there are $l^2=25L^2$ characters over each $p$.
\end{lemma}

\begin{proof}
The characters of $\Z^2/\Gamma_j$ are the $k$, modulo $2\pi\Z^2$, with
$k\cdot\gamma\in2\pi\Z$ for all $\gamma\in\Gamma_j$. If
$\gamma=\mathsf B\gamma'$ with $\gamma'\in\Gamma_{j-1}$, then
$(\mathsf B^Tk)\cdot\gamma'=k\cdot\gamma$. Hence a character $k$ of
$\Z^2/\Gamma_j$ lies over the character $p=\mathsf B^Tk$ of
$\Z^2/\Gamma_{j-1}$, and over no other. Conversely
$k_m\cdot\gamma=(p+2\pi m)\cdot\gamma'\in2\pi\Z$, so each $k_m$ is a
character, and $\mathsf B^Tk_m\equiv p$. Two of them coincide modulo
$2\pi\Z^2$ exactly when $2\pi\mathsf B^{-T}(m-m')\in2\pi\Z^2$, that is,
$m-m'\in\mathsf B^T\Z^2$, a subgroup of index $\abs{\det\mathsf B}$. Every
$k$ with $\mathsf B^Tk\equiv p$ is of the form $k_m$. For $\mathsf B=L\,I$
and $\Gamma_{j-1}=\Gamma_{j-1}(a)$ these formulas reduce to the stated ones.
\end{proof}

\paragraph{Free identities.}
By Lemma~\ref{appC:lem:fibers}, on every axis quotient the fine characters
over a coarse character are R's aliases, distinct and exhaustive.
Character orthogonality gives a fine field the norm $L^2\sum_l\abs{u_l}^2$
per coarse cell, which is R's normalization \Rcite{\S4}, for any two periods.
Consequently the precision recursion \Rcite{eq.~(4.1)}, with its
continuation at the zero mode, and the formulas \Rcite{eqs.~(4.2)--(4.4)}
for the prediction, its derivative and the covariance, are the same finite
matrix identities at the sampled coarse momenta. Completing the positive
square gives \Rcite{eq.~(4.6)}, and products of the same matrices give
\Rcite{eqs.~(4.7)--(4.11)}. These identities hold for arbitrary $W_1,W_2$,
equal or not, dyadic or not. The dilation $L^h$ in the alias shells of
\Rcite{Lemmas~A.1--A.2} belongs to the free history, not to the period;
these analytic strip estimates are proved before sampling and keep their
constants on every grid. For the inclined cell each fiber has $25L^2$
characters. The scalar bounds and positive identities of this geometry are
\Ccite{Props.~4.3--4.4} (Theorem~\ref{thm:C3-scalar}), applied componentwise
to the three tangent colors as in Proposition~\ref{prop:inclined-step}, and
Lemma~\ref{appC:lem:admission}(iii) verifies their quotient hypothesis.

\paragraph{Folded operators.}
For an exponentially summable bulk kernel $K$, with its blocking phases
retained as matrix indices, the folded kernel is
$K_\Gamma(\bar x,\bar y)=\sum_{\gamma\in\Gamma}K(x,y+\gamma)$, where $\Gamma$
is the period of the domain. For a map between fine and coarse fields, such
as the prediction $P$ or the fine-output part of $\mathcal M$, the coarse
argument is folded over the coarse period, and both arguments are compared
in the fine metric, each coarse site being placed at the center of its cell,
as in the free estimates. Lemma~\ref{lem:folding} gives the folded weighted
row, column and finite-difference bounds, for every fixed exponential moment
and with the bulk constants, and shows that folding commutes with adjoints
and with absolutely convergent products. On the
finite characters the folded operator has the bulk symbol, sampled on the
dual grid. Hence massive inverses and positive square roots fold: their
folded kernels are the kernels of the inverses and square roots of the
sampled symbols, and they obey the exponential bounds of the free lemmas.
The massless inverse $K_h^{-1}$ enters only through the symbol recursion
\Rcite{eq.~(4.1)} and the prediction formula \Rcite{eq.~(4.2)}, with the zero mode resolved by continuation as above. Thus
every free moment, ellipticity and parameter-difference bound used
in~\cite{OpenAI_R} or in Appendix~\ref{app:C4} holds on every listed period,
with the same constants.

\paragraph{Windows and factorization.}
The Gaussian windows of a step are the principal window inverses of
Lemma~\ref{thm:window}, built from the empty-pattern matrix
\[
 A_\varnothing=d^*\mathsf A_h^*\mathsf A_hd+Q^*Q
\]
of \Rcite{App.~C} and the exterior $E$ of the frozen pattern. Every row
incident on an exterior column is selected, exactly as in \Rcite{App.~C}
before \Rcite{Lemma~C.2}, so the exterior matrix is the principal restriction
$A_\varnothing[E,E]$. Each window and its complete status neighborhood embed in the
quotient by the choice of $C_{\rm adm}$. The cells descend to the quotient:
the blocks partition an axis quotient by Lemma~\ref{appC:lem:admission}(ii),
and the inclined cells partition a sheared quotient by
Lemma~\ref{appC:lem:admission}(iii). Lemma~\ref{tool:lem:exterior}
therefore gives $c_lI\le A_\varnothing[E,E]\le C_lI$ with exponential row and
column bounds, uniformly in $E$ and in the period. The exponential
conjugation in the proof of Lemma~\ref{thm:window} uses the quotient
distance, which is Lipschitz, and its commutator is bounded by the folded row
sums of Lemma~\ref{lem:folding}. Hence the window bounds
\Rcite{eq.~(5.18)} hold with their positive lower bound and their exponential
window error, and Lemma~\ref{thm:window} and its two corollaries hold with
period-independent constants. Finally, the hypotheses of \Rcite{Lemma~C.2}
hold on the quotient: the window covariance has the same finite range, all
positive and negative status reads are recorded, and disjoint complete
supports have zero cross covariance and disjoint Haar and tag variables. The
exact factorization of \Rcite{Lemma~C.2} follows.

\subsection{Short records and the local step}\label{appC:sec:records}

\begin{definition}[Short records on listed periods]\label{appC:def:short}
At layer $j$ of a trajectory on a listed period, a record of load $s$ is
\emph{short} if $s<c_*n_j/M_j$, and \emph{winding} otherwise. The constant
$c_*$ is so small that $Cc_*<1/2$, where $CM_js$ bounds the diameter, in the
lift, of a record of load $s$ together with its complete support
(Definition~\ref{def:records}).
\end{definition}

For a square of side $mL^j$ one has $n_j=mL^j$, and this is the convention of
Definition~\ref{def:records}. Records keep their lifted displacements before
folding, so their lengths are measured in the lift.

\begin{lemma}[Short and winding records]\label{appC:lem:records}
At every layer of a trajectory on a listed period, the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item A short record, its complete support and all its queries lift
injectively to $\Z^2$. A calculation whose complete lifted record is short
coincides with its bulk calculation.
\item Projection to the next layer maps a winding record to a winding
record, at the ordinary steps and at the inclined step.
\item For every fixed output exponent $A'$,
\begin{equation}
 e^{A's'-As}\operatorname{poly}(1+s)
 \le e^{A'D_*}\operatorname{poly}(1+s)\,e^{-(A-A'D_*/L)s},
 \label{appC:eq:payment}
\end{equation}
where $s'$ is the projected load; at the inclined step $l$ replaces $L$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) Two points of a short lifted record differ by a vector of $\ell^1$
length at most $CM_js<Cc_*n_j<n_j/2$, so this vector is not a nonzero
period. Hence the record, its complete support and its queries lift
injectively. Every entry of a folded free operator is the sum over its
lifted paths, and every primitive choice keeps
its complete lifted record \Rcite{\S5.7}. A calculation whose complete lifted
record is short therefore reads only lifted paths inside an injectively
lifted set, and it coincides with its bulk calculation, as in
Lemma~\ref{lem:short-lifts}.

(ii) Let the input record be winding, $s\ge c_*n_j/M_j$. At an ordinary step
$n_{j-1}=n_j/L$ by~\eqref{appC:eq:shortest}, and the projection bound
$s'\ge4s/L$ of \Rcite{eq.~(5.4)} gives, with $M_j\le2M_{j-1}$,
\[
 s'\ge\frac{4c_*n_j}{LM_j}=\frac{4c_*n_{j-1}}{M_j}
 \ge\frac{2c_*n_{j-1}}{M_{j-1}} .
\]
At the inclined step the projection bound is $s'\ge4s/l$
(Lemma~\ref{appD:lem:joint}, Step~6), and
$n_N/l=\frac75WL^{N-1}\ge n_{N-1}$, so the same inequality holds.
Enlargements only add load, and unused load is retained.

(iii) The upper projection bound $s'\le D_*(1+s/L)$ \Rcite{eq.~(5.4)}, with
$l$ in place of $L$ at the inclined step, gives
$A's'\le A'D_*+A'D_*s/L$. Once $L$ is so large that $A'D_*/L\le A/4$, the
last factor in~\eqref{appC:eq:payment} is at most $e^{-3As/4}$, which pays
the polynomial.
\end{proof}

Counts of anchors, reads and windows on a quotient are at most the counts of
the corresponding lifted positions. The reserve in~\eqref{appC:eq:payment}
therefore pays the tree placements and the load polynomials, as
in~\cite{OpenAI_R}.

\paragraph{Symmetry on general quotients.}
An axis rectangle with $W_1\ne W_2$ need not admit a quarter-turn
automorphism, and the unfolded construction applies to general compatible
periods without assuming any symmetry of the quotient. The spatial
covariance of the class (Definition~\ref{def:C4-class}(i), or the dihedral
covariance of~\cite{OpenAI_R} for ordinary histories) is imposed on the bulk
lists and on the injectively lifted short packets. A finite winding list is
transported by a quarter turn together with its whole period lattice, onto
the corresponding list for the rotated period. Symmetrization of quadratic
arrays (Definition~\ref{def:C4-class}(iii)), phase summation
(Definition~\ref{def:C4-class}(iv)) and affine compensation are performed on
the bulk lists, before folding, and the affine Hessian is tested on unfolded
affine fields. This is the scope of \Rcite{Lemma~B.1} and of the remark
following it, and of the coefficient estimates of
Appendix~\ref{app:C4}. Short errors are bulk packets and have
zero value and zero affine Hessian at the identity. Winding errors carry no
affine normalization: by the choice of $C_{\rm adm}$ their loads exceed
$L^{1/4}$, so the proof of \Rcite{Lemma~5.5} treats them in its large-load
part, where direct composition and the spare size exponential replace the
affine cancellation. Consequently only the isotropic bulk Hessians enter the
bulk kinetic coefficient.

\paragraph{The local step.}
The proof of \Rcite{Thm.~5.1}, and its quarter-turn version in
Appendix~\ref{app:C4}, is a composition of estimates each of which reads a
bounded neighborhood or a lifted record, and of sums of such estimates over
anchors. We show that each of them holds on every geometrically admitted
axis period, with the bulk constants. The proof has six steps.

\emph{Step 1: cores.} The energy ledger \Rcite{eqs.~(5.14)--(5.16)} and the
core reserve \Rcite{eq.~(5.17)} are sums of assigned local rows. The bounded
neighborhood of each row embeds injectively by requirement~(a) on
$C_{\rm adm}$, so each row and its bound are those of the bulk, with the
folded row and column constants of Lemma~\ref{lem:folding}. The sums over
the rows of a core use only these local bounds, so they hold also when the
whole core winds around the quotient. The exterior matrices are principal
restrictions on the quotient, with the bounds of the paragraph ``Windows and
factorization'' above. Hence \Rcite{Lemma~5.2} and the core, failure and
ratio envelopes of \Rcite{\S5.3} hold.

\emph{Step 2: the joint estimate.} The hypotheses of \Rcite{Lemma~D.1,
Cor.~D.2} (Lemmas~\ref{lem:R-joint} and~\ref{lem:R-reserve}) are the covariance upper bound, the
endpoint loads, the complete read unions and the reserves. On the quotient
the covariance is the folded window covariance, with the same bound, and the
loads, read unions and reserves are those of the lifted records. Counts on
the quotient are at most the counts of lifted positions. Hence
\Rcite{Lemma~5.3} holds.

\emph{Step 3: connected sums.} The tree condition \Rcite{eq.~(5.29)}
involves support intersections and support-hit sums only, and a support-hit
sum on the quotient is at most the sum over lifted positions. Hence
Lemma~\ref{tool:lem:trees} applies, and the representation
\Rcite{eq.~(5.30)} holds.

\emph{Step 4: canonical map.} The canonical coefficients are computed from
the bulk lists. A calculation whose complete lifted record is short
coincides with its bulk calculation (Lemma~\ref{appC:lem:records}(i)), and
every disagreement is kept as a winding error (Lemma~\ref{appC:lem:scalars}).
Hence the canonical contractions are those of
Theorem~\ref{thm:C4-step}(ii).

\emph{Step 5: regular errors.} The proof of \Rcite{Lemma~5.5} uses its
lifted small-load prediction for records of load at most $l^{1/4}$, which
are short by requirement~(b) on $C_{\rm adm}$, and its large-load
payment~\eqref{appC:eq:payment} for the others.

\emph{Step 6: normalization.} The exact normalization
\Rcite{eqs.~(5.40)--(5.41)} is applied with the bulk values and keeps its
off-mask covering correction (Lemma~\ref{appC:lem:scalars}).

These steps give the construction, the caps, the coupling recursion \Rcite{eq.~(5.11)} and the
comparison estimates \Rcite{eqs.~(5.12)--(5.13), (5.39)} on the axis members, and on the
ordinary layers of the sheared members, whose periods are axis squares.

For a sheared member the first step is Proposition~\ref{prop:inclined-step}.
A sheared member is a compatible period for it, in the sense stated before
that proposition: its period lattice lies in $lO_\pm\Z^2$, its coarse images
$\Gamma_j$ are period lattices of the later ordinary blockings, and the
shortest nonzero vector of every $\Gamma_j$ has $\ell^1$ length
$n_j\ge C_{\rm adm}M_j$. These are Lemma~\ref{appC:lem:admission}(iii),
Lemma~\ref{appC:lem:admission}(ii), and Lemma~\ref{appC:lem:admission}(i)
with~\eqref{appC:eq:shortest}. By Definition~\ref{appC:def:short}, a short
record at layer $N$ has complete read diameter less than half of the shortest
period, as the proof of Proposition~\ref{prop:inclined-step} requires. The
cells, reads, windows and injectivity margins of the inclined step are those
verified above, and its output lies on the axis square $WL^{N-1}\Z^2$.

\subsection{Bulk scalars and volume factors}\label{appC:sec:scalars}

This is the period argument at the end of \Rcite{\S5.7}, with the shortest
period of the output quotient in place of the side of a square, and with one
change for nonsquare quotients: a period-dependent affine Hessian stays whole
in its winding error.

\begin{lemma}[Bulk extraction]\label{appC:lem:scalars}
At every step of a trajectory on a listed period, the scalar extracted per
output site, the coupling increment~\eqref{eq:coupling-step}, its kicks
$\alpha_h,\kappa_h$ and its kinetic increment $\Delta$ are the bulk ones.
Every period-dependent quantity, including a constant and an affine
coefficient, is kept in a winding error or in a covering label.
\end{lemma}

\begin{proof}
Every entry of a folded free operator is the sum over its lifted paths, and
every primitive choice keeps its complete lifted record. By
Lemma~\ref{appC:lem:records}(i), a calculation whose complete lifted record
is short agrees exactly with its bulk calculation. A full-kernel path or a
connected calculation that disagrees with its bulk calculation therefore has
a winding record, of load at least $c_*n_{j-1}/M_{j-1}$ on the output
quotient, and a reserved support exponent $A_1$ supplies the factor
$\exp(-c_*A_1n_{j-1}/M_{j-1})$. This factor pays a declared record of load
$O(n_{j-1}/M_{j-1})$, and the disagreement is kept, with that record, as a
winding error. This applies to a constant and to an affine coefficient. On a
nonsquare quotient a period-dependent affine Hessian can be anisotropic. It
stays inside the full winding function, without an affine extraction or a
normalization. The normalization identity \Rcite{eq.~(5.40)} is applied with
the bulk value and the bulk unit-affine Hessian; its compensator is a scalar
multiple of $S_o$, which restores the factor $t_{j-1}^2$ in the regular norm.
Off-mask parts are joined to their bad-edge covering owners, as in
\Rcite{eq.~(5.40)}. By Lemma~\ref{appC:lem:records}(ii), later projections
keep these declarations. Hence neither a finite trace nor an inverse chain
changes the extracted bulk scalar, $\alpha_h$, $\kappa_h$ or $\Delta$.
\end{proof}

\paragraph{Volume factors.}
Let $\bar v_j$ be the bulk scalar extracted per output site at the step from
layer $j$ to layer $j-1$. On a torus $\Lambda$ with $2\abs\Lambda$ bonds,
$q_x\cdot q_y=1-r_e^2/2$ gives
$e^{\beta\sum_eq_x\cdot q_y}=e^{2\beta\abs\Lambda}e^{-(\beta/2)\sum_er_e^2}$,
so the initial scalar is $2\beta$ per site, independent of the period. For
an ordinary trajectory of depth $N$ on $\Lambda_{L^Na}$ one has
$\abs{\Lambda_{L^ja}}=\abs aL^{2j}$, and hence
\begin{equation}
 v_N=2\beta L^{2N}+\sum_{j=1}^NL^{2(j-1)}\bar v_j,\qquad
 Z_\beta(L^Na)=e^{v_N\abs a}\int e^{X_N}\Xi_N\,\dd\omega^{\otimes\Lambda_a}.
 \label{appC:eq:bulk-scalar}
\end{equation}
Here $e^{X_N}\Xi_N$ is the endpoint density with the bulk scalar removed, and
$Z_\beta(L^Na)$ is the partition function of~\eqref{eq:lattice-model} on
$\Lambda_{L^Na}$. The second identity holds because every observation kernel
is a probability kernel \Rcite{eq.~(5.2)}, so integrating out the terminal
spins returns the microscopic partition function. For a sheared trajectory,
$\abs{\Z^2/\Gamma_{\pm,N}(W)}=25W^2L^{2N}$ and the first output has
$W^2L^{2N-2}$ sites. The site ratio of the inclined step is $l^2=25L^2$,
which is also the number of fine phases in its empty-pattern determinant sum,
and the later ratios are $L^2$. Thus
\[
 v_N=50\beta L^{2N}+L^{2(N-1)}\bar v_N+\sum_{j=1}^{N-1}L^{2(j-1)}\bar v_j
\]
multiplies the terminal volume $W^2$, with coefficients independent of $W$,
and an incoming scalar propagates by the same site ratios. The factor $25$
enters only through the first site ratio, and every extracted volume scalar
is a bulk scalar.

\subsection{Matched endpoints}\label{appC:sec:matching}

This is the proof of \Rcite{Thm.~7.2}, with the terminal volume $\abs a$ in
place of $m^2$, and with one compared layer fewer when a trajectory has an
inclined first observation. We first isolate the two-sided iteration.

\begin{lemma}[Two-sided iteration]\label{appC:lem:two-end}
Let $r\ge1$, $0\le\varrho_{\rm sh}<\varrho_m<1$, $C_0,F\ge0$, and
$0\le\nu\le(1-\varrho_m)/2$ with
$2\nu C_0\le(\varrho_m-\varrho_{\rm sh})(1-\nu-\varrho_m)$. Let
$u_j,\lambda_j\ge0$, $0\le j\le r$, satisfy $u_r\le C_0$, $\lambda_0=0$ and,
for $1\le j\le r$,
\begin{equation}
 u_{j-1}\le\varrho_{\rm sh}u_j+\nu\lambda_j+F\varrho_m^{\,r-j},\qquad
 \lambda_j\le\lambda_{j-1}+C_0u_j+\nu\lambda_j+F\varrho_m^{\,r-j}.
 \label{appC:eq:two-end-hyp}
\end{equation}
Then $u_j+\lambda_j\le C'(C_0+F)\,\varrho_m^{\,r-j}$ for $0\le j\le r$,
where $C'$ depends only on $C_0$, $\varrho_{\rm sh}$ and $\varrho_m$.
\end{lemma}

\begin{proof}
Put $U=\max_ju_j\varrho_m^{-(r-j)}$ and
$V=\max_j\lambda_j\varrho_m^{-(r-j)}$. Iterating the first inequality
in~\eqref{appC:eq:two-end-hyp} downward from $j=r$ gives
\[
 u_j\le\varrho_{\rm sh}^{r-j}u_r+\sum_{i=j+1}^r\varrho_{\rm sh}^{i-1-j}
 \bigl(\nu\lambda_i+F\varrho_m^{\,r-i}\bigr)
 \le\varrho_m^{\,r-j}\Bigl(C_0+\frac{\nu V+F}{\varrho_m-\varrho_{\rm sh}}\Bigr),
\]
because $\varrho_{\rm sh}<\varrho_m$ and
$\sum_{i=j+1}^r\varrho_{\rm sh}^{i-1-j}\varrho_m^{\,r-i}
\le\varrho_m^{\,r-j}/(\varrho_m-\varrho_{\rm sh})$. Hence
$U\le C_0+(\nu V+F)/(\varrho_m-\varrho_{\rm sh})$. For the second
inequality put $y_j=\lambda_j\varrho_m^{-(r-j)}$. It gives
$(1-\nu)y_j\le\varrho_m\,y_{j-1}+C_0U+F$, and $y_0=0$, so by induction
$y_j\le(C_0U+F)/(1-\nu-\varrho_m)$; thus
$V\le(C_0U+F)/(1-\nu-\varrho_m)$. Insert this into the bound for $U$. Since
$\nu\le(1-\varrho_m)/2$, the coefficient of $F$ in the inserted term is at
most $1/(\varrho_m-\varrho_{\rm sh})$, and by hypothesis the coefficient of
$U$ is at most $1/2$. Hence $U\le2C_0+4F/(\varrho_m-\varrho_{\rm sh})$, and
then $V\le2(C_0U+F)/(1-\varrho_m)$. Since
$u_j+\lambda_j\le(U+V)\varrho_m^{\,r-j}$, the lemma follows.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:rectangles}(ii)]
The proof has three steps.

\emph{Step 1: the compared layers.} Put $r=K$ if both trajectories are
ordinary, and $r=K-1$ if one of them has an inclined first observation. Then
for both trajectories the steps from layer $r$ to layer $0$ are ordinary
steps on the common axis periods $\Gamma_j$, $0\le j\le r$, and at layer
$j\le r$ the two histories share at least their last $r-j$ ordinary steps.
By Theorem~\ref{thm:C4-step}(v) (\Rcite{Thm.~5.1} for two ordinary
histories), the history discrepancy at layer $j$ is at most $L^{-(r-j)}$. At
layer $r$ both densities obey the caps, so $u_r\le C_L$. At layer $0$ the
couplings agree: $\lambda_0=0$.

\emph{Step 2: the two-sided iteration.} By part~(i), the comparison
estimates~\eqref{eq:R-shape}--\eqref{eq:R-coupling} hold on the listed
periods, with the rate $\varrho_{\rm sh}$ of Theorem~\ref{thm:C4-step}(v).
Put $\nu_H=C_LH^{-b_*}$, which dominates $C_LH_j^{-b_*}$, and
$f_j=C_LH_j^{C_R}L^{-(r-j)}$. Then, for $1\le j\le r$,
\[
 u_{j-1}\le\varrho_{\rm sh}u_j+\nu_H\abs{\lambda_j}+f_j,\qquad
 \abs{\lambda_j}\le\abs{\lambda_{j-1}}+C_Lu_j+\nu_H\abs{\lambda_j}+f_j .
\]
Choose $\varrho_m$ with $\max(\varrho_{\rm sh},L^{-1})<\varrho_m<1$. Since
$H_j\le H+\gamma K$ and $L^{-1}<\varrho_m$, one has
$f_j\le F_K\varrho_m^{\,r-j}$ with $F_K=C_{L,H}(1+K)^C$. Increase $H$ so that
$\nu_H\le(1-\varrho_m)/2$ and
$2\nu_HC_L\le(\varrho_m-\varrho_{\rm sh})(1-\nu_H-\varrho_m)$. If
$r\ge1$, Lemma~\ref{appC:lem:two-end} with $C_0=C_L$ and $F=F_K$ gives
\[
 u_j+\abs{\lambda_j}\le C_{L,H}(1+K)^C\,\varrho_m^{\,r-j}
 \qquad(0\le j\le r),
\]
uniformly in the period; this is \Rcite{eq.~(7.6)}. Since $r\ge K-1$,
absorbing the polynomial into a slightly slower exponential gives
$u_0\le C_He^{-d_HK}$ for any fixed $d_H<\log(1/\varrho_m)$. If $r=0$, that
is, $K=1$ and one trajectory has an inclined first observation, the caps give
$u_0\le C_L$, and the same bound holds after $C_H$ is enlarged.

\emph{Step 3: endpoint differences.} At layer $0$ the two couplings are
equal, and so are the reference parameters $t_0,M_0$ and the kinetic masks.
The kinetic kernels of the two histories differ by $O_L(L^{-r})$ in the
weighted row and column norms: by \Rcite{Lemmas~4.1--4.2} for ordinary
histories, and otherwise by the lift bound of Theorem~\ref{thm:C3-scalar}(ii), since
$\ell_h=(\widetilde B_h-c_0I)^{1/2}$ is a fixed analytic function of the lift
(\Rcite{Lemma~4.2}, \Ccite{Prop.~4.4}). These norms do not increase under folding
(Lemma~\ref{lem:folding}). With $\abs{dq}\le2$, the kinetic
parts of $X_N$ and $X_K$ differ by at most $C_HL^{-r}$ per anchor. The
canonical and regular parts differ by at most $C_Hu_0$ per anchor. There are
$\abs a$ anchors, so $\norm{X_N-X_K}_\infty\le C_H\abs a(u_0+L^{-r})$. The
covering discrepancy is a support-hit norm and is bounded by $w_0u_0$. Since
$L^{-1}<\varrho_m$ and $d_H<\log(1/\varrho_m)$, this proves the two
estimates of part~(ii). The remaining endpoint conclusion of
Theorem~\ref{thm:R-matching}, the uniform class bounds, holds because the
caps of part~(i) are uniform. The hull sizes and the finite-energy
constants, which are (EP1)--(EP2) of Proposition~\ref{prop:R-endpoints}, are
Lemma~\ref{appC:lem:endpoint}(ii)--(iii). The
constants are uniform in the terminal coupling in $I_H$ because those of the
step estimates are. Taking the largest $C_H$ and the smallest $d_H$ over the
finitely many pairs of prescriptions (ordinary, or inclined of either sign)
gives one pair $C_H,d_H$.
\end{proof}

\subsection{Positivity, finite energy and stability}\label{appC:sec:endpoint}

This is the verification of \Rcite{\S8.8}, carried out on the listed periods
with the volume $v=\abs a$.

\begin{lemma}[Endpoint data]\label{appC:lem:endpoint}
Let $\rho=e^X\Xi$ be the endpoint density, with the bulk scalar removed, of
an admitted nearest-neighbor trajectory on a listed period, ordinary or with
one inclined first observation, with terminal coupling in $I_H$. Let
$v=\abs a$ be the terminal volume, $Z=\int\rho\,\dd\omega^{\otimes\Lambda_a}$
and $\mu=Z^{-1}\rho\,\dd\omega^{\otimes\Lambda_a}$. Then the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $\rho>0$, and $\mu$ is invariant under the translations of
$\Lambda_a$.
\item Every covering support lies in a connected set of at most
$C_LM_0^2s_\lambda$ sites, and
\[
 \sup_x\sum_{\lambda\ni x}e^{As_\lambda}\norm{k_\lambda}_\infty\le w_0 .
\]
\item If $q$ and $\tilde q$ differ at $n$ sites, then
$\abs{\log\rho(q)-\log\rho(\tilde q)}\le4(H+\gamma)n$ and
$\abs{X(q)-X(\tilde q)}\le B_{X,H}n$, with
$B_{X,H}\le C_LH[1+M_0+\log(2/t)]^C$.
\item $X(q)\le\eps_Hv-\frac{d_0}2H\sum_e\min(r_e^2,t^2)$ with
$\eps_H=C_L(Ht^4+t^2+H^{-2.05})$. On the cap
$\mathcal C=\{q:\abs{q_x-\mathbf 1}\le cH^{-1/2}\text{ for all }x\}$ one has
$D(q)=\varnothing$ and $X(q)\ge-C_Lv$.
\item $\abs{\Xi(q)}\le e^{vw_0}$ for every $q$, and
$Z\ge e^{-C_Lv}(c'H^{-3/2})^v\ge e^{-C_Lv\log H}$.
\end{enumerate}
Since $\eps_H$ and $C_L$ are $o(Ht^2)$, parts (ii)--(iv), together with
part~(ii) of Proposition~\ref{prop:rectangles}, which supplies
\Rcite{eqs.~(8.4), (8.7)}, are the data (EP1)--(EP3) of \Rcite{\S8.1}, that
is, \Rcite{eqs.~(8.3)--(8.9)}, with volume $v$. Part~(v) is
\Rcite{eqs.~(8.16)--(8.17)}.
\end{lemma}

\begin{proof}
The proof has four steps.

\emph{Step 1: positivity and translations.} The microscopic density and every
observation kernel~\eqref{eq:observation} are strictly positive, so their
iterated integrals are strictly positive for every terminal configuration. A
translation $Y\mapsto Y+u$ of a coarse quotient lifts to the translation by
$\mathsf Bu$ of the fine quotient, which preserves the cells, their weights
and tag laws, and the observation kernel (Lemma~\ref{appC:lem:admission}).
The microscopic Gibbs law is translation invariant. By induction over the
layers, the endpoint law is translation invariant, also for trajectories with
an inclined first observation.

\emph{Step 2: supports and activities.} The complete record of a covering
label gives a connected support hull of at most $C_LM_0^2s_\lambda$ sites in
the lift; its image in the quotient is connected and has at most as many
sites. The activity bound is the covering cap~\eqref{eq:mandatory-cover} at
layer $0$, with $A=64\ge16$, and $w_0=e^{-p_0^{1/4}}$ decreases faster than
every inverse power of $H$ because $P_0>4$. This is \Rcite{eq.~(8.3)}.

\emph{Step 3: finite energy.} Let $b'$ be the incoming coupling of the last
observation. For one changed output spin its kernel satisfies
\Rcite{eq.~(8.40)}:
$e^{-2b'}\le\mathcal K_{b'}(V\mid\cdot)/\mathcal K_{b'}(\tilde V\mid\cdot)
\le e^{2b'}$, before integration and before the tag average. The observation
variables of distinct cells are conditionally independent, so changing $n$
output spins changes the product kernel by a factor in
$[e^{-2b'n},e^{2b'n}]$, and integration against the positive input density
preserves this. Since $b'\le2H_1=2(H+\gamma)$, also for a trajectory of
depth one with an inclined observation,
$\abs{\log\rho(q)-\log\rho(\tilde q)}\le4(H+\gamma)n$. For the exponent,
$n$ changed sites meet at most $4n$ bonds, so the terms $bS_t(r_e)$ change by
at most $CHn$ in total. The folded column sums of $\ell$ give
$\sum_e\abs{(\ell\,d(q-\tilde q))_e}\le C_Ln$. A mask $m_e$ reads chords
within distance $O(\log(2/t))$ of $e$, so at most $Cn\log^2(2/t)$ masks
change; since the rows are uniformly bounded, the kinetic part of $X$ changes
by at most $C_LH[1+\log^2(2/t)]n$. Every other term changes only if its
complete support contains a changed site. Counting anchors in the lifted
hulls and paying the displacement and load powers from the reserved support
exponent gives $B_{X,H}\le C_LH[1+M_0+\log(2/t)]^C$. These are
\Rcite{eqs.~(8.5)--(8.6)}, with no dependence on the side lengths.

\emph{Step 4: stability, the cap and the normalizer.} The density
$\rho=e^X\Xi$ has the form~\ref{cmp:O1}--\ref{cmp:O2} of
Definition~\ref{cmp:def-ordinary} at the reference coupling $H$: the
exponent is the class form at layer $0$, with the folded kernel $\ell$ and
its weighted row and column bounds (Lemma~\ref{lem:folding}) and the caps of
Proposition~\ref{prop:rectangles}(i); the cover and the supports are part~(ii)
with Definition~\ref{def:records}. Steps~3 and~4 of the proof of
Lemma~\ref{lem:cheap-remainder} use only~\ref{cmp:O1}, \ref{cmp:O2} and
$\rho>0$, and not the symmetry condition~\ref{cmp:O3}, so they apply here,
also to trajectories with an inclined first observation. Step~3 there gives
the bounds
\[
 \norm{\mathcal P}_\infty\le C_Lv(Ht^4+t^2),\qquad
 \norm{\mathcal L}_\infty\le v\delta_0=vH^{-2.05}
\]
for the canonical part $\mathcal P$ and the regular part $\mathcal L$ of
$-X-b\,\mathcal E$. Since $d_0<c_0/16$, one has
$S_t(r)\ge d_0\min(r^2,t^2)$, and the masked squares in~\eqref{eq:kinetic}
are nonnegative; with $b\ge H/2$ this gives
$b\,\mathcal E\ge\frac{d_0}2H\sum_e\min(r_e^2,t^2)$. This proves the upper
bound in~(iv), which is \Rcite{eq.~(8.8)} with the constant $d_0/2$ and with
$\eps_H=o(Ht^2)$. Step~4 there gives $D(q)=\varnothing$, $\Xi=1$ and
$X\ge-C_Lv$ on the cap $\mathcal C$, which is \Rcite{eq.~(8.9)} with
$\eps'_H=C_L=o(Ht^2)$, and it gives the two bounds of~(v), with
$c'=8c^3/(3\pi^3)$ from~\eqref{cmp:cap-measure}. The argument holds for
arbitrary sides.
\end{proof}

\subsection{Reflection positivity and the chessboard estimate}
\label{appC:sec:rp}

In~\cite{OpenAI_R}, reflection positivity is proved at the seams of the
retained square tori \Rcite{\S8.8}, and the chessboard estimate in the proof
of joint rarity bisects a dyadic array of tiles \Rcite{Lemma~8.3}. We give
both arguments on axis rectangles with even sides. The chessboard estimate is
the classical one of~\cite{FILS78}; its proof below uses only the evenness of
the numbers of tiles.

\begin{lemma}[Seam reflection positivity]\label{appC:lem:rp}
Let $\Lambda_a$ be an axis member, let $\theta$ be the reflection of
$\Lambda_a$ in a line halfway between two adjacent rows or columns, and put
$(\mathscr RF)(q)=F(q\circ\theta)$ and $\Theta F=\overline{\mathscr RF}$. The
endpoint law $\mu$ of an admitted ordinary trajectory on $\Lambda_a$ is
invariant under $\theta$, and $\mu[(\Theta F)F]\ge0$ for every bounded
measurable $F$ of the spins in one of the two halves into which $\theta$
divides $\Lambda_a$. The folded
kernel $\ell$ commutes with the translations and with these reflections.
\end{lemma}

\begin{proof}
The proof has two steps. The sides $W_1,W_2$ lie in $\mathbb W_{25}$ and are
at least $W_*\ge100$, so they are even, and so are the microscopic sides
$W_iL^N$.

\emph{Step 1: the microscopic law.} Since the period in the reflected
direction is even, $\theta$ fixes two lines, each halfway between two
adjacent rows (or columns), and they divide the torus into two halves that
$\theta$ exchanges. The nearest-neighbor interactions inside the two halves
are mapped onto each other by $\theta$. Every other bond crosses one of the
two lines and joins a site $x$ to $\theta x$. For such a bond expand
\[
 e^{\beta q_x\cdot q_{\theta x}}
 =\sum_{\alpha\in\N_0^4}\frac{\beta^{\abs\alpha}}{\alpha!}\,
 q_x^\alpha q_{\theta x}^\alpha ,
\]
which converges absolutely and has nonnegative coefficients. Substituting
these expansions into $\mu[(\Theta F)F]$, each term becomes a
nonnegative coefficient times the squared modulus of an integral over one
half: the integral of $F$ times $\prod_xq_x^{\alpha_x}$ times the Boltzmann
factor of the bonds inside that half. Hence $\mu[(\Theta F)F]\ge0$,
for arbitrary even sides.

\emph{Step 2: induction over the layers.} A fixed line of $\theta$ at the
terminal layer lies between two terminal sites. At every finer layer of an
ordinary trajectory it lies between two complete blocks, because the blocks
of each step are axis-parallel squares. An ordinary block observation reads
only its own block, and its centered even weights, its fallback tags and its
normalized mean commute with the reflection. Let $F$ be a function of the
output spins in one half, and let $\cQ F$ be its conditional expectation
given the input spins. It depends only on the input spins in the same half,
and $\cQ(\mathscr RF)=\mathscr R(\cQ F)$; since $\cQ$ is real, also
$\cQ(\Theta F)=\Theta(\cQ F)$. Conditional independence of the cells gives
the exact identity
\[
 \mu_{\rm out}\bigl[(\Theta F)F\bigr]
 =\mu_{\rm in}\bigl[(\Theta\cQ F)\,\cQ F\bigr]\ge0 .
\]
Iterating from the microscopic layer proves reflection positivity for
$\theta$, and the same covariance of the kernels proves invariance of $\mu$
under $\theta$ and under the translations. Every line halfway between two
adjacent terminal rows or columns is such a seam, also after a translation of
the seam on the terminal torus. The bulk kernel $\ell$ of an ordinary history
has the full square symmetry (Section~\ref{appC4:sec:free}), and
$\Gamma_j(a)$ is invariant under the axis reflections, so the folded kernel
commutes with them. The side lengths enter only through their evenness.
\end{proof}

\begin{lemma}[Chessboard estimate for even numbers of tiles]
\label{appC:lem:chessboard}
Let $\Lambda=(\Z/W_1\Z)\times(\Z/W_2\Z)$, and let $\mu$ be a probability
measure on $(S^3)^\Lambda$ that is invariant under the reflections of
$\Lambda$ in lines halfway between adjacent rows or columns and reflection
positive with respect to each of them, as in Lemma~\ref{appC:lem:rp}. Let
$B,k_1,k_2\ge1$ with $W_i=2k_iB$, let $\mathbf g\in\{0,\dots,B-1\}^2$, and
tile $\Lambda$ by the $N_T=4k_1k_2$ squares $\mathbf g+zB+\{0,\dots,B-1\}^2$,
$z\in\Z_{2k_1}\times\Z_{2k_2}$. Let $\iota_z$ act on the coordinate of
index $i\in\{1,2\}$ by $\xi\mapsto\xi+z_iB$ if $z_i$ is even and by
$\xi\mapsto2g_i+(z_i+1)B-1-\xi$ if $z_i$ is odd, and put
$(\iota_zG)(q)=G(q\circ\iota_z)$. Then, for bounded measurable functions
$G_z\ge0$ of the spins in the tile $z=0$,
\begin{equation}
 \mu\Bigl[\prod_z\iota_zG_z\Bigr]
 \le\prod_z\Bigl(\mu\Bigl[\prod_y\iota_yG_z\Bigr]\Bigr)^{1/N_T}.
 \label{appC:eq:chessboard}
\end{equation}
\end{lemma}

Lemma~\ref{lem:row-moments} applies it with $B=B_T$.

\begin{proof}
The map $\iota_z$ sends the tile $0$ onto the tile $z$, reversing the local
coordinate $i$ when $z_i$ is odd. Since $2k_iB=W_i$, it depends only on $z$
modulo $(2k_1,2k_2)$. The lines between adjacent columns or rows of tiles
are the \emph{seams}. If $\theta$ is the reflection in a seam, then
$\theta\circ\iota_z=\iota_{\theta z}$, where $\theta z$ is the
reflected tile index: the reflection reverses the local coordinate and
changes the parity of $z_i$, and these two changes cancel. Because the
numbers of tiles are even, this is consistent around the torus.

First assume $G_z\ge a_0>0$ for all $z$. For each test $G$ in the finite set
$\{G_z\}$ put $c_G=(\mu[\prod_y\iota_yG])^{1/N_T}>0$. For an array
$\mathbf a:\Z_{2k_1}\times\Z_{2k_2}\to\{G_z\}$ put
\[
 \mathfrak F(\mathbf a)=\mu\Bigl[\prod_z\iota_z
 \bigl(\mathbf a(z)/c_{\mathbf a(z)}\bigr)\Bigr]>0,
\]
and let $\mathbf a$ maximize $\mathfrak F$ over the finitely many arrays. A
seam reflection $\theta$ fixes the seam and the opposite seam, and divides
the tiles into two halves of $k_1$ columns (or $k_2$ rows) each. Let
$\mathscr R$ be its pullback, as in Lemma~\ref{appC:lem:rp}. Write the
product in $\mathfrak F(\mathbf a)$ as $F_+\cdot\mathscr RF_-$, where
$F_\pm$ depend only on the spins in one half. By reflection positivity and
the invariance of $\mu$ under $\theta$, $(F,F')\mapsto\mu[F\cdot\mathscr RF']$
is a positive semidefinite symmetric bilinear form on the bounded real
functions of the spins in that half. The Cauchy--Schwarz inequality gives
$\mathfrak F(\mathbf a)\le\mathfrak F(\mathbf a_+)^{1/2}\mathfrak F(\mathbf a_-)^{1/2}$,
where $\mathbf a_\pm$ is obtained by reflecting one half of $\mathbf a$ onto
the other. Neither of these exceeds the maximum, so $\mathbf a_+$ and
$\mathbf a_-$ are also maximizers.

Regard each column of $\mathbf a$ as a letter, and take a longest run of
consecutive equal letters, of length $r$. If $r\le k_1$, reflect the half
that begins with this run across its starting seam: the run and its mirror
image form a run of length at least $2r$. If $r>k_1$, reflect a half
contained in the run: all columns become equal. Repeating these moves, we
reach a maximizer that is constant in the first coordinate. The same
procedure in the second coordinate preserves this property and produces a
constant maximizer. A constant array has $\mathfrak F=1$, so $\mathfrak F\le1$
for every array, which is~\eqref{appC:eq:chessboard}. For general $G_z\ge0$,
apply this to $G_z+\eps$ and let $\eps\to0$ by bounded convergence.
\end{proof}

The proof uses only the evenness of the numbers $2k_1$ and $2k_2$ of tiles.
In particular it applies to numbers of tiles of the form $25\cdot2^m$,
$m\ge1$, which arise when a side carries the factor $25$; the dyadic
bisection of \Rcite{Lemma~8.3} does not apply to them.

\begin{lemma}[Joint rarity on axis members]\label{appC:lem:rarity}
Let $\mu$ be the endpoint law of an admitted ordinary trajectory on an axis
member, with terminal coupling in $I_H$. Let $C_{\rm fl}\ge1$ be the constant
called $C_1$ in \Rcite{eq.~(8.14)}, and let
$\widehat D(q)=\{e:r_e>t/C_{\rm fl}\}$. For $H$ large and every set $J$ of
bonds,
\begin{equation}
 \mu\{J\subset\widehat D\}
 \le\exp\Bigl[-\frac{d_0Ht^2}{32C_{\rm fl}^2}\abs J\Bigr].
 \label{appC:eq:rarity}
\end{equation}
\end{lemma}

\begin{proof}
Take tiles of side $B=2$, which is possible because $4\mid W_1,W_2$
(Section~\ref{appC:sec:proof}); then $N_T=v/4$. Partition $J$ into eight
classes according to the orientation of a bond and the parities of the
coordinates of its lower-left endpoint. One class $J'$ has at least
$\abs J/8$ bonds. Choose the grid offset $\mathbf g$ equal to these parities. Then
every bond of $J'$ lies in one tile, and every tile contains at most one bond
of $J'$. In a tile $z$ that contains a bond $e_z\in J'$ put
$G_z=\one\{\iota_z^{-1}e_z\in\widehat D\}$, a function of the spins in tile
$0$, and put $G_z=1$ in the other tiles. Then
$\one\{J'\subset\widehat D\}=\prod_z\iota_zG_z$.

For a single test $G=\one\{e_0\in\widehat D\}$, the fully disseminated event
$\{\prod_y\iota_yG=1\}$ requires $N_T=v/4$ distinct flagged bonds, so
$\sum_e\min(r_e^2,t^2)\ge(v/4)\,t^2/C_{\rm fl}^2$ on it. By
Lemma~\ref{appC:lem:endpoint}(iv)--(v),
\[
 \mu\Bigl[\prod_y\iota_yG\Bigr]
 \le\exp\Bigl[-v\Bigl\{\frac{d_0Ht^2}{8C_{\rm fl}^2}-\eps_H-w_0-C_L
 -\tfrac32\log H-\log\tfrac1{c'}\Bigr\}\Bigr]
 \le\exp\Bigl[-v\,\frac{d_0Ht^2}{16C_{\rm fl}^2}\Bigr]
\]
for large $H$, because $Ht^2=p^2=(\log H)^{2P_0}$ dominates $\log H$,
$\eps_H$, $w_0$ and $C_L$. By Lemma~\ref{appC:lem:chessboard}, each of the at
least $\abs J/8$ occupied tiles contributes a factor
$(\mu[\prod_y\iota_yG_z])^{1/N_T}\le\exp[-d_0Ht^2/(4C_{\rm fl}^2)]$, and every
other tile contributes $1$. Since
$\mu\{J\subset\widehat D\}\le\mu\{J'\subset\widehat D\}$, this
proves~\eqref{appC:eq:rarity}.
\end{proof}

Lemma~\ref{appC:lem:rarity} is \Rcite{Lemma~8.3, eq.~(8.15)}, with the rate
$d_0Ht^2/(32C_{\rm fl}^2)$, uniformly in the two periods and in a factor $25$
in either side.

\paragraph{Ordinary endpoint densities on axis members.}
Let $\rho=e^X\Xi$ be the endpoint density, with the bulk scalar removed, of an
admitted ordinary trajectory on an axis member $\Lambda_a$, with terminal
coupling in $I_H$. It is an ordinary endpoint density at $H$ on $\Lambda_a$
in the sense of Section~\ref{sec:comparison}. Condition~(O1) there is the
class form at layer $0$ given by part~(i), with the folded kernel $\ell$ and
its weighted row and column bounds (Lemma~\ref{lem:folding}).
Condition~(O2) is Lemma~\ref{appC:lem:endpoint}(ii) together with the record
conventions of Definition~\ref{def:records}, which place every complete
support in a connected record of at most $CM_0^2s$ sites, and with the load
bound $C(1+u/M_0)$ for a canonical label with joining path of length $u$
\Rcite{\S5.1}. Condition~(O3) is Lemma~\ref{appC:lem:endpoint}(i) with
Lemma~\ref{appC:lem:rp}. By Section~\ref{appC:sec:proof}, $2B_T$ divides
$W_1$ and $W_2$ and $\min(W_1,W_2)\ge(\eps t)^{-1}$, which are the side
conditions of Theorem~\ref{thm:native-LC}. Hence
Lemmas~\ref{lem:cheap-remainder} and~\ref{lem:row-moments} and
Theorem~\ref{thm:native-LC} apply on $\Lambda_a$ with their constants; the
chessboard step of Lemma~\ref{lem:row-moments} is
Lemma~\ref{appC:lem:chessboard} with $B=B_T$, which uses only the evenness
of the numbers of tiles.

\subsection{Order of constants and proof of Proposition~\ref{prop:rectangles}}
\label{appC:sec:proof}

The constants are chosen in the order of Section~\ref{app:constants}.
This appendix adds two choices to that order.
\begin{enumerate}[label=\textup{(\alph*)}]
\item After $L$: the admission constant $C_{\rm adm}$, for the
requirements (a)--(b) of Section~\ref{appC:sec:admission}.
\item After $H$: the power of two $B_T$ with
$(\log H)^{P_T}\le B_T<2(\log H)^{P_T}$, where $P_T$ and the edit
constant $\eps$ of Proposition~\ref{prop:S3-edits} are those of
Theorem~\ref{thm:native-LC}; then a power of two $W_*$ with
\begin{equation}
 W_*\ge25\max\bigl\{C_{\rm adm}M_0,\ 4,\ 2B_T,\ (\eps t_0)^{-1}\bigr\}.
 \label{appC:eq:minimum-period}
\end{equation}
\end{enumerate}
The threshold $H_*$ of Proposition~\ref{prop:rectangles} is chosen so that
every reserve, matching and endpoint inequality of this appendix holds.
Let $W_i\in\mathbb W_{25}$ with $W_i\ge W_*$. Then $W_i=2^r$ or
$W_i=25\cdot2^r$, and in both cases $2^r\ge W_*/25\ge2B_T\ge4$. Since $B_T$
is a power of two, $2B_T\mid W_i$ and $4\mid W_i$. Moreover
$\min(W_1,W_2)\ge W_*\ge(\eps t_0)^{-1}$ and $W_*\ge C_{\rm adm}M_0$. The
factor $25$ in~\eqref{appC:eq:minimum-period} is what gives the divisibility
for sides of the form $25\cdot2^r$. Enlarging $W_*$ by any further allowance
that depends only on $L$, $P_0$, $P_T$ and $H$ only removes periods from the list
and preserves every conclusion. The constants may depend on $L$, $P_0$, $H$
and on the three prescriptions (ordinary, and inclined of either sign), but
not on a listed period, the depth, the layer or the terminal coupling in
$I_H$.

\begin{proof}[Proof of Proposition~\ref{prop:rectangles}]
Fix the constants as above, let $H\ge H_*$, and let $W_*$
satisfy~\eqref{appC:eq:minimum-period}.

(i) By Lemma~\ref{appC:lem:admission}, every listed period is geometrically
admitted at every layer. Section~\ref{appC:sec:fourier} gives the free
identities, the folded bounds and the windows with period-independent
constants. Lemma~\ref{appC:lem:records}, the symmetry paragraph and the
local step of Section~\ref{appC:sec:records} give the construction, the caps
and the coupling recursion \Rcite{eq.~(5.11)} and the comparison estimates \Rcite{eqs.~(5.12)--(5.13), (5.39)}, that is,
Theorems~\ref{thm:R-step} and~\ref{thm:C4-step}, on the axis members and on
the ordinary layers of the sheared members. On a sheared member the first
step is Proposition~\ref{prop:inclined-step}, whose finite-quotient
hypotheses were verified in Section~\ref{appC:sec:records}; its output lies
in the quarter-turn class on an axis square. The kinetic qualification is
that of Theorem~\ref{thm:R-step}. By Lemma~\ref{appC:lem:scalars}, the bulk
couplings, and hence the admission and shooting conditions of
Proposition~\ref{prop:R-shooting}, are the same on every listed period.

(ii) This is proved in Section~\ref{appC:sec:matching}.

(iii) Lemma~\ref{appC:lem:endpoint} gives strict positivity, translation
invariance and the data (EP1)--(EP3) for all the trajectories in~(ii), with
part~(ii) supplying \Rcite{eqs.~(8.4), (8.7)}. For ordinary trajectories on
axis members, Lemma~\ref{appC:lem:rp} gives the reflection invariance and
reflection positivity; Lemma~\ref{appC:lem:chessboard} gives the chessboard
estimate for every tile side $B$ with $2B\mid W_1,W_2$, in particular for
$B=2$ and $B=B_T$ by~\eqref{appC:eq:minimum-period}; and
Lemma~\ref{appC:lem:rarity} gives joint rarity. Together with $t\to0$,
$t^{-1}\le\operatorname{poly}(H)$ and $Ht^2/(\log H)^2=p^2/(\log H)^2\to\infty$,
these are the data (EP1)--(EP4) of \Rcite{\S8.1}; the filling lemma
\Rcite{Lemma~8.4} concerns $S^3$ only. This is
Proposition~\ref{prop:R-endpoints} on the axis members. The last paragraph of
Section~\ref{appC:sec:rp} shows that Lemmas~\ref{lem:cheap-remainder}
and~\ref{lem:row-moments} and Theorem~\ref{thm:native-LC} apply there.

(iv) This is Lemma~\ref{appC:lem:scalars}, with~\eqref{appC:eq:bulk-scalar}
and the corresponding formula for sheared members.

The choices of the tile side and of the minimal period above can be made for every $H\ge H_*$. When a retained
layer $K$ of a trajectory is made terminal, the proposition is applied at the
reference coupling $H_K\ge H$, with the same local construction, the minimal
period $W_*(L,P_0,P_T,H_K)$ and the tile side $B_T$ of $H_K$.
\end{proof}

\paragraph{The reference box.}
By Theorem~\ref{thm:volume}, $\Mref$ is a power of two with $\Mref\ge2W_*$.
Every square of side $2^k\Mref$ is therefore an axis member, and it
satisfies the side conditions of Theorem~\ref{thm:native-LC}
by~\eqref{appC:eq:minimum-period}; every $\Gamma_{\pm,N}(2^k\Mref)$ is a
sheared member. These are the ordinary comparison tori and the tilted tori
of Sections~\ref{sec:volume} and~\ref{sec:hierarchy}.

\subsection{Sheared periods and reflections}\label{appC:sec:sheared}

We record the integer geometry of the sheared periods. Part~(ii) is used in
Lemma~\ref{lem:tilted-periods}; for the $O(3)$ model this geometry is
\Ccite{Lemma~13.6}.

\begin{lemma}[Sheared quotients]\label{appC:lem:sheared}
Let $W,N\ge1$ and $n=WL^N$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $\Gamma_{\pm,N}(W)=\Z(n,\mp7n)+\Z(0,25n)$. Hence
$\Z^2/\Gamma_{\pm,N}(W)=\Lambda^{(\mp7n)}_{n,25n}$, in the notation of
Section~\ref{sec:volume}.
\item A box of time extent less than $n$ and spatial extent less than $25n$
lifts injectively: distinct points of the box are distinct modulo
$\Gamma_{\pm,N}(W)$.
\item Let $S=\operatorname{diag}(1,-1)$. Then
\begin{equation}
 (5O_+)^{-1}S(5O_+)=\frac1{25}\begin{pmatrix}-7&-24\\-24&7\end{pmatrix},
 \qquad
 (5O_-)^{-1}S(5O_-)=\frac1{25}\begin{pmatrix}-7&24\\24&7\end{pmatrix},
 \label{appC:eq:shear-reflection}
\end{equation}
and neither matrix is integral. Consequently neither $S$ nor $-S$ maps
$\Gamma_{\pm,N}(W)$ into itself, and no reflection with an axis-parallel
mirror acts on $\Z^2/\Gamma_{\pm,N}(W)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) Since $\Gamma_{\pm,N}(W)=n\cdot5O_\pm\Z^2$, this is the basis
identity~\eqref{vol:tilted-basis} of Lemma~\ref{lem:tilted-periods}(i),
whose proof, by unimodular changes of basis, holds for every positive
integer $n$. Comparison with $\Gamma^{(z)}_{n,w}=\Z(n,z)+\Z(0,w)$ gives the
second assertion.

(ii) If $x,y$ lie in the box and $x-y=k(n,\mp7n)+m(0,25n)$ with
$k,m\in\Z$, the first coordinate gives $\abs{kn}<n$, so $k=0$; then the
second gives $\abs{25mn}<25n$, so $m=0$.

(iii) The products~\eqref{appC:eq:shear-reflection} are direct computations
with $(5O_\pm)^{-1}=\frac1{25}(5O_\pm)^T$. If $S$ or $-S$ mapped
$\Gamma_{\pm,N}(W)=n\cdot5O_\pm\Z^2$ into itself, the corresponding matrix
in~\eqref{appC:eq:shear-reflection}, or its negative, would map $\Z^2$ into
itself and so would be integral. A reflection of the quotient with an
axis-parallel mirror is induced by an affine map $x\mapsto c\pm Sx$, which
descends only if its linear part preserves the period lattice.
\end{proof}

\paragraph{Embeddings.}
Sections~\ref{sec:volume} and~\ref{sec:hierarchy} place the inclined
trajectory of type $\pm$ at the physical points $(L^{-N}/5)O_\pm^{-1}x$,
$x\in\Z^2$. This map sends $\Gamma_{\pm,N}(W)$ onto $W\Z^2$, and after the
inclined blocking the period lattice is the axis square $WL^{N-1}\Z^2$
(Lemma~\ref{appC:lem:admission}(iii)). The mesh is $L^{-N}/5$, and areas are
converted with the factor $25$. The two inclined regulators of
Section~\ref{traj:subsec:regulators} have the common physical period lattice
$5M_kO_+\Z^2$ at mesh $L^{-N}$. The map $\frac15O_+^{-1}$ sends this lattice
to $M_k\Z^2$. On the $(\mathrm{Id},0)$-regulator it gives the embedding of
type~$+$. On the $(O_+^2,\tau_N)$-regulator, whose axes are $O_+^2$, it gives
the embedding of type~$-$, because $O_+^{-1}O_+^2=O_+=O_-^{-1}$, with the
transported translation. Lemma~\ref{lem:tilted-periods}(iii) uses
Lemma~\ref{appC:lem:sheared}(ii) to lift sets of bounded physical diameter
injectively.

Proposition~\ref{prop:rectangles}(iii) asserts seam reflection positivity
and joint rarity only for ordinary trajectories on axis members; by
Lemma~\ref{appC:lem:sheared}(iii), the axis reflections do not act on a
sheared microscopic torus.
\section{The inclined first step}\label{app:inclined}

This appendix proves Propositions~\ref{prop:inclined-step}
and~\ref{prop:inclined-canonical} and
Corollary~\ref{cor:inclined-interface}.

\paragraph{Strategy.}
An inclined run uses the inclined observation once, at the microscopic
layer $N$, on the nearest-neighbor density. The input of this step has
zero canonical slots, zero regular errors and the initial covering gas
of Definition~\ref{init:def:cover}, and only the closure of this single step is needed. We
run the proof of \Rcite{Thm.~5.1} (\Rcite{\S\S5.2--5.7}) for it. That
proof uses the axis-aligned $L\times L$ block in the following five places,
and in the further places listed in item~\ref{hyp:axis-block} of
hypothesis~\ref{hyp:Rprime} (block-centered coordinates, the projection
bound, the locality of neighborhoods, anchor phases and the load threshold),
which are handled in Lemmas~\ref{appD:lem:joint}
and~\ref{appD:lem:windows}.
\begin{enumerate}[label=\textup{(\alph*)}]
\item coordinate paths inside a block;
\item the block-mean error;
\item block Poincar\'e;
\item the Fourier construction of the free stack in \Rcite{\S4 and
App.~A};
\item the count of $L^2$ fine anchors per block.
\end{enumerate}
We replace each of them by the inclined scalar facts of
Theorem~\ref{thm:C3-scalar} (\Ccite{Lemma~4.1, Cor.~4.2,
Props.~4.3--4.4}) and write out the replacement argument; the constants
used before $L$ is chosen remain independent of $L$. The output is a
density of the quarter-turn class (Definition~\ref{def:C4-class}), so the
later ordinary steps are covered by Theorem~\ref{thm:C4-step}. C3 proves
the corresponding step for the $O(3)$ model, in both block geometries, in
\Ccite{Thm.~5.1}; here we follow R's $O(4)$ construction and take from C3
only the scalar results just listed.

The zero input simplifies several stages, and we point them out as they
occur. The initial kinetic operator $\ell_0=\sqrt{1-c_0}\,I$ is local,
which simplifies the failed-mask payment and makes every kinetic tail an
output tail. The input carries neither polynomial factors nor regular
errors, and its canonical vector is zero. Hence the canonical map is
evaluated at a single point, and the raw output error is the high-order
remainder of the Wick expansion.

For the canonical orbits we compare the inclined orbit with the ordinary
one at their common ordinary steps. After $h-1$ common steps the scalar
data of the two histories differ by $C_Lr_0^{h-1}$ (\Ccite{Prop.~4.3,
eq.~(4.3)}), and the ordinary canonical map contracts in the triangular
weights of Theorem~\ref{thm:C4-step}; the resulting recursion is
Theorem~\ref{thm:C4-step}(vi). For mirror covariance we use the reflection that fixes the cell
center, and we choose every auxiliary rule of the construction
covariantly on the whole family of geometries and data.

{\small
\begin{center}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.42\textwidth}>{\raggedright\arraybackslash}p{0.50\textwidth}@{}}
\toprule
Statement & Proved in\\
\midrule
Proposition~\ref{prop:inclined-step} & Sections~\ref{appD:sec:cells}--\ref{appD:sec:extraction}; assembly in Section~\ref{appD:sec:proof-step}\\
Proposition~\ref{prop:inclined-canonical}(i)--(ii) & Section~\ref{appD:sec:orbits}\\
Proposition~\ref{prop:inclined-canonical}(iii) & Section~\ref{appD:sec:mirror}\\
Corollary~\ref{cor:inclined-interface} & Section~\ref{appD:sec:tail}\\
\bottomrule
\end{tabular}
\end{center}
}

The next table lists the passages of the proof of \Rcite{Thm.~5.1} that
change for the inclined observation. Every other display of~\cite{OpenAI_R}
that the proof uses is cited where it is used, and its hypotheses are
checked there.

{\small
\begin{center}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.33\textwidth}>{\raggedright\arraybackslash}p{0.36\textwidth}>{\raggedright\arraybackslash}p{0.23\textwidth}@{}}
\toprule
Passage of \cite{OpenAI_R} & Replacement & Here\\
\midrule
Free stack \Rcite{\S4, App.~A}, built on Fourier grids of $L\times L$ blocks & scalar inclined data of \Ccite{Props.~4.3--4.4} & Lemma~\ref{appD:lem:scalar}\\
Coordinate paths and the block-mean error in the proof of \Rcite{Lemma~5.2} & cell geometry and the $S^3$ mean error & Lemma~\ref{appD:lem:mean}\\
Energy ledger \Rcite{eqs.~(5.14)--(5.16)} & the same identity with the inclined stacks & Lemma~\ref{appD:lem:ledger}\\
Core reserve \Rcite{Lemma~5.2, eq.~(5.17)} & payments with $l=5L$ & Lemma~\ref{appD:lem:core}\\
Block Poincar\'e after \Rcite{eq.~(5.17)}; windows \Rcite{eqs.~(5.18)--(5.21)} & cell coercivity and positive windows & Lemma~\ref{appD:lem:windows}\\
Prediction \Rcite{eq.~(5.22)} & inclined prediction & Lemma~\ref{appD:lem:prediction}\\
Prepared factors and joint bound \Rcite{\S5.3, Lemma~5.3} & inclined envelopes; projection with $l$ & Lemma~\ref{appD:lem:joint}\\
The count of $L^2$ fine anchors in \Rcite{eq.~(5.32), Lemma~B.1} and in the normalization & $l^2$ phases & Lemmas~\ref{appC4:lem:inclined}, \ref{appD:lem:canonical}\\
\bottomrule
\end{tabular}
\end{center}
}

\paragraph{Conventions.}
Positions are dimensionless positions in the fine lattice $\Z^2$, so the
results hold for every choice of physical mesh. We use R's reference
scales at layer $N$,
\begin{gather*}
 H_N=H+\gamma N,\qquad \gamma=\frac{\log L}\pi,\qquad
 M=\lceil(\log H_N)^2\rceil,\qquad p=(\log H_N)^{P_0},\\
 t=H_N^{-1/2}p,\qquad T=H_N^{-0.49},\qquad g=b^{-1/2},
\end{gather*}
as in~\eqref{eq:layer-scales} and Theorem~\ref{thm:C3-scalar}(i). A
prime denotes the corresponding quantity at layer $N-1$, for instance
$t'=t_{N-1}$, $M'=M_{N-1}$ and $p'=p_{N-1}$; it never denotes a
derivative. After $H$ is increased, $H_N/2\le H_{N-1}\le H_N$, $M/M'\le2$
and $\frac12\le t'/t\le2$, uniformly in $N$. Constants $C,c$ are fixed
before $L$ and are independent of $L$; constants $C_L,c_L$ may depend on
the fixed $l=5L$. We write $o_H(1)$ for a quantity that tends to zero as
$H\to\infty$ at fixed $L$, and $\operatorname{poly}(\cdot)$ for a fixed
polynomial. The terms of \Rcite{\S\S5.2--5.6} for the objects of one step
are defined in Section~\ref{subsec:glossary}; those that we need are also
recalled where they first occur.

\subsection{Inclined cells and compatible periods}\label{appD:sec:cells}

Put $l=5L$, and let $O_\pm$, the rotations by $\pm\thetastar$ with
$\cos\thetastar=\frac35$, and the center $c=(\frac12,\frac12)$ be as in
Section~\ref{subsec:inputs-C3}. For $O\in\{O_+,O_-\}$ and $Y\in\Z^2$ let
$x_Y=c+lOY$. The inclined cells and the averaging operator are
\begin{equation}
 \cB^O_Y=\bigl(x_Y+O[-l/2,l/2)^2\bigr)\cap\Z^2,\qquad
 (Q_Ou)(Y)=\sum_{x\in\cB^O_Y}w^O_Y(x)\,u_x .
 \label{appD:eq:cells}
\end{equation}
The coarse site $Y$ is placed at the cell center $x_Y$. When the
orientation is fixed we write $\cB_Y$, $w_Y$ and $Q$, and $[x]$ denotes
the coarse site whose cell contains $x$. Let $\chi$ be the even smooth
bump of \Ccite{\S\S3.1, 4.1}: after a cell is rescaled to side one, $\chi$
has support radius $\rho=0.14$ and is positive on the central interval of
radius $0.1$. The weight $w^O_Y$ is the normalization of the samples
\[
 x\longmapsto\chi\bigl((O^T(x-x_Y))_1/l\bigr)\,
 \chi\bigl((O^T(x-x_Y))_2/l\bigr),\qquad x\in\cB^O_Y .
\]
This bump is allowed in \Rcite{\S4}: its support radius is less than
$1/5$, and it is positive through $1/10$. Hence the ordinary blocks with
the same bump form an allowed prescription of~\cite{OpenAI_R}, and the
inclined data satisfy the hypotheses of \Ccite{Lemma~4.1, Cor.~4.2,
Props.~4.3--4.4}, whose conclusions are summarized in
Theorem~\ref{thm:C3-scalar}.

\paragraph{Compatible periods.}
Compatible period lattices $\Gamma$ are defined in
Section~\ref{subsec:inclined}: the inclined blocking descends to
$\Z^2/\Gamma$ because $\Gamma\subset lO\Z^2$, the later ordinary blockings
descend to the successive coarse images $\Gamma_j$, and the shortest
nonzero vector of $\Gamma_j$ has $\ell^1$-length
$\ell_{\Gamma_j}\ge C_{\rm adm}M_j$ at every layer. The admission constant
$C_{\rm adm}$ is chosen after $L$ in Appendix~\ref{app:periods}, large
enough for the finitely many bounded read neighborhoods used below. A
record of load $s$ at layer $j$ is \emph{short} if
$s<c_*\ell_{\Gamma_j}/M_j$ (Definition~\ref{appC:def:short}); its complete
read set has diameter less than $\ell_{\Gamma_j}/2$, so it has an
injective lift (Lemma~\ref{lem:short-lifts}). Every other record keeps its
winding tag, including a one-site function with a long derivation. The
quarter-turn symmetry is used for the unfolded bulk coefficients, and the
period lattice itself need not be invariant under quarter turns: the
construction is carried out in the bulk and its recorded formulas are
folded onto the quotient (Lemma~\ref{lem:folding}). The local proof below
is uniform over compatible quotients.

\begin{lemma}[Axis periods]\label{appD:lem:periods}
Let $n\in\Z\setminus\{0\}$ and $i\in\{1,2\}$. Then $ne_i\in lO_\pm\Z^2$
if and only if $25L$ divides $n$. In particular, no square period lattice
$n\Z^2$ with dyadic $n$ is compatible with an inclined history.
\end{lemma}

\begin{proof}
Since $(lO_\pm)^{-1}=O_\pm^T/l$,
\[
 (lO_\pm)^{-1}ne_1=\frac n{25L}(3,\mp4),\qquad
 (lO_\pm)^{-1}ne_2=\frac n{25L}(\pm4,3).
\]
Each vector is integral if and only if $25L$ divides both $3n$ and $4n$,
and since $n=4n-3n$ this holds if and only if $25L$ divides $n$. A dyadic
integer is not divisible by $25$.
\end{proof}

The compatible periods used later for inclined runs are the sheared
members of~\eqref{eq:aspect-list}; they are admitted in
Proposition~\ref{prop:rectangles}.

\subsection{Cell geometry and the mean error}\label{appD:sec:mean}

We recall the profiles of \Rcite{\S5.2}. At every input edge $e$ a smooth
decomposition $G_e+(1-G_e)$ is inserted, where $G_e=1$ for $r_e\le t/4$
and $G_e=0$ for $r_e\ge t/2$; the factor $G_e$ is the \emph{edge
default} and $1-G_e$ its \emph{complement}. At every cell $Y$ the
analogous decomposition of the observation chord
$\abs{V_Y-\widehat m_Y}$, with thresholds $Wt$ and $2Wt$, gives the
\emph{observation default} and its complement. The constant $W$ is fixed
before $L$ in Section~\ref{appD:sec:core}.

\begin{lemma}[Cell geometry, mean error and alignment]\label{appD:lem:mean}
Let $O\in\{O_+,O_-\}$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The cells~\eqref{appD:eq:cells} partition $\Z^2$, each has exactly
$l^2$ sites, and no fine site lies on a cell boundary. Any two sites of a
cell are joined inside the cell by a path of at most $D_{\rm cell}l$
nearest-neighbor edges, where $D_{\rm cell}$ is fixed before $L$.
\item For unit spins $q_x\in S^3$, with $m_Y=(Qq)(Y)$ and
$r_e=\abs{d_eq}$, and for every value of the tag on the fallback branch,
\begin{equation}
 \abs{m_Y-\widehat m_Y}\le\frac{C_{\rm mean}}l\sum_{e\subset\cB_Y}r_e,
 \label{appD:eq:mean-linear}
\end{equation}
where $C_{\rm mean}$ is fixed before $L$.
\item If every edge inside $\cB_Y$ has $r_e\le T$ and $H\ge H_0(L)$, then
the normalized branch is selected and
\begin{equation}
 \abs{m_Y-\widehat m_Y}\le C_LT^2 .
 \label{appD:eq:mean-quadratic}
\end{equation}
\item There is $K_L$ such that, on the closed supports of the internal
edge defaults and of the observation default of $Y$, including the
supports of their product-rule derivatives,
\begin{equation}
 \abs{q_x-V_Y}\le K_Lt,\qquad
 \abs{\Log(q_xV_Y^{-1})}\le2K_Lt\qquad(x\in\cB_Y),
 \label{appD:eq:alignment}
\end{equation}
where $\Log$ is the principal logarithm.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) The partition, the site count and the absence of boundary sites are
\Ccite{Lemma~4.1}, whose hypotheses are~\eqref{appD:eq:cells} with the
center $c$ and the bump $\chi$. The same lemma joins every site of a cell
to a bounded central region by a path of length $O(l)$ inside the cell.
Concatenating two such paths with a path of bounded length in the central
region joins any two sites of the cell by at most $D_{\rm cell}l$ edges.

(ii) We give the argument in full, to check that it applies to $S^3$ and
to every fallback tag, and that its constant is fixed before $L$. Smooth
sampling gives $w_Y(x)\le C_w/l^2$, with $C_w$ fixed before $L$. The
support of $w_Y$ lies in the fine-axis square
\[
 A_Y=\{x\in\Z^2:\abs{x^i-x_Y^i}\le\tfrac75\rho l,\ i=0,1\},
\]
since $O$ maps a point whose coordinates are at most $\rho l$ in absolute
value to one whose coordinates are at most $(\frac35+\frac45)\rho l$. The
square $A_Y$ lies strictly inside the cell: its points have rotated
coordinates of absolute value at most $\frac{49}{25}\rho l=0.2744\,l<l/2$.
Join an ordered pair $(x,y)$ of sites of $A_Y$ first horizontally, along
the row of $x$, and then vertically, along the column of $y$. A
horizontal edge in row $r$ is used only by pairs with $x^1=r$, whose total
weight is $\sum_{x:x^1=r}w_Y(x)\le C/l$, because a row of $A_Y$ has at
most $Cl$ sites. Likewise a vertical edge in column $s$ is used with total
weight at most $\sum_{y:y^0=s}w_Y(y)\le C/l$. Since $\abs{q_x-q_y}$ is at
most the sum of the chords along the path,
\[
 \Sigma_Y:=\sum_{x,y}w_Y(x)w_Y(y)\abs{q_x-q_y}
 \le\frac Cl\sum_{e\subset\cB_Y}r_e .
\]
The spins have unit length and $\abs{q_x-q_y}\le2$, so
\[
 1-\abs{m_Y}^2=\frac12\sum_{x,y}w_Y(x)w_Y(y)\abs{q_x-q_y}^2\le\Sigma_Y .
\]
On the normalized branch,
$\abs{m_Y-\widehat m_Y}=1-\abs{m_Y}\le1-\abs{m_Y}^2\le\Sigma_Y$. On the
fallback branch $\abs{m_Y}<\frac12$, and every constituent spin
$q_{\tau_Y}$ that the tag can select satisfies
\[
 \abs{m_Y-q_{\tau_Y}}\le1+\abs{m_Y}\le2\bigl(1-\abs{m_Y}^2\bigr)
 \le2\Sigma_Y .
\]
This proves~\eqref{appD:eq:mean-linear}; only the unit length of the
spins in $\R^4$ was used.

(iii) If every internal chord is at most $T$, the paths of (ii) give
$\abs{q_x-q_y}\le ClT$ for all weighted sites $x,y$, hence
$1-\abs{m_Y}^2\le Cl^2T^2$. For fixed $L$ choose $H_0(L)$ so that this is
less than $\frac34$ when $H\ge H_0(L)$. Then $\abs{m_Y}>\frac12$, the
normalized branch is selected, and
$\abs{m_Y-\widehat m_Y}\le1-\abs{m_Y}^2\le C_LT^2$. This also verifies
the use of \Ccite{Cor.~4.2} made here, uniformly in the spin values.

(iv) On the closed supports in question every internal edge has
$r_e\le t/2$, and the observation chord satisfies
$\abs{V_Y-\widehat m_Y}\le2Wt$. The paths of (i) give
$\abs{q_x-q_y}\le D_{\rm cell}lt/2$ for $x,y\in\cB_Y$, hence
$\abs{q_x-m_Y}\le Clt$ and $\abs{m_Y}\ge1-Clt$. For $H$ large the
normalized branch is selected, and
$\abs{q_x-\widehat m_Y}\le\abs{q_x-m_Y}+(1-\abs{m_Y})\le2Clt$. With the
observation chord, $\abs{q_x-V_Y}\le(2Cl+2W)t=:K_Lt$. Right
multiplication by $V_Y^{-1}$ is an isometry of $\Hq$, so
$\abs{q_xV_Y^{-1}-\mathbf 1}=\abs{q_x-V_Y}$. For $\xi\in\Img\Hq$ with
$\abs\xi<\pi$ one has $\abs{\exp\xi-\mathbf 1}=2\sin(\abs\xi/2)$, and
$\sin u\ge2u/\pi$ for $0\le u\le\pi/2$. Hence the principal logarithm
satisfies $\abs{\Log(q_xV_Y^{-1})}\le\frac\pi2K_Lt\le2K_Lt$. The radial
protectors and the larger smooth alignment profiles are supported where
these bounds hold. They therefore select the principal branch on their
closed derivative supports, and the angles used there are principal
logarithms.
\end{proof}

\subsection{Initialization and the inclined observation}
\label{appD:sec:init}

At free history zero the precision is $K_0=d^*d$, and the positive
completion may be taken with $\ell_0=\sqrt{1-c_0}\,I$
(\Rcite{Lemma~4.2}, \Ccite{Prop.~4.4}). The initial clipped
energy~\eqref{eq:kinetic} is therefore
\[
 \mathcal E_{0,t}(q)=\sum_eS_t(r_e)+\frac{1-c_0}2\sum_em_e(q)\,r_e^2 .
\]
We compare it with the nearest-neighbor energy
$\mathcal E_{\rm nn}(q)=\frac12\sum_er_e^2$. Since
$q_x\cdot q_y=1-\frac12r_{\{x,y\}}^2$, the nearest-neighbor density on a
lattice $\Lambda$ with $2\abs\Lambda$ edges is
$e^{\beta\sum q_x\cdot q_y}=e^{2\beta\abs\Lambda}e^{-\beta\mathcal E_{\rm nn}}$.
An edge is \emph{good} if $r_e\le t$ and \emph{bad} otherwise; a bad edge
has $m_e=0$. A good edge is \emph{enabled} if $m_e=1$; otherwise its
kinetic row is \emph{deleted}.

\begin{lemma}[Initial representation]\label{appD:lem:init}
Let $b=\beta\in[H_N/2,2H_N]$. At layer $N$ the nearest-neighbor density
equals $e^{2b\abs\Lambda}e^{-b\mathcal E_{0,t}}\,\Xi_0$, with zero
canonical slots and zero regular errors, where $\Xi_0$ is the initial
gas of Definition~\ref{init:def:cover}. For every fixed exponent $A'$ and
$H$ large,
\begin{equation}
 \sup_x\sum_{\lambda:x\in P_\lambda}e^{A's_\lambda}\norm{k_\lambda}_\infty
 \le e^{-c'p^2}\le w_N .
 \label{appD:eq:initial-gas}
\end{equation}
\end{lemma}

\begin{proof}
This is Lemma~\ref{init:lem:cover} with zero sources: the representation
is~\eqref{init:eq:density}, and~\eqref{appD:eq:initial-gas}
is~\eqref{init:eq:cap} with $A_1=A'$, since $C_Le^{-cp^2}\le e^{-c'p^2}$
for every fixed $c'<c$ and large $H$. The proof of that lemma involves
only the fine lattice, so it is the same for every block geometry. We keep the strong reserve $e^{-c'p^2}$
of these weights; it is used in Lemmas~\ref{appD:lem:joint}
and~\ref{appD:lem:connected}.
\end{proof}

\paragraph{The inclined observation.}
The step integrates against the kernel~\eqref{eq:observation}
(\Rcite{eq.~(5.2)}) with $a=1$ and $Q=Q_\pm$:
\[
 \mathcal K_b(\dd V\mid q)=\E_\tau\prod_Yz(b)^{-1}
 e^{-b\abs{V_Y-\widehat m_Y(q,\tau_Y)}^2/2}\,\omega(\dd V_Y).
\]
Here $\widehat m_Y=m_Y/\abs{m_Y}$ if $\abs{m_Y}\ge\frac12$; otherwise the
independent tag $\tau_Y$ selects a site of $\cB_Y$ with the law $w_Y$,
and $\widehat m_Y=q_{\tau_Y}$. The normalizer $z(b)$ is independent of the
unit vector $\widehat m_Y$, because proper $SO(4)$ acts transitively on
$S^3$ and $\omega$ is invariant (Lemma~\ref{lem:proper-frame}). Hence
$\mathcal K_b$ is a probability kernel, also on the fallback branch, and
its product normalization is one scalar per coarse cell, that is, per
$l^2$ fine sites.

\subsection{Scalar data, neighborhoods and the energy ledger}
\label{appD:sec:ledger}

\begin{lemma}[Scalar data of the inclined step]\label{appD:lem:scalar}
Let $K_0=d^*d$ and $Q=Q_\pm$, and let $K'$, $P$ and $C$ be the output
precision, the prediction and the conditional covariance of
\Ccite{eq.~(4.2)}.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $C=(K_0+Q^*Q)^{-1}$, $K_0P=Q^*K'$ and $I-QP=K'$. The prediction
preserves constants and centered affine fields:
\begin{equation}
 \sum_YP(x,Y)=1,\qquad\sum_YP(x,Y)\,(c+lOY)=x .
 \label{appD:eq:affine}
\end{equation}
\item For every ordered fine-coordinate difference of total order
$s=0,1,2$, the inventory fixed in the
\hyperref[scalar:norms]{scalar-norm conventions} for
Theorem~\ref{thm:C3-scalar}, with
constants $c$ and $C_s$ fixed before $L$,
\begin{equation}
 \sup_x\sum_Ye^{c\abs{x-x_Y}/l}\abs{\nabla_f^sP(x,Y)}\le C_sl^{-s},
 \label{appD:eq:P-bounds}
\end{equation}
where $\nabla_f$ is a nearest-neighbor difference in a fine coordinate
direction, acting on $x$. Its displacement moments of orders
$0\le m\le128$ use the smaller exponential weight in those conventions;
the row bound for $l^s\nabla_f^sP$ remains uniform before $L$.
\item The positive completions $\mathsf A_0=(\sqrt{c_0}\,I,\ell_0)^T$ and
$\mathsf A'=(\sqrt{c_0}\,I,\ell')^T$ of the input and output histories,
with $X=\mathsf A_0d$ and $X'=\mathsf A'd'$, and maps
$\mathcal M,\mathcal N$ satisfy the isometry, null, ambient and harmonic
identities
\begin{equation}
 \mathcal M^*\mathcal M+\mathcal N^*\mathcal N=I,\qquad
 \mathcal NX'=0,\qquad
 \mathcal M^*(Xu,V-Qu)=X'V,\qquad
 \mathcal MX'=(XP,I-QP).
 \label{appD:eq:stack}
\end{equation}
The fine-output part of $\mathcal M$ has row bound $C/l$ and column bound
$Cl$, and its first two fine differences have row bounds $C/l^2$ and
$C/l^3$; the coarse slots of $\mathcal M$ have bounded row and column
norms.
\item The symbol of $K'-\widehat\Delta$ vanishes to fourth order at zero
momentum, where $\widehat\Delta$ is the lattice Laplacian symbol.
\end{enumerate}
\end{lemma}

\begin{proof}
Parts (i), (ii) and (iv) are \Ccite{Prop.~4.3} applied to $K_0$ and
$Q_\pm$; the affine identity~\eqref{appD:eq:affine} is its statement
that $P$ preserves centered affine fields, with the rotation and scale of
the output frame. Part (iii) is \Ccite{Prop.~4.4, eqs.~(4.7)--(4.8)}.
These are scalar identities. We tensor them with $I_4$ for ambient
spins, and, once the chart is introduced, with $I_3$ for the three
tangent Gaussian coordinates; only these scalar statements are taken from
C3. They replace the axis-aligned Fourier free stack of \Rcite{\S4 and
App.~A}, and normalization is by the cell area $l^2$.
\end{proof}

\paragraph{Metric and neighborhoods.}
All geometric radii are measured in the fine lattice, with the coarse
site $Y$ placed at $x_Y$. Both $O$ and $O^T$ have $\ell^1$ operator norm
$\frac75$, and $\abs{O^T(x-c)/l-[x]}_1\le1$ for every fine site $x$. Let
$n_{\rm prim}$ bound the number of primitive kernels in a local formula,
and fix $\varepsilon_{\rm tr}<1/(10^5n_{\rm prim})$. Every primitive
kernel and every inverse window is truncated at fine radius
$\varepsilon_{\rm tr}M$; the truncated kernels are the \emph{numerical}
kernels, denoted by a subscript $s$, as in $\mathsf A_s$, $\ell_s$,
$\mathcal M_s$ and $\mathcal N_s$. Because the kernels are localized in
coarse units, the truncation leaves tails $C_Le^{-c_LM}$. Let
$C_{\rm cell}l$ bound the fine diameter of a cell and
$C_{\rm mask}\log(2/t')$ the coarse radius of an output kinetic mask.
After $L$ is fixed, choose $H$ so large that
\begin{equation}
 C_{\rm cell}l+C_{\rm mask}l\log(2/t')<M/1000 .
 \label{appD:eq:margin}
\end{equation}
Together with the bound $n_{\rm prim}$, this puts the radius of every
local composition below $M/100$. Long tails and chains are treated
differently: each of their hops is kept as a separate read. Consequently
the neighborhood assignments of \Rcite{\S C.1} are valid: spins are
frozen within $3M$ of the seeds, rows are assigned within $5M$,
stationary squares within $8M$ and defaults within $14M$, with $20M$
noncore halos and $50M$ footprints. An exterior incident row lies farther
than $3M-M/100>2.5M$ from the seeds, and assigned default and window
reads lie within $14M+M/100<18M<50M$. Covering by one ball per seed shows
that these neighborhoods of a component with $s_c$ seeds contain at most
$C_LM^2s_c$ rows, cells or queries. Enlargements of output graphs are
kept on their own complete records, separate from these core
neighborhoods.

\paragraph{The ledger variables.}
With the numerical kernels put
\begin{gather*}
 X=(\sqrt{c_0}\,dq,\ell_sdq),\qquad
 Y_{\rm obs}=V-\widehat m,\qquad
 X'=(\sqrt{c_0}\,d'V,\ell'_sd'V),\\
 \zeta=(\sqrt{c_0}\operatorname{clip}_{t'}d'V,\,m'\ell'_sd'V),\qquad
 (\nu,w)=\mathcal M_s\zeta,
\end{gather*}
where $d'$ is the coarse gradient, $m'$ the output kinetic mask, and
$\operatorname{clip}_{t'}$ replaces a vector longer than $t'$ by the
vector of length $t'$ in the same direction. Fine edges are indexed by
$e$ and coarse edges by $e'$, and the index $2$ denotes the second
component, as in $X_{2,e}$.

\begin{lemma}[Energy ledger]\label{appD:lem:ledger}
\begin{enumerate}[label=\textup{(\roman*)}]
\item Entrywise,
\begin{equation}
 \abs\zeta+\abs w\le Ct,\qquad\abs\nu\le C_\nu t/l,
 \label{appD:eq:stack-size}
\end{equation}
with $C$ and $C_\nu$ fixed before $L$.
\item The numerical input kinetic energy plus the observation energy
minus the numerical output kinetic energy is the sum of the rows
\begin{align}
 \mathcal F_e&=S_t(r_e)+\tfrac12m_e\abs{X_{2,e}}^2-\nu_e\cdot X_e
 +\tfrac12\abs{\nu_e}^2,
 &\mathcal O_Y&=\tfrac12\abs{Y_{{\rm obs},Y}-w_Y}^2,\nonumber\\
 \mathcal C_{e'}&=\zeta_{e'}\cdot X'_{e'}-\tfrac12\abs{\zeta_{e'}}^2
 -S_{t'}(\abs{d'_{e'}V})-\tfrac12m'_{e'}\abs{X'_{2,e'}}^2,\nonumber\\
 \mathcal U_{e'}&=\zeta_{e'}\cdot\bigl[\mathcal M_s^*(X,Y_{\rm obs})
 -X'\bigr]_{e'},
 &\mathcal V_i&=\tfrac12\abs{(\mathcal N_s\zeta)_i}^2,\nonumber\\
 \mathcal Z_{e'}&=\tfrac12\zeta_{e'}\cdot\bigl[(I-\mathcal M_s^*\mathcal M_s
 -\mathcal N_s^*\mathcal N_s)\zeta\bigr]_{e'} .
 \label{appD:eq:ledger}
\end{align}
This is the energy identity \Rcite{eq.~(5.15)} for the inclined
observation; the rows $\mathcal O_Y$ and $\mathcal V_i$ are called
$\mathcal B_Y$ and $\mathcal N_i$ there.
\item There is an exponentially summable coarse kernel $a(e',Y)\ge0$,
whose column sums are bounded by a constant $C_U$ fixed before $L$, such
that
\begin{equation}
 \abs{\mathcal Z_{e'}}\le C_Le^{-c_LM}t^2,\qquad
 \abs{\mathcal U_{e'}}\le C_Lte^{-c_LM}
 +Ct\sum_Ya(e',Y)\abs{m_Y-\widehat m_Y}.
 \label{appD:eq:ledger-tail}
\end{equation}
\end{enumerate}
Together these replace \Rcite{eqs.~(5.14)--(5.16)}.
\end{lemma}

\begin{proof}
(i) The clipped first component of $\zeta$ has length at most $t'\le2t$,
and the mask $m'$ bounds the second component by $Ct'$. The coarse slots
of $\mathcal M_s$ have bounded rows, which bounds $w$, and its fine-output
part has row bound $C/l$ (Lemma~\ref{appD:lem:scalar}(iii)), which bounds
$\nu$.

(ii) The rows $\mathcal F$ and $\mathcal O$ sum to the input and
observation energies, minus $(\nu,w)\cdot(X,Y_{\rm obs})$, plus
$\frac12\abs{(\nu,w)}^2$. Since $(\nu,w)=\mathcal M_s\zeta$, the cross
term is $\zeta\cdot\mathcal M_s^*(X,Y_{\rm obs})=\zeta\cdot
X'+\sum_{e'}\mathcal U_{e'}$, and
$\frac12\abs{\mathcal M_s\zeta}^2=\frac12\abs\zeta^2-\sum_i\mathcal V_i
-\sum_{e'}\mathcal Z_{e'}$. Adding $\sum_{e'}\mathcal C_{e'}$ cancels
$\zeta\cdot X'$ and $\frac12\abs\zeta^2$ and leaves minus the output
energy.

(iii) Write $Y_{\rm obs}=(V-Qq)+(m-\widehat m)$. For the full kernels the
ambient identity in~\eqref{appD:eq:stack} gives
$\mathcal M^*(X,Y_{\rm obs})-X'=\mathcal M^*(0,m-\widehat m)$. Let
$a(e',Y)$ be the absolute value of the kernel of the coarse slot of
$\mathcal M^*$; its column sums are bounded before $L$ by
Lemma~\ref{appD:lem:scalar}(iii). The numerical kernels differ from the
full kernels by $C_Le^{-c_LM}$ in the weighted norms, the fields involved
are bounded since chords are at most $2$, and $\abs\zeta\le Ct$. This
gives the bound on $\mathcal U$. For the full kernels the defect
$I-\mathcal M^*\mathcal M-\mathcal N^*\mathcal N$ vanishes by the isometry
identity, so $\mathcal Z$ is a truncation error, at most
$C_Le^{-c_LM}\abs\zeta^2$.
\end{proof}

\subsection{The core reserve}\label{appD:sec:core}

\paragraph{Seeds and components.}
A complement of an edge or observation profile
(Section~\ref{appD:sec:mean}) is a primary \emph{seed}, and every true
bad output edge, with $\abs{d'_{e'}V}>t'$, is a mandatory seed. The
constant $W$ is fixed before $L$ and larger than twice the constant in
the bound $\abs w\le Ct$ of~\eqref{appD:eq:stack-size}. Seeds whose $50M$
footprints meet are joined into \emph{components}. For each component we
freeze the spins within $3M$ of its seeds and assign to it the numerical
rows within $5M$, the stationary squares within $8M$ and the defaults
within $14M$. The remaining \emph{exterior} spins have the principal
coordinates $T_x=V_{[x]}$, $\xi_x=\Log(q_xT_x^{-1})$, so that
$q_x=\exp(\xi_x)T_x$. By Lemma~\ref{appD:lem:mean}(iv) the principal chart
and its radial extensions are valid on all retained default supports. In
particular the $\mathcal F$ and $\mathcal O$ rows farther than $2.5M$
from every seed, the \emph{selected} rows, have enabled masks, unclipped
output, a mean on its normalized branch, and angles that are principal
logarithms of size $O_L(t)$.

\paragraph{Affine rows.}
Put $\mathfrak R=(X-\nu,Y_{\rm obs}-w)$, and rotate a selected row
$\mathfrak R_i$ by right multiplication to a nearby output reference
$V_{o(i)}$. Its constant first-degree coefficients at alignment and its
offset at zero exterior angle are
\[
 D_0=(\mathsf A_sd,-Q),\qquad
 F_i^0(V)=\Img\bigl(\mathfrak R_i(0,V)V_{o(i)}^{-1}\bigr).
\]
The terms of $D_0$ that act on frozen angles are included in the offset.
Frozen principal angles are extended smoothly by a radial cutoff
equal to one through radius $a_t=2K_Lt$ and zero from radius
$2a_t=4K_Lt$ onward. Increase $H$ at fixed $L$ so $4K_Lt<\pi/2$.
This plateau contains the closed supports in
Lemma~\ref{appD:lem:mean}(iv) by \eqref{appD:eq:alignment}.
Let $D_{\rm ex}$ be the exterior columns of $D_0$ and $F$ the extended
offset; the \emph{affine row} is $\mathfrak R_i^{\rm aff}=(D_{\rm ex}\xi+F)_i$. It
is an approximation, and the difference $\mathfrak R_i-\mathfrak R_i^{\rm
aff}$ stays in the prepared nonlinear factor. For a call with empty output
inventory, fix every queried output status to ``no flag'', replace
clipping by the identity and the output masks by one, and extend the
resulting analytic formula through the required graph chords $<4t'$; cut
it off only on a larger graph domain. On the outgoing regular mask it
agrees with the original expression. Calls with output inventory keep
their fixed output statuses and are differentiated only at fixed statuses.

For this extension use the estimates in
\eqref{appD:eq:stack-size} with constants enlarged before choosing
$L$. The first slot now has size at most $4t'$ on the required
domain. The second slot has the same order bound by the
summable row of $\ell'_s$ on the queried chords. The row estimates
for $w,\nu$ therefore apply with fixed larger constants. Include
the fixed larger domain of the smooth cutoff in these choices,
and take the noise threshold $W$ large enough for
$\abs{w_Y}\le Wt/2$ there as well.

\paragraph{Choice of $L$ for the payments.}
Fix $d_0<c_0/16$ first. Let $C_\nu$ be the constant
of~\eqref{appD:eq:stack-size}, $C_{\rm fail}$ the constant of the
failed-mask estimate in Step~2 below, and $C_U$ the constant
of~\eqref{appD:eq:ledger-tail}; all three are fixed before $L$. Choose
$l=5L$ so large that
\begin{equation}
 \frac{C_\nu}l<\frac{\sqrt{c_0}}8,\qquad
 \frac{C_\nu\sqrt{c_0}}l<\frac{d_0}{16},\qquad
 \frac{C_{\rm fail}+C_UC_{\rm mean}}l<\frac{d_0}{16},
 \label{appD:eq:pre-L}
\end{equation}
with smaller fractions if needed for the finitely many payments. These
conditions involve only constants fixed before $L$.

\begin{lemma}[Core reserve]\label{appD:lem:core}
Let $L$ satisfy~\eqref{appD:eq:pre-L} and let $H$ be large. On the
retained sector tests around a component with $s_c$ seeds, in the
principal coordinates,
\begin{equation}
 \sum_{\rm assigned}(\mathcal F+\mathcal O+\mathcal C+\mathcal U
 +\mathcal V+\mathcal Z)
 -\frac12\sum_{\rm selected,\ assigned}\abs{D_{\rm ex}\xi+F}^2\ge ct^2s_c ,
 \label{appD:eq:reserve}
\end{equation}
and each seed reserve is used once. The same holds on the no-output-flag
extension, on the supports of the attached protectors, and on the
supports of all fixed-order derivatives of the retained profiles. This is
\Rcite{Lemma~5.2, eq.~(5.17)} for the inclined step.
\end{lemma}

\begin{proof}
The proof has five steps.

\emph{Step 1: direct payments.} On an enabled good input edge,
$\mathcal F_e=\frac12\abs{X_e-\nu_e}^2$ is a square. On a good edge the
first component $\frac12\abs{X_{1,e}-\nu_{1,e}}^2$ of $\mathcal F_e$ is
always a square; the second component is a square if the row is enabled,
and is treated in Step~2 otherwise. At a seed with $t/4\le r_e\le t$ the
first component is at least
$\frac12(\sqrt{c_0}\,t/4-C_\nu t/l)^2\ge c_0t^2/128$, by the first
condition in~\eqref{appD:eq:pre-L}. On a bad edge $S_t(r_e)=d_0tr_e$, and
the cross term with the first component of $\nu$ is at most
$C_\nu\sqrt{c_0}\,tr_e/l<d_0tr_e/16$. After the payments of Steps 2
and 3, each of which uses another fraction $d_0/16$, the linear branch
keeps at least $\frac{d_0}2tr_e$. A noise seed has
$\abs{Y_{{\rm obs},Y}}\ge Wt$ and $\abs{w_Y}\le Wt/2$, so
$\mathcal O_Y\ge W^2t^2/8$. On an output flag, $r=\abs{d'_{e'}V}>t'$ and
the first component of $\mathcal C_{e'}$ is
\[
 (c_0-d_0)t'r-\tfrac12c_0t'^2\ge\bigl(\tfrac{c_0}2-d_0\bigr)t'r ,
\]
while its second component cancels exactly, because $m'_{e'}=0$.
Finally $\mathcal V\ge0$.

\emph{Step 2: failed masks.} Enabled second-stack rows are squares. A
disabled row $e$ has a witness $f$ with $r_f>te^{\dist(e,f)/R_*}$, and at
most $C(1+\log(r_f/t))^2\le Cr_f/t$ rows have a given witness. At the
initial layer $\ell_0=\sqrt{1-c_0}\,I$ is local, which gives
$\abs{X_{2,e}}\le r_e$ directly. With
$\abs\nu\le C_\nu t/l$, the negative cross terms of all disabled rows sum
to at most $(C_{\rm fail}t/l)\sum_{r_f>t}r_f$. By~\eqref{appD:eq:pre-L}
this is paid by a fraction $d_0/16$ of the linear reserves.

\emph{Step 3: the mean error.} Summed over assigned rows, the mean part
of~\eqref{appD:eq:ledger-tail} costs at most
$C_Ut\sum_Y\abs{m_Y-\widehat m_Y}$. In a cell with an internal chord above
$T$, split the sum in~\eqref{appD:eq:mean-linear} into chords above $t$
and the others. The former cost
$(C_UC_{\rm mean}t/l)\sum_{r_f>t}r_f$, which another fraction $d_0/16$ of
the linear reserves pays, by~\eqref{appD:eq:pre-L}. A cell has at most
$2l^2$ internal edges, so the latter cost at most $C_Lt^2$ per such cell.
Select in each such cell one witness with $r_f>T$. Internal edge sets of
different cells are disjoint, so this residual loss is at most
\[
 C_L\frac tT\,t\sum_{\rm witnesses}r_f .
\]
Since $t/T=H_N^{-0.01}p\to0$, it is paid by the unused part of the
reserve $d_0tr_f$ after $H$ is increased. In a cell whose internal chords
are all at most $T$, \eqref{appD:eq:mean-quadratic} gives the cost
$C_LtT^2$.

\emph{Step 4: affine squares and the remaining losses.} Selected assigned
rows enter Steps 1--3 only through nonnegativity. On their principal charts Taylor's formula gives
$\abs{\mathfrak R_i-\mathfrak R_i^{\rm aff}}\le C_LM^{d_{\rm prim}}t^2$ and
$\abs{\mathfrak R_i}+\abs{\mathfrak R_i^{\rm aff}}\le C_LM^{d_{\rm prim}}t$, so the
subtraction of their affine squares costs $C_LM^{d_{\rm prim}}t^3$ per row. A
component has at most $C_LM^2s_c$ rows and cells, so all unpaid losses
are at most
\[
 C_LM^{d_{\rm prim}}s_c\bigl(t^3+tT^2+te^{-c_LM}\bigr)=o(t^2s_c),
\]
because $tM^{d_{\rm prim}}\to0$, $T^2/t=H_N^{-0.48}/p\to0$ and $M^{d_{\rm prim}}e^{-c_LM}/t\to0$
at fixed $L$.

\emph{Step 5: derivative supports.} Every differentiated primary profile
keeps its lower bound on the chord or on the noise, and every
differentiated default keeps its closed upper bound. The attached radial
protectors and alignment profiles select the principal logarithm of
Lemma~\ref{appD:lem:mean}(iv) on these supports. Hence Steps 1--4 apply
on all fixed-order derivative supports and to the analytic
no-output-flag extension.
\end{proof}

\subsection{Windows and the Gaussian integration}\label{appD:sec:windows}

Let $E$ be the set of exterior sites of a primary pattern, $n=\abs E$,
and put
\[
 \widehat A=d^*\mathsf A_s^*\mathsf A_sd+Q^*Q,\qquad A=D_{\rm ex}^*D_{\rm ex} .
\]

\begin{lemma}[Windows and Gaussian integration]\label{appD:lem:windows}
Let $L$ be fixed and $H$ large.
\begin{enumerate}[label=\textup{(\roman*)}]
\item \emph{Coercivity.} For every scalar field $u$,
\begin{equation}
 \norm u_2^2\le2D_{\rm cell}l^3\norm{du}_2^2+2l^2\norm{Qu}_2^2 .
 \label{appD:eq:coercivity}
\end{equation}
\item \emph{The exterior matrix.} One has $\widehat A\ge c_0d^*d+Q^*Q\ge
c_lI$ with $c_l=\min\{c_0/(2D_{\rm cell}l^3),1/(2l^2)\}$, and
$\widehat A\le C_LI$. In the fine metric $\widehat A$ has exponential
Schur bounds with weight $c/l$. Moreover $A=\widehat A[E,E]$, and $A$
has the same bounds, uniformly in $E$ and in the compatible period.
\item \emph{Windows.} With the window radius $r_w=\varepsilon_{\rm tr}M$,
$\Omega_x=E\cap B_{r_w}(x)$, and $\Pi_u$, $E_u$ as in
Lemma~\ref{thm:window},
\begin{equation}
 \norm{\Pi_u}_{a_L}+\norm{(A+uI)^{-1}}_{a_L}\le\frac{C_L}{1+u},\qquad
 \norm{E_u}_{a_L}\le\frac{C_Le^{-c_LM}}{1+u},
 \label{appD:eq:windows}
\end{equation}
in weighted row and column norms with a weight $a_L>0$. The window
covariance $C_s=\frac12(\Pi_0+\Pi_0^*)$ of Lemma~\ref{thm:window} and all
its principal submatrices have upper and lower bounds that depend only on
$L$.
\item \emph{Gaussian integration.} Put $\mu=-\Pi_0^*D_{\rm ex}^*F$ and
$r_s=D_{\rm ex}\mu+F$, and let $Z\sim N(0,C_s\otimes I_3)$. For the prepared
product $\cG$ of the remaining factors,
\begin{equation}
 \int e^{-\abs{D_{\rm ex}\xi+F}^2/(2g^2)}\,\cG(\xi)\,\dd\xi
 =(2\pi g^2)^{3n/2}\det(C_s\otimes I_3)^{1/2}e^{-\abs{r_s}^2/(2g^2)}\,
 \E\bigl[e^{Q_s(Z)}\cG(\mu+gZ)\bigr],
 \label{appD:eq:gaussian}
\end{equation}
where $\xi\in(\Img\Hq)^E$ and
\[
 Q_s(Z)=\tfrac12Z^*\bigl[(C_s^{-1}-A)\otimes I_3\bigr]Z
 -g^{-1}(A\mu+D_{\rm ex}^*F)\cdot Z ;
\]
in the linear term $A$ and $D_{\rm ex}^*$ act componentwise in the three colors.
\item \emph{Normalization.} Let $J_{\exp}$ be the density of $\omega$ in
the exponential chart, so that $J_{\exp}(0)=1/(2\pi^2)$, and put
$\mathfrak c_g=(2\pi g^2)^{3/2}J_{\exp}(0)$. The leading window term at a
site $x$ is
\[
 h_x=-\frac32\int_0^\infty\Bigl\{(1+u)^{-1}
 -\bigl(A[\Omega_x,\Omega_x]+uI\bigr)^{-1}_{xx}\Bigr\}\,\dd u ,
\]
and $h_\circ(x)$ denotes its value for the empty pattern at the same fine
phase, that is, at the same class of $x$ modulo $lO\Z^2$. Then
$\abs{h_x}\le C_L$. After the scalar
$\mathfrak c_g^{\abs\Lambda}\exp\{\sum_xh_\circ(x)\}$ is extracted, the
factors returned to the owning cores, namely $\mathfrak c_g^{-1}$ and
$-h_\circ(x)$ at frozen sites and the differences $h_x-h_\circ(x)$, cost
at most $C_LM^2(1+\log g^{-1})s_c$ in the exponent.
\item \emph{Marginals and factorization.} For a read set $I$, the
marginal covariance $C_s[I,I]$ depends only on the windows centered at
the sites of $I$ and on the seed-status queries that decide exterior
membership within distance $r_w+3M$ of $I$. Disjoint complete supports,
with their $20M$ noncore halos, have zero cross covariance and disjoint
frozen Haar and tag variables, and their integrals factor exactly.
Deleting primary components outside a complete support changes none of
its queried windows or marginals.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) This is Lemma~\ref{lem:cell-coercivity} with $n_l=l^2$ and
$d_l=D_{\rm cell}l$ (Lemma~\ref{appD:lem:mean}(i)). Its constant, of order
$l^3$, is used only after $L$ is fixed.

(ii) The numerical stack keeps the block $\sqrt{c_0}\,I$ exactly. By the
margin~\eqref{appD:eq:margin}, every row incident on an exterior site is
selected, so $A=D_{\rm ex}^*D_{\rm ex}=\widehat A[E,E]$. Hence
Lemma~\ref{tool:lem:exterior}, with $n_l=l^2$ and $d_l=D_{\rm cell}l$, gives
the stated bounds, uniformly in $E$ and in the compatible period; its
constant $c_l$ is the one stated in~(ii).

(iii) By (ii), all hypotheses of Lemma~\ref{thm:window} hold, with
constants depending on $L$. That lemma with $r_w=\varepsilon_{\rm tr}M$
gives~\eqref{appD:eq:windows}, the factor $e^{-c'r_w}$ becoming
$e^{-c_LM}$. Choose $H$ so large that the residual is smaller than the
fixed spectral gap. Then the lemma gives the bounds on $C_s$ and on its
principal submatrices.

(iv) Substitute $\xi=\mu+gZ$, so that $\dd\xi=g^{3n}\dd Z$ and
$D_{\rm ex}\xi+F=r_s+gD_{\rm ex}Z$. Since $D_{\rm ex}^*r_s=A\mu+D_{\rm ex}^*F$,
\[
 -\frac{\abs{D_{\rm ex}\xi+F}^2}{2g^2}
 =-\frac{\abs{r_s}^2}{2g^2}-\frac12Z^*(C_s^{-1}\otimes I_3)Z+Q_s(Z).
\]
The Gaussian normalization
$\int e^{-Z^*(C_s^{-1}\otimes I_3)Z/2}\dd Z
=(2\pi)^{3n/2}\det(C_s\otimes I_3)^{1/2}$ gives~\eqref{appD:eq:gaussian}.
The whole prepared product stays inside the expectation. This is
\Rcite{eq.~(5.19)} with three tangent colors and the single law of $Z$.

(v) By~\eqref{appD:eq:windows}, the defect series and the resolvent
integral of \Rcite{eq.~(5.20)} converge. Every nonlocal chain has at
least one residual hop, and at a requested support exponent $A'$ its
weighted envelope is $C_L\operatorname{poly}(M,r)e^{CA'r}
(C_Le^{-c_LM})^r$, as in \Rcite{eq.~(5.21)}; the resolvent integral of a
residual uses the factor $(1+u)^{-2}$. The leading diagonal resolvent
term is extracted at every fine site, frozen sites included, at its fine
phase, and its changes are assigned once to the nearby core. The
integrand of $h_x$ is $O_L((1+u)^{-2})$ as $u\to\infty$, and the spectral
bounds of (ii) give $\abs{h_x}\le C_L$. A window $\Omega_x$ differs from
the empty-pattern window only within distance $r_w+3M$ of the seeds, so at
most $C_LM^2s_c$ sites are frozen or have $h_x\ne h_\circ(x)$, and
$\log\mathfrak c_g^{-1}\le C(1+\log g^{-1})$. This gives the stated cost,
which is the scalar cost in the core envelope~\eqref{appD:eq:core}. The
value $h_\circ(x)$ depends on the phase of $x$, and only its sum over the
$l^2$ phases of a cell is a scalar per coarse cell.

(vi) The covariance $C_s$ has range $r_w$, and by
Lemma~\ref{thm:window} its restriction to $I$ depends only on the
stated windows and queries. Disjoint complete supports with their
$20M$ halos are farther apart than $r_w$, so their cross covariance
vanishes, and they read disjoint frozen Haar and tag variables. The
Gaussian characteristic function on their union therefore factors, and
so do their integrals (Corollary~\ref{cor:window-factorization}). This is
\Rcite{Lemma~C.2} for the inclined step; it uses the marginals of the
single law of $Z$.
\end{proof}

\paragraph{The compulsory core.}
Mark every input-primary bit supplied by an initial covering label, and
require each marked bit to be supplied exactly once. On unmarked input
primaries keep the indicator $\one\{r_e\le t\}$; nonprimary edges already
have $r_e\le t/2$. The \emph{compulsory core} $B_c$ of a component is the
product of these local inventory checks, all queried positive and
negative output-status answers, the exponential of the assigned rows with
the selected affine squares subtracted, the $8M$ stationary exponent,
the $14M$ defaults and the attached profiles, together with the returned
normalization factors of Lemma~\ref{appD:lem:windows}(v). The core and the
separately retained covering labels enforce exactly the original
mandatory input cover, before any Gaussian integration.

\begin{lemma}[Core envelope]\label{appD:lem:core-envelope}
For $P_0$ and $H$ chosen as in Section~\ref{appD:sec:proof-step},
\begin{equation}
 \abs{B_c}\le e^{-c_Lp^2s_c+C_LM^{d_{\rm prim}}(1+\log g^{-1})s_c}\le e^{-c'_Lp^2s_c}.
 \label{appD:eq:core}
\end{equation}
\end{lemma}

\begin{proof}
By Lemma~\ref{appD:lem:core}, the assigned rows minus the selected affine
squares are at least $ct^2s_c$; multiplied by $b\ge H_N/2$ this is at
least $cp^2s_c/2$, since $t^2=p^2/H_N$. The determinant and frozen
normalizations cost at most $C_LM^2(1+\log g^{-1})s_c$
(Lemma~\ref{appD:lem:windows}(v)), and the remaining fixed-degree factors
at most $C_LM^{d_{\rm prim}}s_c$ in the exponent. Since $P_0\ge2d_{\rm prim}+2$,
$M^{d_{\rm prim}}(1+\log g^{-1})=o(p^2)$.
\end{proof}

\subsection{Prediction and the joint product bound}\label{appD:sec:joint}

Let $v_Y$ be the first tangent of the output spins at alignment, and put
$q^0_x=e^{\mu_x}V_{[x]}$.

\begin{lemma}[Prediction]\label{appD:lem:prediction}
On a stencil farther than $6M$ from the seeds,
\begin{equation}
 \abs{d_fq^0}\le\frac{Ct}l+C_LM^{d_{\rm prim}}t^2,\qquad
 \abs{r_s}\le C_LM^{d_{\rm prim}}\bigl(t^2+te^{-c_LM}\bigr),\qquad
 \abs\mu\le Ct+C_LM^{d_{\rm prim}}t^2,
 \label{appD:eq:prediction}
\end{equation}
where $d_f$ is a fine difference. Globally $\abs\mu\le C_LM^{d_{\rm prim}}t$, and the
local graph chart has size at most $C_LMt$. These bounds hold through
eight individual normalized jets and seven marked jets, with fixed powers
of $M$ and $p$; a changed map acting on an unchanged factor uses its
eighth jet. Under the guard $\abs{Z_x}\le c_Lp$ the fluctuating field
stays strictly inside the old graph plateau. This replaces
\Rcite{eq.~(5.22)}.
\end{lemma}

\begin{proof}
On such a stencil replace the numerical kernels and the window inverse by
the full empty-pattern operators; by~\eqref{appD:eq:windows} this costs
$C_Le^{-c_LM}$ times fixed position moments. In the full calculation the
first tangent of $q^0$ is exactly $Pv$: by the ambient and harmonic
identities~\eqref{appD:eq:stack} the field $Pv$ makes the linear residual
vanish, and since $D_{\rm ex}^*D_{\rm ex}$ is positive it is the unique solution of the
normal equation. Every other chart term contains at least two small
fields. The bounds~\eqref{appD:eq:P-bounds} with $s=1,2$ then
give~\eqref{appD:eq:prediction}. For a fixed normalized derivative, each
direction supplies a factor $t'$, comparable to $t$; each derivative of a
cutoff costs $t^{-1}$; and each nonlinear chart remainder carries one
further small field. This gives the jets with fixed powers of $M$ and
$p$. The fine chords of $q^0$ are at most $Ct/l+C_LM^{d_{\rm prim}}t^2$, and the guard
gives $g\abs{Z_x}\le c_Lgp$, which is a small multiple of $t$ for $c_L$
small; hence the plateau is respected.
\end{proof}

\begin{lemma}[Joint product bound]\label{appD:lem:joint}
For the prepared factors of the inclined step the hypotheses of
\Rcite{Lemma~D.1, Cor.~D.2} (Lemmas~\ref{lem:R-joint} and~\ref{lem:R-reserve}) hold. Consequently
the joint prepared-product estimate \Rcite{eq.~(5.26)} holds, including
the closed derivative supports and one marked discrepancy, and so do the
support-hit bounds needed for the tree condition \Rcite{eq.~(5.29)}. For
a nonempty output inventory these are supremum bounds and parameter
differences at fixed output statuses, as in~\cite{OpenAI_R}.
As in \Rcite{Lemma~5.3}, a selection lies in a fixed primary pattern,
and field derivatives are taken in allowed normalized directions. These
directions are rooted in the connected component of the complete read
union that they differentiate. A selection with disconnected read union is
differentiated componentwise, with one root per component; its values obey
the product bound without any connectivity assumption.
\end{lemma}

\begin{proof}
The proof has six steps.

\emph{Step 1: the prepared classes.} We verify the envelopes of the eight
classes of prepared factors of Section~\ref{tool:sec:classes} for this
step.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item An unassigned nonlinear row has remainder $C_LM^{d_{\rm prim}}t^2$ times a row
of size $C_LM^{d_{\rm prim}}t$, multiplied by $b$. Its envelope, with its normalized
jets, is $C_Lg\operatorname{poly}(M,p)$. The mean-error row is prepared
on its smooth branch and has the same bound.
\item A stationary square is $C_Lg^2\operatorname{poly}(M,p)$
by~\eqref{appD:eq:prediction}. The rows $\mathcal V$ and $\mathcal Z$ are
exceptionally small, by the null identity and the truncation.
\item Old canonical terms and old regular errors: the input has zero
slots and zero regular errors, so this class is empty.
\item The input kinetic operator $\ell_0$ is local, so all kinetic tails
are output tails. They keep their full endpoints, paths and queried
masks, with envelopes $C_Lg^{-d_{\rm prim}}e^{-c_LM}$.
\item Determinant and Gaussian-ratio chains are kept as explicit chains.
A ratio exponent has at most two vector endpoints and satisfies
$\abs{Q_\alpha(Z)}\le e_\alpha(1+\sum_{x\in I_\alpha}\abs{Z_x}^2)$.
\item The Haar-Jacobian ratio of $S^3$ in the exponential chart is
$J_{\exp}(\xi)/J_{\exp}(0)=\sin^2\abs\xi/\abs\xi^2$, and its opened
letter is $C_Lg^2\operatorname{poly}(M,p)$.
\item The opened edge, noise and chart defaults are failure letters; see
Step~2.
\item The initial covering weights keep their measurable physical
arguments, masks, attached protectors and the supremum
envelope~\eqref{appD:eq:initial-gas}. Each of their inventory edges is a
primary input edge, because $r_e>t$ forces its edge default to vanish.
Hence every hard use of such a weight meets a compulsory core.
\end{enumerate}

\emph{Step 2: failures.} By~\eqref{appD:eq:prediction}, a remote failure,
or any nonzero derivative support of it, forces $\abs{Z_x}\ge c_Lp$ at
some site of its stencil; a chart failure forces the stronger bound
$\abs{Z_x}\ge c/g$. Among $n_f$ specified distinct failures one can select
at least $c_Ln_f/M^{d_{\rm prim}}$ with disjoint stencils, and choose an offending
coordinate in each. The exponential Chebyshev inequality, with a
coefficient smaller than $1/(8\norm{C_s})$, and the Gaussian determinant
formula give
\begin{equation}
 \Prob(\text{all specified failures})\le e^{-c_Lp^2n_f/M^{d_{\rm prim}}},
 \label{appD:eq:failures}
\end{equation}
after the polynomial number of choices of offending sites is absorbed.
The estimate uses only the joint Gaussian law of the selected
coordinates. This is \Rcite{eq.~(5.27)} for the inclined step.

\emph{Step 3: the endpoint load.} For a chain with $r$ residual hops,
the number of paths through a fixed support site is at most
$\operatorname{poly}(M,r)\,(C_LM^{d_{\rm prim}})^{r+O(1)}$. Apply the chain envelope of
Lemma~\ref{appD:lem:windows}(v) at the support exponent $8A'$, and
H\"older's inequality on this finite set of paths. The summed eighth roots
of the envelopes are at most
\[
 \operatorname{poly}(M,r)\exp\bigl\{-c_LMr/8+O_L(r\log M)+CA'r\bigr\},
\]
which is summable in $r$ and tends to zero as $H$ increases. Every
endpoint set lies in its complete support, so this gives the per-site
square-root endpoint load \Rcite{eq.~(D.1)}.

\emph{Step 4: the ratio size.} After the fixed factors $g^{-d_{\rm prim}}$ and the
polynomial losses are absorbed, choose the ratio envelopes with
\[
 e_\alpha\le e^{-c_LMr_\alpha/2},\qquad
 \abs{I_\alpha}\le C_LM^{d_{\rm prim}}(1+r_\alpha)^{d_{\rm prim}},\qquad r_\alpha\ge1 .
\]
Let $c_{\rm cov}$ bound the covariance of the scalar coordinates of $Z$;
this is the covariance bound of Lemma~\ref{lem:R-joint}. For $H$ large,
uniformly in $r_\alpha$,
\[
 \bigl(2+4c_{\rm cov}\abs{I_\alpha}\bigr)\sqrt{e_\alpha}
 \le C_LM^{d_{\rm prim}}(1+r_\alpha)^{d_{\rm prim}}e^{-c_LMr_\alpha/4}
 \le\frac{c_LMr_\alpha}8\le\frac14\log\bigl(e_\alpha^{-1}\bigr).
\]
This is \Rcite{eq.~(D.2)}, verified independently of the support-hit
sum. An elementary ratio of two vectors has at most six scalar endpoints;
longer chains have polynomially many endpoints and pay the exponential
hop price.

\emph{Step 5: transport and scores.} Use one Gaussian marginal on the
complete read union, and the transport $W$ of
Lemma~\ref{tool:lem:transport}, whose hard sites are the protected
coordinates read by hard factors. For an output direction $v$, $W_x$ is
given by~\eqref{tool:eq:W} on the protected chart, where the inverse
differential of the exponential map is bounded. It fixes every hard
physical-spin argument wherever the attached protector is nonzero, so
Lemma~\ref{tool:lem:transport}(ii) gives the integration by parts
\Rcite{eq.~(5.28)}. With the total load $s_{\rm tot}$, the score and the
iterated scores have $L^4$ bounds
$C_Lg^{-d_k}(1+s_{\rm tot})^{d_k}\operatorname{poly}(M,p)$: at fixed
statuses the window inverses are independent of the field, so these bounds
follow from the window formula and the bounded chart derivatives. The
number of placements of derivatives is polynomial in the total load. Each
use of $g^{-d_k}$ carries a core, failure, ratio or exceptional-tail
reserve, and the half, quarter and eighth powers of these reserves dominate
$d_k\log g^{-1}$ by the choice of $P_0$ and $H$ in
Section~\ref{appD:sec:proof-step}. Thus all hypotheses of
\Rcite{Lemma~D.1, Cor.~D.2} hold, and these results give
\Rcite{eq.~(5.26)}, including the closed derivative supports and one
marked discrepancy. Field derivatives are taken only at fixed output
statuses.

\emph{Step 6: projection of loads and winding records.} Under record
projection the rotated coordinates enlarge distances by at most the
factor $\frac75$, which only enlarges a fixed dilation constant. Keep
unused load so that the projected load satisfies
$4s/l\le s'\le D_*(1+s/l)$. For every fixed requested output exponent
$A'$,
\[
 e^{A's'-As}(1+s)^{d_{\rm prim}}\le e^{A'D_*}(1+s)^{d_{\rm prim}}e^{-(A-A'D_*/l)s}.
\]
Choose $L$ with $A'D_*/l<A/4$; the unused old exponent then pays all
position and load polynomials, including the finite phase count $l^2$.
An output union of load at most $D_*s'$ is priced through the exponent
$A'D_*$ reserved before projection, and only in this way. Winding
provenance is kept under projection. For the shortest periods in the two
frames, $\ell_{\Gamma_{N-1}}\le\frac75\ell_{\Gamma_N}/l$, while
$M/M'\le2$. Hence, if $s\ge c_*\ell_{\Gamma_N}/M$, then
\[
 s'\ge\frac{4s}l\ge\frac{2c_*\ell_{\Gamma_N}}{lM'}
 \ge\frac{c_*\ell_{\Gamma_{N-1}}}{M'} ,
\]
so a winding record stays winding under projection and numerical
cancellation. The core placement entropy $(C_LM^{d_{\rm prim}})^{Cs_c}$ is paid
by~\eqref{appD:eq:core}. These facts give the support-hit bounds needed
for \Rcite{eq.~(5.29)}, and output-seeded components keep a suppression
stronger than $e^{-p^{3/10}}$.
\end{proof}

\subsection{Connected integration, canonical extraction and renewal}
\label{appD:sec:extraction}

\begin{lemma}[Connected integration]\label{appD:lem:connected}
The tree condition \Rcite{eq.~(5.29)} holds for the inclined step, and the
output has the exact representation \Rcite{eq.~(5.30)} with the inclined
scalar data. The mandatory covering rule is preserved, also by every later
off-mask correction. These identities hold for finite truncations and
pass to the full lists; the weights may be signed.
\end{lemma}

\begin{proof}
Every ordinary primitive of positive order $r$ has envelope
$C_Lg^r\operatorname{poly}(M,p)$ (Lemma~\ref{appD:lem:joint}, Step~1),
and the hard initial gas has the exceptional
reserve~\eqref{appD:eq:initial-gas}. With the support-hit bounds of
Lemma~\ref{appD:lem:joint} this gives the tree
condition~\eqref{tool:eq:tree-condition} for the primitive majorants
$a_\alpha$ on their complete supports $S_\alpha$. Disjoint complete
supports factor exactly (Lemma~\ref{appD:lem:windows}(vi)), and grouping
compatible selections by connected components is a bijection onto the
original prepared product. Lemma~\ref{tool:lem:trees} bounds the rooted
trees, and the connected Mayer coefficients of the optional background, by
$e^{s_\alpha}$. Only the background with empty output inventory is put in
the logarithm. Its forbidden terms that meet a seeded selection are opened
once and joined to that selection, so every new component keeps a
nonempty output inventory. This is \Rcite{eq.~(5.30)} with the inclined
scalar data. Every later off-mask correction is joined to the existing
inventory owner of a bad edge in its complete graph, and the same
component bijection preserves the mandatory cover
(Lemma~\ref{appC4:lem:masks}(ii)). Finite truncations satisfy these
identities, and the absolute bound of Lemma~\ref{tool:lem:trees} passes them
to the full lists.
\end{proof}

\begin{lemma}[Canonical output and raw error]\label{appD:lem:canonical}
\begin{enumerate}[label=\textup{(\roman*)}]
\item The principal part of the output is the finite Wick map: the
connected Wick expectations of at most four of R's quaternion vertices
\Rcite{eq.~(5.31)}, evaluated with the full empty-pattern scalar data and
the zero old canonical vector, through total order four, where $y_o$ and
$gZ$ count as order $g$. Its nonscalar terms lie in the seven slots, and
the extraction is exactly \Rcite{eq.~(5.32)}, with all $l^2$ fine-anchor
phases summed before the output symmetry and the compensation are used.
\item The output canonical vector and the kicks satisfy
\begin{equation}
 \norm{\mathbf P^\pm_{1,i}}_\sigma\le C_L\quad(1\le i\le7),\qquad
 \abs{\alpha^\pm_0}+\abs{\kappa^\pm_0}\le C_L,
 \label{appD:eq:first-vector}
\end{equation}
and $\mathbf P^\pm_1$, $\alpha^\pm_0$ and $\kappa^\pm_0$ are independent of
$b$, $H$, $N$ and the period.
\item The raw regular norm, before aligned-value and Hessian extraction,
satisfies
\begin{equation}
 \mathcal R\le C_Lg^{4.6}\le C_LH_N^{-2.3}.
 \label{appD:eq:first-raw}
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
(i) The first tangent of the prediction is harmonic
(Lemma~\ref{appD:lem:prediction}), which removes the pure-field cubic of
total order one. Odd Gaussian terms vanish, and a term with two Gaussian
fields leaves an invariant linear field, which vanishes by proper $SO(3)$
covariance (Lemma~\ref{appC4:lem:parity}(ii)). The remaining tensor and
order count is that of Lemma~\ref{lem:chiral-slots} and
Lemma~\ref{appC4:lem:extraction}(i); the odd alternating tensors are
retained. By Lemma~\ref{appD:lem:scalar}(iv) the analytic kinetic affine
Hessian of the output is one. The quarter-turn commutant and the packet
compensation (Lemmas~\ref{appC4:lem:commutant}, \ref{appC4:lem:packets}
and~\ref{appC4:lem:phases}, with Lemma~\ref{appC4:lem:inclined} for the
inclined observation) then give exactly \Rcite{eq.~(5.32)}. In particular,
by~\eqref{appD:eq:affine}, a coarse affine field $A(z-Y_0)$ is mapped to
the fine affine field $r\mapsto AO^Tr/l$, which preserves the
zero-Hessian normalization of the packets.

(ii) Each coefficient and each kick is a sum of contractions of at most
four vertices. For fixed $L$ the scalar kernels and their required
position moments are absolutely summable, and the color tensors have
fixed finite norms. Weighted convolution and the fixed weight $\sigma$
of~\eqref{eq:canonical-norm} bound these finite sums. Since the old
canonical vector is zero, these bounds use only the finiteness of the
Wick sums. The data involved are independent of $b$, $H$, $N$ and the
period.

(iii) The accuracy argument of Step~5 of the proof of
Theorem~\ref{thm:C4-step} (Section~\ref{appC4:sec:proof}) applies to this
step. It uses only the tree condition of Lemma~\ref{appD:lem:connected},
the common strengthened principal ball with an even Gaussian guard, and
finite Taylor expansion: inflating an ordinary primitive of order $r$ by
$g^{-0.96r}$ in the tree condition leaves $C_Lg^{4.6}$ for the terms of total
order at least five, and the Taylor expansion through total order four
costs $C_Lg^5\operatorname{poly}(M,p)$. Replacing short moments by full
moments and numerical kernels by full kernels costs exceptionally small
amounts, and the resulting answer is the Wick map of (i). This is
\Rcite{eq.~(5.38)} in the inclined geometry, and it
gives~\eqref{appD:eq:first-raw}, since
$g^{4.6}=b^{-2.3}\le(H_N/2)^{-2.3}$. The input has no regular error, so
\eqref{appD:eq:first-raw} is the whole raw error; the error transfer
\Rcite{Lemma~5.5} is used only at ordinary steps.
\end{proof}

\begin{lemma}[Renewal of the caps]\label{appD:lem:renewal}
\begin{enumerate}[label=\textup{(\roman*)}]
\item The kinetic increment $\Delta=\sum_{i\ {\rm bulk}}\mathfrak h_i$ of
the step satisfies
\begin{equation}
 \abs\Delta\le C_L(t')^{-2}g^{4.6}\le C_LH_N^{-1.3}(p')^{-2}
 \le C_LH_N^{-1.05}.
 \label{appD:eq:first-Delta}
\end{equation}
\item After normalization and reset the output regular errors satisfy
\begin{equation}
 \norm{f'}_{8,N-1,A}\le C_LH_N^{-2.3}=o\bigl(H_{N-1}^{-2.05}\bigr).
 \label{appD:eq:first-error}
\end{equation}
\item The output covering labels satisfy
\[
 \sup_x\sum_{\lambda:x\in P_\lambda}e^{As_\lambda}\norm{k'_\lambda}_\infty
 \le C_Le^{-c_Lp^{3/10}}=o\bigl(e^{-(p')^{1/4}}\bigr),
\]
and all inventories are kept.
\item The bulk coupling, the volume scalar and the extracted canonical
coefficients are bulk sums, and they are the same on every compatible
period.
\end{enumerate}
\end{lemma}

\begin{proof}
(i)--(ii) Group the raw terms into $C_4$ orbit packets and strengthen
their masks (Lemmas~\ref{appC4:lem:masks}
and~\ref{appC4:lem:extraction}(iii)). Every extraction is defined from the
full lifted bulk raw list at each output anchor. For a term $f_i$ of that
list let $v_i=f_i(\mathbf 1)$ be its aligned value and $\mathfrak h_i$ its
scalar unit-affine Hessian; the corresponding short period copies use the
same coefficients. The normalized direction bound gives
$\abs{v_i}\le[f_i]_{8,N-1}$ and
$\abs{\mathfrak h_i}\le C(t')^{-2}[f_i]_{8,N-1}$, with no support-size
factor, because $r/(1+r)^8$ is bounded. Apply the exact identity
\Rcite{eq.~(5.40)}. Its regular part has zero aligned value and, by
Lemma~\ref{appC4:lem:commutant}, zero affine Hessian. Its off-mask part
contains an output bad edge and belongs to the mandatory inventory
component of that edge. Now~\eqref{appD:eq:first-raw}
gives~\eqref{appD:eq:first-Delta}, since
$(t')^{-2}=H_{N-1}/(p')^2\le H_N/(p')^2$. Reset the kinetic coupling by
\Rcite{eq.~(5.41)}: group the base paths into $C_4$-orbits and allocate
$S_o$ to them in proportion to their scalar affine Hessians, which sum to
one. The regular norm of the reset is at most $C_L(t')^2\abs\Delta$; for
this single step the constant may depend on $L$. The resets of the
canonical prefactors have higher total order, and the order-four
subtraction $\alpha P'_4$ is already part of \Rcite{eq.~(5.32)}. This
gives~\eqref{appD:eq:first-error}, which renews the regular cap with all
eight derivatives.

(iii) The seeded suppression of Lemmas~\ref{appD:lem:core-envelope}
and~\ref{appD:lem:joint} is stronger than $e^{-p^{3/10}}$, and it
survives the finitely many mask, orbit and reset decorations; moreover
$p^{3/10}/(p')^{1/4}\to\infty$.

(iv) Fine phases, window scalars and canonical extractions are bulk sums
over complete phase sets. Short recorded formulas fold exactly
(Lemmas~\ref{lem:folding} and~\ref{lem:short-lifts}). A disagreement
between a period and the bulk has a long path or record, and its unused
exponential price pays a declared winding record for its constant or
Hessian; a Hessian disagreement is multiplied by $S_o$, which recovers the
factor $(t')^2$. Every bulk scalar is used unchanged on every period.
These are the recorded operations of Step~7 in the proof of
Theorem~\ref{thm:C4-step} (Section~\ref{appC4:sec:proof}), with the cell
area $l^2$.
\end{proof}

\subsection{Proof of Proposition~\ref{prop:inclined-step}}
\label{appD:sec:proof-step}

\begin{proof}[Proof of Proposition~\ref{prop:inclined-step}]
The proof has three steps.

\emph{Step 1: constants.} The constants are chosen in the order of
Section~\ref{app:constants}, so that every constant fixed before $L$ stays
independent of $L$. The quantities of this appendix enter that order as
follows.
\begin{enumerate}[label=\textup{(\alph*)}]
\item Before $L$: the bump $\chi$, $d_0<c_0/16$, the constants
$D_{\rm cell}$ and $C_{\rm mean}$ of Lemma~\ref{appD:lem:mean}, the
constants of \Ccite{Props.~4.3--4.4}, $W$, and fixed support exponents and
dilation constants for the finitely many operations.
\item The dyadic $L\ge A_0$ satisfies~\eqref{appD:eq:pre-L}, the
projection inequality $A'D_*/l<A/4$ of Lemma~\ref{appD:lem:joint}, and the
conditions of Theorem~\ref{thm:C4-step} for the ordinary diagonal
contraction. Then $l=5L$, the window, coercivity and chart constants, and
$\varepsilon_{\rm tr}$ are fixed.
\item The canonical caps are chosen successively. Let
$d_{\rm diag}=C/L<1$ be the ordinary diagonal bound of
Theorem~\ref{thm:C4-step}(ii), and $F_i$ the ordinary bound contributed to
slot $i$ by the earlier caps. Take
\[
 B_i\ge\max\bigl\{\norm{\mathbf P^+_{1,i}}_\sigma+1,\
 \norm{\mathbf P^-_{1,i}}_\sigma+1,\ (F_i+1)/(1-d_{\rm diag})\bigr\},
\]
which is finite by~\eqref{appD:eq:first-vector}. These are the caps of
Step~8(c) in the proof of Theorem~\ref{thm:C4-step}
(Appendix~\ref{app:C4}), and the triangular discrepancy
weights~\eqref{appC4:eq:weights} are chosen after them. The first output
lies within these caps, and every later ordinary map preserves them; only
the ordinary diagonal estimate is used for this.
\item The degree $d_{\rm prim}$ exceeds every fixed polynomial degree in
the scores, the load counts, the chart formulas and the normalizations, and
$P_0\ge2d_{\rm prim}+2$.
\item $H$ is so large that~\eqref{appD:eq:margin}, the small principal
charts, the positive windows, \eqref{appD:eq:core},
\eqref{appD:eq:first-error} and the explicit scale inequalities
\Rcite{eq.~(5.43)} hold with the fixed-$L$ constants. This is possible:
$p^2/M^{d_{\rm prim}}$ dominates $p^{3/10}$ and the fixed score logarithms,
$M^{d_{\rm prim}}/p^2\to0$, $t/T\to0$, $T^2/t=H_N^{-0.48}/p$,
$g^{4.6}/\delta_{N-1}=O(H_N^{-0.25})$, and every exponentially small
window error beats any fixed power of $H_N$ because
$M\asymp(\log H_N)^2$. Increasing $H$ makes these conditions uniform for
$H_N\ge H$.
\end{enumerate}

\emph{Step 2: the step.} With these choices,
Lemma~\ref{appD:lem:init} represents the input, and the inclined
observation is a probability kernel. Lemmas~\ref{appD:lem:scalar}
to~\ref{appD:lem:renewal} carry out the construction of
\Rcite{\S\S5.2--5.7} for the inclined observation. The output lists are
translation covariant and $C_4$-covariant: the quarter turns about the
cell centers preserve the inclined blocking (Theorem~\ref{thm:C3-scalar}),
the scalar data are $C_4$-covariant, all fine phases are summed before the
output symmetry is used (Lemma~\ref{appD:lem:canonical}(i)), and the output
assignments are averaged over $C_4$ with exact masks
(Lemma~\ref{appC4:lem:masks}). Hence the output is an exact density of the
quarter-turn class at layer $N-1$, whose free history is the single
inclined observation, and Lemmas~\ref{appD:lem:canonical}
and~\ref{appD:lem:renewal} and Step~1(c) renew the canonical, regular and
covering caps. Lemma~\ref{appD:lem:renewal}(iv) gives the independence of
the bulk coupling and the volume scalar from the compatible period. This
proves part (i) of the proposition. The coupling
formula~\eqref{eq:inclined-coupling} is \Rcite{eq.~(5.11)} for this step,
with the kicks of~\eqref{appD:eq:first-vector} and the bound
\eqref{appD:eq:first-Delta}; together with~\eqref{appD:eq:first-error}
this proves part (ii). Part (iv) is Step~1(a)--(b), and part (v) collects
Lemmas~\ref{appD:lem:core}--\ref{appD:lem:renewal}.

\emph{Step 3: the next band.} The first kicks $\alpha^\pm_0,\kappa^\pm_0$
are the values of the inclined canonical map at zero input, and we use
only their bound $C_L$. By~\eqref{eq:inclined-coupling},
$\abs{b'-b}\le k_L$ for a fixed $k_L$ and every $b\in[H_N/2,2H_N]$. If
$\abs{b-H_N}\le H_N/4$, then $b'\in[\frac34H_N-k_L,\frac54H_N+k_L]$. For
$H>4(k_L+2\gamma+1)$ this interval lies strictly inside
$[(H_N-\gamma)/2,2(H_N-\gamma)]=[H_{N-1}/2,2H_{N-1}]$. For a bare coupling
$\beta=\vartheta_N+s$ with $\abs s\le\bar s$,
\[
 \abs{\beta-H_N}\le\frac1{2\pi}\log\frac{H_N}H+\bar s
 \le\frac{H_N}{2\pi eH}+\bar s\le\frac{H_N}4
\]
once $H\ge8\bar s+1$, because $\log(H_N/H)/H_N\le1/(eH)$. This proves
part (iii).
\end{proof}

\subsection{Canonical orbits and transients}\label{appD:sec:orbits}

In this subsection and the next, $\mathfrak D$ denotes the complete bulk
scalar-data tuple fixed in the
\hyperref[scalar:norms]{norm conventions for Theorem~\ref{thm:C3-scalar}}.
The observation geometry is fixed, and data are compared by the single
discrepancy $\mathrm d_{{\rm sc},L}$ defined there, including its analytic
norm, explicit momentum jets and displacement-moment inventory.
For a canonical input $\mathbf P$ within the caps we write
$\mathcal C_{\mathfrak D}(\mathbf P)$ for the output canonical vector of
the finite Wick map \Rcite{eqs.~(5.31)--(5.32)}, and
$\alpha_{\mathfrak D}(\mathbf P)$, $\kappa_{\mathfrak D}(\mathbf P)$ for
its kicks. The norm $\norm{\mathbf P}_{\rm tri}=\sum_ia_i\norm{\mathbf
P_i}_\sigma$ uses the triangular weights $a_i$ of
Theorem~\ref{thm:C4-step}, fixed in~\eqref{appC4:eq:weights}.

\begin{lemma}[Dependence on the scalar data]\label{appD:lem:data}
Let $\mathfrak D_1$ and $\mathfrak D_2$ be scalar data of ordinary steps
such that $\mathrm d_{{\rm sc},L}(\mathfrak D_1,\mathfrak D_2)\le\delta$,
with the norms fixed in Theorem~\ref{thm:C3-scalar}. Then, for every
$\mathbf P$ within the common caps,
\begin{equation}
 \norm{\mathcal C_{\mathfrak D_2}(\mathbf P)
 -\mathcal C_{\mathfrak D_1}(\mathbf P)}_{\rm tri}
 +\abs{\alpha_{\mathfrak D_2}(\mathbf P)-\alpha_{\mathfrak D_1}(\mathbf P)}
 +\abs{\kappa_{\mathfrak D_2}(\mathbf P)-\kappa_{\mathfrak D_1}(\mathbf P)}
 \le C_L\delta .
 \label{appD:eq:data}
\end{equation}
\end{lemma}

\begin{proof}
By \Rcite{eqs.~(5.31)--(5.32)} a retained term is a connected expectation
of at most four vertices. Its position coefficient is a finite product of
kernels and fixed color tensors, with absolutely summable position
indices. Telescope such a product between the two data sets: in each
resulting term one factor is a difference, of norm at most $C_L\delta$
in the corresponding slot of $\mathrm d_{{\rm sc},L}$, and every other
factor has a fixed bound $C_L$. Cauchy estimates on
$\Omega_{\epsilon_L/2}$ control the momentum jets through order four.
Weighted convolution and the fixed exponential coefficient norm bound
the connected position sum; its displacement powers are covered by the
listed moments through order $128$, at the once-reduced weight.
The retained coefficient slots at $a_{\rm can}=32\sigma$ for all
positional kernels, and at $2\sigma$ for prediction rows, keep the
coefficient norm unchanged; the smaller moment weights are not used in
their place.
Differences of inverses
use $U_2^{-1}-U_1^{-1}=U_2^{-1}(U_1-U_2)U_1^{-1}$, and the positive square
roots have bounded derivatives on the fixed spectral interval. Affine
extraction inserts at most a quadratic displacement moment, and output
compensation is a bounded linear operation after symmetrization
(Lemmas~\ref{appC4:lem:fixed-norm} and~\ref{appC4:lem:phases}).
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:inclined-canonical}(i)--(ii)]
The proof has three steps. By Lemma~\ref{appD:lem:rules}(ii) below, the
auxiliary rules on ordinary data are the equivariant rules
of~\cite{OpenAI_R}.

\emph{Step 1: orbit comparison.} By~\eqref{appD:eq:first-vector} and the
choice of the caps in Step~1(c) of the proof of
Proposition~\ref{prop:inclined-step}, the first inclined output
$\mathbf P^P_1$, $P\in\{+,-\}$, lies within the caps, and so does the first
ordinary output $\mathbf P^r_1$ (Theorem~\ref{thm:C4-step}(i)). From then
on, the inclined orbit and the ordinary orbit follow admitted histories
whose steps are common ordinary steps; after $h-1$ of them the two
histories share their $h-1$ most recent observations, all ordinary.
Theorem~\ref{thm:C4-step}(vi), applied to the two orbits started at
$\mathbf P^P_1$ and $\mathbf P^r_1$, gives
$d^P_h\le C_L\hat\varrho^{\,h-1}$ for $h\ge1$, and
\begin{equation}
 \abs{\alpha^P_h-\alpha^r_h}+\abs{\kappa^P_h-\kappa^r_h}
 \le C_L\hat\varrho^{\,h-1}\qquad(h\ge1).
 \label{appD:eq:kick-difference}
\end{equation}
Enlarging $C_L$ by the factor $\hat\varrho^{-1}$
proves~\eqref{eq:inclined-orbit}.

\emph{Step 2: the ordinary orbit.} Compare the ordinary orbits of lengths
$h$ and $h'>h$, aligning their last $h$ maps. These are two orbits within
the caps whose last $h$ steps are common ordinary steps, so
Theorem~\ref{thm:C4-step}(vi) gives
\[
 \norm{\mathbf P^r_{h'}-\mathbf P^r_h}_{\rm tri}
 +\abs{\alpha^r_{h'}-\alpha^r_h}+\abs{\kappa^r_{h'}-\kappa^r_h}
 \le C_L\hat\varrho^{\,h},
\]
uniformly in $h'$. Thus the ordinary vectors and kicks are Cauchy with rate
$\hat\varrho$, and \Rcite{Thm.~6.1, eqs.~(6.1)--(6.2)}
(Theorem~\ref{thm:R-calibration}) identifies the limits of the kicks as
$-\gamma$ and $-\gamma/(2\pi)$. Letting $h'\to\infty$
gives~\eqref{eq:inclined-kicks} for $P=r$.

\emph{Step 3: the inclined kicks.} By~\eqref{appD:eq:kick-difference} and
Step~2, \eqref{eq:inclined-kicks} holds for $P=\pm$ and $h\ge1$, after $C_L$
is enlarged; the finite first kicks are included in $C_L$. The series
$\cT_P$ converges absolutely. The kicks, and hence the transients, are
properties of the formal canonical orbit: they depend on $L$ and on the
scalar prescription and are fixed before $H$ is chosen. The value of
$\cT_\pm-\cT_r$ is identified in Section~\ref{sec:canonical}.
\end{proof}

\subsection{Mirror covariance}\label{appD:sec:mirror}

Let $S=\operatorname{diag}(1,-1)$ and $R_cx=c+S(x-c)$ be as in
Section~\ref{subsec:inclined}, before
Proposition~\ref{prop:inclined-canonical}. The map $R_c$ maps $\Z^2$ onto
itself and preserves nearest-neighbor pairs.

\begin{lemma}[Reflected geometry]\label{appD:lem:reflection}
Since $SO_+=O_-S$,
\begin{equation}
 R_c(c+lO_+Y)=c+lO_-SY,\qquad R_c\cB^+_Y=\cB^-_{SY},\qquad
 w^-_{SY}(R_cx)=w^+_Y(x).
 \label{appD:eq:reflection}
\end{equation}
The tag laws and the normalized and fallback means are transported, the
nearest-neighbor density and the product measure $\prod_x\omega(\dd q_x)$
are invariant under the relabeling by $R_c$, and the spherical observation
is covariant.
\end{lemma}

\begin{proof}
$R_c(c+lO_+Y)=c+SlO_+Y=c+lO_-SY$. For $v\in[-l/2,l/2)^2$,
$R_c(x^+_Y+O_+v)=x^-_{SY}+O_-Sv$, and
$S[-l/2,l/2)^2=[-l/2,l/2)\times(-l/2,l/2]$ differs from $[-l/2,l/2)^2$
only on the boundary. The reversal of the half-open boundary makes no
difference, because no fine site lies on a cell boundary
(\Ccite{Lemma~4.1}); hence $R_c\cB^+_Y=\cB^-_{SY}$. For the weights,
$R_cx-x^-_{SY}=S(x-x^+_Y)$ and $O_-^TS=O_+S=SO_+^T$, so
$O_-^T(R_cx-x^-_{SY})=SO_+^T(x-x^+_Y)$: the rotated coordinates of $R_cx$
in $\cB^-_{SY}$ are those of $x$ in $\cB^+_Y$ with the second one negated.
Since $\chi$ is even, the samples and their normalizations agree. The tags
sample sites with these weights, so their laws are transported, and so
are the normalized and fallback means. Since $R_c$ is a lattice
automorphism preserving nearest-neighbor pairs, the nearest-neighbor
density and $\prod_x\omega(\dd q_x)$ are invariant, and the observation
kernel is covariant.
\end{proof}

\begin{lemma}[Covariant auxiliary rules]\label{appD:lem:rules}
The auxiliary rules of the construction (edge lifts, intertwiners and
positive stacks, their truncations and windows, profiles and protectors,
masks, seed and ownership rules, the joining and projection of records,
and the analytic no-flag extensions) can be chosen on the whole family of
ordinary and inclined geometries and data so that the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Every rule is covariant under the square symmetry group $D_4$,
acting together with the integer origin shifts that restore the chosen
origins; in particular it is covariant under $R_c$.
\item On ordinary data every rule is the equivariant rule
of~\cite{OpenAI_R}.
\item The history-difference estimates of
Theorem~\ref{thm:C3-scalar}(ii)--(iii) hold for the chosen rules.
\end{enumerate}
\end{lemma}

\begin{proof}
For the edge lifts, the intertwiners and the positive stacks take the
rules of \Ccite{Prop.~4.4} (Theorem~\ref{thm:C3-scalar}(iii)). Their kernels
are scalar and act componentwise, so they serve the $O(4)$ model unchanged.
The proof of \Ccite{Prop.~4.4} chooses them by one finite average over $D_4$, acting on
geometries and data together with the edge signs, the plaquette actions and
the integer origin shifts, on a family that contains both inclined types:
first the lift is averaged, then the intertwiner with the averaged lift
fixed, and the factorization of the defect and the positive square roots
are computed from the averaged objects; these operations commute with the
action. The precisions themselves are not averaged. This gives~(i) for
these rules. The covariance under $D_4$ is a property of the family: an
individual inclined history is only $C_4$-covariant, and the reflection
transports it to the mirror history, as \Ccite{Prop.~4.4} states. For an
ordinary step the construction of \Ccite{Prop.~4.4} is that of
\Rcite{Lemma~4.2}: \Ccite{Prop.~4.4} verifies the two analytic divisions of
that construction for the inclined step and keeps the coordinate-path
formula of \Rcite{Lemma~4.2} for an ordinary one. That rule is already
$D_4$-equivariant (Section~\ref{appC4:sec:free}), so every conjugate equals
it and the average leaves it unchanged; this gives~(ii). Finite averages of
rules obeying the history bounds obey them as well (\Ccite{Prop.~4.4}),
which gives~(iii). The remaining rules use chord norms, metric
neighborhoods, principal charts or complete labeled records. They are
covariant once ties are treated covariantly: tied paths and references are
kept together, or additive anchor assignments are split into copies with
identical complete reads.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:inclined-canonical}(iii)]
Choose the auxiliary rules by Lemma~\ref{appD:lem:rules} and the source
prescription by Proposition~\ref{src:prop:mirror}(ii). By
Lemma~\ref{appD:lem:reflection}, the relabeling by $R_c$ maps the input of
the type-$+$ step at a bare coupling $\beta$ to the input of the type-$-$
step at $\beta$, together with the cells, weights, tags and observation.
Every remaining operation of the step uses chord norms, metric
neighborhoods, principal charts or complete labeled records, and these
are transported by the relabeling. Yes-or-no status answers are
transported together with the numerical endpoints. Tied paths or
references are kept together, or additive anchor assignments are split
with identical complete reads. Connected component grouping, the Mayer
expansion of the optional background, finite Wick contraction and mask
corrections commute with the relabeling. Since $SJS=J^{-1}$, the
reflection permutes the four members of every $C_4$ packet, and it
commutes with the symmetrization of position arrays. On affine fields it
maps $A$ to $AS$, which preserves $\Tr(A^TB)$. Therefore the scalar
affine Hessians, and with them $\alpha$, $\kappa$ and $\Delta$, are
unchanged; so are the constants and the determinant traces.

On the coarse lattice of a layer $j\le N-1$ the reflection acts by
$Y\mapsto SY$, which maps the ordinary partition at the preselected origin
onto an integer translate of it; the integer translation $\tau_j$ maps it
back, and the block centers and their phases are transported with it. This
is the composite map $\widehat R_c$ of
Proposition~\ref{prop:inclined-canonical}(iii). Bulk translation covariance
and the summation of every phase leave the extracted scalars unchanged
under $\tau_j$. Induction over the steps gives representations at every
layer that $\widehat R_c$ maps onto each other, equal couplings and equal
errors extracted as scalars, and equal formal kicks
$\alpha^+_h=\alpha^-_h$ and $\kappa^+_h=\kappa^-_h$ for every $h$. Absolute
convergence of the transient series gives $\cT_+=\cT_-$, and the induction
gives $b^+_j=b^-_j$ and $\Delta^+_j=\Delta^-_j$ for equal bare couplings.
Bulk volume and normalization scalars are invariant scalars and agree;
partition scalars agree on reflected periods. Finally, the inputs at
corresponding layers are mapped onto each other by $\widehat R_c$, so
Proposition~\ref{src:prop:mirror}(ii) gives $c_{+,N,s,j}=c_{-,N,s,j}$ for
mirror runs of depth $N$ at the same bare offset $s$. This
proves~\eqref{eq:mirror}.
\end{proof}

\subsection{The common ordinary tail}\label{appD:sec:tail}

\begin{proof}[Proof of Corollary~\ref{cor:inclined-interface}]
The proof has two steps.

\emph{Step 1: the bounds.} By \Ccite{Prop.~4.3, eq.~(4.3)} and
\Ccite{Prop.~4.4}, with the finite inventory and once-chosen strip and
weights in Theorem~\ref{thm:C3-scalar}, the complete scalar histories
satisfy
\[
 \mathrm d_{{\rm sc},L}(\mathfrak D_1,\mathfrak D_2)\le C_Lr_0^m.
\]
Corollary~\ref{cor:window-difference} transfers it to the windows. Since
$L\ge A_0$, $r_0^m\le L^{-m}$. After the current coarse frames are
identified, the next ordinary $Q$ is the same for the two inputs, so the
scalar hypotheses of the comparison in Theorem~\ref{thm:C4-step}(v) hold.
That comparison, which extends \Rcite{eqs.~(5.12), (5.39)},
gives~\eqref{eq:inclined-shape}, with the exponent $C_R$
of~\eqref{eq:R-shape} in the history forcing $C_LH_j^{C_R}\eps_h$,
and~\eqref{eq:inclined-raw}, where $\eps_h\le L^{-m}$ is the history
discrepancy of Section~\ref{subsec:R-framework}.

\emph{Step 2: scope.} The corollary concerns common ordinary steps. For
$m=0$ one of the two inputs has no ordinary observation in its history: it
is a microscopic input, or the first output of an inclined run, which obeys
the caps of Proposition~\ref{prop:inclined-step}. From there on every step
is a common ordinary step.
\end{proof}
\section{The fine coupling forcing}\label{app:forcing}

This appendix proves Lemma~\ref{lem:fine-forcing} and
Lemma~\ref{init:lem:cover}. The following table locates the proof of each
assertion.

\begin{center}
\small
\begin{tabular}{@{}p{0.50\textwidth}p{0.42\textwidth}@{}}
\toprule
Statement & Proved in\\
\midrule
Lemma~\ref{lem:fine-forcing}(i), estimate~\eqref{rg:eq:fine-delta} & \S\ref{appE:sec:extraction}, from \S\S\ref{appE:sec:marks}--\ref{appE:sec:covering}\\
Lemma~\ref{lem:fine-forcing}(i), estimate~\eqref{rg:eq:fine-shape} & \S\ref{appE:sec:shape}\\
Lemma~\ref{lem:fine-forcing}(i) after an inclined first step & \S\ref{appE:sec:inclined}\\
Lemma~\ref{lem:fine-forcing}(ii), estimate~\eqref{rg:eq:fine-initial} & \S\ref{appE:sec:initial}\\
Lemma~\ref{lem:fine-forcing}(iii) (inclined first step) & \S\ref{appE:sec:inclined}\\
Lemma~\ref{init:lem:cover} (the initial gas) & \S\ref{appE:sec:initial}\\
Order of constants & \S\ref{appE:sec:constants} and Appendix~\ref{app:constants}\\
\bottomrule
\end{tabular}
\end{center}

The next table lists the passages of~\cite{OpenAI_R} that this appendix
re-derives for a marked coupling, together with the initial covering
prescription and the comparison argument that give the sharper bounds.

{\small
\begin{center}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.33\textwidth}>{\raggedright\arraybackslash}p{0.36\textwidth}>{\raggedright\arraybackslash}p{0.23\textwidth}@{}}
\toprule
Passage of \cite{OpenAI_R} & Replacement & Here\\
\midrule
Initial gas and coupling continuity \Rcite{\S7.1}, with the history-zero kinetic energy \Rcite{eq.~(5.3)} & complete footprints, exact mandatory cover, one-time row ownership, reserve and Lipschitz bound & Section~\ref{appE:sec:initial}\\
Observation \Rcite{eq.~(5.2)}; covariance and Gaussian completion \Rcite{eqs.~(4.4), (5.18)--(5.19)}; transport \Rcite{eq.~(5.28)} & normalized observation score, covariance resolvent and transport fixing the physical spins & Section~\ref{appE:sec:marks}\\
Changed-map clause of \Rcite{Lemma~5.5}, transfer \Rcite{eqs.~(5.34)--(5.35)} and raw errors \Rcite{eqs.~(5.38)--(5.39)} & isolated transfer and raw discrepancy retaining the coupling mark $\abs\lambda/H_j$ & Section~\ref{appE:sec:regular}\\
Canonical map \Rcite{eq.~(5.32), Lemma~5.4}; the kick $\kappa/b$ in \Rcite{eq.~(5.11)} & zero canonical coupling forcing and the explicit kick difference & Section~\ref{appE:sec:canonical}\\
Core and prepared-factor bounds \Rcite{Lemmas~5.2--5.3, eqs.~(5.17), (5.19)--(5.30), (C.1)}; marked reserve \Rcite{Lemma~D.1, Cor.~D.2} & marked core, ratio and joint estimates; connected reassembly retaining the stronger gas reserve & Section~\ref{appE:sec:covering}\\
Affine extraction and resets \Rcite{eqs.~(5.40)--(5.42)} & difference extraction with $(t')^{-2}$, compensation and the marked regular reset & Section~\ref{appE:sec:extraction}\\
Shape comparison \Rcite{eq.~(5.12)} and precise-coupling weakening at the end of \Rcite{\S5.7} & auxiliary admitted input at equal coupling, combined with the sharp parameter comparison & Section~\ref{appE:sec:shape}\\
Ordinary-history construction of \Rcite{Thm.~5.1}, including \Rcite{eqs.~(5.39)--(5.42)} & marked comparisons on the proved inclined first step and its ordinary tail & Section~\ref{appE:sec:inclined}\\
Finite choice inequalities \Rcite{eq.~(5.43)} & reserves for the coupling mark; primitive degrees before $P_0$, logarithmic degree after it & Section~\ref{appE:sec:constants}\\
\bottomrule
\end{tabular}
\end{center}
}

The comparison estimate~\eqref{eq:R-shape} of \Rcite{Thm.~5.1} bounds the
effect of a change $\lambda$ of the precise coupling by
$C_LH_j^{-b_*}\abs\lambda$. The proof of that theorem states, without a
display, that this dependence costs
$\operatorname{poly}(M_j,p_j)\abs\lambda/H_j$, and then weakens the bound to
the displayed form (claim~\ref{hyp:coupling} of
hypothesis~\ref{hyp:Rprime}). We derive the sharper bound by following the
construction of \Rcite{\S5} one output channel at a time, using its
displayed estimates and claim~\ref{hyp:construction}.

At fixed reference geometry the precise coupling $b$ enters a step only
through explicit powers of $b$ and through the size $g=b^{-1/2}$ of the
Gaussian fluctuation (claim~\ref{hyp:coupling}). Every such dependence has relative size
$\abs\lambda/H_j$: the derivative $b\partial_b$ of each factor is bounded by
a fixed polynomial in $M_j,p_j$ times an envelope of the same type, or is
paid by an exponentially small reserve, and
\[
 \int_{b_1}^{b_2}\frac{\abs{\dd b}}b\le\frac{2\abs\lambda}{H_j}
 \qquad(b_1,b_2\in[H_j/2,2H_j]).
\]
The proof has five parts.
\begin{enumerate}
\item Section~\ref{appE:sec:marks} computes the $b$-derivatives of the
observation kernel and of the Gaussian covariance, and transports the
Gaussian variables so that all physical spins stay fixed.
\item Sections~\ref{appE:sec:regular}--\ref{appE:sec:extraction} follow
these derivatives through the output channels of the step: regular errors,
canonical coefficients and kicks, the covering gas, and the extraction of
the kinetic error $\Delta$. Section~\ref{appE:sec:extraction} also
proves~\eqref{rg:eq:fine-delta}.
\item Section~\ref{appE:sec:shape} combines the resulting coupling bound
with the comparison estimate of~\cite{OpenAI_R} at equal couplings, and
proves~\eqref{rg:eq:fine-shape}.
\item Section~\ref{appE:sec:initial} proves Lemma~\ref{init:lem:cover} for
the initial covering gas of Definition~\ref{init:def:cover}, and
proves~\eqref{rg:eq:fine-initial}.
\item Section~\ref{appE:sec:inclined} treats histories with an inclined
first step, and Section~\ref{appE:sec:constants} fixes the order of
constants.
\end{enumerate}

\paragraph{Conventions.}
Within a step from layer $j$ to layer $j-1$ we write
\[
 t=t_j,\qquad t'=t_{j-1},\qquad p=p_j,\qquad M=M_j,\qquad g=b^{-1/2},
\]
with the scales~\eqref{eq:layer-scales}. Along the linear interpolation
between two admitted couplings, $b\in[H_j/2,2H_j]$; hence
$g\asymp H_j^{-1/2}$ and $g/t\asymp p^{-1}$. In every comparison of two
couplings the reference geometry is common to both: the scales
$H_j,t_j,M_j,p_j$, the profiles, windows, complete records and inventories,
and the rules that assign anchors (Section~\ref{subsec:R-framework}). The
seven coefficient lists $\mathbf P$ are taken without their displayed powers
of $b$, as in \Rcite{eq.~(5.6)}. For the objects of one step we use the
terms of \Rcite{\S\S5.2--5.7} defined in Section~\ref{subsec:glossary}, and
the eight classes of prepared factors of Section~\ref{tool:sec:classes}. In
this appendix a \emph{letter} is always a prepared factor opened as
$e^V-1$, the case of the glossary used here.

In this appendix a \emph{mark} on a product means the derivative
$b\partial_b$, or the difference between two couplings, applied to one of
its factors. This is the special case, for the coupling, of a marked
discrepancy in the sense of Lemma~\ref{lem:R-reserve}(d); the glossary
gives the general sense. The
\emph{reserves} (Section~\ref{subsec:glossary}) are the exponentially small
factors of the four kinds of Lemma~\ref{lem:R-reserve}(c): a compulsory core
factor, a failure test, a ratio factor, or a deterministic exceptional
factor. Reserves pay polynomial losses and negative powers of $g$.

Constants $C,c$ are fixed before $L$. Constants $C_L,c_L$ may depend on $L$,
on the fixed caps and comparison weights, on the tensor conventions and on
$P_0$, and, where stated, on $\eta$. The primitive polynomial degrees in
$M,p$ and the load are bounded by $d_{\rm prim}$. After $P_0$ is fixed,
$D$ is chosen so that
$\operatorname{poly}(M,p)\le C_L(\log H_j)^{D}$, in the order of
Appendix~\ref{app:constants}.
Polynomials in the load are paid from a reserved part of the support
exponent, using
$(1+s)^{d_{\rm prim}}\le C_{d_{\rm prim},\varepsilon}e^{\varepsilon s}$.

Ordinary steps are treated in the bulk and on the admitted periods of
Theorem~\ref{thm:C4-step}; a discrepancy may be taken as the maximum over
the bulk and any family of admitted periods. A first inclined observation
requires a period compatible with its blocking lattice
(Section~\ref{subsec:inclined}); the square dyadic tori
of~\cite{OpenAI_R} are not of this kind.
Sections~\ref{appE:sec:marks}--\ref{appE:sec:extraction} first compare two
inputs with the same shape (canonical coefficients, regular errors and
covering gas) and the same free history, but different couplings.
Sections~\ref{appE:sec:extraction} and~\ref{appE:sec:shape} then remove this
restriction.

\subsection{Parameter marks of the observation and the Gaussian}
\label{appE:sec:marks}

\paragraph{The observation kernel.}
Fix a tag and a mean direction $\widehat m$ in the
kernel~\eqref{eq:observation} (\Rcite{eq.~(5.2)}), and put
\[
 r=1-V\cdot\widehat m=\tfrac12\abs{V-\widehat m}^2\in[0,2].
\]
The precision in~\eqref{eq:observation} is $1$; for another fixed precision
$a$ replace $b$ by $ab$ below. Under $\omega$ the coordinate
$V\cdot\widehat m$ has density proportional to $(1-u^2)^{1/2}$ on $[-1,1]$,
so $r$ has density $c\sqrt{r(2-r)}$ on $[0,2]$ and
\[
 z(s)=c\int_0^2e^{-sr}\sqrt{r(2-r)}\dd r,\qquad
 c_1s^{-3/2}\le z(s)\le c_2s^{-3/2}\quad(s\ge1).
\]
For the lower bound restrict the integral to $0\le r\le s^{-1}$, where
$\sqrt{r(2-r)}\ge\sqrt r$. For the upper bound use
$\sqrt{r(2-r)}\le\sqrt2\,r^{1/2}$ and
$\int_0^\infty e^{-sr}r^{1/2}\dd r=\Gamma(3/2)s^{-3/2}$. Let $\E_s$ be the
expectation under the probability measure $z(s)^{-1}e^{-sr}\omega(\dd V)$.
The same comparison with $r^{k+1/2}$ gives $\E_sr^k\le C_ks^{-k}$ for every
fixed integer $k\ge1$. Therefore
\begin{equation}
 \partial_b\log\frac{e^{-br}}{z(b)}=-(r-\E_br),\qquad
 \Bigl\|\partial_b\log\frac{e^{-br}}{z(b)}\Bigr\|_{L^k}\le\frac{C_k}b .
 \label{appE:eq:observation-score}
\end{equation}
The tags and the fallback predicate do not depend on $b$. The kernel is a
mixture over the tags; its score is the conditional expectation of the
tagged score given $V$, and Jensen's inequality preserves the $L^k$ bound.
For $n$ observation blocks the score is the sum of the block scores, and
its $L^k$ norm is at most $C_kn/b$ by the triangle inequality.

In the step itself the denominator $z(b)$ of every block is extracted as a
bulk scalar, and the exponent $-br$ remains. On a retained smooth noise
default $r\le C_Lt^2$, so the mark of this exponent satisfies
$\abs{b\partial_b(br)}=br\le C_Lp^2$. On the complement of the default the
observation exponent belongs to a compulsory core factor, whose mark is
treated in Section~\ref{appE:sec:covering}. Interacting products are
estimated with these deterministic bounds; the moment
bound~\eqref{appE:eq:observation-score} concerns a single block.

\paragraph{The Gaussian covariance.}
Let $A_{\rm ex}$ be the exterior precision of \Rcite{\S5.2}: the principal
restriction to the exterior sites of the free precision $K_h+Q^*Q$, written
with the truncated kernels of the step. Let $A_\Omega$ be its principal
restriction to a window $\Omega$. At fixed reference geometry and primary
pattern, $A_{\rm ex}$, its principal inverse windows and the affine vector of
\Rcite{eqs.~(5.18)--(5.19)} do not depend on $b$
(claim~\ref{hyp:coupling}). Hence neither do the
normalized covariance $C_s$ and the mean $\mu$ of \Rcite{eq.~(5.19)}. The
substitution $\xi=\mu+gZ$ with $Z\sim N(0,C_s)$ shows that the physical
angles $\xi$ have covariance $\Sigma_b=b^{-1}C_s$. The windows of the
physical precision $bA_{\rm ex}$ are the inverses $(bA_\Omega+v)^{-1}$, and
for $v\ge0$ the resolvent identity gives
\begin{equation}
 (b_2A_\Omega+v)^{-1}-(b_1A_\Omega+v)^{-1}
 =-\lambda\,(b_2A_\Omega+v)^{-1}A_\Omega(b_1A_\Omega+v)^{-1},
 \label{appE:eq:resolvent}
\end{equation}
and at $v=0$ the right side equals $-\lambda(b_1b_2)^{-1}A_\Omega^{-1}$.
Symmetrizing the windows, or taking the full inverse
\Rcite{eq.~(4.4)}, gives
\begin{equation}
 \Sigma_{b_2}-\Sigma_{b_1}=-\frac{\lambda}{b_1b_2}\,C_s,\qquad
 b\partial_b\Sigma_b=-\Sigma_b .
 \label{appE:eq:covariance}
\end{equation}
These identities keep the exponentially weighted row and column bounds of
\Rcite{eq.~(5.18)}. Thus the covariance changes by the relative amount
$\abs\lambda/H_j$, while its absolute change is $O_L(\abs\lambda/H_j^2)$.

\paragraph{Transport of the Gaussian variables.}
Take the single Gaussian marginal on the complete read union $I$ of a
product, and write $q_z=\exp(\mu_z+gZ_z)V_{[z]}$ for $z\in I$, where $[z]$ is
the block that contains $z$. Put $W_b(Z)=Z/(2b)$. Since
$\partial_bg=-g/(2b)$,
\[
 \partial_bq_z+W_b\cdot\nabla_Zq_z=0\qquad(z\in I),
\]
so this transport fixes every physical spin. It is the linear field of
Lemma~\ref{tool:lem:transport}(iv) for the parameter $v=b$, with
$\kappa=1/(2b)$; no cutoff is needed, because $q_z$ depends on $b$ and $Z$
only through $gZ_z$. By that part, the transport
identity~\eqref{tool:eq:transport}, that is \Rcite{eq.~(5.28)}, holds and
has the score
\begin{equation}
 \operatorname{div}W_b-Z_I^*C_I^{-1}W_b
 =\frac{d_I-Z_I^*C_I^{-1}Z_I}{2b},\qquad C_I=C_s[I,I]\otimes I_3,
 \label{appE:eq:transport-score}
\end{equation}
where $C_s$ is the spatial covariance, the factor $I_3$ accounts for the
three tangent colors, and $d_I=3\abs I$ is the scalar dimension.
After whitening, $Z_I^*C_I^{-1}Z_I$ is the sum of the squares of $d_I$
independent standard Gaussian variables, and Minkowski's inequality bounds
the $L^4$ norm of the score by $C(1+d_I)/b$. The same formula holds for
bounded measurable functions of the physical spins, which need not be
differentiable: their expectation is an integral against the Gaussian
density of $\xi$, and the $b$-derivative of this density is the
score~\eqref{appE:eq:transport-score} times the density. Frozen Haar
variables, tags and output statuses stay fixed. For empty $I$ the score is
zero.

\paragraph{Profiles, explicit powers and read costs.}
Smooth profiles and protectors are functions of the angles $\mu+gZ$ and of
physical spins. The transport fixes them, and they stay attached to their
factors. Explicit powers of $b$ satisfy $b\partial_b(b^\nu)=\nu b^\nu$, and
$b\partial_bg=-g/2$. In a smooth composition at fixed $Z$ the mark inserts
the fluctuation $-gZ/2$; since $t\asymp gp$, its size in the normalized
direction norm of the input is at most $C\abs Z/p$. The number of reads is
at most a fixed polynomial in $M$ times the total load. These marks
therefore cost a fixed polynomial in $M$, $p$ and the load, times the common
factor $\int_{b_1}^{b_2}\abs{\dd b}/b\le2\abs\lambda/H_j$.

\paragraph{Different free histories.}
When two inputs have different free histories their window matrices
$G_1,G_2$ differ. The identity
$G_2^{-1}-G_1^{-1}=G_2^{-1}(G_1-G_2)G_1^{-1}$ and the window bounds for
history differences (\Rcite{eq.~(5.18)},
Corollary~\ref{cor:window-difference}) keep the factor $\eps_h$. For the
comparison of histories we use the displayed raw discrepancy
\Rcite{eq.~(5.39)}.

\subsection{The regular-error channel}\label{appE:sec:regular}

\paragraph{The transfer of an old error.}
The isolated response of an old regular error $f_X$ is the transfer
\Rcite{eq.~(5.34)}
\[
 \mathbb T_bf_X(V)=\E_{C_s}\bigl[\chi_X(q)f_X(q)\bigr],\qquad
 q_x=\exp(\mu_x+gZ_x)V_{[x]},
\]
in the empty primary pattern, where $\chi_X$ is the smooth cutoff of the old
error. It is separate from the remainder of order five. An input difference
is contracted by \Rcite{Lemma~5.5, eq.~(5.35)} through seven derivatives.
For a change of coupling acting on an unchanged error, differentiate the
transfer in $b$ at fixed $Z$. Through seven output derivatives, the single
insertion $-gZ/2$ uses at most the eighth derivative of $f_X$. The smooth old
cutoff is supported in the graph domain $\{r_e<4t:e\in X\}$, and each of its
derivatives costs $t^{-1}$, paired with the insertion $gZ$. The other
composition jets are those of \Rcite{eqs.~(5.22), (5.37)}. Gaussian moments
and the bounded number of derivative placements give, for every fixed
support exponent $A'$,
\begin{equation}
 \norm{\mathbb T_{b_2}f-\mathbb T_{b_1}f}_{7,j-1,A'}
 \le C_L\operatorname{poly}(M,p)\,\delta_j\,\frac{\abs\lambda}{H_j}.
 \label{appE:eq:transfer-mark}
\end{equation}
This is the coupling part of the bound for a changed map stated in
\Rcite{Lemma~5.5}; in the quarter-turn class it is part of
Lemma~\ref{appC4:lem:extraction}(ii).

The summation over supports is uniform in the depth. If a load $s$
projects to $s'\le D_*(1+s/L)$ (Definition~\ref{def:records}), then
\[
 e^{A's'-As}(1+s)^{d_{\rm prim}}
 \le e^{A'D_*}(1+s)^{d_{\rm prim}}e^{-(A-A'D_*/L)s},
\]
and the choice $A'D_*/L<A/4$ lets the unused exponent pay the polynomial.
Large loads and winding records use the same bound. Hence the constant
in~\eqref{appE:eq:transfer-mark} is a polynomial in $M$ and $p$ only.

\paragraph{The raw error.}
The remaining terms of the step have total order at least five and form the
Taylor difference \Rcite{eq.~(5.38)}. Together with the transfer, and after
the displayed canonical prefactors are expressed at
$b^-:=b+\alpha+\kappa/b$, they give the raw estimate \Rcite{eq.~(5.39)}. Let
$\mathcal R^\Delta_j$ be the norm, through order seven at layer $j-1$ and
with any of the reserved support exponents, of the difference of the two
raw regular lists. The input error discrepancy before division by $\delta_j$
is at most $C_L\delta_ju_j$, because its comparison weight in $u_j$ is fixed
and positive; moreover $g^{4.5}\le CH_j^{-9/4}$. Thus \Rcite{eq.~(5.39)}
reads
\begin{equation}
 \mathcal R^\Delta_j\le C_L\varrho_1\delta_ju_j
 +C_L\operatorname{poly}(M,p)\,\delta_j
   \Bigl(\eps_h+\frac{\abs{\lambda_j}}{H_j}\Bigr)
 +C_LH_j^{-9/4}\Bigl(u_j+\eps_h+\frac{\abs{\lambda_j}}{H_j}\Bigr),
 \label{appE:eq:raw}
\end{equation}
with $\varrho_1=C/L+o_H(1)$ (Theorem~\ref{thm:C4-step}(iv)). The middle term
contains the change~\eqref{appE:eq:transfer-mark} of the transfer map, and
the last term the remainder of order five. For two inputs with the same
shape and history the first term vanishes.

\subsection{The canonical channel and the kick
\texorpdfstring{$\kappa/b$}{kappa/b}}\label{appE:sec:canonical}

The coefficient extraction \Rcite{eq.~(5.32)} is a finite Wick operation on
the coefficient lists without their powers of $g$, with the normalized
covariance of \Rcite{eq.~(4.4)}. By \Rcite{Thm.~5.1} and
Theorem~\ref{thm:C4-step}(i)--(ii), the canonical map and the kicks
$\alpha_h,\kappa_h$ depend only on these lists and on the free history. A
change of coupling at fixed shape and history therefore leaves the output
coefficient lists and the kicks unchanged: the canonical channel has zero
coupling forcing. The contraction of this channel in the weighted norm is
the triangular contraction of \Rcite{Lemma~5.4}, whose same-slot responses
are at most $C/L$ (Theorem~\ref{thm:C4-step}(ii) in the quarter-turn class).
The changes of the displayed prefactors are part of~\eqref{appE:eq:raw}.

The term $\kappa/b$ of the explicit kick depends on $b$. The finite
polynomial Wick formulas and the absolutely summable kernels bound the
derivatives of $\kappa$ in the coefficients on the fixed caps; history
differences keep the factor $\eps_h$; and
$\abs{b_2^{-1}-b_1^{-1}}=\abs\lambda/(b_1b_2)$. Hence
\begin{equation}
 \Bigl|\frac{\kappa_2}{b_2}-\frac{\kappa_1}{b_1}\Bigr|
 \le\frac{C_L}{H_j}(u_j+\eps_h)+\frac{C_L}{H_j^2}\abs{\lambda_j}.
 \label{appE:eq:kappa}
\end{equation}
This term belongs to the explicit kick in~\eqref{eq:coupling-step} and is
separate from $\Delta$.

\subsection{The covering channel}\label{appE:sec:covering}

We follow the mark through the joint product estimates of the step and
through the connected sums.

\paragraph{The compulsory core.}
The compulsory core factor of a primary component $c$ is
\Rcite{eq.~(C.1)}
\[
 B_c=\mathcal P_c\,\mathcal I_c\,\mathcal A_c\,N_c\,e^{-bX_c},\qquad
 X_c=K_c+K^{\rm st}_c .
\]
Here $\mathcal P_c$ is the product of the primary profiles and defaults of
$c$, $\mathcal I_c$ the product of its local inventory checks, $\mathcal A_c$
the product of the attached protectors and alignment profiles, and $N_c$ the
normalization of the frozen sites and of the leading window determinants;
$K_c$ is the sum of the assigned energy rows minus the selected affine
squares, and $K^{\rm st}_c\ge0$ is the sum of the assigned stationary
squares. At fixed physical spins and statuses the masks and profiles are
fixed, and $X_c$ does not depend on $b$. Let $s_c$ be the number of seeds of
$c$. The reserve \Rcite{Lemma~5.2, eq.~(5.17)} gives $K_c\ge c_Lt^2s_c$ on the
supports of the profiles. Since $K^{\rm st}_c\ge0$, also
$X_c\ge c_Lt^2s_c$, and $bX_c\ge c_Lp^2s_c$ after renaming $c_L$. Each frozen
Gaussian normalization contributes a factor $b^{3/2}$, and the normalized
window determinants do not depend on $b$. With $n_c$ frozen sites,
therefore,
\begin{equation}
 b\partial_bB_c=\Bigl(\frac{3n_c}2-bX_c\Bigr)B_c .
 \label{appE:eq:core-mark}
\end{equation}
The window resolvent bound controls each leading determinant per site, and
its resolvent integral has the integrable tail $(1+v)^{-2}$. There are at
most $C_LM^2s_c$ such sites or rows, so
$\abs{\log N_c}\le C_LM^{d_{\rm prim}}(1+\log H_j)s_c$, in agreement with
\Rcite{eq.~(5.23)}. Using $ye^{-y}\le Ce^{-y/2}$ for $y\ge0$
in~\eqref{appE:eq:core-mark}, and $n_c\le CM^2s_c$,
\[
 \abs{b\partial_bB_c}\le C_L(1+M^2s_c)
 \exp\bigl\{-c_Lp^2s_c/2+C_LM^{d_{\rm prim}}(1+\log H_j)s_c\bigr\}.
\]
Choose $H$, after $P_0$, so large that the entropy term is less than
$c_Lp^2s_c/4$. The mark of the core then spends a fixed fraction of its
reserve and keeps the factor $\dd b/b$.

\paragraph{The other prepared factors.}
The remaining prepared factors are the eight classes of
Section~\ref{tool:sec:classes} \Rcite{\S5.3} (claim~\ref{hyp:conventions}).
They behave as follows under
the mark.
\begin{enumerate}[label=\textup{(\alph*)}]
\item Nonlinear energy rows (class~\ref{tool:class:rows}) have the ordinary
order $g$, and stationary rows and the Haar--Jacobian letter
(classes~\ref{tool:class:stationary} and~\ref{tool:class:haar}) have the
order $g^2$. At fixed physical arguments their
explicit $b$-derivative preserves their envelopes, and smooth composition
inserts $gZ/t$ as above.
\item Old canonical terms (class~\ref{tool:class:old}) use
\Rcite{eq.~(5.24)} and
$b\partial_bb^\nu=\nu b^\nu$. Old regular errors
use~\eqref{appE:eq:transfer-mark} when they are isolated, and their graph
norm otherwise.
\item Numerical kinetic tails (class~\ref{tool:class:tails}) keep their
exponentially small path envelopes.
\item In the ratio series (class~\ref{tool:class:ratios},
\Rcite{eqs.~(5.19)--(5.21)}), the quadratic ratio
exponent $Q_{\rm quad}=\frac12Z^*(C_s^{-1}-A_{\rm ex})Z$ does not depend on
$b$ at fixed $Z$, and the normalized determinant chains depend neither on
$b$ nor on $Z$. The linear ratio exponent is
$Q_{\rm lin}=-g^{-1}\mathsf w^*Z$, with a vector $\mathsf w$ that does not
depend on $b$ \Rcite{eq.~(5.19)}. The transport acts on both exponents by
\[
 b(\partial_b+W_b\cdot\nabla_Z)Q_{\rm quad}=Q_{\rm quad},\qquad
 b(\partial_b+W_b\cdot\nabla_Z)Q_{\rm lin}=Q_{\rm lin}.
\]
The second identity uses both the derivative of $g^{-1}$ and the
$Z$-derivative of the linear form. The marked ratio letters are therefore
$Qe^Q$. The endpoint envelope \Rcite{eq.~(5.25)} bounds them by the same
exponential ratio envelope times a fixed Gaussian polynomial, which the
eighth-root reserve pays. These bounds apply to $Qe^Q$ itself, so they hold
also where $e^Q-1$ vanishes.
\item For edge, observation and chart failures
(class~\ref{tool:class:failures}) the transport fixes the
physical arguments, and their simultaneous rarity is \Rcite{eq.~(5.27)}.
\item An unchanged old covering weight (class~\ref{tool:class:covering}) is
bounded and measurable, is fixed
by the same transport, and its nonempty inventory meets a compulsory core.
\end{enumerate}

\paragraph{The joint estimate with one mark.}
We check the hypotheses of Lemmas~\ref{lem:R-joint}
and~\ref{lem:R-reserve} (\Rcite{Lemma~D.1, Cor.~D.2}) for a product with one
mark.
\begin{enumerate}[label=\textup{(\alph*)}]
\item The covariance on one read union has the uniform upper bound of
\Rcite{eq.~(5.18)}.
\item The endpoint and ratio-size conditions \Rcite{eqs.~(D.1)--(D.2)} are
those of the unmarked prepared selection of \Rcite{Lemma~5.3}: the endpoint
sets $I_\alpha$ and the envelopes $e_\alpha$ are unchanged. All polynomial
load costs are placed in the score and placement factors.
\item The only new Gaussian score is~\eqref{appE:eq:transport-score}.
After multiplication by $b$, its $L^4$ norm is a polynomial in the load
times a fixed power of $M$, so the reserved support exponent pays it. Where
existing field derivatives carry an inverse power of $g$, their original
core, failure, ratio or exceptional reserve remains attached.
\item Placement polynomials are paid from a reserved support exponent by
$(1+s)^{d_{\rm prim}}\le C_{d_{\rm prim},\varepsilon}e^{\varepsilon s}$.
\item The scale conditions \Rcite{eq.~(5.43)}, strengthened by a fixed
factor, make the unused core and failure exponents at least $4p^{3/10}$
plus all fixed score logarithms.
\end{enumerate}
Hence Lemmas~\ref{lem:R-joint} and~\ref{lem:R-reserve} apply with the
marked size $\abs\lambda/H_j$. As in Lemma~\ref{lem:R-reserve}(d), this size
remains a common factor of the bound, and the reserves are paid by the other
factors.

\paragraph{Connected sums.}
The passage to connected sums keeps the mark. Under the tree
condition~\eqref{tool:eq:tree-condition} \Rcite{eq.~(5.29)}, with its small
constant $\eta_{\rm tree}$, Lemma~\ref{tool:lem:trees}(i) bounds the total
weight of the trees above a root of load $s$ by $e^s$. Telescoping a product puts its one mark at one
vertex. The number of placements is at most the total load, and a further
reserved exponent pays this factor. The same argument applies to the
output-empty Mayer background of \Rcite{eq.~(5.30)}. Opening a forbidden
background term and joining it to the seeded component that it meets keeps
the nonempty inventory of that component. Mask strengthening and off-mask
normalization have the same algebra: the selected letter meets, in its
complete support, the mandatory owner of a bad edge. These operations only
join records and spend finitely many reserved exponents. The identities hold
for finite truncations, and the tree bound gives their absolute limit.

\paragraph{The gas mark.}
With the reserve just checked, the displayed estimate of \Rcite{Lemma~5.3}
for output-seeded components gives, for two inputs with the same shape and
history,
\begin{equation}
 \norm{k'_{b_2}-k'_{b_1}}_{j-1,A}
 \le C_L\operatorname{poly}(M,p)\,e^{-p^{3/10}}\,\frac{\abs\lambda}{H_j},
 \label{appE:eq:gas-mark}
\end{equation}
where $k'_b$ is the output covering list. The reset letters of
Section~\ref{appE:sec:extraction} have at most polynomial parameter costs,
and off the mask they meet an output-seeded component;
hence~\eqref{appE:eq:gas-mark} includes them after the same payment.
Dividing by $w_{j-1}$ costs
\[
 \exp\{-p_j^{3/10}+p_{j-1}^{1/4}\}\le\exp\{-p_j^{3/10}+p_j^{1/4}\},
\]
which tends to zero and pays every fixed power of $\log H_j$. So the
relative covering discrepancy $w_{j-1}^{-1}\norm{k'_{b_2}-k'_{b_1}}_{j-1,A}$
of the outputs is at most $C_L\abs\lambda/H_j$.

\subsection{Extraction of the kinetic error and the reset}
\label{appE:sec:extraction}

We derive the difference estimates from the identities
\Rcite{eqs.~(5.40)--(5.42)}.

\paragraph{The extraction functionals.}
For a bulk raw error $f$ at an anchor $o$, remove the anchor spin and put
\[
 \mathfrak v(f)=f(\mathbf 1),\qquad
 \mathfrak h(f)=\partial_\theta^2f\bigl(e^{\theta\psi}\bigr)\big|_{\theta=0},
 \qquad \psi_z=v_0\,\hat e\cdot(z-o),
\]
where $v_0$ is a unit imaginary quaternion, $\hat e$ a coordinate unit
vector, and $e^{\theta\psi}$ the configuration $z\mapsto\exp(\theta\psi_z)$.
The functional $\mathfrak h$ is the unit-affine Hessian, normalized by
$\mathfrak h(S_o)=1$ (Lemma~\ref{appC4:lem:commutant}(ii)). Since
$\abs{\psi_z}\le\abs{z-o}\le(1+\abs{z-o})^8$, the field $t'\psi$ is an
allowed direction of the norm \Rcite{eq.~(5.7)}, and
\begin{equation}
 \abs{\mathfrak v(f)}\le[f]_{7,j-1},\qquad
 \abs{\mathfrak h(f)}\le C(t')^{-2}[f]_{7,j-1},
 \label{appE:eq:extraction}
\end{equation}
uniformly in the support size. In the quarter-turn class,
Lemma~\ref{appC4:lem:commutant}(iii) shows that this single scalar test
removes the whole affine Hessian of an invariant error orbit packet. The
kinetic error is the bulk sum $\Delta=\sum_i\mathfrak h(f_i)$ over the raw
errors at one anchor (\Rcite{\S5.7}; claim~\ref{hyp:minor}(d)).
Applying~\eqref{appE:eq:extraction} to
the differences of the two raw lists, label by label,
\begin{equation}
 \abs{\Delta_2-\Delta_1}\le C(t')^{-2}\mathcal R^\Delta_j .
 \label{appE:eq:delta-raw}
\end{equation}
Winding errors stay in the winding list; only bulk errors enter $\Delta$.

\paragraph{The regular reset.}
In \Rcite{eq.~(5.40)} the map $f\mapsto f-\mathfrak v(f)-\mathfrak h(f)S_o$
is linear. On its strengthened graph $[S_o]_{7,j-1}\le C(t')^2$, so
by~\eqref{appE:eq:extraction} this map is bounded on differences. For the
kinetic reset \Rcite{eq.~(5.41)}, group the analytic kinetic base paths into
$C_4$-orbits and allocate the compensating $S_o$ in proportion to their
affine Hessians, as in Lemma~\ref{appC4:lem:extraction}(iii). The
exponential free-row moments of \Rcite{Lemma~4.2} bound the summed
normalized norm of this allocation by $C(t')^2$: a path of length $u$
contributes at most $C(t')^2(1+u)^{d_{\rm prim}}$ times its coefficient, and the moments
sum these contributions. The difference of the two resets therefore costs
at most $C(t')^2\abs{\Delta_2-\Delta_1}\le C\mathcal R^\Delta_j$. For
different histories there is the additional term
$C_L(t')^2\abs{\Delta_1}\eps_h$, from the same free-row moments applied to
history differences.

The reset of the displayed canonical prefactors is smaller. For fixed
coefficients, the change of the prefactor of $P'_4$ has norm
$C_L(t')^4\abs{\Delta_2-\Delta_1}$. For the inverse prefactor use the
identity
\[
 \frac1{b^-}-\frac1{b^-+\Delta}=\frac{\Delta}{b^-(b^-+\Delta)} .
\]
Its difference between the two inputs is at most
$C_LH_j^{-2}\abs{\Delta_2-\Delta_1}+C_LH_j^{-3}\abs{\Delta_1}\,
\abs{b^-_2-b^-_1}$, and it is multiplied by $(t')^2$ and by the fixed cap of
$J'_2$. The corrections of degrees five and six carry further powers of
$t'$. The identity \Rcite{eq.~(5.40)} keeps the off-mask pieces; they are
included in~\eqref{appE:eq:gas-mark}. This proves the difference version of
the regular reset, including the compensation of the extracted Hessian.

\paragraph{The regular mark.}
For two inputs with the same shape and history, \eqref{appE:eq:raw}, the
reset bounds and the individual bound \Rcite{eq.~(5.42)} give
\begin{equation}
 \delta_{j-1}^{-1}\norm{f'_{b_2}-f'_{b_1}}_{7,j-1,A}
 \le C_L\operatorname{poly}(M,p)\,\frac{\abs\lambda}{H_j},
 \label{appE:eq:regular-mark}
\end{equation}
where $f'_b$ is the output regular list. Indeed $\delta_j/\delta_{j-1}\le1$
and $H_j^{-9/4}/\delta_{j-1}\le C_LH_j^{-1/5}$. The inverse-prefactor term is
also bounded by the right side, since $\abs{\Delta_1}\le C_LH_j^{-21/20}$
by~\eqref{eq:coupling-step}, and $b^-_2-b^-_1=O_L(\lambda)$ in this
comparison.

\paragraph{Proof of~\eqref{rg:eq:fine-delta}.}
For general inputs, \eqref{appE:eq:delta-raw}, \eqref{appE:eq:raw} and
$(t')^{-2}=H_{j-1}/p_{j-1}^2\le H_j$ give
\[
 \abs{\Delta_2-\Delta_1}\le C_L\Bigl[H_j^{-21/20}u_j
 +H_j^{-21/20}\operatorname{poly}(M,p)
   \Bigl(\eps_h+\frac{\abs{\lambda_j}}{H_j}\Bigr)
 +H_j^{-5/4}\Bigl(u_j+\eps_h+\frac{\abs{\lambda_j}}{H_j}\Bigr)\Bigr].
\]
Every fixed power of $\log H_j$ is at most $C_\eta H_j^{1/20-\eta}$, and
$H_j^{-5/4}\le H_j^{-1-\eta}$. This proves~\eqref{rg:eq:fine-delta},
including its history term.

\subsection{The shape estimate}\label{appE:sec:shape}

For two inputs with the same shape and history, the canonical coefficient
discrepancy of the outputs is zero (Section~\ref{appE:sec:canonical}),
and~\eqref{appE:eq:regular-mark} and~\eqref{appE:eq:gas-mark} give
\begin{equation}
 u_{j-1}\le C_L\operatorname{poly}(M,p)\,\frac{\abs{\lambda_j}}{H_j}.
 \label{appE:eq:pure-coupling}
\end{equation}
For general inputs we keep the contracting comparison weights of
\Rcite{Thm.~5.1} by means of an auxiliary input. It has the canonical
coefficients, regular errors, covering gas and free history of the second
input, and the coupling $b_{1,j}$. It is an admissible input of the step:
all caps use the reference parameters, and its coupling lies in the admitted
band. Compare the first input with the auxiliary one by \Rcite{eq.~(5.12)}
(Theorem~\ref{thm:C4-step}(v)), with coupling discrepancy zero, and the
auxiliary input with the second one by~\eqref{appE:eq:pure-coupling}. The
outputs are on common complete label lists, and each weighted norm, as well
as the maximum over the bulk and the compared periods, satisfies the
triangle inequality. Since
$\operatorname{poly}(M,p)\le C_L(\log H_j)^{D}$,
this proves~\eqref{rg:eq:fine-shape}. The output of the auxiliary input
enters only this comparison, so its coupling may lie outside the next
admitted band.

\subsection{The nearest-neighbor initialization}\label{appE:sec:initial}

This subsection proves Lemma~\ref{init:lem:cover} and the initial estimate
\eqref{rg:eq:fine-initial}. In it $j=N$, $t=t_N$, $p=p_N$ and $M=M_N$.

\begin{proof}[Proof of Lemma~\ref{init:lem:cover}]
\emph{Step 1: the energy identity.} At free history zero
$\ell_0=\sqrt{1-c_0}\,I$ \Rcite{Lemma~4.2}. Subtracting the clipped kinetic
expression~\eqref{eq:kinetic} from $\mathcal E_{\rm nn}$ gives
\begin{equation}
 \mathcal E_{\rm exc}(q):=\mathcal E_{\rm nn}(q)-\mathcal E_{0,t}(q)
 =\sum_e\Bigl(\frac{c_0}2r_e^2-S_t(r_e)\Bigr)
 +\frac{1-c_0}2\sum_e\bigl(1-m_e(q)\bigr)r_e^2 .
 \label{appE:eq:initial-action}
\end{equation}
The first summand vanishes on good bonds. On a bad bond it is at least
$(c_0/2-d_0)r_e^2\ge ct^2$. All other summands are nonnegative.

\emph{Step 2: the components.} Let $\Gamma$ be a family of labels with
disjoint supports whose inventories partition $D(q)$. Two adjacent bad
bonds lie in the same inventory, since otherwise the supports of their
labels would contain the common points of their footprints. Each
inventory is connected. Hence the inventories of $\Gamma$ are exactly the
components $\operatorname{Comp}_FD(q)$. Conversely, distinct components
have disjoint unions of footprints, and each satisfies $I_B=1$. So the
components form the unique contributing family. Summing the equal shares
of the record copies of a label recovers $k_{B,b}$.

\emph{Step 3: assignment of deleted rows.} If $m_e=0$, some witness $f$ has
$r_f>te^{\dist(e,f)/R_*}\ge t$. Then $f$ is bad, $f\in Q_e$ and
$e\in\mathcal R_f$, so the row $e$ belongs to the row set of the
component containing $f$. It belongs to no other component: if
$e\in\mathcal R_f\cap\mathcal R_g$, then $\partial e\subset F_f\cap F_g$,
so $f$ and $g$ are adjacent. Hence the exponents $\mathcal A_B$ of the
components add up to~\eqref{appE:eq:initial-action}, which
proves~\eqref{init:eq:exact-cover}. Since $q_z\cdot q_w=1-r^2_{\{z,w\}}/2$
and $\Lambda$ has $2\abs\Lambda$ bonds, \eqref{init:eq:density} follows.
The source factor is untouched, so the identity also holds coefficientwise
in the sources.

\emph{Step 4: geometry and counting.} A ball for $d_E$ is connected, and
the union of the query sets $Q_e$, $e\in\mathcal R_f$, lies in the
$d_E$-ball of radius $2r_*$ about $f$. Hence $F_f$ is connected, has
diameter at most $C(r_*+1)$ and at most $C(r_*+1)^2$ sites. If
$F_f\cap F_g\ne\varnothing$, the bonds $f,g$ are at distance at most
$C(r_*+1)$, so the adjacency graph has degree at most $C(r_*+1)^2$. Since
$r_*=O_L(\log H_N)=o(M)$, after increasing $H$ every footprint lies in the
radius-$M$ cubes about the endpoints of its bond, and adjacent bonds give
intersecting cubes. A label with $n$ bonds has at most $2n$ cubes; a
spanning traversal gives record length at most $CMn$ and support size at
most $CM^2n$. The joining paths of the encodings stay in the connected set
$P_B$ and cost at most $C(r_*+1)n\le CMn$. The encodings exist: inside a
$d_E$-ball a path of length $C(r_*+1)$ joins an anchor to any queried
site, and removing loops makes it simple without leaving the footprint.
We choose $C_0$ once for these bounds. A connected set of $n$ bonds
through a given bond is encoded by a traversal of at most $2n$ steps, so
there are at most $(C_LM^2)^{2n}$ of them. A fixed site lies in the
footprint of at most $C_LM^2$ bonds. These counts hold also on finite
quotients, including for winding components, whose records keep their
lifted paths. Splitting a weight among record copies does not increase
the norm, because the shares add up to one and have the same support and
load.

\emph{Step 5: the cap and the Lipschitz bound.} On $\{I_B=1\}$,
$\mathcal A_B\ge ct^2n$, so $b\mathcal A_B\ge cp^2n$ because $b\ge H_N/2$
and $H_Nt^2=p^2$. Therefore
\begin{equation}
 \sup_y\sum_{B:y\in P_B}e^{A_1s_B}
 \norm{I_Be^{-b\mathcal A_B/2}}_\infty
 \le C_LM^2\sum_{n\ge1}
 e^{-[cp^2-A_1C_0-2\log(C_LM^2)]n}
 \le C_Le^{-c'p^2},
 \label{init:eq:half-reserve}
\end{equation}
once $H$ is so large that the bracket exceeds $cp^2/2$. This
proves~\eqref{init:eq:cap}, since $cp^2$ dominates $p^{1/4}$. Only the
factor $e^{-b\mathcal A_B}$ depends on $b$. With $\lambda=b_2-b_1$, and
$ye^{-y}\le Ce^{-y/2}$ for $y\ge0$,
\[
 \abs{k_{B,b_2}-k_{B,b_1}}
 \le\frac{C\abs\lambda}{H_N}\,I_B
 \sup_{b\in[H_N/2,2H_N]}e^{-b\mathcal A_B/2}.
\]
The count~\eqref{init:eq:half-reserve} at $b=H_N/2$
gives~\eqref{init:eq:lipschitz}. Since both initializations have zero
slots and errors, $u_N$ is a fixed multiple of the left side
of~\eqref{init:eq:lipschitz}.

\emph{Step 6: covariance and constants.} Translations, quarter turns and
axis reflections preserve $d_E$, the mask distance, the query and row
sets, and endpoints. They map $F_f$ to $F_{Uf}$ and $P_B$ to $P_{UB}$, and
transform inventories, energies, records and the equally split encodings
by the corresponding bijections. Sources transform by their site indices;
their Cartesian components are unchanged by spatial maps. On a rectangle
this is covariance with the transformed quotient. On a sheared period the
reflection exchanges the two inclined prescriptions.

The constants are chosen in the order of Appendix~\ref{app:constants}:
$C_{\rm geom}$ and $C_0$ are fixed data, and the final threshold on $H$
makes $r_*\le M$ and~\eqref{init:eq:half-reserve} hold for all $H_N\ge H$.
The constants
depend neither on $N$, $b$ and the admitted period, nor on whether the
first observation is ordinary or inclined.
\end{proof}

\begin{proof}[Proof of~\eqref{rg:eq:fine-initial}]
By Lemma~\ref{init:lem:cover} the two initializations have the same
labels, zero slots and zero regular errors, and
\begin{equation}
 w_N^{-1}\norm{k_{b_2}-k_{b_1}}_{N,A}
 \le C_L\frac{\abs{\lambda_N}}{H_N}\,
       e^{-cp_N^2+p_N^{1/4}}
 \le C_L\frac{\abs{\lambda_N}}{H_N}.
 \label{appE:eq:initial-strong}
\end{equation}
Hence $u_N\le C_L\abs{\lambda_N}/H_N$.
\end{proof}

\subsection{Histories with an inclined first step}\label{appE:sec:inclined}

\paragraph{Ordinary steps after an inclined first step.}
At every ordinary step after an inclined observation the next cell is an
ordinary $L$-cell. Theorem~\ref{thm:C4-step} supplies \Rcite{eqs.~(5.12),
(5.39)} and the normalization identities along such a history. The free
scalar inputs are those of \Ccite{Props.~4.3--4.4}
(Theorem~\ref{thm:C3-scalar}(ii)--(iii)). After $m$ shared ordinary
observations their difference is at most $C_L(A_0/L^2)^m\le C_LL^{-m}$,
since $L\ge A_0$. All arguments of
Sections~\ref{appE:sec:marks}--\ref{appE:sec:shape} therefore apply, with
the same $\eps_h$. In particular two couplings on one history of fixed sign
have $\eps_h=0$.

\paragraph{The first-step input.}
For the first inclined step itself we use, at a single coupling, the
estimates of Proposition~\ref{prop:inclined-step}(v), applied to the
nearest-neighbor density with the initial covering gas of
Definition~\ref{init:def:cover}: the core reserve on the attached profile
supports; positive inverse windows with complete read supports; the
envelopes of the eight classes of prepared factors, the simultaneous
failure reserve and the tree condition; and the Taylor comparison through
total order four, with remainder $C_Lg^{4.6}$, and the bulk normalization
and reset. They hold in the bulk and on every compatible period, through
the eight normalized field derivatives of~\cite{OpenAI_R}, and for the
primitive prepared factors, the connected representation and the integral
Taylor remainders themselves; the marked argument below differentiates
these representations. Their scalar part is Theorem~\ref{thm:C3-scalar}.

\paragraph{The marked first step.}
The coupling calculation of
Sections~\ref{appE:sec:marks}--\ref{appE:sec:extraction} proves the marked
version of these estimates. In the inclined geometry too, the observation
map $Q$, its tag law, the clipped energy rows and the inverse windows do not
depend on $b$.
Equations~\eqref{appE:eq:observation-score}--\eqref{appE:eq:transport-score}
are identities in every dimension and use only the positive Gaussian
marginal of the step. The core mark~\eqref{appE:eq:core-mark} and the
verification of the joint estimate use the reserves of
Proposition~\ref{prop:inclined-step}(v). The initial regular list and the
initial canonical vector are zero, so the transfer term and the canonical
channel vanish. The initial covering mark is~\eqref{appE:eq:initial-strong};
its construction precedes the observation and is the same for both signs.

In the finite Taylor comparison, $b\partial_b$ preserves each explicit
fluctuation order: on a Gaussian monomial it multiplies by the degree, and
in a smooth composition it inserts $gZ/t$, which has fixed moments. The core
and failure pieces use their reserves, and residual inverse paths
use~\eqref{appE:eq:resolvent}. Explicitly, an angular Taylor remainder is a
sum of terms
\[
 \operatorname{Rem}_m(\mathbf y)=\frac1{(m-1)!}\int_0^1(1-s)^{m-1}
 D^m\phi(s\mathbf y)[\mathbf y,\dots,\mathbf y]\dd s,\qquad
 \mathbf y=(y,gZ),
\]
with a smooth function $\phi$ of the angular variables. Here
$b\partial_b\mathbf y=(0,-gZ/2)$ has size at most $\abs{\mathbf y}/2$.
Differentiation either replaces one of the $m$ arguments by this insertion,
or differentiates $D^m\phi$ and produces a term with $m+1$ angular factors.
So the mark preserves the angular order of the remainder. The energy
vertices carry prefactors at most $g^{-2}$; retaining total order four uses
vertices of degree at most six, so the marked remainders use at most eight
angular derivatives. For an output derivative of order $n<m$, apply
Taylor's formula to the $n$-th derivative through its remaining angular
order $m-n$; one mark then uses at most the $(m+1)$-st angular derivative.
For $n\ge m$, use the direct composition bound through $n+1\le8$
derivatives. Normalized directions supply $t^n\asymp g^np^n$, so both
bounds keep the required total order, with fixed polynomial costs in $p$.
The integral remainder is thus differentiated only within the available
eight orders, as in the ordinary step. The number of placements is a fixed
polynomial in the load, and $g^{4.6}\operatorname{poly}(M,p)\le C_Lg^{4.5}$
absorbs its logarithmic costs. The marked raw remainder of the first step
is therefore
\[
 \mathcal R^\Delta_N\le C_Lg_N^{4.5}\frac{\abs{\lambda_N}}{H_N}
 +C_LH_N^{d_{\rm exc}}e^{-c_Lp_N^2}\frac{\abs{\lambda_N}}{H_N},
\]
with a fixed reserve-paid power $d_{\rm exc}$ for the exceptional initial gas. Division by
$\delta_{N-1}$, the reset and the covering bound give
$u_{N-1}\le C_L(\log H_N)^{D}\abs{\lambda_N}/H_N$, and the
extraction~\eqref{appE:eq:delta-raw} gives
$\abs{\Delta_{2,N}-\Delta_{1,N}}\le C_LH_N^{-1-\eta}\abs{\lambda_N}/H_N$.
Adding the nonnegative terms $\varrho_{\rm sh}u_N$ and
$C_LH_N^{-1-\eta}u_N$ gives~\eqref{rg:eq:fine-shape}
and~\eqref{rg:eq:fine-delta} at $j=N$ with $\eps_h=0$.

The factor $l^2=25L^2$ and the finite geometric constants of the inclined
cells are included in $C_L$. These estimates hold in the bulk and on every
compatible period, as Proposition~\ref{prop:inclined-step}(v) does. A
coordinate reflection exchanges the prescriptions of the two signs
(Theorem~\ref{thm:C3-scalar}(i)); the argument treats each sign
separately. The estimate compares two couplings of the same
nearest-neighbor input.

\subsection{Order of constants}\label{appE:sec:constants}

The constants are chosen in the order of Appendix~\ref{app:constants}:
the fixed data, then $L$, then the caps and the comparison weights (the
error and gas weights of $u$ are those of \Rcite{Thm.~5.1}), then $P_0$,
and only after $P_0$ the exponent $D$ and then $\eta$. In this appendix,
$E_*$ is the reserved support exponent of \Rcite{\S5.7}, and
$D\ge2a+P_0a'$ for every forcing monomial $M^ap^{a'}$. The only local
addition is that the final threshold $H_*$ is so large that all displayed
reserve inequalities, logarithmic absorptions and delayed smallness
conditions of this appendix hold uniformly for $H_j\ge H_*$.

The constants $C_L$ depend only on these choices and on $\eta$. They do not
depend on the bare offsets, on $H\ge H_*$, on $N$ and $j$, on the admitted
period, or on the precise couplings in their bands. This completes the
proof of Lemma~\ref{lem:fine-forcing}.
\section{The source step}\label{app:sources}

This appendix states and proves the technical ingredients of the source
step, and it proves the results of Section~\ref{sec:sources}. The first
table lists the passages of R's construction extended for source-extended
densities. Lemma~\ref{appF:lem:source-free-stages} identifies the inherited
source-free stages. The second table locates each statement and its proof.

{\small
\begin{center}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.33\textwidth}>{\raggedright\arraybackslash}p{0.36\textwidth}>{\raggedright\arraybackslash}p{0.23\textwidth}@{}}
\toprule
Passage of \cite{OpenAI_R} & Replacement & Here\\
\midrule
Free and window estimates \Rcite{App.~A, \S5.2, eqs.~(5.18)--(5.22)}; read sets of \Rcite{App.~C} & estimates on the complete source read unions using the source-free maps & Lemmas~\ref{appF:lem:geometry}, \ref{appF:lem:prediction}\\
Prepared factors \Rcite{\S5.3, eqs.~(5.23)--(5.25)}; profiles and cores \Rcite{App.~C, Lemma~C.1, eq.~(C.1)} & four new prepared-factor classes, with source attachments and absolute coefficient envelopes & Section~\ref{appF:sec:classes}\\
Joint products and transport \Rcite{Lemma~5.3, eqs.~(5.26)--(5.28), App.~D} & coefficientwise joint bounds, component-local jets, scores, reserves and marked replacements & Proposition~\ref{prop:source-envelopes}\\
Integration and connected expansion \Rcite{\S5.4, eqs.~(5.29)--(5.30), Lemma~C.2} & Gaussian, Haar and tag integration of source factors; two-order trees, Mayer reassembly and complete supports & Lemmas~\ref{src:lem:trees}, \ref{src:lem:reassembly}\\
Canonical extraction \Rcite{\S5.5, App.~B} & extraction at degree zero; positive-degree coefficients retained as anchored source records & Lemmas~\ref{src:lem:reassembly}, \ref{src:lem:degree-zero}\\
Old-error transfer \Rcite{\S5.6, Lemma~5.5, eqs.~(5.34), (5.37)} & projected degree-one vector transfer, retained fluctuation, graph segment and all-load estimates & Lemma~\ref{lem:vector-transfer}; Sections~\ref{appF:sec:prediction}--\ref{appF:sec:vector}\\
Normalization and closure \Rcite{\S5.7, eqs.~(5.39)--(5.42)} & fine source forcing, bulk linear response, winding compensation, off-mask regrouping and renewed source caps & Sections~\ref{appF:sec:fine}--\ref{appF:sec:step}\\
Final averaging and constant choices \Rcite{\S5.7, eq.~(5.43)} & complete-label source action, mirror covariance and source constant choices & Sections~\ref{appF:sec:step}--\ref{appF:sec:mirror}\\
\bottomrule
\end{tabular}
\end{center}
}

\begin{lemma}[Source-free stages of the source prescription]
\label{appF:lem:source-free-stages}
For a density of Definition~\ref{def:source-class}, the stages of
\Rcite{\S\S5.2--5.7} outside the passage table above act on its source-free
part only: they use its degree-zero data, the source-independent primary
pattern and its retained status answers. Every operation that reads
positive source degree is an extension listed in the table.
\end{lemma}

\begin{proof}
Write each covering coefficient as $k_\lambda=k^0_\lambda+k^{\rm src}_\lambda$,
with the original support and compatibility data on the degree-zero copy
(Definition~\ref{def:source-class}(v)). In the exact partition into primary
patterns, fix a pattern and all its status answers before attaching the
source factors. Its seed and row-selection tests depend on the spins,
the observation data and the reference thresholds. The protector and
alignment profile formulas, energy ledger, exterior precision, numerical
mean and covariance are consequently those of the source-free
prescription. Source-bearing covering copies carry the same nonempty
inventory predicates. The choice of primary pattern is thus a
source-independent operation on the spin and status data.

The identity~\eqref{src:eq:leading} splits off the leading coarse source.
Its remaining term, the old regular source functions and the source part
of the covering list enter as exactly the four classes of
Section~\ref{appF:sec:classes}: decorated cores, remote source letters,
old regular source functions and old source covering labels.
Their added spin, window and status reads are retained as in
Lemma~\ref{appF:lem:geometry}. Proposition~\ref{prop:source-envelopes}
verifies the joint product and reserve hypotheses for these factors
together with the source-free factors, coefficient by coefficient.
Integration of the resulting products is the source extension listed in
the table; the underlying Gaussian, Haar and tag measures remain the
source-free ones.

Lemma~\ref{src:lem:reassembly} then accounts for the connected grouping,
optional output-empty Mayer series and exact covering reassembly in the
coefficient algebra. Canonical, volume-scalar and source-free error extractions use degree
zero, while positive-degree coefficients remain supported source records.
The vector transfer, source normalization, off-mask and winding
corrections, source division and closure are the listed source operations.
These are the operations enumerated in Lemma~\ref{src:lem:degree-zero};
its algebra-homomorphism proof shows that evaluation at zero preserves
every original degree-zero factor, support, status predicate and reassembly at each
stage. Thus each inherited stage acts on the source-free prescription,
and all positive-degree operations have their stated proofs in this
appendix.
\end{proof}

\begin{center}
\small
\begin{tabular}{@{}p{0.52\textwidth}p{0.19\textwidth}p{0.19\textwidth}@{}}
\toprule
Statement & Stated in & Proved in\\
\midrule
Definition~\ref{def:source-class} (the source-extended class) & \S\ref{src:subsec:class} & ---\\
Lemma~\ref{lem:coefficient-algebra} (coefficient algebra) & \S\ref{appF:sec:algebra} & \S\ref{appF:sec:algebra}\\
Definition~\ref{appF:def:roots}, Lemma~\ref{appF:lem:geometry} (roots, reads, scores) & \S\ref{appF:sec:geometry} & \S\ref{appF:sec:geometry}\\
Lemmas~\ref{appF:lem:core}--\ref{appF:lem:gas} (the four new classes) & \S\ref{appF:sec:classes} & \S\ref{appF:sec:classes}\\
Proposition~\ref{prop:source-envelopes} (prepared factors) & \S\ref{appF:sec:envelopes} & \S\ref{appF:sec:envelopes}\\
Lemma~\ref{lem:vector-transfer}, Remark~\ref{src:rem:projection} (vector transfer) & \S\ref{appF:sec:prediction} & \S\ref{appF:sec:vector}\\
Lemmas~\ref{appF:lem:anchor}--\ref{appF:lem:segment} (the prediction map) & \S\ref{appF:sec:prediction} & \S\ref{appF:sec:prediction}\\
Lemmas~\ref{appF:lem:short}--\ref{appF:lem:projection} (records of all loads) & \S\ref{appF:sec:vector} & \S\ref{appF:sec:vector}\\
Lemmas~\ref{src:lem:trees} and~\ref{src:lem:reassembly} (connected sums) & \S\ref{appF:sec:reassembly} & \S\ref{appF:sec:reassembly}\\
Lemma~\ref{src:lem:fine-source} (fine source forcing) & \S\ref{appF:sec:fine} & \S\ref{appF:sec:fine}\\
Lemma~\ref{lem:source-normalization} (source normalization) & \S\ref{src:subsec:step} & \S\ref{appF:sec:normalization}\\
Lemma~\ref{src:lem:offmask} (off-mask terms) & \S\ref{appF:sec:normalization} & \S\ref{appF:sec:normalization}\\
Theorem~\ref{thm:source-step} (the source step) & \S\ref{src:subsec:step} & \S\ref{appF:sec:step}\\
Lemma~\ref{src:lem:degree-zero} (degree zero) & \S\ref{src:subsec:step} & \S\ref{appF:sec:mirror}\\
Proposition~\ref{src:prop:mirror} (mirror covariance) & \S\ref{src:subsec:step} & \S\ref{appF:sec:mirror}\\
Lemma~\ref{lem:layer-conversion} (fixed-layer conversion) & \S\ref{src:subsec:conversion} & \S\ref{appF:sec:conversion}\\
\bottomrule
\end{tabular}
\end{center}

\paragraph{Strategy.}
The proof follows the source step of the $O(3)$ model, \Ccite{Prop.~9.1},
inside R's construction of one step \Rcite{\S\S5.2--5.7}, which is used
through claims~\ref{hyp:construction}, \ref{hyp:conventions},
\ref{hyp:history}, \ref{hyp:axis-block}, \ref{hyp:coupling}
and~\ref{hyp:fluctuation} of hypothesis~\ref{hyp:Rprime}. The inherited stages act on the source-free
part as in Lemma~\ref{appF:lem:source-free-stages}; the passage table
specifies the source extensions proved below.
Sections~\ref{appF:sec:algebra}--\ref{appF:sec:envelopes} prepare the new
factors created by the sources and verify for them the hypotheses of R's
joint Gaussian product estimate; all source degrees are summed in absolute
coefficient norms. Sections~\ref{appF:sec:prediction}
and~\ref{appF:sec:vector} prove the transfer of degree-one records from R's
empty-pattern prediction map. Section~\ref{appF:sec:reassembly} reassembles
the step exactly and bounds the connected source sums by trees with two
retained orders, and Section~\ref{appF:sec:fine} follows the precise
coupling through every source channel.
Sections~\ref{appF:sec:normalization} and~\ref{appF:sec:step} extract the
normalization scalar, compensate the missing bulk records, divide by $c_j$
and close the caps and the comparison. Section~\ref{appF:sec:mirror} proves
degree-zero commutation and mirror covariance, and
Section~\ref{appF:sec:conversion} converts the per-anchor norms at a fixed
layer into bounds on a torus.

\paragraph{Scales.}
We fix one step from layer $j$ to layer $j-1$, with block side $l=L$ for an
ordinary step and $l=5L$ for the inclined first step, and use the reference
scales~\eqref{eq:layer-scales}:
\begin{equation}
\begin{gathered}
 H_j=H+\gamma j,\qquad M=M_j=\lceil(\log H_j)^2\rceil,\qquad
 p=p_j=(\log H_j)^{P_0},\\
 t=t_j=H_j^{-1/2}p_j,\qquad g=b^{-1/2},\qquad \tfrac12H_j\le b\le2H_j .
\end{gathered}
 \label{appF:eq:scales}
\end{equation}
All geometric tests use these reference scales, never the precise coupling
$b$. A prime on a layer scale denotes the corresponding quantity at layer $j-1$, for instance
$M'=M_{j-1}$, $t'=t_{j-1}$, $p'=p_{j-1}$, $R'=R_{j-1}$ and $w'=w_{j-1}$; it
never denotes a derivative. After $H$ is increased for the fixed $L$ and
$P_0$, uniformly in $j$,
\begin{equation}
 g/t\le\sqrt2/p,\qquad t'/t\le2,\qquad M/M'\le2 .
 \label{appF:eq:scale-ratios}
\end{equation}
Individual regular functions are estimated with $k=8$ normalized field
jets, and one discrepancy with seven. The support exponent is $A=64$.

\paragraph{Constants and degrees.}
Constants $C,c$ are fixed before $L$ and do not depend on $L$. Constants
$C_L,c_L$ may depend on $L$, hence on $l$, and on the fixed data; subscripts
$k$ or $B$ record a dependence on a field order or a support exponent. We
write $o_H(1)$ for a nonnegative quantity bounded, uniformly in the layers
with $H_j\ge H$, by a function of $H$ that tends to zero as $H\to\infty$ at
fixed $L$ and $P_0$; different occurrences may differ. Further,
$\operatorname{poly}(\cdot)$ denotes a fixed polynomial with nonnegative
coefficients. The degree $d_k$ is fixed by the order-$k$ product and chain
rules before $L$ is chosen, including the final load polynomial after
placement counts and score products are combined.
The \emph{primitive degree} $d_{\rm prim}$
bounds the finitely many polynomial degrees in $M$, $p$ and $1+s$ that occur
below, including every $d_k$; it is fixed before $P_0$, and
$P_0\ge2d_{\rm prim}+2$. The adjusted inverse-$g$ loss has its own exponent
$d'_k:=d_{\rm prim}+1$, fixed from $d_{\rm prim}$ before $P_0$; the
primitive placement and load degrees retain the name $d_k$.
The logarithmic exponent $D$ of
Appendix~\ref{app:constants} is chosen after $P_0$: a monomial $M^ap^{a'}$
costs $(\log H_j)^{2a+P_0a'}$, and $D\ge2a+P_0a'$ for every forcing
monomial. No lower bound on $P_0$ depends on $D$. The allowance
$\Upsilon_j=C_L(1+M+p)^{d_{\rm prim}}$ of~\eqref{src:eq:upsilon} may be
enlarged by a fixed power a fixed number of times; in every case
$\Upsilon_j\le C_L(\log H_j)^D$. All constants are chosen in the order of
Appendix~\ref{app:constants}; this appendix adds only the local conditions
stated where they are used.

\paragraph{Discrepancies and histories.}
We write $\mathfrak d_j=u_j+\eps_h+|\lambda_j|/H_j$ as
in~\eqref{src:eq:eta}, with $\eps_h=0$ for identical full histories and
$\eps_h=L^{-m}$ otherwise, where $m$ is the number of common recent ordinary
steps.
The scalar input of the step depends on the history, not only on $l$:
\begin{itemize}
\item for $l=L$ and a purely ordinary history it is \Rcite{Lemmas~4.1--4.2};
\item for $l=L$ after an inclined first observation it is
Theorem~\ref{thm:C4-step}, with the enlarged scalar family of
\Ccite{Props.~4.3--4.4};
\item for $l=5L$ the scalar history is empty and the nearest-neighbor
background is that of Proposition~\ref{prop:inclined-step}, with the
estimates of its part~(v).
\end{itemize}
These results supply the core, prediction, window and complete-support
inputs used below, with uniform row constants.

\paragraph{Periods.}
The step is considered on the periods of the scope of
Section~\ref{sec:sources}: in the bulk, on R's admitted squares, and on the
axis members $\mathfrak P^{\rm ax}_j$, which carry ordinary observations,
and the sheared members $\mathfrak P^{\rm sh}_N$, which carry one inclined
first observation of matching sign, of the lists~\eqref{eq:aspect-list} of
Proposition~\ref{prop:rectangles}. For a sheared member of period
$\Gamma_{\pm,N}(W)$ one has $(lO_\pm)^{-1}\Gamma_{\pm,N}(W)=WL^{N-1}\Z^2$,
and the period at layer $j<N$ is $WL^j\Z^2$. All minimum-side and
divisibility conditions of~\eqref{eq:aspect-list} remain in force. The admission constant
$C_{\rm adm}$ of Section~\ref{subsec:R-framework} is chosen after $L$ in
Appendix~\ref{app:periods} (Section~\ref{appC:sec:admission}), large enough
that the bounded read neighborhood of every single source letter embeds
injectively and every record of load at most $l^{1/4}$, together with the
output good-field ball of Section~\ref{appF:sec:prediction}, is short.
Unions of these neighborhoods, such as a decorated core, may wind around
the quotient; they are treated as winding records. Since
$W_*\ge25C_{\rm adm}M_0$ by~\eqref{appC:eq:minimum-period}, the listed
periods are admitted at every layer. Constants do not depend on the period.
For the objects of one step we use the terms of \Rcite{\S\S5.2--5.6}
defined in Section~\ref{subsec:glossary}, and the eight classes of prepared
factors of Section~\ref{tool:sec:classes}.

\subsection{Coefficient algebra}\label{appF:sec:algebra}

All estimates are made in absolute coefficient norms: for a power series
$F(z)=\sum_\alpha F_\alpha z^\alpha$ with coefficients in a normed space of
functions (supremum norms, or the jet norms of
Definition~\ref{def:source-class}) we put
$\|F\|_r=\sum_\alpha r^{|\alpha|}\|F_\alpha\|$.

\begin{lemma}[Coefficient algebra]\label{lem:coefficient-algebra}
All constants below depend only on $k$ and are independent of the total
source degree.
\begin{enumerate}[label=\textup{(\roman*)}]
\item \emph{Algebra.} If the coefficients carry supremum norms or the
factorial jet norm $\sum_{h\le k}\|D^hF\|/h!$ of mixed field jets on a
fixed graph domain, then $\|FG\|_r\le\|F\|_r\|G\|_r$. If they carry the jet
norm $[F]_{k,j}$, then $\|FG\|_r\le k!\,\|F\|_r\|G\|_r$; the factorial jet
norm lies between $[F]_{k,j}/k!$ and $[F]_{k,j}$. Identifying variables,
setting variables to zero, and substitutions $z_i=d_iw_{\pi(i)}$ with
$|d_i|\le1$ do not increase $\|\cdot\|_r$.
\item \emph{Exponential envelopes.} Let $u_1,\dots,u_N$ satisfy
$|u_\nu|\le a$, and let every required field jet of every $u_\nu$ be at most
$aP$, with $P\ge1$. Then
$E(\zeta)=\exp(\sum_\nu\zeta_\nu u_\nu)=\sum_\alpha E_\alpha\zeta^\alpha$
has deterministic coefficient envelopes, simultaneously for all jets of
order $h\le k$:
\begin{equation}
 |D^hE_\alpha|\le C_kP^k\frac{(1+|\alpha|)^ka^{|\alpha|}}{\alpha!},\qquad
 \sum_\alpha r^{|\alpha|}\frac{(1+|\alpha|)^ka^{|\alpha|}}{\alpha!}
 \le C_k(1+Nra)^ke^{Nra}.
 \label{src:eq:exp-envelope}
\end{equation}
For $E-1$ the sum runs over $|\alpha|\ge1$ and is at most
$C_kNra(1+Nra)^ke^{Nra}$. If a marked jet of one $u_\nu$ is replaced by a
difference of size $aP\mathfrak d$, the difference of the two exponentials
has the envelope $C_k\mathfrak dP^{k+1}(1+|\alpha|)^{k+1}a^{|\alpha|}/\alpha!$,
whose positive-degree sum is at most
$C_k\mathfrak dP^{k+1}Nra(1+Nra)^{k+1}e^{Nra}$.
These envelopes hold also where a coefficient vanishes.
\item \emph{Exponentials of regular series.} Let
$f(z)=\sum_{\alpha\ne0}a_\alpha z^\alpha$ with $a_\alpha\ge0$, and let
$G=\sum_{\alpha\ne0}G_\alpha z^\alpha$ with $|G_\alpha|\le a_\alpha$ and
every field jet of order at most $k$ of $G_\alpha$ at most $a_\alpha P$. If
$f(r)\le1$, then the coefficient jet envelopes of $e^G-1$ have sum at most
$C_kP^kf(r)$, and those of $e^G-1-G$ have sum at most $C_kP^kf(r)^2$. For
a difference the same bounds hold with one factor $f$ replaced by an
absolute coefficient difference, also where the original series vanishes.
\item \emph{Spare-radius division.} If $c_1,c_2\in[\frac34,\frac54]$, then
for every series of positive source degree, in any of the regular or
covering norms,
\begin{equation}
 \|F(z/c_1)\|_1\le\|F\|_2,\qquad
 \|F_2(z/c_2)-F_1(z/c_1)\|_1\le\|F_2-F_1\|_2+C|c_2-c_1|\,\|F_1\|_2,
 \label{src:eq:dilation}
\end{equation}
with a universal constant $C$.
\end{enumerate}
\end{lemma}

\begin{proof}[Proof of Lemma~\ref{lem:coefficient-algebra}]
\emph{(i)} The coefficients of a product are convolutions of the
coefficients of the factors. If the coefficient norm is submultiplicative,
taking absolute values and summing nonnegative terms gives
$\|FG\|_r\le\|F\|_r\|G\|_r$. Identifying variables groups
coefficients, and the triangle inequality shows that the norm does not
increase; setting variables to zero deletes coefficients. A substitution
$z_i=d_iw_{\pi(i)}$ multiplies a coefficient by $\prod_id_i^{\alpha_i}$, of
modulus at most one, and then identifies variables. The product rule for
mixed derivatives, divided by $h!$, shows that
$\sum_{h\le k}\|D^hF\|/h!$ is submultiplicative, and this norm lies between
$[F]_{k,j}/k!$ and $[F]_{k,j}$. For $[\cdot]_{k,j}$ the product bound
therefore holds with the factor $k!$, which depends only on $k=8$.

\emph{(ii)} Write $E_\alpha=\prod_\nu u_\nu^{\alpha_\nu}/\alpha!$ as a product
of $|\alpha|$ labeled scalar slots. A field derivative of order $h\le k$
distributes its $h$ directions among these slots, in at most
$C_k(1+|\alpha|)^k$ ways, and at most $k$ slots are differentiated. Each
differentiated slot costs at most an extra factor $P$, so every placement is
bounded by $P^ka^{|\alpha|}/\alpha!$. This proves the first inequality
of~\eqref{src:eq:exp-envelope}; the argument divides by no $u_\nu$, so it
holds at zeros of $E_\alpha$. Next,
$\sum_{|\alpha|=n}(ra)^n/\alpha!=(Nra)^n/n!$ by the multinomial theorem. Put
$x=Nra$, and expand $(1+n)^k=\sum_{b\le k}s_{k,b}(n)_b$ in the falling
factorials $(n)_b=n(n-1)\cdots(n-b+1)$, with coefficients $s_{k,b}\ge0$
depending only on $k$. Since $\sum_n(n)_bx^n/n!=x^be^x$,
\[
 \sum_n(1+n)^k\frac{x^n}{n!}=e^x\sum_{b\le k}s_{k,b}x^b\le C_k(1+x)^ke^x,
\]
which is the second inequality. The terms with $n\ge1$ give
$\sum_{n\ge1}(1+n)^kx^n/n!=x\sum_{m\ge0}(2+m)^kx^m/(m+1)!\le
2^kx\sum_m(1+m)^kx^m/m!$, which is the bound for $E-1$. For a difference,
telescope the labeled products, or integrate the derivative along the
straight interpolation of the $u_\nu$. One slot then carries the absolute
difference bound $aP\mathfrak d$. The choice of that slot gives an additional
factor $n$, which raises the degree of the polynomial in $n$ to $k+1$, and
the sum is controlled by the same falling-factorial identity.

\emph{(iii)} For $h>0$ the partition form of the chain rule gives
\[
 D^he^G=e^G\sum_\pi\prod_{B\in\pi}D^{|B|}G,
\]
the sum running over the partitions $\pi$ of $\{1,\dots,h\}$, whose number
is a Bell number. Coefficientwise this is bounded by
$C_ke^f\sum_{b=1}^k(Pf)^b$, and at order zero $e^G-1$ is bounded by
$e^f-1$. In $e^G-1-G$, the partition with one block contributes
$(e^G-1)D^hG$, and every other partition contains at least two factors of
$G$; at order zero $e^f-1-f\le f^2e^f$. Thus the coefficient bound
of $e^G-1-G$ contains $f^2$ at every order. Evaluating these nonnegative
series at $r$, and using $f(r)\le1$ and $P\ge1$, proves both bounds. For a
difference,
\[
 e^{G_2}-e^{G_1}=\int_0^1e^{(1-v)G_1+vG_2}(G_2-G_1)\dd v,
\]
and the product rule gives a majorant containing exactly one absolute
difference series. A map difference through order seven uses the eighth
input jet through the same integral chain rule.

\emph{(iv)} A coefficient of degree $n$ is multiplied by $c^{-n}$, and
$c^{-n}\le(4/3)^n\le2^n$; this gives the first assertion. For the second,
$F_2(z/c_2)-F_1(z/c_1)=(F_2-F_1)(z/c_2)+F_1(z/c_2)-F_1(z/c_1)$. The first
term is bounded as before. By the mean value theorem,
$|c_2^{-n}-c_1^{-n}|\le n(4/3)^{n+1}|c_2-c_1|$, and
$\sup_nn(4/3)^{n+1}2^{-n}<\infty$. Summing the absolute coefficients, and
then the anchored or support-hit sums, proves~\eqref{src:eq:dilation}. A
constant coefficient of a covering copy has zero dilation difference. No
constant depends on the source degree.
\end{proof}

\subsection{Geometry, reads and scores}\label{appF:sec:geometry}

We keep R's fixed primary pattern, its protectors and its attached alignment
profiles (claim~\ref{hyp:conventions}). A protector is supported in $|\xi|<3\pi/4$ and equals one through
$\pi/2$. Alignment profiles are functions of $|\xi|^2$; they equal one
through $a_t=2K_Lt$ and vanish from $2a_t$, with $K_L$ as in
\Rcite{Lemma~C.1}. For optional hard letters the preparation is
$1+\chi_{\rm att}(e^V-1)$, so the attachment multiplies only the
positive-degree part. At fixed statuses, output-empty calls use R's smooth
no-output-flag extension on their outgoing graph through $4t'$, and calls
with an output inventory keep their statuses and use supremum and parameter
bounds only. These choices define the domains on which field jets are
asserted below.

\begin{definition}[Local roots]\label{appF:def:roots}
For a finite prepared selection, form the intersection graph of the complete
projected read supports of its factors, including all retained output
references, source reads, covariance-range collars, frozen and tag reads,
windows, status answers and connecting paths. For each connected component
$\mathcal C$ choose one root $O_{\mathcal C}$ in its projected complete
record, and put $s_{\mathcal C}=\sum_{i\in\mathcal C}s_i$ and
$s_{\rm tot}=\sum_{\mathcal C}s_{\mathcal C}$. An \emph{allowed joint field
direction} satisfies, in each derivative slot and separately on the output
reads of each component,
\[
 |v_{h,Y}|\le t'\bigl(1+\dist(Y,O_{\mathcal C})\bigr)^8 .
\]
Different components use their own roots and normalized directions. For a
comparison, the components are formed from the common padded complete
supports, including every endpoint and every interpolating window or status
read.
\end{definition}

All joins through intersecting footprints are retained. Traversing a
spanning tree of the intersections has length $C_LMs_{\mathcal C}$, so each
component has diameter at most $C_LMs_{\mathcal C}$. Disjoint complete
supports factor by \Rcite{Lemma~C.2}. A common-root estimate is used only for
a connected union whose joining paths are included in its load; joining
disconnected components to one root would require adding those paths to the
record and their load to $s_{\rm tot}$.

\begin{lemma}[Source reads, map jets and scores]\label{appF:lem:geometry}
Add to the complete union of a selection all new physical-spin reads, with
their reference, profile, mean-window, inverse-window and seed-status reads.
\begin{enumerate}[label=\textup{(\roman*)}]
\item For a selection of total load $s_{\rm tot}$ the union has at most
$C_LM^2s_{\rm tot}$ positions, after fixed local enlargements, and every
read has a unique owning component.
\item Every required local smooth map jet is bounded by a fixed polynomial
in $g^{-1},M,p,1+s_{\rm tot}$, and remote normalized spin-map jets obey the
sharper bound $t\operatorname{poly}(M,p,1+s_{\rm tot})$. Parameter and
history differences keep their absolute discrepancy factor; in particular
$|g_2-g_1|\le Cg|\lambda_j|/H_j$ in the admitted band.
\item On each component, one simultaneous transport that fixes all hard
physical spins gives, through order $k$, a polynomially dominated score
with
\begin{equation}
 \|S\|_{L^4}\le C_{L,k}\,g^{-d'_k}(1+s_{\rm tot})^{d_k}.
 \label{appF:eq:score}
\end{equation}
After a parameter discrepancy is factored out, the same holds for its score.
\item Purely smooth products need no negative power of $g$: their score
losses can be included in deterministic ordinary coefficient envelopes.
\end{enumerate}
\end{lemma}

\begin{proof}
The proof has five steps.

\emph{Step 1: reads.} The complete reads of the old factors are those of
\Rcite{Lemma~C.2}. For a new read within $12M$ of a seed, the block diameter
and the sum of the finite primitive radii are less than $M/100$ once $L$ is
fixed and $H$ is large. Its two centered windows and membership queries add
less than $3M+2M/100$, so all added reads lie within $18M$ of the seed set.
Distinct $50M$ component footprints have disjoint $12M$ neighborhoods. Covering
by one ball per seed shows that a component of $m_c$ seeds is assigned at
most $C_LM^2m_c$ sites. Remote reads and old distant reads keep their own
$20M$ halos and connecting records, so distant graphs stay in their own
records. This proves~(i).

\emph{Step 2: windows and marginals.} The exterior precision is the principal
restriction of the finite-row matrix $A_0=d^*\mathsf A_s^*\mathsf A_sd+Q^*Q$:
by the selection rule, every row incident on an exterior column lies more
than $3M-M/100>2.5M$ from the seeds and is selected. The scalar input of the
history (\Rcite{Lemmas~4.1--4.2} for a purely ordinary history,
\Ccite{Props.~4.3--4.4} for the enlarged family) gives rows and columns
with exponential moments and a positive direct term $c_0d^*d$.
Lemma~\ref{tool:lem:exterior}, which rests on
Lemma~\ref{lem:cell-coercivity}, with $n_l=L^2$ and $d_l=2L$ for ordinary
blocks and $n_l=l^2$, $d_l\le Cl$ for the inclined cells (\Ccite{Lemma~4.1}
and Proposition~\ref{prop:inclined-step}), gives $c_LI\le A\le C_LI$ and
exponential row and column bounds, uniformly in the frozen geometry and the
period; the lower bound survives the exponentially small primitive
truncation once $H$ is large. Lemma~\ref{thm:window}, the window estimate
\Rcite{eq.~(5.18)} in this generality, therefore applies with windows of
radius a small fixed multiple of $M$. With $\Pi=\Pi_0$ it gives
$A\Pi=I+E_0$ with $\|E_0\|=O_L(e^{-c_LM})$, so that
\[
 C_s=\tfrac12(\Pi+\Pi^*)=A^{-1}+O_L(e^{-c_LM}).
\]
Hence $c_LI\le C_s\le C_LI$ for large $H$, and every principal marginal
inherits these bounds (Lemma~\ref{thm:window}). Its finite range and its
dependence on the complete status union are the locality statement of
Lemma~\ref{thm:window} and \Rcite{Lemma~C.2}.

\emph{Step 3: means and map jets.} The finite-window mean is
\[
 \mu_x=-\sum_{y\in\Omega_x}\bigl(A_0[\Omega_x,\Omega_x]^{-1}\bigr)_{yx}(D_{\rm ex}^*F)_y .
\]
At fixed statuses the matrix does not depend on the output field. The affine
arguments $F$ are finite compositions of bounded numerical rows,
exponentials and the smooth frozen-angle extensions on the chart of radius
$C_Lt$. Derivatives of these extensions cost fixed powers of $t^{-1}$, paired
with directions of size $t'$ times polynomial distance weights. Since $t'/t$
is bounded and the record of a connected component has diameter at most
$C_LM(1+s_{\mathcal C})$, each composition is bounded by a polynomial in
$M,p,1+s_{\rm tot}$ and a fixed power of $g^{-1}$; the window estimates
control the inverse. On remote stencils, \Rcite{eq.~(5.22)} with its
normalized derivatives (Lemma~\ref{appD:lem:prediction} for $l=5L$) gives $D^h\mu=O(t\operatorname{poly}(M,p,1+s))$, and
hence $D^hq_x=O(t\operatorname{poly}(M,p,1+s))$ for $h\ge1$. Parameter and
history differences use the resolvent identity
$A_2^{-1}-A_1^{-1}=A_2^{-1}(A_1-A_2)A_1^{-1}$ and the free-history bounds of
\Rcite{Lemma~4.1} for purely ordinary histories, or of \Ccite{Prop.~4.3} on
the enlarged family of Theorem~\ref{thm:C4-step}; the inclined first
histories are empty. Since $g=b^{-1/2}$ and $b\asymp H_j$ in the admitted
band, $|g_2-g_1|\le Cg|\lambda_j|/H_j$. All these estimates keep their
absolute discrepancy factor. This proves~(ii).

\emph{Step 4: transport and scores.} Write $q_x=\exp(\xi_x)T_x$ with
$\xi_x=\mu_x+gZ_x$. On the protected coordinates the transport field of
Lemma~\ref{tool:lem:transport}(i) is
\begin{equation}
 W_x=-g^{-1}\bigl(d\exp_{\xi_x}\bigr)^{-1}\bigl((\partial_vq_x)T_x^{-1}\bigr),
 \label{appF:eq:W}
\end{equation}
cut off smoothly inside a slightly larger compact injectivity chart, and
zero on the other coordinates. The inverse exponential differential and all
its fixed derivatives are bounded there. By Step~3, $W$, its divergence and
their iterated derivatives have fixed polynomial bounds in
$g^{-1},M,p,1+s_{\rm tot}$, uniformly in the values and the source degrees
of the hard functions. This single field fixes every protected
physical-spin argument simultaneously. Let $C=C_s[I,I]$ be the spatial
marginal and $\Sigma=C\otimes I_3$ the full covariance of the three tangent
colors. The transport identity~\eqref{tool:eq:transport}, which is
\Rcite{eq.~(5.28)}, gives the score $\operatorname{div}W-Z^*\Sigma^{-1}W$;
by Lemma~\ref{tool:lem:transport}(ii) it holds for hard coefficients that
are only bounded and measurable in the hard spins, which are never
differentiated. For an interpolation of covariances the additional score
is, by~\eqref{tool:eq:cov-score},
\begin{equation}
 \tfrac12\Bigl\{Z^*\bigl[(C^{-1}\dot CC^{-1})\otimes I_3\bigr]Z
 -3\Tr\bigl(C^{-1}\dot C\bigr)\Bigr\}.
 \label{appF:eq:cov-score}
\end{equation}
Linear interpolation of positive marginal matrices preserves their
ellipticity, and the resolvent identity bounds $\dot C$ with its history or
parameter factor.

After at most $k$ iterations the scores are polynomials of fixed degree in
the Gaussian coordinates, with the coefficient bounds just proved. For
$0\le C\le C_LI$, Minkowski's inequality and one-coordinate Gaussian moments
give $\|1+\sum_{x\in I}|Z_x|^2\|_{L^q}\le1+C_{L,q}|I|$, and products of at
most $k$ such factors are estimated by H\"older's inequality with exponent
$4k$. With $|I|\le C_LM^2s_{\rm tot}$ we obtain the bound
$C_{L,k}g^{-d_{\rm prim}}(1+M+p)^{d_{\rm prim}}(1+s_{\rm tot})^{d_k}$,
using the primitive load degree fixed by the order-$k$ formulas.
For large $H$, $(1+M+p)^{d_{\rm prim}}\le g^{-1}$.
With $d'_k:=d_{\rm prim}+1$, this proves~\eqref{appF:eq:score} for hard
products. The applicable reserve of Lemma~\ref{lem:R-reserve}(c) pays
$g^{-d'_k}$, as verified in Proposition~\ref{prop:source-envelopes}(i).

\emph{Step 5: smooth products.} A smooth product is differentiated directly,
so its only global score is~\eqref{appF:eq:cov-score}, in a parameter
comparison. This score and its fixed iterations are bounded by
$\Upsilon_j(1+s_{\rm tot})^{d_k}$, using its primitive load degree.
Every ordinary coefficient envelope used below is defined with a
further allowance $\Upsilon_j$. In each nonzero expression we choose the
ordinary factor with the least index, multiply it by $\Upsilon_j$ and divide
the score by $\Upsilon_j$. The product is unchanged, and its score now obeys
$B\le C_{L,k}(1+s_{\rm tot})^{d_k}$. This is a deterministic
rescaling, not a division by the value of a factor, so it is valid at zeros
of the chosen factor. A selection without an ordinary factor contains a
ratio, failure or deterministic exceptional factor, whose reserve is used
in Section~\ref{appF:sec:envelopes}, or it is empty; the empty product has
expectation one and zero derivative. The allowance changes hit bounds only
by a fixed polynomial in $M,p$. This proves~(iv).
\end{proof}

\subsection{The four new classes of prepared factors}\label{appF:sec:classes}\label{src:subsec:prepared}

All one-step bounds below are made before the scalar source normalization,
after the substitution~\eqref{src:eq:substitution}. The raw sources
$\widetilde\zeta$ are measured at radius $r\le2$, and $\rho=r/l^2\le1$ is the
fine radius; each block has $l^2$ sites, and the new exponent comes from the
exact identity~\eqref{src:eq:leading}. Independent auxiliary variables used
in intermediate majorants are identified only after the absolute coefficient
sums are taken. The second term of~\eqref{src:eq:leading} and the old source
data give four new classes of prepared factors: the decorated cores
(Lemma~\ref{appF:lem:core}), the remote source letters
(Lemma~\ref{appF:lem:remote}), the old regular source functions in their
linear, exponential and nonlinear uses (Lemma~\ref{appF:lem:regular}), and
the old source covering labels, whose original nonempty inventory forces a
compulsory core (Lemma~\ref{appF:lem:gas}). Field derivatives of a product
are taken with one locally normalized root in each connected component of
the complete read union of its factors (Definition~\ref{appF:def:roots}).

\begin{lemma}[Decorated cores]\label{appF:lem:core}
Let $B_c$ be a compulsory core with $m_c\ge1$ seeds and geometric load
comparable with $m_c$. Assign once the source sites in $N_{12M}(P_c)$,
forming the set $A_c$, and put
\[
 E_c(\widetilde\zeta)=\exp\Bigl\{l^{-2}\sum_{x\in A_c}
 \widetilde\zeta_{[x]}\cdot(q_x-T_x)\Bigr\}.
\]
On the full sector the decorated core is $B_cE_c$. Globally it is prepared
as
\begin{equation}
 B_c\bigl\{1+\chi_{\rm new}(E_c-1)\bigr\},
 \label{appF:eq:core-prep}
\end{equation}
with new exterior protectors and alignment profiles attached to the
positive-degree part; $B_c$ is used once. At radius two
\begin{equation}
 \|E_c\|_{\infty;2}\le e^{16|A_c|/l^2},\qquad |A_c|\le C_LM^2m_c .
 \label{appF:eq:core-value}
\end{equation}
Its fixed-order coefficient jets, including transported derivatives and one
marked replacement, have polynomial prefactors and keep a deterministic
bound $e^{-\kappa p^2m_c}$, for a fixed $\kappa>0$, before the reserve is
spent as in Lemma~\ref{lem:R-reserve} (\Rcite{Cor.~D.2}).
\end{lemma}

\begin{proof}
For each component $|q^a_x-T^a_x|\le2$. Introduce four auxiliary variables
for each $x$, identified within a block only at the end, and apply
Lemma~\ref{lem:coefficient-algebra}(ii) with $N=4|A_c|$ and $a=2/l^2$. Then
$Nra=16|A_c|/l^2$ at $r=2$, which proves~\eqref{appF:eq:core-value}; the
bound on $|A_c|$ is Lemma~\ref{appF:lem:geometry}(i). Under the transport
every physical $q_x$ is fixed. Derivatives of the references and of the new
attached profiles have only the polynomial bounds of
Lemma~\ref{appF:lem:geometry}. Thus~\eqref{src:eq:exp-envelope} supplies
absolute coefficient jet envelopes whose sum is a fixed polynomial in
$M,p,1+s_c$ times $e^{16|A_c|/l^2}$, with at most one fixed global loss
$g^{-d'_k}$. The power of $|\alpha|$ lies inside the coefficient envelope, not
in the geometric placement count. Explicitly, put
\[
 b_{c,\alpha}=C_k(1+|\alpha|)^k(2/l^2)^{|\alpha|}/\alpha!
\]
before the sources are identified, keeping the mesoscopic and load costs of
the finitely many attachment jets in the score, and put
$Q_c=\sum_\alpha2^{|\alpha|}b_{c,\alpha}$ and
$\widehat b_{c,\alpha}=b_{c,\alpha}/Q_c$. Then
$\sum_\alpha r^{|\alpha|}\widehat b_{c,\alpha}\le1$ for $r\le2$. The factor
$Q_c$ costs only $e^{16|A_c|/l^2}$ times a fixed load and mesoscopic
polynomial, and it is incorporated in the deterministic core envelope; the
normalized $\widehat b_{c,\alpha}$ are the ordinary coefficient weights in
Lemma~\ref{lem:R-joint}. A marked replacement uses the envelope of degree
$k+1$ and its own $Q_c$.

The same argument applies to $B_c$ itself on derivative supports. In its
explicit formula \Rcite{eq.~(C.1)} the factors are primary and default
profiles, fixed physical inventories, the local normalizer, and the
exponential of finitely many assigned energy and stationary rows. A
derivative differentiates at most $k$ rows or profiles. Each differentiated
row has a fixed polynomial bound ($b=g^{-2}$), and derivatives of the
exponential are its value times products of at most $k$ such rows.
Inventory predicates are held fixed. The core energy bound holds on every
resulting closed profile support by \Rcite{Lemma~5.2}, and the normalizer is
included in \Rcite{eq.~(5.23)}. The bound therefore applies to a replaced
profile also where the original profile vanishes.

Let $\kappa_0$ be the exponent of \Rcite{eq.~(5.23)}. The source value costs
$C_LM^2m_c$ in the exponent, fixed mesoscopic prefactors have logarithm
$O_{L,k}(\log(M+p))$, and the negative powers of $g$ cost
$d'_k\log(g^{-1})$. Choose $H$, for the fixed $P_0$, so that uniformly in $j$
\begin{equation}
 C_LM^2+C_{L,k}\log(M+p)+d'_k\log(g^{-1})\le\kappa_0p^2/4 .
 \label{appF:eq:core-budget}
\end{equation}
This is possible because $p^2=(\log H_j)^{2P_0}$ and $P_0>2$. Since $m_c\ge1$,
these costs consume at most a quarter of the core exponent. Load
polynomials remain explicit, or use a separately reserved exponent
$\varepsilon s_c$. We may therefore keep $\kappa=\kappa_0/2$ in the
coefficient-summed core envelope and still apply the half-reserve rule
below.

For a marked input, telescope the absolute coefficient envelopes. For a
changed core action, interpolate its two exponents at fixed physical spins.
Both endpoints have the support reserve of \Rcite{Lemma~5.2}, and their
linear interpolation has the same lower bound. The differentiated action is
polynomial, with its discrepancy factored out. The exponential difference
and Lemma~\ref{lem:coefficient-algebra} give the replacement bound, without
division by $B_c$ or by a source coefficient. Finally, the new profiles equal
one on full-sector spins by \Rcite{Lemma~C.1}, so~\eqref{appF:eq:core-prep}
equals $B_cE_c$ there.
\end{proof}

\begin{lemma}[Remote source letters]\label{appF:lem:remote}
For $x$ outside the $12M$ neighborhoods of the cores, choose a smooth radial
angular cutoff $\chi_x$, equal to one on the full-sector small chart and
supported in $|\xi_x|\le C_Lt$, and put
\[
 u_x=l^{-2}\chi_x(q_x-T_x),\qquad L_x(\widetilde\zeta)=e^{\widetilde\zeta_{[x]}\cdot u_x}-1 .
\]
The value and the fixed-order smooth coefficient jets of $L_x$ at radius two
have sum at most $C_{L,k}\,g\operatorname{poly}(M,p,1+s_x)$. A parameter or
history replacement of the map keeps $\mathfrak d_j$ times this order. If the same
product contains hard factors, the transported jets satisfy this envelope
with one additional fixed polynomial score loss, paid by the reserve of a
hard factor of the product.
\end{lemma}

\begin{proof}
For the individual envelopes take directions anchored at the local source
record $[x]$. The total displacement of the reference and of the kernels is
below $M/100$, so every prediction stencil lies farther than
$12M-M/100>6M$ from the seeds; this is the remote hypothesis of
\Rcite{eq.~(5.22)} and, for $l=5L$, of Lemma~\ref{appD:lem:prediction}. On the cutoff $|\exp\xi_x-1|\le C_Lt$. The jets use the
normalized prediction bounds \Rcite{eq.~(5.22)}: every derivative of $\chi_x$
costs $t^{-1}$ and is paired with a normalized map direction of size
$t\operatorname{poly}(M,p,1+s)$, and a derivative of $q_x-T_x$ has the same
size. A derivative supported outside the plateau still has
$|\xi_x|\le C_Lt$. Thus, componentwise, all jets of $u_x$ are at most
$\varepsilon_x=C_{L,k}\,g\operatorname{poly}(M,p,1+s_x)$, using $t\asymp gp$
and enlarging the polynomial. Apply Lemma~\ref{lem:coefficient-algebra}(ii)
with $N=4$, $a=\varepsilon_x$ and $P=1$. For this local record of bounded
load $\varepsilon_x\to0$ as $H$ grows, so the positive-degree sum is
$O_k(\varepsilon_x)$.

When the connected component of the letter uses another local root $O$,
compare the direction weights by
\[
 1+\dist(Y,O)\le\bigl(1+\dist(Y,[x])\bigr)\bigl(1+\dist([x],O)\bigr).
\]
The last distance is at most the diameter of the complete record of the
component, so changing the anchor costs a fixed polynomial in
$M,1+s_{\mathcal C}$ through order $k$. Apply
Lemma~\ref{lem:coefficient-algebra}(ii) with the local value envelope as $a$
and this polynomial as $P$; only the local value is exponentiated. The power
of the total load stays in the polynomial of the joint estimate, and
smallness is claimed only for the local value.

A changed map uses the resolvent and free-history differences of
Lemma~\ref{appF:lem:geometry}(ii) and $|g_2-g_1|\le Cg|\lambda_j|/H_j$. On a
nonzero cutoff-jet support,
$|gZ_x|\le|\xi_x|+|\mu_x|\le t\operatorname{poly}(M,p)$, so the change of $g$
contributes at most $Ct\operatorname{poly}(M,p)|\lambda_j|/H_j$, although $Z$
is unbounded. For small discrepancies use this bound on the interpolating
cutoff supports; the interpolated mean obeys the same bound. For
$\mathfrak d_j\ge1$ the two endpoint envelopes suffice. The difference form of
Lemma~\ref{lem:coefficient-algebra}(ii) proves the replacement assertion. If
a transport is used for other hard factors, its differential operator
applied to these smooth jets introduces only its fixed polynomial
coefficients, whose price is kept in the single global score bound.
\end{proof}

\begin{lemma}[Old regular source functions]\label{appF:lem:regular}
For each old source record put
\[
 a_{X,\alpha}=[G_{X,\alpha}]_{8,j},\qquad
 f_X(\rho)=\sum_{\alpha\ne0}\rho^{|\alpha|}a_{X,\alpha}\le R_je^{-As_X}.
\]
The linear prepared use and the use as an exponential minus one have
coefficient value envelopes $f_X(\rho)$ and $e^{f_X(\rho)}-1$. Their
fixed-order jets have summable envelopes at most
\begin{equation}
 C_{L,k}\operatorname{poly}(M,p,1+s_X)\,f_X(\rho),
 \label{appF:eq:G-envelope}
\end{equation}
and the nonlinear part $e^{G_X}-1-G_X$ obeys the same bound with
$f_X(\rho)^2$. For remote records these are ordinary smooth jets. For
nonremote records they are jets of the transported integral: the measurable
mask and the physical-spin function are held fixed, and a compulsory core
pays the additional global score. The estimates hold for every record of
the class, whatever its degree and alignment.
\end{lemma}

\begin{proof}
\emph{Remote records.} Use a product $\chi_X$ of smooth edge profiles, equal
to one for $r_e\le t/2$ and to zero for $r_e\ge2t$. The whole projected graph
is farther than $14M$ from the seeds, so these profiles equal one on
full-sector spins. Their support lies strictly inside the domain
through $4t$, so $\chi_XG_X$ is a global $C^8$ extension by zero. At most
$k$ profiles are differentiated, with at most $C_k(1+|X|)^k$ placements on
internal edges, and their powers of $t^{-1}$ are paired with normalized
spin-map directions of size $t$ times polynomial weights. If $o$ is the old
source anchor and $O=[o]$, then
\[
 1+\dist(Y,O)\le C_L\bigl(1+\dist(x,o)\bigr)
 \qquad\text{for a local coarse read $Y$ of $x$,}
\]
and with the bound on the record diameter the prescribed direction weights
are translated at cost $\operatorname{poly}(M,p,1+s_X)$. The chain rule uses
the input derivatives through order eight only, and it preserves their
absolute coefficient envelopes. The argument applies edge by edge and never
places a whole long graph in one angular chart. This
proves~\eqref{appF:eq:G-envelope} for the remote linear use.
Lemma~\ref{lem:coefficient-algebra}(iii), with the value bound kept separate
from the derivative polynomial, gives both exponential assertions.

\emph{Nonremote records.} Keep the mask and use
\[
 \chi_{\rm att}\bigl(e^{\one_XG_X(q;\,\widetilde\zeta/l^2)}-1\bigr).
\]
Where $\one_X=1$ the coefficient is evaluated inside its graph domain, and
where $\one_X=0$ the letter vanishes. The common transport fixes all
physical arguments, so $\one_X$ and $G_X(q;\widetilde\zeta/l^2)$ are constant
under the differentiation; only the explicit reference and protector
profiles and the smooth weights are differentiated. Their polynomial bounds
give~\eqref{appF:eq:G-envelope}, with a global score loss as in
Lemma~\ref{appF:lem:geometry}. The recorded nonremote query supplies a seed
within $14M$ of a projected graph position. Its core is compulsory, and its
complete footprint meets the retained $20M$ halo of the record. The whole
old graph, including distant source sites, stays in its own record. Hence
the score loss has a core reserve.

\emph{Replacements.} For an input replacement use
$\sum_\alpha\rho^{|\alpha|}[G_{2,X,\alpha}-G_{1,X,\alpha}]_{7,j}$; the integral
formula for the difference of exponentials proves the absolute replacement
bound, also where $e^{G_1}-1=0$. A remote map replacement uses the eighth
jet of the unchanged coefficient and the map difference estimates, and a
nonremote map replacement uses the common physical-spin transport. They
give~\eqref{appF:eq:G-envelope} with the input discrepancy, or with
$\mathfrak d_jf_X(\rho)$, respectively, with the same core and read support. The
substitution factor $\rho^{|\alpha|}$ is kept coefficientwise in every
linear use.
\end{proof}

\begin{lemma}[Old source covering labels]\label{appF:lem:gas}
An old covering use of positive source degree has the coefficient supremum
envelope
\begin{equation}
 b_\lambda(\rho)=\sum_{\alpha\ne0}\rho^{|\alpha|}\|k^{\rm src}_{\lambda,\alpha}\|_\infty .
 \label{appF:eq:gas-envelope}
\end{equation}
Jets of attached profiles and parameter comparisons at fixed statuses obey
this envelope times a fixed polynomial score loss. Every such use has a
compulsory core; covering coefficients need only be bounded and
measurable.
\end{lemma}

\begin{proof}
Keep the complete support, the source reads and the original nonempty
inventory of the label. If the coefficient is nonzero, every inventory edge
has $r_e>t$, while an input default vanishes from $t/2$; hence that edge is a
selected primary, and its core is compulsory. The same marked inventory
condition is kept for a coefficient padded by zero. Attach the protector and
alignment profiles to every exterior physical argument, and use the
simultaneous transport on the whole union. It keeps every coefficient and
every physical mask fixed, so derivatives fall on the attached profiles and
on the density scores, with the bounds already proved. The core reserve of
Lemma~\ref{appF:lem:core}, or of the undecorated core, pays their negative
powers of $g$. For an input replacement, replace~\eqref{appF:eq:gas-envelope}
by the absolute supremum difference series on the same inventory and
support; its value may be nonzero where the original coefficient vanishes.
The inventory argument and the transport apply unchanged to the
replacement.
\end{proof}

\subsection{Joint estimates with sources}\label{appF:sec:envelopes}

The next proposition verifies the hypotheses of R's joint Gaussian product
estimate for the four new classes together with R's source-free prepared
factors.

\begin{proposition}[Prepared factors with sources]\label{prop:source-envelopes}
Consider one step, with an input of the source-extended class at an
admitted coupling, prepared at raw radius $r\le2$ after the
substitution~\eqref{src:eq:substitution}. Let $s_{\rm tot}$ be the
total load of a selection, the sum of the loads of its factors.
\begin{enumerate}[label=\textup{(\roman*)}]
\item \emph{Hypotheses of the product estimate.} For every finite admissible
selection of the four new classes and of R's source-free prepared factors,
and every finite choice of their Cartesian source coefficients, the
hypotheses of Lemma~\ref{lem:R-joint} (\Rcite{Lemma~D.1}) and of
Lemma~\ref{lem:R-reserve} (\Rcite{Cor.~D.2}) hold with constants independent
of that choice and of the
total source degree. At field order $k$ the number of differentiated
expressions is at most $C_{L,k}(1+s_{\rm tot})^{d_k}$, the score obeys
$\|S\|_{L^4}\le C_{L,k}g^{-d'_k}(1+s_{\rm tot})^{d_k}$, and every use of a
negative power of $g$ carries one of the four reserves of
Lemma~\ref{lem:R-reserve}(c): a core, a failure test, a ratio factor or a
deterministic exceptional factor.
Since $d_k\le d_{\rm prim}<d'_k$, these bounds also verify the expansion
and score hypotheses of Lemma~\ref{lem:R-reserve} with its exponent
equal to $d'_k$; the primitive load polynomials keep their fixed degrees.
The reserve payment removes only the inverse-$g$ factor; summing the
actual differentiated expressions retains the primitive load polynomial
fixed above.
\item \emph{Coefficientwise joint estimate.} For a finite selection
$\mathcal A$ with fixed complete supports and loads there are nonnegative
coefficient envelopes $a^{(k)}_{i,\alpha}$, summable at $r\le2$, such that
with $a^{(k)}_i(r)=\sum_\alpha r^{|\alpha|}a^{(k)}_{i,\alpha}$
\begin{equation}
 \sum_\alpha r^{|\alpha|}\Bigl\|\Bigl[D^h\E\prod_{i\in\mathcal A}F_i\Bigr]_\alpha\Bigr\|_\infty
 \le C_{L,k}(1+s_{\rm tot})^{d_k}\prod_{i\in\mathcal A}a^{(k)}_i(r),
 \qquad h\le k.
 \label{src:eq:coefficient-joint}
\end{equation}
The derivative scope is that of \Rcite{Lemma~5.3}: field jets on the
output-empty graph extension, with one root per connected component, and
value and fixed-status parameter bounds for a nonempty output inventory.
One marked discrepancy through order seven obeys the same bound with its
absolute difference envelope and its discrepancy factored out.
\item \emph{Hit sums.} At every fixed output support exponent, the new
source hit sums are at most $C_L\operatorname{poly}(M_j,p_j)\,g$ for remote
letters and $C_L\operatorname{poly}(M_j,p_j)\,R_j$ for old regular source
letters. Old source covering envelopes keep their cap up to a fixed
polynomial factor, and their hard uses and the decorated cores keep their
compulsory exceptional reserves.
\end{enumerate}
\end{proposition}

\begin{proof}[Proof of Proposition~\ref{prop:source-envelopes}(i)]
The proof has eight steps.

\emph{Step 1: the Gaussian marginal.} Apply Lemma~\ref{lem:R-joint}
(\Rcite{Lemma~D.1}) to the single Gaussian marginal on the complete union,
conditioning on the frozen spins and tags. Its covariance upper bound is
Lemma~\ref{appF:lem:geometry}, Step~2. The new source factors are ordinary
bounded complex factors or decorated deterministic cores, so the ratio
exponents and failure tests are those of the source-free step. Their bounds
are pointwise and uniform in the frozen arguments, so they may be integrated
afterwards. Lemma~\ref{lem:R-joint} requires no independence between the
factors, so it applies to the new factors together with the old, ratio and
failure factors.

\emph{Step 2: ratio factors.} The old ratio exponents obey
\Rcite{eq.~(5.25)}. Their endpoint sets and loads are kept, so the two
inequalities \Rcite{eqs.~(D.1)--(D.2)} involve the same data as before the
sources are inserted. They also follow directly from the chain bound
\Rcite{eq.~(5.21)}. For $r$ residual hops the finite-range windows give at
most $\operatorname{poly}(M,r)(C_LM^{d_{\rm prim}})^{r+O(1)}$ paths through a
support hit. H\"older's inequality on this finite set of paths, with the
chain bound at support exponent $8B$, gives
\[
 \sum_{\alpha:\,r\text{ hops}}e^{Bs_\alpha}e_\alpha^{1/8}
 \le\operatorname{poly}(M,r)\,e^{-c_LMr/8+O_L(r\log M)+CBr}.
\]
This tends to zero and is summable in $r$. It bounds the sum of square roots
at an endpoint hit as well, which gives \Rcite{eq.~(D.1)} after $H$ is
increased. Every endpoint count is polynomial in $M$ and $r$, while
$\log e_\alpha^{-1}\ge c_LMr-O_L(r\log M)$, after the individual path
envelopes are enlarged if necessary. Thus
$(2+4c_{\rm cov}|I_\alpha|)\sqrt{e_\alpha}\le\frac14\log e_\alpha^{-1}$, which is
\Rcite{eq.~(D.2)}, and $\log e_\alpha^{-1}/8\ge d'_k\log g^{-1}$ for large $H$,
since $M\asymp(\log H_j)^2$. For ratio derivatives, $e_\alpha$ is taken to
dominate the absolute coefficient jets of the paths and windows, uniformly
along the comparison; enlarging it by a fixed polynomial keeps the chain
estimate and the strict endpoint inequalities. After the fixed polynomial
score cost and any discrepancy are extracted, a derivative or a marked
exponent is bounded by $e_\alpha P_h(Z)$, with $P_h$ of fixed Gaussian degree.
The exponential product rule keeps at least one factor $e_\alpha$ in every
positive-order or marked ratio derivative. With
$U=1+\sum_{x\in I_\alpha}|Z_x|^2$,
\[
 e_\alpha e^{|Q_\alpha|}\le\sqrt{e_\alpha}\,e^{2\sqrt{e_\alpha}U},
\]
which is the direct ratio envelope of Lemma~\ref{lem:R-joint}; it remains
valid when $Q_\alpha=0$ but its replacement does not vanish. Other
polynomial factors go into the single score, and the endpoint and path
indices stay fixed.

\emph{Step 3: failures and deterministic tails.} The failure event obeys
\Rcite{eq.~(5.27)}; we verify its derivative version. A derivative of a
failure profile keeps an input chord at least $t/4$, a noise at least $Wt$
(or a failed smooth mean branch), or a chart angle at least $\pi/4$. By the
normalized prediction bound \Rcite{eq.~(5.22)} (Lemma~\ref{appD:lem:prediction}
for $l=5L$), a stencil with all
$|Z_x|<c_Lp$ has chords strictly below $t/4$, mean length above $3/4$ and
observation noise strictly below $Wt$, after the source-free choices of
$L,W,H$. For chart failures the global mean bound $|\mu|=o(1)$ gives
$|Z_x|\ge c/g$ instead. Among $n$ distinct specified failures a greedy
selection keeps at least $c_Ln/M^{d_{\rm prim}}$ disjoint stencils, since
each stencil meets only polynomially many test positions; choose an
offending coordinate in each. For $m$ resulting distinct coordinates, the
bounded covariance gives, for a small fixed $a>0$,
\[
 \Prob\bigl\{|Z_x|\ge c_Lp\ \text{on all these coordinates}\bigr\}
 \le e^{-ac_L^2p^2m}\,\E e^{a\sum_x|Z_x|^2}\le e^{-ac_L^2p^2m+C_Lm}.
\]
There are at most $(C_LM^{d_{\rm prim}})^m$ choices of offending coordinates,
and $p^2$ pays them. This proves the bound $e^{-c_Lp^2n/M^{d_{\rm prim}}}$ on
all closed derivative supports, without independence. Attached source
profiles only restrict these supports, so the original $n$ tests remain,
with $\tau=c_Lp^2/M^{d_{\rm prim}}$ and $\tau/4\ge d'_k\log g^{-1}$. Smooth
deterministic tails keep $e_*\le C_Lg^{-d_{\rm prim}}e^{-c_LM}$: the
exponential kernel moments of \Rcite{Lemmas~4.1--4.2} bound the omitted paths
beyond their truncation at $c_LM$ by $C_Le^{-c_LM}$, unit spins are bounded,
and the finitely many energy prefactors and cutoff jets cost fixed powers of
$g^{-1},M,p$. The same derivation keeps their free-history differences.
Consequently $\log e_*^{-1}/2\ge d'_k\log g^{-1}$. Failures, ratios and
deterministic tails are the reserves (2), (3) and (4) of
Lemma~\ref{lem:R-reserve}(c).
Derivatives of tails keep their absolute envelope for the omitted paths.

\emph{Step 4: the four reserves.} For reserve 1, the decorated cores have
the envelope of Lemma~\ref{appF:lem:core}. Increase $H$ so that
\begin{equation}
\begin{gathered}
 \kappa p^2/2\ge d'_k\log g^{-1},\qquad
 c_Lp^2/(4M^{d_{\rm prim}})\ge d'_k\log g^{-1},\\
 \log e_\alpha^{-1}/8\ge d'_k\log g^{-1},\qquad
 \log e_*^{-1}/2\ge d'_k\log g^{-1}.
\end{gathered}
 \label{appF:eq:four-reserves}
\end{equation}
Only the applicable inequalities are used, and each has an explicit origin.
Decorations near a core use their own compulsory core; a nonremote $G_X$
uses the core found by its nonremote query; a source covering label uses the
core of its marked inventory edge. Remote letters and remote $G_X$ in purely
smooth products use direct jets and the deterministic score rescaling of
Lemma~\ref{appF:lem:geometry}(iv), with a score bound $S_*$ free of
$g^{-d'_k}$. In a mixed product their transported derivatives use the core,
failure, ratio or deterministic-tail reserve that required the transport.
Every hard use created by a source coefficient therefore has a reserve. There
is a
single global score loss, paid once by the first available reserve in the
order core, failure, ratio, deterministic exceptional, as prescribed in
Lemma~\ref{lem:R-reserve}.

\emph{Step 5: placement counts.} First include in the deterministic envelope
of every coefficient its internal exponential and cutoff jet sums. The
factor $|\alpha|^k$ of~\eqref{src:eq:exp-envelope} has been summed there; it
does not count factor indices. If $m$ geometric factors are selected, then
$m\le s_{\rm tot}$. Assigning at most $k$ derivatives to these factors,
allowing a density score at each step, has at most $C_k(m+k)^k$ choices.
Finite Bell partitions and the finitely many transport and parameter
operations change only $C_k$ and $d_k$. Coordinate sums inside the one score
are bounded by the read count of Lemma~\ref{appF:lem:geometry}(i); they are
not enumerated as further derivative expressions. This proves the required
placement count and score bound.

\emph{Step 6: marked replacements.} A marked input has its absolute regular
or covering difference envelope. A marked map uses the smooth eighth input
jet or the common physical-spin transport with its discrepancy score, and a
marked core uses the interpolation of the action in
Lemma~\ref{appF:lem:core}. Each keeps the original support, inventory, core
meeting and closed-profile constraints, with zero padding where needed. All
envelopes were proved with absolute differences, so the replacement
hypotheses hold where an original factor vanishes. The size of the
discrepancy is factored out before the reserve is paid.

\emph{Step 7: disconnected selections.} For values, the estimate applies
directly to the whole Gaussian marginal, with arbitrary bounded factors and
without independence. For field jets, first factor the integrals over
disjoint complete components by \Rcite{Lemma~C.2}. In each differentiated
component, the score and reserve verification above applies with its local
root and load (Definition~\ref{appF:def:roots}). On every undifferentiated
component use Lemma~\ref{lem:R-joint} with $S=1$ and $B=1$; this produces no
constant per component. At most $k$ components are differentiated, and at
most one further component carries a marked replacement. Their score
polynomials multiply to a single fixed polynomial in $1+s_{\rm tot}$, and
the at most $C_k(1+s_{\rm tot})^{k+1}$ choices of these components and
derivative slots are included in the placement count. Thus no constant is
raised to the number of undifferentiated components. Scores that involve
only parameters may instead be estimated on the whole union by
Lemma~\ref{lem:R-joint}, since they contain no common-root field direction.

\emph{Step 8: order of choices.} The choices are finite and noncircular;
they are made in the order of Appendix~\ref{app:constants}, which is the
finite order of \Rcite{eq.~(5.43)} with the new fixed powers listed. The
primitive powers in the score, read and failure bounds above are among those
bounded by $d_{\rm prim}$. Since $P_0\ge2d_{\rm prim}+2$, we have
$p^2/M^{d_{\rm prim}}\ge c(\log H_j)^{P_0+2}$, which dominates $\log H_j$
and every required allowance $p^{3/10}$, and hence pays the fixed loss
$d'_k\log g^{-1}=O(\log H_j)$ after $H$ is increased.
The ratio and deterministic-tail logarithmic reserves have order $M$,
which also dominates $d'_k\log g^{-1}$. Thus the same requirement
$P_0\ge2d_{\rm prim}+2$ supplies all four reserves for $g^{-d'_k}$.
The final choice of $H$
for~\eqref{appF:eq:core-budget}, \eqref{appF:eq:four-reserves} and all
fixed logarithmic prefactors is part of the threshold $H_*$ of
Appendix~\ref{app:constants}. Fixed load polynomials use
$(1+s)^d\le C_{d,\varepsilon}e^{\varepsilon s}$ with a declared spare support
exponent. All inequalities hold uniformly for $H_j\ge H$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:source-envelopes}(ii)]
For finite source polynomials, expand the product into coefficient
convolutions. The complete components are fixed by the geometry, not by the
coefficient indices. For field jets, factor the disjoint components and use
$B=1$ on the undifferentiated ones, as in Step~7 above; for values, the
estimate on the whole union needs no factorization. Part~(i) gives the scalar
bound for every tuple $(\alpha_i)_{i\in\mathcal A}$, with the same geometry,
failure count, ratio endpoints, core loads, score constant and reserve
payments. The triangle inequality and summation give
\[
 \sum_{(\alpha_i)}r^{\sum_i|\alpha_i|}\prod_ia^{(k)}_{i,\alpha_i}
 =\prod_ia^{(k)}_i(r).
\]
The same calculation applies to a derivative expression and to one absolute
marked replacement. Increasing the polynomial truncations and using the
nonnegative summable majorants, Tonelli's theorem and dominated convergence
prove~\eqref{src:eq:coefficient-joint} for the series, including the
differentiation of the integral. Identifying sources groups coefficients and
cannot increase the bound. The uniformity in the source degree thus follows
from Lemmas~\ref{lem:R-joint} and~\ref{lem:R-reserve} (\Rcite{Lemma~D.1,
Cor.~D.2}) together with the envelopes of
Section~\ref{appF:sec:classes}.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:source-envelopes}(iii)]
A projected record of old load $s$ has $s'\le D_*(1+s/L)$, by
\Rcite{eq.~(5.4)} for ordinary blocks and by~\eqref{appF:eq:projection} for
the inclined cells. For a prescribed hit, its old source anchor lies within
fine distance $C_LM(1+s)$, so there are at most $C_LM^2(1+s)^2$ possible
anchor positions, and at most a fixed further polynomial number of retained
status and halo placements. Translation covariance and the anchored
norm~\eqref{src:eq:regular-norm} bound the hit sum by the old anchored sum
times
\[
 C_L\operatorname{poly}(M,p)(1+s)^{d_{\rm prim}}e^{BD_*}e^{-(A-BD_*/L)s}.
\]
Choose $L$ so that $BD_*/L<A/4$ for the finitely many requested exponents
$B$. The unused part $3A/4$ of the exponent pays the load polynomial and any
specified further reserved support exponent, so the conversion costs only
$C_L\operatorname{poly}(M,p)$. This cost is independent of the source
degree, because the anchor was selected once and identifying sources
under projection only decreases the coefficient norm. This gives the bound
$C_L\operatorname{poly}(M,p)R_j$ for old regular source letters. The new
remote letters are local, with bounded load; they have
$C_L\operatorname{poly}(M)$ positions per hit and the envelope
$O(g\operatorname{poly}(M,p))$ of Lemma~\ref{appF:lem:remote}. For a covering
record, choose a root in its original support, for example a designated
endpoint of an inventory edge. Its rooted anchored sum is bounded by its
support-hit norm, and projection and enlargement use the same polynomial
count of anchor positions and the spare old exponent. Core patterns have at
most $(C_LM^{d_{\rm prim}})^{Cm_c}$ choices per hit, whose logarithm
$O_L(m_c\log M)$ is paid from the unused reserve $p^2m_c$. The winding
provenance is preserved throughout.
\end{proof}

\subsection{The vector transfer and the prediction map}\label{appF:sec:prediction}\label{src:subsec:vector}

\paragraph{The isolated transfer.}
In R's step the linear use of an old regular record in the empty primary
pattern, the pattern without seeds, is the operator of
\Rcite{eq.~(5.34)}. For a record $z_o\cdot F_X$ of degree one it reads
\begin{equation}
 \mathbb T_lF_X(V)=\E\bigl[\chi_X(q^Z)F_X(q^Z)\bigr],\qquad
 q^Z_x(V)=e^{\mu_x(V)+gZ_x}\,V_{[x]},\qquad Z\sim N(0,C_s\otimes I_3),
 \label{src:eq:transfer}
\end{equation}
where $\chi_X$ is the smooth graph preparation of $X$ (one through $t_j/2$
and zero from $2t_j$), and the empty-pattern mean $\mu$ and the window
covariance $C_s$ are those of~\eqref{appF:eq:windows} below. Its output is
the record $l^{-2}\widetilde\zeta_{[o]}\cdot\mathbb T_lF_X$ at the anchor
$[o]$, with the projected record of $X$. We write $\mathbb T_l$ also for the
resulting linear map on lists of degree-one records. The first tangent of
the map $q^Z$ at $Z=0$ is the prediction operator $P$ of
Theorem~\ref{thm:C3-scalar}(ii) (Lemma~\ref{appF:lem:prediction}).

\paragraph{The aligned projection.}
Let $\mathcal A_j$ map each bulk or short degree-one record $z_o\cdot F_X$,
with aligned value $a_X$ as in~\eqref{src:eq:aligned-value}, to
$a_X\,z_o\cdot q_o$, and each winding record to zero. Lists of the class
satisfy $\mathcal A_jG=0$ by Definition~\ref{def:source-class}(iii).

\begin{lemma}[Degree-one vector transfer]\label{lem:vector-transfer}
Let $l\in\{L,5L\}$, fix an output support exponent $B$, substitute
$z_o=\widetilde\zeta_{[o]}/l^2$, and measure outputs at raw radius two. In the
bulk and on the periods of the scope, the following hold with a constant
$C_B$ fixed before $L$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item \emph{Contraction.} For every degree-one list with $\mathcal A_jG=0$,
\begin{equation}
 \|\mathbb T_lG\|_{8,j-1,B;2}\le\bigl(C_B/l+o_H(1)\bigr)\|G\|_{8,j,A;1}.
 \label{src:eq:vector-contraction}
\end{equation}
\item \emph{Output alignment.} For a short record, the aligned value $a'_X$
of $\mathbb T_l\widehat F_X$ obeys
\[
 |a'_X|\le\bigl(C_LM_j^{d_{\rm prim}}/p_j+o_H(1)\bigr)[\widehat F_X]_{8,j}.
\]
A renewed aligned subtraction on the bulk and short outputs
preserves~\eqref{src:eq:vector-contraction}, after enlarging $o_H(1)$ and
universal constants.
\item \emph{Comparison.} For two compatible maps on common records, cells,
cutoffs and reference scales, with $\mathfrak d_j$ as in~\eqref{src:eq:eta} and
$\widehat G_i=(I-\mathcal A_j)G_i$,
\begin{equation}
 \|\mathbb T_{l,2}\widehat G_2-\mathbb T_{l,1}\widehat G_1\|_{7,j-1,B;2}
 \le\bigl(C_B/l+o_H(1)\bigr)\|\widehat G_2-\widehat G_1\|_{7,j,A;1}
 +C_L\operatorname{poly}(M_j,p_j)\,\mathfrak d_j\,\|\widehat G_1\|_{8,j,A;1}.
 \label{src:eq:vector-comparison}
\end{equation}
Since $I-\mathcal A_j$ has a universally bounded norm, the same bound holds
with the raw right-hand norms $\|G_2-G_1\|_{7,j,A;1}$ and
$\|G_1\|_{8,j,A;1}$, and a constant $C'_B$ fixed before $L$; the projection
stays on the left. The bound also holds after a per-record output aligned
projection, and all replacement bounds are absolute, also at zeros of an
original coefficient or cutoff factor.
\end{enumerate}
\end{lemma}

\begin{remark}[The role of the projection]\label{src:rem:projection}
Lemma~\ref{lem:vector-transfer} is a contraction for functions that vanish
at alignment. For a degree-one function with nonzero aligned value it
fails: $F(q)=q_o$ is transferred to a function close to $V_{[o]}$, and the
anchor sum $l^2\cdot(2/l^2)=2$ keeps an order-one contribution. The aligned
parts of the output are collected in the normalization scalar of
Lemma~\ref{lem:source-normalization} and in its exact mask and winding
corrections.
\end{remark}

The rest of this section and the next prove Lemma~\ref{lem:vector-transfer}.
Uses of a degree-one record together with other prepared letters are
covered by Proposition~\ref{prop:source-envelopes}. We prove the vector estimate
directly, using only the vanishing at alignment. The empty-pattern map is
defined below for both block sides; for the inclined first step its
prediction bounds are those of Appendix~\ref{app:inclined}. The scalar
inputs are those of the three history branches listed in the conventions.
Throughout this section and the next, $l\in\{L,5L\}$ and $k=8$.

\paragraph{Degree-one records and norms.}
A degree-one record at the source anchor $o$ is $G_X(q;z)=z_o\cdot F_X(q)$,
where $F_X:\mathcal D_{X,j}\to\R^4$ is $C^8$ and properly $SO(4)$-covariant,
and $\mathcal D_{X,j}=\{q:|d_eq|<4t\ (e\in X)\}$ as in~\eqref{src:eq:domain}.
Its complete lifted record contains the graph, the source anchor, all spin,
status and window reads and their connecting paths; it has load $s_X\ge1$,
size at most $CM^2s_X$ and connecting length at most $CMs_X$. The mask graph
and the complete support remain distinct; in particular $o$ may be a
source-only read outside the old mask graph. With the mixed exponential
directions of \Rcite{eq.~(5.7)} centered at $o$ put
\begin{equation}
 [F_X]^{\rm vec}_{h,j}=\sum_{a=1}^4\sum_{r=0}^h\sup_{\mathcal D_{X,j}}|D^rF^a_X|,
 \qquad
 \|G\|_{h,j,A;1}=\sup_o\sum_{X:\,o_X=o}e^{As_X}[F_X]^{\rm vec}_{h,j}.
 \label{appF:eq:vec-norms}
\end{equation}
This is the degree-one case of the norm~\eqref{src:eq:regular-norm} at radius
one, with the field norm of \Rcite{eq.~(5.8)}. Each isolated transfer uses
the single complete connected record rooted at $o$ and the output root
$O=[o]$. Joint uses with other prepared factors follow the local-root
convention of Definition~\ref{appF:def:roots}. We may prove estimates for
Euclidean vector jets: their norms are bounded by the Cartesian norm, and the
conversion back costs at most a factor four, independently of the graph size
and of $l$.

\begin{lemma}[Proper anchor removal]\label{appF:lem:anchor}
For a properly covariant vector function, $F_X(v,\dots,v)=a_Xv$ for one real
$a_X$. Put $\widehat F_X=F_X-a_Xq_o$; then
$[\widehat F_X]^{\rm vec}_{k,j}\le C_k[F_X]^{\rm vec}_{k,j}$, with $C_k$ fixed
before $L$. For short records, where all relative logarithms lie in the
principal chart of the common anchor, define
\begin{equation}
 A_x=\Log(q_xq_o^{-1}),\quad A_o=0,\qquad f(A)=\widehat F_X\bigl((e^{A_x})_x\bigr).
 \qquad\text{Then}\quad \widehat F_X(q)=f(A)\,q_o,\quad f(0)=0.
 \label{appF:eq:anchor-removal}
\end{equation}
The anchor may be added as a dummy spin argument without adding a chord
predicate to the old mask. On a chart of radius $R_X=o_H(1)$ over a record of
bounded load, the first $k$ jets of $f$ in the weighted angle norm
\begin{equation}
 \|a\|_{o,t}=\max_x\frac{|a_x|}{t(1+\dist(x,o))^8}
 \label{appF:eq:angle-norm}
\end{equation}
are bounded by $(C_k+o_H(1))[\widehat F_X]^{\rm vec}_{k,j}$.
\end{lemma}

\begin{proof}
The proper stabilizer of $\mathbf 1\in S^3$ acts on the imaginary
quaternions by conjugation, as all of $SO(3)$, and its fixed vectors in
$\R^4$ form the real line. Thus $F_X(\mathbf 1,\dots,\mathbf 1)=a_X\mathbf
1$, and left multiplication by $v$, a proper rotation, gives
$F_X(v,\dots,v)=a_Xv$ (Lemma~\ref{lem:proper-frame}(ii)). In particular
$|a_X|\le[F_X]^{\rm vec}_{0,j}$. At the anchor, normalized directions have size
at most $t$, and $D^rq_o$ has size at most $C_rt^r$; since $t\le1$, the
subtraction has the stated universal bound.

Right multiplication by the fixed quaternion $q_o^{-1}$ is proper. Applying
the covariance to all arguments with this multiplier moves the anchor to
$\mathbf 1$, which gives~\eqref{appF:eq:anchor-removal}. If the original
function does not read $q_o$, its dummy argument is ignored before the
subtraction; it is kept in the complete record.

The exponential map has uniformly bounded fixed derivatives on $|A|<1/10$.
Its first differential maps a weighted angle direction to a spin tangent
direction with the same bound up to a universal constant. A higher
differential of order $r\ge2$, normalized as one old direction, is bounded
by $C_r\{t\max_x(1+\dist(x,o))^8\}^{r-1}$. For the bounded-load records in
question the maximal distance is $O_L(M)$, so these terms are
$O(C_LM^{d_{\rm prim}}t)$, after $d_{\rm prim}$ is enlarged once. The finite
chain rule gives the jet conversion, with a bound independent of the number
of sites, since each slot of the chain rule is a vector in the same weighted
maximum-norm
space; the first-order term has a universal bound, and every higher term of
the coordinate map is small after the delay.
\end{proof}

\paragraph{The map.}
The empty-pattern map is
\begin{equation}
 q^Z_x(V)=e^{\mu_x(V)+gZ_x}\,T_x,\qquad T_x=V_{[x]},\qquad
 Z\sim N(0,C_s\otimes I_3).
 \label{appF:eq:map}
\end{equation}
To specify it, truncate the numerical primitive kernels at a small fixed
multiple of $M$ in fine units, and keep the omitted paths separately. Use R's
affine rows $D_{\rm ex}\xi+F^0(V)$ in its no-output-flag formula: in the
empty pattern every site is exterior, and with full kernels
$D_{\rm ex}=(\mathsf A_hd,-Q)$ and
\[
 F^0_i(V)=\Img\bigl(\mathfrak R_i(0,V)\,V_{o(i)}^{-1}\bigr),\qquad
 \mathfrak R=(Xq-\nu,\,V-\widehat m-w),\qquad (\nu,w)=\mathcal MX'V ,
\]
where $o(i)$ is the prescribed nearby output reference, and the numerical
versions use the truncated rows and smooth extensions to the small chart.
Let $A_s=D_{{\rm ex},s}^*D_{{\rm ex},s}$, where $D_{{\rm ex},s}$ uses the
truncated rows, let $\Omega_x$ be its centered inverse window, and put
\begin{equation}
 \Pi(y,x)=\one_{\{y\in\Omega_x\}}\bigl(A_s[\Omega_x,\Omega_x]^{-1}\bigr)_{yx},
 \qquad \mu=-\Pi^*D_{{\rm ex},s}^*F^0,\qquad C_s=\tfrac12(\Pi+\Pi^*).
 \label{appF:eq:windows}
\end{equation}
These formulas, including the reference phases, fix the map independently of
$F_X$. At fixed empty statuses $A_s$ and $C_s$ do not depend on the output
field; only the smooth affine arguments $F^0$ do.

For $s_X\le l^{1/4}$ we add an output \emph{good-field ball} with all required
stencils, containing the projected complete record and its anchor. The ball
has radius $C_{\rm ball}M'$ and a load bounded independently of $l$. For
larger records we add the corresponding fixed local neighborhood of each
projected record position. These prescriptions are graph extensions
through $4t'$, as for the operator of \Rcite{eq.~(5.34)}. The regular output
is recovered on the outgoing mask, and the mask corrections are treated in
the reassembly (Lemma~\ref{src:lem:offmask}).

\begin{lemma}[Scalar bounds and the first tangent]\label{appF:lem:prediction}
For both values of $l$, on these output graph domains, the
map~\eqref{appF:eq:map} has the following properties. The constants of the
linear rows and of their fixed weighted moments are fixed before $L$:
\begin{equation}
 \sup_x\sum_Ye^{c\dist(x,Y)/l}\,|\nabla_f^rP(x,Y)|\le C_rl^{-r},\qquad r=0,1,2.
 \label{appF:eq:P-rows}
\end{equation}
The marginal covariance obeys $c_LI\le C_s[I,I]\le C_LI$. In an output anchor
chart $V_Y=e^{y_Y}V_O$, the first tangent of $q^0=e^\mu T$ is exactly $Py$, up
to numerical errors $O(C_Le^{-c_LM})$. Its nonlinear remainder has fixed
normalized jets bounded by $C_LM^{d_{\rm prim}}t^2$ on reads of bounded load,
including the output jets of orders two through eight. In particular the
guarded graph edges obey
\begin{equation}
 |d_eq^0|\le Ct/l+C_LM^{d_{\rm prim}}t^2+C_Le^{-c_LM}.
 \label{appF:eq:edge-prediction}
\end{equation}
The primitive degrees in these remainders are independent of $P_0$.
\end{lemma}

\begin{proof}
For $l=5L$ the local assertions are proved in Appendix~\ref{app:inclined},
and we do not repeat them: the row bounds~\eqref{appF:eq:P-rows} and the
stack identities are Lemma~\ref{appD:lem:scalar}(i)--(iii); the coercivity,
the windows and the bounds on $C_s$ and its principal submatrices are
Lemma~\ref{appD:lem:windows}(i)--(iii), applied to the empty primary pattern,
in which every site is exterior; and the first tangent, the nonlinear
remainder with its jets through order eight, and the edge
bound~\eqref{appF:eq:edge-prediction} are Lemma~\ref{appD:lem:prediction}
and its proof, since every stencil of the empty pattern is remote from the
seeds. We prove the local assertions for $l=L$. The passage to large records
at the end of the proof applies to both block sides.

\emph{Rows and identities.} For a purely ordinary
history,~\eqref{appF:eq:P-rows} is \Rcite{eq.~(4.3)} of \Rcite{Lemma~4.1},
and the ambient and harmonic identities are \Rcite{eqs.~(4.8)--(4.9)} of
\Rcite{Lemma~4.2}. After an inclined first observation, the
enlarged family of \Ccite{Props.~4.3--4.4}, supplied through
Theorem~\ref{thm:C4-step}, gives these row bounds and positive-completion
identities for the next ordinary observation, with the same uniform row
constants. Each identity acts on scalar positions and is tensored with the
three tangent colors. The row constants $c$ and $C_r$
of~\eqref{appF:eq:P-rows}, together with their fixed moments, come from
\Rcite{eq.~(4.3)} and \Ccite{Prop.~4.3} and do not depend on $L$. Only these
row constants are used before $L$ is chosen; the covariance and history
constants of these results may depend on $L$.

\emph{Ellipticity and windows.} The positive completion has a direct term
$c_0d^*d$. Lemma~\ref{tool:lem:exterior}, with $n_l=L^2$ and $d_l=2L$, gives
$c_LI\le D_{\rm ex}^*D_{\rm ex}=K_h+Q^*Q\le C_LI$ with exponential row and
column bounds, and the truncation of the primitive kernels preserves these
inequalities for large $H$. Lemma~\ref{thm:window}, the window estimate
\Rcite{eq.~(5.18)} in this generality, then gives
\[
 \|\Pi_u\|\le C_L/(1+u),\qquad\|(A_s+u)\Pi_u-I\|\le C_Le^{-c_LM}/(1+u)
\]
for centered windows of radius a small fixed multiple of $M$. Since
$\Pi=A_s^{-1}(I+E)$ with $E=A_s\Pi-I$, we get $C_s=A_s^{-1}+O(C_Le^{-c_LM})$,
which proves the marginal bounds. Window differences are
Corollary~\ref{cor:window-difference}.

\emph{The first tangent.} Let $\mathsf Ty$ be the piecewise constant fine
array $y_{[x]}$. At the identity the affine residual with full kernels is
\[
 \mathfrak R^{(1)}=\bigl(\mathsf A_hd(\xi+\mathsf Ty-Py),\,
 -Q(\xi+\mathsf Ty-Py)\bigr),
\]
because the harmonic identity cancels the two other entries of the stack.
The unique stationary solution is therefore $\mu^{(1)}=Py-\mathsf Ty$, and
the first tangent of $q^0$ is $Py$. The window and omitted-kernel errors have
exponential accuracy in $M$. This identity is a property of the map
alone.

\emph{Nonlinear remainders.} Each row of $F^0$ is a finite composition of
quaternion products and exponentials, scalar rows and $m\mapsto m/|m|$. On
its good-field stencil the spins of a cell differ by at most $Clt'$, so
$|m|>3/4$ for large $H$, and this branch and its fixed derivatives are
bounded. The same holds in the output anchor chart on the added ball, where
$|y_Y|\le CM't'$, and all fixed normalized directions there have size at
most $t'\operatorname{poly}(M)$. Taylor's integral formula for the finite
smooth compositions makes their remainder at least quadratic in these
variables. Its value, its first normalized jet and all higher normalized jets
through order eight are bounded by $C_LM^{d_{\rm prim}}t^2$: at order one the
factors are a field and a direction, and at order two or higher they include
at least two directions, or a field times a higher coordinate jet. Higher
jets of $\Log(V_YV_O^{-1})$ themselves contain at least two normalized
directions. Summing the fixed rows and the window inverse changes only $C_L$
and $d_{\rm prim}$, not the quadratic order. There are finitely many such row
compositions, each with at most eight differentiations, so $d_{\rm prim}$ is
fixed before $P_0$.

\emph{Large records.} For a large record, do this in a separate chart at
each local reference. The required neighborhood has radius $C_LM$, whatever
the length of the record, so the same local remainder bounds apply, and the
distance weights add a fixed power of $1+s_X$. For the linear part,
nearest-neighbor fine differences of $P$ applied to a field with coarse
chords below $4t'$ cost $Ct'/l$, by~\eqref{appF:eq:P-rows} and the
preservation of constants. The numerical tails on bounded spins cost
$C_Le^{-c_LM}$. This proves~\eqref{appF:eq:edge-prediction}.
\end{proof}

\paragraph{Read sets and guards.}
For every complete record, of any load and winding status, let $I_X$ be the
union of all Gaussian coordinates read by its spins, its dummy source
anchor, its graph and chart preparation and its required mean and inverse
windows. The read convention gives
\begin{equation}
 |I_X|\le C_LM^{d_{\rm prim}}(1+s_X)^{d_{\rm prim}}.
 \label{appF:eq:guard-reads}
\end{equation}
Fix a smooth $\chi:[0,\infty)\to[0,1]$, equal to one on $[0,c^2/4]$ and to
zero on $[c^2,\infty)$, with $c>0$ chosen below before $L$, and put
\begin{equation}
 \mathcal G_X(Z)=\prod_{x\in I_X}\chi\bigl(|Z_x|^2/p^2\bigr).
 \label{appF:eq:guard}
\end{equation}
The guard is invariant under common $SO(3)$ rotations of the colors and
independent of the output field; it equals one when
$\max_{I_X}|Z_x|\le cp/2$ and vanishes when $\max_{I_X}|Z_x|\ge cp$.
Enlarging $I_X$ to a common padded comparison record fixes the same guard
for both maps.

\begin{lemma}[The relative map with fluctuation]\label{appF:lem:relative-map}
For $s_X\le l^{1/4}$ the read set has size at most $C_LM^{d_{\rm prim}}$.
For these short records only, on the support of~\eqref{appF:eq:guard}, put
\begin{equation}
 A^Z_x(V)=\Log\bigl(q^Z_x(q^Z_o)^{-1}\bigr),\qquad
 U(V,Z)=q^Z_oV_O^{-1},\qquad O=[o].
 \label{appF:eq:A-U}
\end{equation}
The logarithms are principal, with a common radius
$R_X\le C_LM^{d_{\rm prim}}t=o_H(1)$. With output directions centered at
$O$,
\begin{align}
 \|A^Z\|_{o,t}&\le a_0+b_X(Z),\qquad a_0=C/l+o_H(1),\qquad
 b_X(Z)=C\max_{I_X}|Z_x|/p,
 \label{appF:eq:value-map}\\
 \E\,b_X&\le C_LM^{d_{\rm prim}}/p,
 \label{appF:eq:mean-noise}\\
 \|DA^Z\|_{o,t}&\le C/l+o_H(1),\qquad
 \|D^rA^Z\|_{o,t}\le o_H(1)\quad(2\le r\le8),
 \label{appF:eq:map-jets}\\
 |U|&=1,\qquad |D^rU|\le o_H(1)\quad(1\le r\le8).
 \label{appF:eq:U-jets}
\end{align}
The constants can be arranged so that $a_0+b_X(Z)<1/2$ on the guard.
\end{lemma}

\begin{proof}
The old connecting length $CMs_X$, divided by $l$, and the bounded phase
offsets of the block centers put every projected short read in a ball of
radius $C(1+Ms_X/l)\le CM'$. All its numerical windows fit after a fixed
enlargement, which justifies the good-ball hypothesis of
Lemma~\ref{appF:lem:prediction}, also for a source anchor outside the mask
graph.

\emph{No fluctuation.} First let $Z=0$. In the ball $y_O=0$ and
$|y_Y|\le Ct'\dist(Y,O)$. If $r=\dist(x,o)\le l$, telescoping
$P(x,\cdot)-P(o,\cdot)$ along a shortest fine path and
using~\eqref{appF:eq:P-rows} gives
\[
 \bigl|(P(x,\cdot)-P(o,\cdot))y\bigr|\le Ct'r/l .
\]
The same holds for a first normalized output direction, whose size at $Y$ is
$t'(1+\dist(Y,O))^8$; the fixed exponential moments
of~\eqref{appF:eq:P-rows} pay these weights. If $r>l$, the absolute row bound
gives $Ct'(1+r/l)^8$ for the value and the first jet instead. After division
by $t(1+r)^8$ these bounds become
\begin{equation}
 \frac{Cr}{l(1+r)^8}\le\frac Cl,\qquad
 \frac{C(1+r/l)^8}{(1+r)^8}\le\frac C{l^8}\quad(r>l),
 \label{appF:eq:weight-ratios}
\end{equation}
so the Taylor expansion in the displacement is used only for $r\le l$. The
nonlinear remainder of Lemma~\ref{appF:lem:prediction}, after the same
division, is $C_LM^{d_{\rm prim}}t$. The discarded full-kernel values outside
the good ball are at most $C_Le^{-c_LM}$ on unit spins, with normalized cost
$C_Le^{-c_LM}/t=o_H(1)$. This proves the value and first-jet estimates at
$Z=0$. For the ordinary step this is the first inequality of
\Rcite{eq.~(5.37)}; the argument identifies its constants and hypotheses.
For functions that vanish at alignment only this first inequality is
needed.

Every output jet of order two through eight of the linear coordinate term has
at least two normalized directions, since the higher jets of $y(V)$ have this
property, and the nonlinear rows start quadratically. Dividing their bound
$C_LM^{d_{\rm prim}}t^2$ by the old direction scale gives $o_H(1)$.

\emph{Fluctuation.} On the guard $g\max|Z_x|\le\sqrt2\,ct$. The exponential is
$1$-Lipschitz on the imaginary quaternions as a map to $\R^4$, so
$|q^Z_x-q^0_x|\le g|Z_x|$. All values $q^0_x$ lie within $C_LM^{d_{\rm prim}}t$ of
$V_O$, and so do the values with fluctuation. The principal logarithm has
bounded derivatives on this common chart. Consequently
$|A^Z_x-A^0_x|\le Cg(|Z_x|+|Z_o|)$, which gives~\eqref{appF:eq:value-map} and
the bound on the common radius, because $g/t\le\sqrt2/p$. Gaussian marginal
moments, without independence, give
$\E\max_{I_X}|Z_x|\le\sum_{I_X}\E|Z_x|\le C_L|I_X|$,
which proves~\eqref{appF:eq:mean-noise}; its power of $M$ does not depend on
$P_0$.

The jets keep their gain in the presence of the fluctuation. The
difference of the two maps is
\[
 e^{\mu+h}T-e^\mu T=\int_0^1d\exp_{\mu+vh}(h)\,T\dd v .
\]
Here $h=gZ$ is fixed under output-field derivatives. Every positive output
derivative of this formula keeps one factor $h$ and at least one normalized
direction through $\mu$ or $T$; both have first jets
$O(C_LM^{d_{\rm prim}}t)$ and higher jets $O(C_LM^{d_{\rm prim}}t^2)$ on this
short chart. Thus all positive jets of $q^Z-q^0$ through order eight are
$O(C_LM^{d_{\rm prim}}t^2)$ on the guard. Apply the finite product and
logarithm chain rules to $q^Z_x(q^Z_o)^{-1}$. In a first jet, the leading
tangent of the common anchor cancels and leaves exactly the row difference
estimated in~\eqref{appF:eq:weight-ratios}; each noise or nonlinear
correction is $O(C_LM^{d_{\rm prim}}t^2)$, and each higher jet has at least two
normalized directions. This proves~\eqref{appF:eq:map-jets} after division by
the old scale. It is the statement with retained fluctuation that the proof
of \Rcite{Lemma~5.5} uses (claim~\ref{hyp:fluctuation}).

Finally $U=e^{\mu_o+gZ_o}$ has modulus one, and its differentiated factors
contain a jet of $\mu_o$, which gives~\eqref{appF:eq:U-jets}. Choose $c$ so
that $Cc<1/8$, then $l$ so that $C/l<1/8$, and then $H$ so that the remaining
error is below $1/8$. This proves the last assertion.
\end{proof}

\begin{lemma}[The segment from alignment]\label{appF:lem:segment}
For every guarded configuration of a short record, the path
\begin{equation}
 q_x(v)=e^{vA^Z_x}q^Z_o,\qquad0\le v\le1,
 \label{appF:eq:segment}
\end{equation}
stays in $\mathcal D_{X,j}$ and on the plateau of the old smooth graph
cutoff.
\end{lemma}

\begin{proof}
Choose $l$ after the universal $C$ in~\eqref{appF:eq:edge-prediction}, and
then $H$, so that the predicted old edges are shorter than $t/32$. Decrease
the guard constant $c$ if needed so that $g\max|Z|\le t/64$. Then each guarded
edge is shorter than $t/16$; by~\eqref{appF:eq:scale-ratios} this choice is
uniform in the precise coupling. The common radius $R_X$ is less than $1/10$
for large $H$. On this ball the singular values of the exponential
differential are $1$ and $\sin|A|/|A|$, so its inverse has norm at most
$R_X/\sin R_X$. The ball is geodesically convex, and the geodesic distance
between two of its points is at most $(1+CR_X^2)$ times their chord.
Integrating the inverse differential along that geodesic gives
$|A^Z_x-A^Z_y|\le2|q^Z_x-q^Z_y|$. The exponential differential has norm at
most one, so
\[
 |q_x(v)-q_y(v)|=\bigl|e^{vA^Z_x}-e^{vA^Z_y}\bigr|\le v|A^Z_x-A^Z_y|<t/8 .
\]
Every graph chord stays below $t/2$, where the old graph cutoff equals one,
and hence below $4t$. This proves the assertion along the whole segment.
The common chart uses the whole output ball, and the source anchor enters
only as a read of the record, without a chord predicate.
\end{proof}

\subsection{Proof of the vector transfer}\label{appF:sec:vector}

For a normalized short record the vector transfer is the
operator~\eqref{src:eq:transfer},
\[
 \mathbb T_l\widehat F_X(V)=\E_{C_s}\bigl[\chi_X(q^Z)\widehat F_X(q^Z)\bigr].
\]
Here $\chi_X$ is the old smooth graph preparation, equal to one through $t/2$ and zero from $2t$,
extended by zero inside the domain through $4t$. Compact principal-chart
profiles prescribed by the preparation are kept; they equal one on the
guard. Field derivatives are taken on the output graph extension only.

\begin{lemma}[Short records]\label{appF:lem:short}
For $s_X\le l^{1/4}$,
\begin{equation}
 [\mathbb T_l\widehat F_X]^{\rm vec}_{k,j-1}\le\bigl(C_k/l+o_H(1)\bigr)[\widehat F_X]^{\rm vec}_{k,j},
 \label{appF:eq:short-bound}
\end{equation}
with $C_k$ fixed before $L$. The same bound holds through seven derivatives
for a difference of functions that vanish at alignment.
\end{lemma}

\begin{proof}
First insert the guard~\eqref{appF:eq:guard} into~\eqref{src:eq:transfer};
the complement is estimated in Lemma~\ref{appF:lem:complement}. Along the
segment~\eqref{appF:eq:segment} the left Lie velocity is exactly $A^Z_x$,
since $A^Z_x$ commutes with its exponential. The segment starts at the
aligned configuration, where $\widehat F_X$ vanishes, and stays in the graph
domain by Lemma~\ref{appF:lem:segment}. Hence
\[
 |\widehat F_X(q^Z)|\le[\widehat F_X]^{\rm vec}_{1,j}\,\|A^Z\|_{o,t}.
\]
Integrating~\eqref{appF:eq:value-map} keeps the fluctuation contribution
$C_LM^{d_{\rm prim}}/p=o_H(1)$ of~\eqref{appF:eq:mean-noise}: the expectation
of $b_X$ enters, not its supremum on the guard.

For a positive field order $r\le k$ write
$\widehat F_X(q^Z)=f(A^Z)\,U\,V_O$ and use the finite partition chain rule. A
term containing only first map jets has at least one and at most $k$ factors
$C/l+o_H(1)$, and once this gain is below one such a term is bounded by a
constant times the gain. A term with a higher map jet contains a factor
$o_H(1)$. Terms that differentiate $U$ contain that factor
by~\eqref{appF:eq:U-jets}, and terms that differentiate $V_O$ contain $t'$.
Lemma~\ref{appF:lem:anchor} bounds all required jets of $f$ by a universal
multiple of the input norm. Only the fixed Bell and product coefficients of
order $r$ occur, independently of the number of sites. This proves the
guarded version of~\eqref{appF:eq:short-bound}. The guard depends on $Z$ only,
so it is constant under field derivatives. For an input difference repeat
the proof with $k=7$, using seven input derivatives only.
\end{proof}

\begin{lemma}[Guard complement]\label{appF:lem:complement}
For every record, the complement of its Gaussian guard contributes, through
the required field order, at most
\begin{equation}
 C_Lg^{-d_{\rm prim}}M^{d_{\rm prim}}p^{d_{\rm prim}}(1+s_X)^{d_{\rm prim}}
 e^{-c_Lp^2}\,[F_X]^{\rm vec}_{k,j}.
 \label{appF:eq:complement}
\end{equation}
The marked version uses the absolute replacement norm or the map
discrepancy. After the old load weight, this is summably $o_H(1)$, also for
high loads.
\end{lemma}

\begin{proof}
The read set has at most $C_LM^{d_{\rm prim}}(1+s_X)^{d_{\rm prim}}$
coordinates by~\eqref{appF:eq:guard-reads}. The complement of
the guard is covered by the events $|Z_x|>cp/2$, $x\in I_X$, each of
probability at most $C_Le^{-c_Lp^2}$ by the bounded covariance; this needs no
independence of the coordinates.

The globally smooth extension by zero $\chi_XF_X$ has fixed jets bounded by
the input norm times a polynomial: at most $k$ cutoff profiles are
differentiated, their factors $t^{-1}$ are paired with normalized
directions, and the distance weights cost a fixed power of $M$ and $1+s_X$.
The window formula~\eqref{appF:eq:windows} and the smooth chart formulas
bound the composed map jets in the same way. A parameter derivative can
produce a factor $Z$ from the differentiation of $gZ$; the result is
dominated by a Gaussian polynomial of fixed degree. If a retained physical
mask is used, all its arguments are held fixed by the common transport of
\Rcite{eq.~(5.28)}; the inverse exponential differential is bounded on its
compact protector, which gives the same polynomial estimate with at most a
fixed further negative power of $g$. The mean and covariance bounds needed here
are Lemma~\ref{appF:lem:prediction}.

For each coordinate failure apply Lemma~\ref{lem:R-joint}, with the absolute
input envelope as an ordinary bounded factor, the event as its only failure
factor, and the derivative polynomial as the single score. Gaussian marginal
moments bound the $L^4$ norm of the score by the prefactor
of~\eqref{appF:eq:complement}, and the half rarity exponent of that lemma is
absorbed by decreasing $c_L$. Summing over the coordinates
proves~\eqref{appF:eq:complement}. An absolute marked replacement has the
same bound.

Choose $P_0$, after the fixed degrees, so that
$p^2\gg\log(g^{-1})+\log(M+p)$ and $M^{d_{\rm prim}}/p\to0$; both follow from
$P_0\ge2d_{\rm prim}+2$. Every fixed negative power of $g$ and every
mesoscopic polynomial is then paid by half of the remaining exponent $p^2$,
and the factor $(1+s_X)^{d_{\rm prim}}$ is paid by a fixed spare part of
$e^{As_X}$.
Thus arbitrarily large loads keep the summability.
\end{proof}

\begin{lemma}[High loads]\label{appF:lem:high}
For all loads, including winding records and records that do not vanish at
alignment, the guarded direct composition obeys
\begin{equation}
 [\mathbb T_lF_X]^{\rm vec}_{k,j-1}\le\bigl\{C_k+o_H(1)\bigr\}(1+s_X)^{d_k}[F_X]^{\rm vec}_{k,j}
 +\text{the complement bound~\eqref{appF:eq:complement}}.
 \label{appF:eq:high-direct}
\end{equation}
The leading constant $C_k$ and the power $d_k$ are fixed before $L$, and the
leading term carries no power of $M$.
\end{lemma}

\begin{proof}
Use a separate local spin chart at each read, instead of a common logarithm
relative to $q_o$. On the guard the old graph cutoffs are on their plateau,
by~\eqref{appF:eq:edge-prediction} and the noise bound used above. All load
powers in the local row and cutoff formulas are bounded by a fixed degree
determined by the order-$k$ product and chain rules before $L$, and $d_k$ is
chosen before $L$ to bound the resulting load polynomial; the common
primitive maximum $d_{\rm prim}$ contains it. The first spin tangent,
written as a left velocity at $q^Z_x$, has the leading row $P(x,Y)$ acting on
the coarse tangent directions; frame changes across its local stencil and all
nonlinear corrections carry an extra factor $t$, by the local Taylor argument
of Lemma~\ref{appF:lem:prediction}. With $r=\dist(x,o)$, the absolute row
bound gives
\begin{equation}
 \frac{|\partial q^Z_x|}{t(1+r)^8}
 \le C\frac{t'}t\frac{(1+r/l)^8}{(1+r)^8}+C_LM^{d_{\rm prim}}t(1+s_X)^{d_k}.
 \label{appF:eq:absolute-row}
\end{equation}
To verify the weight factor, write
$1+\dist(Y,O)\le C(1+r/l)(1+\dist(Y,x)/l)$ and use the fixed eighth moment of
the absolute row in~\eqref{appF:eq:P-rows}. The first term
of~\eqref{appF:eq:absolute-row} is bounded uniformly in $M$, $l$ and $r$. A
higher output jet has at least two normalized directions, and division by
one old direction scale gives $C_LM^{d_{\rm prim}}t(1+s_X)^{d_k}$. For
instance, the numerator of its distance weight is $t'^h(1+r/l)^{8h}$, so
after division by $t(1+r)^8$ the additional powers of $r\le CM(1+s_X)$ are a
fixed load polynomial times a fixed power of $M$, multiplied by $t^{h-1}$.

Choose $H$ so that $C_LM^{d_{\rm prim}}t\le1$ uniformly in $j$, after $l$ is
fixed. The finite intrinsic chain rule then
proves~\eqref{appF:eq:high-direct}, and the value uses only the supremum of
the input. The fixed leading row constant, rather than a bound
$C_LM^{d_{\rm prim}}$ for that row, is essential here. On graphs of arbitrary
length the polynomial of the higher jets is kept in $s_X$ and paid by the
old load exponential. The argument applies also when the graph or its
provenance winds.
\end{proof}

\begin{lemma}[Projection and winding]\label{appF:lem:projection}
The projected record is assigned the source anchor $O=[o]$. For both
geometries one can choose the projected loads so that
\begin{equation}
 4s_X/l\le s'_X\le D_*(1+s_X/l),
 \label{appF:eq:projection}
\end{equation}
with $D_*\ge4$ fixed before $L$, including the required outgoing graph
neighborhoods. Winding records project to winding records, and on the
periods of the scope every record of load at most $l^{1/4}$ is short, so all
winding records have load above $l^{1/4}$.
\end{lemma}

\begin{proof}
For ordinary steps~\eqref{appF:eq:projection} is \Rcite{eq.~(5.4)}. For the
inclined cells the projection is $x\mapsto O_\pm^T(x-c)/l$ followed by the
cell phase. Since $\|O_\pm^Tr\|_1\le\frac75\|r\|_1$ and every center offset
is bounded, partition the old connecting walk into pieces of length
comparable with $lM'$; each piece projects into one cube of radius $M'$, and
their number is at most $C(1+Ms_X/(lM'))\le C(1+s_X/l)$. The old cubes of
radius $M$, the inverse windows and the fixed additional neighborhoods fit
into a fixed enlargement of these cubes. This proves the upper bound
in~\eqref{appF:eq:projection}; unused load is kept to impose the lower bound.

The projection preserves winding quantitatively. For the Euclidean period
length $n_{j-1}=n_j/l$, and for the lattice $\ell^1$ metric the inclination
gives $n_{j-1}\le\frac75n_j/l$. If an old winding record has
$s_X\ge c_*n_j/M_j$, then, using $M\le2M'$,
\[
 s'_X\ge\frac{4c_*n_j}{lM_j}\ge\frac{20c_*n_{j-1}}{7M_j}
 \ge\frac{10c_*n_{j-1}}{7M'}>\frac{c_*n_{j-1}}{M'},
\]
so its load and its lifted provenance keep the winding status.

On the periods of the scope, every record of load at most $l^{1/4}$ has an
injective lift, and so does the required outgoing ball with its stencils;
quantitatively $n_{j-1}\ge C_{\rm ball}M'$, with $C_{\rm ball}$ fixed for the
ball radius before $L$. For R's ordinary periods both conditions follow from
$M_j/M_0\le2^j$ and $m\ge C_{\rm adm}M_0$, which give
\[
 \frac{mL^j}{M_j}\ge C_{\rm adm}\Bigl(\frac L2\Bigr)^j ;
\]
this exceeds the threshold of shortness required here at every step
$j\ge1$ once $C_{\rm adm}$ is large, and
$mL^{j-1}/M'\ge C_{\rm adm}(L/2)^{j-1}$ pays the outgoing ball. For the
compatible inclined periods we impose the corresponding admission
$c_*n_j/M_j>l^{1/4}$, with $n_j$ their shortest fine period; the listed
periods satisfy it by the same inequality (Appendix~\ref{app:periods},
Lemma~\ref{appC:lem:admission}), with the metric factor $5/7$ absorbed into
$C_{\rm adm}$. Consequently every winding record lies in the high-load
sector, where Lemma~\ref{appF:lem:high} applies to them directly, and they
keep their original long derivation.
Folding a scalar kernel does not increase a weighted row bound on the
quotient: sum its absolute images on the full lattice, and use that the
quotient distance is at most each lifted distance (Lemma~\ref{lem:folding}).
The same holds for fine differences. Thus the row bounds above hold
uniformly on these periods.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:vector-transfer}(i) and~(ii)]
\emph{Short records.} For $s_X\le l^{1/4}$,~\eqref{appF:eq:projection}
bounds the output load by $2D_*$, independently of $l$, so its weight costs
at most $e^{2BD_*}$. Apply Lemma~\ref{appF:lem:short}.

\emph{High loads.} For $s_X>l^{1/4}$ choose $L$ so that $BD_*/l<A/4$. The
spare old exponent and Lemma~\ref{appF:lem:high} give
\[
 e^{Bs'_X-As_X}(1+s_X)^{d_k}\le e^{BD_*}(1+s_X)^{d_k}e^{-3As_X/4}
 \le C_{B,k}e^{-As_X/2},
\]
so the high-load part is at most
$C_{B,k}e^{-Al^{1/4}/2}\le C_{B,k}/l$, with constants fixed before $L$. The
guard complements have the summable cost $o_H(1)$ of
Lemma~\ref{appF:lem:complement}.

\emph{Anchor count.} Over each coarse source anchor there are exactly $l^2$
old anchors: for ordinary blocks this is their number of sites, and for the
inclined cells it is the index count of \Ccite{Lemma~4.1}. Each degree-one
term gains exactly $2/l^2$ at source radius two, so the sum over the anchors
of a block has the factor
\begin{equation}
 l^2\cdot\frac2{l^2}=2 .
 \label{appF:eq:area-count}
\end{equation}
The Cartesian conversion, this factor two and the bounded price of the short
output loads are absorbed into $C_B$, all before $L$ is chosen. The
nonnegative anchored sums of~\eqref{appF:eq:vec-norms}
prove~\eqref{src:eq:vector-contraction}, and finite truncations pass to full
lists by their absolute majorants. This proves~(i).

\emph{Output alignment.} Let $a'_X$ be the aligned value of $\mathbb T_l\widehat F_X$.
The integral is properly covariant: the covariance $C_s\otimes I_3$ is scalar
in the three colors, the radial Gaussian guard is rotation invariant, and
simultaneous proper frame changes conjugate every quaternion chart by the
same rotation (Lemma~\ref{lem:proper-frame}). On a constant field $V$ every
affine residual vanishes, so $F^0=0$ and $\mu=0$ exactly, including the
numerical windows; the relative value on the guard then has only the noise
bound $b_X(Z)$. Therefore, for short records,
\begin{equation}
 |a'_X|\le\bigl\{C_LM^{d_{\rm prim}}/p+o_H(1)\bigr\}[\widehat F_X]^{\rm vec}_{8,j}.
 \label{appF:eq:output-aligned}
\end{equation}
The normalized jets of $V_O$ are universally bounded, so the subtraction of
$a'_XV_O$ is small after the same counting. Aligned constants of high-load
outputs, if subtracted, use the direct value bound and the spare load
exponential; winding outputs may instead be left unnormalized, as the class
allows. This proves~(ii). It concerns the per-record projection only; the
bulk scalar $c_j$ is constructed in Lemma~\ref{lem:source-normalization}.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:vector-transfer}(iii)]
Telescope the difference into $\mathbb T_{l,2}(\widehat G_2-\widehat G_1)$ and
the change of map applied to $\widehat G_1$. The first term is bounded by
part~(i) at $k=7$, with seven jets of the changed input.

\emph{Interpolation.} For the second term interpolate $\mu_v$ and $g_v$
linearly, and interpolate the two positive spatial marginal covariance
matrices $C_v$ linearly on the common complete read union, with full
covariance $\Sigma_v=C_v\otimes I_3$; they remain uniformly elliptic. The free
row and history differences are given by \Rcite{Lemma~4.1} for purely
ordinary histories and by \Ccite{Prop.~4.3} for a common next ordinary
observation in the enlarged scalar family. For the inclined first step both
free histories are empty and the inclined cells are common, so $\eps_h=0$.
Window differences use the resolvent identity of
Lemma~\ref{appF:lem:prediction}, and the finite smooth formulas for $F^0$
keep these differences through their integral chain rule. Thus, with a fixed
polynomial in $M$ and $1+s_X$,
\[
 |D^r\dot\mu_v|\le C_L\operatorname{poly}(M,1+s_X)\,t\,\mathfrak d_j\quad(r\le7),\qquad
 |\dot g_v|\le Cg\,|\lambda_j|/H_j,\qquad
 \|\dot C_v\|\le C_L\operatorname{poly}(M)\,\mathfrak d_j .
\]
At fixed empty statuses the mean and the covariance depend on the scalar
history, not on the precise coupling or on the old source-free shape data;
the dependence of the spin map on the precise coupling is the displayed
dependence of $g$. Adding the nonnegative $u_j$ to $\mathfrak d_j$ only enlarges the
estimate, and the reference thresholds are fixed. For short records the first
tangents of the interpolated means are convex combinations of the two rows
$P$, with the same uniform bounds, and their nonlinear remainders still start
quadratically. Hence the guarded configurations and their interpolations stay
strictly inside the cutoff plateau and the domain through $4t$, by the edge
and segment arguments above. For high loads use the globally smooth extension
by zero $\chi_XF_X$ and its local graph charts.

\emph{Differentiation of the expectation.} The derivative in $v$ of the
interpolated Gaussian expectation is the expectation of the map derivative of
$\chi_X(q^v)\widehat F_X(q^v)$ plus that integrand times the score
of~\eqref{tool:eq:cov-score},
\begin{equation}
 S_v=\tfrac12\Bigl\{Z^*\bigl[(C_v^{-1}\dot C_vC_v^{-1})\otimes I_3\bigr]Z
 -3\Tr\bigl(C_v^{-1}\dot C_v\bigr)\Bigr\}.
 \label{appF:eq:covariance-score}
\end{equation}
On the guard $g_v|Z|\le Ct$, so normalized jets of the map parameters cost at
most $C_L\operatorname{poly}(M,1+s_X)\,\mathfrak d_j$. Seven field derivatives of a
term with this parameter insertion need at most eight input derivatives: the
largest term is $D^8F_X$ applied to seven field velocities and one parameter
velocity, and the other partitions of the chain rule use fewer. On the
complement the absolute replacement argument of
Lemma~\ref{appF:lem:complement} applies, and its rare-event reserve pays
every fixed score loss. The trace in~\eqref{appF:eq:covariance-score} costs
$C_L|I_X|$, and its quadratic part has $L^q$ norm at most
$C_{L,q}\operatorname{poly}(M,1+s_X)\,\mathfrak d_j$, by Gaussian moments and
Minkowski's inequality. Since $C_v$ does not depend on the output field,
field derivatives of this score vanish. Integrating in $v$, paying the fixed load
polynomial from $e^{As_X-Bs'_X}$ and using~\eqref{appF:eq:area-count} gives
the second term of~\eqref{src:eq:vector-comparison}. If $\mathfrak d_j\ge1$, the two
endpoint norm bounds suffice, with the same enlarged polynomial.

\emph{Projection.} The aligned projection is a universal bounded linear
functional at constant output spins, followed by multiplication by $V_O$. For
an input difference its extracted scalar has the small
bound~\eqref{appF:eq:output-aligned}, and for a map change the eighth-jet
estimate above bounds its absolute difference. Thus it preserves both terms
of~\eqref{src:eq:vector-comparison}. Since $I-\mathcal A_j$ has a universally
bounded norm, the bound with raw right-hand norms follows, with $C'_B$ fixed
before $L$. All telescoping bounds use the difference function itself. This
proves~(iii).
\end{proof}

\paragraph{Order of constants.}
The constants are chosen in the order of Appendix~\ref{app:constants}, which
lists the conditions of this section: $L$ is chosen for the small predicted
edge bound of Lemma~\ref{appF:lem:segment}, for $BD_*/L<A/4$ and for the
strict contraction $C_B/l<1$, and the window radii are fixed at this $L$.
The constant $C_B$ is determined before $L$ by $k$, $B$, $A$, the shapes of
the profiles, the finitely many row moments and their scalar constants, the
inclination distortion $7/5$, the constants of the product and chain rules,
and $D_*$. The primitive powers in the chart, read, complement and
discrepancy bounds are among those bounded by $d_{\rm prim}$. The final
threshold on $H$ makes $M^{d_{\rm prim}}/p$, $C_LM^{d_{\rm prim}}t$,
$C_Le^{-c_LM}/t$ and the reserved Gaussian complement bounds small,
uniformly in $j$. Thus $C_B$ precedes $L$, and every constant $C_L$ in a
contraction error multiplies a quantity that is made small after $L$ is
fixed. The comparison term
$C_L\operatorname{poly}(M,p)\,\mathfrak d_j$ is kept as forcing.

\subsection{Connected sums and reassembly}\label{appF:sec:reassembly}

An \emph{ordinary correction} is a source-free prepared factor of R other
than the exceptional ones; by \Rcite{Lemma~5.3} its hit sum is at most
$\Upsilon_jg$, with $\Upsilon_j$ as in~\eqref{src:eq:upsilon}.

\begin{lemma}[Trees with two retained orders]\label{src:lem:trees}
In the connected expansion of the step, the connected source lists with two
old regular source uses have summed norm at most $\Upsilon_jR_j^2$, and the
lists with one old regular source use and at least one ordinary correction
have summed norm at most $\Upsilon_jR_jg$. These bounds hold through eight
field jets, and through seven for one marked replacement with its
discrepancy retained, and they include the nonlinear parts
$e^{G_X}-1-G_X$.
\end{lemma}

\begin{lemma}[Exact recorded reassembly]\label{src:lem:reassembly}
Before the linear sources are normalized, the step maps a density of the
source-extended class exactly to the raw density~\eqref{src:eq:raw-density},
where $e^{v'|\Lambda'|}e^{X'_0}\Xi'_{\rm raw}(\cdot;0)$ is the source-free
output of the step, every $U_i$ has positive source degree and contains its
anchor in every monomial, and every covering label has a nonempty output
inventory. Fix a support exponent $E_*\ge A$ before $L$. There is
$\varrho_{\rm iso}=C_*/l+o_H(1)$, with $C_*$ fixed before $L$, such that at raw
radius two
\begin{align}
 \|U\|_{8,j-1,E_*;2}&\le\varrho_{\rm iso}R_j+\Upsilon_j(g+R_j^2+R_jg)+g^2,
 \label{src:eq:raw-regular}\\
 \|U_2-U_1\|_{7,j-1,E_*;2}&\le\varrho_{\rm iso}R_j\,x+\Upsilon_j(R_j^2+R_jg)\,x
 +g^2y+\Upsilon_j(R_j+g+g^2)\,\mathfrak d_j,
 \label{src:eq:raw-difference}
\end{align}
where $x$ and $y$ are the normalized input discrepancies~\eqref{src:eq:xy}.
With $\Sigma_j=\Upsilon_jg^{-d}e^{-c_Lp_j^{3/10}}$, for a fixed $d$ and some
$c_L>0$, the whole seeded covering list, including its zero-degree owners,
obeys
\begin{equation}
\begin{gathered}
 \|k^{0,{\rm raw}}\|_{j-1,E_*}+\|k^{{\rm src},{\rm raw}}\|_{j-1,E_*;2}\le\Sigma_j,\\
 \|\Delta k^{0,{\rm raw}}\|_{j-1,E_*}\le\Sigma_j\Upsilon_j\mathfrak d_j,
 \qquad
 \|\Delta k^{{\rm src},{\rm raw}}\|_{j-1,E_*;2}\le\Sigma_j(x+y+\Upsilon_j\mathfrak d_j).
\end{gathered}
 \label{src:eq:seeded-price}
\end{equation}
These bounds remain valid after the source-free canonical, scalar and error
resets of the step.
\end{lemma}

In the proofs we substitute the fine sources by
$z_x=\widetilde\zeta_{[x]}/l^2$, and estimate the raw output at radius two in
$\widetilde\zeta$. The leading exponent splits exactly
by~\eqref{src:eq:leading}. Its last term is prepared by the remote letters
and the decorated compulsory cores of Section~\ref{appF:sec:classes}; old
regular source functions and old source covering labels keep their
coefficient envelopes; the source-free preparation, the Gaussian means and
the covariances are those of degree zero. The support exponent $E_*$ of
Lemma~\ref{src:lem:reassembly} is taken large enough for the finitely many
projection, connected-sum, mask and winding operations below; their fixed
load dilations are included in $E_*$.
Proposition~\ref{prop:source-envelopes}(iii) and \Rcite{Lemma~5.3} supply,
at these exponents, support-hit sums at most $\Upsilon_jR$ for old regular
source letters and at most $\Upsilon_jg$ for ordinary corrections, where
$R=R_j$; the new remote source letters are of order $g\Upsilon_j$, and the
exceptional factors keep their own reserves.

\begin{proof}[Proof of Lemma~\ref{src:lem:trees}]
\emph{The tree bound.} We use the tree condition of \Rcite{eq.~(5.29)}:
majorants $a_i$ on supports $P_i$ of size at most $C_LM^2s_i$ satisfy
$\sup_x\sum_{i:\,x\in P_i}e^{(B+2)s_i}a_i\le\eta_{\rm tree}$, and
$C_LM^2\eta_{\rm tree}\le1/4$. Then the descendants above a root of load $s$
have total weight at most $e^s$, also when every descendant $i$ is
weighted by $a_ie^{Bs_i}$. This is Lemma~\ref{tool:lem:trees}(i) with
$A'=B$, the toolkit form of Lemma~\ref{lem:forest}.

\emph{Inflation.} Choose $Q_j=C'_L(1+M+p)^{d'}$ so large that the envelopes
of old regular source uses divided by $RQ_j$, together with the ordinary
corrections divided by $gQ_j$, have combined hit sum less than
$(16C_LM^2)^{-1}$. This is possible because of the hit sums recalled above:
take the power $d'$ larger by a fixed amount, and $C'_L$ larger as needed.
All uninflated categories keep a strict remaining allowance, by their
exceptional reserves and the source-free preparation. For fixed $L$ and
$P_0$, $RQ_j\to0$ and $gQ_j\to0$, so both are below one for large $H$, and
the tree estimate holds for the inflated majorants. De-inflating a tree with
$n_G$ old source uses and $n_O$ ordinary uses returns the factor
$(RQ_j)^{n_G}(gQ_j)^{n_O}$. If $n_G\ge2$ it keeps $R^2Q_j^2$, and if
$n_G,n_O\ge1$ it keeps $RgQ_j^2$; the factor $Q_j^2$ is absorbed in the
polynomial $\Upsilon_j$.

\emph{Exponentials.} For one exponential of $G_X$, use its value envelope
$r_X$ separately from its jet polynomial. The partition chain rule of
Lemma~\ref{lem:coefficient-algebra}(iii) gives
\[
 \|e^{G_X}-1-G_X\|_{k;2}\le C_k\Upsilon_j(1+s_X)^dr_X^2,
\]
because its value series begins with $G_X^2$, a term with one jet contains
$e^{G_X}-1$, and every other partition of the derivatives contains at least
two factors $G_X$. This gives the same two retained orders.

\emph{One mark.} A difference of products telescopes with exactly one
absolute replacement. Mark that vertex before the tree sum and factor its
discrepancy out. An input mark on an old regular source is bounded by $R$
times its normalized discrepancy, and a map mark has the envelope of
Section~\ref{appF:sec:classes}. All other weights obey the uniform bounds
along the interpolation, also at zeros of an original factor, so the same
inflated estimate keeps the small marked orders. Gaussian products use the
coefficientwise extension of Lemmas~\ref{lem:R-joint}
and~\ref{lem:R-reserve} in
Proposition~\ref{prop:source-envelopes}(ii), which estimates overlapping
Gaussian expectations jointly.

\emph{A mark away from the hit.} Let the prescribed output hit be $x$, and
suppose the marked vertex does not contain it. In the inflated tree let
$b_i$ be the unmarked weights and $d_i$ the absolute marked weights after
the discrepancy is factored out. Absorb the requested support exponent in
these weights, and let their hit allowances at exponent $2s_i$ be $\eta_{\rm tree}$
and $\kappa_*$. Joins use unions of the enlarged complete supports, so a hit
belongs to a constituent; we overcount by rooting at any constituent that
contains $x$. Let $T_i\le e^{s_i}$ be the unmarked descendant sum of $i$. The
exponential of the unordered children gives the descendant sum with exactly
one mark as $T_ih_i$, where $h\le t+Kh$ componentwise, with
\[
 K_{i\beta}=\one_{\{P_i\cap P_\beta\ne\varnothing\}}\,b_\beta T_\beta,
 \qquad t_i=\sum_{m:\,P_m\cap P_i\ne\varnothing}d_mT_m .
\]
Since $s_\beta e^{s_\beta}\le e^{2s_\beta}$,
\[
 \sum_\beta K_{i\beta}s_\beta\le C_LM^2\eta_{\rm tree}s_i\le s_i/4,\qquad
 t_i\le C_LM^2\kappa_*s_i .
\]
If $h_\beta\le\frac43C_LM^2\kappa_*s_\beta$ for all children, then
$h_i\le C_LM^2\kappa_*s_i+\frac13C_LM^2\kappa_*s_i$; so induction at finite
depth gives $h_i\le\frac43C_LM^2\kappa_*s_i$, and monotone convergence removes
the restriction on the depth. Summing only over roots at the fixed hit,
\[
 \sup_x\sum_{i:\,x\in P_i}b_iT_ih_i\le\tfrac43C_LM^2\eta_{\rm tree}\kappa_*\le\kappa_* .
\]
The case of a marked root is at most $\kappa_*$, so the total is at most
$2\kappa_*$. Extra fixed load powers use the reserved exponent. The argument
sums roots at $x$ only, rather than all marked roots in the volume, and it
also
bounds anchored sums, because each source anchor lies in its complete
support.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{src:lem:reassembly}]
The proof has eight steps. We consider finite selections first.

\emph{Step 1: components.} Include each original degree-zero factor on its
original support and each added positive-degree letter on its own complete
support. A core is prepared as $B_c[1+\chi_{\rm new}(E_c-1)]$, with $B_c$ used
once. A new covering copy of positive degree has zero constant coefficient
and keeps the old nonempty inventory. Group the selected factors by the
intersections of their complete projected supports, keeping all original
internal compatibilities and inventory predicates. Each disjoint component
integrates separately by the complete-marginal statement
\Rcite{Lemma~C.2}; this applies to the added reads because every mean,
window and absence query is part of the support (Lemma~\ref{appF:lem:geometry}).
Field jets use a local root in each component. The union of its complete
records and joins has diameter $C_LMs_{\mathcal C}$, so changes of the
anchors of its constituents cost the polynomial of
Lemma~\ref{appF:lem:remote}. Undifferentiated components use
Lemma~\ref{lem:R-joint} with $S=1$; at most eight components, nine with one
mark, need a differentiated bound, and their combined cost is a single load
polynomial. Thus factoring disconnected components introduces neither a
constant per undifferentiated component nor a common-root direction without
its joining load. Sources are identified by absolute convolution, which
cannot increase the majorant.

\emph{Step 2: optional output-empty components.} The graph of an
output-empty component may be required to be good: if it contained a bad
edge, the unique covering owner of that edge would meet it and join the
component. It therefore has the smooth graph extension of
Proposition~\ref{prop:source-envelopes}(ii). We take the Mayer logarithm of
these optional output-empty components only. Its connected coefficients are
bounded by spanning trees, by Penrose's partition scheme~\cite{Penrose67}
(Lemma~\ref{tool:lem:trees}(ii)--(iii)); repeated labels are numbered
vertices before division by their factorial. Hence
Lemma~\ref{src:lem:trees} controls the logarithm as well.

\emph{Step 3: reassembly.} For a fixed family of seeded components, the
allowed background excludes exactly the Mayer terms that meet the family.
Factor out the unrestricted background exponential, open each excluded term
once with the opposite sign, and join it to the seeded family that it meets.
All new components still have a nonempty output inventory. This is the
bijective reassembly behind \Rcite{eq.~(5.30)}, now in the absolute
coefficient algebra, and it gives~\eqref{src:eq:raw-density}. Singleton
transfers inherit their anchors. Every other term is split among the
distinct source sites of its monomial, with nonnegative weights summing to
one. Splitting by the source-site multiset keeps whole Cartesian tensors
covariant and produces no factor growing with the source degree.

\emph{Step 4: isolated transfers.} The isolated transfer of an old degree-one
source is Lemma~\ref{lem:vector-transfer}. For degree $a\ge2$, the direct
composition in local spin charts has a leading constant fixed before $L$,
from the bounded absolute prediction row (Lemma~\ref{appF:lem:high}), and the
higher map jets have the small bound $tM^{d_{\rm prim}}$; the unused old load
exponential pays the fixed load polynomial. There are $l^2$ old anchors over
a new source anchor, and
\[
 l^2\Bigl(\frac2{l^2}\Bigr)^a\le\frac4{l^2}\qquad(a\ge2).
\]
Thus all isolated degrees obey the bound $\varrho_{\rm iso}R$ and the first
term of~\eqref{src:eq:raw-difference}, with the difference $Rx$ of the
inputs. A changed map on an unchanged function uses its eighth input jet and
costs $\Upsilon_jR\mathfrak d_j$ through seven derivatives.

\emph{Step 5: the other output-empty terms.} Every other ordinary connected
source term contains a new remote source letter, two old source uses, or
one old source use with an ordinary correction. Their summed costs are
$\Upsilon_jg$, $\Upsilon_jR^2$ and $\Upsilon_jRg$ respectively, by
Lemma~\ref{src:lem:trees} with one mark. Core decorations, old source
covering uses, failures and long-chain corrections keep the reserves of
Proposition~\ref{prop:source-envelopes}. In an output-empty component these
reserves give any fixed power of $g$; we take the power two after all losses
and absorb its coefficient into the choice of $H$. A mark on an old source
covering label is measured by $wy$ and always meets an input core, so the
same accuracy is available for its replacement. This
proves~\eqref{src:eq:raw-regular} and~\eqref{src:eq:raw-difference}; the
parameter factor of the latter is verified in Lemma~\ref{src:lem:fine-source}.

\emph{Step 6: seeded components.} A component with an output inventory has an
output seed and its compulsory reserve, and \Rcite{Lemma~5.3} keeps a
suppression stronger than $e^{-p^{3/10}}$ for this class. The decorations of
Lemma~\ref{appF:lem:core} cost at most $\exp(C_LM^2s_c)$ times a fixed jet
polynomial, and they are paid from the reserve $p^2s_c$ of the same core,
leaving a fixed fraction of it. The ordinary and source hit sums meet the
strict tree condition. Consequently the seeded bound keeps a factor
$e^{-c_Lp^{3/10}}$, with the fixed scores and mesoscopic losses displayed in
$\Sigma_j$. A mark uses $Rx$, $wy$ or the factored parameter discrepancy, and
no original weight is divided by. The same seeded reserve for the
original degree-zero owners is the output-inventory part of
\Rcite{Lemma~5.3}, with its absolute source-free mark. Hence it bounds the
whole seeded list in~\eqref{src:eq:seeded-price}, not only the newly
source-carrying owners.

\emph{Step 7: resets.} The degree-zero canonical, scalar and error resets are
exact identities with their original support prices, including the kinetic
reset \Rcite{eq.~(5.41)}. Their mask complements meet an existing covering
owner, as in Step~3. Their ordinary hit sum is $O(g\Upsilon_j)$: the raw
scalar and Hessian coefficients have envelopes
$\Upsilon_j(\delta_j+g^{4.6})(1+(t')^{-2})=o(g)$ by
\Rcite{eqs.~(5.39)--(5.42)}, since $\delta_j=H_j^{-2.05}$ and
$(t')^{-2}\le C_LH_j$; a clipped kinetic insertion has the bound $Ct'$ per
path, and an active masked square has the bound $C(t')^2$. Canonical mask
corrections are evaluated only where their old mask holds, with the positive
orders of \Rcite{eq.~(5.24)}. Thus the same strict tree allowance and the
seeded inflation preserve the full seeded price through these finitely many
resets, also with a source-free mark. A source-containing ordinary term paired
with one of these corrections keeps its old source order and a positive
ordinary order, and a seeded term keeps its compulsory reserve. Strengthened
supports keep the old compatibility inside the regrouped weight. No additive
volume scalar of positive source degree is extracted. Hence the bounds survive
the resets.

\emph{Step 8: full lists.} The tree majorants are exponential in the volume
on a finite period and locally summable in the bulk. They dominate the
identities for finite truncations, their derivatives and the absolute
coefficient sums, so dominated convergence proves the assertions for the
full lists.
\end{proof}

\subsection{Fine source forcing}\label{appF:sec:fine}

The precise coupling enters the marked bounds of
Lemmas~\ref{lem:vector-transfer} and~\ref{src:lem:reassembly} only through
$\mathfrak d_j$. The forcing $C_LH_j^{-b_*}|\lambda|$ of~\eqref{eq:R-shape}
would not suffice in Section~\ref{sec:trajectories}, where the source
forcing is summed over all layers. The next lemma derives the factor
$|\lambda_j|/H_j$ in every source channel, as Lemma~\ref{lem:fine-forcing}
does in the source-free channels.

\begin{lemma}[Fine source forcing]\label{src:lem:fine-source}
In the parameter terms of~\eqref{src:eq:raw-difference},
\eqref{src:eq:seeded-price} and~\eqref{src:eq:vector-comparison}, a change
$\lambda_j=b_{2,j}-b_{1,j}$ of the precise coupling enters only through the
relative factor $|\lambda_j|/H_j$, multiplied by the order of the channel
and a fixed polynomial in $M_j$ and $p_j$. Thus these parameter terms are
$\Upsilon_j(R_j+g+g^2)\mathfrak d_j$, $\Sigma_j\Upsilon_j\mathfrak d_j$ and
$C_L\operatorname{poly}(M_j,p_j)\,\mathfrak d_j\|\widehat G_1\|_{8,j,A;1}$,
respectively, with $\mathfrak d_j=u_j+\eps_h+|\lambda_j|/H_j$
as in~\eqref{src:eq:eta}.
\end{lemma}

\begin{proof}[Proof of Lemma~\ref{src:lem:fine-source}]
At common reference scales all geometric tests are fixed, and the
precise coupling enters only through explicit powers of $b$ and through
$g$ (claim~\ref{hyp:coupling}); free histories enter only through the
differences of the free data (claim~\ref{hyp:history}). In the admitted
band, with $\lambda=b_2-b_1$,
\begin{equation}
 \frac{|g_2-g_1|}g\le C\frac{|\lambda|}{H_j},\qquad
 \frac{|g_2^{-1}-g_1^{-1}|}{g^{-1}}\le C\frac{|\lambda|}{H_j},\qquad
 |b_2^{-1}-b_1^{-1}|\le C\frac{|\lambda|}{H_j^2}.
 \label{appF:eq:relative-b}
\end{equation}
We go through the channels; the proof has seven steps.

\emph{Step 1: source-free channels.} The source-free canonical map and its
kicks do not depend on the precise coupling, by \Rcite{Thm.~5.1}. Their
displayed prefactors $b$ and $b^{-1}$ have the relative changes
of~\eqref{appF:eq:relative-b}; the last one includes the kinetic increment
$\kappa/b$. For regular errors, \Rcite{eq.~(5.39)} keeps
$\Upsilon_j\delta_j(\eps_h+|\lambda|/H_j)$ and
$C_Lg^{4.5}(u_j+\eps_h+|\lambda|/H_j)$. The subsequent extraction and reset
estimates are the source-free content of Lemma~\ref{lem:fine-forcing}. For
covering weights, the marked reserve at fixed spins in \Rcite{Lemma~5.3}
keeps its discrepancy before the stronger seeded price is weakened.

\emph{Step 2: ordinary corrections.} The ordinary energy-row corrections are
bounded by $g\Upsilon_j$, since $bt^3=O(gp^3)$ and the powers of $p$ are
absorbed in $\Upsilon_j$: the row difference starts quadratically and is
multiplied by a linear row. On its cutoff, a parameter insertion of an angle
is $O(t\Upsilon_j|\lambda|/H_j)$, and changing the prefactor $b$ has the same
relative factor. Thus its marked size is $g\Upsilon_j|\lambda|/H_j$. Squares
of stationary residuals start at $bt^4=O(g^2p^4)$, are bounded by
$g^2\Upsilon_j$, and obey the same relative estimate. An old canonical term of
degree $n$ with prefactor $b^r$ has the envelope of \Rcite{eq.~(5.24)};
differentiating its prefactor or an angle supported on a cutoff preserves
$g^{n-2r}$ times $\Upsilon_j|\lambda|/H_j$. There are at most six field slots,
and fixed cutoff derivatives are paired with normalized directions, so they
do not change these orders. Exceptional numerical tails keep the envelope of
their omitted paths under the same parameter insertion. These are the
ordinary and tail factors paired with old source functions in the part
$R_jg$ of Lemma~\ref{src:lem:trees}.

\emph{Step 3: new and old source letters.} For a remote new source letter
the angle is $\mu+gZ$, on a cutoff $|\mu+gZ|\le C_Lt$. The mean and the
covariance depend on the free history, not on $b$. On every nonzero
cutoff-jet support, $|gZ|\le|\mu+gZ|+|\mu|\le t\operatorname{poly}(M)$, by
the prediction and window formulas \Rcite{eqs.~(5.18), (5.22)}
(Lemmas~\ref{appD:lem:windows} and~\ref{appD:lem:prediction} for $l=5L$). Thus a change
of $g$ inserts $O(t\operatorname{poly}(M)|\lambda|/H_j)$, and the absolute
exponential difference and the finite partition chain rule keep
$g\Upsilon_j|\lambda|/H_j$ in the source letter. A changed old regular source
function uses the eighth-jet map comparison of
Lemma~\ref{lem:vector-transfer}(iii) and keeps $R\Upsilon_j|\lambda|/H_j$.
Nonremote functions use the same transport at fixed spins, which keeps
their masks fixed.

\emph{Step 4: cores.} In a core, differentiate at fixed physical spins; the
decorated source exponential has no coupling-dependent precision. The
explicit core is \Rcite{eq.~(C.1)},
$B_c=\mathcal P_c\mathcal I_c\mathcal A_cN_ce^{-bX_c}$ with
$X_c=K_c+K^{\rm st}_c$, as in Section~\ref{appE:sec:covering}. A change
$\lambda$ of its prefactor $b$ inserts
$\lambda X_c=(\lambda/H_j)\,H_jX_c$. The action has a fixed
polynomial bound in the number of retained rows, and $H_j=O(g^{-2})$. In
$N_c$ the window terms $h_x$ do not depend on $b$, and the frozen-site
normalization $\mathfrak c_g=(2\pi g^2)^{3/2}J_{\exp}(0)$, with $J_{\exp}$ the
density of $\omega$ in the exponential chart
(Lemma~\ref{appD:lem:windows}(v)), is a constant times $g^3$; consequently
$\frac{\dd}{\dd v}\log N_c=-3|F_c|\frac{\dd}{\dd v}\log g$, where $F_c$ is
the set of frozen sites, which keeps $|\lambda|/H_j$ times the number of
frozen coordinates. All resulting negative powers of $g$ are paid from
\Rcite{eq.~(5.23)}, on the closed derivative supports of \Rcite{Lemma~5.2},
and the marked size $|\lambda|/H_j$ is kept outside this payment. This proves
the fine factor for source-decorated cores.

\emph{Step 5: covering labels.} An old source covering coefficient is held
fixed by the common transport. For a pure change of $g$ the transport has the
linear vector field $W=-(\dot g/g)Z$ of Lemma~\ref{tool:lem:transport}(iv),
which fixes $\mu+gZ$ exactly, and its
coefficient is $O(|\lambda|/H_j)$ by~\eqref{appF:eq:relative-b}. Its
divergence, Gaussian score and attached-profile derivatives keep this factor,
with a fixed polynomial and at most negative powers of $g$, which the
compulsory core supplied by the nonempty inventory of the label pays.

\emph{Step 6: ratios, Jacobians and failures.} For determinant and inverse
chains the matrix covariance does not depend on $b$, and the linear ratio has
a prefactor $g^{-1}$ whose relative change is~\eqref{appF:eq:relative-b}. The
quadratic ratio and the chain path envelopes keep
\Rcite{eqs.~(5.21), (5.25)}. Their absolute differentiated exponent
envelopes, also at a zero of the original ratio, have the same fine factor,
with the ratio reserve of Lemma~\ref{lem:R-reserve}(c). The exponential
chart on $S^3$
has Jacobian ratio $(\sin|\xi|/|\xi|)^2$: normalized spherical polar volume
has the radial factor $\sin^2|\xi|$, while polar volume in the tangent space
has the factor $|\xi|^2$. This ratio minus one is $-\frac13|\xi|^2+O(|\xi|^4)$,
so the cutoff Haar letter has size $g^2\Upsilon_j$, and a parameter
insertion of size $t\Upsilon_j|\lambda|/H_j$ keeps $g^2\Upsilon_j|\lambda|/H_j$,
with all fixed jets. Failures keep their closed rarity support and the fixed
score loss; \Rcite{eq.~(5.27)} and the derivative verification of
Proposition~\ref{prop:source-envelopes} pay it before the seeded envelope is
weakened.

\emph{Step 7: histories and assembly.} Free-history differences carry their
own factor $\eps_h$, by \Rcite{Lemma~4.1} and \Ccite{Prop.~4.3} with the
resolvent identity for each window. Canonical and regular input differences
have their normalized size $u_j$. The same finite chain rules and reserves
apply to these marks. At an inclined first step the two free histories are
empty and the cells are common, so the history term vanishes; a common later
ordinary step uses the common-tail history bound of \Ccite{Prop.~4.3}.
Finally, coefficient convolution, tree summation, alignment extraction and
the exact regroupings are bounded multilinear or analytic operations on these
absolute envelopes. Telescope one mark through them before summing; their
reserved support exponents pay the fixed load polynomials, and the single
marked size remains. This proves the fine factor channel by channel.
\end{proof}

\subsection{Normalization and off-mask terms}\label{appF:sec:normalization}

\begin{proof}[Proof of Lemma~\ref{lem:source-normalization}]
The proof has three steps.

\emph{Step 1: the scalar.} At a constant spin $v$ the proper stabilizer fixes
only $\R v$, and $SO(4)$ acts transitively on $S^3$; hence
$F_i(v,\dots,v)=a_iv$ with a coefficient $a_i$ independent of $v$
(Lemma~\ref{lem:proper-frame}(ii)). Real input coefficient functions and real
integration give $a_i\in\R$. The modulus of $a_i$ is bounded by the value norm
of the vector coefficient, and the one-site vector $V_{Y_i}$ and its
normalized jets have a universal bound. So the aligned subtraction has a norm
fixed before $L$, and it does not change the source degree. The bulk list
with independent sources is translation covariant, so the
sum~\eqref{src:eq:c} does not depend on $Y$. It is formed before any
finite-source specialization and is used unchanged on every period.

\emph{Step 2: bounds.} At raw radius two a degree-one coefficient carries the
factor two, so $\sum_{i:\,Y_i=Y}|a_i|\le\frac12\|U\|_{8,j-1,E_*;2}$. By the
raw bound~\eqref{src:eq:raw-regular}, with $g\Upsilon_j=o(R_j)$,
$R_j^2\Upsilon_j=o(R_j)$ and $g^2=o(R_j)$, this is $O_L(R_j)$, which gives
$|c_j-1|\le C_LR_j$. Choose $H$ so that $C_LR_j\le\frac14$ uniformly in $j$;
then $c_j\ge\frac34$. The marked version~\eqref{src:eq:raw-difference} is at
most $C_LR_j(x+y+\Upsilon_j\mathfrak d_j)$, since $g^2\le R_j$ and $g\le R_j$, and
this proves~\eqref{src:eq:c-difference}. These are bulk estimates, and the
dominating source discrepancy always includes the bulk.

\emph{Step 3: the winding identity.} Instantiate each rooted bulk degree-one
template once at every anchor of a fixed fundamental domain of $T$, keeping
all lifted displacements and provenance; this is the virtual period list
$\mathcal B_T$. It contains one copy of each template per anchor of the
fundamental domain, and changing the fundamental domain only relabels its
lifted records. By~\eqref{src:eq:c}, $(c_j-1)\sum_Y\widetilde\zeta_Y\cdot
V_Y=\sum_{i\in\mathcal B_T}a_i\widetilde\zeta_{Y_i}\cdot V_{Y_i}$. In the
right side of~\eqref{src:eq:winding-identity}, the first two corrections of a
short term add up to
$\one_{X_i}\widetilde\zeta_{Y_i}\cdot F_i-a_i\widetilde\zeta_{Y_i}\cdot V_{Y_i}$.
The complete bulk sum in $c_j$ cancels these extracted short coefficients and
the final missing-bulk sum, and what remains is the original leading exponent
together with all short and winding terms present on $T$. Absolute
convergence justifies every regrouping.

By the short-lift rule, a missing bulk counterpart has a long complete
record. Its final one-site numerical function is assigned to that original
long record, folded with its complete paths and source anchor. It is an
unconditional winding regular record: absence and status queries are kept
as provenance, not as additional selection restrictions. Its norm is at most a universal multiple of $|a_i|$, and its
declared load is at most a fixed multiple of the original raw load; the
reserved exponent $E_*$ pays this fixed inflation and all winding tails.
Winding terms present on $T$ are left unnormalized. Thus the bulk scalar is
valid also on periods on which some short terms are absent. Higher source
degrees, including spin-independent ones, stay in their anchored regular
records.
\end{proof}

\begin{lemma}[Off-mask source terms]\label{src:lem:offmask}
The off-mask correction of~\eqref{src:eq:winding-identity}, and every later
source mask correction, is transferred exactly to the covering sum, with
nonempty inventories: each correction $D_i$ is opened once as
$1+(e^{D_i}-1)$ and joined to the covering and selected supports that it
meets. The resulting covering list has output hit norm at most
$\Upsilon_jg^{-d}e^{-c_Lp_j^{3/10}}$, also for one absolute marked
difference, after $c_L>0$ is decreased a fixed number of times. Degree-zero
covering copies keep their supports and weights, and every added source
correction has zero constant coefficient.
\end{lemma}

\begin{proof}[Proof of Lemma~\ref{src:lem:offmask}]
\emph{Exact regrouping.} Write each off-mask correction as a term $D_i$ of
the exponent and open it once as $1+(e^{D_i}-1)$. At radius two the value
coefficient envelope of $e^{D_i}-1$ is at most $C|a_i|e^{C|a_i|}$, with the
full graph and source reads of the record. If it does not vanish, the failing
graph mask contains a bad output edge. In every complete original cover this
edge has a unique inventory owner, whose support meets the letter. Join each
selected letter to all covering and selected-letter supports that it
intersects, and take connected components, keeping the original disjointness
and internal compatibility inside each new weight. The inventory of a
component is the disjoint union of the original inventories, so it is
nonempty. Conversely, the stored component data reconstruct the original
cover and the selected letters, so the decomposition is a bijection. This is
the vector-source version of the exact operation in \Rcite{eq.~(5.40)}; the
off-mask terms are absorbed into covering weights with an owner.

\emph{The price.} We verify the price also when a prescribed hit lies in an
added letter. At a stronger reserved exponent, the seeded component
envelopes have hit sum $\Sigma_j$ by~\eqref{src:eq:seeded-price}, while the
added source corrections have hit sum $\Upsilon_jR_j=o(M^{-2})$. Inflate each
seeded weight by $\Sigma_j^{-1/2}$. The combined inflated hit sum is at most
$\Sigma_j^{1/2}+\Upsilon_jR_j$, which meets the tree condition once $H$ is
large. Every nonzero component of the output cover has at least one seeded
vertex, so the de-inflation returns at least the factor $\Sigma_j^{1/2}$.
Root the tree at a vertex containing the prescribed hit; this root need not
be the seeded vertex.

\emph{Marks.} For a mark, telescope before grouping, root at the absolute
replacement in the algebra, and apply the fixed-hit rooting argument of the
proof of Lemma~\ref{src:lem:trees}. A seeded marked endpoint is also inflated
by $\Sigma_j^{-1/2}$, and its absolute reserve gives the corresponding small
inflated hit envelope. Hence every covering tree, including one whose only
seeded vertex is marked, returns $\Sigma_j^{1/2}$ on de-inflation, and the
marked hit sum is the same nonnegative tree estimate with the marked
envelope. Core and failure replacements keep their reserves as in
Proposition~\ref{prop:source-envelopes}, also where the original factor
vanishes. Only a fixed number of these regroupings is used, and their
repeated square-root losses decrease $c_L>0$ a fixed number of times. This
gives the price $\Upsilon_jg^{-d}e^{-c_Lp_j^{3/10}}$. Degree-zero covering
copies keep their original supports and weights, and all added source
corrections have zero constant coefficient.
\end{proof}

\subsection{The source step}\label{appF:sec:step}

\begin{proof}[Proof of Theorem~\ref{thm:source-step}]
The proof has five steps.

\emph{Step 1: the exact step.} Perform the exact normalization of
Lemmas~\ref{lem:source-normalization} and~\ref{src:lem:offmask}, and then set
$\widetilde\zeta=\zeta/c_j$. Since $c_j\ge\frac34$, $|\zeta^a_Y|\le1$ implies
$|\widetilde\zeta^a_Y|\le\frac43<2$, inside the raw estimates at radius two.
The leading term $c_j\sum_Y\widetilde\zeta_Y\cdot V_Y$ becomes
$\sum_Y\zeta_Y\cdot V_Y$, and together with~\eqref{src:eq:leading} this
gives~\eqref{src:eq:source-substitution}; solving it for a fine source that
is constant on a block gives the multiplier $l^2c_j$. All identities hold
coefficientwise and on the closed polydiscs on which the absolute
coefficient series converge. For every finite set of sites carrying sources,
these series are uniform limits of polynomials on the closed polydisc
$\mathbb D(\Lambda_{j-1})$ of~\eqref{src:eq:polydisc}, so they are holomorphic in its interior and continuous and
bounded on it. No scalar of positive source
degree is extracted (Lemma~\ref{src:lem:reassembly}), and the degree-zero part
is the source-free output by Lemma~\ref{src:lem:degree-zero}. The caps are
measured per anchor and per site, so the number of sites carrying sources is
unrestricted. This proves~(i), and~(ii) is
Lemma~\ref{lem:source-normalization}.

\emph{Step 2: the regular cap.} The aligned subtraction, the winding
compensation and the finitely many recodings of supports have bounded
leading norm constants, fixed before $L$ and paid at the exponent $E_*$.
Lemma~\ref{lem:vector-transfer}(ii) bounds the renewed aligned subtraction on
isolated degree-one transfers by $C/l+o_H(1)$, and isolated transfers of
higher degree have the area gain $4/l^2$ of the proof of
Lemma~\ref{src:lem:reassembly}. Choose $L$ so that their combined leading
constant is below $\frac14$. Lemma~\ref{lem:coefficient-algebra}(iv) then
bounds the final regular norm by
\begin{equation}
 \|G'\|_{8,j-1,A;1}\le\bigl(C_*/l+o_H(1)\bigr)R_j
 +\Upsilon_j\bigl(g+R_j^2+R_jg\bigr)+g^2 ,
 \label{appF:eq:closed-regular}
\end{equation}
where $C_*$ includes the universal recoding constants and is fixed before
$L$. The required ratios are
\begin{equation}
 \frac{R_j}{R_{j-1}}\le1,\qquad
 \frac{g\Upsilon_j}{R_{j-1}}\to0,\qquad
 \frac{R_j^2\Upsilon_j}{R_{j-1}}\to0,\qquad
 \frac{R_jg\Upsilon_j+g^2}{R_{j-1}}\to0 .
 \label{appF:eq:ratios}
\end{equation}
Indeed $R_{j-1}\ge H_j^{-1/10}$, while $g\le\sqrt2H_j^{-1/2}$, so the last
three ratios are at most $O(H_j^{-2/5}\Upsilon_j)$, $O(H_j^{-1/10}\Upsilon_j)$
and $O(H_j^{-1/2}\Upsilon_j+H_j^{-9/10})$, and a fixed logarithmic polynomial
is beaten by these positive powers. The limits are uniform for $H_j\ge H$ as
$H\to\infty$, at fixed $L$ and $P_0$. With $C_*/l<\frac14$ they give
$\|G'\|_{8,j-1,A;1}\le R_{j-1}$, the renewed regular cap.

\emph{Step 3: the covering cap.} After all openings and divisions, the final
positive-degree covering list has norm at most a weakened
$\Sigma_j=\Upsilon_jg^{-d}e^{-c_Lp_j^{3/10}}$, by~\eqref{src:eq:seeded-price},
Lemma~\ref{src:lem:offmask} and Lemma~\ref{lem:coefficient-algebra}(iv).
Since $p_{j-1}\le p_j$,
\[
 \log\frac{\Sigma_j}{w_{j-1}}\le C_L\log H_j+d\log(1+M+p)-c_Lp_j^{3/10}+p_j^{1/4}
 \longrightarrow-\infty ,
\]
because $p_j^{3/10}=(\log H_j)^{3P_0/10}$ dominates $\log H_j$ and $p_j^{1/4}$
for $P_0>29/2$. This renews the covering cap $w_{j-1}$.

\emph{Step 4: the comparison.} Take unit weights in~\eqref{src:eq:vsrc}, so
that $v=\max_T(x_T+y_T)$, the maximum including the bulk; other fixed
positive weights only change constants. The separate maxima $x,y$ in the raw
bounds obey $x,y\le v$, although they need not occur on the same period. By
the raw difference~\eqref{src:eq:raw-difference}, the exact normalization,
\eqref{src:eq:c-difference} and~\eqref{src:eq:dilation}, the additional
regular division difference is at most $C_LR_j^2(v+\Upsilon_j\mathfrak d_j)$. All
nonlinear marked terms keep $R_j^2$ or $R_jg$, and the contribution of the
input source cover is $g^2y$. After division by $R_{j-1}$ these give, with
some $\mu_j\to0$,
\[
 R_{j-1}^{-1}\|\Delta G'\|_{7,j-1,A;1}\le\bigl(C_*/l+\mu_j\bigr)x+\mu_jy
 +\Upsilon_j\mathfrak d_j\le\bigl(C_*/l+2\mu_j\bigr)v+\Upsilon_j\mathfrak d_j .
\]
The marked covering estimate and its division difference give
\[
 w_{j-1}^{-1}\|\Delta k'^{\,\rm src}\|_{j-1,A;1}\le\mu_j(x+y)+\Upsilon_j\mathfrak d_j,
\]
after $\Upsilon_j$ and $\mu_j$ are enlarged if necessary. Adding the two
inequalities, choose $L$ so that $C_*/l<\frac14$, and then $H$ so that
$C_*/l+4\mu_j$ is less than a fixed $\varrho_{\rm src}<1$, for instance
$\varrho_{\rm src}=\frac12$. The scalar estimate
is~\eqref{src:eq:c-difference}. Since $M$ and $p$ are fixed powers of
$\log H_j$, $\Upsilon_j\le C_L(\log H_j)^D$. Each bound holds in the bulk and
on every compared period with the same dominating input discrepancies, and
the supremum over the periods is taken only after the common bulk scalar has
been used. This proves~\eqref{src:eq:source-comparison}
and~\eqref{src:eq:scalar-comparison}. If both inputs obey the caps, then
$x,y\le2$, so $v^{\rm src}_j\le2(a_G+a_K)$.

\emph{Step 5: the order of choices.} The constants are chosen in the order
of Appendix~\ref{app:constants}. There $L$ satisfies $E_*D_*/L<A/4$ and the
vector and higher-degree gains $C_*/l<\frac14$, and $P_0$ satisfies the
conditions listed for this appendix, which give $M^{d_{\rm prim}}/p\to0$,
$p^2/M^{d_{\rm prim}}\gg p^{3/10}+\log g^{-1}$ and $p^{3/10}\gg\log H_j$, as
\Rcite{eq.~(5.43)} permits. The primitive degrees of the scores, inflations
and recodings are among those bounded by $d_{\rm prim}$. The final
threshold on $H$ includes the strict tree allowances, the positivity of the
scalar,~\eqref{appF:eq:ratios}, the seeded ratios and the marked
contraction. No constant used to choose $L$ contains a later $C_L$.
\end{proof}

\subsection{Degree zero and mirror covariance}\label{appF:sec:mirror}

\begin{proof}[Proof of Lemma~\ref{src:lem:degree-zero}]
In the commutative algebra of absolutely summable coefficient series, the
evaluation $e_0F=F|_{z=0}$ is a continuous algebra homomorphism. Products,
coefficient convolution, Gaussian, Haar and tag integration, and sums of
connected terms commute with it, by their absolute majorants. The optional
output-empty Mayer series is a convergent sum of such products, so it
commutes with $e_0$ too; the logarithm is taken of these optional
components only, never of the full signed mandatory covering density.

Every newly selected source letter has zero constant coefficient, and the
original zero-degree factor copies keep their original supports, status
predicates and compatibilities. Consequently a connected selection that
contains a source vertex vanishes under $e_0$, and the remaining selections
have exactly the source-free component decomposition. This is the reason
for the rule of Definition~\ref{def:source-class}(v) that a nonzero
zero-degree covering copy keeps its support. The extraction of the degree-zero canonical,
scalar and error terms uses the original prescriptions, and spin-independent
terms of positive degree remain supported source records. Off-mask source
letters and winding compensations vanish under $e_0$. Finally, the division
by $c_j$ multiplies a term of degree $n$ by $c_j^{-n}$ and leaves degree zero
unchanged. Thus the degree-zero output is exactly the source-free output,
including its bulk volume scalar $v'$. The linear-response scalar $c_j$ is
a separate source quantity, not that volume scalar.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{src:prop:mirror}]
\emph{(i) The inclined step.} The initial list is
Definition~\ref{init:def:cover}, which is covariant under the footprint
construction and under the mirror reflection, with $G=k^{\rm src}=0$. The
source-free inclined input supplies the same complete local marginals,
protected charts and derivative-support core reserves
(Proposition~\ref{prop:inclined-step}(v)). For a new source site within $12M$
of a core, the block and reference diameters and the finite window
compositions fit inside $M/100$ once $L$ is fixed, and its status reads add
$3M$, inside the retained support of radius $18M$. Its exponential at radius
two costs $e^{16|A_c|/l^2}$ with $|A_c|\le C_LM^2s_c$, which leaves the same
positive fraction of the core reserve. Remote letters use the scalar
prediction of \Ccite{Props.~4.3--4.4}, the inclined prediction of
Lemma~\ref{appD:lem:prediction} and the quaternion calculation of
Section~\ref{appF:sec:prediction}. Old source functions keep their graph
preparation, and source covering labels keep a primary inventory witness.
Thus the four preparations of Section~\ref{appF:sec:classes} apply with
these inclined inputs. Lemma~\ref{lem:vector-transfer} gives the degree-one
gain with a constant fixed before $L$, and higher degrees use
$l^2(2/l^2)^a\le4/l^2$; the count of $l^2$ anchors is \Ccite{Lemma~4.1}. The
projection distortion $7/5$ and the declared winding loads are included in
$D_*$ and $E_*$. All further algebra and estimates use only these bounds and
inventories, so they give the inclined source step without any further
source hypothesis.

\emph{(ii) Covariance.} Let $S=\operatorname{diag}(1,-1)$ and
$c=(\frac12,\frac12)$, so that $R_cx=c+S(x-c)=(x^0,1-x^1)$ for
$x=(x^0,x^1)$. The map $R_c$
preserves $\Z^2$ and nearest-neighbor pairs, and since $SO_+=O_-S$,
\[
 R_c\cB^+_Y=\cB^-_{SY}
\]
(Proposition~\ref{prop:inclined-canonical}(iii)). No fine site lies on a
cell boundary (\Ccite{Lemma~4.1}), so the half-open convention of the cells
plays no role. The even product weights transform identically, and hence so
do the means, the constituent tags and the spherical observation.
\Ccite{Prop.~4.4} gives the reflection covariance of the scalar completion
as a family of geometries and data. All chord tests, radial angle profiles,
windows and their positive matrices, frozen Haar measures, Gaussian
marginals and transport identities are carried by the permutation of sites,
and internal components are untouched. Complete paths and both answers of
every status query are reflected together, which preserves the short and
winding classifications.

New source anchors are chosen uniformly among the distinct eligible source
sites. This choice, the quarter-turn averaging (because $SC_4S=C_4$) and the
symmetrized quadratic arrays commute with $R_c$. Source multisets and spin
reads, masks, eligibility and both status answers, inventories, center
phases and lifted records all move under the same complete-label action,
which leaves the Cartesian components unchanged. On a nonsquare rectangle
the covariance relates the rotated quotient; a quarter turn need not
preserve that rectangle. Covering weights are transported together with
their labels and compatibility data. Connected decompositions, the exact
optional Mayer sum, the off-mask joins and the missing-bulk identity are
therefore transported term by term, at every finite source truncation. In
an estimate a total order may select a spanning tree, but the exact
coefficient is the full invariant connected sum, so the estimate does not
affect the symmetry of the prescription.

Reflected vector terms have the same aligned scalar $a_i$, since the
reflection acts on sites only. On a period $T$ the normalization
identity~\eqref{src:eq:winding-identity} is exact, and each of its terms is
mapped to its counterpart on the reflected period; a missing short bulk term keeps its
one-site compensation on its original long winding record, and the
reflection preserves this classification and the coefficients. Through the
bijection of complete bulk labels, the bulk sums~\eqref{src:eq:c} of the two
types agree. The equality is exact for mirror-paired finite source
truncations, and it passes to the absolutely convergent sums. The division
by this common scalar commutes with $R_c$.

At a layer $j\le N-1$ the composite map $\mathcal R$ acts by
$\tau_j\circ S$: the coarse reflection $Y\mapsto SY$ maps the ordinary
partition onto an integer translate of itself, and $\tau_j$ maps it back
(Proposition~\ref{prop:inclined-canonical}(iii)). The source prescription is
translation covariant (Definition~\ref{def:source-class}(vii)), and the bulk
sums~\eqref{src:eq:c} do not depend on the coarse site, so $\tau_j$ leaves
them unchanged. Induction over the steps therefore gives representations at
every layer that $\mathcal R$ maps onto each other, and~\eqref{src:eq:mirror-c}
for the whole runs, at the common couplings of
Proposition~\ref{prop:inclined-canonical}(iii). This is covariance of a
spatial family. By Proposition~\ref{prop:rectangles}
and~\eqref{eq:aspect-list}, $R_c$ exchanges the two sheared periods of the
same $W$, so the covariance relates the two signs.
\end{proof}

\subsection{Conversion at a fixed layer}\label{appF:sec:conversion}

\begin{proof}[Proof of Lemma~\ref{lem:layer-conversion}]
The proof has five steps; (i) is proved in Step~3.

\emph{Step 1: the kinetic term.} The source-free kinetic term is
\Rcite{eq.~(5.3)}, and its function $S_t$ and its mask predicates are the
same for the two inputs. Spin chords are at most two, and the exponential
row bounds of \Rcite{Lemmas~4.1--4.2} give
$\|\mathcal E_{h_i,t_K}\|_\infty\le C_Lv$. Their history differences give
$\|\mathcal E_{h_1,t_K}-\mathcal E_{h_0,t_K}\|_\infty\le C_Lv\eps_h$: the
direct terms $S_t$ cancel, and each changed square is estimated by
$|a^2-b^2|\le|a-b|(|a|+|b|)$, with bounded rows and their weighted
difference. Consequently
\begin{equation}
 \|b_1\mathcal E_{h_1,t_K}-b_0\mathcal E_{h_0,t_K}\|_\infty
 \le C_Lv|\lambda_K|+C_Kv\eps_h .
 \label{appF:eq:extensive-coupling}
\end{equation}
Only values are compared, so the hard kinetic mask is never differentiated.
Folding a
row onto a quotient does not increase its absolute row sum, since the
quotient distance is at most each lifted distance (Lemma~\ref{lem:folding}),
so none of these constants grows with the volume or depends on the shape of
the admitted period. For purely ordinary histories the rows of the edge
operators $\ell_h$ and their history differences are those of
\Rcite{Lemma~4.2}, which carry the history bounds of \Rcite{Lemma~4.1}.
Histories with an inclined first observation use \Ccite{Prop.~4.4}: its
edge operators $\ell_h$ have exponential moments, and their history
differences have the factor $(A_0/L^2)^m\le L^{-m}$ of
Theorem~\ref{thm:C3-scalar}(iii) for $m$ common ordinary steps, with a
prefactor $C_L$.

\emph{Step 2: canonical and regular terms.} Each of the seven canonical
slots of \Rcite{eq.~(5.6)} has degree at most six, its fixed tensor basis has
bounded coefficients, and $|\Img(q_xq_o^{-1})|\le1$. The path coefficient
norm \Rcite{eq.~(5.5)} therefore bounds the value sum of each masked slot per
anchor by its coefficient sum times a fixed constant. Tagged quadratic
compensators obey the same bound as whole packets, whose coefficients include
their compensating terms. Canonical coefficient differences cost $C_Ku_K$
per anchor, since all $b_i$ lie in the fixed band at $H_K$, and the changes of
the prefactors $b,b^{-1}$ add $C_L|\lambda_K|$ per anchor, since the canonical
coefficients obey their fixed caps. The regular difference costs $C\delta_Ku_K$ per
anchor by \Rcite{eq.~(5.8)}, because a common mask is either one, inside its
domain, or zero in both expressions. Summing over the $v$ anchors and adding
\eqref{appF:eq:extensive-coupling} proves~\eqref{src:eq:conversion-X} and
$\|X_i\|_\infty\le C_Kv$. All three discrepancies $|\lambda_K|$, $\eps_h$ and
$u_K$ are summed over all anchors, so each enters extensively.

\emph{Step 3: the source exponent.} After the sources outside $I$ are set to
zero, a monomial survives only if all its source sites lie in $I$; since every
nonzero monomial of a regular record contains its anchor, a surviving
regular record has its anchor in $I$, and since every source variable of
$k^{\rm src}_\lambda$ sits in $P_\lambda$, a surviving positive-degree covering
part has a source site in $I\cap P_\lambda$. This proves~(i). The cap at
radius one gives a value sum at most $|I|R_K$ for the regular records, and
their difference is at most $C|I|R_Kv^{\rm src}_K$; the identical leading
terms cancel in the difference. At a source site
$|\zeta_Y\cdot V_Y|\le2$ by Cauchy--Schwarz on the four components, and the
absolute coefficient sum of $\zeta_Y\cdot V_Y$ is at most $4$. Hence
\[
 \sup_{\zeta\in\mathbb D(I)}\|E_i(\zeta)\|_\infty\le4|I|+|I|R_K\le5|I|,\qquad
 \sup_{\zeta\in\mathbb D(I)}\|E_1(\zeta)-E_0(\zeta)\|_\infty\le C|I|R_Kv^{\rm src}_K,
\]
which proves~\eqref{src:eq:conversion-E} and the bound on $E_i$
in~\eqref{src:eq:local-bounds}.

\emph{Step 4: activities.} The zero-degree activity discrepancy is at most
$Cw_Ku_K$ in the hit norm of \Rcite{eq.~(5.9)} with exponent $A$, and the
positive-degree discrepancy is at most $Cw_Kv^{\rm src}_K$
by~\eqref{src:eq:vsrc}. Since $e^{2s}\le e^{As}$ and the source radius is
one, their absolute coefficient sums give~\eqref{src:eq:conversion-k} and the
combined hit cap $2w_K$. Every surviving positive-degree covering monomial
has a source site in $I\cap P_\lambda$, so summing its envelope over these
sites overcounts nonnegative terms:
\[
 \sum_\lambda e^{2s_\lambda}\sup_{\zeta\in\mathbb D(I)}
 \|k_{i,\lambda}(\zeta)-k_{i,\lambda}(0)\|_\infty
 \le\sum_{Y\in I}\sum_{\lambda:\,Y\in P_\lambda}e^{As_\lambda}
 \|k^{\rm src}_{i,\lambda}\|_{\infty;1}\le|I|\,w_K .
\]
This proves~\eqref{src:eq:local-bounds}. All arguments use absolute
coefficients, so the same conclusions control the extraction of fixed
coefficients. The period component of the simultaneous discrepancies
dominates every list used here. All these bounds are upper bounds on
numerators; they use no lower bound on a partition function.

\emph{Step 5: consequences.} For~(iv), take $I=\Lambda$: the leading terms
of $E_1$ and $E_0$ coincide, so
$E_1-E_0=G_1-G_0$, and~(ii) and~(iii) give~\eqref{traj:eq-conversion} with
$C_\Lambda=C_K(1+|\Lambda|)$, together with
$\|X_i\|_\infty+\sup_z\|G_i(\cdot;z)\|_\infty\le C_K|\Lambda|$ and the hit cap
$2w_K$.
\end{proof}

\begin{remark}[The source radius]\label{appF:rem:radius}
The radius restriction is substantive: unit-radius caps alone do not control
an arbitrary admitted list at a radius larger than one. A larger radius
$r_1>1$ can instead be fixed before $L$ and carried through the whole
preparation, with the raw radius two replaced by $2r_1$ and the area factor
of degree one by $2r_1/l^2$. The same proof then chooses its leading
constants before $L$ and gives caps at the larger radius for outputs
constructed with that enlarged preparation; it gives no bound at a larger
radius for a list that is only known to satisfy the unit-radius cap. The
consumer in Section~\ref{sec:trajectories} takes the normalized layer
sources at radius exactly one.
Holomorphy holds in the interior and absolute convergence on the closed
polydisc, so Cauchy bounds for the coefficients at radius one follow by
letting the inner radii increase to one. At a fixed $K$, reindexing the run
with terminal reference coupling $H_K$ leaves all layer scales and these
proofs unchanged; the constants may depend on $K$.
\end{remark}
\section{Caps, filling and replacement regions on \texorpdfstring{$S^3$}{S3}}
\label{app:sphere}

This appendix proves Proposition~\ref{prop:S3-edits}. The notation is that
of Sections~\ref{cmp:sec-setting} and~\ref{cmp:sec-geometry}: $\Lambda$ is
an axis torus with shortest period $W$, $d_\infty$ is the max-distance,
$B_r(z)$ and $N_r(A)$ are boxes and neighborhoods,
$\mathrm{Cap}(u,r)$ is a geodesic cap, and $\mathcal V_a(q)$ is the rough
set. The target sphere enters only through the two estimates of
Lemma~\ref{lem:S3-geometry}. Lemmas~\ref{lem:exterior-lipschitz}
and~\ref{lem:slow-extension} construct the extension $F_q$ of the exterior
data, and the proof of the proposition is given at the end.

\subsection{Caps and filling}\label{sph:sec-caps}

Part~(i) of the next lemma is the cap estimate behind \Rcite{(8.17)}, and
part~(ii) is \Rcite{Lemma~8.4}, which is recorded in
Proposition~\ref{prop:R-endpoints}. We include the proof of~(ii), with the
reparametrization of the square by the disk and the measurable choice of
the cone point. \Ccite{Lemma~7.4} uses the corresponding statements
for~$S^2$.

\begin{lemma}[Caps and filling on $S^3$]\label{lem:S3-geometry}
\begin{enumerate}[label=\textup{(\roman*)}]
\item For $u\in S^3$ and $0<r\le\pi/2$,
 \begin{equation}
 \frac{8r^3}{3\pi^3}\le\omega\big(\mathrm{Cap}(u,r)\big)\le\frac{2r^3}{3\pi}.
 \label{cmp:cap-measure}
 \end{equation}
\item There is an absolute constant $C_{\rm fill}$ with the following
 property. Let $Q=[0,1]^2$ and $K_\partial\ge0$. Every $K_\partial$-Lipschitz
 map $G_\partial:\partial Q\to S^3$ has an extension $G:Q\to S^3$ with
 Lipschitz constant at most $C_{\rm fill}(1+K_\partial)^{3/2}$. For fixed
 $K_\partial$ the extension can be chosen so that $G_\partial\mapsto G$ is a
 Borel map from the $K_\partial$-Lipschitz maps, with the uniform metric,
 to $C(Q;S^3)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) The sphere at geodesic distance $\varphi$ from $u$ is a $2$-sphere of
area $4\pi\sin^2\varphi$, and $S^3$ has volume $2\pi^2$. Hence
\[
 \omega\big(\mathrm{Cap}(u,r)\big)=\frac2\pi\int_0^r\sin^2\varphi\,\dd\varphi,
\]
and \eqref{cmp:cap-measure} follows from $2\varphi/\pi\le\sin\varphi\le\varphi$
for $0\le\varphi\le\pi/2$.

(ii) \emph{Step 1: reduction to the disk.} Let
$\mathbb B=\{y\in\R^2:\abs y_2\le1\}$ be the closed unit disk, with
boundary circle $\partial\mathbb B$, and let
$\rho_{\rm rad}:[-1,1]^2\to\mathbb B$ be the radial map
$\rho_{\rm rad}(y)=(\abs y_\infty/\abs y_2)\,y$, $\rho_{\rm rad}(0)=0$. Write
$y=s\,y_\partial$ with $s=\abs y_\infty$ and
$y_\partial\in\partial[-1,1]^2$, so that
$\rho_{\rm rad}(y)=s\,y_\partial/\abs{y_\partial}_2$. Both $\abs{y-y'}$ and
$\abs{\rho_{\rm rad}(y)-\rho_{\rm rad}(y')}$ are comparable, with absolute
constants, to $\abs{s-s'}+\min(s,s')\abs{y_\partial-y'_\partial}$; for
$\rho_{\rm rad}$ this uses that the radial projection
$y_\partial\mapsto y_\partial/\abs{y_\partial}_2$ of $\partial[-1,1]^2$
onto $\partial\mathbb B$ is bi-Lipschitz, because
$1\le\abs{y_\partial}_2\le\sqrt2$. Hence $\rho_{\rm rad}$ is a bi-Lipschitz
homeomorphism with absolute constants, mapping boundary onto boundary.
Composing with an affine map of $Q$ onto $[-1,1]^2$ reduces the claim to
the following statement: if $G_\circ:\partial\mathbb B\to S^3$ is
$K_\circ$-Lipschitz, with $K_\circ\le CK_\partial$, then $G_\circ$ extends
to a map of $\mathbb B$ with Lipschitz constant at most
$C(1+K_\circ)^{3/2}$, chosen measurably in $G_\circ$. Write
$G_\circ(\varphi)$ in the angle variable; it is $K_\circ$-Lipschitz in
$\varphi$.

\emph{Step 2: choice of the cone point.} Put $\tau=(1+K_\circ)^{-1/2}/10$
and choose $N\le2+2\pi K_\circ/\tau$ equally spaced angles
$\varphi_1,\dots,\varphi_N$ such that every point of
$G_\circ(\partial\mathbb B)$ lies within distance $\tau/2$ of some
$G_\circ(\varphi_l)$. Every chord ball of radius $5\tau/2\le1$ lies in the
geodesic cap of radius $5\pi\tau/4$. By~(i), the chord balls of radius
$5\tau/2$ about the points $-G_\circ(\varphi_l)$ have total measure at most
$125\pi^2N\tau^3/96\le81K_\circ\tau^2+26\tau^3<1$. Hence some $v_0\in S^3$
satisfies $\abs{v_0+G_\circ(\varphi_l)}\ge5\tau/2$ for all $l$. Fix a finite
$(\tau/2)$-net of $S^3$ with an enumeration. A net point within $\tau/2$ of
$v_0$ satisfies $\abs{v+G_\circ(\varphi_l)}\ge2\tau$ for all $l$; let
$v_*=v_*(G_\circ)$ be the first net point $v$ with this property. Then
$\abs{v_*+G_\circ(\varphi)}\ge2\tau-\tau/2>\tau$ for every $\varphi$. For
each net point, the set of $G_\circ$ choosing it is defined by finitely
many inequalities between continuous functions of $G_\circ$, so
$G_\circ\mapsto v_*(G_\circ)$ is Borel.

\emph{Step 3: the cone.} In polar coordinates $(r,\varphi)$ on
$\mathbb B$ put
\begin{equation}
 F(r,\varphi)=\frac{V(r,\varphi)}{\abs{V(r,\varphi)}},\qquad
 V(r,\varphi)=(1-r)v_*+rG_\circ(\varphi).
 \label{cmp:filling-cone}
\end{equation}
For unit vectors $v,u$ one has
$\abs{(1-r)v+ru}^2=(1-2r)^2+r(1-r)\abs{v+u}^2$. Since
$\tau\le\abs{v_*+G_\circ(\varphi)}\le2$, this gives
$\abs V^2\ge\min_{0\le r\le1}\big[(1-2r)^2+r(1-r)\tau^2\big]\ge3\tau^2/16$:
for $1/4\le r\le3/4$ use $r(1-r)\ge3/16$, and otherwise
$(1-2r)^2\ge1/4\ge3\tau^2/16$. The map $v\mapsto v/\abs v$ has derivative
of norm $1/\abs v$. Hence $\abs{\partial_rF}\le2/\abs V\le8/(\sqrt3\tau)$
and $\abs{\partial_\varphi F}\le rK_\circ/\abs V\le4rK_\circ/(\sqrt3\tau)$
almost everywhere, so the gradient of $F$ in Cartesian coordinates is
bounded by $4(2+K_\circ)/(\sqrt3\tau)\le C(1+K_\circ)^{3/2}$. The disk is
convex and $F$ is continuous, with $F=v_*$ at the center and
$F(1,\cdot)=G_\circ$; hence $F$ is Lipschitz with this constant. Composing
with the bi-Lipschitz maps of Step~1 gives $G$. Since $v_*(G_\circ)$ is
Borel and $F$ depends continuously on $(v_*,G_\circ)$ when
$\abs{v_*+G_\circ}\ge\tau$, the map $G_\partial\mapsto G$ is Borel.
\end{proof}

\subsection{Extension of the exterior data}\label{sph:sec-extension}

The next two lemmas are the two parts of the construction in the proof of
\Ccite{Lemma~7.4}. The first is the exterior Lipschitz estimate.

\begin{lemma}[Lipschitz bound for exterior data]\label{lem:exterior-lipschitz}
There is an absolute constant $C_{\rm Lip}$ with the following property. Let
$q\in(S^3)^\Lambda$ and $a>0$, and let $\mathrm{osc}$, the marked boxes and
the rough set $\mathcal V=\mathcal V_a(q)$ be as in
Section~\ref{cmp:sec-geometry}. If $W\ge1/a$, then
\[
 \abs{q_x-q_y}\le C_{\rm Lip}\,a\,d_\infty(x,y)\qquad(x,y\in\Lambda\setminus\mathcal V).
\]
\end{lemma}

\begin{proof}
The proof has three steps. For a box $B$ let $\bar q_B\in\R^4$ be the
average of $q$ over $B$.

\emph{Step 1: Poincar\'e inequality.} Let $B$ be a box of side $n$. Join
$x,y\in B$ inside $B$ by the path that first changes the first coordinate
and then the second. Each bond of $B$ is used by at most $n^3$ ordered
pairs $(x,y)$. Moreover $\abs{q_u-q_v}\le\mathrm{osc}(u)$ for every bond
$\langle u,v\rangle$, and every site is the left or lower endpoint of at
most two bonds. Hence
\[
 \frac1{\abs B}\sum_{x\in B}\abs{q_x-\bar q_B}
 \le\frac1{\abs B^2}\sum_{x,y\in B}\abs{q_x-q_y}
 \le\frac{n^3}{n^4}\sum_{\langle u,v\rangle\subset B}\abs{q_u-q_v}
 \le2n\cdot\frac1{\abs B}\sum_{x\in B}\mathrm{osc}(x).
\]

\emph{Step 2: one point.} Let $x\notin\mathcal V$. Every box containing $x$
has average of $\mathrm{osc}$ at most $a$. In particular
$\mathrm{osc}(x)\le a$, and $\mathrm{osc}\le9a$ at the sites of $B_1(x)$. A
site $y$ with $d_\infty(x,y)\le1$ is joined to $x$ by at most two bonds
through a nearest neighbor $z$ of $x$, so
$\abs{q_x-q_y}\le\mathrm{osc}(x)+\mathrm{osc}(z)\le10a$ and
$\abs{q_x-\bar q_{B_1(x)}}\le10a$. For $k\ge0$ let $B^k=B_{2^k}(x)$, a box
of side $n_k=2^{k+1}+1$ as long as $2^k\le W/4$. Since
$B^k\subset B^{k+1}$ and $\abs{B^{k+1}}\le4\abs{B^k}$, Step~1 gives
\[
 \abs{\bar q_{B^k}-\bar q_{B^{k+1}}}
 \le\frac1{\abs{B^k}}\sum_{z\in B^k}\abs{q_z-\bar q_{B^{k+1}}}
 \le\frac4{\abs{B^{k+1}}}\sum_{z\in B^{k+1}}\abs{q_z-\bar q_{B^{k+1}}}
 \le8n_{k+1}a\le40\cdot2^ka.
\]
Summing over $k<j$, we obtain $\abs{q_x-\bar q_{B_r(x)}}\le50ra$ for every
$r=2^j\le W/4$.

\emph{Step 3: two points.} Let $x,y\notin\mathcal V$ and
$D=d_\infty(x,y)\ge1$. First let $D\le W/16$, and let $r=2^j$ with
$D\le r<2D$. Then $2r\le W/4$, and the box $B^*=B_{2r}(x)$ contains $x$,
$B_r(x)$ and $B_r(y)$, so the average of $\mathrm{osc}$ over $B^*$ is at
most $a$. For $B'\in\{B_r(x),B_r(y)\}$, Step~1 and $\abs{B^*}\le4\abs{B'}$
give $\abs{\bar q_{B'}-\bar q_{B^*}}\le4\cdot2(4r+1)a\le40ra$. Together
with Step~2,
\[
 \abs{q_x-q_y}\le50ra+80ra+50ra\le360\,aD.
\]
If $D>W/16$, then $\abs{q_x-q_y}\le2<32D/W\le32aD$. Hence
$C_{\rm Lip}=360$ suffices.
\end{proof}

The second part extends the exterior data to the continuous torus. It
follows the second half of the proof of \Ccite{Lemma~7.4}, with the mesh
construction of \Rcite{Lemma~8.5} and the filling of
Lemma~\ref{lem:S3-geometry}(ii).

\begin{lemma}[Slow extension to the continuous torus]\label{lem:slow-extension}
There is an absolute constant $C_{\rm ext}$ with the following property.
Let $q$, $a$ and $\mathcal V$ be as in Lemma~\ref{lem:exterior-lipschitz},
with $W\ge1/a$, and let $\mathbb T=\R^2/(W_1\Z\times W_2\Z)\supset\Lambda$ be
the continuous torus with its max-distance $d_\infty$. There is a map
$F_q:\mathbb T\to S^3$ such that
\[
 F_q(x)=q_x\quad(x\in\Lambda\setminus\mathcal V),\qquad
 \abs{F_q(x)-F_q(y)}\le C_{\rm ext}\,a\,d_\infty(x,y)\quad(x,y\in\mathbb T),
\]
and such that $q\mapsto F_q(x)$ is Borel for every $x\in\mathbb T$.
\end{lemma}

\begin{proof}
Write $\mathcal V^c=\Lambda\setminus\mathcal V$. If $\mathcal V^c=\varnothing$,
let $F_q$ be the constant $\mathbf 1$. Otherwise the proof has five steps.

\emph{Step 1: extension near the data.} Extend each Cartesian component
of $q$ separately: for each vector $\mathbf e$ of the standard basis of
$\R^4$ and $x\in\mathbb T$ let
$\tilde F_{\mathbf e}(x)=\min_{y\in\mathcal V^c}\big(\ip{q_y}{\mathbf e}
+C_{\rm Lip}a\,d_\infty(x,y)\big)$, and put
$\tilde F=\sum_{\mathbf e}\tilde F_{\mathbf e}\,\mathbf e$. Each
$\tilde F_{\mathbf e}$ is $C_{\rm Lip}a$-Lipschitz, and
$\tilde F_{\mathbf e}(y)=\ip{q_y}{\mathbf e}$ for $y\in\mathcal V^c$ by
Lemma~\ref{lem:exterior-lipschitz}. Hence $\tilde F$ is
$2C_{\rm Lip}a$-Lipschitz for the Euclidean norm of $\R^4$ and equals $q$
on $\mathcal V^c$. Let
$c_{\mathcal N}=1/(4C_{\rm Lip})$ and
$\mathcal N=\{x\in\mathbb T:d_\infty(x,\mathcal V^c)\le c_{\mathcal N}/a\}$.
On $\mathcal N$ we have $\abs{\tilde F}\ge1-2C_{\rm Lip}c_{\mathcal N}=1/2$.
Since $\abs{v/\abs v-v'/\abs{v'}}\le2\abs{v-v'}/\abs v$, the map
$F^0=\tilde F/\abs{\tilde F}$ is $8C_{\rm Lip}a$-Lipschitz on $\mathcal N$,
and it equals $q$ on $\mathcal V^c$.

\emph{Step 2: the mesh.} Let $c_m=c_{\mathcal N}/4$. Divide each circle
$\R/W_i\Z$ into $\lfloor W_ia/c_m\rfloor\ge1$ intervals of equal length
$\ell_i\in[c_m/a,2c_m/a)$; this is possible because $W_i\ge1/a$. The
products of these intervals are closed rectangles, the cells, and their
vertices and sides form the mesh. A cell has $d_\infty$-diameter less than
$2c_m/a<c_{\mathcal N}/a$. Call a cell determined if it contains a point of
$\mathcal V^c$; a determined cell then lies in $\mathcal N$. On every
determined cell put $F_q=F^0$.

\emph{Step 3: values on the mesh.} At a mesh vertex in no determined cell
put $F_q=\mathbf 1$. On a mesh side contained in no determined cell, both
endpoints now carry values $u,v$. If $v\ne-u$, let $\mathrm{arc}(u,v)$ be
the shortest great-circle arc from $u$ to $v$. If $v=-u$, let
$\mathrm{arc}(u,v)$ be the half great circle from $u$ through
$(\mathbf e-\ip{\mathbf e}u u)/\abs{\mathbf e-\ip{\mathbf e}u u}$,
where $\mathbf e$ is the first vector of the standard basis of $\R^4$, in
its fixed order, with $\abs{\ip{\mathbf e}u}\le1/2$. Define $F_q$ on the
side by traversing
the arc at constant speed. The map $(u,v)\mapsto\mathrm{arc}(u,v)$ is
Borel, and every such arc has length at most $\pi$.

\emph{Step 4: filling.} Let $\mathcal C$ be a cell that is not determined.
Its boundary values are now defined: by $F^0$ on sides contained in a
determined cell, and by the arcs of Step~3 elsewhere. Rescale $\mathcal C$
affinely onto $Q=[0,1]^2$; the scale factors lie in $[c_m/a,2c_m/a)$. On
sides carried by $F^0$ the rescaled boundary map is Lipschitz with constant
at most $8C_{\rm Lip}a\cdot2c_m/a=1$, and on the other sides with constant
at most $\pi$. Comparing the distance along $\partial Q$ with the Euclidean
distance, the rescaled boundary map is $K_{\rm cell}$-Lipschitz on
$\partial Q$ with the absolute constant $K_{\rm cell}=3\pi$.
Lemma~\ref{lem:S3-geometry}(ii) extends it to a
$C_{\rm fill}(1+K_{\rm cell})^{3/2}$-Lipschitz map of $Q$. Transported back
to $\mathcal C$, this map is Lipschitz with constant at most
$C_{\rm fill}(1+K_{\rm cell})^{3/2}a/c_m$ for the Euclidean distance.
Define $F_q$ on $\mathcal C$ to be this map.

\emph{Step 5: global bound and measurability.} Adjacent cells induce the
same values on a common side: on a side of a determined cell both use
$F^0$, and otherwise both use the same arc. Hence $F_q$ is continuous on
$\mathbb T$ and Lipschitz on every cell, with constant at most $C'a$ for
the Euclidean distance, where
$C'=\max\big(8C_{\rm Lip},C_{\rm fill}(1+K_{\rm cell})^{3/2}/c_m\big)$. Two
points $x,y\in\mathbb T$ are joined, in a lift to $\R^2$, by a segment of
Euclidean length at most $\sqrt2\,d_\infty(x,y)$. The segment crosses
finitely many cells, and adding the bounds on its pieces gives
$\abs{F_q(x)-F_q(y)}\le\sqrt2C'a\,d_\infty(x,y)$.

The rough set $\mathcal V$ is determined by finitely many inequalities
between continuous functions of $q$, so it takes finitely many values,
each on a Borel set of configurations. For fixed $\mathcal V$, the cells
and the determined cells are fixed; $F^0$ is a continuous function of
$(q_y)_{y\in\mathcal V^c}$; the arcs are Borel functions of their endpoint
values; and the fillings are Borel functions of their boundary maps by
Lemma~\ref{lem:S3-geometry}(ii), applied with the fixed constant
$K_{\rm cell}$. Hence $q\mapsto F_q(x)$ is Borel for every $x$.
\end{proof}

\subsection{Proof of Proposition~\ref{prop:S3-edits}}\label{sph:sec-proof}

The proposition is \Ccite{Lemma~7.4} for $S^3$. Its proof uses
Lemmas~\ref{lem:clipped}, \ref{lem:S3-geometry}
and~\ref{lem:slow-extension}.

\begin{proof}[Proof of Proposition~\ref{prop:S3-edits}]
With $C_{\rm ext}$ as in Lemma~\ref{lem:slow-extension}, set
\[
 \varepsilon=\min\{1/2,1/(4C_{\rm ext})\},\qquad c_s=1/8 .
\]
Then $C_{\rm ext}\varepsilon+2c_s\le1/2$. The proof has four steps.

\emph{Step 1: geometry of the regions.} If $e=\langle x,y\rangle$ is bad,
then $\mathrm{osc}(x)\ge r_e>t>a$, so the box of radius zero at $x$ is
marked and $x\in\mathcal V$; likewise $y\in\mathcal V$. Adjacent sites of
$N_{D_2}(\mathcal V)$ lie in the same $*$-connected component, so both
endpoints of a bad bond lie in a single region, and the region inventories
partition $D(q)$. Distinct components contain no adjacent sites.
Components that wrap around the torus, or equal $\Lambda$, are treated in
the same way below. Two further facts will be used.
\begin{enumerate}[label=\textup{(F\arabic*)}]
\item\label{cmp:F1} Let $E$ be a union of regions. If $u\in\mathcal V$ and
 $z\in E$ satisfy $d_\infty(u,z)\le D_2$, then every site of a shortest
 $*$-path from $u$ to $z$ is within distance $D_2$ of $u$, hence in
 $N_{D_2}(\mathcal V)$; so $u$ lies in the region containing $z$.
 Consequently every bad bond that is not in the inventory of a region of
 $E$ has both endpoints at distance more than $D_2$ from $E$.
\item\label{cmp:F2} Let $x\in E_C$ and let $y\notin E_C$ be a nearest
 neighbor of $x$. Then $y\notin N_{D_2}(\mathcal V)$, since otherwise $y$
 would belong to the component of $x$. Hence $y\in\mathcal V^c$ lies in no
 region, and $d_\infty(x,\mathcal V)>D_2-1\ge1$, so $x\in\mathcal V^c$ as
 well.
\end{enumerate}

\emph{Step 2: replacement.} Let $E$ be a union of regions and $q'$ in the
support of $P_E(\cdot\mid q)$, so that $\abs{q'_x-F_q(x)}\le c_st$ for
$x\in E$ and $q'=q$ outside $E$. For a bond $\langle x,y\rangle$ inside $E$,
\[
 \abs{q'_x-q'_y}\le2c_st+\abs{F_q(x)-F_q(y)}\le(2c_s+C_{\rm ext}\varepsilon)t<t.
\]
For a bond $\langle x,y\rangle$ with $x\in E$ and $y\notin E$,
fact~\ref{cmp:F2} gives $F_q(x)=q_x$, $F_q(y)=q_y$ and $q'_y=q_y$, so
$\abs{q'_x-q'_y}\le c_st+C_{\rm ext}\varepsilon t<t$. Bonds outside $E$ are
unchanged. Therefore replacing the regions in $E$ removes exactly their
inventories and creates no bad bond, which is \eqref{cmp:inventory-edit}.
By~\eqref{cmp:cap-measure} a cap of radius $c_st\le\pi/2$ has measure at
least $8c_s^3t^3/(3\pi^3)$, so the uniform law on it has density at most
$\exp(3\log(1/t)+C_{\rm cap})$; taking products gives the density bound
in~(i). The rough set, the components of $N_{D_2}(\mathcal V)$ and the set
$D(q)$ are determined by finitely many inequalities between continuous
functions of $q$, and $q\mapsto F_q(x)$ is Borel by
Lemma~\ref{lem:slow-extension}. Hence the sets $\cQ(E_1,\dots,E_k)$, the
region inventories and the kernel are measurable, and~(i) is proved.

\emph{Step 3: lower bound.} Fix a region $E_C\subset E$. A marked box is
$*$-connected and contained in $\mathcal V$, so it lies in a single
component of $N_{D_2}(\mathcal V)$. Every site $z$ of $E_C$ is within
distance $D_2$ of a site $u$ of some marked box $B$; by fact~\ref{cmp:F1},
applied to the region $E_C$, $u\in E_C$, and hence $B\subset E_C$. Order the
marked boxes contained in $E_C$ by decreasing radius and select greedily a
maximal disjoint subfamily $B_1,B_2,\dots$. Every marked box in $E_C$
meets a selected box of at least its radius, and is therefore contained in
the box $3B_i$ with the same center and three times the radius. Since
$D_2\ge2$,
\[
 \abs{E_C}\le\sum_i\abs{N_{D_2}(3B_i)}\le\sum_i(3+2D_2)^2\abs{B_i}
 \le16D_2^2\sum_i\abs{B_i}.
\]
For each site $x$ choose a bond $e(x)\ni x$ with $r_{e(x)}=\mathrm{osc}(x)$.
On a selected box the average of $r_{e(x)}$ exceeds $a$, and $a\le t/2$. By
Lemma~\ref{lem:clipped},
$\sum_{x\in B_i}S_t(r_{e(x)})\ge d_0a^2\abs{B_i}$. A bond is chosen by at
most its two endpoints, and the bonds $e(x)$ with $x\in E$ belong to $I_E$.
Summing over the selected boxes of all regions in $E$, and using
hypothesis~(a) and $Y_e\ge0$,
\[
 \sum_{e\in I_E}Y_e(q)\ge\frac H4\sum_C\sum_i\sum_{x\in B_i}S_t(r_{e(x)})
 \ge\frac{Hd_0a^2}4\sum_C\frac{\abs{E_C}}{16D_2^2}
 =c_{\rm low}\frac{Ha^2}{D_2^2}\,n.
\]

\emph{Step 4: upper bound.} A row whose value depends on a spin in $E$ has
its bond within distance $r_{\rm st}$ of $E$, so it belongs to $I_E$. There
are at most $(2r_{\rm st}+1)^2n$ sites within distance $r_{\rm st}$ of $E$
and at most four bonds at each, so $\abs{I_E}\le4D_2^2n$. Let $e\in I_E$ and
let $f$ be a bond with $\dist(f,e)\le r_{\rm st}$; then
$\dist(f,E)\le2r_{\rm st}+1<D_2$. If $f$ has an endpoint in $E$, Step~2
gives $r_f(q')\le t$. Otherwise $f$ is unchanged, and it is not bad: by
fact~\ref{cmp:F1}, a bad bond outside the inventories of $E$ lies at
distance more than $D_2$ from $E$. Thus every chord read by $Y_e$ at $q'$ is
at most $t$, and hypothesis~(b) gives $Y_e(q')\le K_YHt^2$. Summing over $I_E$ proves
the second bound in \eqref{cmp:edit-energies}.
\end{proof}
\begingroup\raggedright

\endgroup
\end{document}